\documentclass[oneside,openany]{report}

\newif\ifoutline
\outlinefalse
\providecommand{\LastChapter}{62}
\usepackage[letterpaper, margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,tabularx,array}
\usepackage[shortlabels]{enumitem}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{authblk}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric}
\usepackage{fancyhdr}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{darkgreen}{rgb}{0.0,0.5,0.0}

\newcommand{\PaperKeywords}{graph isomorphism, permutation groups, string isomorphism, finite fields, automorphism groups}

\makeatletter
\renewcommand{\maketitle}{%
  \begin{titlepage}
    \thispdfpagelabel{Title}%
    \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
    \centering
    \null\ifoutline\vspace*{.16\textheight}\else\vspace*{.075\textheight}\fi
    \ifoutline
      {\color{Accent}\large\scshape Manuscript outline\par}
    \else
      \ifnum\LastChapter<62\relax
        {\color{Accent}\large\scshape Reading copy through Chapter \LastChapter\par}
      \fi
    \fi
    \vspace{20pt}
    {\color{Ink}\fontsize{25}{31}\selectfont\bfseries\@title\par}
    \vspace{21pt}
    {\color{Accent}\rule{4em}{.6pt}\par}
    \vspace{19pt}
    {\renewcommand{\Authfont}{\Large}\@author\par}
    \vspace{20pt}
    {\large\@date\par}
    \vfill
    \ifoutline\else
      \begin{minipage}{.85\textwidth}
        \centering{\large\bfseries\color{Ink}\abstractname\par}
        \medskip
        \begin{minipage}{\linewidth}
For two simple undirected graphs of larger order $n$, we give a deterministic isomorphism algorithm whose bit cost is bounded by
\begin{equation*}
                 n^{O\bigl(\log n/(\log\log n)^{1/4}\bigr)}.
\end{equation*}
It gives generators of both full automorphism groups on every input and an isomorphism whenever one exists. We obtain the fourth root by comparing the maps over a finite field relative to the choices already made along a path and correcting them simultaneously along two chains of subgroups.

          \medskip
          {\raggedright\noindent\textbf{\color{Accent}Keywords}\quad\PaperKeywords.\par}
        \end{minipage}
      \end{minipage}
      \vfill
    \fi
    \@thanks
  \end{titlepage}
  \setcounter{footnote}{0}%
}
\makeatother

\usepackage[colorlinks=true,linkcolor=red,linktoc=all,bookmarksnumbered=true,bookmarksdepth=1,citecolor=darkgreen,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={A Faster Deterministic Algorithm for Graph Isomorphism},
  pdfauthor={Xuda Ye},
  pdfkeywords={\PaperKeywords}
}

\usepackage{bookmark}
\usepackage[figure,table]{hypcap}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[chapter]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theorembodyfont{\normalfont}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}
\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill\enskip\mbox{$\square$}\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}

\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\cR}{\mathcal{R}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PSL}{\operatorname{PSL}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}

\newcommand{\PGL}{\operatorname{PGL}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\PSp}{\operatorname{PSp}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\R}{\mathbb{R}}

\renewcommand{\Authfont}{\large}

\makeatletter

\newlength{\OutlineIndent}
\newcommand{\NextContentsPage}{%
  \ifoutline\else
    \newpage
    \noindent{\color{Ink}\Huge\bfseries\contentsname\par}
    \vspace{7pt}\hrule\vspace{4pt}
  \fi}
\renewcommand{\l@part}[2]{%
  \par\ifoutline\addvspace{5pt}\else\addvspace{10pt}\fi\noindent
  {\color{Ink}\large\bfseries\@tempdima=\OutlineIndent #1\hfill #2\par}\nobreak\ifoutline\vskip 1pt\else\vskip 2pt\fi}
\renewcommand{\l@chapter}[2]{%
  \begingroup
    \parindent=0pt\leftskip=2em\@tempdima=\dimexpr\OutlineIndent-2em\relax
    \normalsize\baselineskip=13.5pt\relax #1\ifoutline\else\hfill #2\fi\par
  \endgroup}
\renewcommand{\tableofcontents}{%
  \noindent{\color{Ink}\Huge\bfseries\contentsname\par}
  \vspace{7pt}\hrule\vspace{4pt}
  \@starttoc{toc}}
\makeatother
\ifoutline\else
\RequirePackage{needspace}
\RequirePackage{placeins}
\RequirePackage{multicol}
\RequirePackage{longtable}
\RequirePackage{tcolorbox}
\tcbuselibrary{skins,breakable}
\tcolorboxenvironment{definition}{
  enhanced,breakable,lines before break=16,
  frame hidden,boxrule=0pt,sharp corners,colback=Accent!7,
  borderline west={1.2pt}{0pt}{Accent!68},
  boxsep=0pt,left=10pt,right=10pt,top=7pt,bottom=7pt,
  before skip=9pt,after skip=9pt,parbox=false
}
\hypersetup{linkcolor=Accent,urlcolor=Accent,citecolor=Accent}
\hypersetup{pdfsubject={A deterministic bit bound for graph isomorphism and both automorphism groups}}
\renewcommand{\sectionmark}[1]{}
\makeatletter
\renewcommand{\chaptermark}[1]{\markboth{\@chapapp~\thechapter\quad #1}{}}
\renewcommand{\part}[1]{%
  \clearpage\refstepcounter{part}%
  \addcontentsline{toc}{part}{\protect\numberline{Part \thepart}#1}%
  \pagestyle{fancy}}
\renewcommand{\l@chapter}[2]{%
  \par\addvspace{14pt}\noindent
  {\large\bfseries\color{Ink}\@tempdima=2.6em #1\hfill #2\par}%
  \nobreak\vskip 5pt}
\renewcommand{\l@section}[2]{%
  \@dottedtocline{1}{3.1em}{3.1em}{#1}{#2}\nobreak\vskip 4pt}
\renewcommand{\@makechapterhead}[1]{%
  \begingroup
  \parindent\z@\raggedright
  {\large\scshape\color{Accent}\@chapapp\space\thechapter}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{10pt}%
  {\color{Ink}\LARGE\bfseries #1\strut\par}%
  \vspace{8pt}\hrule\vspace{18pt}%
  \endgroup}
\renewcommand{\@makeschapterhead}[1]{%
  \noindent{\color{Ink}\Huge\bfseries #1}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{7pt}\hrule\vspace{13pt}}
\newcommand{\StatementLabel}[1]{%
  \let\label\OriginalStatementLabel
  \if@inlabel\leavevmode\fi
  \label{#1}\ignorespaces}
\AddToHook{cmd/@thm/before}{%
  \let\OriginalStatementLabel\label
  \let\label\StatementLabel}
\renewcommand{\section}{\Needspace{6\baselineskip}\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}}}
\renewcommand{\@makecaption}[2]{%
  \vskip\abovecaptionskip
  \begingroup
    \small
    \setbox\@tempboxa\hbox{\textbf{\color{Ink}#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textbf{\color{Ink}#1.}\enspace #2\par
    \else
      \global\@minipagefalse
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\makeatother
\tikzset{
  gi edge/.style={draw=Ink,line width=.72pt,line cap=round},
  gi point/.style={circle,minimum size=5.5pt,inner sep=0pt,draw=Ink,fill=white,line width=.75pt},
  gi root/.style={diamond,inner sep=0pt,minimum size=9pt,draw=Ink,fill=Accent},
  gi arrow/.style={-{Stealth[length=4pt,width=4pt]},draw=Accent,line width=.7pt},
  gi label/.style={font=\small,text=Ink}
}
\fi

\ifoutline
\hypersetup{linkcolor=Ink,urlcolor=Accent,pdfsubject={Manuscript outline}}

\newcommand{\OutlineHeading}[2]{%
  \noindent{\color{Accent}\large\scshape #1}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{8pt}
  \noindent{\color{Ink}\huge\bfseries #2\strut\par}
  \vspace{9pt}\hrule\vspace{3pt}}
\renewcommand{\part}[1]{%
  \clearpage
  \refstepcounter{part}%
  \ifnum\value{part}=7\relax
    \addtocontents{toc}{\protect\clearpage}%
  \fi
  \addcontentsline{toc}{part}{\protect\numberline{Part \thepart}#1}%
  \OutlineHeading{Part \thepart}{#1}}

\renewcommand{\chapter}[1]{%
  \par\addvspace{17pt}
  \refstepcounter{chapter}%
  \addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%
  \noindent{\Large\bfseries\color{Ink}%
    \makebox[.45in][l]{\thechapter}#1\par}
  \nobreak\vskip 6pt}
\renewcommand{\section}[1]{%
  \refstepcounter{section}%
  \addcontentsline{toc}{section}{\protect\numberline{\thesection}#1}%
  \noindent\hspace*{.45in}%
  {\large\makebox[3.2em][l]{\color{Accent}\thesection}#1\strut\par}}
\newcommand{\OutlineEndMatter}[1]{%
  \par\addvspace{11pt}
  \phantomsection
  \addcontentsline{toc}{chapter}{#1}%
  \noindent{\large\bfseries\color{Ink}#1\par}}
\fi

\title{A Faster Deterministic Algorithm\\for Graph Isomorphism}
\author[1]{Xuda Ye\thanks{\href{mailto:ye481@purdue.edu}{\texttt{ye481@purdue.edu}}}}
\affil[1]{Department of Mathematics, Purdue University, West Lafayette, IN 47907, USA}
\date{\today}

\begin{document}
\ifoutline\else
  \ifnum\LastChapter<62\relax
\makeatletter
\newcommand{\OmittedTarget}[3]{%
  \ifnum\LastChapter<#1\relax\@namedef{omitted@#2}{#3}\fi}
\OmittedTarget{3}{lem:basics-classical-minimum}{3.4}
\OmittedTarget{7}{part:alternating}{II}
\OmittedTarget{8}{ch:tests}{8}
\OmittedTarget{9}{ch:neighbors}{9}
\OmittedTarget{11}{ch:operation}{11}
\OmittedTarget{11}{thm:alternating-sites-sites}{11.14}
\OmittedTarget{12}{ch:dense}{12}
\OmittedTarget{13}{ch:outer}{13}
\OmittedTarget{14}{part:comparison}{III}
\OmittedTarget{18}{ch:orbits}{18}
\OmittedTarget{19}{ch:density}{19}
\OmittedTarget{19}{def:matrix-density-spectra}{19.7}
\OmittedTarget{20}{ch:phases}{20}
\OmittedTarget{20}{thm:matrix-matrix-strings}{20.23}
\OmittedTarget{21}{ch:core}{21}
\OmittedTarget{22}{ch:series}{22}
\OmittedTarget{29}{ch:tree}{29}
\OmittedTarget{30}{ch:kernel}{30}
\OmittedTarget{31}{part:coefficients}{VI}
\OmittedTarget{35}{ch:medium}{35}
\OmittedTarget{36}{part:chart}{VII}
\OmittedTarget{41}{ch:chains}{41}
\OmittedTarget{42}{ch:moments}{42}
\OmittedTarget{44}{ch:arrays}{44}
\OmittedTarget{46}{ch:probes}{46}
\OmittedTarget{47}{ch:coinvariants}{47}
\OmittedTarget{48}{ch:placements}{48}
\OmittedTarget{48}{part:locality}{IX}
\OmittedTarget{49}{ch:normalizers}{49}
\OmittedTarget{52}{ch:activation}{52}
\OmittedTarget{53}{ch:exposure}{53}
\OmittedTarget{54}{ch:groups}{54}
\OmittedTarget{54}{part:return}{X}
\OmittedTarget{57}{ch:earlier}{57}
\OmittedTarget{58}{ch:schedule}{58}
\OmittedTarget{58}{part:paths}{XI}
\OmittedTarget{59}{ch:differences}{59}
\OmittedTarget{60}{ch:radii}{60}
\OmittedTarget{61}{ch:recovery}{61}
\OmittedTarget{62}{ch:algorithm}{62}
\OmittedTarget{62}{sec:assembly-theorem}{62.5}
\OmittedTarget{63}{app:ranks}{A}
\OmittedTarget{64}{app:external}{B}
\NewCommandCopy{\InternalReference}{\ref}
\RenewDocumentCommand{\ref}{s m}{%
  \ifcsname omitted@#2\endcsname
    \csname omitted@#2\endcsname
  \else
    \IfBooleanTF{#1}{\InternalReference*{#2}}{\InternalReference{#2}}%
  \fi}
\makeatother
\fi
\fi
\hypersetup{pageanchor=false}
\maketitle
\pagenumbering{roman}
\hypersetup{pageanchor=true}
\ifoutline\else
  \pagestyle{fancy}
  \begingroup
    \linespread{1.065}\selectfont
\chapter*{Preface}
\addcontentsline{toc}{part}{Preface}
\markboth{Preface}{}

Choose three bits, not all zero. There are seven choices. Write them down twice, once down the side of a square and once across the top. Put a dot in a cell if the two strings have a common $1$ in an even number of places. Permute rows and columns separately. How many pairs of permutations preserve the dots?

\begin{center}
\begin{tikzpicture}[x=.76cm,y=.53cm]
  \foreach \i/\lab in {1/100,2/010,3/001,4/110,5/101,6/011,7/111}{
    \node[font=\small] at (0.0,-\i) {$\lab$};
    \node[font=\small] at ({1+\i},.02) {$\lab$};}
  \draw[Ink!38,thin] (1,-.5)--(8.5,-.5) (1,-.5)--(1,-7.5);
  \foreach \i/\j in {1/2,1/3,1/6,2/1,2/3,2/5,3/1,3/2,3/4,4/3,4/4,4/7,5/2,5/5,5/7,6/1,6/6,6/7,7/4,7/5,7/6}
    \fill[Accent] ({1+\j},-\i) circle[radius=1.9pt];
  \begin{scope}[xshift=9.3cm,yshift=-2.12cm,x=1cm,y=1cm]
    \coordinate (a) at (90:1.65);
    \coordinate (b) at (210:1.65);
    \coordinate (c) at (330:1.65);
    \coordinate (ab) at ($(a)!.5!(b)$);
    \coordinate (ac) at ($(a)!.5!(c)$);
    \coordinate (bc) at ($(b)!.5!(c)$);
    \coordinate (o) at (0,0);
    \draw[gi edge] (a)--(b)--(c)--cycle (a)--(bc) (b)--(ac) (c)--(ab);
    \draw[Accent,line width=.9pt] (o) circle[radius=.825cm];
    \foreach \pt/\pos/\lab in {a/above/100,b/below left/010,c/below right/001,ab/left/110,ac/right/101,bc/below/011}{
      \node[gi point,label={[font=\small]\pos:$\lab$}] at (\pt) {};}
    \node[gi point] at (o) {};
    \node[font=\scriptsize,anchor=west,inner sep=.5pt] at (.275,0) {$111$};
  \end{scope}
\end{tikzpicture}
\space%
\end{center}

The picture on the right uses each row label once. Read the three labels along a side of the triangle, along a median or around the circle. Each triple gives the dots in one column. For example, the circle consists of the labels of weight two, exactly the neighbors of $111$ in the table. Treating the rows and columns as two sorts of vertices and the dots as edges gives a graph with fourteen vertices.

To move the rows we can start by sending $100$ anywhere. There are six choices left for $010$. Once we have made these two choices, the image of $110$ is forced. The two chosen rows have a unique common column, and exactly one other row meets that column. This leaves four choices for $001$. Every later choice is forced by triples of the same kind. The columns are determined by their neighborhoods.

All $7\cdot6\cdot4=168$ choices work. Add the bits modulo two. The three rows meeting any one column sum to zero, and two distinct rows determine such a triple by addition. The three images we chose form a basis. The linear map between the two bases permutes the triples and gives the required pair of permutations.

We can play the same game with $d$ bits. Use nonzero vectors for rows, nonzero linear forms for columns and a dot for zero evaluation. Each invertible linear change of the rows acts on the columns by the inverse transpose. If $m=2^d-1$, the number of pairs obtained this way is
\begin{equation*}
             \prod_{j=0}^{d-1}(2^d-2^j).
\end{equation*}
For $d\Ge2$ this lies between $2^{d(d-1)}$ and $2^{d^2}$. Even if we were handed the coordinates of the vertices, trying the possible images of a basis one at a time would take $m^{\Theta(\log m)}$ trials.

We do not have to list these permutations to describe them. Row additions and interchanges suffice by elimination. Now put a second color on some dots and ask which changes of coordinates carry one coloring to another. The generators still describe the choices before the comparison. Most of them may fail the color test. We have to find generators for the remaining group and, for two different colorings, decide whether there is a match at all.

A similar difficulty arises even if we start with two ordinary graphs and no field coordinates. When we compare parts of the graphs, a successful match of the parts may have many extensions to the vertices they contain. Two extensions can prescribe different maps on data which the parts share. If we record only that each comparison succeeded, we can miss the discrepancy and accept incompatible maps.

Our starting point is the method of Hajiaghayi and JafariRaviz \citep{HJSub26}. Their algorithm retains the action on the shared data and extracts equations for the possible changes of a map. To see why the size of an equation matters, consider testing a proposed change in the table of dots. It is easy to confine one dot to a small number of coordinates by a change of basis. An equation can involve many dots. We need one choice of coordinates for all the terms of that equation at once. We can also replace the equation by a sum of others, each with its own choice of coordinates.

Much of the work below goes into estimating how many coordinates are needed after such replacements. We will keep track of what the earlier choices on the way to a single comparison have already determined. A coordinate introduced to describe an earlier choice may still be in use when a later comparison is made. The cost depends on whether it is still free to move there.

Chapter~\ref{ch:intro} begins with two graphs for which the obstruction to a common choice is a sum of three bits. The same chapter gives the running time and describes where the fourth root enters the proof. The reader interested first in the group theory can start with the two kinds of coordinates in Part~\ref{part:chart}. Appendix~\ref{app:ranks} works out their contributions to the rank in an affine group. The three indexes at the end give the notation, the inputs and outputs of the algorithms, and the main constructions.

    \clearpage
  \endgroup
  \pagestyle{plain}
  \setcounter{tocdepth}{1}
\fi
\begingroup
  \hypersetup{linkcolor=black}
  \pdfbookmark[-1]{Contents}{contents}
  \tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}
\ifoutline\else\linespread{1.065}\selectfont\fi

\ifnum\LastChapter>0
  \part{The graph problem and permutation groups}\label{part:problem}
\chapter{The isomorphism problem}\label{ch:intro}
\ifoutline\else
Suppose that we know how the parts of one graph should be paired with the parts of another. How can we tell whether this pairing comes from an isomorphism? Even if there are only two vertices in each part, the answer can depend on the choices around an arbitrarily long cycle.
\fi

\section{Three pairs of vertices}\label{sec:pairs}
\ifoutline\else
In each drawing of Figure~\ref{fig:pairs}, put the two vertices of each column in one part. Between any two parts we have a perfect matching. If we compare any two columns of the first graph with the corresponding columns of the second, two maps carry one matching onto the other. Can we make all three comparisons agree?

\begin{figure}[htbp]
  \centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \foreach \s/\h in {0/0,6.5/1}{
    \begin{scope}[xshift=\s cm]
      \foreach \i/\u in {0/A,1/B,2/C}{
        \node[font=\small] at (1.8*\i,1.67) {$\u$};
        \foreach \t in {0,1}{
          \coordinate (\u\t) at (1.8*\i,.63-1.26*\t);}}
      \draw[gi edge] (A0)--(B0)--(C0) (A1)--(B1)--(C1);
      \ifnum\h=0
        \draw[Accent,line width=1pt] (A0) to[bend left=39] (C0)
                                     (A1) to[bend right=39] (C1);
      \else
        \draw[Accent,line width=1pt] (A0) to[bend right=6] (C1)
                                     (A1) to[bend left=6] (C0);
      \fi
      \foreach \u in {A,B,C}{
        \foreach \t in {0,1}{
          \node[gi point] at (\u\t) {};
        }}
      \foreach \t in {0,1}{
        \node[font=\small,anchor=east] at (-.13,.63-1.26*\t) {$\t$};}
      \node[font=\small] at (1.8,-1.73) {\ifnum\h=0 $G$\else $H$\fi};
    \end{scope}}
\end{tikzpicture}
\space%
  \caption{Two matchings through the middle column and a third matching between the outer columns. The row labels belong to $\F_2$.}
  \label{fig:pairs}
\end{figure}

Let $a,b,c\in\F_2$ say whether we exchange the vertices of $A,B,C$, respectively, when going from the first drawing to the second. In the first drawing all three matchings join equal labels. In the second drawing the last matching joins unequal labels. Thus the three tests are
\begin{equation}\label{eq:pairs}
           a+b=0,\qquad b+c=0,\qquad c+a=1.
\end{equation}
Any two of them have a solution. Adding all three gives $0=1$. In fact the two graphs are different even if we erase the columns. The first is the union of two triangles and the second is a cycle of length six.

The separate comparisons of the two graphs with themselves still have answers. In both cases the right sides in \eqref{eq:pairs} become zero, so the subgroup preserving the columns individually has order two. After erasing the columns, we can permute the vertices of either triangle arbitrarily and exchange the triangles. The resulting group has order $2(3!)^2=72$. On the cycle we can specify the image of one vertex and then either neighbor as the image of its successor. The rest of the map is forced, giving $12$ automorphisms. A failed comparison between the drawings tells us little about either group.

For $s\Ge3$ columns in a ring with a matching between each consecutive pair, write $e_i$ for the difference between the two matchings at the $i$th step. Thus $e_i$ is zero for identical matchings and one otherwise. With the columns prescribed, the test is
\begin{equation*}
       a_i+a_{i+1}=e_i\quad(1\Le i\Le s),\qquad a_{s+1}=a_1.
\end{equation*}
Starting with either choice of $a_1$ determines the other entries. We return to that choice exactly when $\sum_i e_i=0$. Here a single equation on all the data decides whether the local maps can be joined. No proper subset of the steps can detect the obstruction.

In a general comparison, eliminating a family of private choices also leaves conditions on the maps still to be made. We shall have to count how many directions in a vector space suffice to describe the conditions. Even in the ring example the number of entries in one condition is unbounded.
\fi

\section{The running time}\label{sec:result}
\ifoutline\else
A graph $G$ is finite, simple and undirected. We use its vertex set $V(G)$ and its edge set $E(G)$, a set of unordered pairs of distinct vertices. An isomorphism $a$ from $G$ to $H$ is a bijection of the vertex sets such that, for all distinct $u,v\in V(G)$,
\begin{equation}\label{eq:adjacency}
       \{u,v\}\in E(G)\quad\Longleftrightarrow\quad
                     \{au,av\}\in E(H).
\end{equation}
Write $\Aut(G)$ for the group of isomorphisms of $G$ to itself. We compose maps from right to left.

Use $n=\max\{|V(G)|,|V(H)|\}$. All logarithms have base two. We count bit operations on explicit input and output, using the two adjacency matrices with their orders and lists of images for permutations. Replacing the matrices by neighbor lists changes the cost by at most a polynomial in $n+2$. We assume no restriction on connectedness or degree.

\begin{maintheorem}\label{thm:main}
There is a deterministic algorithm that decides isomorphism of two graphs $G,H$ and gives generators of both $\Aut(G)$ and $\Aut(H)$ on every input. When the graphs are isomorphic it also gives an isomorphism from $G$ to $H$. With $K=\lceil\log(2n+2)\rceil$, its worst-case bit cost satisfies
\begin{equation}\label{eq:main}
             T(n)\Le 2^{C K^2/(\log(2+K))^{1/4}},
\end{equation}
for an absolute constant $C$. In particular, as $n$ tends to infinity,
\begin{equation*}
             T(n)=n^{O\bigl(\log n/(\log\log n)^{1/4}\bigr)}.
\end{equation*}
\end{maintheorem}

If $a$ is one isomorphism, the set of all isomorphisms from $G$ to $H$ is
\begin{equation*}
              a\Aut(G)=\Aut(H)a .
\end{equation*}
Indeed $a^{-1}b$ preserves $G$ for each isomorphism $b$, and $ba^{-1}$ preserves $H$. Conversely composition on either side with a symmetry of that side gives an isomorphism. We shall ask for such a description in intermediate problems as well. Empty graphs, graphs of different orders and the cost of recovering the two groups are included in \eqref{eq:main}.

The divisor in the exponent of $n$ tends to infinity. Hence for every fixed $c>0$ the bound is eventually smaller than $n^{c\log n}$. It is still larger than any fixed power of $n$. The algorithm makes a single choice of scale from the input order. It never takes a sequence of progressively faster algorithms indexed by $c$.
\fi

\section{Comparison with earlier bounds}\label{sec:prior}
\ifoutline\else
By \eqref{eq:adjacency}, a color on the ordered pairs of vertices can record equality and adjacency. Finding all permutations that carry one such coloring to another is a string comparison, in the action induced on the pairs. More generally we can prescribe a permutation group by generators and require the match to belong to an allowed coset. This makes it possible to use a comparison of one part of the data to restrict the group available on the rest. Luks \citep{Luks82} used this principle for graphs of bounded degree. For general graphs, Babai \citep{Babai16,BabaiMS} proved a quasipolynomial bound by analyzing the large alternating actions in comparisons of strings.

There are two results of Hajiaghayi and JafariRaviz relevant here. Their earlier paper \citep[version~2, Proposition~7.2]{HJ26} gives an algorithm for strings on $m$ positions in time $2^{O(\log^2(m+2))}$ times a polynomial in the description length. Applied on pairs, this gives $n^{O(\log n)}$. Their subsequent preprint \citep[Theorem~1.1]{HJSub26} gives the graph bound
\begin{equation}\label{eq:hj}
                n^{O\bigl(\log n/(\log\log n)^{1/6}\bigr)}.
\end{equation}
We use the method of that preprint, including its reduction at large alternating sections, the equations for a shared map and the two comparisons on flags over a finite field. We give the arguments needed for these steps here. The bound \eqref{eq:hj} is the point of comparison.

Independently, Chen and Li \citep[Theorem~1.1]{CL26} obtained a $2^{o(\log^2 n)}$ bound by common extensions of local bijections. As \citet[p.~1, footnote~1]{HJSub26} observe, several terms in the analysis of Chen and Li involve the iterated logarithm. Write $\log^* t$ for the least number of binary logarithms needed to reduce $t$ to at most one. For $L=\lceil\log(n^2+2)\rceil$, the parameter $g$ in \citet[equation~(6.3)]{CL26} is $\max\{2,\log^* L\}$. Their estimate for large labels in Section~9.5 includes a term $O(L^2/g)=O((\log n)^2/\log^* n)$ in the logarithm of the direct cost. For the total cost, \citet[Theorem~9.1 and Section~10]{CL26} fix a trial table for each target coefficient of $L^2$ before letting $L$ tend to infinity. The overall rate remains implicit.

The matrix theorem of \citet[Theorem~5.1]{CL26} fixes a finite set of characteristics. In Part~\ref{part:comparison} we adapt their argument in Appendix~E to let the characteristic vary with the input. In particular we track the dependence on the prime in an estimate for sums over a prime field.

We use several results of Ye, Chu and Lin \citep{YeChuLin} on group algorithms, modules and comparisons with many specified representations. For the comparison of tuples of a fixed length under an alternating group, we shall use their Proposition~4.15 with exponent two. It gives full transport of binary strings by the earlier algorithm of Hajiaghayi and JafariRaviz. A common binary encoding of the two tuple colorings suffices. For the comparison of linear actions we shall need the individual costs of constructing tables in \citet[Chapters~19--22]{YeChuLin}. Applying just the final graph bound of that paper to a graph of maximum degree $n-1$ would give the exponent $O(\log n)$ again. For a related use of transport on a fixed set of original points, see \citet[Section~3]{YeChuZhang}.

We use the results of \citet{YeChuLin} and the classical theorems listed in Appendix~\ref{app:external} with their stated hypotheses. In particular our reconstruction of the argument leading to \eqref{eq:hj} retains the earlier string result as an input.
\fi

\section{Equations for the same map}\label{sec:intro-equations}
\ifoutline\else
Suppose a permutation of some common data has already been chosen. We have to decide whether each of a number of comparisons admits an extension with this permutation. Even in the case of vector spaces, the extension can involve constraints which are visible only after we allow for the private parts of the maps.

For a linear example over a field $E$, write $u$ for the common vector and $v_i$ for the vector used only in comparison $i$. The equations take the form
\begin{equation}\label{eq:intro-rows}
                A_i u+B_i v_i=c_i .
\end{equation}
A vector $u$ works exactly when, for each $i$ and every row $d$ with $dB_i=0$,
\begin{equation*}
                        dA_i u=dc_i .
\end{equation*}
Indeed these equalities say that $c_i-A_i u$ belongs to the image of $B_i$. Once they hold, the choices of the $v_i$ can be made separately. If two equations share one private coordinate, they must be grouped before making this test. Treating its two occurrences as separate unknowns can lose a condition on $u$.

A group comparison can give rise to \eqref{eq:intro-rows} when two lifts of the same map differ by an element of a normal subgroup acting by translations. One fixes a lift and uses the displacement from it. As we change the underlying permutation, the equations, their right sides and their indices can all change. Our aim is to impose them without enumerating the possible images of a basis. This is where the linear action seen in the preface enters.

Consider, for example, a finite list of equations whose coordinates are indexed by vectors in $V=\F_q^h$. The row which is one on every vector of a subspace $U$ and zero elsewhere is fixed by every linear transformation fixing $U$ pointwise. Describing a basis of $U$ takes $(\dim U)h$ field entries, even though the row has $q^{\dim U}$ nonzero entries. If a family of equations is generated by rows of this form with small $\dim U$, each generator can be handled on a small subspace. One does not have to keep one subspace containing the supports of all the generators.

In the actual problem, we need vectors and linear forms together. We also have a group mapping onto the special linear group with kernel of order a power of the characteristic. We ask for one subgroup fixing the occupied positions and the values of a row simultaneously, with image containing the special linear action on the complementary space. A statement that each position separately has a large stabilizer would not provide this subgroup. The proof passes through a local extension problem. Can we prescribe the values of a map on a whole family of positions if we can do so on every sufficiently small subspace? By duality, an affirmative answer says that the equations are generated by the equations on these subspaces.

An earlier choice may have made the subgroup smaller and may have fixed a substantial part of the coordinates. For this reason the extension problem must allow earlier prescribed values. It must also allow several copies of the same comparison with conditions between the values of the copies at the same position. Otherwise the induction would lose the condition illustrated by a shared coordinate in \eqref{eq:intro-rows}.

One part of the extension argument uses moments of placements of paired vectors and forms. For matrices $A,B$ of a placement the pairing condition is $BA=I$. In Chapter~\ref{ch:moments} we first use partial permutation matrices with $B=A^{\mathsf T}$. Then the error $Z=I-BA$ is diagonal and its entries indicate the omitted inputs. We take advantage of this form of the error. Add rows $S$ of full column rank to $A$ and columns $ZR_S$ to $B$, where $R_SS=I$. The new matrices satisfy
\begin{equation*}
              \begin{pmatrix}B&ZR_S\end{pmatrix}
              \begin{pmatrix}A\\S\end{pmatrix}=BA+Z=I.
\end{equation*}
Thus we have a placement in a larger space. We choose signed sums, first over the partial permutations and then over $S$, which preserve all required moments on the original axes and cancel the contribution from the added coordinates. This gives a direct proof of the step for which \citet[Appendix~U.3]{HJSub26} use the ideal of Gram entries.
\fi

\section{Relative rank and simultaneous correction}\label{sec:intro-rank}
\ifoutline\else
There are two costs in describing a restriction of a map in the group over the special linear action. We may have prescribed vectors and forms on the scalar side. We may also have restricted the kernel of the map to the scalar group. Write $P$ for the kernel of the projection onto $\SL(V)$. We consider perfect subgroups $D$ projecting onto the pointwise stabilizer of the prescribed vector and form spaces. The rank of $D$ counts the total dimension of these two spaces together with the number of moving simple factors in successive elementary abelian sections from $P$ down to $P\cap D$. This interval makes sense even if $P\cap D$ is not normal in $P$. Here we use the special linear group on the remaining coordinates, acting by lifts in $D$. We count each copy of its natural module or the dual as one factor. We restrict attention to subgroups for which each section under this action is a direct sum of a trivial module and copies of the natural module and its dual.

Here is the smallest example of a change from one cost to the other. Let $V$ be a vector space of dimension at least four, and act on $V$ by
\begin{equation*}
                         y\longmapsto gy+t,\qquad g\in\SL(V).
\end{equation*}
The stabilizer of a point $a$ requires $t=(1-g)a$ and still projects onto $\SL(V)$. The translation group has lost one natural module. To fix a second point $b\ne a$ we must also fix $b-a$ by $g$. We still have only the one loss in the translation group. The two point conditions together have cost two, of which one is now visible in the linear action. Charging both original translation costs and the new vector would overcount.

For the perfect subgroups in Chapter~\ref{ch:chains}, smaller groups have larger ranks. Suppose $D_i\Le B$ are several such subgroups. In the allowed range we prove the existence of a greatest common lower subgroup $Z$ among the groups under consideration, with
\begin{equation}\label{eq:intro-meet}
             r(Z)-r(B)\Le\sum_i\bigl(r(D_i)-r(B)\bigr).
\end{equation}
It suffices that the right side fit in the rank allowance left at $B$, or that a common lower subgroup already exist. At a step involving $m$ moving factors, suppose the kernel realizes $z$ of them as translations of the new values. These $z$ factors can be lost from the kernel. At most $m-z$ remain to require new vectors or forms. The proof makes this subtraction before passing to the next elementary section. Thus \eqref{eq:intro-meet} has coefficient one even when applied repeatedly inside an interval.

Fixing a single map can entail correcting a whole table of maps. A change required at a subgroup must agree with changes made at its overgroups. Appendix~P of \citet{HJSub26} treats simultaneous congruences among immediate overgroups. The cost of that solution depends on how many of them meet at one subgroup, and on the height of the interval they generate.

For the tables here there are two chains to consider. One follows the addresses of the earlier comparisons. An address records the sequence of points reached along a path. Different types and lists of choices can distinguish several blocks at the same address. The other follows the components of a tuple back to its root. We retain enough steps to immediate overgroups to reach every prescribed entry. When two such steps start at the same subgroup, we also retain the two steps from their endpoints to their join. At each subgroup, all the steps kept there lie in a short interval even if the original table has large rank. The proof has to do more than reach the entries separately. A test may read several maps on the way to an address, and one tuple must still supply all of them. We apply \eqref{eq:intro-meet} to give the test a common place where its tuple can be read. Moving from the table at one address to the table at the next, we retain the old values on their overlap. The rank estimate and the correction on two chains are statements about the groups and tables alone.
\fi

\section{Where the fourth root enters}\label{sec:fourth-root}
\ifoutline\else
Write the desired bit cost as $2^{O(K^2/x)}$. To use a large $x$, we need bounds on the lengths of lists which the algorithm constructs at earlier comparisons and uses again later. We describe the estimates for their logarithms, leaving the choices of absolute constants to Chapter~\ref{ch:algorithm}.

Consider one comparison over a field of size $q$, and put $z=\log(2q)$. In the range of this calculation $z=O(x)$. For a local test we use a subspace of vectors and a subspace of forms which pair perfectly. Their common dimension is the \emph{paired rank}. Thus one vector and a form taking value one on it give paired rank one, though they contribute two to the subgroup rank. The radius bounds the paired rank through which we need to test feasibility. The rank and the number of moving factors for one new record, conditional on its address, are bounded by a constant times $w=O(\sqrt{x/z})$. An address may have $O(\sqrt x)$ successive extensions of this kind and have rank $M=O(x/\sqrt z)$. The difference between these two estimates affects both the size and the number of the steps in the calculation.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Quantity & Argument & Uniform bound\\
\midrule
Logarithm of one locality multiplier & Chapters~\ref{ch:exposure}, \ref{ch:radii} & $O(x^{3/2})$\\
Map quotients at one grade & Chapters~\ref{ch:chains}, \ref{ch:differences} & $O(x^{3/2})$\\
Grades per block & Chapter~\ref{ch:schedule} & $O(\sqrt x)$\\
Logarithm of the multiplier per block & Chapter~\ref{ch:radii} & $O(x^{7/2})$\\
Sum of the charged depths & Chapters~\ref{ch:tree}, \ref{ch:recovery} & $O(\sqrt x)$\\
Logarithm of the list allowance & Chapters~\ref{ch:earlier}, \ref{ch:algorithm} & $O(x^4)$\\
\bottomrule
\end{tabular*}
\caption{Bounds used for the lists in a field comparison. The depth sum is along one chain of dependencies on earlier lists.}
\label{tab:fourth-root}
\end{table}

In \citet[Appendices~Q and~S]{HJSub26} the logarithmic allowance for one step and the number of steps in a full comparison are each $O(x^3/\sqrt z)$. The first estimate uses the rank of an entire record with its address. We fix a block, including its address and all the labels distinguishing it from other blocks at this address. For the new occurrences in that block we can use $w$ in the estimate for one step. In particular, the cubic term in the logarithm is now $O(w^3z)$. To justify this change one has to preserve the current group and all earlier tests on its restrictions. The whole table of subgroups still has rank of order at most $M$.

Within each block we give a map a grade equal to its additional rank in its component plus the depth of that component. This gives $O(\sqrt x)$ grades per block. With all immediate overgroups present, the number of successive abelian quotients needed for the maps at one grade would be bounded by $O(x^2)$. The short intervals just described replace the term quadratic in the full rank, of size $O(M^2z)$, by a term of size $O(Mwz)$. Including the cost of the component tree gives the second row of Table~\ref{tab:fourth-root}.

Two features of the induction come from \citet[Appendices~Q, W and~X]{HJSub26}. Within one sequence of quotients a step either completes a prescription or lowers the moving count. If $t$ quotients and $u$ moving factors remain, there are at most $t+u$ such steps along a dependency path. Also an earlier list has to be charged only through the part of a comparison which first determines the whole required map. We use the first observation on the same set of positions throughout a sequence. For the second we locate the actual entry of the list in the tree of blocks.

To see the effect of the location, suppose that on entering a child at depth $d$ we must prescribe in full an earlier list of length $L$ that can still move. After allowing for all other costs, let $b$ be the radius already found for the child. The parent has to allow for a sum involving $b$ and $L$. If each block multiplies the radius by at most $Q$, the length term contributes at most $(2+x)^{C_0}LQ^d$ at the root, for a fixed $C_0$. The polynomial allows for the coordinates needed to specify the list. Since $d\Ge1$, we can include it by increasing $Q$ by a polynomial factor. The part from the bottom of the tree can pass through many more blocks. Keeping these contributions separate gives the two distinct terms in the bound of Chapter~\ref{ch:radii}.

The comparison that produced such a list has larger shared height, by some $\Delta\Ge1$. We prove that $d=O(1+\Delta)$. Along a chain of earlier lists the increases in height sum to $O(\sqrt x)$, so the depths charged to these lists also sum to $O(\sqrt x)$. Since $\log Q=O(x^{7/2})$, their total contribution to the logarithm is $O(x^4)$. The terminal contribution satisfies the same bound. Earlier affine directions can occur at the same height. They enter through the maximum of their widths, as we show in Chapter~\ref{ch:earlier}.

The lists enter the logarithm of the work through a fixed polynomial in their length bound, $x$ and $\log(2+K)$, multiplying $O(K\log(2+K))$. To see how this term fits, choose a sufficiently large absolute $C_*$ and take
\begin{equation*}
           x=\max\{2^j:j\in\Z,\ j\Ge1,\ C_*2^{4j}\Le\lfloor\log K\rfloor\},
\end{equation*}
for all sufficiently large $n$. The lengths are at most $2^{O(x^4)}$ with constants fixed before $C_*$. Hence we can make the polynomial at most $K^{1/10}$, and the term in question is $o(K^2/x)$. The other costs, including the reductions at large alternating sections, fit the same scale $O(K^2/x)$. This gives the fourth root in \eqref{eq:main}.

Parts~\ref{part:problem} and~\ref{part:alternating} reduce the graph question to an action with bounded alternating sections. Parts~\ref{part:comparison}--\ref{part:coefficients} isolate the equations arising on a shared permutation and give the algorithms used between field comparisons. Parts~\ref{part:chart}--\ref{part:locality} develop the group and module arguments for extending local choices. Parts~\ref{part:return} and~\ref{part:paths} apply them to the original comparisons and complete the proof of Theorem~\ref{thm:main} in Section~\ref{sec:assembly-theorem}.
\fi
\space%
\fi

\ifnum\LastChapter>1
\chapter{Actions, lifts and the size of a comparison}\label{ch:actions}
\ifoutline\else
Suppose we have matched the vertices in one part of a graph. Which permutations of these vertices will still be possible after the remaining parts have been compared? A single match can tell us too little. In the ring of Chapter~\ref{ch:intro} one choice for the first column may determine all the others, even when each of them, taken separately, admits either choice.

Here we describe the answer we keep at each comparison. It includes generators for the choices remaining on the original sets. We also give the group algorithms used to pass from one action to another and an estimate for the cost of searching for the image of a label. Most of the calculations in this chapter are polynomial in the size of an explicit description. The last two sections illustrate why we need to specify which sets that description includes.
\fi

\section{Allowed maps and their restrictions}\label{sec:basics-model}
\ifoutline\else

All groups are finite. As in Chapter~\ref{ch:intro}, maps act on the left, so $ba$ applies $a$ first. For an action written on the right as $i^g$ we take $g i=i^{g^{-1}}$. A solution written as $Hz$ in the right action then reads $z^{-1}H$ in the left action. We use this convention when drawing on \citet{YeChuLin}. We follow \citet[Section~3]{HJSub26} in combining answers and retaining the original action. The minimal supplement, the kernel of an action by automorphisms and the search on occupied labels below follow their Appendix~A.

\begin{definition}\label{def:basics-model-cover}
A permutation group $U$ on a finite set is given by generators. We represent a \emph{section} by $U/N$, where $N\triangleleft U$ is also given by generators. We allow equality in $N\triangleleft U$. We call $U$ the \emph{cover} and $N$ the \emph{denominator}. A subgroup of the section is given by its full preimage in $U$.

An action or homomorphism is specified by images of the generators. We assume that these images induce the indicated map, in particular that a homomorphism on a section kills the denominator. The \emph{image} of an action is the group of permutations actually induced. A \emph{lift} of an image element is a preimage in the specified group. It can be given as a permutation or by a straight-line program, a sequence of products and inversions starting with the original generators.
\end{definition}

For several actions of $U$ we say that a tuple of maps is \emph{attained} if it is the image of a single element of $U$. For example, let $U=\langle (1\,2)(3\,4)\rangle$ act on the pairs $\{1,2\}$ and $\{3,4\}$. Both permutations of each pair occur. The joint image has order two. The permutation interchanging the first pair and fixing the second pointwise has no lift.

\begin{definition}\label{def:basics-model-transport}
Let $X,Y$ be objects on two systems of sets. Fix an identification $\tau$ from the first system to the second, and a group $G$ on the first. The allowed maps from the first to the second form the coset $\tau G$. The allowed groups on the two sides are $G$ and $\tau G\tau^{-1}$. Put
\begin{equation*}
    \cT(X,Y)=\{a\in\tau G:aX=Y\}.
\end{equation*}
We include in the objects all the data to be carried, such as the colors of tuples, the types of their arguments, marked points and multiplicities. A \emph{complete answer} gives generators for the stabilizers $G_X$ and $G_Y$ on the respective sides, decides whether $\cT(X,Y)$ is empty and, if possible, gives a member of it. If there are no allowed maps between the two systems at the outset, we still compute the two stabilizers in the separate groups supplied.
\end{definition}

We call the comparison from $X$ to $Y$ the \emph{cross-comparison}, and those of $X$ and $Y$ with themselves the \emph{self-comparisons}. A string is a function $X$ on a set $\Omega$ with explicit values, called colors. In ordinary string transport $(aX)(ai)=X(i)$. In some comparisons we shall also specify an action on the colors. In a \emph{table of maps} we have a family of objects with all the allowed maps between them, closed under identities, inverses and composition. Its classes consist of objects joined by a map.

We impose conditions one after another. At a search step some conditions, for example a trial image of a point, may be used only on one branch. We call the conditions which should hold in the answer to the search \emph{permanent}. Each is a transport of data, so the maps satisfying it respect identities, inverses and composition among the objects.

\begin{proposition}\label{thm:basics-model-answer}
The following rules give complete answers, provided that the indicated restrictions and preimages can be computed.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Impose further transport conditions on a successful comparison, or take the full preimage of a solution under a specified action.
\item Combine branch answers whose union is the set of all maps satisfying the permanent requirements. Apply the same coverage requirement to each of the self-comparisons when needed.
\item Recover the maps in a class from its group at a reference object and one map from the reference to each object. Prescribe the restriction of a map to an invariant subset at the reference.
\item Join maps on pieces along common data by requiring agreement of their joint restrictions to those data.
\end{enumerate}
\end{proposition}

\begin{proof}
Given $a\in\cT(X,Y)$, an allowed map $b$ carries $X$ to $Y$ if and only if $a^{-1}b\in G_X$. The corresponding test on the other side gives
\begin{equation}\label{eq:two-sides}
           \cT(X,Y)=aG_X=G_Ya .
\end{equation}
We can therefore impose the next requirement in the coset just obtained. If the test was made on a projection, lift its representative and the generators of its stabilizer and adjoin the kernel in the current group. Two lifts of the same map differ by this kernel. Even when the cross-comparison fails, the next requirement can be imposed in each of the two stabilizers.

Now let the successful branches give $a_jH_j$ and choose one of the $a_j$, say $a$. By the coverage hypothesis and \eqref{eq:two-sides} the union is a coset. Its source group is
\begin{equation*}
            \langle H_j,\ a^{-1}a_j : j\text{ successful}\rangle .
\end{equation*}
All the generators belong to the source stabilizer of the permanent data. Conversely, left multiplication by $a$ recovers every $a_jH_j$. If all branches fail, perform both self-comparisons separately.

In one class take a reference $r$, maps $f_i:r\to i$ and $U=\Aut(r)$. The maps $i\to j$ are precisely $f_jUf_i^{-1}$. For a $U$-invariant subset $D$, write $d_i=f_i|_D$. A prescribed map $b:f_iD\to f_jD$ occurs on the boundary if and only if $d_j^{-1}bd_i$ lies in the image of $U$ on $D$. One lift and the kernel of this action give the whole fiber.

Finally, suppose the pieces are joined only by identifying their copies of common data. A tuple of maps on the pieces descends to the union exactly when their restrictions to the common data agree, in the given identifications. Their inverses then descend as well. Once the whole common map has been fixed, the remaining choices on different pieces are independent. If there are other incidences between pieces we must keep their tests on the tuple. This description of the solution set leaves the cost of imposing agreement to each application.
\end{proof}

In a search for the image of an ordered tuple, prescribing an image is called \emph{pinning} the tuple. Successful trials can often shorten the remaining search.

\begin{lemma}\label{lem:basics-model-pins}
Suppose $J\Le G_Y$ is known. To find the image of a given ordered tuple it suffices to try one candidate in each $J$-orbit meeting the candidate list, provided that the list covers all possible images. Let $Fa$ be the first successful fiber, with $F$ the full stabilizer of the image tuple in $G_Y$. Enlarge $J$ by $F$ and then by $ba^{-1}$ for each further successful representative $b$. We may use the enlarged group throughout the search. At the end the answer, if nonempty, is $Ja$ for the final $J$.
\end{lemma}

\begin{proof}
Left composition by a member of $J$ gives a bijection between the corresponding fibers. Every enlargement stays inside $G_Y$. A successful representative $b$ puts its image tuple in the orbit of the first successful image, since $ba^{-1}$ carries one to the other. Thus the image of any solution $c$ is obtained from the first image by a member $j$ of the final group. Now $j^{-1}c\in Fa$, and $F\Le J$. This proves the assertion. If no trial succeeds, coverage gives the empty answer.

For a list of images one can take the entries in order. Move each prefix to its representative. The remaining freedom is the stabilizer of that prefix. Induction gives coverage as long as the eligible extensions are invariant under this stabilizer.
\end{proof}

\begin{lemma}\label{lem:basics-model-restart}
Suppose a comparison on a base set gives a source group $A$ and, when successful, a coset $cA$. Impose a further transport condition on the lifts. Suppose we know the full new kernel $N$ on that base and can test a specified old base map for an admissible lift, returning one on success.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Successful lifts for a generating list of $A$ suffice to recover the new source group. In this case a single old cross-representative suffices to decide the cross-comparison.
\item If a known subgroup of the new source group contains $N$ and has projected image $P$ in $A$, at most $[A:P]$ trials are necessary for the cross-comparison.
\item Along a sequence of permanent proper subgroup replacements within a fixed group $G$ there are at most $\lfloor\log |G|\rfloor$ replacements.
\end{enumerate}
\end{lemma}

\begin{proof}
A word in the lifts has the required base image. All other admissible lifts differ by $N$. If a cross-map over $ca$ with $a\in A$ succeeds, precomposition by a lift of $a^{-1}$ gives one over $c$.

If the base comparison succeeds, write $cA$ as the disjoint union of sets $caP$. All elements in a single such set differ on the right by maps with admissible lifts. Test one representative, keeping its entire fiber on success. Recover each full successful branch by the known subgroup, then use Proposition~\ref{thm:basics-model-answer}.

Every replacement divides the order by at least two and no group has order less than one. This counts a chain with a single continuation after each replacement. If a search branches before making its replacement, those branches must be charged separately.
\end{proof}
\fi

\section{The cost of a comparison}\label{sec:actions-scale}
\ifoutline\else

We distinguish the size of the original graph problem from the sizes of the sets on which a group is currently acting. A passage to a subgroup may leave the first unchanged and reduce the second many times.

\begin{definition}\label{def:basics-model-scale}
Let $n$ and $K=\lceil\log(2n+2)\rceil$ be as in Theorem~\ref{thm:main}. We count deterministic bit operations and use binary logarithms. Fix a power of two $x\Ge2$ for the whole computation on one input. Our goal is the bound $O(K^2/x)$ on the logarithm of the work.

For a comparison we write $k$ for the logarithmic scale at its start. We keep $k$ when restricting its group or its domain. In the graph algorithm the scales we use lie in the range
\begin{equation*}
                 c K/x^3-O(1)\Le k\Le C K,
\end{equation*}
for absolute constants $c,C>0$. We allow the padding $\lceil\log(4n+2)\rceil\Le K+1$ in measuring the original input.
\end{definition}

A polynomial cost refers to the entire explicit description. This includes the domains of the covering permutations and induced actions, alphabets, lists of incidences, tables and coefficient data. For the field of order $p^f$ we use the prime $p$ and a defining polynomial of degree $f$. Arithmetic takes time polynomial in $f$ and $\log p$. Where a routine costs a polynomial in $p$ itself, we include this additional dependence. On an elementary abelian section we use its own prime as the characteristic.

\begin{definition}\label{def:basics-model-compact}
For $A,C\Ge1$ write $\mathfrak C(k;A,C)$ for the class of groups supplied faithfully on at most $2^{Ak}$ points and of order at most $2^{Ck^2}$. When there is a projection to such a group we require both the faithful action and the quotient map. One may enlarge the covering domain to retain other actions. We continue to measure the projected group on the specified faithful action. Subgroups in this action and conjugates on renamed points satisfy the same bounds. A further quotient requires its own degree justification.
\end{definition}

\begin{definition}\label{def:basics-model-sections}
A \emph{section} of a group is a quotient of a subgroup. We write $[g,h]=ghg^{-1}h^{-1}$ and $[A,B]$ for the subgroup generated by the commutators with $g\in A$ and $h\in B$. A group $L$ is \emph{perfect} if $[L,L]=L$. Put $G^{[0]}=G$, $G^{[i+1]}=[G^{[i]},G^{[i]}]$ and let $G^\infty$ be the stable member of this series.

For a prime $p$, $O_p(G)$ denotes the largest normal $p$-subgroup of $G$. For a nonabelian simple group $S$, $\mu(S)$ is the least index of a proper subgroup.
\end{definition}

Every perfect subgroup of $G$ lies in $G^\infty$, by induction along the series. Homomorphisms preserve commutators, so a surjection carries $G^\infty$ onto the stable member for its image. The product of normal $p$-subgroups is a normal $p$-subgroup, which gives the existence of $O_p(G)$. Finally $\mu(S)$ is the least faithful permutation degree of $S$. Every nontrivial orbit of $S$ is faithful, and we can use the cosets of any proper subgroup to obtain such an orbit.

Two numbers will measure the size of a simple group. For an alternating group we use the number of letters. For other nonabelian simple groups we usually use the logarithm of the order. Lemma~\ref{lem:basics-classical-minimum} will give, for the latter groups, an absolute integer $D_{\mathrm{cut}}\Ge128$ such that
\begin{equation}\label{eq:cut-degree}
                \log|S|\Le D_{\mathrm{cut}}(\log\mu(S))^2 .
\end{equation}
A simple group isomorphic to an alternating group counts as such even in a classical action.

\begin{definition}\label{def:basics-model-cuts}
Fix $D_{\mathrm{cut}}$ as in \eqref{eq:cut-degree}, increasing it to allow fixed factors in the fine cutoff, and let $C_{\mathrm{test}}>256D_{\mathrm{cut}}$ be another absolute integer. Use positive parameters satisfying
\begin{equation*}
  \rho\asymp\eta\asymp\delta\asymp x^{-3},\qquad
  \gamma=x^{-1},\qquad \alpha\asymp x^{-1/2},
  \qquad \eta\Le\rho,\qquad\delta\Le a\eta,
\end{equation*}
for a fixed positive constant $a$. The implicit upper and lower multipliers in $\asymp$ are absolute. We take $x$ large enough that $\rho\Le\gamma\Le\alpha$.

A group satisfies the \emph{alternating bound} if its simple alternating sections have degree at most $2^{\eta k}$. Subject to this bound, a group is \emph{low} at $u\Ge\eta$ if its nonalternating nonabelian simple sections have log order at most $D_{\mathrm{cut}}u^2k^2$. We call a nonalternating nonabelian simple factor above the indicated cutoff \emph{high} at that cutoff.
\end{definition}

Table~\ref{tab:cuts} gives the four cutoffs used most often. Fine and medium groups both satisfy the alternating bound. In applications we shall specify any constant changes of the cutoffs and preserve their required separations. The bounds are on the individual sections. For instance, a product of many copies of one small simple group can have large total order. Also, a bound on composition factors still needs an argument before it can be applied to arbitrary sections.
\begin{table}[htbp]
\centering
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}l@{\qquad\qquad}l@{}}
\toprule
Use & Cutoff on $\log |S|$\\
\midrule
Original vertical kernel & $D_{\mathrm{cut}}\rho^2 k^2$\\
Fine groups & $D_{\mathrm{cut}}\gamma^2 k^2$\\
Retained paths & $D_{\mathrm{cut}}\alpha^2 k^2$\\
Medium groups & $C_{\mathrm{test}}\alpha^2 k^2$\\
\bottomrule
\end{tabular}
\caption{Order tests on nonalternating nonabelian simple sections. The logarithmic scale $k$ is fixed at the start of the comparison.}
\label{tab:cuts}
\end{table}

\begin{remark}\label{rem:basics-model-uniform}
The degree coefficient $A$ in $\mathfrak C(k;A,C)$ will be fixed in the graph application. The coefficient $C$ and the reciprocals of the cutoff parameters may grow polynomially in $x$. For this reason a constant depending arbitrarily on those quantities would be insufficient in the final time bound. We write $O_A$ to allow dependence on the fixed degree conventions. In Chapter~\ref{ch:algorithm} we choose the absolute constants before choosing $x$ as a function of $K$ and treat small inputs separately.
\end{remark}
\fi

\section{Computations on permutation sections}\label{sec:basics-groups}
\ifoutline\else

On a cover of degree $b$ a strictly descending chain of subgroups has length at most $\log(b!)$. A permutation and its inverse require only $O(b\log(2+b))$ bits. We can thus repeat an operation along such a chain if its output is compressed each time on the original cover. We record the operations we need, including the restrictions on the subgroups which can be used as inputs.

\begin{proposition}\label{thm:basics-groups-operations}
For permutation sections given as in Definition~\ref{def:basics-model-cover}, the following operations take deterministic polynomial time. Orbits and pointwise stabilizers refer to explicitly given actions. For module decomposition and isomorphism the polynomial includes the characteristic by value.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Compute orders, constructive membership, compressed generators, pointwise stabilizers, orbits and group presentations by straight-line relators. In a nontrivial transitive action compute a maximal proper invariant partition, allowing the singleton partition. Compute the image and kernel of a prescribed homomorphism to another permutation section, lift an image element and pull back any subgroup supplied inside the image.
\item Compute normal closures, intersections with subgroups normalized by the other input, commutators of normal subgroups, the stable derived group, chief and composition series, the solvable radical and centralizers of normalized sections. Isolate a minimal normal subgroup inside a given nontrivial normal subgroup. In a group with trivial radical list all minimal normal subgroups and their simple factors.
\item Identify the abstract type and compute a faithful permutation action of any nonabelian simple section on at most the degree of the permutation cover. Compute a Sylow subgroup, a conjugator between two Sylow subgroups at the same prime, and the normalizer of a Sylow subgroup of a specified normal subgroup.
\item Compute coordinates and action matrices on elementary abelian layers, a module composition series for a list of matrices, endomorphism fields of simple modules, isotypic summands of semisimple modules, and witnesses for module isomorphism. Compute the kernel of a specified homomorphism from a permutation section into a matrix group.
\end{enumerate}
\end{proposition}

\begin{proof}
For the first assertion we use \citet[Lemmas~3.1, 3.3 and~3.4]{YeChuLin}. Constructive membership gives a straight-line program for an element which passes the membership test. To see how the denominators enter, let $\varphi:U/N\to V/M$ be the specified map. Pair the generators of $U$ with lifts of their images on the second domain. Adjoin $1\times M$. The resulting subgroup of $U\times V$ is the graph with the two denominators restored. In fact a word on the first side gives one legal pair, and its second component is arbitrary up to $M$.

Thus the paired subgroup on the disjoint union of the two domains is
\begin{equation*}
    \{(u,v)\in U\times V : \varphi(uN)=vM\}.
\end{equation*}
Fixing the second domain pointwise gives the preimage in $U$ of the first kernel. Projecting onto the second domain gives the full preimage of the image. A membership program there evaluates on the paired lifts and supplies a preimage in $U$. An inverse image is generated by the kernel and lifts of the requested generators. An arbitrary subgroup of the codomain would first have to be intersected with the image.

For the second assertion use \citet[Proposition~4.17]{YeChuLin} and the same map algorithms. For instance $A\cap B$ for $A$ normalizing $B$ is the kernel of $A\to\langle A,B\rangle/B$. An ascending chief series is a series of normal subgroups of the whole group in which every factor is minimal normal in the corresponding quotient. A composition series only requires normality in the next member and has simple factors. In a chief series the first member meeting a specified nontrivial normal subgroup nontrivially intersects it in a minimal normal subgroup. Indeed the intersection injects into and has nontrivial normal image in the corresponding chief factor. The series length and the number of strict group changes are bounded by $\log |U|$ on a cover $U$.

The faithful representation and identification use the composition-factor algorithms of \citet[P10(iii) and P12]{KL90} applied to the supplied preimage of the section with its normal denominator. The section has one composition factor. We retain the permutations induced by the original generators.

For the Sylow and normalizer algorithms see \citet[Proposition~4.17]{YeChuLin}. For conjugacy in $U/N$ let $P_1,P_2$ be the indicated Sylow $p$-subgroups. A Sylow subgroup of the preimage of $P_i$ has order $|N|_p |P_i|=|U|_p$ and maps onto $P_i$, where $|V|_p$ denotes the $p$-part of the order of $V$. Apply \citet[Corollary~3.5]{Kantor85} in $U$ to the two lifted Sylow subgroups. The result projects to a conjugator in the given quotient. All primes in the order of a section are at most the cover degree. One can find them by trial division.

For the last assertion use the elementary coordinates, linear kernels and field algorithms of \citet[Lemma~3.4 and Propositions~4.17, 5.13, 5.15 and~5.16]{YeChuLin}. The input to the module algorithms consists of matrices with the same generator labels, which need not generate the full general linear group. For the kernel of a linear action compose with the quotient projection and use \citet[Lemma~3.16, Problem~16]{LM11}, as in the proof of Proposition~4.17 of \citet{YeChuLin}. For a representation over $\F_{p^f}$ this takes time polynomial in the permutation degree, the generator count, the matrix dimension, $f$ and $\log p$, with no restriction on the image. The resulting kernel contains the denominator.
\end{proof}

Two qualifications will matter repeatedly. The normalizer in the third assertion is for a Sylow subgroup of a \emph{normal} subgroup. The intersection in the second assertion has a normalization hypothesis. For instance, to match a subset in an arbitrary permutation group one cannot simply appeal to this assertion to intersect with its stabilizer in the symmetric group.
\fi

\section{Subgroups mapping onto a quotient}\label{sec:actions-supplement}
\ifoutline\else

Let $N$ be normal in $G$. To work on $G/N$ while retaining a group on the original domain we may want to replace $G$ by a smaller group still having the prescribed image. Any such subgroup is a \emph{supplement} to $N$ in $G$. We recall the construction of \citet[Proposition~4.17(iii)]{YeChuLin} to explain which normalizers enter.

\begin{lemma}\label{lem:basics-groups-supplement}
For $N\triangleleft G$ one can find in polynomial time $L\Le G$ and $K=L\cap N$ with $LN=G$ and $K$ nilpotent. We can start inside any given subgroup of $G$ still mapping onto $G/N$.
\end{lemma}

\begin{proof}
Start at $L=G$ and compute $K$ by Proposition~\ref{thm:basics-groups-operations}. If all its Sylow subgroups are normal in $K$, they commute pairwise and give a direct product decomposition. Otherwise choose a Sylow subgroup $P$ not normal there.
Replace $L$ by $N_L(P)$ and $K$ by $N_K(P)$. Since $K\triangleleft L$, a conjugate of $P$ under $L$ can be brought back by an element of $K$. Hence $N_L(P)K=L$, and the smaller group still covers $G/N$.

Each normalizer is of a Sylow subgroup of a normal subgroup, as required. Each replacement at least halves $|K|$. Thus there are at most $\log |N|$ replacements, giving the polynomial bound. For a prescribed subgroup $G_0$ with $G_0N=G$, apply the argument to $G_0$ and $G_0\cap N$.
\end{proof}

A supplement need not be minimal. We can now obtain a minimal one without a search through all the subgroups. At each stage the only choice will be whether to keep a whole elementary abelian layer or to take the image of a splitting.

\begin{lemma}\label{lem:basics-groups-minimal}
Given $N\triangleleft G$, one can construct in deterministic polynomial time a subgroup $H\Le G$ mapping onto $G/N$ such that no proper subgroup of $H$ maps onto $G/N$. If $G/N$ is perfect, $H$ is perfect. In all cases $H\cap N$ is contained in the Frattini subgroup $\Phi(H)$, the intersection of the maximal proper subgroups of $H$ with $\Phi(1)=1$.
\end{lemma}

\begin{proof}
Start with Lemma~\ref{lem:basics-groups-supplement}. In its nilpotent kernel $K$ take a series of $L$-normal subgroups with each factor minimal normal in the corresponding quotient of $L$. Such a series is obtained by successive applications of Proposition~\ref{thm:basics-groups-operations}. The factors are solvable and characteristically simple, hence elementary abelian. Descend through the quotients from $L/K$. In a new elementary layer $M$ take the full preimage of the previously attained subgroup. Refine $M$ by a composition series for the action of that subgroup. The action is well-defined since $M$ centralizes itself. It remains the same as long as we cover this preceding subgroup.

Consider one step in this refinement. We have obtained a group $Q$ and must lift it through an extension with kernel a simple $Q$-module $V$,
\begin{equation*}
    1\longrightarrow V\longrightarrow E
      \longrightarrow Q\longrightarrow 1.
\end{equation*}
A presentation of $Q$ is available by Proposition~\ref{thm:basics-groups-operations}. Choose lifts $e_i$ of its generators. All other lifts have the form $v_i e_i$ with $v_i\in V$. For an uncorrected word with value $w$ we record its correction $u$ by writing the new value as $uw$. If $w$ projects to $g$, the rules for product and inverse are
\begin{equation*}
        (uw)(vw')=(u+gv)ww',\qquad (uw)^{-1}=(-g^{-1}u)w^{-1}.
\end{equation*}
A relator has an uncorrected value in $V$. Its correction has to be the negative of that value. The relation evaluations with these lifts are therefore affine linear equations in all the $v_i$, also for straight-line relators. By the presentation the solutions correspond to homomorphisms $s:Q\to E$ right inverse to the projection. If such a splitting exists, take $s(Q)$.

If the extension does not split, any subgroup $J\Le E$ mapping onto $Q$ intersects $V$ in a $Q$-submodule, since $V$ acts trivially by conjugation on $V$. Zero intersection would give a splitting. Full intersection gives $J=E$. Thus the chosen group in either case is minimal over $Q$. Minimality over the original quotient follows by induction, since any subgroup covering that quotient already maps onto the preceding minimal group. Compute a new module flag at each new original elementary layer. There are at most $\log |L|$ simple refinements, with polynomial cost by Proposition~\ref{thm:basics-groups-operations}.

If the quotient is perfect, $[H,H]$ still covers it, hence equals $H$. If a maximal subgroup missed any element of the normal kernel, multiplying by the kernel would give $H$, contrary to minimality. This proves the Frattini assertion.
\end{proof}

For example, if $G$ is cyclic of order $p^2$ and $|N|=p$, no proper subgroup maps onto $G/N$. For the split extension $G=C_p\times C_p$ with $N$ the first factor, every lift of a generator of the quotient generates a complement. The computation looks for a splitting only over the subgroup reached at the preceding step.
\fi

\section{Automorphisms and affine actions}\label{sec:actions-kernels}
\ifoutline\else

An action on a group of permutations can be short to specify even if the group itself has far too many elements to list. For an abelian layer we have matrices. On a simple factor we shall use the orbit of one proper subgroup. We still have to detect the automorphisms acting trivially on all the layers.

\begin{lemma}\label{lem:basics-groups-kernels}
Let a permutation section $A$ act on a permutation section $B$ by automorphisms, given for each generator of $A$ by its values on generators of $B$. The action kernel is computable in deterministic polynomial time. For a nonabelian simple section we can test if a specified automorphism is inner and give a conjugating element when it is. One can compute the Fitting subgroup and each $O_p$ in polynomial time.
\end{lemma}

\begin{proof}
Construct an $A$-invariant normal series in $B$ from the bottom up. In the next quotient choose a minimal normal subgroup, then close it under $A$. Distinct minimal normal subgroups commute. The resulting layer is elementary abelian or a direct product of nonabelian simple groups.

In the nonabelian case a minimal normal subgroup of the chosen minimal normal subgroup is a simple factor. Close its list under both $B$ and $A$. There are at most $\log |B|$ factors in the list. For an elementary layer enlarge the generated subgroup by generator images until it is invariant. Each strict enlargement at least doubles its order, and we compress the generators after each enlargement. Generator images on any quotient element follow by evaluating a membership program for it. To evaluate an inverse automorphism use a membership program on the images of the generators.

On elementary layers take linear kernels by Proposition~\ref{thm:basics-groups-operations}. On a nonabelian layer first take the kernel of the permutation action on its list of factors. For one factor $T$ use its faithful permutation action on at most the cover degree $b$ of $B$. Choose a nontrivial proper subgroup $U<T$ of index at most $b$. Take a nontrivial point stabilizer on a nontrivial orbit if possible. If only regular nontrivial orbits occur, then $|T|\Le b$ and a nontrivial cyclic subgroup works.

List the orbit of $U$ under $T$ and the specified automorphisms. Each orbit under the inner group has size $[T:N_T(U)]\Le[T:U]$, since an automorphism preserves both indices. The bound on outer automorphisms in \citet[Lemma~4.20]{YeChuLin} gives
\begin{equation*}
    |\operatorname{Orb}(U)|\Le [T:U]\cdot|\Out(T)|
          \Le 3 b\log b.
\end{equation*}
Equality of subgroups is tested by membership on their generators. The inner group acts faithfully because $U$ is not normal. An automorphism acting trivially on the orbit has commutators with the inner group which are inner and act trivially there. Thus it centralizes the inner group. Conjugation by $t$ is then the same as conjugation by the image of $t$, forcing that image to be $t$ since $Z(T)=1$. Thus the permutation kernel is the automorphism kernel. Include any additional automorphism to be tested in this construction. Membership in the permutation image of the inner group decides innerness, and its word supplies a conjugator.

Having imposed triviality on every layer, ascend again. Suppose the current subgroup fixes $M$ pointwise and acts trivially on $L/M$ for a consecutive pair $M\Le L$. For each generator $t$ of $L$ define a map by
\begin{equation*}
    c_t:a\longmapsto t^{-1}a(t),
\end{equation*}
where $a$ belongs to the current subgroup. We have $c_t(a)\in M$. Since $a$ fixes $M$ pointwise, we obtain
\begin{equation*}
             c_t(ab)=c_t(a)\,a(c_t(b))=c_t(a)c_t(b).
\end{equation*}
This gives a homomorphism even if $M$ is nonabelian. Impose all these kernels by Proposition~\ref{thm:basics-groups-operations}. This forces identity on $L$. The last step forces identity on all of $B$.

For the Fitting subgroup of $G$ take the intersection $D$ of the centralizers of all chief factors in one chief series of $G$. This is an intersection of normal kernels. For consecutive members $B_0\Le B_1$ of the series we have $[D,D\cap B_1]\Le D\cap B_0$. Intersecting the series with $D$ gives a central series. Conversely a normal $p$-subgroup centralizes every chief factor. For nonabelian or other-prime factors its image has trivial intersection with that factor, so the commutator is trivial there.

On an elementary abelian $p$-factor the fixed space of a normal $p$-subgroup is nonzero by orbit counting and is $G$-invariant by normality. Hence it is the whole factor. Every nilpotent normal subgroup is a product of its characteristic Sylow subgroups, so is contained in $D$. This proves that $D$ is the Fitting subgroup. Its Sylow $p$-subgroup is characteristic and equals $O_p$.
\end{proof}

In an affine action even a nonsolvable cover may have solvable image.

\begin{lemma}\label{lem:basics-groups-affine}
Suppose a permutation section acts on a vector space over a finite field by $v\mapsto L_gv+d_g$ with solvable linear image. Complete vector transport takes deterministic polynomial time in the cover and the explicit field and matrix data. This includes, for a given derivation $d_{gh}=d_g+L_gd_h$, the equation $d_g=w$ in an unknown group element $g$.
\end{lemma}

\begin{proof}
In homogeneous coordinates the action is given by
\begin{equation*}
    R_g=\begin{pmatrix}L_g&d_g\\0&1\end{pmatrix}.
\end{equation*}
These matrices generate a solvable group, since the kernel over the linear image consists of translations and is abelian. The order divides $b!$ for a cover of degree $b$. The membership and vector stabilizer algorithms of \citet[Theorem~3.2(2), (5) and Section~6.2]{Luks92} allow polynomial dependence on the largest prime divisor of the group order other than the characteristic. This prime is at most $b$. Compute both point stabilizers.

To carry $v$ to $w$, put two independent copies of the homogeneous matrix group on a direct sum and adjoin the interchange of the summands. This is still solvable and adds at most the prime two. Compute the stabilizer of $((v,1),(w,1))$ in it. An element with interchange exists exactly when a matrix carries $(v,1)$ to $(w,1)$, since the inverse can then be used in the other block. The interchange is present exactly when some returned generator has it. Read its block from the first copy to the second as the required matrix. This also solves $d_g=w$ by taking $v=0$ in a given affine action.

To lift a matrix, descend a stabilizer chain of the cover. At each step use solvable matrix membership to select a transversal element leaving a remainder in the image of the next stabilizer. Evaluate images by straight-line programs in the cover. This takes at most $b^2$ trials per lift. After lifting the stabilizer generators, adjoin the kernel of $g\mapsto R_g$ by Proposition~\ref{thm:basics-groups-operations}. This restores the exact solution group, including the whole original action kernel.
\end{proof}
\fi

\section{Labels on large orbits}\label{sec:actions-occupied}
\ifoutline\else

Let the symmetric group act on the subsets of a set of size $m$. A list of $m$ subsets might be supplied in $m^2$ bits. The orbit of just one entry of size $\lfloor m/2\rfloor$ already has at least $2^m/(m+1)$ elements. We wish to compare two lists without necessarily writing out these orbits. We call the labels appearing in a list \emph{occupied}. Equal labels are combined, adding their multiplicities in binary.

For a small orbit we can afford the action on the entire orbit. For a large one we fix the image of an occupied label and pay for this search by the decrease in group order. We separate the search cost from the cost of one comparison.

\begin{lemma}\label{lem:basics-groups-occupied}
Suppose a group, or a specified quotient through which the action on labels factors, has log order at most $ck^2$. Let each of two multisets have at most $2^{ak}$ occupied labels with positive integral multiplicities, where $k\Ge1$ and $a,c\Ge0$. Suppose we can compute images and equality of labels, prescribe the image of one label, and solve ordinary string transport on an explicitly listed invariant label set. Require these operations on inherited subgroups and cosets with full preimages. For separate groups require the hypotheses on both sides with common upper bounds.

For $D\Ge1$, let $T_{\mathrm{one}}$ bound a single-label comparison, $T_{\mathrm{explicit}}$ a string comparison on at most $2^{(a+D)k}$ positions, and $T_{\mathrm{data}}$ the polynomial overhead for the descriptions and the basic group and label operations at a visit. The logarithm of the time for complete transport of the multisets is at most
\begin{equation}\label{eq:occupied}
   \frac{ack^2}{D}+O\bigl((1+a+D)k+\log(2+c)\bigr)
       +\log(2+T_{\mathrm{explicit}}+T_{\mathrm{one}}+T_{\mathrm{data}}).
\end{equation}
For fixed overhead polynomials the constant is absolute. Include in $T_{\mathrm{data}}$ any scale dependence and the cost of obtaining the integer cutoff $\lfloor2^{Dk}\rfloor$ if not supplied.
\end{lemma}

\begin{proof}
Empty inputs are immediate. Pull the target back by an allowed map if one exists. Traverse the orbit of each occupied source label, stopping at $\lfloor 2^{Dk}\rfloor+1$ distinct images. If all the orbits have size at most $2^{Dk}$, their union is invariant and has at most $2^{(a+D)k}$ elements. A target label outside the union precludes a match. Otherwise compare the strings of multiplicities on this set, including zero for missing labels.

If a traversal reached the stopping threshold, take that label. Try each occupied target label of the same multiplicity. In each successful single-label comparison impose that image, then continue in the resulting coset. Its source stabilizer has index greater than $2^{Dk}$ also in the acting quotient, since the label kernel lies in the stabilizer. Thus each branch of the search tree has at most $ck/D$ such descents. Only successful single-label tests give children. Hence there are at most $2^{ak}$ children per vertex and at most $2^{ack^2/D}$ leaves.

Each vertex costs at most $2^{ak}(\lfloor 2^{Dk}\rfloor+1)$ label visits and $2^{ak}$ trials including failures. There are at most $1+\lfloor ck/D\rfloor$ vertices per leaf on average, giving \eqref{eq:occupied}.

Combine the successes by Proposition~\ref{thm:basics-model-answer}. We need only the successful cosets within each branch, so we run the two self-comparisons once at the root.
\end{proof}
\fi

\section{Testing a kernel on the original tuples}\label{sec:basics-kernel}
\ifoutline\else

Suppose $K\triangleleft E$ is defined by colors which $E$ need not preserve. We give an $E$-invariant relation for testing membership in $K$, following \citet[Appendix~Y]{HJSub26}.

For example, give two pairs of letters different colors. Let $K$ permute the letters within each pair and allow $E$ also to exchange the pairs. Lying in the same pair is $E$-invariant. Requiring $a$ and $ga$ to lie in the same pair for each letter $a$ singles out $K$.

\begin{definition}\label{def:basics-kernel-scope}
Let $E$ act on a retained set of $d$ typed letters and let $K\triangleleft E$ be given by generators. Fix a domain of candidate bijections containing $K$. Suppose that within this domain $K$ consists exactly of the maps preserving given color predicates on tuples of the retained letters. Here the predicate values are fixed colors. For a coloring with a moving palette, use its graph and include the color itself as a typed argument, counted in the arity. Include every position or type needed to interpret the predicate. A signature specifies the argument types and arity, which we bound by $r$. For a partial relation we give its complement a blank color. If the candidates are taken in a larger domain we must also keep the tests defining the original domain.
\end{definition}

A long tuple may have its own vertex identifying that tuple or a distinguished occurrence. We can then test the ordered links from this vertex to the entries. A permutation is specified by its action on its alphabet, without a separate point for each possible permutation.

\begin{lemma}\label{lem:basics-kernel-recognition}
In each signature close the original tuple domain under $E$. Write $a\sim b$ on this domain when $a,b$ lie in the same $K$-orbit. The relation is $E$-invariant. A candidate $g$ belongs to $K$ if and only if
\begin{equation}\label{eq:class-test}
                    a\sim ga\quad\text{for every original tuple }a .
\end{equation}
An image outside the indicated domain fails the test. Testing all tuples of the enlarged domain gives the same answer. The degree and time per signature are at most $d^{O(r)}$ times a polynomial in the supplied description.
\end{lemma}

\begin{proof}
If $b=ua$ with $u\in K$, then $eb=(eue^{-1})ea$ with $eue^{-1}\in K$. The converse follows by using $e^{-1}$. Each member of $K$ passes even the enlarged test. Conversely, by \eqref{eq:class-test} the image of each original argument is its image under some member of $K$. Thus the image stays in the predicate domain with its original color. Since the candidate is bijective, preservation follows and gives membership in $K$ by the defining hypothesis.

The member of $K$ can depend on $a$. The original predicates justify this pointwise test. Preserving the relation $\sim$ allows whole classes to permute, whereas \eqref{eq:class-test} fixes the class of each tuple.

Traverse the closure of the tuple domain under generators of $E$, and the orbits under generators of $K$ there. There are at most $d^r$ tuples per signature, and one may use an orbit number or the square table of equality. With a separate vertex for a long tuple, preservation of all its ordered links forces the tuple of images entry by entry. This uses only the given vertices and the individual links.
\end{proof}

A map carrying the defining data and candidate domain to the other side conjugates the kernels. Test on the identified set in this case, and separately on the two sides otherwise.
\fi
\space%
\fi

\ifnum\LastChapter>2
\chapter{Classical groups and their natural actions}\label{ch:classical}
\ifoutline\else
Consider the action of $\SL_d(Q)$ on one-dimensional subspaces of $\F_Q^d$. A nonzero vector determines a point in this action. Its stabilizer fixes the point. Conversely, if $d\Ge2$, an element fixing the point may multiply the vector by any nonzero scalar, using the inverse scalar on a second basis vector. Over $\F_2$ the two stabilizers coincide. There are $(Q^d-1)/(Q-1)$ points. Thus for $d\Ge2$ the number of bits needed to write down the vector is at most a constant times the logarithm of the number of points.

We shall need this conclusion for a transitive action of degree $b$ given only on generators, possibly for a product of groups. Our substitute for a vector will be an ordered list, called a \emph{frame}. Its joint stabilizer must fix the given point. We shall ask also that this stabilizer be perfect. The list will take $O(\log b)$ bits, so we can afford to work on its whole orbit.

The construction follows \citet[Appendix~B]{HJSub26}. We give the matrix arguments for finding a large supporting space, including the extra coordinate required for a symplectic group in characteristic two. Finally we use disjoint cycles in a natural action to study representations of small dimension. A central extension may act here, so the choice of lifts matters.
\fi

\section{The natural representations}\label{sec:basics-classical}
\ifoutline\else

We distinguish the field of matrix entries from the field parameter in the order of a classical group. In the unitary case the two degrees over the prime field differ by a factor of two.

\begin{definition}\label{def:basics-classical-models}
Write $Q=p^f$ for the size of the matrix field and $V$ for the natural space of dimension $d$. Our \emph{natural groups} $C$ in large dimension are the following perfect groups.
\par\medskip\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Type & Group and space\\
\midrule
Linear & $\SL(V)$\\
Unitary & $\SU(V)$ for a nonsingular Hermitian form, with $Q$ a square\\
Symplectic & $\Sp(V)$ for a nonsingular alternating form\\
Orthogonal & $\Omega(V)=O(V)'$ for a quadratic form with nonsingular polar form\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

The image modulo scalars is the nonabelian simple group $T$ of this model. For odd orthogonal dimension in characteristic two we use the symplectic model of the same simple group. The unitary field parameter in an order formula is $\sqrt Q$. Elsewhere it is $Q$.

For a direct sum $V=U\oplus W$ in linear type a group on $W$ is \emph{supported} on $W$ if extended by the identity on $U$. We specify the complement when using this term. For a form take a nonsingular $W$ and use $U=W^\perp$. In linear type we call $V$ and its dual $V^\vee$ the two signed spaces. The dual action is inverse transpose.
\end{definition}

We use the usual structure of the natural groups in dimension at least $16$, as in \citet[Definition~5.5 and Lemma~5.6]{YeChuLin}. In particular the center of $C$ consists of its scalar matrices. A lower bound on the dimension which is described as sufficiently large will always be absolute. We can increase it when passing from a space to large subspaces of it.

For a group $T$ let $\Inn(T)$ be its group of inner automorphisms and $\Out(T)=\Aut(T)/\Inn(T)$. We use the following bounds, including the one used in Chapter~\ref{ch:actions} for the orbit of a subgroup.

\begin{lemma}\label{lem:basics-classical-outer}
For a nonabelian simple group $T$, its outer automorphism group is solvable of derived length at most four, and
\begin{equation*}
    |\Out(T)|\Le3\log\mu(T).
\end{equation*}
For $\Alt(j)$ with $j\Ge7$ the automorphisms are precisely those coming from $\Sym(j)$.
\end{lemma}

\begin{proof}
These are \citet[Lemmas~4.7 and~4.20]{YeChuLin}. The order bound refers to the abstract group. It requires no enumeration of automorphisms.
\end{proof}

A large order compared with a given permutation degree permits a change to a natural representation. The simple group itself can have much larger order than any of the sets we construct.

\begin{lemma}\label{lem:basics-classical-replacement}
Given a nonabelian simple section $T$ on a permutation cover of degree $m$, we can carry out one of the following tasks in deterministic polynomial time.
\begin{itemize}[leftmargin=1.8em]
\item List $T$ when $|T|\Le m^{128}$.
\item Identify the natural action of an alternating group of degree greater than $24$.
\item Identify a classical model with $d\Ge64$ and $Q^d<m^2$, its forms, perfect matrix group, projective map and actual generator lifts.
\end{itemize}
In the last two cases the algorithm transports the given generators and permits conversion in both directions, modulo the specified kernels.
\end{lemma}

\begin{proof}
Obtain a faithful permutation representation on at most $m$ points by Proposition~\ref{thm:basics-groups-operations}. Keep the map to this faithful action and a lift in the original cover for each generator. Test the first bound by computing the order. If it holds, traverse the Cayley graph by the supplied generators.

Otherwise apply the replacement algorithms of \citet[Theorems~9.1--9.3 and Convention~9.4]{Kantor85} to this faithful action. Its degree is at most $m$ and the order exceeds its eighth power. Order and parity in the replacement action detect the natural alternating case. Its degree exceeds $24$ since $24!/2<2^{128}$. In the remaining case those algorithms supply the standard basis, form, lifts of the generating permutations and a perfect linear group inducing the projective action, with $|V|<m^2$. If $d<64$, then
\begin{equation*}
    |T|\Le Q^{d^2}<m^{2d}\Le m^{126},
\end{equation*}
a contradiction. If $D$ is the full scalar preimage of that projective group and $P$ is a perfect group inducing it, then $D=P Z$ with $Z$ scalar, whence $D'=P$. This characterizes the perfect matrix group uniquely.

In particular any ambiguity in the scalar of a projective lift is harmless. Adjoin all scalar matrices to the arbitrary generator lifts, representing the result faithfully on $V$. This constructs $D$ on fewer than $m^2$ points. Take its derived group and lift the given projective generators \emph{inside} that derived group by Proposition~\ref{thm:basics-groups-operations}. Thus the available lifts lie in the perfect matrix group itself.

For the reverse operation evaluate a matrix on the projective points and express its image as a straight-line program in the projective generators. Evaluate the program on the original permutations. The same argument works in the alternating action.
\end{proof}

The model produced by replacement need not be the one initially supplied. We give the degree and order estimates also for a prescribed model. We retain the intermediate degree estimate since we will use it when deciding whether we can list the vectors of a space.

\begin{lemma}\label{lem:basics-classical-minimum}
For every nonalternating nonabelian simple group $T$,
\begin{equation*}
    \log|T|\Le128(\log\mu(T))^2.
\end{equation*}
For any specified natural model of dimension $d\Ge16$ we also have
\begin{equation*}
    d^2\log Q\Le64\log |T|,\quad
    \log|T|\Le d^2\log Q,\quad
    d\log Q=O(\log\mu(T)).
\end{equation*}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:basics-classical-replacement} to a faithful action of degree $\mu(T)$. In the list case we have $\log|T|\Le128\log\mu(T)$. Otherwise, since $T$ is nonalternating, the resulting model satisfies $d\log Q\Le2\log\mu(T)$. Since $\log Q\Ge1$, counting matrices gives
\begin{equation*}
             \log|T|\Le d^2\log Q\Le4(\log\mu(T))^2.
\end{equation*}
This proves the bound promised in \eqref{eq:cut-degree}.

Now take the prescribed model. Put $q_0=\sqrt Q$ in unitary type and $q_0=Q$ otherwise. For the linear group take $j=d$. For a form write the space as $j$ hyperbolic pairs and an anisotropic remainder of dimension at most two. The two vectors of a hyperbolic pair are singular, or isotropic for a bilinear or Hermitian form, and pair to one. Distinct pairs are orthogonal. In particular $j\Ge(d-2)/2$.

As in \citet[Lemma~5.6]{YeChuLin}, use $\SL_j(q_0)$ on the first vectors, acting on their partners by inverse transpose and fixing any remainder. In unitary type the entries lie in the fixed field. In orthogonal type the subgroup lies in the derived group by perfection. In all types its upper unitriangular subgroup injects into $T$, since no nonidentity element of that subgroup acts by a scalar. Thus
\begin{equation*}
          \log|T|\Ge \frac{j(j-1)}{2}\log q_0
                     \Ge \frac{d^2}{64}\log Q.
\end{equation*}
The upper bound follows by counting all matrices as before.

In the complex permutation representation of degree $\mu(T)$ restrict to the additive group of the first row above the diagonal in $\SL_j(q_0)$. Some nontrivial character must occur, by faithfulness. Under the trace pairing its parameter is a nonzero column in $\F_{q_0}^{j-1}$. The special linear group on the remaining coordinates is transitive on such columns, since we can correct the determinant on a complementary vector. All these characters therefore occur and each needs at least one dimension. We have proved
\begin{equation}\label{eq:row-degree}
                  q_0^{j-1}-1\Le\mu(T),\qquad 2j\Ge d-2 .
\end{equation}
As $Q\Le q_0^2$, this gives the last estimate.
\end{proof}

For alternating groups we can also handle the list case constructively.

\begin{lemma}\label{lem:basics-classical-alternating}
For an identified simple alternating section of degree $j\Ge7$, given on a cover of degree $m$, we can compute the natural action in polynomial time in $m$ and the input length. We can convert an isomorphism between two such natural groups to a bijection of their letters at the same cost.
\end{lemma}

\begin{proof}
If needed in the list alternative of Lemma~\ref{lem:basics-classical-replacement}, list the standard group as well. For odd $j$ take $(1\,2\,\ldots\,j)$ and $(1\,2\,3)$. For even $j$ take $(1\,2\,\ldots\,j{-}1)$ and $(1\,2\,j)$. Conjugating the three-cycle by powers of the longer cycle gives consecutive triples in the first case and triples containing $j$ and two cyclic neighbors in the second.

Starting with three letters, we adjoin each new letter on a triple with two old ones. Conjugating that triple and its inverse by the old alternating group gives every triple using the new letter and two old letters, since that group acts transitively on unordered pairs. Thus these two permutations generate in each case.

Try the two images in the given list. For each choice, propagate the map on the standard group by generator traversal. Check well-definedness, bijectivity and products, so one valid candidate gives the action. By Lemma~\ref{lem:basics-classical-outer} an isomorphism of the natural groups comes from a bijection of letters. To find it, try the image of one letter and propagate along the generators, checking equivariance and bijectivity. Here $j\Le m$ by the order bound $|\Alt(j)|>(j-1)!$.
\end{proof}
\fi

\section{A large subspace for the special linear group}\label{sec:classical-compression}
\ifoutline\else

Let $J\Le\SL_m(Q)$ have index $B$. The intersection of $J$ with a group of rectangular shears is an additive subgroup of index at most $B$. We work first with the annihilator of this subgroup. The ranks of its matrices will be small. The following argument of \citet[Appendix~B]{HJSub26} converts these separate rank bounds to a common restriction of the domain and range.

\begin{lemma}\label{lem:basics-classical-compression}
Let $U,W$ be vector spaces over $\F_Q$ and $\cM\Le\Hom_{\F_Q}(U,W)$ an additive subgroup. If all its members have rank at most $r$, there exist $U_0\Le U$ and $W_0\Le W$ with
\begin{equation*}
    \codim U_0\Le2r,\qquad \dim W_0\Le2r,\qquad
         \cM U_0\subseteq W_0.
\end{equation*}
In particular, $\cM$ need only be a vector space over the prime field.
\end{lemma}

\begin{proof}
Start with $U$ and the zero subspace of $W$. While possible, choose a member $Z_i$ whose map on the remaining domain modulo the current target subspace has positive rank $b_i$. Replace the remaining domain by the kernel of that map and adjoin its image to the target, using representatives in $W$. This removes $b_i$ domain dimensions and adds $b_i$ target dimensions.

In the domain choose a basis of a complement to each new kernel in the previous domain. In the target choose representatives of a basis of each new image. Complete the two bases at the end. On deleting the first $i-1$ row and column blocks of $Z_i$, only the invertible $b_i\times b_i$ block at $(i,i)$ remains nonzero.

Work backwards, choosing at step $i$ whether to add $Z_i$ to the sum. Let $D$ be the invertible submatrix already obtained on the later blocks. Include the $i$th row and column blocks. We have the two choices
\begin{equation*}
   \begin{pmatrix} A&B\\ C&D\end{pmatrix},\qquad
   \begin{pmatrix} A+R&B\\ C&D\end{pmatrix},
\end{equation*}
where $R$ is the invertible block of $Z_i$. The two Schur complements of $D$ differ by $R$. For the initial step the submatrix $D$ is empty. The ranks of the complements sum to at least $b_i$ by subadditivity. Choose one of rank at least $b_i/2$ and enlarge the invertible minor using an invertible minor of this complement. At the end we have a sum in $\cM$ of rank at least $\frac12\sum_i b_i$. This proves both dimension inequalities. Termination gives the inclusion.
\end{proof}

\begin{lemma}\label{lem:basics-classical-support}
For $J\Le\SL_m(Q)$ of index $B$, with $m\Ge6$, there is a decomposition $V=U\oplus W$ such that the full supported $\SL(W)$ lies in $J$ and
\begin{equation*}
    \dim U=O\bigl((\log_Q B)/m\bigr).
\end{equation*}
Here $\SL(0)$ is trivial. Equivalently the simultaneous pointwise stabilizer in $\SL_m(Q)$ of $U$ and the covectors annihilating $W$ lies in $J$.
\end{lemma}

\begin{proof}
Write $V=V_1\oplus V_2\oplus V_3$ with summand dimensions differing by at most one. For $i\ne j$ extend a map $Y:V_j\to V_i$ by zero on the other blocks. Let $A_{ij}$ consist of the maps $Y:V_j\to V_i$ for which the shear $I+Y$ is in $J$. This is an additive space of codimension at most $L=\log_p B$ over $\F_p$, since the cosets in the shear group inject into the ambient cosets. For distinct indices $i,a,j$ the block multiplication rule gives
\begin{equation*}
     [I+X,I+Y]=I+XY\qquad (X\in A_{ia},\ Y\in A_{aj}).
\end{equation*}
In particular $A_{ia}A_{aj}\subseteq A_{ij}$.

Use the perfect scalar pairing
\begin{equation*}
    \langle Z,Y\rangle=
      \Tr_{\F_Q/\F_p}
                     \tr_{V_j}(ZY),
    \qquad Z:V_i\to V_j,\quad Y:V_j\to V_i.
\end{equation*}
For $Z\in A_{ij}^\perp$ the map $X\mapsto ZX$ sends $A_{ia}$ into $A_{aj}^\perp$. The image on $A_{ia}$ has prime dimension at most $L$, and extending the domain to all $X$ adds at most $L$. Counting the columns of $X$ independently gives
\begin{equation*}
             f(\dim V_a)\rank_Q Z\Le2L,\qquad
             \rank_Q Z=O\bigl(L/(fm)\bigr).
\end{equation*}

By Lemma~\ref{lem:basics-classical-compression} all these $Z$ take a common large space $W_{ij}\Le V_i$ into a small space $U_{ji}\Le V_j$. Both the codimension and dimension losses are $O(L/(fm))$. Every $Y$ mapping into $W_{ij}$ and annihilating $U_{ji}$ satisfies $(ZY)^2=0$. Consequently $Y$ pairs to zero with the entire annihilator and lies in $A_{ij}$.

In each $V_i$ intersect its two large spaces and sum its two small spaces. Inside the intersection take a complement $W_i$ to its intersection with that sum. Extend the sum to a complement $U_i$ of $W_i$. We have $\dim U_i=O(L/(fm))$. When $L$ is below a sufficiently small fixed multiple of $fm^2$ all three $W_i$ are nonzero. All cross-block elementary matrices between the $W_i$ now belong to $J$ and fix the $U_i$.

Commuting two cross-block matrices through a third coordinate outside the block gives each within-block elementary matrix. The elementary matrices generate the special linear group by row elimination. Indeed two scaled exchanges of determinant one give each required diagonal pair, and a scaled exchange is a product of three shears. Take $W=\bigoplus W_i$, $U=\bigoplus U_i$. For larger $L$ take $U=V$ and $W=0$, since then $m=O(L/(fm))$. Finally an element fixing both specified signs fixes $U$, preserves $W$ and has determinant one on $W$, proving the equivalence.
\end{proof}
\fi

\section{Forms and their elementary transformations}\label{sec:classical-parity}
\ifoutline\else

With a form present, a shear on one subspace has to be accompanied by a shear on its partner. The group these transformations generate depends on the form and sometimes on the characteristic. First we give two tests which detect the difference between the full and the derived orthogonal groups. The polar form of a quadratic form $P$ is
\begin{equation*}
                 B(u,v)=P(u+v)-P(u)-P(v).
\end{equation*}
All the quadratic spaces used below have nonsingular polar form. A split space of dimension $2n$ is the orthogonal sum of $n$ hyperbolic planes.

\begin{lemma}\label{lem:basics-classical-parity}
Let $P$ be such a quadratic form. On a split nonsingular summand write $s_i$ for the exchange of partners in one hyperbolic pair $e_i,f_i$, and $d_i(a)$ for scaling $e_i$ by $a\ne0$ and $f_i$ by $a^{-1}$. Both maps fix all the other pairs.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item In any characteristic $g\mapsto \rank(g-I)\bmod 2$ is a homomorphism on $O(P)$. It is unchanged by extending by the identity on an orthogonal summand. An exchange has value one.
\item In odd characteristic there is a homomorphism $O(P)\to\F_Q^\times/(\F_Q^\times)^2$ taking $d_i(a)$ to the square class of $a$, also after such an extension.
\end{enumerate}
\end{lemma}

\begin{proof}
In a split quadratic space of dimension $2n$, define the distance of two totally singular $n$-spaces by
\begin{equation*}
    \delta(X,Y)=n-\dim(X\cap Y).
\end{equation*}
If $X,Y$ meet in a hyperplane $D$, then for each such $Z$ the distances to $Z$ differ in parity. Indeed $Z=Z^\perp$ and
\begin{equation*}
    \dim(Z\cap D^\perp)=1+\dim(Z\cap D).
\end{equation*}
This follows by computing the rank of the pairing between $Z$ and $D$. The image of $Z\cap D^\perp$ in the hyperbolic plane $D^\perp/D$ is a singular line. The two possible lines are exactly $X/D,Y/D$. Hence one intersection dimension is $\dim(Z\cap D)+1$ and the other is $\dim(Z\cap D)$.

For arbitrary $X,Y$ pass to $(X\cap Y)^\perp/(X\cap Y)$. There the images of $X,Y$ are paired complementary spaces. Exchanging partners one by one gives a chain of length $\delta(X,Y)$ with successive intersections of codimension one. Lifting and applying the preceding parity test yields
\begin{equation*}
    \delta(X,Z)\equiv\delta(X,Y)+\delta(Y,Z)\pmod 2.
\end{equation*}
Apply this to the graphs of $1,g,gh$ in the orthogonal sum of $P$ with $-P$. This sum is split, since even the first graph is totally singular of half its dimension. The three distances are $\rank(g-I)$, $\rank(h-I)$ and $\rank(gh-I)$. This proves additivity. The assertions about extensions and exchanges follow by taking ranks.

For the second assertion assume the characteristic is odd. A reflection in a vector $u$ of nonzero quadratic value takes $v$ to $v-B(v,u)u/P(u)$. Reflections generate the full orthogonal group. Given a nonsingular vector $v$ and its image $w$, either $v-w$ has nonzero value or $v+w$ does since the two values sum to $4P(v)$. A reflection takes $w$ to $v$ in the first case and to $-v$ in the second. In the second case reflect again in $v$. Continue on $v^\perp$.

In the Clifford algebra defined by $u^2=P(u)$ one has $uv+vu=B(u,v)$. An orthogonal basis $e_i$ gives a basis of increasing square-free monomials in the algebra. Indeed the relations give spanning. For independence let $e_i$ act on the exterior algebra by exterior multiplication plus $P(e_i)$ times contraction by the dual basis vector. These satisfy the relations, and increasing monomials applied to $1$ give distinct exterior basis elements.

A reflection acts on vectors by $v\mapsto-uvu^{-1}$. If a product of reflections is the identity, the number of factors is even by the determinant. The product of their vectors is then an even unit commuting with every vector. Such a unit is scalar. In fact conjugation by $e_i$ negates each even monomial containing $e_i$ and fixes the other even monomials.

Multiply the element represented by this word by the product in reverse order. Reversal preserves the defining relations and fixes scalars. Thus the result is both a scalar square and the product of the quadratic values. Thus multiplying their square classes gives a well-defined homomorphism. On a hyperbolic plane with $P(xe+yf)=xy$, the product of reflections in $e+f$ and $e+af$, applying the latter first, gives $d_i(a)$. Both vectors still have the same values in the ambient form.
\end{proof}

We next work on a split space, with column coordinates $(x,y)$ in its two paired halves. Write $E_{ij}$ for the matrix with its only nonzero entry a one at $(i,j)$.

\begin{definition}\label{def:basics-classical-packets}
Use two halves of dimension $m$, with $m\Ge 5$. In orthogonal type use $P(x,y)=x^{\mathsf T}y$. In symplectic type use the alternating pairing $x^{\mathsf T}y'-y^{\mathsf T}x'$. In unitary type use the Hermitian pairing $x^*y'+y^*x'$. Write $*$ for transpose, with conjugation in unitary type. The Levi maps and two sets of shears are
\begin{equation*}
    L(A)=\begin{pmatrix}A&0\\0&A^{-*}\end{pmatrix},\quad
    X(M)=\begin{pmatrix}I&M\\0&I\end{pmatrix},\quad
    Y(M)=\begin{pmatrix}I&0\\M&I\end{pmatrix}.
\end{equation*}
Here $A^{-*}=(A^*)^{-1}$. Substitution into the forms shows that we must take $M$ alternating in orthogonal type, symmetric in symplectic type and skew-Hermitian in unitary type. An alternating matrix has zero diagonal, including in characteristic two. We use the orthogonal choice in characteristic two inside a symplectic space when a quadratic refinement has been specified. For a partition of the indices into two nonempty parts $I,J$, a \emph{linked rectangle} allows $M_{I,J}$ to vary freely. The form determines $M_{J,I}$. Both diagonal blocks are zero.
\end{definition}

\begin{lemma}\label{lem:basics-classical-linked}
Let $J$ be generated by all $L(A)$ for $A\in\SL_m(Q)$ and by the upper and lower shears for one linked rectangle. It is the full special unitary group in unitary type, the full symplectic group in odd characteristic for symplectic type, and the derived orthogonal group for the orthogonal choice. The last case includes a split quadratic refinement of an alternating form in characteristic two.

For the orthogonal choice, suppose this split space is a nonsingular summand of a larger quadratic space. Its derived orthogonal group is precisely the subgroup of the ambient derived orthogonal group fixing the perpendicular summand pointwise.
\end{lemma}

\begin{proof}
Permutation matrices with one sign adjusted to determinant one transport any ordered pair of distinct indices to any other. They give every allowed off-diagonal pair of entries, since the free entry runs over the full field. The upper shears add their parameters, and
\begin{equation*}
    L(A) X(M)L(A)^{-1}=X(AMA^*).
\end{equation*}
In symplectic type in odd characteristic, for a pair with entries $1,1$ at $(i,j),(j,i)$, take $A=I+tE_{ij}$. Subtracting the original parameter isolates diagonal entry $2t$. For the skew-Hermitian pair $1,-1$ the entry is $\bar t-t$, ranging over the trace-zero space. The lower calculation uses $A^{-*}$ in place of $A$, which ranges over the same special linear group. Thus $J$ contains every allowed shear in both directions.

The group is perfect. Every $L(A)$ with $A\in\SL_m(Q)$ lies in $J^\prime$ by perfection of $\SL_m(Q)$. For a parameter supported on $(i,j),(j,i)$ and $k$ distinct from $i,j$, the commutator of $L(I+tE_{ki})$ with $X(M)$ has parameter supported on $(k,j),(j,k)$ with free entry $tM_{ij}$. This gives every off-diagonal pair in $J^\prime$. The diagonal calculation puts every allowed diagonal generator in $J^\prime$. The lower shears obey the same relations.

For symplectic groups in odd characteristic and for unitary groups take a nonzero allowed diagonal entry $a$. On pair $i$ we obtain
\begin{equation*}
    X(aE_{ii})Y(-a^{-1}E_{ii})X(aE_{ii})
       =\begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix}.
\end{equation*}
Taking the product of one such exchange with the inverse of another supplies the missing Levi determinants. In the unitary group a Levi element has determinant one on the full space exactly when $\det A$ lies in the fixed field, and that field's nonzero scalars are ratios of nonzero trace-zero elements. In the symplectic case all determinants on the first half are available. A block upper triangular isometry factors into this Levi and a shear by direct substitution in the form. We have obtained the stabilizer of the first half.

Let $U$ be the image of the first half under an arbitrary isometry of the group being considered. Use $L(A)$ to make the second projection of $U$ a coordinate space. We can choose $\det A=1$ since a diagonal matrix preserves a coordinate space. Its annihilator in the first half is exactly the intersection with the first half, by the dimension formula and isotropy. Modulo that intersection $U$ is the graph of a map from the projected coordinates to their first partners. Isotropy gives exactly the allowed shear condition there. Extend by zero and clear this map by a shear. The exchanges just obtained send the result to the first half. This proves the two full-group assertions.

For a split quadratic space the graph condition includes zero diagonal, by singularity on the coordinate vectors. The same graph reduction still applies. Adjoining single-pair exchanges $s_i$ and scalings $d_i(a)$ as in Lemma~\ref{lem:basics-classical-parity} therefore generates the full orthogonal group. The subgroup $J$ is normal there. Indeed its elementary generators are all linked additions of one basis vector to another from a different pair, with the opposite addition of the partners forced by the form. Exchanges permute these types and scalings change their parameters.

The quotient is abelian. Two scalings of the same parameter on different pairs have the same class by the Levi. The exchanges have the same class by conjugation with even permutations of the pairs. Maps supported on distinct pairs commute, so the scaling and exchange classes commute as well. By perfection $J=O(P)'$.

For the assertion about the ambient group, a class on the summand is represented by at most one exchange and one scaling. Conjugating a scaling by the exchange inverts it, so every square scaling lies in $J$. A scaling has rank parity zero. In even characteristic every field element is a square. In either characteristic the first invariant in Lemma~\ref{lem:basics-classical-parity} excludes an odd exchange from the ambient derived group. In odd characteristic the second excludes a nonsquare scaling. Conversely all commutators on this summand extend by the identity to commutators on the ambient space. This proves the assertion.
\end{proof}
\fi

\section{A vector for the orthogonal subgroup}\label{sec:classical-orientation}
\ifoutline\else

Let $P$ be split in characteristic two. Preserving its polar form $B$ does not force preservation of $P$, and fixing $P$ still allows a single exchange of partners. We encode both the form and a choice between the two cosets of $O(P)'$ by one vector. This will allow us to use only linear actions in constructing the frame.

\begin{lemma}\label{lem:basics-classical-orientation}
Let the characteristic be two and $\dim V=2m$ with $m\Ge5$. For a split quadratic form $P$ on $V$ with polar form $B$, the symplectic group of $B$ has a linear action on a space of dimension $\dim V+2$ with a vector whose stabilizer is $O(P)'$. Matrices for this action are computable in polynomial time in the dimension and field size.
\end{lemma}

\begin{proof}
Define $c_g\in V$ by
\begin{equation*}
    B(ga,c_g)^2=P(ga)+P(a)
    \quad\text{for all }a\in V.
\end{equation*}
The right side has zero polar form and its square root is linear over this perfect field. Nonsingularity gives a unique $c_g$. Comparing the values at $gha$, $ha$ and $a$ gives
\begin{equation}\label{eq:quadratic-cocycle}
                         c_{gh}=g c_h+c_g .
\end{equation}

We need a solution of $t^2+t=P(c_g)$. Use $\chi(x)=(-1)^{\Tr(x)}$ with absolute trace and put $S=\sum_{a\in V}\chi(P(a))$. Summing first over the second half gives $S=Q^m$, since the inner sum vanishes unless the first coordinate vector is zero. By $\chi(z^2)=\chi(z)$,
\begin{equation*}
   S=\sum_{a\in V}\chi\bigl(P(ga)+B(ga,c_g)\bigr)
    =\chi(P(c_g))\sum_{a\in V}\chi\bigl(P(ga+c_g)\bigr)=\chi(P(c_g))S.
\end{equation*}
Thus $P(c_g)$ has trace zero. The additive map $t\mapsto t^2+t$ has kernel of order two and image the trace kernel.

For each of the two solutions put
\begin{equation*}
    T_{g,t}(a,u,w)=
    \bigl(ga+c_g w,\ u+B(ga,c_g)+tw,\ w\bigr).
\end{equation*}
Substitution in $P(a)+u^2+uw$ cancels the two occurrences each of $B(ga,c_g)^2$ and $B(ga,c_g)w$, leaving the coefficient $P(c_g)+t^2+t=0$ of $w^2$. By \eqref{eq:quadratic-cocycle} and bilinearity,
\begin{equation*}
         T_{g,t}T_{h,s}=T_{gh,t+s+B(gc_h,c_g)} .
\end{equation*}
The new parameter solves the equation for $gh$ since the product preserves the form.

The two choices over $g$ differ by the shear $(u,w)\mapsto(u+w,w)$ of odd rank parity relative to the identity. The polar form on the enlarged space is nonsingular. By Lemma~\ref{lem:basics-classical-parity} exactly one choice is even, and the product law makes the even lift a homomorphism. Fixing $(0,0,1)$ forces $c_g=0$ and $t=0$. This means precisely that $g$ preserves $P$ and has even rank parity. In the split space the even group is $O(P)^\prime$, by the calculation of the quotient in Lemma~\ref{lem:basics-classical-linked}. The displayed computations use linear equations, a field search and a rank calculation.
\end{proof}
\fi

\section{Frames for one group and for a product}\label{sec:classical-frame}
\ifoutline\else

We now return to a subgroup of index $b$. A list of vectors with stabilizer in this subgroup gives an equivariant map onto the coset space. We bound the length of the list in prime-field coordinates. This allows us to sum costs even if the fields of definition differ.

\begin{definition}\label{def:basics-classical-frame}
Let $C$ be a natural group of sufficiently large dimension. An empty frame leaves the full group. We also allow a full basis, leaving the trivial group. For other frames use a decomposition with a large supported summand $W$ and a complement $U$. A linear frame names an ordered basis of $U$ and the corresponding ordered dual basis on $U$ vanishing on $W$. For a form we take $W$ split and $U=W^\perp$, and name an ordered basis of $U$.

In symplectic type in characteristic two choose a split quadratic refinement, split also on the two summands, and include the vector of Lemma~\ref{lem:basics-classical-orientation} for this refinement. This additional vector is required only for the frames other than the empty frame and the full basis. The \emph{cost} is the sum of the prime dimensions of the named vector spaces, once per named vector or covector. Thus a single vector over the full matrix field in dimension $d$ costs $fd$. A product frame is the concatenation of the frames on its factors.
\end{definition}

\begin{lemma}\label{lem:basics-classical-single-frame}
If $H\Le C$ has index $b$, then there is a frame of cost $O(\log_p b)$ whose pointwise stabilizer is perfect and lies in $H$. It can be chosen with
\begin{equation*}
    \dim U=O\Bigl(\frac{\log_Q b}{d}\Bigr).
\end{equation*}
Here the empty frame has $U=0$ and the full basis has $U=V$. If $H$ is proper then $d\log Q=O(\log b)$.
\end{lemma}

\begin{proof}
For $H=C$ take the empty frame. A proper $H$ has proper image in $T$. Indeed if $C=H Z(C)$ then $C=C'\Le H$. Use Lemma~\ref{lem:basics-classical-minimum} to deduce $d\log Q=O(\log b)$. Write $\lambda=(\log_Q b)/d$. Thus $1=O(\lambda)$ for $H<C$. If $\lambda$ is at least a fixed small positive multiple of $d$, a full basis costs $fd^2=O(\log_p b)$ and suffices. For smaller $\lambda$ in linear type use Lemma~\ref{lem:basics-classical-support} and list the two bases at cost $2fd\dim U=O(\log_p b)$. We may assume the remaining ranks exceed every fixed minimum in Lemma~\ref{lem:basics-classical-linked} by taking the multiple sufficiently small and the original dimension sufficiently large.

For a form choose hyperbolic halves $E,F$ with their natural pairing and an anisotropic remainder of dimension at most two. For a symplectic group in even characteristic choose the split quadratic form on these pairs for the calculation. Divide the pairs into two parts of nearly equal size, writing $E=E_1\oplus E_2$ and $F=F_1\oplus F_2$.

Use one special linear group on $E$ and one on $E_1\oplus F_2$, acting on the opposite spaces by the paired rule. For the second group use partners $F_1\oplus E_2$ with a minus on the exchanged partners for the alternating pairing. These maps preserve the respective forms and belong to the required group by perfection. The two choices let us obtain the linked rectangle of Definition~\ref{def:basics-classical-packets} from ordinary shears, as in Figure~\ref{fig:halves}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
  block/.style={draw=Ink!80,minimum width=20mm, minimum height=7mm,
                rectangle,inner sep=0pt,fill=white},
  marked/.style={block,fill=Accent!15},
  link/.style={draw=Ink!48,line width=.5pt,densely dashed},
  transfer/.style={gi arrow,line width=.8pt}]
  \begin{scope}
    \draw[link] (0,0) -- (0,-1.7) (2.3,0) -- (2.3,-1.7);
    \node[marked] at (0,0) {$E_1$};
    \node[marked] at (2.3,0) {$E_2$};
    \node[block] at (0,-1.7) {$F_1$};
    \node[block] at (2.3,-1.7) {$F_2$};
    \node at (1.15,.94) {$\SL(E_1\oplus E_2)$};
    \draw[gi arrow] (1.85,.36) to[bend right=18] (.45,.36);
    \draw[gi arrow] (.45,-2.07) to[bend right=18] (1.85,-2.07);
  \end{scope}
  \begin{scope}[xshift=66mm]
    \draw[link] (0,0) -- (0,-1.7) (2.3,0) -- (2.3,-1.7);
    \node[marked] at (0,0) {$E_1$};
    \node[block] at (2.3,0) {$E_2$};
    \node[block] at (0,-1.7) {$F_1$};
    \node[marked] at (2.3,-1.7) {$F_2$};
    \node at (1.15,.94) {$\SL(E_1\oplus F_2)$};
    \draw[transfer] (.48,-1.34) -- (1.82,-.36);
    \draw[transfer,preaction={draw=white,line width=3pt,-}] (1.82,-1.34) -- (.48,-.36);
  \end{scope}
\end{tikzpicture}

\caption{The first half is shaded. Vertical lines pair summands. Each elementary addition forces one on the partners. On the right the arrows go from $F_2$ to $E_1$ and from $F_1$ to $E_2$.}
\label{fig:halves}
\end{figure}

Each intersection with $H$ has index at most $b$. Apply Lemma~\ref{lem:basics-classical-support} on both of these half spaces. In each of the four quarters there are two restrictions to impose, one from each application. If the quarter is in the first half of that application intersect it with the retained space. On the partner side intersect with the annihilator of the omitted part. Each restriction costs codimension $O(\lambda)$ because the half dimensions are $\Theta(d)$.

Within each original pair of quarters the restricted pairing has rank at least the quarter dimension minus the sum of the two codimension losses. Choose complements to its two radicals. The resulting spaces $E_i^\circ,F_i^\circ$ are perfectly paired. Let $W$ be their total direct sum. We have $\dim W^\perp=O(1+\lambda)=O(\lambda)$. Both full special linear groups on the two smaller mixed choices of halves now lie in $H$ with support $W$. To see this for either choice of halves, let $A$ be the omitted part in the first half in the corresponding application of Lemma~\ref{lem:basics-classical-support}. The new first half is contained in the old retained part, and its chosen partners annihilate $A$. Inside the original first half, the annihilator of the chosen partners contains $A$ and is a complement to the new first half. Extending determinant-one maps by the identity on this complement gives elements of the earlier supported special linear group. Their action on the opposite half is the paired action, trivial on the annihilator of the new first half.

The second of these groups gives the linked off-diagonal additions across the two parts, in both directions. For instance a shear from $F_2^\circ$ to $E_1^\circ$ has its other entry from $F_1^\circ$ to $E_2^\circ$, with the partner sign and conjugation forced by the form. The reverse shear gives the lower rectangle. Thus Lemma~\ref{lem:basics-classical-linked} supplies the full supported perfect group, using the split quadratic form in the symplectic case in characteristic two.

For the latter case the refinement on $W$ extends by the original split refinement on $W^\perp$. By Lemma~\ref{lem:basics-classical-orientation} the additional vector and the complement basis impose exactly the supported derived orthogonal group. In orthogonal type use the summand assertion of Lemma~\ref{lem:basics-classical-linked}. In unitary type the determinant condition restricts to the same condition on $W$, and in symplectic type in odd characteristic there is no determinant restriction to add.

The complement entries cost $O(fd\lambda)=O(\log_p b)$. An extra orientation entry costs $f(d+2)$, absorbed by the bound for a proper $H$. This proves the claim.
\end{proof}

There is a difficulty in passing to a product. A diagonal group in $C\times C$ projects onto both factors, although a nonidentity transformation supported on one factor alone never belongs to it. We isolate the two projection chains used in the product argument of \citet[Appendix~B]{HJSub26}. They will also apply to groups for which we have no natural representation.

\begin{lemma}\label{lem:two-projections}
Let $H$ have index $b$ in a product $\prod_{i=1}^s C_i$ of finite groups. Let $A_i$ be the projection to $C_i$ of the elements of $H$ trivial on all earlier factors, and $B_i$ the corresponding projection with the later factors trivial. With $D_i=A_i\cap B_i$,
\begin{equation}\label{eq:projections}
    \prod_i[C_i:A_i]=\prod_i[C_i:B_i]=b,\qquad
    \prod_i[C_i:D_i]\Le b^2,\qquad D_i'\Le H\cap C_i .
\end{equation}
Here we identify $C_i$ with the subgroup supported at $i$. In particular any perfect subgroup of $D_i$ occurs in $H$ on that factor alone.
\end{lemma}

\begin{proof}
Take the kernel in $H$ on the first coordinate, then on the first two, and continue. The orders of the consecutive quotients are $|A_i|$, so $\prod_i|A_i|=|H|$. The reverse order gives the same equality with $B_i$. The map taking a coset of $D_i$ to the two cosets of $A_i,B_i$ is injective, proving the index inequality. For $a,a'\in D_i$, lift $a$ with all earlier components trivial and $a'$ with all later components trivial. At any other coordinate at least one lift is trivial. Their commutator therefore gives $[a,a']$ supported at $i$ in $H$. This proves the last inclusion, and every perfect subgroup of $D_i$ lies in its derived group.
\end{proof}

For the diagonal in $C\times C$ we have $A_1=B_2=C$, $A_2=B_1=1$, so equality can hold in the index bound of \eqref{eq:projections}. We will use $D_i$ in an existence argument only. Computing the intersection of the projections would be an additional algorithmic problem.

\begin{lemma}\label{lem:basics-classical-frames}
Let $C_i$ be natural perfect groups of sufficiently large dimensions $d_i$ over fields of sizes $Q_i=p^{f_i}$, all of the same characteristic. For any subgroup $H\Le G=\prod_i C_i$ of index $b$ there is a product frame of cost $O(\log_p b)$ with perfect stabilizer inside $H$. Moreover
\begin{equation*}
    \sum_{C_i\not\Le H} f_i d_i=O(\log_p b).
\end{equation*}
Given generators of $G$ acting on the natural spaces and transitively on $b$ points with a point of stabilizer $H$ specified, we can construct such a frame $F$ and the equivariant map $gF\mapsto gH$ in time polynomial in $b$ and the input size. These assertions also apply after pulling back the action from any central quotient.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:two-projections} to $H$. In $D_i$ use Lemma~\ref{lem:basics-classical-single-frame} to find a perfect stabilizer of cost $O(\log_p[C_i:D_i])$. Each acts on its own factor in $H$, so their product lies in $H$. Their costs sum to $O(\log_p b)$ by \eqref{eq:projections}. Moreover if $C_i\not\Le H$ then $D_i<C_i$, so $f_i d_i=O(\log_p[C_i:D_i])$. This proves the two bounds.

For the construction one need never form the $D_i$. First obtain the pure actions on the $b$ points. If $b<5$ every factor acts trivially by perfection. Otherwise a factor acting nontrivially has a proper point stabilizer, which projects properly modulo its center. Thus $\mu(T_i)\Le b$, where $T_i=C_i/Z(C_i)$. By \eqref{eq:row-degree}, $q_0^{j-1}-1\Le b$, $j\Ge(d_i-2)/2$ and $Q_i\Le q_0^2$. Hence
\begin{equation*}
    Q_i^{d_i}\Le (b+1)^{2d_i/(j-1)}\Le b^8,
\end{equation*}
for $d_i\Ge16$ and $b\Ge5$, since $2d_i/(j-1)\Le16/3$ and $b+1\Le b^{3/2}$. Omit all larger vector domains. Each omitted pure factor acts trivially on the $b$ points.

If only mixed generators were given, represent the group on these points and the disjoint union of the remaining vector domains. For each retained factor take the pointwise kernel on the other vector domains by Proposition~\ref{thm:basics-groups-operations}. Its action on that factor and the $b$ points is exactly the required pure action. All these domains have polynomial size. Now check which pure factors fix the base point. On the others search the frames in order of cost, separately by factor. Enumerate vectors or covectors and test the direct sum or nonsingular complement conditions.

In symplectic type in characteristic two the required refinements are among the $Q_i^{d_i}$ quadratic forms with the specified polar form, since their differences are squares of linear forms. The split condition can be tested by successively finding singular pairs and taking perpendicular complements. A search through all vectors in the current natural space suffices. One can also fix the original split refinement in Lemma~\ref{lem:basics-classical-single-frame} throughout.

For any one prescribed shape of prime cost $c_i$ the array of tuples has at most $p^{c_i}$ entries. There are $d_i+1$ possible values of $\dim U$ and a bounded number of frame types. The length is at most $2d_i$, including both lists in a linear frame. For each candidate compute its orbit and stabilizer by generator traversal and Schreier generators, acting in parallel on the given $b$ points. Test whether the stabilizer fixes the base point. For a full basis this test is automatic. For a form require a split remaining part of the stated large dimension, or use the full basis. In linear type require the same dimension lower bound on the complement for a partial frame. These tests ensure perfection by Lemma~\ref{lem:basics-classical-linked}, Lemma~\ref{lem:basics-classical-orientation} and the natural group conditions.

For each factor the search stops no later than its existence bound for $D_i$. The sum of those bounds is $O(\log_p b)$, and every used nonempty factor already satisfies $Q_i^{d_i}\Le b^{O(1)}$. Unused factors require no field search. The final orbit has size at most the product of the $p^{c_i}$, hence is polynomial in $b$. Propagating the base point together with the frame computes the stated map, well-defined by containment of stabilizers. For a quotient use precisely its original permutation action pulled back to the product, retaining the lifts of the generators.
\end{proof}
\fi

\section{Central covers and disjoint cycles}\label{sec:basics-cycles}
\ifoutline\else

Let a family of disjoint cycles act on a module in characteristic prime to their orders. Over a splitting field the cycles act simultaneously by characters. If one of these characters is nontrivial on many cycles, permuting the cycles and reversing their orientations produces many different characters. This forces the dimension to be large. We give the argument for the tests in \citet[Appendix~B]{HJSub26}.

Before applying it we must place the cycles in the group which acts on the module. In particular an orthogonal action can come from a group with an additional central involution.

\begin{definition}\label{def:basics-cycles-lifts}
Let $S_i$ be the simple quotients of the natural groups $C_i$ of sufficiently large dimensions $n_i$ over fields of sizes $Q_i$. Write $\widetilde S_i$ for the universal perfect central cover of $S_i$. A perfect central cover of a perfect group $S$ is a surjection from a perfect group onto $S$ with central kernel. The universal one admits a homomorphism over $S$ onto every such cover. The map is unique by perfection. A perfect subgroup on a supported subspace in a natural group has a \emph{lifted subgroup} in the universal group, namely the derived group of its full preimage.
\end{definition}

\begin{lemma}\label{lem:basics-cycles-covers}
Every perfect central cover of $\prod_i S_i$ is an image of $\prod_i\widetilde S_i$ over that product. If $p_i$ is the defining characteristic of $S_i$, then $Z(\widetilde S_i)$ has order prime to $p_i$ and at most $4(Q_i+1)$.

The map $\widetilde S_i\to C_i$ is an isomorphism except possibly for orthogonal type in odd characteristic, where its kernel is generated by a central involution. This involution belongs to the lift of the full supported $\Omega(W)$ for each nondegenerate subspace $W$ of dimension at least ten. Every homomorphism from a special linear group of sufficiently large dimension to the simple product lifts uniquely to its central cover. The lifts agree on common perfect subgroups where the original maps agree.
\end{lemma}

\begin{proof}
In a central cover of a perfect group, the first derived group still maps onto the perfect group and is itself perfect. In fact the cover is the product of this derived group and the central kernel, so taking commutators gives the assertion. Maps on a perfect group agreeing after projection differ by a central-valued homomorphism and hence agree. This also shows that lifts of commuting perfect subgroups commute, by fixing one lift and considering its commutators with the other lifted group. In a perfect central cover the preimage of a central subgroup is central. Indeed commutators with one of its elements are central and give a homomorphism from a perfect group.

In a perfect central cover of $\prod_i S_i$ take the derived groups of the preimages of the individual factors. They commute, map onto those factors and generate the cover when the cover is perfect, by the same argument. Apply universality to each separately.

For the universal groups and the orders of their centers use \citet[Lemma~6.3(1)--(6)]{GKKL07}, in dimensions greater than eight. In linear and unitary types the scalar orders divide $Q_i-1$ or $\sqrt{Q_i}+1$. In symplectic type the order divides two and is one in characteristic two. In orthogonal type in even characteristic the universal center is trivial. In odd characteristic its order is two in odd dimension, and $\gcd(4,Q_i^n\mp1)$ in dimension $2n$ of type $+$ or $-$ respectively. These formulas give the stated bounds.

We check the restriction of the spin involution directly to make clear which kernel is involved. Compare \citet[Lemma~6.3(7)]{GKKL07}. Work over $\F_Q$ in odd characteristic. The two reflection classes are indexed by square classes of the values, since scaling the vector leaves the reflection unchanged and equal values are conjugate by the construction in Lemma~\ref{lem:basics-classical-parity}. Each class is represented in a hyperbolic plane. The abelianization is thus generated by two involutions. The determinant and the square-class homomorphism together have image of order four, as is seen on these two classes. Their common kernel is therefore $O^\prime=\Omega$.

In the Clifford algebra of the same proof take the even products of nonsingular vectors for which the product of the quadratic values is one. They give a central cover of $\Omega$ by conjugation. In fact the square class being trivial lets us scale one vector to make the product one. The kernel of conjugation is $\{\pm 1\}$, since an even element commuting with every vector is scalar, and its product with its reverse is one. In any nondegenerate summand of dimension at least ten, choose mutually orthogonal $e_1,e_2,e_3$ of value one in three different hyperbolic planes. Then
\begin{equation*}
    [e_1 e_2,e_2 e_3]=-1.
\end{equation*}
Both lifts act on the summand and are the identity on its orthogonal complement. This places the entire kernel in the derived lift of that summand. In particular the cover of the full perfect $\Omega$ is perfect. Consequently its map to $\Omega/Z(\Omega)$ also has central kernel.

To identify this double cover with the universal one, it remains to compute the scalar center of $\Omega$. In odd dimension $-I$ has determinant $-1$. In dimension $2n$ the square class of the product of the values of an orthogonal basis is that of $(-1)^n$ in split type, and differs from it by a nonsquare in nonsplit type. Indeed an anisotropic plane with diagonal values $a,b$ has $-ab$ nonsquare.
The product of the basis reflections is $-I$. Its square class is therefore trivial exactly when $Q^n\equiv\pm1\pmod 4$ for the corresponding sign. This decides when $-I\in\Omega^\pm$. The scalar center of the natural group therefore has order one or two, and twice its order equals the universal center order given above. Universality identifies the covers and proves the restriction assertion.

Finally, given a map from a large special linear group, pull back the central extension and take the derived group of the pullback. By the observation at the beginning of this proof the derived preimage over the special linear group gives a perfect central cover of the projective group. Its universal group is already the special linear group, forcing the derived preimage to map isomorphically onto it. Uniqueness gives compatibility on common perfect subgroups.
\end{proof}

We take the cycle length to be an odd prime different from the characteristic, and keep two coordinates free in each group for adjusting determinants. The parameters $P,k$ in the estimates below are numerical bounds. In particular $P$ no longer denotes a quadratic form.

\begin{definition}\label{def:basics-cycles-cycles}
Now all $S_i$ have the same defining characteristic $p$. In linear type take $m_i=n_i$ coordinate axes. For a form take the first axes of a maximal list of hyperbolic pairs, so $2m_i\Ge n_i-2$. Use $\SL_{m_i}(Q_i)$ on these axes, acting on their partners by the paired rule and trivially on the remaining space. The homomorphism to the simple factor may have a scalar kernel. Write
\begin{equation*}
    \ell=\begin{cases}3&\text{if }p\ne3,\\ 5&\text{if }p=3,\end{cases}
          \qquad a_i=\lfloor(m_i-2)/\ell\rfloor.
\end{equation*}
Choose $a_i$ disjoint cyclic permutations of length $\ell$ and reserve two of the unused axes. Use their images also in central covers by the lift in Lemma~\ref{lem:basics-cycles-covers}. A weight of this elementary abelian $\ell$-group is a character on a nonzero common eigenspace over a splitting field. Its support consists of the cycles on which it is nontrivial.
\end{definition}

\begin{lemma}\label{lem:basics-cycles-count}
The product of the cycle groups injects into the simple product. In every perfect central cover their normalizer realizes all independent inversions and all permutations of the cycles within each factor. Suppose $P\Ge2$, $\min_i a_i\Ge k/P$ and $k$ exceeds an absolute polynomial in $P$.

On a module of dimension $d$ over any field of characteristic $p$, for a group with these cycle symmetries, each weight has support at most two if $d\Le P k^{5/2}$, and at most one if $d\Le Pk$. In the first range the codimension of the fixed space of a cycle in factor $i$ is at most $2d/a_i$.
\end{lemma}

\begin{proof}
A nonidentity product acts by a nontrivial permutation of the axes of some component and is nonscalar there. Permuting the cycles and reversing any chosen cycles are permutation matrices on the axes. Correct an odd permutation by a transposition on the spare axes. These matrices are now special linear and their homomorphic lifts still realize exactly the specified operations.

Since $\ell\ne p$, all these commuting cycle matrices diagonalize over a splitting field. Consider a weight with $j_i$ nontrivial entries in factor $i$ and $j=\sum_i j_i$. All its conjugates occur and distinct characters need separate dimensions. Counting the possible supports and independently inverting the nontrivial entries gives
\begin{equation*}
    d\Ge 2^j\prod_i\binom{a_i}{j_i}.
\end{equation*}
Here inversion changes every nontrivial character of odd prime order. In particular $j\Le\log d$ for a nonzero module. Under either dimension bound, for $k$ above the polynomial lower bound this gives $j\Le\min_i a_i/2$. If $j\Ge3$, choose nonnegative integers $h_i\Le j_i$ summing to three. Monotonicity up to half and $\binom at\Ge(a/t)^t$ for $1\Le t\Le a$ give
\begin{equation*}
      \prod_i\binom{a_i}{j_i}\Ge\prod_i\binom{a_i}{h_i}
         \Ge\bigl(k/(3P)\bigr)^3>P k^{5/2}.
\end{equation*}
Thus $j\Le2$. In the smaller dimension range, using two instead of three gives $(k/(2P))^2>Pk$ and hence $j\Le1$. These comparisons hold, for example, for $k\Ge(20P)^{10}$.

The sum of the codimensions of the fixed spaces of the cycles in a single family counts the dimension of each weight space at most twice. The terms for that family are all equal by conjugation. Extension of scalars preserves matrix rank, proving the codimension assertion over the original field.
\end{proof}

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:basics-cycles-spin}
Suppose $\min_i a_i\Ge k/P$ with $k$ as in Lemma~\ref{lem:basics-cycles-count}, and $P\Ge2$. On every nonzero representation of $\prod_i\widetilde S_i$ of dimension at most $Pk^{5/2}$ in characteristic $p$ the following statements hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item We can omit the axes of at most two cycles in total, together with their partners where present, so that the product of the lifts of the full natural groups on the remaining summands fixes a nonzero vector.
\item All the spin involutions in the kernels over the natural groups act trivially. Hence a perfect central cover of the simple product with a faithful representation of the stated dimension is covered by the natural product.
\item Given the natural models and a permutation realization of the perfect central cover in \textup{(2)}, with the maps to the simple product, the covering map from $\prod_i C_i$ and lifts of generators are computable in time polynomial in the input and $\sum_i Q_i^{n_i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Over a splitting field take a weight of maximum support. By Lemma~\ref{lem:basics-cycles-count} we can omit the cycles in its support, at most two. The indicated perfect groups commute with the selected cycles, first in their matrix images and then in the cover. Indeed a central commutator with a fixed element vanishes on a perfect group. Consequently they preserve the simultaneous eigenspace $E$ on which we prescribe only the selected eigenvalues. On this nonzero space all remaining cycles act as the identity by maximality, since they are simultaneously diagonalizable there.

Each remaining summand is still of large dimension. Its lifted perfect group contains at least one unselected cycle from the original family. To see this inside the universal group, lift the special linear group on the remaining axes into that perfect group and use uniqueness in Lemma~\ref{lem:basics-cycles-covers} on this special linear group.
The cycle has noncentral image on the remaining summand. The kernel of the action of the lifted group on $E$ contains this cycle. Writing $W$ for the remaining summand, the lifted group maps onto $C(W)/Z(C(W))$ with central kernel. The image of the action kernel in this simple group is normal and contains the nonidentity image of the cycle. Hence it is the full quotient. Consequently the kernel together with the center generates the lifted group. By perfection the kernel is the whole group. Existence of a nonzero common fixed vector descends from the splitting field by linear equations.

An involution of the specified kind can occur only in odd characteristic. Its negative eigenspace is a submodule. If nonzero, apply the fixed-space argument on that submodule, with the very same degree bound. The lifted perfect group on the remaining orthogonal space contains the involution by Lemma~\ref{lem:basics-cycles-covers}. On this submodule the involution negates every vector, so a nonzero fixed vector is impossible. Applying this argument to the universal product acting through a faithful central cover kills every extra kernel. This proves the asserted factorization.

Let $C$ be the natural product and let $D$ be the given central cover. Generate their fiber product over the simple product by pairing lifts of a common generating list and adjoining the two kernels on their respective sides. This uses Proposition~\ref{thm:basics-groups-operations} with $C$ realized on the disjoint union of the vector spaces.
For the epimorphism just proved to exist, the fiber product is its graph times the central kernel on the second side. The graph is perfect. Hence the derived group is the graph, which gives the required images and preimages by constructive membership. This construction also works whenever the existence of the natural covering map has been proved by another argument.
\end{proof}

The construction in the last paragraph uses no search for a section of the central extension. It recovers the map from a group already known to cover it. Together with the frame calculation this gives two ways to work with a natural group while retaining the original permutation action.
\fi
\space%
\fi

\ifnum\LastChapter>3
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{The graph problem and permutation groups}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Primitive actions and string transport}\label{ch:width}
\ifoutline\else
Let $G$ act on $n$ positions of a string. If $G$ is small we can try all its elements. A large group may nevertheless have small enough images at successive levels of a system of blocks. The difficulty lies in a large primitive image, where no intermediate blocks are available. We shall see how to recognize the exceptional action that remains and how to continue the comparison on it.

Here we give the argument of \citet[Appendix~A]{HJSub26} for a mixture of three bounds on the nonabelian composition factors. We start with the primitive groups, then bound the number of times a simple quotient can be detected on one orbit along a chain of subgroups. The second estimate does not impose any condition on the composition factors. It will apply also to a permutation of the rows of a table, while a bound on the factors will be available only on the group acting on the columns.

For each comparison on a large alternating action we shall make one binary string comparison. We give the encoding and the parameters of this application of \citet[Proposition~4.15]{YeChuLin} in Section~\ref{sec:width-test}.
\fi

\section{Three bounds on simple factors}\label{sec:basics-primitive}
\ifoutline\else

A permutation group is \emph{primitive} if it is transitive and its only invariant partitions are the one-part and the singleton partitions. A part of an invariant partition is a \emph{block}. In a transitive group the action on the parts of a maximal proper invariant partition is primitive.

\begin{definition}\label{def:basics-primitive-mixed}
A group $G$ has \emph{mixed parameters} $D\Ge6$, $M\Ge2$, $R\Ge1$ if each nonabelian composition factor satisfies at least one of the following conditions.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item It embeds in $\Sym(D)$.
\item Its order is at most $M$.
\item It is a section of a finite matrix group over some field in dimension at most $R$.
\end{enumerate}
The corresponding bound on the \emph{mixed width} is
\begin{equation}\label{eq:mixed-width}
                 h=\log(D+2)+\sqrt{\log(M+2)}+R .
\end{equation}
For any finite group $G$ let $a(G)$ be the largest $d\Ge5$ for which $\Alt(d)$ is a section of $G$, or zero if no such $d$ exists.
\end{definition}

The choice among the three conditions can vary from factor to factor. Even the fields in the third condition can differ. An assertion about width in an action concerns the image in that action.

\begin{lemma}\label{lem:basics-primitive-heredity}
Mixed parameters are preserved under taking sections and under extensions with the same parameters. There is an integer
\begin{equation*}
    L=O(D+\log(M+2)+R),\qquad L\Ge6,
\end{equation*}
such that $a(G)\Le L$ for every group with these parameters. Consequently $\log L=O(h)$, and a permutation group of degree $s\Ge1$ with these parameters has order at most $L^{s-1}$.
\end{lemma}

\begin{proof}
Intersect any composition series with a subgroup and take images in the desired quotient. Refining shows that each simple factor occurs as a section of a single original factor. The permutation bound passes to such factors by Proposition~\ref{thm:basics-groups-operations} on the degree-$D$ group. The order and matrix bounds pass by monotonicity of order and transitivity of taking sections. Concatenating series gives the extension assertion.

Apply heredity to an alternating section of degree $u$. Its order is $u!/2$. The first alternative gives $u\Le D$ by order and the second gives $u=O(\log(M+2))$. In the matrix alternative choose $\ell=3$ outside characteristic three and $\ell=2$ in characteristic three. Disjoint triples or disjoint double transpositions give an elementary abelian $\ell$-subgroup of rank at least $\lfloor u/4\rfloor$. A Sylow $\ell$-subgroup of its preimage in a subgroup of the matrix group maps onto it.

A finite $\ell$-group acting linearly in characteristic different from $\ell$ admits a basis over an algebraic closure in which every element permutes the basis vectors up to scalars. Indeed decompose into irreducibles and use induction on the group order for the faithful image on each one. The abelian case is diagonal. Otherwise adjoin to the center a noncentral element central modulo the center.
The resulting normal abelian subgroup has more than one weight because the action is faithful. Its weight spaces are permuted transitively and the stabilizer of one acts irreducibly on it. A proper invariant subspace there would translate to a proper invariant direct sum. The stabilizer has smaller order. Choose a monomial basis by induction and translate it to the other weight spaces. The resulting basis is monomial for the whole group.

In dimension $r\Le R$ the diagonal kernel needs at most $r$ generators as a subgroup of a product of $r$ cyclic $\ell$-groups. The permutation image has order dividing $r!$ and is an $\ell$-group. Lifting generators and adjoining the diagonal kernel shows that its original group has a generating set of size at most
\begin{equation*}
           r+\sum_{j\Ge1}\lfloor r/\ell^j\rfloor\Le r+r/(\ell-1).
\end{equation*}
This bounds the rank of the elementary abelian quotient, proving $u=O(r)$.

These bounds give $L$, with $\log L=O(h)$ by \eqref{eq:mixed-width}. Since all alternating composition factors are sections and $L\Ge6$, the order estimate follows from \citet[version~3, Lemma~2.2]{GNS23}.
\end{proof}

\begin{lemma}\label{lem:basics-primitive-classical-size}
A large classical simple section of natural dimension $d$ in a group of width $h$ satisfies $d=O(h)$. Every nonalternating nonabelian simple section $S$ of that group with a faithful action of degree $v$ satisfies
\begin{equation*}
    \log |S|=O(h\log v).
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:basics-primitive-heredity} the simple section satisfies one of the three bounds. Use the order and degree estimates of Lemma~\ref{lem:basics-classical-minimum}. For the first alternative in the width definition $d=O(\log D)$, and for the second $d=O(\sqrt{\log M})$. For the third, the simple group contains an alternating group on $\lfloor d/3\rfloor$ letters, once $d$ exceeds an absolute constant. Use even permutations on that many coordinates or hyperbolic pairs, fixing the remaining ones. They have trivial scalar intersection. Apply the matrix part of the alternating bound to this section. It gives $d=O(R)$.

For the order assertion, apply Lemma~\ref{lem:basics-classical-replacement} at degree $v$. In the list case the log order is at most $128\log v$. In a large model $|S|\Le Q^{d^2}$ and $d\log Q\Le 2\log v$ give the result.
\end{proof}
\fi

\section{Primitive actions and subset coordinates}\label{sec:width-structure}
\ifoutline\else

Let $P$ be a primitive permutation group. A nonidentity normal subgroup is transitive, since its orbits form an invariant partition. A minimal such subgroup is characteristically simple, hence either elementary abelian or a product of isomorphic nonabelian simple groups. Indeed, the automorphic images of a minimal normal subgroup of a characteristically simple group generate it. Distinct ones commute and we may successively choose those having trivial intersection with the product so far. Each chosen factor must be simple, since its normal subgroups are then normal in the whole product.

The \emph{socle} $\soc(P)$ is generated by all the minimal nonidentity normal subgroups. We call a group \emph{almost simple} if it lies between a nonabelian simple group $T$, acting by inner automorphisms, and $\Aut(T)$. We first describe the coordinates supplied by a nonabelian minimal normal subgroup.

\begin{lemma}\label{lem:basics-primitive-structure}
Suppose $P$ is primitive of degree $b$ and $N=T^j$ is a nonabelian minimal normal subgroup with $T$ simple. Either $b\Ge |T|^{j/2}$ or the domain can be identified with a product of $j$ coset spaces of $T$ of equal size. In the product case, the $j$ factors act independently on their own coordinates and $P$ permutes the coordinates with the stabilizer of each coordinate inducing an almost simple primitive group on it.
\end{lemma}

\begin{proof}
The $N$-orbits are a $P$-invariant partition. Hence $N$ is transitive. For a point $z$, the stabilizer $P_z$ permutes the factors transitively because $N$ is minimal normal and $P=NP_z$. Therefore the projections of $N_z$ to the factors are either all full or all proper. A regular $N$ gives $b=|T|^j$.

Suppose all projections are full. A subdirect product of nonabelian simple groups is a product of diagonal groups on disjoint sets of factors. Indeed on adding a last factor its pure kernel is normal in that factor, hence full or trivial. In the trivial case we have the graph of a surjection from the previous product. Its factor images commute and are normal in the target, so exactly one simple direct factor supplies an isomorphism. This proves the description by induction. No singleton part can occur since a full direct factor in $N_z$ would fix every point by transitivity and normality in $N$. Thus $|N_z|\Le |T|^{j/2}$.

In the remaining case we may assume that $N$ is nonregular. For proper projections $H_i$ the product $H=\prod H_i$ contains $N_z$ and is normalized by $P_z$. If $N_z<H$ then $P_z<HP_z<P$, since $(HP_z)\cap N=H<N$. This contradicts maximality of a point stabilizer in a primitive action. Hence the points identify with $\prod_i T/H_i$. Each coordinate is intrinsically the orbit set of the product of the other factors, so $P$ acts on these coordinates by compatible bijections.

Transitivity on the factors and $N_z\ne1$ show that the $H_i$ are nontrivial. Their normalizers cannot be larger, since their product would give the same forbidden intermediate subgroup and $T$ is simple. The centralizer of $T$ in one coordinate is therefore trivial. Indeed an equivariant map is determined by the image of $H_i$, which must be fixed by $H_i$. Thus the coordinate group embeds by conjugation in $\Aut(T)$ and contains $T$. An invariant partition for this induced group transports unambiguously to the other coordinates, since any two choices of transport differ by a member of the coordinate stabilizer. The product of these partitions would be $P$-invariant, which rules out an intermediate partition. This proves the assertion.
\end{proof}

An action with a \emph{base} of size $c$, a list of $c$ points whose pointwise stabilizer is trivial, has order at most $b^c$ in degree $b$. In the affine case we use a theorem bounding this size. In the nonabelian case the large images left to handle arise from actions on subsets. We need to find the letter sets for these actions efficiently.

\begin{lemma}\label{lem:basics-primitive-dichotomy}
For a primitive group $P$ of degree $b\Ge2$ with mixed width $h$, either $|P|\Le b^{C_0 h}$, or there are integers $q,j,r$ with
\begin{equation*}
    q_0<q\Le L,\qquad j\Ge1,\qquad
    1\Le r<q/2,\qquad q>4\log\binom qr,
\end{equation*}
and an identification of the domain with the Cartesian product of $j$ sets of $r$-subsets of $q$ letters. The group acts by permuting the coordinates and applying bijections of their letter sets. In this identification
\begin{equation*}
    \soc(P)=\Alt(q)^j,\qquad
                 [P:\soc(P)]\Le 2^j L^{j-1}.
\end{equation*}
Here $L$ is as in Lemma~\ref{lem:basics-primitive-heredity} and $q_0$ can be any sufficiently large fixed integer by adjusting $C_0$. One can search for and verify the second alternative in deterministic polynomial time. If the search fails one can enumerate the group in time $b^{O(h)}$ times a polynomial in its description length. The search need not know $h$.
\end{lemma}

\begin{proof}
If an abelian minimal normal subgroup exists, it is regular, since it is transitive and abelian. It is elementary abelian. A point stabilizer acts on it by automorphisms, faithfully since an automorphism of this permutation action fixing one point and commuting with all translations is trivial. This linear action is irreducible because a proper invariant subspace would give a block system.

If the point stabilizer is primitive as a linear group, use the affine alternatives of \citet[version~3, Theorem~3.2]{GNS23}. Here linear primitivity excludes a decomposition into several nonzero summands permuted by the group. The base size of the affine action is bounded by a constant, or bounded linearly in the dimension of a classical quasisimple subgroup, or logarithmically in the degree of an alternating subgroup. These bounds are all $O(h)$ by Lemma~\ref{lem:basics-primitive-classical-size} and Lemma~\ref{lem:basics-primitive-heredity}, since the corresponding simple quotients are sections. The possible ordered images of a base bound the order by $b^{O(h)}$.

If the linear action is imprimitive, choose a transitive system of direct summands of smallest possible dimension. Its group on a summand is irreducible and primitive linear, by translating an invariant subspace or a finer system over all the summands. Adjoin the translations on each summand to its induced group. Each resulting affine group is primitive and satisfies the original mixed bounds by heredity and extension. The kernel on the names of the summands embeds in the product of the induced linear groups. The product of the degree contributions is $b$. The permutation image on the $i$ summands contributes at most $L^{i-1}$, and $i\Le\log b$. This proves the same order bound.

Otherwise choose a nonabelian minimal normal subgroup $T^j$. Its centralizer has order at most $b$ by transitivity. The action by automorphisms on $T^j$ has order at most $|\Aut(T)|^j L^{j-1}$, using the degree-$j$ order bound on the permutation of the factors. If $b\Ge |T|^{j/2}$ this gives $b^{O(h)}$ by Lemma~\ref{lem:basics-classical-outer}, since $|\Aut(T)|\Le |T|^{O(1)}$ and $j\Le2\log b$. In the remaining case Lemma~\ref{lem:basics-primitive-structure} supplies primitive coordinate actions of equal degree $v$ with $v^j=b$. For nonalternating $T$ each has order at most $v^{O(h)}$ by Lemma~\ref{lem:basics-primitive-classical-size} and the same outer bound. Multiplying these estimates and $L^{j-1}$ works as before.

For $T=\Alt(q)$, bounded $q$ is harmless. Take $q>\max(q_0,6)$. The primitive coordinate group has socle $T$ and embeds in $\Aut(T)=\Sym(q)$ by Lemma~\ref{lem:basics-primitive-structure} and Lemma~\ref{lem:basics-classical-outer}. In particular each composition factor embeds in $\Sym(q)$. Thus we can apply the type II alternative of \citet[version~3, Lemma~3.7]{GNS23} with parameter $q$. It gives order at most $v^{O(\log q)}$, or the action of the socle on $r$-subsets of a set of size $q$ for $1\Le r\Le q/2$. In the second case the letter count is forced by the order of $T$. In the first case we can again multiply the coordinate bounds and $L^{j-1}$, since $q\Le L$ and $\log L=O(h)$.

In the subset case $r=q/2$ would give two cosets fixed by a point stabilizer of $T$, contradicting its self-normalization in Lemma~\ref{lem:basics-primitive-structure}. When $q\Le4\log v$ use $\log(q!)\Le4\log v\log q=O(h\log v)$. Otherwise we have the claimed product action. Its socle is $T^j$, since any other minimal normal subgroup would centralize it and the coordinate centralizers are trivial. The natural action of each coordinate group on the letters induces its action on the subsets. Indeed both actions on subsets give the prescribed conjugations on $T$, and the centralizer of $T$ in this action is trivial. The bound on the coordinate permutation group and the index at most two on the letters in each coordinate give the claimed index.

For the search use Proposition~\ref{thm:basics-groups-operations} to compute the radical and minimal normal subgroups in the radical-free case. If the radical is nontrivial there is an abelian minimal normal subgroup, already treated. In the product case the orbits of all other factors give each coordinate. Obtain the natural actions by Lemma~\ref{lem:basics-classical-alternating}.
The stabilizer in $T$ of a coordinate point in the subset action has a unique shorter orbit on the $q$ letters, namely that subset. Thus we can recover a subset at each point. We call the resulting identification, with the letter maps, a \emph{chart}. Check the bijections and all generator actions, using the induced isomorphisms between simple factors to transport the letters. The index and alternating cap estimates are consequences for every verified chart of the indicated shape. If the search does not give such a chart the order bound applies.
\end{proof}
\fi

\section{Quotients visible on an orbit}\label{sec:width-budget}
\ifoutline\else

Consider a descending chain of subgroups. The orbit of a point shrinks at most $\log b$ times by a factor of two if it starts with $b$ points. This observation misses a restriction to a normal subgroup which is still transitive. For example, take $G=V\rtimes\SL_3(2)$ on $V=\F_2^3$ and restrict to the translations. No point orbit has changed, but the faithful action has lost a nonabelian simple quotient. We now bound the total loss of this kind on a given orbit.

\begin{definition}\label{def:basics-primitive-budget}
Fix an integer $\kappa\Ge12$. In a descending subgroup chain starting at $J$ we call a step $U\triangleright V$ with nonabelian simple quotient $S$ \emph{visible at $z$} if $V$ is transitive on $Uz$ and contains the pointwise kernel of $U$ on $Uz$. Other steps can be arbitrary restrictions. For a weight $\omega$ let $\sigma_\omega(J,z)$ be the maximum sum of the weights of all visible steps, over all such chains. Use
\begin{equation*}
    \omega_1(S)=
     \begin{cases}
       d& S\simeq \Alt(d),\ d\Ge\kappa,\\
       0&\text{otherwise},
     \end{cases}
       \qquad \omega_2(S)=\log |S|.
\end{equation*}
Write $\sigma=\sigma_{\omega_1}$. Independently, $a_\kappa(J)$ is the maximum number of normal steps with quotient $\Alt(\kappa)$ along any descending subgroup chain, with no point or transitivity condition. It is nonincreasing on sections by lifting chains, and decreases by at least one at such a normal step.
\end{definition}

\begin{lemma}\label{lem:basics-primitive-localization}
For either weight, $\sigma_\omega(J,z)$ is unchanged by passing to the faithful image of $J$ on $Jz$. It is nonincreasing on restriction to a subgroup and drops by at least $\omega(U/V)$ at a step $U\triangleright V$ visible at $z$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item If $Jz$ has an invariant block system, let $D$ be the block containing $z$. The sum of the two maxima, for the action on blocks at $D$ and for the action of the set stabilizer $J_D$ on $D$ at $z$, bounds $\sigma_\omega(J,z)$.
\item Suppose $J$ acts on a Cartesian product by permuting $s$ coordinates and mapping entries by bijections. Sum the maxima at the entries of $z$ for the induced actions of the respective coordinate stabilizers. This sum bounds $\sigma_\omega(J,z)$ after adding $3(s-1)$ for $\omega_1$ or $\log(s!)$ for $\omega_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The pointwise kernel of $J$ on $Jz$ fixes every later orbit pointwise. At a visible step $U\triangleright V$ its intersection with $U$ lies in $V$. Projection therefore preserves the step, its quotient and the two conditions for visibility. Conversely a chain in the image lifts to the chain of full preimages. Prepending a restriction to a chain proves monotonicity, and prepending a visible step gives the weight decrease.

Fix a visible step, put $\Delta=Uz$ and let $\phi:U\to S=U/V$ be the projection. We use the following observation in both parts. If $K\triangleleft U$ maps onto $S$, then for each $K$-orbit in $\Delta$ its pointwise kernel in $K$ is killed by $\phi$. These kernels are normal in $K$ and conjugate under $U$. Thus their images are either all trivial or all equal to $S$. In the latter case their intersection also maps onto $S$. Indeed for two normal subgroups mapping onto $S$, their commutator lies in the intersection and maps onto $[S,S]=S$. Repeat over the list. But the intersection fixes $\Delta$ pointwise, a contradiction.

For the block system take $K$ to be the kernel in $U$ on the blocks meeting $\Delta$. If $\phi(K)=1$, the step is visible on the blocks, since $V$ is transitive on $\Delta$. Otherwise $K$ maps onto $S$ and lies in $U_D$. Let $B$ be the pointwise kernel of $U_D$ on $\Delta\cap D=U_Dz$. Then $[B,K]\Le K$ fixes $Kz$ pointwise. By the observation, $\phi(B)$ centralizes $S$ and so is trivial. Also $V\cap U_D$ is transitive on $\Delta\cap D$, since an element of $V$ carrying $z$ into $D$ preserves $D$. Thus the step is visible in the chain of intersections with $J_D$ acting on $D$. Summing over the two chains proves the first assertion.

For a product let $K$ be the kernel in $U$ on the coordinate names. Since $V$ is transitive on $\Delta$ we have $U=VU_z$ and $\phi(U_z)=S$. If $\phi(K\cap U_z)=1$, then $S$ occurs as a quotient at this step in the induced chain of point stabilizers on the coordinate names. These steps contribute at most $\log(s!)$ for the second weight. Write $v_\ell(m)$ for the exponent of a prime $\ell$ in $m$. For the first weight use
\begin{equation*}
       d\Le5v_3(d!/2)\quad(d\Ge\kappa),\qquad
       v_3(s!)=\sum_{i\Ge1}\lfloor s/3^i\rfloor\Le(s-1)/2 .
\end{equation*}
This gives a total of at most $3(s-1)$.

Otherwise $\phi(K\cap U_z)=S$, so in particular $\phi(K)=S$. For each $i$ let $M_i$ be the kernel in $K$ on the $i$th projection of $Kz$. Their intersection fixes $Kz$ pointwise, hence is killed by $\phi$. By the commutator argument one $M_i$ is killed. Fix such an $i$ and let $U_i$ stabilize the name $i$. If $B$ is its pointwise kernel on $U_i z_i$, then $[B,K]\Le M_i$. Again $\phi(B)$ centralizes $S$ and is trivial.

Finally $V\cap U_i$ is transitive on $U_i z_i$. Given $u\in U_i$, choose $w\in K\cap U_z$ with $\phi(w)=\phi(u)$. Then $uw^{-1}\in V\cap U_i$ has the same effect on $z_i$ as $u$. This step is therefore visible in the chain of coordinate stabilizers at $i$. Each allocation used the corresponding chain of intersections followed by projection, so the maxima for these chains bound the sum over all the allocated steps.
\end{proof}

\begin{lemma}\label{lem:basics-primitive-budget}
For $b=|Jz|$ one has
\begin{equation*}
    \sigma(J,z)=O(\log b),\qquad
    \sigma_{\omega_2}(J,z)=O((\log b)^2).
\end{equation*}
The constants are absolute.
\end{lemma}

\begin{proof}
Work with the faithful transitive image by Lemma~\ref{lem:basics-primitive-localization}. For $b=1$ both quantities are zero. Otherwise prove bounds $C\log b-4$ and $C\log^2 b$ by induction first on $b$ and then on the order. Use one sufficiently large absolute $C$. For a block system the two relevant degrees multiply to $b$, and the localization sums fit. We may thus take the group primitive.

At every degree the second sum is at most $\log |J|$ by multiplication of indices. For $\ell=3$ or $5$ the first is at most $10 v_\ell(|J|)$, since $d\Le10\lfloor d/\ell\rfloor\Le10 v_\ell(d!/2)$ for $d\Ge\kappa$.

In the affine case with degree $p^r$ the group is contained in $\operatorname{AGL}_r(p)$ as in Lemma~\ref{lem:basics-primitive-dichotomy}, giving the second estimate directly. Take $\ell\ne p$ among the two choices and let $d\Le4$ be the order of $p$ modulo $\ell$. The only terms in the linear group order contributing to the valuation are $p^{id}-1$ for $id\Le r$. Expanding powers of $1+(p^d-1)$, first to an exponent prime to $\ell$ and then to consecutive powers of $\ell$, gives
\begin{equation*}
   v_\ell(p^{id}-1)=v_\ell(p^d-1)+v_\ell(i).
\end{equation*}
The first term is at most $d\log p$ and the second sums to at most $r/(\ell-1)$, giving $O(r\log p)$ in total.

For a nonabelian minimal normal subgroup $T^s$ with $b\Ge |T|^{s/2}$, use the centralizer of size at most $b$ and the action in $\Aut(T)\wr\Sym(s)$. By Lemma~\ref{lem:basics-classical-outer}, their log orders total $O(\log b+s\log(s+1))=O(\log^2 b)$ and their $3$-valuations total $O(\log b+s)=O(\log b)$.

For a Cartesian action in Lemma~\ref{lem:basics-primitive-structure} with $s>1$ and $b=v^s$ use Lemma~\ref{lem:basics-primitive-localization}. For the first bound $s(C\log v-4)+3(s-1)\Le C\log b-4$. Also $Cs\log^2 v+\log(s!)\Le C\log^2 b$ as $\log(s!)\Le s(s-1)$. This leaves the almost simple case. Every nonidentity normal subgroup contains the simple socle because its centralizer is trivial.
The outer group is solvable by Lemma~\ref{lem:basics-classical-outer}. Hence a transitive normal subgroup cannot give a nonabelian simple quotient here. There is no counted first step at this group. Induct from the first proper restriction. It either decreases the orbit size or decreases the order without changing that size. For a singleton orbit the remaining sums are zero.
\end{proof}
\fi

\section{Large alternating supports}\label{sec:width-large-alt}
\ifoutline\else

We shall often know only that a group of permutations has a large alternating section. When the degree of the section is close enough to the number of letters, the group itself contains all the even permutations of a large set, fixing its complement pointwise. We say that such an alternating group is \emph{supported} on that set.

\begin{lemma}\label{lem:basics-primitive-large-alt}
For all sufficiently large $q$, a group $D\Le\Sym(q)$ with an alternating section of degree $u>3q/4$ contains the alternating group of one of its orbits of size at least $u$, fixing all other letters.
\end{lemma}

\begin{proof}
In any extension a simple section occurs as a section of the kernel or of the quotient. Indeed the intersection of its numerator with the kernel maps onto the simple section or trivially. Apply this to the successive orbit projections and their kernels. On an orbit carrying the section the degree is at least $u$ by order. A proper nontrivial system of blocks would put it on the blocks or in the action within some block. Both degrees are at most $q/2$.

Apply Lemma~\ref{lem:basics-primitive-dichotomy} in width $O(\log q)$ to this primitive orbit. The orbit image has mixed parameters $(q,2,1)$ by heredity, since it is a quotient of a subgroup of $\Sym(q)$. The first order bound has logarithm $O(\log^2 q)$, smaller than $\log(u!/2)$ at sufficiently large $q$. In the second alternative the coordinate permutation degree is at most $\log q$. Thus a coordinate carries the section and must have label size at least $u$.
Two such coordinates give degree at least $u^2$, and subset size at least two gives degree at least $\binom u2$. Both exceed $q$. The orbit action therefore contains the full alternating group. The kernel fixing the other letters pointwise has normal image on this orbit. If the image failed to contain the alternating group it would be trivial, since its intersection with the alternating group would be trivial and it would then centralize that group. This would force the original alternating section to occur on the other $q-u$ or fewer letters, which is impossible.
\end{proof}

We bound the complement of the maximal alternating support specified below in terms of the group index. The estimate is used in choosing a weight of largest support in \citet[Appendix~B]{HJSub26}.

\begin{lemma}\label{lem:basics-primitive-index}
Let $G\Le\Sym(b)$, $b\Ge24$. Let $C$ be a set of size $>b/2$ on which the full alternating group is contained in $G$ with all other letters fixed, maximal under inclusion. Set $C=\varnothing$ if no such set exists. This prescription is unique and invariant under normalizing permutations. Then
\begin{equation*}
    b-|C|=O(1+\log[\Sym(b):G]).
\end{equation*}
\end{lemma}

\begin{proof}
Two alternating supports of size $>b/2$ which meet in at least two letters generate the alternating group of their union. This follows from the generating triples through a common pair. For intersection of size one, conjugate one of the supports by a triple in the other moving the common letter. Its conjugate meets it in at least two letters and the resulting union meets the other in at least two. Thus a nonempty $C$ is unique and is a whole orbit. Preserving the orbit gives index at least $\binom{b}{b-|C|}\Ge2^{b-|C|}$, using $\binom{b}{t}\Ge (b/t)^t$ for $1\Le t\Le b/2$.

If all orbits have size at most $b/2$, a union has size between $b/4$ and $3b/4$, by accumulating orbits. Its binomial index is exponential in $b$. Otherwise let $U$ be the largest orbit. If the induced group contains $\Alt(U)$, this alternating group is pure, because the complementary domain has too few letters to have it as a section. The same kernel argument as in Lemma~\ref{lem:basics-primitive-large-alt} applies.

We need only treat a transitive action of degree $v=|U|$ without $\Alt(U)$. If primitive, use Lemma~\ref{lem:basics-primitive-dichotomy} with width $O(\log v)$. The small case has log order $O(\log^2 v)$. In the product case there are at most $\log v$ coordinates. For at least two coordinates we have $v\Ge q^2$. With one coordinate the singleton action is excluded, so $v\Ge\binom q2\Ge q^2/4$. In either case the number $q$ of letters per coordinate is at most $2\sqrt v$. The order has logarithm $O(\sqrt v\log^2 v)$ by the coordinate and permutation bounds. Since $\log(v!)$ has order $v\log v$, both bounds give at least exponential index for large $v$. The index of the induced group in $\Sym(U)$ is a lower bound for $[\Sym(b):G]$, by restricting permutations that preserve $U$.

If imprimitive take $r$ blocks of size $t$, where $r,t\Ge2$. The orbit of a union of $\lfloor r/2\rfloor$ blocks under this group has size at most $2^r$. Its full symmetric orbit has size $\binom{v}{t\lfloor r/2\rfloor}$. With $a=\lfloor r/2\rfloor/r\in[1/3,1/2]$, this is at least
\begin{equation*}
    (v+1)^{-1}2^{v(-a\log a-(1-a)\log(1-a))},
\end{equation*}
since the term at $av$ is maximal in the binomial probabilities with parameter $a$. The binary entropy $-a\log a-(1-a)\log(1-a)$ increases from $\log 3-2/3>0.9$ to one on this interval, and $r\Le v/2$. The ratio of orbit sizes is a lower bound on the group index, hence gives the desired bound also here. Bounded degrees are covered by the additive constant.
\end{proof}
\fi

\section{String comparisons with a common row permutation}\label{sec:basics-mixed}
\ifoutline\else

We are ready to describe the comparison algorithm. It is useful to admit a row permutation in addition to the permutation of the positions of a string. Think of the positions as slots for the columns of a rectangular table. If the row permutation were arbitrary and independent, a given permutation of the columns would work exactly when the multisets of complete rows agreed after applying it.

For instance, corresponding columns have the same histogram in the two tables
\begin{equation*}
    \begin{pmatrix}0&0\\1&1\end{pmatrix},
    \qquad\qquad
    \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation*}
The rows of the first are constant and those of the second are not. No pair of row and column permutations carries one table to the other. Even if the choice of the column permutation is given, we have to find one row permutation for both columns.

In general we have two actions of a single group, one on the structure of the columns and one on the rows. We allow a table inside each cell, since we will need to compare values after an additional permutation of the indices at a slot.

\begin{definition}\label{def:basics-mixed-rectangle}
Let $A_0$ be a supplied cover with a projection $p_0$ called the \emph{structural projection}. Its image has mixed width at most $h$. Let $A_0$ act through $p_0$ on $n$ slots and by a map $b_0$ on $m$ rows. For a partition $\cB_0$ of the rows require
\begin{equation}\label{eq:row-kernel}
               b_0(\ker p_0)=\prod_{B\in\cB_0}\Sym(B).
\end{equation}
An \emph{active rectangle} $C\times R'$ consists of a set of slots and a set of rows invariant under the current source group $A\Le A_0$. An allowed map is used to pull the target back to the source. All actions on the original cover, even outside this rectangle, are retained.

In cell $(S,x)$ we have a table on a finite set of indices at $S$, common to all rows there. The maps on indices and the action on table values factor through $p_0$ and are common to all rows. This includes transport from slot to slot. Assume that for each slot the subgroup fixing the slot and all its indices pointwise has solvable image on the table values there. We require polynomial image and kernel calculations on the explicit actions, including the action on values.

Fix $\kappa\Ge12$ as before. Let $J_S(A)$ be the permutation image on the indices of $S$ of the stabilizer $A_S$. Let $a_0$ bound all $a_\kappa(J_S(A_0))$. The expanded input includes all indices and table entries.
\end{definition}

An ordinary rectangle has just one fixed-color entry at each cell. For a string we take a single row. In both cases $a_0=0$. In particular \eqref{eq:row-kernel} need not bound the mixed width of the permutation group on the rows. A block of the partition could even contain all $m$ rows.

\begin{lemma}\label{lem:basics-mixed-rows}
Suppose that \eqref{eq:row-kernel} holds at the start of a comparison. After structural restrictions and complete table comparisons on invariant subrectangles, there is a partition $\cB$ with
\begin{equation*}
    b_0(A\cap\ker p_0)=\prod_{B\in\cB}\Sym(B).
\end{equation*}
The parts are permuted under $A$, including the inactive parts. The active rows are a union of parts. Here a structural restriction is an inverse image under $p_0$ inside the current group.
\end{lemma}

\begin{proof}
The stated kernel is normal, so the parts, which are its orbits, are permuted. An invariant row set is a union of its orbits. Structural restrictions leave this kernel unchanged. After a successful comparison the new source group is the stabilizer of the full table on that subrectangle. Within the old kernel only rows can move there.
Refine each part according to the whole row of entries on the subrectangle, giving an absent row a separate mark. A permutation within the refined parts lifts within the old kernel, and any lift already preserves the imposed data. Conversely kernel elements in the new stabilizer preserve those profiles. This proves equality. On merging exact branch cosets the permanent group is again described by the permanent restrictions.
\end{proof}
\fi

\section{Tests on a fixed number of letters}\label{sec:width-test}
\ifoutline\else

Suppose that on the active slots we have one of the alternating actions of Lemma~\ref{lem:basics-primitive-dichotomy}. We use $\kappa$ letters at a time. Each test collects the part of the rectangle where the action on these letters can already be detected. If this part leaves all even permutations available, the undetected part admits them too. The test then supplies actual automorphisms. If the available permutations become fewer, the record of the test distinguishes two orderings of the letters.

\begin{definition}\label{def:basics-mixed-test}
Suppose the current group $A$ satisfies the conclusion of Lemma~\ref{lem:basics-mixed-rows} and is transitive on the active slots $C$. Suppose we have a surjection $\pi:A\to\Alt(\Gamma)$ through the structural projection, with $q=|\Gamma|$, and an equivariant map
\begin{equation*}
      C\longrightarrow\binom{\Gamma}{r},
    \qquad 1\Le r<q/2.
\end{equation*}
Take $q$ above a fixed threshold so that $q\Ge2\kappa+2$ and Lemma~\ref{lem:basics-primitive-large-alt} applies.

We define a measure for every active rectangle and current group, including the intransitive case and the case without an alternating quotient. For a slot or row $z$ put
\begin{equation*}
    u(J,z)=\log(|Jz|+2)+\sigma(J,z).
\end{equation*}
For a cell $(S,x)$ use the sum
\begin{equation*}
    u(p(A),S)+u(b(A),x)+a_\kappa(J_S(A)),
\end{equation*}
where $p,b$ are the active slot and row actions and $J_S(A)$ is the actual permutation action of $A_S$ on the indices of $S$. Let $\psi$ be the maximum over active cells. Take $\psi=0$ on an empty rectangle.
\end{definition}

Each cell value is nonincreasing under restrictions, by Lemma~\ref{lem:basics-primitive-localization} and the lifting of chains for $a_\kappa$. If we keep only an invariant subrectangle, the orbits of its points are unchanged under the same group. Thus $\psi$ never increases. We may use it for the analysis without computing it.

\begin{lemma}\label{lem:basics-mixed-certificates}
For a source $X$ and a target $Y$ on this rectangle, we can color their ordered $\kappa$-tuples of distinct letters of $\Gamma$ from a common palette. We also construct subgroups $F_X,F_Y$ of the respective stabilizers in $A$ with the following properties.
\begin{itemize}[leftmargin=1.8em]
\item Every solution carries the coloring of $X$ to that of $Y$ and conjugates $F_X$ to $F_Y$.
\item If one ordering of a $\kappa$-set $T$ and all its even reorderings have the same color on one side, the test is full. A subgroup of the corresponding $F$ then preserves $T$ and induces its full alternating group.
\item Apart from polynomial work in the expanded input and $q$, this needs at most $q^{O(1)}$ families of calls. In one family the cell sets are disjoint. Every child satisfies the row kernel condition and loses at least an absolute constant in $\psi$.
\end{itemize}
\end{lemma}

\begin{proof}
Fix one side and a $\kappa$-set $T$. Let $P_T$ be the preimage under $\pi$ of the permutations preserving $T$ and even on $T$. Restriction to $T$ gives a surjection $\phi:P_T\to\Alt(T)$. We form a sequence of records. Each consists of a new set of cells, its \emph{mask}, and the full table on that set. At stage $i$ let $A_i$ be the stabilizer of all preceding records in $P_T$. Start with $A_1=P_T$ and no records.

If $\phi(A_i)<\Alt(T)$ stop. We call the test \emph{nonfull} in this case. Otherwise put $N_i=\ker(\phi|_{A_i})$. The cells recorded so far form a union of products $\Delta\times\Lambda$ of a slot orbit and a row orbit of $A_i$. This is true initially, and each later orbit partition refines the previous one. For every unchecked product consider two normal subgroups of $A_i$.
\begin{itemize}[leftmargin=1.8em]
\item The first, $E^+(\Delta)$, fixes the slots of $\Delta$ and their indices pointwise and induces the identity on every full value set there, ignoring row permutations.
\item The second fixes $\Lambda$ pointwise.
\end{itemize}
Call the product \emph{eligible} if at least one of these two subgroups has trivial image under $\phi$. Their images are normal, hence trivial or full. If no product is eligible, intersect the two kernels over all remaining products, using $A_i$ for the empty intersection. All kernels in this intersection have full image. The intersection does too, since it contains their iterated commutator and the image is perfect. The subgroup preserves the rectangle. On the checked cells this follows from membership in $A_i$, and on the other cells both kernels have been imposed. Retain it as the \emph{certificate} and end the test. We call such a test \emph{full}.

Otherwise record the union of all eligible products and its table. To compute its stabilizer try the $|\Alt(T)|$ cosets of $N_i$ in $A_i$. Their number is constant. In each, impose the products successively by calls on the current subcoset, pulling back the target by its current witness. All products are invariant under $A_i$, hence under the subgroups used.
Merge the exact answers by Proposition~\ref{thm:basics-model-answer}, getting the full $A_{i+1}$. The new mask records the entire union without ordering its products. Thus the record and the resulting group are equivariant. Each new record uses at least one new cell. For a fixed test and a fixed image in $\Alt(T)$ the calls over all stages have disjoint cell sets.

We now compare records using both inputs together. Give all orderings of full tests one reserved color. For a nonfull test order the letters in $T$ in each possible way. Two ordered nonfull tests have the same color exactly when there is a member of $A$ carrying their ordered tuples and all their records, including every mask, to each other. This is an equivalence relation by composition and inversion.

To test it start by prescribing the ordered labels. Their transporter is a point prescription through $p_0$. After matching a prefix the source group is precisely $A_i\cap\ker\phi$. Every witness for a prefix of the records conjugates $P_T$ and the prefix stabilizer to the corresponding groups of the second test. It therefore transports the eligibility test and the next mask.
Compare the products of the next increment in succession as before, or check the same halt status. For each ordered comparison this is one more disjoint family. An ordering of a nonfull test cannot be equivalent to all its even reorderings, as that would force surjectivity of its final $\phi$. Let $F_X$ and $F_Y$ be generated by the respective full certificates. The certificates and hence the generated groups transport by conjugation. Comparing all pairs of ordered tests requires only $q^{O(1)}$ such families for fixed $\kappa$.

It remains to prove the decrease. The restrictions on letters are structural, and imposing products preserves the row condition by Lemma~\ref{lem:basics-mixed-rows}. At an eligible product suppose first the pointwise kernel on the slot orbit $\Delta$ or the row orbit $\Lambda$ maps trivially to $\Alt(T)$.
On this orbit the image of $N_i$ is either transitive, giving a visible step of weight $\kappa$, or has at least $\kappa$ equal-size orbits. In the latter case the simple quotient acts faithfully on those orbits and has least degree $\kappa$. If the old orbit has length $l$, then $l\Ge\kappa$ and the ratio $(l+2)/(l/\kappa+2)$ is at least $(\kappa+2)/3$. Thus the logarithmic term drops by at least a constant at every point. This applies to every subgroup used inside the chosen coset.

Suppose instead the pointwise kernel $D$ on $\Delta$ maps onto $\Alt(T)$ but $E^+(\Delta)$ maps trivially. The subgroup $E'\Le D$ fixing all indices there also maps trivially. Indeed $E'/E^+(\Delta)$ embeds in a product of solvable groups by the slot hypothesis, and its image is normal in the full simple quotient.
For each $S\in\Delta$ let $L_S$ be the kernel in $D$ on the indices at $S$. These groups are normal in $D$, conjugate under $A_i$ and have intersection $E'$. None can have full $\phi$-image by the same iterated commutator argument.

If $Q_S$ is the kernel on those indices in $(A_i)_S$, then $[Q_S,D]\Le L_S$. Since $\phi(D)=\Alt(T)$ is centerless, $\phi(Q_S)=1$. Hence $J_S(A_i)$ over the image of $(N_i)_S$ has a normal step with quotient $\Alt(T)$, losing one unit of $a_\kappa$. This applies at each $S\in\Delta$. Taking the maximum over the cells of the child preserves a uniform drop, since every cell lost this much relative to its own former value.
\end{proof}

For a large orbit of letters it will suffice to realize the even permutations of each $\kappa$-set within that orbit. We give the elementary implication from tests to six-transitivity along with the closure theorem that we need.

\begin{lemma}\label{lem:basics-primitive-closure}
If $P$ is primitive on a finite set $\Omega$ and $P\Le H\Le\Sym(\Omega)$ where $H$ preserves every $P$-orbit on $\Omega^6$, then $P$ and $H$ have the same socle. In particular on at least six points a six-transitive group contains the alternating group.

Consequently, if $12\Le\kappa\Le|\Omega|$ and $G\Le\Sym(\Omega)$ has the property that for every $\kappa$-set $T$ its set stabilizer in $G$ induces a group containing $\Alt(T)$, then $\Alt(\Omega)\Le G$. 
\end{lemma}

\begin{proof}
The first assertion is the main theorem of \citet{PS92} applied to the six-closure, the largest group preserving every orbit of $P$ on ordered six-tuples. The overgroup $H$ is primitive and has the same six-closure as $P$, since their tuple orbits coincide. Applying the theorem to both gives equality of their socles. A six-transitive action is primitive. It has the same orbits as the symmetric group on six-tuples because only the equality pattern matters. The symmetric group's socle in this degree is the alternating group, proving the second assertion.

For the last assertion take two ordered six-tuples of distinct entries. Their union fits in a $\kappa$-set $T$. The prescribed bijection on the six entries extends to an even permutation of $T$, since after any extension we can adjust parity on two of the $\kappa-6$ unused images. The set stabilizer realizes this permutation, so $G$ is six-transitive. This argument leaves its action off $T$ free.
\end{proof}

\begin{lemma}\label{lem:basics-mixed-giant}
After the calls of Lemma~\ref{lem:basics-mixed-certificates}, one fixed-arity comparison and polynomial work suffice to reject the cross-comparison, or to continue in one of the following ways while recovering its whole coset.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Impose a structural restriction whose image on $\Gamma$ has no alternating section of degree greater than $\lfloor3q/4\rfloor$.
\item Use at most two cosets of a structural restriction with every slot orbit of size at most $|C|/2$.
\end{enumerate}
The fixed-arity comparison takes $2^{O(\log^2 q)}$ times a polynomial in the expanded input length.
\end{lemma}

\begin{proof}
Write $F=F_X$ and $\bar F=\pi(F)$. Under $\Alt(\Gamma)$ compare the colorings of the ordered $\kappa$-tuples given by Lemma~\ref{lem:basics-mixed-certificates}. Every solution transports these colors. We simplify the comparison of \citet[Appendix~A]{HJSub26} here by using only this one tuple domain. The reason is that Lemma~\ref{lem:basics-primitive-large-alt} supplies an entire orbit of the group that preserves the coloring.

Let $\Omega$ be the set of these tuples. There are at most $2|\Omega|$ colors occurring on the two sides together. Enumerate them once and use distinct binary codes of length $\ell=\lceil\log(2|\Omega|)\rceil$. For the coloring $c_X$ let
\begin{equation*}
    b_X(u,i)=\text{bit $i$ of the code of $c_X(u)$},
       \qquad u\in\Omega,\quad 1\Le i\Le\ell ,
\end{equation*}
and similarly for $Y$. The action on the new domain takes $(u,i)$ to $(gu,i)$. Thus $g$ carries $b_X$ to $b_Y$ precisely when $c_X(u)=c_Y(gu)$ for all $u$. Both the codes and their bit positions are fixed.

The new action is faithful, since every letter occurs as the first entry of a tuple. From the image of one such tuple for each letter we can read off the original permutation. Apply \citet[Proposition~4.15]{YeChuLin} with $\nu=2$ to obtain the whole transporter, including generators of the source stabilizer on success. As $|\Omega|\Le q^\kappa$ and $\kappa$ is fixed, the new degree is $O(q^\kappa\log q)$ and the square of its logarithm is $O(\log^2 q)$.

An empty answer precludes a match. Otherwise take the full inverse image under $\pi$ and use its representative to identify the target with the source. The remaining source image $D_0$ on $\Gamma$ is the stabilizer of the source coloring in $\Alt(\Gamma)$. It contains $\bar F$ since $F$ preserves the source rectangle.

Look for a $D_0$-orbit $\Delta$ of size greater than $3q/4$ on which every $\kappa$-set has a full test. There is at most one orbit of this size and we can read fullness from the reserved color. Suppose that $D_0$ has an alternating section of degree $u>3q/4$. By Lemma~\ref{lem:basics-primitive-large-alt} it contains the pure alternating group on a $D_0$-orbit of size at least $u$. On every $\kappa$-set in that orbit an ordering and all its even reorderings have the same color. Hence every such test is full by Lemma~\ref{lem:basics-mixed-certificates}.

It follows that if the search fails we have the smaller alternating bound on $D_0$. In this case continue with its whole preimage.

If the search succeeds, $\bar F$ preserves $\Delta$ since $\bar F\Le D_0$. For each $\kappa$-set $T\subseteq\Delta$ the corresponding certificate acts through $\bar F$ and induces $\Alt(T)$ on $T$. Since $|\Delta|>3q/4\Ge\kappa$, the last assertion of Lemma~\ref{lem:basics-primitive-closure} gives
\begin{equation*}
                 \Alt(\Delta)\Le \bar F|_{\Delta}.
\end{equation*}
We need only this restriction of the image. There is no requirement that a lift in $F$ fix the letters outside $\Delta$.

Split the allowed maps into the attained parities on $\Delta$. In each parity class choose a representative $w$ in the cover after identifying the two sides, and prescribe its exact restriction to $\Delta$. If $g$ is a solution of this parity, put
\begin{equation*}
    e=(\pi(g)|_\Delta)^{-1}(\pi(w)|_\Delta).
\end{equation*}
Since $e$ is even, it lifts in the subgroup $F_+$ of $F$ acting evenly on $\Delta$. For such a lift $f$ we have $fX=X$. Thus $gf$ still sends $X$ to $Y$ and $\pi(gf)$ has the prescribed restriction to $\Delta$. Conversely all solutions of the normalized problem times $F_+$ are solutions of the parity part. The homogeneous group of the normalized answer is the intersection of the source stabilizer with the kernel on $\Delta$. It is normalized by $F_+$, so adjoining generators of $F_+$ gives exactly this product. All inactive actions are retained. Merge the successful parity parts by Proposition~\ref{thm:basics-model-answer}.

In the group fixing $\Delta$ pointwise the intersection of the image $r$-subset with $\Delta$ is fixed. For empty intersection its fraction among all subsets is at most $(q-|\Delta|)/q$. Otherwise a prescribed letter must occur, giving a fraction at most $r/q$. All subset fibers have equal size by transitivity. This bounds every new slot orbit by $|C|/2$.
\end{proof}
\fi

\section{The comparison tree and its cost}\label{sec:width-hierarchy}
\ifoutline\else

We give one recursion for tables, ordinary rectangles and strings. In a transitive action we shall work on the first nontrivial level of a chain of partitions. The test just given can end by lowering the degree of an alternating section without splitting any orbit of slots. We retain this decrease by recording the bound at the particular level where it was obtained.

\begin{definition}\label{def:basics-mixed-hierarchy}
Store an invariant chain of partitions from one part down to the singleton partition. On a transitive slot domain write $b_i$ for the number of finer parts in one coarser part at interval $i$, and $c_i$ for a cap on the degrees of alternating sections of the action there of the coarser part stabilizer. Drop intervals of ratio one. Initially start on each orbit with the single interval capped by $\min\{L,|C|\}$, using $L$ from Lemma~\ref{lem:basics-primitive-heredity}.

When taking a transitive suborbit after restriction, intersect the old partitions with it and replace each cap by the minimum of that cap and its new ratio. The ratio does not increase and the action in each interval is a section of the previous action there. Indeed preserving the part restricted to an orbit forces preservation of the original part meeting it. Intermediate invariant partitions may be inserted, retaining the old cap in every new interval and reducing it to the interval degree if it exceeds that degree. Again the new actions are sections and the new ratios multiply to the old ratio.

On a transitive domain put
\begin{equation*}
    u_0=\sum_i(2\lfloor\log b_i\rfloor-1),\qquad
    v_0=\sum_i\log b_i\log\max\{2,c_i\}.
\end{equation*}
Both are nonincreasing under the operations above. A refinement into $j$ nontrivial intervals decreases $u_0$ by at least $j-1$ since the sum of the floors is at most the floor of the sum. Keep the bounds of the last transitive state until the chain is restricted to a transitive suborbit. No cap needs to be computed by a section search.
\end{definition}

\begin{proposition}\label{thm:basics-mixed-ordered}
Suppose complete comparisons on a single slot are available in time at most $K_0$ for every inherited subgroup and active rectangle satisfying the row kernel condition. Then complete transport on the original rectangle takes deterministic bit time
\begin{equation*}
    (1+K_0)\poly(\text{expanded input length})
          \,2^{O(h(\log(n+m+2)+a_0))}.
\end{equation*}
Only the structural image needs the width bound. The exponent constant may depend on the fixed $\kappa$.
\end{proposition}

\begin{proof}
An empty rectangle imposes no conditions. In the recursion we seek the whole coset when it is nonempty, and report failure when it is empty. For one slot invoke the supplied comparison. On an intransitive slot set process its orbits in succession on all current rows. Earlier successful comparisons can further split later orbits. Carry the partitions of Definition~\ref{def:basics-mixed-hierarchy} on these sets through the restrictions, using the transitive group at which an orbit was selected to obtain its ratios. Each question uses the coset remaining from the previous questions, with the target pulled back by its representative. Failure ends the branch.

On a transitive slot set refine the first interval so its top action is primitive of degree $s$. For this purpose take a maximal proper invariant partition in the action on the parts at the first finer level. The singleton partition at this level leaves that interval unchanged. Apply Lemma~\ref{lem:basics-primitive-dichotomy} with the threshold of Definition~\ref{def:basics-mixed-test}.
\begin{itemize}[leftmargin=1.8em]
\item In the small-order case try the $s^{O(h)}$ cosets of the kernel on these $s$ parts. Continue in each coset with the inherited rectangle.
\item In a chart with $j\Ge2$ subset coordinates try all cosets of the preimage of the socle. Their number is at most $2^jL^{j-1}$. The socle preserves each coordinate. Insert $j$ intervals by fixing the first coordinates in succession, with caps at most the old cap and the label degree. The socle is transitive on the $s$ top parts, even if its preimage is intransitive on slots. The inserted intervals already have uniform nontrivial ratios with product $s$ on this unchanged slot set. Keep their new bounds and the old bounds below those parts until passing to a transitive suborbit.
\item For a single subset coordinate pass to the preimage of the alternating group on the letters, trying at most two cosets. If this subgroup is intransitive, all its slot orbits have equal size by normality. Otherwise invoke Lemma~\ref{lem:basics-mixed-giant} immediately. The map through the top parts lands on all the $r$-subsets in that chart. In the smaller-cap continuation decrease the cap of this interval from at least $q$ to at most $\lfloor3q/4\rfloor$. The action on the parts factors through the restricted label group. In the other continuation prescribe the chosen restriction in each attained parity class and recurse under the pointwise stabilizer of the large orbit.
\end{itemize}
All these restrictions are inverse images through the structural projection inside the group currently available. The additional groups used by the local comparisons satisfy Lemma~\ref{lem:basics-mixed-rows} and Lemma~\ref{lem:basics-mixed-certificates}. At a child in an eligible product take the induced hierarchy on its slot orbit in the stabilizer of the preceding records before taking any further conditional restrictions. The per-cell estimate of Definition~\ref{def:basics-mixed-test} still applies when row orbits split.

Each question returns either failure or the whole successful coset. This follows by induction from exactness at the leaves, successive restrictions, the coverage of the enumerated cosets and the recovery rule of Lemma~\ref{lem:basics-mixed-giant}. Merge the answers in the cover by Proposition~\ref{thm:basics-model-answer}. The full self-comparisons on both sides need only two additional root computations when the cross fails. Negative branches need no new pair of self-comparisons. The single-input tests used to compute local certificates have already been included.

We now bound the entire tree. For a nonempty active rectangle with $t=|C||R'|$ use the weight
\begin{equation}\label{eq:width-tree}
    W=(t+2)^3\,2^{\Psi},\qquad
    \Psi=A_*\bigl(h(\psi+u_0)+v_0\bigr),
\end{equation}
with $A_*$ a sufficiently large absolute constant, for the fixed $\kappa$. Group an immediate alternating comparison into its normalization step, so that a chart with one coordinate includes both local tests and continuations in its list of children. Inside all recursions compress subgroup generators and keep each witness in the original permutation representation. The algorithm needs no numerical value of this weight.

For \eqref{eq:width-tree} we claim the following bounds on the immediate children.
\begin{itemize}[leftmargin=1.8em]
\item In an intransitive split they use disjoint sets of cells, with no exponent increase. For a split into at least two nonempty pieces the sum of their cubic factors is at most $(t+1)^3+27<(t+2)^3$ by combining two pieces at a time. Indeed for two pieces of fixed sum convexity gives the maximum at sizes one and the rest, and replacing two by their union increases the sum of cubic factors. A single proper subset also saves at least one unit. Even if only an initial segment is visited, the weight left for the node is at least one.
\item At each other internal node the total weight of the children is at most half that of the node, taking $A_*$ large enough.
\end{itemize}
For the second assertion consider first enumeration modulo the kernel on $s$ parts. Each slot orbit now has size at most $l/s$ on an initially transitive domain of size $l$. Thus $\psi$ drops by at least $(\log s)/3$, since
\begin{equation*}
           \frac{l+2}{l/s+2}\Ge\frac{s+2}{3}\Ge s^{1/3}
                   \qquad(l\Ge s).
\end{equation*}
This pays for $s^{O(h)}$ copies. At product refinement $u_0$ drops by at least $j-1$, paying for the index since $\log L=O(h)$.

At a single-coordinate normalization with intransitive outcome the same orbit estimate applies with $s=2$. For a transitive outcome there are $q^{O(1)}$ families of local children by Lemma~\ref{lem:basics-mixed-certificates}. Within each family the sums of the cubic factors are at most the original one. At every child $\psi$ loses at least an absolute constant, paying for these families since $\log q=O(h)$.
The continuation fixing the large orbit has at most two children and loses the constant for a halving. In the other continuation $v_0$ loses at least $\log q\log(4/3)$ as $s=\binom qr\Ge q$. Choose $A_*$ large enough to allow the at most two normalization cosets as well. These decreases precede all further restrictions, which cannot increase any term. This proves the second assertion and termination.

At each internal node the local cost apart from the children is bounded by
\begin{equation*}
    (n+m+2)^{O(h)}\poly(\text{expanded input length}).
\end{equation*}
For enumerations this follows from $s\Le n$, $j\Le\log n$ and $\log L=O(h)$. For the fixed-arity comparison use $\log^2 q=O(h\log(n+2))$. The records have polynomial length. All subgroup maps are on inherited explicit domains, with temporary operations on individual groups or values included in the polynomial. In particular the cost of a leaf oracle can be counted as an additive cost per leaf.

At each visited vertex the weight exceeds the sum of the weights of the visited children by at least one, including at a leaf. Hence the number of visits is at most the initial weight, summed over the initial orbits if necessary. The self-comparisons add at most two trees with the same bound. At the root we have
\begin{equation*}
    \psi=O(\log(n+m+2)+a_0),\qquad
    u_0\Le2\log(n+2),\qquad v_0\Le\log(n+2)\log L,
\end{equation*}
by Lemma~\ref{lem:basics-primitive-budget}. These estimates prove the stated cost.
\end{proof}
\fi

\section{Strings and two consequences}\label{sec:width-strings}
\ifoutline\else

The case of a single row has no row choices. We solve it first. It will then give the comparison needed at one slot when there are many rows.

\begin{theorem}\label{thm:basics-mixed-strings}
Ordinary string transport on $n$ positions with active permutation image of mixed width $h$ takes deterministic time
\begin{equation*}
    (n+2)^{O(h)}\poly(\text{input length}),
\end{equation*}
and returns a complete answer in the supplied cover.
\end{theorem}

\begin{proof}
Use the active image as structural projection in Proposition~\ref{thm:basics-mixed-ordered}, with one fixed row and one fixed-color value per slot. The row kernel is trivial and the leaf checks a single color. Take full preimages, retaining the inactive kernel.
\end{proof}

For one slot the rows admit permutations within the current parts. There may also be structural elements permuting whole parts. We can forget the order within each part for the comparison, but must recover the lifts afterwards.

\begin{proposition}\label{thm:basics-mixed-rectangle}
In Definition~\ref{def:basics-mixed-rectangle}, complete transport of an ordinary fixed-color rectangle costs
\begin{equation*}
    (n+m+2)^{O(h)}\poly(\text{input length}).
\end{equation*}
\end{proposition}

\begin{proof}
Consider the one-slot problem of Proposition~\ref{thm:basics-mixed-ordered}. Give an active row the type of its one entry and give all other rows a new inactive type. By Lemma~\ref{lem:basics-mixed-rows} the current parts $\cB$ are permuted and the group $A\cap\ker p_0$ acts as the full product within them. Color a part by its histogram of types. The number of parts is at most $m$, and the action on them factors through $p_0(A)$. Thus it has the mixed parameters of the structural image. Apply Theorem~\ref{thm:basics-mixed-strings} to the histograms, with $A$ as the supplied cover. In particular this retains the entire kernel on parts, even when it is strictly larger than $A\cap\ker p_0$.

Suppose the histograms match. For each matched pair of parts choose bijections of equal types. We can impose these choices on the successful representative by multiplying by an element of $A\cap\ker p_0$, using Proposition~\ref{thm:basics-groups-operations}. Correct each generator of the homogeneous answer in the same way, using the source types on both sides. These corrected generators give the whole required structural image. Indeed the corrections preserve that image, and any solution on individual rows is also a solution on histograms.

The remaining differences belong to $A\cap\ker p_0$ and preserve the types. For their row action lift the transpositions within each part and type. Adjoin also the pointwise kernel on all the rows inside $A\cap\ker p_0$. This gives the complete one-slot coset within the claimed time. Now use Proposition~\ref{thm:basics-mixed-ordered} with $a_0=0$.
\end{proof}

The next observation lets us stop at a prescribed partition. Its importance is that the group within a block need not have small mixed width.

\begin{corollary}\label{cor:basics-mixed-boundary}
Let a supplied group preserve a partition of its $n$ positions into blocks. Suppose only its image on the blocks has mixed width $h$. If complete string transport inside any one block in every subgroup of its supplied stabilizer costs $F(n)\poly(\text{input length})$, full string transport costs
\begin{equation*}
    (1+F(n))(n+2)^{O(h)}\poly(\text{input length}).
\end{equation*}
\end{corollary}

\begin{proof}
Use the string algorithm with the physical letters as slots. End the partition hierarchy at the given blocks, intersected with the current orbit. On an initial orbit meeting $s$ blocks take just the interval from the one-part partition to these intersections, with cap $\min\{L,s\}$, omitting the interval for $s=1$. All primitive choices above that boundary use sections of the group on blocks, so the initial cap, degree and chart arguments in Proposition~\ref{thm:basics-mixed-ordered} still apply. There is no row or internal index action. The tests of Lemma~\ref{lem:basics-mixed-certificates} now refer to actual letters. Their decreases use Lemma~\ref{lem:basics-primitive-budget} without any width hypothesis on the point action. Each alternating map in Lemma~\ref{lem:basics-mixed-giant} is constant on the bottom parts and its subset fibers still have equal size.

At a transitive orbit contained in one block the current group stabilizes that block. Pull back the target using the witness and pad unused positions in this block with a common new color, then use the assumed algorithm and take the full preimage of its answer. Padding works because the current orbit is invariant. All other branches use the same estimates with the product of the ratios at most $n$. This proves the bound without an independence hypothesis on different blocks.
\end{proof}

Thus we may use all the structural restrictions above a block even when choices within distinct blocks are coupled. We next study the analogous issue for a quotient. Its abstract factors may satisfy the desired bounds while the group in which the computation is supplied has other, much larger factors.
\fi
\space%
\fi

\ifnum\LastChapter>4
\chapter{Linear images and simple quotients}\label{ch:quotients}
\ifoutline\else
Suppose a permutation group of degree $t$ acts on a vector space. We may be given the action on a basis and a vector to be compared. Listing all vectors in the space can already be much too expensive. One way to proceed is to find a short orbit of lines in the dual whose span is the entire dual. After choosing a covector on each line, we can represent a vector by its list of evaluations. The group permutes the positions in this list, with a scalar change at each position.

A related difficulty occurs for a quotient of a permutation group. A group element moves points, but its image in a quotient usually has no prescribed action on the points. It does act on the orbits of the kernel. We shall show that taking orbits on \emph{triples} of points can make many simple factors visible at once.

These two arguments follow \citet[Appendices~B and~D]{HJSub26}. For the first we distinguish the length of the list, the order of the induced permutation group, and the order of the image of a normal subgroup. The distinctions will be important when we apply the construction at different cutoffs. For the second we shall need a function on triples that has mean zero for each of several group actions separately.
\fi

\section{A chief factor in a permutation module}\label{sec:basics-linear}
\ifoutline\else

For a first example take $t\Ge3$, $p\nmid t$ and let $\Sym(t)$ permute the coordinates of the space
\begin{equation*}
            V=\{v\in\F_p^t:\ \textstyle\sum_{i=1}^t v_i=0\}.
\end{equation*}
This module is simple. Every nonzero vector has two different entries. Subtracting its image under the transposition of these entries gives a nonzero multiple of a difference of two basis vectors. All such differences together span $V$. The $t$ coordinate forms on $V$ span $V^*$ and give one orbit of lines. Thus a list with just $t$ entries suffices even though $V$ has $p^{t-1}$ elements.

We want to do this for a simple module arising from a chief series. The first step supplies the permutation representation we shall use to find the lines. Write $\F_p[\Omega]$ for the vector space with the letters in $\Omega$ as a permuted basis.

\begin{lemma}\label{lem:basics-linear-witness}
Suppose $A\Le\Sym(\Omega)$, with $t=|\Omega|$, and $V=E/F$ is an elementary abelian $p$-chief factor of $A$. Thus $F,E$ are normal in $A$ and $V$ is simple for the conjugation action.
We can find $X\Le A$ with $A=EX$ inducing the same linear group on $V$ as $A$. For every input generator $a$ we obtain a lift $e_a a\in X$ with $e_a\in E$. Both $V$ and $V^*$ on restriction to $X$ are subquotients of $\F_p[\Omega]$. These constructions take polynomial time.
\end{lemma}

\begin{proof}
Choose $S\in\operatorname{Syl}_p(E)$ and conjugate $aSa^{-1}$ to $S$ by $e_a\in E$, using Proposition~\ref{thm:basics-groups-operations}. Let $X$ be generated by $S$ and these corrected lifts.
Then $A=EX$ and $X$ normalizes $S$. Since $E$ acts trivially on $V$, the linear images agree, and $V$ is simple also for $X$. The map $S\to V$ is onto since its image has index prime to $p$ in the $p$-group $V$.

Maintain an $X$-set $\Lambda$ starting at $\Omega$, with a surjection from the image $S_0$ of $S$ on $\Lambda$ to $V$ compatible with conjugation by $X$. Let $D$ be the subgroup of the center of $S_0$ killed by $p$-th powering. It is characteristic in $S_0$ and nontrivial by the class equation for a nonidentity $p$-group.
On each of its orbits $B$ the group $D$ has regular elementary abelian image $D_B$. The kernel $L$ of $S_0$ on the set of these orbits embeds into $\bigoplus_B D_B$. Indeed it commutes with each of these translations and the centralizer of a regular abelian group is that same group. The embedding respects the action of $X$.

Choose an origin in $B$ and use the regular action to identify $\F_p[B]$ with the group algebra of $D_B$. In $\F_p[D_B]$ with augmentation ideal $I$ the map $d\mapsto[d]-[1]$ identifies $D_B$ with $I/I^2$. Products become sums modulo $I^2$. A basis $d_i$ gives independent classes since putting $X_i=[d_i]-[1]$ identifies the group ring with the truncated polynomial algebra with relations $X_i^p=0$, by surjectivity and dimension. On $I/I^2$ multiplication by a translation is the identity. Thus changing origins has no effect on the induced map, and an element of $X$ sending $B$ to another orbit gives on the quotient just its conjugation on the translation groups. This realizes the direct sum as a subquotient of the current permutation module compatibly with $X$.

If the image of $L$ in $V$ is nonzero it equals $V$ by simplicity. Otherwise continue on the set of $D$-orbits, through which the map now factors. The new permutation module is the quotient obtained by sending each letter to the basis vector of its orbit. The degree decreases strictly, proving termination. Dualizing uses self-duality of each letter module under its coordinate pairing. Orbit and kernel operations and the linear maps in this argument are polynomial by Proposition~\ref{thm:basics-groups-operations}.
\end{proof}
\fi

\section{Components of a linear group}\label{sec:quotients-component}
\ifoutline\else

We first derive two estimates for a group of matrices in characteristic $p$. The order of a large simple component will be measured by its natural dimension and field size. We also need a bound on the total order of what is left when the largest components are removed.

\begin{definition}\label{def:basics-linear-component}
A quasisimple group is a perfect central cover of a nonabelian simple group. A central product of quasisimple groups is an image of their direct product with kernel contained in the product of the centers. We call the images of the individual groups the \emph{components} of this product and write $S_i$ for their simple central quotients. For $k\Ge1$ and $0<\theta\Le1$, we \emph{retain} the components with $\log|S_i|>\theta k^2$. For a subgroup of $\GL_d(p)$ put
\begin{equation*}
                 B=\min\{p^{d^2},\lfloor 2^{\theta k^2}\rfloor\}.
\end{equation*}
We supply $B$ as an input integer or include its computation in the cost. Since $|S_i|\Le p^{d^2}$, membership in the selected list is the exact integer test $|S_i|>B$.
\end{definition}

\begin{lemma}\label{lem:basics-linear-components}
Let $G\Le\GL_d(p)$, $d\Ge1$ and $G_0=G/O_p(G)$.
There is a normal central product $E$ of quasisimple groups in $G_0$ with simple central quotients of Lie type in characteristic $p$, permuted as factors by $G_0$, such that
\begin{equation*}
    \log[G_0:E]=O(d\log(d+2)+d\log p),\quad |Z(E)|\Le p^d,\quad \sum_i\log\mu(S_i)\Le 2d\log p,
    \quad \sum_i\sqrt{\log |S_i|}\Le d\sqrt{\log p}.
\end{equation*}
For $P\Ge1$ and $d\log p\Le Pk$, the retained components have normal product $T$ in $G_0$ with
\begin{equation*}
    \log[G_0:T]=O\big(P\sqrt\theta\, k^2+Pk\log(Pk+2)\big).
\end{equation*}
For $k$ above a fixed polynomial in $P+\theta^{-1}$ all retained factors have classical models of dimensions $n_i$ and matrix field orders $Q_i$ of characteristic $p$, with
\begin{equation*}
    \sum_i n_i\log Q_i=O(Pk),\quad
    n_i=\Omega(\theta k/P),\quad
    \log Q_i=O(P^2/\theta).
\end{equation*}
The product of their natural perfect groups covers $T$. We can construct $T$ and this epimorphism with lifts in time polynomial in $p^d$ and the explicit descriptions.
\end{lemma}

\begin{proof}
Use the direct sum of the simple quotients of a composition flag on $\F_p^d$, the \emph{semisimplification}. The kernel is a normal $p$-group since it acts by block unitriangular matrices. Conversely $O_p(G)$ fixes every simple quotient. Indeed on a nonzero quotient its orbits of size larger than one have size divisible by $p$, so the number of fixed vectors, including zero, is a positive multiple of $p$. Normality makes their space invariant. This gives a faithful semisimple action of $G_0$.

For $d<71$ take the empty product, using $\log|G_0|\Le d^2\log p$. Otherwise extend scalars to the algebraic closure and use \citet[Theorem~A]{Collins07}. Take for $E$ the product $E_p(G_0)$ of the subnormal quasisimple subgroups of $G_0$ whose simple central quotients are of Lie type in characteristic $p$. Its product with an abelian normal subgroup has index at most $(d+2)!$. An abelian normal subgroup has order prime to $p$, since its Sylow $p$-subgroup is normal in $G_0$, which has trivial $p$-core. Hence the abelian normal subgroup is simultaneously diagonalizable after scalar extension. Its matrix span therefore has dimension at most $d$, already over the ground field since scalar extension preserves matrix rank. Its order is at most $p^d$. This applies also to $Z(E)$ and gives the index estimate.

The restriction to $E$ is semisimple, since the sum of the translates of a simple $E$-submodule in a simple $G_0$-module is the entire module by normality, and a sum of simple modules is semisimple. In a rational simple $E$-summand of dimension $u$, each component acting nontrivially, called active on this summand, has fixed space zero by normality in $E$. Take the full preimage of a nonzero vector's stabilizer in the external direct product of the active components, using their multiplication map to the central product. Its index is at most $p^u$. Apply Lemma~\ref{lem:two-projections} to this preimage. By \eqref{eq:projections}, for the active components $C_i$ it gives
\begin{equation*}
       D_i\Le C_i,\qquad
       \sum_i\log[C_i:D_i]\Le 2u\log p,
       \qquad D_i'\text{ fixes the vector}.
\end{equation*}

Each $D_i$ projects properly modulo the center, since surjectivity would give $C_i=D_i Z(C_i)$ and hence $C_i=D_i'$, contradicting the zero fixed space. Hence each log index pays at least $\log\mu(S_i)$. Every component is active somewhere by faithfulness. This gives the first sum. For the second sum use the first bound of \citet[Lemma~22.2]{YeChuLin}, which requires just a faithful completely reducible action of the central product over the stated finite field. We verified this for $E$ over $\F_p$. The product index after discarding the other components follows since
\begin{equation*}
    \log[E:T]\Le \log|Z(E)|+\sum_{\log|S_i|\Le\theta k^2}\log|S_i|
                 \Le d\log p+\sqrt\theta\,k d\sqrt{\log p}.
\end{equation*}
From now on take $k$ above the polynomial bound. As $k$ tends to infinity with $P+\theta^{-1}$ bounded by a sufficiently small fixed power of $k$, we have
\begin{equation*}
       d\log(d+2)+d\log p=O(Pk\log(Pk+2))=o(\theta k^2).
\end{equation*}
We can choose this power small enough to meet the finitely many polynomial requirements below.

Each retained $S_i$ is a section of the linear group. An alternating group in this position has degree $O(d)$ by the monomial argument of Lemma~\ref{lem:basics-primitive-heredity}. Its log order would be $O(d\log(d+2))$, below the cutoff. Apply Lemma~\ref{lem:basics-classical-replacement} on the $p^d$ vectors. Its order test cannot stop at a retained factor, since $\log|S_i|>\theta k^2>128d\log p$. The classical dimensions satisfy the sum bound by Lemma~\ref{lem:basics-classical-minimum}. Indeed $n_i\log Q_i=O(\log\mu(S_i))$. Also
\begin{equation*}
        \theta k^2<\log|S_i|\Le n_i^2\log Q_i
                       \Le n_i\cdot O(Pk).
\end{equation*}
This bounds $n_i$ from below. Use $n_i\log Q_i=O(Pk)$ again to bound $\log Q_i$ from above.

To check the characteristic, the action by conjugation on the matrix span of one component on the semisimplification gives a faithful $S_i$-action in dimension at most $d^2$. A different characteristic in its chart would require at least $Q_i^{c n_i}-1$ dimensions for an absolute $c>0$. Use the translation character argument of Lemma~\ref{lem:basics-classical-minimum} on the large special linear subgroup, now over the algebraic closure in characteristic $p$. Its additive row is then of coprime order. This would contradict $d^2\Le P^2k^2$ since $n_i=\Omega(\theta k/P)$.

For the covering assertion apply Lemma~\ref{lem:basics-cycles-spin} to the action on the faithful semisimplification. For instance choose the cycle length three if $p\ne3$ and five otherwise. Then each cycle family has size $\Omega(\theta k/P)$ and the dimension is at most $Pk$. The parameter called $P$ in that lemma can thus be taken to be a constant times $P/\theta$, still within the polynomial restriction on $k$. The same lemma gives the algorithm once we have located these components. The sum of the vector space sizes in that lemma is polynomial in $p^d$, since each $Q_i^{n_i}<p^{2d}$ by replacement and the number of components is at most $2d\log p$.

To locate them, compute the radical $R$ of $G_0$. The image of $E$ modulo $R$ is the product of its simple factors, since $Z(E)\Le R$ and the product modulo the center has no solvable normal subgroup. The index of this image has log order below the cutoff. It is a product of minimal normal subgroups of $G_0/R$ by grouping its simple factors into conjugacy orbits. Thus each high simple direct factor of the socle is in this product, since other minimal normals centralize it and an omitted one would have order exceeding the index.

The stable derived group of the preimage of each retained simple summand is its quasisimple component. In fact $R$ centralizes $E$ since $[R,E]\Le R\cap E=Z(E)$ and $E$ is perfect. Thus the preimage is a product of the required perfect group with $R$ commuting with it. Use Proposition~\ref{thm:basics-groups-operations} and Lemma~\ref{lem:basics-groups-kernels} on the permutation actions on the vectors. In particular compute $O_p(G)$ as the kernel of the action on the semisimplification. All the quotient operations carry lifts in the permutation representation, so the construction also supplies lifts in the original matrix group.
\end{proof}
\fi

\section{Selecting a line at a primitive step}\label{sec:quotients-small-primitive}
\ifoutline\else

The construction of a line will follow a decreasing sequence of permutation domains. At each step we need estimates for a primitive action of degree $s$. In the following lemma the whole group already has the required bounds, or, for a relative estimate, the given transitive normal subgroup does. In the exceptional case we shall use disjoint cycles to choose a line before estimating the image.

Recall that $a_\kappa$ counts successive quotients $\Alt(\kappa)$ in a descending chain as in Definition~\ref{def:basics-primitive-budget}. Throughout the chapter $\kappa\Ge12$ is a fixed integer. The fine bound is the bound at $\gamma$ in Definition~\ref{def:basics-model-cuts} and Table~\ref{tab:cuts}.

\begin{lemma}\label{lem:basics-linear-small-primitive}
Let $P$ be primitive of degree $s\Ge2$, $N$ transitive and normal in $P$. Exclude the case of a nonregular minimal normal subgroup $\Alt(b)^j$ with $b\Ge24$. Then $a_\kappa(P)=O(\log s)$. Moreover
\begin{equation*}
    \begin{aligned}
        \log |P|&=O(h\log s) &&\text{if }P\text{ has mixed width }h,\\
        \log |N|&=O_A\big((\gamma k+\log(k+2))\log s\big) &&\text{if }N\text{ is fine and }s\Le2^{Ak}.
    \end{aligned}
\end{equation*}
\end{lemma}

\begin{proof}
The mixed width bound follows from Lemma~\ref{lem:basics-primitive-dichotomy}, with the large chart threshold chosen at least $24$. To bound $a_\kappa$ one may use the valuation of the order at either $3$ or $5$, since a counted step pays at least one copy of either prime. Also $a_\kappa$ is subadditive in an extension. For each counted step the intersection with the normal kernel maps onto the simple quotient or trivially, so that the kernel chain or the projected chain counts this step.

For affine type use the valuation computation of Lemma~\ref{lem:basics-primitive-budget}. Write $s=r^a$, $r$ prime. The regular vector group is minimal normal and lies in $N$. Otherwise $N$ would centralize it, hence would lie inside it and by transitivity be equal to it. In the linear stabilizer the image of $N$ modulo translations has trivial $r$-core. The fixed space of any such normal core would be nonzero and invariant under the full irreducible point stabilizer. Hence apply Lemma~\ref{lem:basics-linear-components} to this image.

To prove the last estimate, consider together the alternating simple quotients of the components there, of degrees $b_i$. Their product is a section of $\GL_a(r)$. For $\ell=3$ if $r\ne3$ and $\ell=2$ otherwise, it contains an elementary abelian $\ell$-group of rank at least $\sum_i\lfloor b_i/4\rfloor$ by disjoint cycles or double transpositions. This group is a quotient of a Sylow $\ell$-subgroup of its preimage. The monomial argument of Lemma~\ref{lem:basics-primitive-heredity} bounds the rank by $O(a)$, so
\begin{equation*}
        \sum_i b_i=O(a),\qquad
        \sum_i\log|\Alt(b_i)|=O(a\log(a+2)).
\end{equation*}
Here $b_i\Ge5$, so taking the floors costs at most a constant factor.

Every other simple quotient $S_i$ has log order at most $D_{\mathrm{cut}}\gamma^2k^2$ when $N$ is fine. Sum over these quotients using Lemma~\ref{lem:basics-linear-components} to get
\begin{equation*}
       \sum_i\log|S_i|
       \Le \sqrt{D_{\mathrm{cut}}}\,\gamma k\sum_i\sqrt{\log|S_i|}
       =O(\gamma k\,a\sqrt{\log r}).
\end{equation*}
The center, the index of the component product and the translations contribute $O(a\log(a+2)+a\log r)$ in log order. Since $\log s=a\log r\Le Ak$, these bounds give the last estimate.

We turn to the nonabelian case. Take a transitive minimal normal subgroup $T^j$. In the large-degree alternative $s\Ge |T|^{j/2}$ use the centralizer of order at most $s$, the automorphisms of the factors and their permutation group as in Lemma~\ref{lem:basics-primitive-budget}. This gives the required step bound and log order $O(\log s\log(2+\log s))$ even for $P$.

Otherwise by Lemma~\ref{lem:basics-primitive-structure} we have $j\log\mu(T)\Le\log s$. The centralizer is trivial, so $N$ contains $T^j$. The outer automorphism groups are solvable and the $j$-letter permutation action contributes $O(j)$ steps by $3$-valuation. For $T$ of order at most $\mu(T)^{128}$ the step bound follows from log order. Otherwise the remaining possibility is a large classical model by Lemma~\ref{lem:basics-classical-replacement}. Use the general linear valuation estimate again at $3$ or $5$ not dividing its field size $Q$. It gives $O(d\log Q)=O(\log\mu(T))$ per component of dimension $d$. Bounded alternating groups cause only constant cost per component.

When $N$ is fine a nonalternating $T$ satisfies
\begin{equation*}
    \log |T|\Le
      \min\{D_{\mathrm{cut}}\gamma^2 k^2,128\log^2\mu(T)\}
      \Le\sqrt{128D_{\mathrm{cut}}}\,\gamma k\log\mu(T).
\end{equation*}
For bounded alternating $T$ the total contribution from all copies is $O(j)$. The remaining outer and permutation contributions total $O_A(\log s\log(k+2))$, since $j\Le\log s$ and $|\Out(T)|\Le3\log\mu(T)$ by Lemma~\ref{lem:basics-classical-outer}.
\end{proof}

Suppose now that the primitive action has a nonregular minimal normal subgroup which is a product of large alternating groups. We shall obtain a bound on the action on the \emph{span} of one orbit of lines. We allow the action to be projective. This occurs when we separate two tensor factors of a linear action. The two scalar ambiguities then cancel on the tensor product.

\begin{lemma}\label{lem:basics-linear-weight-line}
Suppose $P$ is primitive of degree $s$ with nonregular minimal normal subgroup $S=\Alt(b)^j$, $b\Ge24$. Let $\pi:X\to P$ be onto and suppose $B\trianglelefteq X$ has transitive image. Let $X_1\Le X$ have index $e$ and put $B_1=B\cap X_1$.
Assume $[B:B_1]=e$. Let $X_1$ act projectively on a $w$-space $W$ over a finite field of characteristic $p$, with the action of $B_1$ factoring projectively through $\pi$, and with $X_1\cap\ker\pi$ having abelian projective image of order at most $w^2$.

After a scalar extension of degree at most four there are a line $l$ and $X_2\Le X_1$ with
\begin{equation*}
    \log[X_1:X_2]=O(L),\qquad L=j+\log e+\log w.
\end{equation*}
On $\langle X_2 l\rangle$ the projective $X_2$-image has $a_\kappa=O(L)$ and log order $O(hL)$ if $X$ has width $h$. If only $B$ is fine and $s\Le2^{Ak}$, even the projective $X_2$-image in this alternating case has log order $O_A((\gamma k+\log(k+2))L)$. In each case $j\log b\Le 2\log s$. All line and subgroup choices take polynomial time in the supplied permutation, matrix and field data and in $p,w,e,s$.
\end{lemma}

\begin{proof}
Since $S$ is transitive and nonregular its centralizer in $P$ is trivial. Indeed a nontrivial centralizer would be transitive by primitivity, forcing $S$ semiregular. Hence $S\Le\pi(B)$ and $P$ acts faithfully by automorphisms of $S$. For the bound on $j$ use Lemma~\ref{lem:basics-primitive-structure} and $\mu(\Alt(b))=b$ by order. We may use natural letters in every factor, with actual factor permutations and bijections, by Lemma~\ref{lem:basics-classical-alternating} and Lemma~\ref{lem:basics-classical-outer}.

\emph{Finding pure supports.} Put $H=S\cap\pi(B_1)$, so $[S:H]\Le e$. In each factor let $C_i$ be the largest set of size $>b/2$ with pure alternating group in $H$, empty if none. This is the construction of Lemma~\ref{lem:basics-primitive-index} on the group of permutations occurring purely at $i$. Since $H$ is normalized by $\pi(X_1)$, the family is permuted by $X_1$.

Apply Lemma~\ref{lem:two-projections} to $H\Le S$. For the subgroups $D_i$ there, $D_i^\prime$ occurs in $H$ on its own factor. Thus every alternating support of size $>b/2$ in $D_i$ already occurs purely, by perfection. Apply Lemma~\ref{lem:basics-primitive-index} to $D_i$. By \eqref{eq:projections} we have $\sum_i\log[\Alt(b):D_i]\Le2\log e$. Passing from $\Alt(b)$ to $\Sym(b)$ adds $j$ to this bound. Hence
\begin{equation*}
    \sum_i(b-|C_i|)=O(j+\log e).
\end{equation*}
One can find the supports by testing all pure three-cycles. The pure three-cycles generate the full alternating group on each connected component of the system of triples so found, using the overlap argument in that lemma, also for overlap in just one letter.

\emph{Weights in a projective action.} Put $\ell=3$ if $p\ne3$, and $5$ otherwise. In each nonempty $C_i$ take $m_i=\lfloor |C_i|/\ell\rfloor$ disjoint cycles of length $\ell$. On $W$ the product of the supported alternating groups acts projectively by $\pi(B_1)$. We specify lifts compatible with changes of orientation.

For a cycle $c$ choose an invertible representative $M$ of its projective action, and an element of the supported alternating group conjugating $c$ to its inverse. This inverter exists by parity correction off the cycle. Write $M^\ell=\beta I$, and let a lift of the inverter conjugate $M$ to $\xi M^{-1}$. Lifts of the centralizer inside the supported alternating group commute with $M$. Indeed the centralizer is generated by $c$ and a perfect alternating group on the remaining letters, and the commutator scalars give a character. Hence $\xi$ is independent of the inverter and $\xi^\ell=\beta^2$.

There is a unique multiplier $u$ with $u^2=\xi^{-1}$ and $u^\ell=\beta^{-1}$, by Bézout's identity. The normalized lift $uM$ now has order dividing $\ell$ and exact inversion. This characterization is preserved by powers prime to $\ell$ and by conjugation transporting the support groups. Disjoint cycles commute in these lifts by the centralizer calculation, including across distinct perfect factors. Take their common weight spaces after adjoining the $\ell$-th roots of unity. Factor $(z^\ell-1)/(z-1)$ over the current field and adjoin a root of any irreducible factor. This needs degree at most four and uses \citet[Lemma~5.2]{YeChuLin}, with polynomial dependence on $p$ and the field degree.

Take a nonzero vector in a weight with maximum total number $a$ of nontrivial entries, writing $a_i$ for the numbers in the separate factors. Let $D_i^*$ be the union of the selected cyclic supports in $C_i$. Then
\begin{equation*}
    2^{a-j}\Le w,\qquad \prod_i\binom{m_i}{a_i}\Le w.
\end{equation*}
In fact inversions on each even sublist are available. Also every permutation of the cycles occurs up to replacing generators by powers. For parity adjustment one cycle normalizer contains an odd permutation, given by multiplication by a generator of $(\Z/\ell)^\times$ on its letters. If $m_i=0$ there is nothing to permute.

Any further $\ell$-cycle on $C_i\setminus D_i^*$ fixes that vector in its normalized lift. Otherwise on the common space with the selected eigenvalues imposed there is an eigenvector nontrivial also on that cycle. Transport the disjoint cyclic subgroups to the original list by an even permutation, with parity adjustment as above. Completing the eigenvalues on the rest of the list then contradicts maximality. Let $l$ be the chosen vector's line.

\emph{Cost and remaining action.} Let $X_2$ be the stabilizer in $X_1$ of the family $(D_i^*)$, allowing the factors to permute. There are at most $\binom{a+j}{j}$ possible size vectors in units of $\ell$. For each attained permutation the product of subset counts is the same as for the original vector, since carried $C_i$ have equal size. For $a_i>0$,
\begin{equation*}
    \binom{|C_i|}{\ell a_i}
    \Le (2\exp(1)m_i/a_i)^{\ell a_i}
    \Le (2\exp(1))^{\ell a_i}\binom{m_i}{a_i}^{\ell}.
\end{equation*}
For the first inequality use $|C_i|<\ell(m_i+1)$ and the usual factorial estimate. The second uses $\binom{m_i}{a_i}\Ge(m_i/a_i)^{a_i}$. Since $a\Le j+\log w$ and $\binom{a+j}{j}\Le2^{a+j}$, the product bound proves the index estimate. Also $2^j\Le s^2$ by the bound on $j$, so traversal of the orbit of this family to find its stabilizer takes polynomial time in $s,w,e$ and the input length.

Use the alternating group on each remainder $C_i\setminus D_i^*$ of size at least five, taking the product $D$. Every element has a lift in $B_1$ which necessarily belongs to $X_2$. Thus $D$ lies in $\pi(B\cap X_2)$ and is normalized by $\pi(X_2)$. Its projective action fixes $l$, since all $\ell$-cycles on a remainder generate the corresponding simple alternating group. For an element of $X_2$ conjugating such a lift, the conjugate belongs to $B_1$ and still projects into $D$. Thus $D$ fixes every line of $X_2l$. On the span its projective image is abelian by an orbit-line basis, hence trivial by perfection.

Consequently the projective $X_2$-image has, apart from the abelian kernel contribution of order at most $w^2$, a quotient contribution bounded by $\pi(X_2)/D$. More explicitly, the inverse image of $D$ in $X_2$ is generated by its intersection with $B_1$ and $X_2\cap\ker\pi$, and the former acts trivially on the projective span.
In $\pi(X_2)/D$ the factor permutation uses $j$ letters. Within the factors there are at most $j$ parity bits and permutations on a total of $O(L)$ exceptional letters, each within its original $b$-set. Indeed we removed $\sum_i(b-|C_i|)$ letters, then $\ell a$ more, and ignored remainders of size at most four. Their permutations contribute at most $O(L\log b)$ in log order. Thus the $3$-valuation bound for symmetric groups gives $a_\kappa=O(L)$.

If $X$ has width $h$, then $\log b=O(h)$ and the factor permutation image has log order $O(hj)$ by Lemma~\ref{lem:basics-primitive-heredity}. If only $B$ is fine, bound the entire factor permutation image by $j!$. We have $\log b\Le\eta k$ since $S\Le\pi(B)$ and $j\Le2\log s$, giving log order $O_A(j\log(k+2))$ for factor permutations. These are the asserted bounds. No external permutation group needs to be enumerated. All tests above use Proposition~\ref{thm:basics-groups-operations}, orbit traversal, generator lifting and matrix eigenspaces. We keep at most $w$ nonzero simultaneous spaces at a time.
\end{proof}
\fi

\section{Following one chain of blocks}\label{sec:quotients-extension}
\ifoutline\else

We combine the estimates for primitive actions. At an intermediate point in the construction we have a normal group $B$ acting linearly and a larger group $X$ acting projectively. The representation of $B$ will enable us to pass to a smaller permutation domain. We require the projective action to carry the linear action to its conjugates, including the scalars.

\begin{definition}\label{def:basics-linear-extension}
Let $B\trianglelefteq X\Le\Sym(t)$, $t\Ge1$. Work over a finite field $E$ of characteristic $p$, allowing extensions. Suppose that an absolutely simple $B$-module $Y$ with linear representation $R$ occurs over the algebraic closure as a composition factor of the letter module. A \emph{projective extension} on $X$ consists of invertible generator matrices giving a homomorphism to $\PGL(Y)$ such that for lifts $J(x)$ we have
\begin{equation*}
    J(b)\sim R(b),\qquad
    J(x)R(b)J(x)^{-1}=R(x b x^{-1})
          \quad (x\in X,\ b\in B).
\end{equation*}
Here $\sim$ means equality up to a nonzero scalar. The second identity is literal equality. The span of a set of lines means the linear span over their current field of definition.
\end{definition}

We call $B$ the ordinary group in this definition. A set of letters invariant under it \emph{supports} a type if that type occurs in the permutation module on the set, over the algebraic closure. With $B$ fine, we will estimate the image of any fine normal subgroup $M$ of $X$ containing $B$. Even if one initially asks only for $B$, the distinction between $M$ and $B$ arises after a single recursive step.

\begin{lemma}\label{lem:basics-linear-span}
For a projective extension there exist a line $l\Le Y$, possibly over a finite extension, and $X'\Le X$ of index $t^{O(1)}$. Put $Y'=\langle X'l\rangle$.
\begin{itemize}[leftmargin=1.8em]
\item If $X$ has mixed width $h$, the projective image of $X'$ on $Y'$ has log order $O(h\log(t+2))$. Its parameter $a_\kappa$ is $O(\log(t+2))$. The same bounds hold for the genuine linear image of $B\cap X'$ there.
\item When $t\Le2^{Ak}$ and $B$ is fine, the projective and genuine linear images of $B\cap X'$ there have log order $O_A((\gamma k+\log(k+2))\log(t+2))$, hence $O_A(k^2/x)$ for $k$ above a sufficiently large polynomial in $x$. More generally the same projective estimate holds on $M\cap X'$ for every fine $M\trianglelefteq X$ containing $B$.
\item The construction follows a single path of subalphabets. At an intransitive step it keeps a supporting orbit. At a transitive step it records the entire primitive action of the current ambient group on $s$ blocks before selecting a supporting block. The product of these $s$ is at most $t$. For an element $b$ of the current ordinary block kernel $B_0$ the action on the chosen isotypic component $U\otimes W$, with $R_U$ the representation on its simple constituent $U$, is exactly $R_U(b)\otimes 1$. In particular the joint kernel of all recorded actions in $B\cap X'$ acts linearly as the identity on $Y'$.
\end{itemize}
All choices, the restricted generator maps and the span are computable in polynomial time in $t,p$, the input field degree and the explicit descriptions. In the first case we can also list the orbit $X'l$ in additional time $t^{O(h)}$ times that polynomial.
\end{lemma}

\begin{proof}
We construct the line and subgroup by induction on $t$. At every step we reuse $X,B,R,Y$ for the current groups and representation. Passing from an ambient group to a permutation image always includes remembering the map and using inverse images on return. At a one-letter alphabet the ordinary action is trivial and absolute simplicity gives a one-dimensional space. Use that line.

\emph{Intransitive ordinary action.} Some $B$-orbit of size $t'$ supports the type $Y$, by the direct sum decomposition of the permutation module. Stabilize it in $X$ at index at most $t/t'$ since all translates have the same size. On $B$ the representation factors through this orbit. For any element of the ambient stabilizer fixing the orbit pointwise, conjugation on $B$ is trivial modulo that pointwise kernel. The exact conjugation condition and Schur's lemma make its matrix scalar. Thus both the required actions descend, and we continue on this orbit. This is a strict decrease when $B$ is intransitive.

\emph{Transitive ordinary action.} Take a maximal proper block system of $X$ allowing singletons, with primitive action $\pi:X\to P$ on $s\Ge2$ blocks. Put $K=\ker\pi$ and $B_0=B\cap K$. The image $N=\pi(B)$ is transitive normal. Retain the full map $\pi$.

Over a splitting field the $B_0$-module $Y$ is semisimple, since the $B$-translates of a simple submodule span. Take an absolutely simple type $U$ in this restriction and put $W=\Hom_{B_0}(U,Y)$. Evaluation $u\otimes f\mapsto f(u)$ identifies $U\otimes W$ with the sum of the copies of $U$. Indeed in a direct sum decomposition into simple modules one gets one independent map for each such copy and none for the other summands, by Schur's lemma. The ordinary action of $b\in B_0$ here is
\begin{equation*}
    R_U(b)\otimes 1.
\end{equation*}
Let $w=\dim W$. The component stabilizers $B_1$ and $X_1$ satisfy
\begin{equation}\label{eq:type-cost}
    [B:B_1]=[X:X_1]=e,\qquad
    \dim Y=e w\dim U.
\end{equation}
Indeed $B$ is transitive on the components, and by exact conjugation so is $X$.

This isotypic component is simple for $B_1$, since a proper nonzero invariant subspace would give, by translating, a proper nonzero $B$-submodule. An intertwiner on $U$ for the action of $x\in X_1$ by conjugation on $B_0$ exists by the type choice and is unique up to scalar. Write $A_x$ for this intertwiner. Removing $A_x\otimes 1$ from $J(x)$ on the isotypic summand leaves a matrix commuting with all matrix units on $U$, since the image algebra of $B_0$ there is the full matrix algebra. Thus
\begin{equation*}
            J(x)|_{U\otimes W}=A_x\otimes C_x,\qquad C_x\in\GL(W).
\end{equation*}
Uniqueness up to scalar gives a projective action on each space. On $U$ the exact conjugation identity persists with ordinary group $B_0$. The projective $B_1$-action on $W$ is irreducible and factors through $\pi(B_1)$.

On $W$ the projective image of $X_1\cap K$ centralizes the projective $B_1$-action, since the group commutator is in $B_0$. Each of its linear representatives is therefore a weight vector in $\End(W)$ for conjugation by $B_1$. Its scalar factors give a character. Representatives having the same character differ by a scalar by Schur's lemma. This embeds the projective kernel image into the character group, and representatives with distinct characters are linearly independent. Thus the image is abelian of order at most $w^2$.

If the nonregular large alternating case occurs, use Lemma~\ref{lem:basics-linear-weight-line} on $W$ and pass to $X_2$. Otherwise use Lemma~\ref{lem:basics-linear-small-primitive}, taking any line on $W$ and $X_2=X_1$. In the latter case the extra kernel just bounded adds at most $2\log w$ to the ordinary ambient log estimate and no counted steps.
In the relative bound, for any fine $M\trianglelefteq X$ containing $B$, use $N^*=\pi(M)$ in the primitive lemma, a transitive normal fine group since it contains $N$ and is an image of $M$. The abelian kernel contribution is at most $2\log w$ also for this estimate. In the large alternating case the relative bound even holds on the entire $X_2$ by the exceptional-letter count. Thus at this node the contributions from $W$ are at most
\begin{equation*}
    \begin{gathered}
        O(hL_0)\text{ in ambient projective log order at width }h,\qquad O(L_0)\text{ in counted alternating steps},\\
        O_A((\gamma k+\log(k+2))L_0)\text{ in relative projective log order},\qquad L_0=\log s+\log e+\log w.
    \end{gathered}
\end{equation*}
The log index taken so far is $O(L_0)$. Both choices of $X_2$ contain $B_0$, which fixes each isotypic component and has trivial image on the blocks.

\emph{Restriction to a block.} In the letter module restricted to $B_0$, the block subspaces are invariant. At least one of these blocks supports the type $U$. Choose it and take its stabilizer in $X_2$ at index at most $s$. This group contains $B_0$. Pass to its permutation image on this block, now with ordinary normal subgroup the image of $B_0$.
The same pointwise-kernel argument as for the intransitive step allows the descent. Recurse on $U$ once, with alphabet size divided by $s$. Use the tensor product of its returned line with the chosen line on $W$, and take the full preimage of its returned subgroup in this block stabilizer.

The orbit span of the tensor line lies in the tensor product of the two orbit spans. The projective action there is an image of a subgroup of the product of the two projective images. Thus log orders and counted step bounds add by monotonicity and subadditivity. For the relative estimate an element of $B_1$ need not be in $B_0$. Its action on $U$ above the block action must also be charged. We detail this point separately.

\emph{The relative bound on $U$.} Start with any fine normal $M$ containing $B$. We may take $M=B$. At each intransitive restriction replace $M$ by the image on the supporting orbit of its intersection with the orbit stabilizer. At a transitive step let $X_3$ be the supporting block stabilizer in $X_2$. On the smaller alphabet use
\begin{equation*}
    B_{\mathrm{new}}=\im(B_0),\qquad
    M_{\mathrm{new}}=\im(M\cap X_3).
\end{equation*}
Here both images are on the chosen block. Both groups are normal in the new ambient group $\im(X_3)$, and $M_{\mathrm{new}}$ is fine and contains $B_{\mathrm{new}}$. Figure~\ref{fig:one-line} shows the two choices of line entering the tensor product.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
 choice/.style={draw=Ink!60,rounded corners=2pt,minimum height=9mm,
              minimum width=40mm,inner sep=4pt,align=center},
 pathlabel/.style={font=\footnotesize,align=center,inner sep=1pt}]
 \node[choice,minimum width=54mm] (alphabet) at (0,0)
       {$Y$ on $t$ letters\\ $B\Le M\trianglelefteq X$};
 \node[choice,minimum width=54mm] (type) at (0,-1.85)
       {One isotypic summand $U\otimes W$\\ for $B_0=B\cap\ker\pi$};
 \node[choice,fill=Accent!10,minimum width=54mm] (u) at (-3.25,-4)
       {Recurse on $U$ on $t/s$ letters\\ $\im(B_0)\Le \im(M\cap X_3)$};
 \node[choice,minimum width=54mm] (w) at (3.25,-4)
       {Select a line on $W$\\ by the primitive action};
 \draw[gi arrow] (alphabet) -- node[right=5pt,pathlabel] {$\pi$ on $s$ blocks} (type);
 \draw[gi arrow] (type.south) ++(-1,0) -- node[left=7pt,pathlabel] {one block} (u.north);
 \draw[gi arrow] (type.south) ++(1,0) -- node[right=7pt,pathlabel] {multiplicity space} (w.north);
\end{tikzpicture}

    \caption{One transitive step in the choice of a line. The right branch selects a line on $W$ using the primitive action. The recursion on $U$ uses the image of the group preserving the chosen block, including its elements with nontrivial action on the other blocks.}
    \label{fig:one-line}
\end{figure}
Thus the relative induction accounts for the action on $U$ of every surviving element of $M$. At the current step its action on $W$ has already been charged. This explains the need for $M_{\mathrm{new}}$. A subgroup inducing a pure alternating group on the blocks may act trivially on the projective span in $W$ and still act on $U$. Keeping only $B_{\mathrm{new}}$ in the relative estimate would lose this latter action.

\emph{Returning to the original module.} The supporting orbit ratios and block counts $s$ have product at most $t$. The product of the $ew$ is at most $\dim Y\Le t$ by \eqref{eq:type-cost} at each transitive step. Summing the local bounds thus gives all claimed log indices, projective log orders and step counts.
For the ordinary representation on the final span its scalar subgroup is cyclic. A generator acts with an eigenvalue occurring on the original permutation representation, by restriction and passage to a subquotient. The order of that eigenvalue divides some cycle length and is at most $t$. Scalars thus add at most $\log t$ to the log order and no alternating steps.

For a member of $B\cap X'$ killed by the recorded actions, on reaching the first transitive step it belongs to the current $B_0$, hence acts as $R_U(b)\otimes 1$ without any scalar on $W$. Its image lies in $B_{\mathrm{new}}$ at the next call. The intransitive steps factor the genuine action. Induction down to the one-letter action gives genuine identity on the chosen tensor span and hence on $Y'$. All primitive maps on this path are maps at the final subgroup, since each preceding group and supporting set is preserved there.

\emph{Constructing the line.} Use Proposition~\ref{thm:basics-groups-operations} for the ordinary simple modules. For a simple module over the current field $F$, let $D$ be the commuting field. The action algebra is a full matrix algebra over $D$ by \citet[Proposition~5.13]{YeChuLin}. Now extend scalars from $F$ to $D$. The center of the action algebra splits as
\begin{equation*}
                  D\otimes_F D\simeq\prod_{\tau\in\Gal(D/F)}D.
\end{equation*}
The absolute summands of the extended module are the simultaneous eigenspaces for the different embeddings of the original center. At a $B_0$ step choose one summand. The field degree needed is at most $e$ since its distinct Frobenius conjugates are among the absolute types in $Y$. Thus the extension degrees multiply to at most $t$ along the path, apart from one degree at most four for the cycle eigenvalues. The same $\ell$ is used along the whole path.

Testing occurrence in another permutation module can be done by a composition flag over the chosen field and linear intertwining with the already absolutely simple type. A rational simple constituent with this type over the closure is isomorphic to that type over the chosen field, since a nonzero intertwiner descends by rank. Transport the chosen isotype by generator traversal and compute its stabilizer.
Compute the matrices on $U$ by solving the linear intertwining equations for the supplied lifts in $X_1$. A nonzero block of the tensor product matrix gives the corresponding factor on $W$ up to scalar. Since $U$ is absolutely simple, all intertwining solutions for one element differ by a scalar.
Return all groups by generator lifts. The number of decreases of alphabet size is at most $t$, and each traversal cost is polynomial since the index products are polynomial. Close the chosen line under generators by taking spans until dimension stabilizes. Enumeration when requested uses the projective order bound.
\end{proof}
\fi

\section{Affine comparison of sparse lists}\label{sec:quotients-sparse}
\ifoutline\else

A vector can now be read at the lines in a single orbit of $X$. The orbit can be longer than a polynomial in $t$, so we partition the calculation into a polynomial number of slots. Within one slot the permutation action on the lines has controlled order. This is where we use the distinction between slots and indices in Chapter~\ref{ch:width}.

\begin{lemma}\label{lem:basics-linear-sparse}
Suppose $A\Le\Sym(t)$ has mixed width $h$, and $V$ is an elementary abelian chief section as in Lemma~\ref{lem:basics-linear-witness}. Let an allowed group act on $V$ by genuine affine maps with linear parts in the linear image of $A$. It may be a subgroup of $A$ or another supplied permutation group of mixed width $h$ on at most $t$ points, increasing $t$ to cover both domains if needed. Complete comparison of two lists of at most $m$ colored vectors each, regarded as multisets with multiplicities in binary, costs
\begin{equation*}
    (t+m+2)^{O(h)}\poly(\text{input length}).
\end{equation*}
\end{lemma}

\begin{proof}
Use $X$ from Lemma~\ref{lem:basics-linear-witness} and choose an absolute simple constituent of $V^*$ over the commuting field. The rational module becomes the direct sum of the conjugate constituents, so we can regard these as actual covectors with values in the extension. Apply Lemma~\ref{lem:basics-linear-span} with $B=X$, taking the actual action on this constituent as the extension. The entire $X$-orbit of its line separates rational vectors, since the common rational kernel is $X$-invariant and proper and $V$ is simple for $X$.

Take one slot for each left coset of $X'$ in $X$. Its indices are the corresponding translates of the $X'$-orbit of the chosen line, keeping the copies in separate slots. There are $t^{O(1)}$ slots. The stabilizer of a slot is a conjugate of the subgroup returned by the lemma. The index image at each has order $t^{O(h)}$ and $a_\kappa=O(\log(t+2))$. List these indices and choose one nonzero covector on each line. Use $\lambda(v)$ as the entry of vector $v$ there. For an affine map $v\mapsto gv+d$ and an index carried from $\lambda$ to $\lambda'$, the rule is
\begin{equation*}
    \lambda'(gv+d)=c\lambda(v)+\lambda'(d),\qquad
    \lambda' g=c\lambda.
\end{equation*}
For a group fixing a slot and all its indices, the remaining entry transformations are affine maps of individual field elements. Their joint image is solvable, being a subgroup of a product of extensions of additive by multiplicative groups. Their kernels are obtained on the homogeneous-coordinate matrices by Proposition~\ref{thm:basics-groups-operations}.

Use as structural group the fiber product of the candidate group with $X$ over the linear image. Its mixed width is $O(h)$. Indeed take coordinatewise maxima of the two triples in Definition~\ref{def:basics-primitive-mixed}. This gives width at most $2h$ and bounds the direct product and its subgroups by Lemma~\ref{lem:basics-primitive-heredity}. There is no loss in projecting the comparison back since each candidate has a lift and the evaluations separate vectors. When the candidate group is a subgroup of $A$ and its prescribed linear parts agree with conjugation on $V$, we can use the corrected generator lifts of Lemma~\ref{lem:basics-linear-witness}, evaluated on words in the original generators.
In all other cases we construct the fiber product as follows. First carry out the rest of this proof for any subgroup of $X$ acting with zero offsets. In that case use the subgroup itself as the structural group on the very same slots. No generator lifting is needed. Impose images of individual basis vectors successively by singleton comparisons within subgroups of $X$. The linear image hypothesis guarantees success for every requested generator. Pair the generators with these lifts and include the full linear kernel in $X$. This generates the fiber product.

\emph{The row set.} Combine equal pairs of vector and original color by adding their binary multiplicities. Discard zero totals. Every affine map here is bijective, so comparison is unchanged. Use the resulting occupied pairs as rows, with both the original color and the total multiplicity as row color.
Check the numbers of rows of each row color, match their sets provisionally and allow independent permutations within those colors. Rows that agree on only the current tests keep their separate identities. The row kernel condition of Definition~\ref{def:basics-mixed-rectangle} holds. Invoke Proposition~\ref{thm:basics-mixed-ordered}. We describe the hereditary leaf calculation since directly treating all indices as slots at width $h$ would incur a second width factor.

\emph{Matching without row identities at a leaf.} Work inside the actual subgroup left at one slot. Enumerate its index permutation image with witnesses, using the $t^{O(h)}$ bound and pulling back the table in each branch. The remaining group fixes the active indices. Ignore row identities for the moment. In every index compare the marginal multiset of its values on active rows.

If nonempty, prescribe the images of two distinct occupied values or of the unique occupied value. Try at most $m^2$ choices and solve these prescriptions in succession using Lemma~\ref{lem:basics-groups-affine} on the scalar transformations. Two values determine the affine function. A singleton determines its effect on all occupied values as well.
Check the marginal and merge all successes by Proposition~\ref{thm:basics-model-answer}. These are restrictions through the structural projection. After imposing them on every index the occupied index-value pairs form a transported explicit set with solvable permutation image, since all indices are fixed. The empty case is immediate.

Encode each active row by its incidences with this set of pairs, marking its value at every index. Apply Proposition~\ref{thm:basics-mixed-rectangle} to the resulting zero-one rectangle with a new, independent permutation of these rows. Take the structural projection for that test to be just the permutation image on the pairs. This image is solvable and has constant mixed width. Hence the cost is polynomial in the expanded table. Pull this answer back to the original group. The result imposes equality of row type multisets and makes the occupied row types a transported set.

\emph{Restoring the actual rows.} Include one separate type for all inactive rows. The kernel of the original structural projection in the current group still acts on rows by a product of symmetric groups on parts, since all the preceding tests in this branch were structural restrictions. Both the part action and the action on occupied types factor through that projection. On pairs (part, type) use as color the count of rows of the given type in the part. There are at most $m(m+1)$ such pairs including unoccupied combinations. Apply Theorem~\ref{thm:basics-mixed-strings} to this coupled action at width $O(h)$.

For each successful witness and homogeneous generator, correct within parts to realize the prescribed type match on the individual rows. Lift these corrections and add the kernel preserving types as in Proposition~\ref{thm:basics-mixed-rectangle}. This recovers all actual lifts, including inactive actions. Merge the index branches.
Any successful comparison on all slots now projects to a permitted comparison of the vectors. Conversely every permitted vector comparison has a structural lift and the prescribed evaluation rule then holds on all slots. Equal evaluations imply equality of the rational vectors by separation. Taking images of the answer thus gives the full answer on the original group.

The expanded descriptions have size at most $(t+m+2)^{O(h)}$ times a polynomial in the original data, and this leaf costs that same bound. It enters the ordered comparison only as a local cost, where the logarithm of the slot count and $a_0$ are both $O(\log(t+2))$. Since $p\Le t$ on a nonzero chief section, the claimed running time follows.
\end{proof}
\fi

\section{Simple quotients on triples}\label{sec:basics-triples}
\ifoutline\else

We turn to the second problem of this chapter. Suppose that $H$ acts on $X$ and has a simple quotient $T=H/K$. The group $T$ acts on the set of $K$-orbits on $X$, but there might be just one such orbit. For example let $X$ be a vector space and let $K$ consist of all translations in a group of affine transformations. Although $K$ is transitive, its orbits on ordered pairs already recover the differences of vectors, on which the linear group acts.

The argument of \citet[Appendix~D]{HJSub26} makes a simultaneous assertion on triples, for a whole product of simple groups as quotient. We give the argument for choosing a single triple for all the factors. For the function centered in each coordinate, they use the natural letters of alternating groups. We use the regular action in a diagonal average, which gives such a function for every simple type in the assertion. A separate triple for each factor would lose the constant bound on the arity.

\begin{definition}\label{def:basics-triples-factor}
Let $X$ be a finite faithful permutation domain for $P$. Suppose $H\trianglelefteq P$ and
\begin{equation*}
    \pi:H\twoheadrightarrow T_1\times\cdots\times T_s,\qquad
    K=\ker\pi\trianglelefteq P,
\end{equation*}
where $s\Ge1$ and the $T_i$ are isomorphic nonabelian finite simple groups. A \emph{pure factor} is a full $T_i$ supported just in coordinate $i$. We ask that $P$ permute the factors transitively by conjugation on $H/K$. Write $\mu$ for the least index of a proper subgroup of $T_1$. Put $\mu_*=2^{2048}$. A tuple $v$ \emph{detects} the product if $\pi(H_v)$ contains no pure factor.
We allow repeated entries in a tuple. Detection concerns containment of a subgroup. Full projections alone do not prevent it. For example, in $T\times T$ the diagonal has both projections full and contains neither pure factor. A stabilizer image equal to this diagonal would detect the product.
\end{definition}

\begin{lemma}\label{lem:basics-triples-projection}
Every nonabelian simple quotient of a subgroup of a finite direct product factors through a coordinate projection. A permutation group with a quotient of minimum index $\mu$ has degree at least $\mu$. For $D\Le S^I$ with $I$ finite and $S$ finite nonabelian simple, the part of $D$ on its full coordinate projections splits off as a direct factor.
It is a product of diagonal groups on disjoint sets of coordinates, with the coordinates in each set identified by isomorphisms.
\end{lemma}

\begin{proof}
If every projection kernel maps onto the simple quotient, the commutator of two such kernels still does, by perfection. Iteration gives a subgroup of their intersection mapping onto the quotient. Their intersection is trivial. For the degree bound, let $a$ be the degree and fix the points one by one. At the first decrease in the quotient image the smaller image has index at least $\mu$ and at most $a$.
The upper bound follows from the size of the orbit of the next point.

For the description of $D$, recall that each normal subgroup of a product of nonabelian simple groups is a subproduct. Indeed a nonzero projection gives that whole pure coordinate by commutation with it. Add the full projections successively. The kernel over the previous projections is normal in the new simple coordinate, so is the whole coordinate or trivial.
In the latter case the new coordinate is obtained by a homomorphism from the previous product and is an isomorphic copy of a single independent coordinate, as in the proof of Lemma~\ref{lem:basics-primitive-structure}. This proves the diagonal description on the full projections.

Call this projection $A$ and the complementary projection $B$. In the subgroup of $A\times B$, the quotient of $A$ by the elements paired with identity is isomorphic to the analogous quotient of $B$, by following pairs. If nontrivial it maps onto $S$. This cannot happen on the $B$ side by the projection assertion, since every coordinate there has order less than $|S|$. This proves the splitting.
\end{proof}

The induction will alternate between the action on the names of a family of sets and the action inside one of its members. For instance for a block system the names are the blocks, and the contents of a block are its points. In a direct sum of vector spaces the names may instead be the summands and their contents the vectors in them.

\begin{lemma}\label{lem:basics-triples-pieces}
Use $P,H,\pi,K$ of Definition~\ref{def:basics-triples-factor}. Let $P$ act on a family of pieces with names in $I$, transitively on the names. Each piece has a set of contents, transported with it by an action on the disjoint union of those sets. Assume the common kernel in $H$ on names and contents is contained in $K$. The quotient $H/K$ need not act on the pieces. Write $P_i,H_i$ for the stabilizers of the name $i$, and $B$ for the kernel in $H$ on names. Its image $\pi(B)$ is either trivial or the whole product.

In the latter case one can assign to each $i\in I$ a nonempty set $A_i$ of factors, equivariantly for $P$, on which $P_i$ acts transitively. The $H$-stabilizer of the name $i$ maps onto the product on $A_i$, through its action on the contents of that piece. One piece per $H$-orbit of names suffices to cover all factors.
\end{lemma}

\begin{proof}
The first assertion follows from normality in $P$ and transitivity on factors, using the normal subgroup description in Lemma~\ref{lem:basics-triples-projection}. In the full case each coordinate of $\pi|_B$ factors through some piece, by the same kernel argument after quotienting the common kernel. Choose one available coordinate on one piece and its orbit under the name stabilizer.
Transport this set of coordinates by $P$ to obtain $A_i$ on every piece. Two choices of transport differ by a member of the first name stabilizer, which preserves the original set. The union is all coordinates, and $A_i$ is constant along $H$-orbits because $H$ acts by inner automorphisms.

The descent from $B$ to the larger group $H_i$ uses normality. Let $D_i$ be the kernel in $H_i$ on the contents of piece $i$, and write $\pi_{A_i}$ for the selected projection of $\pi$. We know $\pi_{A_i}(D_i\cap B)=1$. As both $D_i$ and $B$ are normal in $H_i$,
\begin{equation*}
    [D_i,B]\Le D_i\cap B,\qquad
    [\pi_{A_i}(D_i),\pi_{A_i}(B)]=1.
\end{equation*}
Now $\pi_{A_i}(B)$ is the whole centerless product on $A_i$, so $\pi_{A_i}(D_i)=1$. This gives a surjection of the \emph{induced} action of $H_i$ onto that product. Its kernel is normal under the induced $P_i$ by invariance of the coordinate set. Any element of $P_i$ trivial on the contents has commutator with $H_i$ inside $D_i$, so the action on factors descends as well.
\end{proof}
\fi

\section{The vector in the primitive linear case}\label{sec:quotients-affine}
\ifoutline\else

In an affine action, a triple beginning at the origin prescribes two vectors to a linear point stabilizer. Here we show that if this linear group preserves no decomposition into summands, even one vector suffices. We will use the following estimate twice.

Let $g\in\GL_d(Q)$ have all eigenspaces of dimension at most $5d/6$. A line over $\F_Q$ is fixed exactly when its nonzero vectors are eigenvectors. Counting those vectors for each of at most $Q-1$ eigenvalues gives
\begin{equation}\label{eq:fixed-lines}
     \frac{\#\{\text{lines fixed by }g\}}{\#\{\text{lines in }\F_Q^d\}}
     \Le \frac{(Q-1)(Q^{5d/6}-1)}{Q^d-1}\Le 2 Q^{1-d/6}.
\end{equation}
The estimate is unchanged by multiplying $g$ by a scalar.

\begin{lemma}\label{lem:basics-triples-affine}
Let $L$ act faithfully and irreducibly on a finite vector space $V$ over a prime field, preserving no nontrivial direct sum decomposition as a set of summands. Let $J\trianglelefteq L$ map onto a product of simple groups as in Definition~\ref{def:basics-triples-factor}, with kernel normal in $L$ and $L$ transitive on the factors.
If $\mu>\mu_*$ there is a vector whose stabilizer in $J$ has quotient image containing no pure factor.
\end{lemma}

\begin{proof}
We write $\pi$ for this quotient. We use Lemma~\ref{lem:basics-classical-outer} for the outer automorphism group of a nonabelian simple group. We also use \citet[Proposition~5.13]{YeChuLin} for the action algebra of a simple module over a finite field. The commuting ring is a field and the action algebra consists of all linear maps over that field.

Our aim is a vector of rank one in a matrix realization of $V$. We isolate a normal subgroup $D$ so that the simple quotient information is entirely on the left matrix factor. A line there determines the column space of the vector. The two possible structures of $D/Z(D)$ require different arguments for finding this line.

\emph{Finding the normal subgroup.} For any normal subgroup of $L$, the translates of a simple submodule span $V$. Thus the restriction is semisimple, and its isotypic summands are permuted. There is only one type, and each copy is faithful on the subgroup. In particular every abelian normal subgroup is cyclic, since on a simple copy it acts in the multiplicative group of a finite field.

Choose a maximal abelian normal subgroup $Z$ and put $C=C_L(Z)$. Since $Z$ is cyclic, $L/C$ is abelian. The image $\pi(J\cap C)$ contains the derived group of $\pi(J)$ and is the full product. At each step $C$ is normal in $L$, contains $Z$ centrally and has this same surjectivity. Choose $D/Z$ minimal nontrivial normal in $L/Z$ inside $C/Z$. Such a choice exists since $C>Z$.
Then $D$ is nonabelian and $Z(D)=Z$ by maximality. If $\pi(J\cap C_C(D))$ is full, replace $C$ by $C_C(D)$ and continue. This strictly decreases $|C|$. All images tested are normal and invariant under the transitive factor action. Hence we end with
\begin{equation*}
    \pi(J\cap C)=\prod_i T_i,\qquad
    \pi(J\cap C_C(D))=1.
\end{equation*}

\emph{Removing the multiplicity space.} As a $D$-module let $V=U^m$, with $U$ simple. Put $E=\End_D(U)$, $Q=|E|$ and $d=\dim_E U$. The image algebra of $D$ acts as the full left matrix algebra on $d$-by-$m$ matrices over $E$.
Conjugation by $L$ preserves this image algebra since $D$ is normal. Its action on the center $E$ is by field automorphisms, so the kernel $L_0$ of that action has cyclic quotient in $L$. Any $g\in L_0$ acts by a left and a right matrix. Indeed an $E$-automorphism of the full matrix algebra is inner, since twisting its natural simple module gives another copy of the same module. After removing the left matrix, a map commuting with the matrix units is right multiplication. Thus, writing $\Mat_{d\times m}(E)$ for $V$, the actions have the form
\begin{equation*}
    gM=A_g M B_g^{-1},\qquad
    \sigma(g)=[A_g]\in\PGL_d(E).
\end{equation*}
The projective class removes the scalar ambiguity in $A_g$. An element of $L_0$ centralizes $D$ exactly when it commutes with its image algebra, hence exactly when its left matrix is scalar. Thus
\begin{equation*}
    \ker\sigma=C_{L_0}(D),\qquad J_0=J\cap L_0,\qquad
    \pi(J_0)=\prod_i T_i.
\end{equation*}
Since $J/J_0$ is cyclic, $\pi(J_0)$ contains the derived group of $\pi(J)$, which is the full product. The commutator of $J_0\cap C_L(D)$ with $J\cap C$ lies in $J\cap C_C(D)$ by normality. Thus $\pi(J_0\cap C_L(D))$ centralizes the full product and is trivial. Hence $\pi|_{J_0}$ factors through $\sigma$. It suffices to find a line in $E^d$ whose stabilizer in $\sigma(J_0)$ excludes every pure factor in the quotient. Use a rank-one matrix $v$ with that column space. For each $g\in (J_0)_v$, $A_g$ preserves this line, since right multiplication by $B_g^{-1}$ preserves column space.

To pass back to $J$, the quotient $J_v/(J_0)_v$ embeds in $J/J_0$, so $\pi(J_v)/\pi((J_0)_v)$ is cyclic. Each pure factor in $\pi(J_v)$ is perfect and would have to lie in $\pi((J_0)_v)$. This proves the claimed reduction to a line.

The minimal normal subgroup $D/Z$ is elementary abelian or a direct product of isomorphic nonabelian simple groups as at the beginning of Section~\ref{sec:width-structure}.

\emph{The elementary abelian case.} Suppose $D/Z$ is elementary abelian. Its commutator pairing with values in the cyclic group $Z$ of scalars on $U$ is nondegenerate since $Z(D)=Z$. Representatives of distinct cosets give simultaneous eigenvectors for conjugation by $D$ with distinct eigencharacters, so they are linearly independent in $\End_E(U)$. In particular $|D/Z|\Le d^2$. Since $L_0$ fixes $Z$ pointwise, its image by conjugation on $D$ is $\sigma(L_0)$.
The kernel on $D/Z$ injects into $\Hom(D/Z,Z)$ by central differences, of size at most $|D/Z|$. Counting images of generators gives
\begin{equation*}
    \log|\sigma(L_0)|\Le 4\log^2 d+2\log d.
\end{equation*}
A noncentral element of $D$ is conjugate in $D$ to a nontrivial scalar multiple of itself, so every eigenspace has dimension at most $d/2$. Let $g$ be a $d$-by-$d$ representative of a nonidentity element of $\sigma(L_0)$. It fails to commute with some $a\in D$. The commutator $gag^{-1}a^{-1}$ has fixed space of dimension at most $d/2$, also when it is a nonidentity scalar. For any scalar $\lambda$,
\begin{equation*}
    d/2\Le \rk(gag^{-1}-a)
        =\rk((g-\lambda I)a-a(g-\lambda I))
        \Le 2\rk(g-\lambda I).
\end{equation*}
Thus every eigenspace of $g$ has dimension at most $3d/4$. In particular \eqref{eq:fixed-lines} applies. Here $d>2^{16}$, since otherwise the displayed order bound would give $|\sigma(L_0)|\Le 2^{1056}<\mu$. For $d\Ge 2^{16}$,
\begin{equation*}
    4\log^2 d+2\log d+2<d/6,
\end{equation*}
by checking the endpoint and differentiating. As $Q\Ge2$, the union bound over all nonidentity elements of $\sigma(L_0)$ gives a line fixed by none of them.

\emph{The nonabelian case.} Suppose $D/Z=S^e$ for a nonabelian simple group $S$. We first exhibit $e$ tensor factors. Either they realize the required simple groups directly, or their permutations account for the quotient.

For each simple factor take the last derived subgroup of its preimage in $D$. These perfect groups commute since their mutual commutators are central. They generate $D$ together with $Z$. Over an algebraic closure of $E$, the module $U$ remains simple by the full image algebra. It is a tensor product of simple modules of these commuting groups.
Indeed for the first group its isotypic spaces are preserved by all the others, so it has a single type. The others act on the multiplicity space, which must be simple for them. Indeed any proper nonzero submodule there would give a proper nonzero submodule of the tensor product under all groups and $Z$, hence under $D$. Iterate. Each group acts nontrivially because $U$ is faithful.
Their image algebras over $E$ are permuted by $L$, possibly with field automorphisms, and after scalar extension are full matrix algebras on their tensor factors. For the last point, products of the image algebras must span the full matrix algebra on the tensor product because $D$ and the scalars do. A proper subspace in one factor would make the product of dimensions less than $d^2$.
Hence each has dimension $d_0^2$ over $E$ for a common $d_0\Ge 2$, and $d=d_0^e$.

\emph{The quotient on the tensor factors.} If $\pi(J\cap D)\ne1$, it is full, and $(J\cap D)Z=D$ by minimality of $D/Z$. Thus $D'\Le J_0$ and $\pi(D')$ is full. Also $D'\cap\ker\pi\Le Z$, since otherwise multiplying that intersection by $Z$ would give $D$, forcing $\pi(D')=1$.
The group $D'$ is perfect since it is the product of the commuting perfect covers. Indeed $D$ is generated by them and $Z$ and each cover belongs to $D'$. The kernel of $\pi$ in $J_0$ centralizes $D'$ modulo $Z$, hence exactly, since the commutator with a fixed kernel element gives a homomorphism $D'\to Z$. It fixes $Z$ and therefore lies in $\ker\sigma$.
Conversely $\ker\sigma\cap J_0$ is killed by $\pi$. We obtain
\begin{equation*}
    \sigma(J_0)=\sigma(D')\simeq D/Z\simeq\prod_i T_i.
\end{equation*}
Each pure factor acts projectively through its own tensor factor. If it preserved a line in the tensor product, its perfect cover would act trivially on that line. The restriction to this cover is a sum of copies of a nontrivial simple module. Thus any line works.

\emph{The quotient on the factor names.} Suppose instead $\pi(J\cap D)=1$. Conjugation embeds $\sigma(L_0)$ in $\Aut(D/Z)$ because $\Hom(D/Z,Z)=1$. The subgroup of $J_0$ inducing inner automorphisms has abelian image under $\pi$. In fact for $a,b$ in this subgroup choose $c\in D$ inducing the same inner automorphism as $b$. Then $\sigma([a,b])=\sigma([a,c])$ and $[a,c]\in J_0\cap D$.
The kernel on the $e$ factors modulo this inner subgroup is solvable by Lemma~\ref{lem:basics-classical-outer}. Its entire image under $\pi$ is therefore solvable and normal in $\prod_i T_i$, hence trivial. The quotient on $J_0$ factors through a permutation group of degree $e$, so $e\Ge\mu$ by Lemma~\ref{lem:basics-triples-projection}.

A projective element is determined by its conjugation on the $e$ matrix algebras since these generate the full algebra. Permuting them and choosing the linear maps between them gives
\begin{equation*}
    \log_Q|\sigma(L_0)|\Le ed_0^4+\log(e!)<d/12.
\end{equation*}
For the last inequality divide by $d_0^e$ and use $e/2^{e-4}+e^2/2^e<1/12$ for $e\Ge16$. For a representative $g$ moving a tensor factor, take in that factor over the algebraic closure an idempotent $F$ of relative rank $a=\lfloor d_0/2\rfloor/d_0$. Its conjugate is an idempotent in another factor. They act independently on the two factors, so the dimensions where exactly one acts as identity add to $2a(1-a)d$. Hence
\begin{equation*}
    d/3\Le 2a(1-a)d=\rk(gFg^{-1}-F)
                          \Le 2\rk(g-\lambda I).
\end{equation*}
The last inequality follows by expanding the commutator with $g-\lambda I$. By \eqref{eq:fixed-lines} there is a line preserved by no element moving a factor, as $2Q^{1-d/6}Q^{d/12}<1$. Its stabilizer in $\sigma(J_0)$ maps trivially to the required quotient. The rank-one vector argument now applies.
\end{proof}
\fi

\section{One triple for all the factors}\label{sec:quotients-visibility}
\ifoutline\else

We now treat the transitive case. For a single factor a triple will force a proper subgroup of the quotient. For several factors we will only force the absence of any pure factor. As we shall see, this is just what we need to construct a function which is centered separately in all coordinates.

\begin{theorem}\label{thm:basics-triples-visibility}
In Definition~\ref{def:basics-triples-factor} suppose $H$ is transitive on $X$ and $\mu>\mu_*$. Some $v\in X^3$ detects the product. Equivalently the stabilizer of the $K$-orbit of $v$ in $H/K$ contains no pure factor. For each $i$ let $B_i$ be the kernel of the map from $H$ to $T_i$.
Whenever the stabilizer image has proper projection in $T_i$, the $B_i$-orbit of $v$ is a nonfixed point for that factor. The existence of a simultaneous test does not require the proper-projection condition in every coordinate.
\end{theorem}

\begin{proof}
We induct on $|X|$, which is at least $\mu$ by Lemma~\ref{lem:basics-triples-projection}. We first turn the induction hypothesis into a coloring on a smaller set. When the smaller set indexes simple factors, strips of such factors or vector space summands, the two bits of that coloring will be encoded by two points in the original action, together with a base point.

The identity of stabilizer images with stabilizers on quotient orbits follows because if $h$ takes $v$ into $Kv$, multiplying $h$ by an element of $K$ can make it fix $v$. The same observation applies to each $B_i$.

When passing to a different permutation action of $P$ with kernel $D$, if $D\cap H\Le K$ then the quotient of $H$ still factors through that action. The new ambient image acts on the quotient as before since $[D,H]\Le D\cap H\Le K$. We use this observation at smaller degrees.

\emph{A consequence in smaller degrees.} At any smaller degree with $P$ transitive and $H$ possibly intransitive, there is a coloring by two bits whose stabilizer in $H$ detects every factor. Use the $H$-orbits as pieces in Lemma~\ref{lem:basics-triples-pieces}. The kernel in $H$ on names is all of $H$, so we are in the full image case. On each piece its induced group is transitive.
Apply induction to the quotient selected on that piece and mark the distinct entries of its detecting triple with distinct nonzero colors. Use zero elsewhere. The stabilizer in $H$ fixes each marked point, so projecting onto the assigned coordinates shows it contains no pure factor in its image.
There are at most three marked points per orbit, and orbits receiving marks have size at least $\mu$ by Lemma~\ref{lem:basics-triples-projection}.

\emph{An imprimitive action.} If $P$ has a nontrivial system of blocks, apply Lemma~\ref{lem:basics-triples-pieces} to the blocks with the points as contents. If the kernel on names is killed by $\pi$, apply induction on the names and choose one point in each block of the resulting triple, repeating points when necessary. Fixing the points forces the blocks to be fixed, so the triple works. Otherwise one block suffices since $H$ is transitive.
Its stabilizer in $H$ acts transitively inside, since an element taking one of its points to another preserves the block. Its stabilizer in $P$ is transitive on the selected factors, which now include all factors. Apply induction inside the block. Fixing one of these points already preserves the block, so the resulting triple works in the original action.

\emph{A nonabelian minimal normal subgroup.} We may take $P$ primitive. Choose a minimal nontrivial normal subgroup $N$ of $P$ inside $H$. It is transitive by primitivity. First suppose $N=S^I$ is a product of nonabelian simple groups. If $\pi(N)\ne1$, this map identifies $N$ with the full target, by minimality and transitivity on factors. Then $H=NK$ and $[N,K]=1$.
For $K=1$ the stabilizer of a single point cannot contain a normal factor of $H$ by faithfulness and transitivity. If $K\ne1$, both $N$ and $K$ are transitive. The centralizer of a transitive group acts freely, so these are opposite regular copies. Identify $X$ with $N$ by taking the base point to the identity. Its stabilizer in $H$ acts by conjugation, with the conjugating element its $N$ component.
Also fix an element of $N$ nontrivial in every coordinate. The resulting image lies in a product of proper centralizers. Repeating a point completes a triple.

\emph{Passing to factor names.} Assume now $N\Le K$. The subgroup $C_H(N)$ is normal in $P$. If nontrivial it is transitive and is the full opposite regular copy, since $N$ must then be regular. It too is minimal normal in $P$. Indeed $P=NP_o$ at a point $o$, and $P_o$ acts by the same automorphisms on the two regular copies under the usual identification by inversion. Thus it permutes the simple factors transitively on both sides.
Apply the case just proved if $\pi(C_H(N))\ne1$. Otherwise $\pi$ factors through the $H$-action on the indices $I$. To see this, the kernel of that action modulo $NC_H(N)$ embeds in $\Out(S)^I$. It has solvable image by Lemma~\ref{lem:basics-classical-outer}. The image is normal in the product of simple groups, so it is trivial.

\emph{Point stabilizers with proper projections.} Write $D=N_o$. The projections of $D$ on the simple factors are all proper or all full, since $P_o$ acts transitively on $I$. In the proper case their product $D_0$ is normalized by $P_o$. Thus $P_o\Le D_0P_o<P$, where the strict inclusion follows by intersecting with $N$. Maximality of the point stabilizer gives $D=D_0$. We have $X=N/D$ as a product of nontrivial coset spaces, so $|X|\Ge2^{|I|}>|I|$.
Apply the smaller-degree coloring to the action on $I$. For each of the two bits choose a point of $X$ differing from $o$ in precisely the coordinates carrying that bit. The point $o$ and these two points impose the coloring because every element of $P_o$ transports the distinguished coordinate cosets.

\emph{Point stabilizers with full projections.} In the full case Lemma~\ref{lem:basics-triples-projection} writes $D$ as a product of diagonals on a partition $\cJ$ of $I$ into sets called \emph{strips}. No strip is a singleton, since a whole normal factor of $N$ in $D$ would fix $X$. This partition is invariant under $P_o$ and therefore on indices under $P=NP_o$. In particular $P$ is transitive on its strips. We have
\begin{equation*}
    |X|=|S|^{|I|-|\cJ|}\Ge |S|^{|I|/2}>|I|.
\end{equation*}
If the kernel in $H$ on strips is killed by $\pi$, apply the smaller-degree coloring on the strip names. Use the same encoding on the product of strip coset spaces, with the zero bit represented by the distinguished coset and the other bit by any different coset in that strip. Otherwise take the strips as pieces of $I$, using Lemma~\ref{lem:basics-triples-pieces} with the action on $I$ through which $\pi$ factors.
Select one strip per $H$-orbit of strips. On a selected strip $J$ its stabilizer in $P$ acts transitively on its axes.
Apply the smaller-degree coloring to its selected quotient. It marks at most $3|J|/\mu<|J|/2$ axes, and at least one is marked since the whole group there maps onto a nonempty product. Color all other strips zero.

\emph{Recovering the marked coordinates.} Encode each bit by a coset in $N/D$. In every strip use coordinates identifying its diagonal, and put a fixed nonidentity element for bit one and the identity for bit zero. In a strip the partition into equal entries is intrinsic to this coset, since changing the representative multiplies by a common element on the right.
It is transported under $P_o$ since preserving the diagonal uses a common automorphism in the identified coordinates. For each bit the strict majority class gives the zeros.

One can illustrate the encoding alone on a strip of nine letters, without the large-degree hypothesis. Take two rows in $S^9$. Here $a\ne1$. In the first row we have already changed the representative by a common right multiplier $c$ and in the second by a multiplier $d$. The two representatives are
\begin{equation*}
   \begin{array}{c|ccccccccc}
      &1&2&3&4&5&6&7&8&9\\ \hline
      \text{first}&c&c&c&ac&c&c&c&ac&c\\
      \text{second}&d&ad&d&d&d&d&d&ad&d
   \end{array}.
\end{equation*}
The exceptions to the two majority classes are $\{4,8\}$ and $\{2,8\}$. Hence the marked coordinates carry the three different nonzero colors. Only the equality pattern in each row was used.

An element of $H$ fixing $o$ and these two cosets preserves all bits. Within each strip orbit it must preserve the one selected strip, hence its image excludes every pure factor assigned to that strip. The assignments cover all factors by Lemma~\ref{lem:basics-triples-pieces}.

\emph{An abelian minimal normal subgroup.} The remaining possibility is a regular elementary abelian normal subgroup $N=V$. Indeed an abelian transitive subgroup acts freely. Identify $X$ with $V$. Then $P=V\rtimes L$ and $H=V\rtimes J$, where $L$ is the linear action of $P_o$ on $V$, and $J\trianglelefteq L$. The translations are killed by $\pi$, and $L$ is irreducible by primitivity.
If it permutes no nontrivial decomposition into summands, apply Lemma~\ref{lem:basics-triples-affine} to find a vector and take it together with two copies of the origin.

Otherwise the action on the summands is transitive by irreducibility. Apply Lemma~\ref{lem:basics-triples-pieces} to $J\trianglelefteq L$ on the summands with their vectors as contents. If the name kernel in $J$ is killed by $\pi$, color the names by the smaller-degree result and encode each bit by the nonzero components of a vector. The number of summands is at most $\dim V<|V|$.
If the name kernel maps onto the quotient, select one summand per $J$-orbit. On that summand take the induced linear stabilizers together with \emph{all} its translations, sending the translations to identity in the selected quotient. The smaller normal affine group is transitive and normal in the larger one. By Lemma~\ref{lem:basics-triples-pieces} the quotient kernel and the action on selected factors satisfy the induction hypotheses. The degree is strictly smaller. Induction gives a triple which can be translated to start at zero.
The remaining two vectors are not both zero, since the origin stabilizer still maps onto the selected product.

Add the second vectors across selected summands and do the same with the third vectors. Together with the origin the two sums force each selected summand to be preserved under $J$, because they jointly have support precisely on the selected summands. Their restrictions now exclude all assigned pure factors. This completes the induction.
\end{proof}

There are two useful forms of the conclusion. The one-factor version does not need transitivity. It gives an explicit list of points moved in a quotient action, at a cost polynomial in the original degree.

\begin{corollary}\label{cor:basics-triples-single}
Let $H\Le\Sym(X)$ map onto a nonabelian simple group $T$ of least index greater than $\mu_*$, with kernel $K$. Some $K$-orbit on $X^3$ moves under $T$. The full list of nonfixed orbits can be found by traversing the $K$-orbits and testing the generators of $H$ on them. This uses polynomial time in the permutation presentation with generators of $K$.
\end{corollary}

\begin{proof}
The quotient factors through a single $H$-orbit by Lemma~\ref{lem:basics-triples-projection}. On that orbit apply Theorem~\ref{thm:basics-triples-visibility} with the ambient group equal to the transitive image. The stabilizer of the triple has proper image in $T$. Hence the corresponding $K$-orbit moves. Testing all the orbits has the stated cost since there are only $|X|^3$ triples.
\end{proof}

For the second application we keep the transitivity hypothesis. We use the action of $H/K$ on the $K$-orbits of triples. A function constant on these orbits has \emph{average zero under a factor} when the sum of its translates by the elements of that factor is the zero function.

\begin{corollary}\label{cor:basics-triples-centered}
Under the transitive hypotheses of Theorem~\ref{thm:basics-triples-visibility} with $\mu>\mu_*$, there is a nonzero real function on $X^3$, invariant under $K$, with average zero separately under each pure factor of $H/K$.
\end{corollary}

\begin{proof}
For the triple $v$ of Theorem~\ref{thm:basics-triples-visibility} write $D=\pi(H_v)$. The $H/K$-orbit of $Kv$ is the coset space $(\prod_iT_i)/D$. On each proper projection $D_i<T_i$ take the function $\mathbf 1_{D_i}-|D_i|/|T_i|$ on $T_i$. This is invariant on the right under $D_i$, centered and positive at the identity.
The full projections split into diagonals by Lemma~\ref{lem:basics-triples-projection}, all of length at least two because no pure factor is in $D$. For these projections the centered indicator of a single coordinate would be identically zero, so we use a common average on the strip.

On a strip of length $a\Ge2$ identify its coordinates with the same group $T$ of order $m$ and take
\begin{equation*}
    F(g_1,\ldots,g_a)=\sum_{t\in T}\prod_{j=1}^a
                  \big(\mathbf 1_{g_jt=1}-1/m\big).
\end{equation*}
Right multiplication of all $g_j$ by the same element permutes the summation variable $t$. With the other coordinates fixed, averaging in $g_j$ kills every summand. At the identity the term $t=1$ contributes $(1-1/m)^a$ and each other term contributes $(-1/m)^a$. Thus
\begin{equation*}
          F(1,\ldots,1)=m^{-a}\bigl((m-1)^a+(m-1)(-1)^a\bigr)>0.
\end{equation*}
Multiply the functions over the proper projections and the strips. The product is right $D$-invariant by the splitting in Lemma~\ref{lem:basics-triples-projection}. It is positive at the identity and averaging over any one factor gives zero. Descend to the coset space, pull back to the triple orbit and extend by zero. The complement is invariant, so all the separate averages vanish everywhere. This argument needs no enumeration of $T$.
\end{proof}

We have seen that information about a quotient can sometimes be read on a domain of bounded tuple length. In the next chapter we choose quotients by the orders and kinds of their simple factors. An important question there will be how to retain a small permutation action while discarding the factors above a cutoff.
\fi
\space%
\fi

\ifnum\LastChapter>5
\chapter{Residual subgroups and lists of cosets}\label{ch:residual}
\ifoutline\else
Definition~\ref{def:basics-model-compact} gives two size bounds for a group in $\mathfrak C(k;A,C)$. We may inspect a faithful permutation domain with at most $2^{Ak}$ points, but listing the group could take as many as $2^{Ck^2}$ steps. For instance $\GL_k(2)$ acts on $2^k$ vectors and has order $\prod_{i=0}^{k-1}(2^k-2^i)$. The elementary matrices adding one coordinate to another have at most $2^{2k}$ conjugates, by writing their differences from the identity as matrices of rank one. We can hope to work with such elements even when the whole group is too large.

Following \citet[Appendix~B]{HJSub26}, we isolate a normal subgroup with all the large nonalternating factors and bound the sizes of conjugacy classes generating this subgroup. We track both $A$ and $C$ and the dependence on the cutoff. We also give a shorter argument for transferring large simple sections between groups with the same tuple orbits. It uses tuples of length $18$ in place of $36$.

The last sections deal with the quotient left over after the large factors have been removed. An action of this quotient can involve a list of cosets, specified by their representatives, in a space of very large index. We give the algorithm of \citet[Appendix~A]{HJSub26} which compares the occupied cosets in time depending on the size of the list.
\fi

\section{The residual for a class of simple groups}\label{sec:basics-residual}
\ifoutline\else

We shall usually test a simple group by its order, except that we permit all alternating groups regardless of order. We start with the general definition, since we will also use other tests.

\begin{definition}\label{def:basics-residual-cut}
Let $G\in\mathfrak C(k;A,C)$ and $0<\theta\Le1$. For this chapter call a simple group \emph{high} if it is nonabelian, nonalternating and has log order $>\theta k^2$. All other simple groups are \emph{permitted}. A group is permitted if all its composition factors are. Put $D=2+A+C+\theta^{-1}$. In the assertions about this cutoff we assume $k\Ge D^{c_0}$ for a sufficiently large absolute exponent $c_0$.
In a supplied cover of $G$ we use the specified faithful action of $G$ to measure its degree. In algorithmic statements require that the comparison with $\theta k^2$ be computable in polynomial time on the supplied orders. For example, for $\theta k^2=a/b$ with positive integers $a,b$ polynomially bounded in $k$, let $s$ be the bit length of the order $|T|$ of the simple group $T$ being tested. If $a\Ge bs$, the log order is below the cutoff. Otherwise $k\Le\theta k^2<s$ by the assumed floor, so comparing $|T|^b$ with $2^a$ uses only polynomially many bits in $s$.
\end{definition}

\begin{lemma}\label{lem:basics-residual-least}
Fix any isomorphism-invariant test for permitted simple groups, including all abelian simple groups. Each finite group $G$ has a least normal subgroup $R(G)$ with permitted quotient, called its \emph{residual} for the test. It is characteristic, perfect, and has no nontrivial permitted quotient. Residuals map onto residuals of quotients. They are computable in polynomial time on permutation sections with a polynomial test on the simple factors.
\end{lemma}

\begin{proof}
Permitted groups are closed under extensions, normal subgroups and quotients by concatenating composition series. They are closed also under subdirect products. For two factors, the kernel on one factor identifies with a normal subgroup of the other. Induct by adding factors. Thus the intersection of all the indicated normal subgroups has permitted quotient. It is characteristic. If $U$ were proper normal in $R(G)$ with permitted quotient, let $U_0$ be the intersection of the $G$-conjugates of $U$. Then $R(G)/U_0$ would be permitted by the subdirect product assertion and $G/U_0$ by the extension assertion, contradicting minimality. Taking the abelianization proves perfection.

For a surjection $G\to H$, the preimage of $R(H)$ has permitted quotient, and $H$ modulo the image of $R(G)$ is a quotient of a permitted group. These two inclusions give equality.

Compute by descending a chief series, starting with the residual of the trivial quotient. In one step write $\bar G$ for the new quotient group, $M$ for the chief layer and $L$ for the preimage of the old residual in $\bar G$. By the projection assertion the new residual $R$ satisfies $RM=L$. If $M$ is not permitted then its image in $\bar G/R$ is trivial. Indeed that image is a permitted normal subgroup and is either trivial or isomorphic to $M$ by minimal normality. Thus $M\Le R$ and $R=L$ in this case.

Suppose $M$ is permitted and abelian. We have
\begin{equation*}
                  [L,M]=[RM,M]=[R,M]\Le R\cap M.
\end{equation*}
If the commutator is nontrivial then $M\Le R$ by minimal normality, giving $R=L$. If it is trivial then $M$ is central in $L$ and $L'=R'=R$ by perfection.

For permitted nonabelian $M$ we need the \emph{outer} action.
In this case $M$ is centerless and $C_L(M)\cap M=1$. If $C_L(M)M<L$, then $R$ cannot centralize $M$, so again $M\Le R$. If $C_L(M)M=L$, then $C_L(M)$ is normal in $\bar G$ with permitted quotient, since the extra factor is $M$. Thus $R\Le C_L(M)$. Since $RM=L$ and $C_L(M)$ intersects $M$ trivially, $R=C_L(M)$.

Each step uses only series, products, commutators and centralizers from Proposition~\ref{thm:basics-groups-operations} and Lemma~\ref{lem:basics-groups-kernels}.
\end{proof}

For example, consider the test which permits every simple group except one nonabelian simple group $T$. In $\Aut(T)$ the residual is the inner group $T$. Indeed the outer group is solvable, and every normal subgroup with permitted quotient must contain $T$. In a perfect central cover of $T$ the residual is the whole cover. Its image must contain $T$, and a subgroup surjecting onto $T$ in this cover contains the derived group. Central layers may therefore be retained even though they are permitted.

\begin{lemma}\label{lem:basics-residual-large}
Suppose $G\in\mathfrak C(k;A,C)$ and use the cutoff of Definition~\ref{def:basics-residual-cut}. Write $R=R(G)$. Then $G/R$ has hereditary mixed width
\begin{equation*}
    O(\sqrt\theta\, k+\log(2+Ck)).
\end{equation*}
There are at most $C/\theta$ high composition factors. Each high simple section $T$ has a classical model of dimension $n$ over a matrix field of size $Q=p^f$, satisfying
\begin{equation*}
    n\log Q=O(Ak),\qquad
    n=\Omega(\theta k/A),\qquad
    \log Q=O(A^2/\theta),\qquad
    \log\mu(T)\Ge \sqrt{\theta/128}\, k.
\end{equation*}
All homomorphisms from $R$ to a symmetric group of degree at most $(2+Ck^2)^4$ are trivial. For each high factor the defining prime is the same in all the indicated classical models.
\end{lemma}

\begin{proof}
The test is effective by Proposition~\ref{thm:basics-groups-operations}. Alternating composition factors have degree $O(1+Ck^2)$ by order, and nonalternating nonabelian permitted factors have order at most $2^{\theta k^2}$. Apply Lemma~\ref{lem:basics-primitive-heredity}, using these bounds in the first two alternatives and taking the matrix parameter to be one. The number of high factors follows from log order additivity.

A high section has a faithful action of degree at most $2^{Ak}$ by Proposition~\ref{thm:basics-groups-operations}. The order test in Lemma~\ref{lem:basics-classical-replacement} cannot stop there, as $\theta k^2>128Ak$ under the lower bound on $k$. We obtain $n\log Q\Le2Ak$ and $n^2\log Q>\theta k^2$. These give the dimension and field bounds. The minimum-index estimate follows from Lemma~\ref{lem:basics-classical-minimum}. That last estimate holds even for a high simple group which is just specified abstractly. For $k\Ge D^{c_0}$ the lower bound on $\mu(T)$ exceeds $(2+Ck^2)^4$. No such group can occur as a section on $(2+Ck^2)^4$ letters by the degree bound. Thus the image of any indicated homomorphism is permitted, and is trivial by Lemma~\ref{lem:basics-residual-least}.

To see the intrinsic prime in these dimensions, a large classical group of characteristic $p$ has $p$-part of log order $\Omega(n^2\log Q)$ by upper unitriangular matrices on the first axes. As in Lemma~\ref{lem:basics-classical-minimum}, take $\SL_j(q_0)$ on $j=\Omega(n)$ axes with $q_0\Ge\sqrt Q$, using the paired action on their partners when present. Its upper unitriangular group has order $q_0^{j(j-1)/2}$ and meets the scalar group trivially. At any other prime $r$ its log $r$-part is at most $O(n\log Q)$ from $\GL_n(Q)$. For odd $r$ set $d=\operatorname{ord}_r(Q)$ and sum over multiples $di\Le n$.
The contributions are $(v_r(Q^d-1)+v_r(i))\log r$ by the binomial expansion. Their sum is at most $n\log Q+(n/d)\log r/(r-1)$. At $r=2$, so that $Q$ is odd, we have $v_2(Q^{2i}-1)=v_2(Q^2-1)+v_2(i)$ since $Q^2\equiv1\bmod 8$. Each odd exponent contributes only $v_2(Q-1)\Le\log Q$. Thus only the defining prime can account for a fixed positive fraction of $\log|T|$ in the stated range.
\end{proof}
\fi

\section{The groups for the different characteristics}\label{sec:residual-radical}
\ifoutline\else

We determine how the residual acts on its solvable radical. The absence of small permutation quotients is crucial. We will use it once on the list of simple factors and again on a list of simultaneous eigenspaces.

\begin{lemma}\label{lem:basics-residual-radical}
Use the hypotheses of Lemma~\ref{lem:basics-residual-large}. For $R=R(G)$ let $F$ be its solvable radical, the largest solvable normal subgroup, and $P$ its Fitting subgroup, the largest nilpotent normal subgroup. Then $R/F$ is a direct product of high simple groups and
\begin{equation*}
    [R,F]\Le P.
\end{equation*}
\end{lemma}

\begin{proof}
The socle of $R/F$ is a product of nonabelian simple groups, with at most $Ck^2$ simple factors. Its centralizer is trivial since otherwise it contains a minimal normal subgroup and the socle has trivial center. The factor permutation is trivial by Lemma~\ref{lem:basics-residual-large}. The conjugation actions on the factors are inner because $R$ is perfect and the outer groups are solvable by Lemma~\ref{lem:basics-classical-outer}. Hence $R/F$ equals this socle. Each factor is a quotient of $R$ and must be high by Lemma~\ref{lem:basics-residual-least}.

Take a chief series of $R$ passing through $F$. Its layers inside $F$ are elementary abelian. Consider an absolutely simple constituent $V$ of one such layer, in characteristic $r$. The layer becomes semisimple over the closure by splitting its finite endomorphism field, as in the proof of Lemma~\ref{lem:basics-linear-span}. Its dimension is at most $\log|G|\Le Ck^2$.
For this argument use $R,F$ also for their images on $V$, so $R$ acts faithfully. Suppose $R$ fails to centralize $F$. Let $D_1$ be the last member of the derived series of $F$ not centralized by $R$. Such a last member exists since $F$ is solvable. Then $M=[R,D_1]\ne1$ satisfies
\begin{equation*}
    M'\Le D_1'\Le Z(R),\qquad M=[R,M].
\end{equation*}
For the second equality work modulo $[R,M]$. Each commutator with a fixed member of $D_1$ now gives a homomorphism from the perfect group to a central subgroup, hence vanishes.

In particular $M$ is nilpotent of class at most two. Its Sylow $r$-subgroup is normal in $R$ and must act trivially by the fixed-vector argument. On $\End(V)$ the conjugation image of $M$ is abelian of order prime to $r$, since central elements act by scalars. Its simultaneous weight spaces are permuted by $R$.
Their number is at most $(Ck^2)^2$, so each is invariant by Lemma~\ref{lem:basics-residual-large}. On each such space the action of $M$ is scalar, so $R$ commutes with that action on $\End(V)$. It follows that $[R,M]=M$ acts trivially by conjugation on $\End(V)$, so $M$ acts by scalars on $V$. But then $[R,M]=1$ in this faithful action, a contradiction.

Returning to the original groups, $[R,F]$ centralizes every chief layer in $F$ and also the layers above $F$ since it lies inside $F$. Intersecting the series with this normal subgroup gives a central series there. Hence the subgroup lies in $P$ by Lemma~\ref{lem:basics-groups-kernels}.
\end{proof}

In particular $R/P$ is a perfect central cover of $R/F$. In the next argument we lift its commuting factors through $P$, grouping the factors of the same characteristic together. This grouping is intrinsic by the prime estimate of Lemma~\ref{lem:basics-residual-large}.

\begin{lemma}\label{lem:basics-residual-primes}
Use $R,F,P$ of Lemma~\ref{lem:basics-residual-radical}. For each defining prime $p$ take the product of the simple factors of $R/F$ of characteristic $p$. Let $R_p$ be the stable derived group of its preimage in $R$. The $R_p$ are commuting perfect characteristic subgroups with product $R$. If $P_p=O_p(R_p)$, then $T_p=R_p/P_p$ is a perfect central cover of that defining-$p$ simple product, and $Z(T_p)$ has order prime to $p$.
\end{lemma}

\begin{proof}
Each subgroup $R_p$ is characteristic in $R$ by Lemma~\ref{lem:basics-residual-large}. It still maps onto the indicated product by perfection of the latter. Thus the product of the $R_p$ projects onto $R/F$. Its quotient in $R$ is solvable and perfect, hence trivial. By Lemma~\ref{lem:basics-residual-radical}, $R/P$ is a perfect central cover of $R/F$.

For $r\ne p$ let $U=O_r(R)$ and $V=U/\Phi(U)$, with $\Phi(U)=U'U^r$ the Frattini subgroup. Indeed a maximal subgroup of a finite $r$-group is normal of index $r$ by the normalizer condition, which follows by induction through the center. The formula follows by intersecting the hyperplanes of the elementary quotient. Every lift of a basis of $V$ generates $U$, since otherwise it lies in a maximal subgroup. Thus the automorphisms trivial on $V$ form an $r$-group by their free action on the set of basis lifts of $r$-power cardinality.

The entire nilpotent group $P$ acts trivially on $V$, since $U$ acts by inner automorphisms and the other Sylow subgroups commute with it. The image of $R_p$ modulo its intersection with $P$ is a perfect central cover in characteristic $p$. In each factor the large special linear group on the first axes lifts by Lemma~\ref{lem:basics-cycles-covers}. It cannot act nontrivially on $V$, since a nontrivial action in characteristic $r$ requires at least $Q^{c n}-1$ dimensions for an absolute $c>0$ by the translation character argument of Lemma~\ref{lem:basics-classical-minimum}. The row translations normally generate this special linear group, by elementary matrices. The required dimension exceeds $Ck^2$ by Lemma~\ref{lem:basics-residual-large}.

The lifted groups normally generate the perfect central cover. Indeed the normal closure surjects onto the simple product, so the remaining quotient is both an image of the center and perfect. Thus $R_p$ acts trivially on $V$ and by perfection also on $U$, by the automorphism kernel argument. This proves that $R_p$ centralizes every other Sylow subgroup of $P$.

Different $R_p$ commute modulo $P$ by centrality of $F/P$ and perfection. For each prime $r$ at least one of a given pair centralizes $O_r(R)$. Fix an element of the other group. Write $y$ for that element and $\xi_r$ for the projection of $P$ to $O_r(R)$. For $a,b$ in the first group we have
\begin{equation*}
          \xi_r([ab,y])=\xi_r(a[b,y]a^{-1}[a,y])
                        =\xi_r([b,y])\,\xi_r([a,y]).
\end{equation*}
Here $a$ centralizes $O_r(R)$ and preserves every Sylow subgroup of $P$. This gives an antihomomorphism from a perfect group to an $r$-group. The image is trivial. This holds at every $r$, proving commutation in $R$.

Likewise, fixing $y\in R_p\cap F$ we have $[R_p,y]\Le P$ and all components of this commutator group away from $p$ are trivial by the same identity. Thus $[R_p,y]\Le R_p\cap O_p(R)\Le P_p$. Conversely $P_p$ lies in $F$ by characteristic normality and solvability. This gives the central cover $T_p$. It is a quotient over the simple product of the universal product of Lemma~\ref{lem:basics-cycles-covers}, whose center has order prime to $p$. The preimage of $Z(T_p)$ there is precisely that center since the simple product is centerless.
\end{proof}

At an odd defining prime the universal orthogonal cover might retain a central involution beyond the natural matrix group. We rule this out using two different actions. The action on a section of the normal $p$-subgroup permits us to lift such an involution centrally. The faithful permutation action then shows that the lift would have to fix every point.

\begin{lemma}\label{lem:basics-residual-natural}
In the setting of Lemma~\ref{lem:basics-residual-primes}, the product of the natural perfect groups in characteristic $p$ maps onto $T_p$ over its simple product.
\end{lemma}

\begin{proof}
Pull back to the product of universal perfect central covers, with its surjection onto $T_p$ by Lemma~\ref{lem:basics-cycles-covers}. Each factor admits the cycles of Definition~\ref{def:basics-cycles-cycles} with $a_i\Ge k/D^{O(1)}$ by Lemma~\ref{lem:basics-residual-large}. The only kernel to check is a spin involution in odd characteristic. Write $z$ for its image in $T_p$, and suppose $z\ne1$.

The action of $R_p$ on $P_p/\Phi(P_p)$ factors through $T_p$ and this space has dimension at most $Ck^2$. The spin element acts trivially on this space. For a nonzero space apply Lemma~\ref{lem:basics-cycles-spin} to the action pulled back to the universal product, using a fixed polynomial in $D$ as the parameter there. Choose an involution $\hat z$ above $z$ in $R_p$ by taking a Sylow $2$-subgroup of the preimage of $\langle z\rangle$.
It centralizes $P_p$, since its action lies in the $p$-group kernel on the Frattini quotient used in Lemma~\ref{lem:basics-residual-primes}. Thus it is the unique involution above $z$. Any other lift equals $\hat z u$ with $u\in P_p$, and $(\hat z u)^2=u^2$. The element $\hat z$ is central in $R_p$ by uniqueness.

Take any point stabilizer $H$ of $R_p$ in the given faithful action. Its projection to $T_p$ has index at most $2^{Ak}$. Pull it back to the universal product, intersect with the given universal factor, and project to its natural group $C_i$. Neither intersection nor projection increases the index. By Lemma~\ref{lem:basics-classical-single-frame} the resulting subgroup contains a full supported perfect orthogonal group on a nondegenerate space of dimension at least
\begin{equation*}
    n_i-O\big(Ak/(n_i\log Q_i)\big)>10.
\end{equation*}
Indeed $Ak/(n_i^2\log Q_i)<A/(\theta k)$ is smaller than any required fixed constant under our polynomial restriction. This excludes the full-basis alternative. The pulled-back intersection contains the derived preimage of this supported group. Indeed choose lifts inside that intersection, and all further choices differ by the central kernel over $C_i$. Its commutators thus contain the entire derived group of the preimage. By Lemma~\ref{lem:basics-cycles-covers} this includes the spin involution. Consequently the image of $H$ in $T_p$ contains $z$.

If $h\in H$ maps to $z$, its square lies in $P_p$. Thus $h^{|P_p|}$ is an involution over $z$, necessarily $\hat z$. This holds for every point, contradicting faithfulness. Hence the extra kernels vanish as claimed.
\end{proof}
\fi

\section{Small conjugacy classes in the residual}\label{sec:residual-residual}
\ifoutline\else

We collect the structure assertions and make the choices that yield short conjugacy lists. A \emph{compact coordinate} is a group with the specified action in Definition~\ref{def:basics-model-compact}. A conjugacy class here is a class in that group. If the coordinate is itself given as an image of a larger group, we can choose a preimage of every listed element without listing its conjugates in the larger group.

\begin{proposition}\label{thm:basics-residual-residual}
For a compact coordinate $G$ use Definition~\ref{def:basics-residual-cut} and take the least normal subgroup $R$ with permitted quotient. Then the following hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The quotient has hereditary mixed width $O(\sqrt\theta\, k+\log(2+Ck))$. Every nontrivial quotient of $R$ has a high composition factor. The high factors are the simple factors of $R$ modulo its solvable radical, with count at most $C/\theta$ and sizes as in Lemma~\ref{lem:basics-residual-large}.
\item We have $R=\prod_p R_p$ with commuting perfect characteristic subgroups, without requiring directness. With $P_p=O_p(R_p)$, the perfect central cover $T_p=R_p/P_p$ of the high simple product at $p$ has center of order prime to $p$ and is covered by the corresponding natural product.
\item For each $p$ the disjoint cycle families of Definition~\ref{def:basics-cycles-cycles} in that product lift simultaneously in $R_p$ as an elementary abelian group of the same exponent $\ell$, where $\ell=3$ for $p\ne3$ and $\ell=5$ for $p=3$. Each family has $a_i\Ge k/D^{O(1)}$ cycles. On every elementary abelian section of $P_p$ invariant under the lifted cycles each simultaneous weight has support at most two in total. If the section is invariant also under the normalizer in $R_p$ of the group of lifted cycles, the codimension of the fixed space of any one cycle in family $i$ is at most $2/a_i$ times the dimension of the section.
\item For each $p$, every order-$\ell$ lift in $R_p$ of an individual cycle in these families has at most $2^{D^{O(1)}k}$ conjugates in $G$. The union of the $G$-classes of one cycle lift from each high factor generates $R$. The groups, charts, epimorphisms, selected lifts, conjugacy lists and centralizers of bounded tuples of these lifts can be computed in $2^{D^{O(1)}k}$ times a polynomial in the input. The computation includes preimages and representatives on a supplied cover.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{The quotient.} Apply Lemma~\ref{lem:basics-residual-least}, Lemma~\ref{lem:basics-residual-large} and Lemma~\ref{lem:basics-residual-radical}. The only other factors of $G$ are permitted, since the radical is solvable and $G/R$ is permitted.

\textup{(2)}\enspace \emph{Prime subgroups.} Apply Lemma~\ref{lem:basics-residual-primes} and Lemma~\ref{lem:basics-residual-natural}. The faithful small-degree action in the latter proof is the one on the original compact coordinate.

\textup{(3)}\enspace \emph{Lifting the cycles.} Map the product of the cycle groups in characteristic $p$ into $T_p$. It is elementary abelian of prime exponent $\ell\ne p$ and injects into the simple product. A Sylow $\ell$-subgroup in its preimage in $R_p$ maps isomorphically onto it, since the kernel is a $p$-group. Use this subgroup for all the lifts.
Every prescribed family permutation and inversion in Lemma~\ref{lem:basics-cycles-count} is induced by conjugation in $T_p$ and hence, after lifting, up to conjugacy of the Sylow subgroup in the preimage. The correcting conjugator can be chosen in $P_p$, since the preimage is the product of $P_p$ and the chosen Sylow subgroup. Indeed we may multiply a conjugator on the side of the chosen subgroup by an element of that subgroup to remove its image. This does not change the action induced on the cycle product, since that product is abelian. Thus these symmetries all occur in the actual normalizer.

On each elementary abelian chief layer inside $P_p$ for the $R_p$-action use Lemma~\ref{lem:basics-cycles-count} with dimension at most $Ck^2$. The conjugation action factors through $T_p$, since the normal $p$-subgroup $P_p$ fixes every simple module in characteristic $p$. The dimension parameter of the cycle lemma can be chosen polynomial in $D$. A general invariant elementary section has an induced filtration by intersecting its numerator with the chief series and projecting to the section. The graded pieces are subquotients of these layers. The coprime cycle group acts semisimply, so no further characters occur. The same count on a normalizer-invariant section gives the moved fraction by symmetry.

\textup{(4)}\enspace \emph{Conjugacy and computation.} Take a selected lift $s$ and write $t$ for its image in $T_p$. Write the portion of an $R_p$-chief series inside $P_p$ as $1=U_0<U_1<\cdots<U_m=P_p$. For a coset on a layer $U_j/U_{j-1}$ fixed by $s$, the action of $\langle s\rangle$ on its representatives has a fixed point since their number is a power of $p$ and $\ell\ne p$. Thus $C_{U_j}(s)$ maps onto the fixed space on that layer with kernel $C_{U_{j-1}}(s)$. By multiplication and \textup{(3)},
\begin{equation*}
    \log[P_p:C_{P_p}(s)]\Le (2/a_i)\log|P_p|
              \Le 2Ck^2/a_i.
\end{equation*}
The conjugates of $t$ within $T_p$ are images of conjugates in the natural product. Only one component is used. There the difference of the cycle from the identity has rank at most $2(\ell-1)$ also after conjugation. Factoring a rank-$r$ difference as a product of an $n_i$-by-$r$ matrix and an $r$-by-$n_i$ matrix bounds the count by $Q_i^{O(n_i)}$.

Since $R_p$ is characteristic, conjugation by $G$ acts on $T_p$. Automorphisms of $T_p$ inject into those of its quotient by the center, the simple product. An automorphism trivial on that product differs from identity by a central-valued homomorphism from a perfect group. Hence the number of these inner classes in the full $G$-orbit is at most the product of the simple outer orders times the factorial of the number of factors. Its logarithm is $D^{O(1)}\log(k+2)$ by Lemma~\ref{lem:basics-classical-outer}.

Above a fixed conjugate of $t$ all order-$\ell$ lifts are $P_p$-conjugate, by Sylow conjugacy in the preimage of the cyclic group, with a unique element above the given generator in each Sylow subgroup. The $P_p$-orbit of each conjugate of $s$ has the same size since $P_p$ is normal in $G$. The projection count multiplied by the preceding centralizer index thus bounds the entire $G$-orbit. This count is made in $G$. It gives no assertion about the number of conjugates of an arbitrary further lift through a separate denominator.

The group generated by the specified classes is normal in $R$ and surjective modulo $F$ because the images hit every pure factor nontrivially. Its quotient in $R$ is solvable and perfect, so trivial. Use Proposition~\ref{thm:basics-groups-operations} for all series and group computations and Lemma~\ref{lem:basics-classical-replacement} for the charts. For each map from a natural product compute the derived graph over the simple product as in Lemma~\ref{lem:basics-cycles-spin}, using the existence just proved. The required vector actions have degree at most $2^{O(Ak)}$ per factor.

Construct simultaneous lifts by Sylow operations and traverse the actual conjugacy orbits with generator words. The orbit of a bounded tuple is bounded by the product of the corresponding orbit bounds. Use the stabilizer of the tuple for its centralizer. For quotient input evaluate on the faithful domain and return full preimages by the given homomorphism. This proves the stated bit bound.
\end{proof}
\fi

\section{Transferring simple sections using ordered 18-tuples}\label{sec:residual-transfer}
\ifoutline\else

Let $P\Le H$ be groups of permutations of the same set $Z$. We may know that every move by $H$ on a short tuple is realized by some element of $P$, with that element allowed to depend on the tuple. We ask which simple sections of $H$ must then be sections of $P$.

The transfer argument of \citet[Appendix~B]{HJSub26} uses a pair of triples to indicate one coordinate of a chief factor and a subgroup in it. Six such indications require $36$ letters. We can use six triples in total. By choosing the representatives of all six at once we can read the coordinate from the collection itself. We work directly with the kernel orbits of triples, so the argument also applies when their stabilizers in the simple factor are trivial.

\begin{lemma}\label{lem:basics-residual-transfer}
Suppose two permutation groups on a finite set $Z$ have the same orbits on $Z^{18}$, allowing repetitions. Then they have the same nonabelian simple section types $T$ with $\mu(T)>\mu_*$, for $\mu_*$ of Definition~\ref{def:basics-triples-factor}.

In particular for $|Z|\Le2^{Ak}$ this holds for all simple section types of log order greater than $\theta k^2$ whenever $\theta k^2>\max\{Ak,\log(\mu_*!)\}$.
\end{lemma}

\Needspace{7\baselineskip}
\begin{proof}
First suppose $P\Le H$ have the stated equality of orbits. Consider a nonabelian chief factor of $H$ and write it as
\begin{equation*}
                A/B=\prod_{j\in I} T_j.
\end{equation*}
Let $B_j$ be the kernel in $A$ of the projection onto $T_j$. The group $H$ permutes the indices by conjugation, with $hB_j h^{-1}=B_{hj}$. Its normal subgroup $A$ fixes all indices. We show that if $\mu(T_i)>\mu_*$ then $T_i$ is a section of $P$.

By Corollary~\ref{cor:basics-triples-single} the group $T_i=A/B_i$ has a nontrivial orbit $\Omega$ on the $B_i$-orbits of ordered triples from $Z$. It acts faithfully there by simplicity. The stabilizer $P_i$ of $i$ acts on the full set of $B_i$-orbits and normalizes the action of $T_i$. Let $J$ be the group induced on $\Omega$ by the set stabilizer of $\Omega$ in $P_i$. It normalizes $T_i$ on $\Omega$.

We claim that $J$ and $JT_i$ have the same orbits on $\Omega^6$. First take a nonconstant tuple $(\omega_1,\ldots,\omega_6)$ there. Choose a triple $v_1\in\omega_1$. For each $\omega_a$ choose an element of $T_i$ sending $\omega_1$ to $\omega_a$ and lift it to $A$ with identity on all the other factors. Use the identity for $a=1$. Applying those lifts to $v_1$ gives triples $v_a$ such that
\begin{equation}\label{eq:pin-factor}
       B_i v_a=\omega_a,\qquad
       B_j v_a=B_j v_1\quad(j\ne i,\ 1\Le a\Le6).
\end{equation}
Thus $i$ is the unique index for which the six orbit labels are not all equal.

Lift any desired element of $T_i$ to $g\in A$. By equality of the ordered $18$-orbits, one $h\in P$ satisfies $hv_a=gv_a$ for all six triples. For the six triples $gv_a$ the unique index in \eqref{eq:pin-factor} is still $i$, since $g$ normalizes every $B_j$. For the six triples $hv_a$ it is $hi$. Consequently $hi=i$. Also $h$ sends $\Omega$ to a $T_i$-orbit meeting $\Omega$, hence to $\Omega$. Its induced element of $J$ realizes the desired move on the six points.

For a constant tuple replace the last entry by another point of $\Omega$. Matching this new tuple matches the original point, hence the constant tuple too. We have proved the claim, since $J$ and $T_i$ generate $JT_i$.

Take a maximal proper invariant partition of $\Omega$ for $JT_i$, allowing singletons. On the parts the larger group is primitive, and $T_i$ still has a faithful image, being simple and transitive with more than one part. The two induced groups have the same six-orbits by lifting representatives. The smaller is primitive too. Indeed it is transitive and has the same pair orbits by repetition, and every invariant equivalence relation is a union of pair orbits. By Lemma~\ref{lem:basics-primitive-closure} the induced groups have the same socle. The image of $T_i$ is simple and normal in the larger induced group. It belongs to that socle and therefore to the smaller induced group. This exhibits $T_i$ as a section of $P$.

For two arbitrary groups with the same $18$-orbits let $H$ be the group they generate. Each common orbit is invariant under both, so $H$ has the same orbits. A nonabelian simple section $T$ of the first group is a section of a simple constituent $T_i$ of a chief factor of $H$. Indeed intersect a chief series with the numerator of the section and take images in $T$. At the step from $T$ to $1$ we have the required section of a chief factor. Projecting successively to its coordinates gives the assertion by Lemma~\ref{lem:basics-triples-projection}.

A faithful permutation representation of $T_i$ of degree $\mu(T_i)$ witnesses a section isomorphic to $T$, so $\mu(T_i)\Ge\mu(T)$ by the same lemma. If $\mu(T)>\mu_*$ apply the first part with $P$ the second group and take the section $T$ again. Interchanging the two groups gives equality.

Finally, $\mu(T)\Le\mu_*$ for a nonabelian simple group implies $|T|\Le\mu_*!$ by the least-index action. An abelian simple section has prime order at most $|Z|$. The two inequalities on the cutoff therefore give the last assertion.
\end{proof}
\fi

\section{Occupied cosets and simultaneous conditions}\label{sec:basics-implicit}
\ifoutline\else

Consider the group generated by $b/2$ disjoint transpositions on $b$ letters, for even $b$. On subsets taking one letter from each pair it acts regularly. A list of $m$ of these subsets specifies a function with at most $m$ nonzero values on a domain of size $2^{b/2}$. Even for $m=2$ the domain could be much too large to write down.

More generally, on a transitive domain with a point of stabilizer $L$ a label can be written as a coset $xL$. We shall compare lists using just the cosets which occur. At intermediate steps we will also need to test many conditions at once on a prescribed set of positions.

\begin{definition}\label{def:basics-implicit-data}
Let $H\Le\Sym(\Omega)$ be given on $b=|\Omega|$ points and $N\trianglelefteq H$. Each type $i$ specifies $N\Le L_i\Le H$. A \emph{label} is $(i,xL_i)$ with $x\in H$. The group $H$ acts by left multiplication on the second entry. A list gives positive multiplicities in binary on the \emph{occupied} labels, and zero elsewhere. We add multiplicities at equal labels before using the list. Allowed maps are in a supplied coset $\tau J$ with $\tau\in H$ and $J\Le H$.

A \emph{positioned table} has an explicit action on tags and one object per tag on each side. For all pairs of these occurrences, on either or both sides, we have complete map cosets in $H$, possibly empty. A map in a pair coset carries the corresponding tags. The map sets contain the identities at the individual objects and respect inverses and composition, as in Definition~\ref{def:basics-model-transport}. The denominator $N$ fixes all tags and belongs to every object's automorphism group. The problem is to impose all the pair requirements simultaneously on the actual tag moves of one allowed element.
\end{definition}

First we justify the use of an algorithm on $H/N$ even when a small faithful permutation domain has only been specified for $H$.

\begin{lemma}\label{lem:basics-implicit-denominator}
Both problems reduce to the case $N=1$ with an acting group on the same faithful domain, by polynomial operations. When $H/N$ has mixed width $h$, the resulting group has that width bound. The reduction also works for an indicated class of groups closed under extensions by nilpotent kernels.
\end{lemma}

\begin{proof}
Take a supplement $D\Le H$ as in Lemma~\ref{lem:basics-groups-supplement}. Thus $DN=H$ and $D\cap N$ is nilpotent. By Lemma~\ref{lem:basics-primitive-heredity} the width assertion follows. The original $H$-actions on the labels and the tags factor through $H/N$. Indeed $N$ is normal and lies in each $L_i$, and fixes every tag by assumption. Each nonempty object map coset is a union of $N$-cosets since $N$ lies in every object stabilizer. For lists the cosets $xL_i$ have representatives in $D$, obtained by lifting $xN$ through $D$. The new subgroups are $D\cap L_i$, obtained by lifting the generators of $L_i/N$ and including $D\cap N$.

For tables replace each nonempty map coset by its intersection with $D$, likewise using the quotient and the full inverse image. For the allowance lift $\tau N$ and use the preimage in $D$ of $JN/N$. This need not be $D\cap J$. For example take $H=C_2\times C_2$, $N$ the second factor, $D$ the first and $J$ the diagonal. Then $JN/N=H/N$, so the new group is $D$ even though $D\cap J=1$.

After comparing in $D$, project the answer to $H/N$. Pull it back inside the original allowance. For the source group this means using $J\to JN/N$, with kernel $J\cap N$, and for the target group the corresponding conjugate. For a cross witness with image $zN$, lift $\tau^{-1}zN$ in $J$ and multiply on the left by $\tau$. All steps use Proposition~\ref{thm:basics-groups-operations} for actual quotient maps. No arbitrary coset intersections were required.
\end{proof}

For a positioned table the image of each tag determines the comparison to be imposed there. We now encode these conditions as equality of two permutations on a product domain.

\begin{lemma}\label{lem:basics-implicit-diagonal}
Suppose the structural groups belong to an isomorphism-invariant class closed under sections, direct products and extensions and containing nilpotent groups. A positioned table with $H/N$ in this class reduces to polynomially many ordinary string comparisons in the class, on domains of size polynomial in $b+m+2$ for $m$ tags, with polynomial additional work. At mixed width $h$ the time is
\begin{equation*}
    (b+m+2)^{O(h)}\poly(\text{input length}).
\end{equation*}
The same reduction, using just the two copies of a common domain, applies to the intersection of two permutation cosets when their groups are in the class.
\end{lemma}

\begin{proof}
For coset intersection take the independent product of the two groups and use the relation of equality on the two faithful copies of the common domain. Preservation by a pair of maps says precisely that their permutations are equal. Use the given offsets to pull back the target relation. Take the preimage on the product and project to one coordinate. For two permutations $g_1,g_2$ of $\Omega$ we used precisely the condition
\begin{equation*}
       (g_1,g_2)\{(v,v):v\in\Omega\}=\{(v,v):v\in\Omega\}.
\end{equation*}
The comparison of the two indicators of this relation, after the offsets, is an ordinary string comparison under the product group.

For a table apply Lemma~\ref{lem:basics-implicit-denominator} first. Put two objects in the same class when a map between them exists. This is an equivalence relation on the occurrences on both sides. In each class choose a reference object with group $U$ and maps $t_y$ from it to every occurrence. Thus the maps from $y$ to $z$ are exactly $t_z U t_y^{-1}$ by Proposition~\ref{thm:basics-model-answer}. First match the classes as colors of the tags. If this fails, no simultaneous map is possible. Otherwise pull back the target by the resulting witness, multiplying the target reference maps on the left by its inverse and reindexing the tags. The remaining group $J_0$ permutes the tags preserving their classes. Pad the faithful domain with a fixed point if empty.

Let $I$ be the set of tags. On $I\times\Omega$ consider the two groups of maps
\begin{equation*}
    (y,v)\longmapsto (g y,g v) \quad (g\in J_0),
    \qquad (y,v)\longmapsto (\sigma y,u_y v) \quad (\sigma\in J_0^I,\ u_y\in U_{\operatorname{class}(y)}).
\end{equation*}
Here $J_0^I$ denotes the permutation image on tags, and the $u_y$ in the second action vary independently. Both groups are in the class by closure. For the second one use the extension by the product of the reference groups, with permutation of equal types. Call the two displayed groups $D_1$ and $D_2$. For a side $Z\in\{X,Y\}$ use the reference maps $t_y^Z$ to define $T_Z(y,v)=(y,t_y^Z v)$. Find the intersection
\begin{equation*}
        D_1\cap T_Y D_2 T_X^{-1}.
\end{equation*}
This is an intersection of two cosets, since the second set is the left translate of $T_XD_2T_X^{-1}$ by $T_Y T_X^{-1}$.

A common map first forces $\sigma y=g y$ for every $y$. On the copy of $\Omega$ belonging to $y$ it then requires
\begin{equation*}
                  g=t_{g y}^Y u_y (t_y^X)^{-1}.
\end{equation*}
Since the action on $\Omega$ is faithful, these are exactly the required tests. All copies must be retained even for $U=1$. Project back using the map from $J_0$ with its whole kernel, including the empty tag case, and restore the earlier witnesses and denominator. At mixed width take the class with the given triple of bounds. For two cosets with separate width bounds $h$, first take the coordinatewise maxima as in Lemma~\ref{lem:basics-linear-sparse}, at width at most $2h$. Apply Theorem~\ref{thm:basics-mixed-strings} to the indicated comparisons. Generator lengths can be compressed on the displayed faithful actions by Proposition~\ref{thm:basics-groups-operations}.
\end{proof}
\fi

\section{Refining a coset through one chief factor}\label{sec:residual-refinement}
\ifoutline\else

We will use a chain $H=C_0>C_1>\cdots>C_s=L$ for each type $L=L_i$. The coset of $L$ determines one coset at each earlier level. The point of the chain is that a step can be understood on a single chief factor, even when $L$ has very large index.

\begin{definition}\label{def:basics-implicit-refinement}
Fix $L=L_i$ and $N=1$. Starting at $C=H$, keep $L\Le C$. When $L<C$, choose consecutive $D>E$ in a $C$-chief series with $LD=C$ and $LE<C$. These terms exist since the products with $L$ decrease from $LC=C$ to $L1=L<C$. Set
\begin{equation*}
    S=D/E,\qquad K=(L\cap D)E/E<S.
\end{equation*}
Indeed equality in the latter inclusion would give $D\Le LE$. The group $L$ normalizes both $D$ and $E$, so its action by conjugation on $S$ preserves $K$. Given an $L$-invariant $P$ with $K\Le P<S$, let $D_P$ be its preimage in $D$ and put $C'=D_P L$. This is a subgroup and $L\Le C'<C$ since $C'\cap D=D_P$.

A \emph{prefix} at this level is a left coset $aC$. Its \emph{children} are the left cosets of $C'$ in $aC$.
\end{definition}

Choose one representative of each occupied prefix. Lifting $x\in S$ to $\hat x\in D$, we have a bijection
\begin{equation*}
                 S/P\longrightarrow \{cC':c\in aC\},
                 \qquad xP\longmapsto a\hat x C'.
\end{equation*}
Indeed $C=DL$ and $D\cap C'=D_P$. Here $S/P$ denotes a set of left cosets, with no normality assumed. If $g a C=a'C$ use
\begin{equation*}
    (a')^{-1}g a=d l,\qquad d\in D,\ l\in L.
\end{equation*}
The induced map on its children is
\begin{equation}\label{eq:child-transition}
    xP\longmapsto \bar d\,\alpha_l(x)P ,
    \qquad \alpha_l(x)=lxl^{-1}\text{ on }D/E.
\end{equation}
Two decompositions change the representative on the right by an element of $K$. Indeed if $l'=u l$, $d'=d u^{-1}$ with $u\in L\cap D$, then $\bar d'\alpha_{l'}(x)=\bar d\alpha_l(x)\bar u^{-1}$. To compute the decomposition lift in $L$ the image of $(a')^{-1}ga$ in $C/D$ and remove this lift on the right. Use Proposition~\ref{thm:basics-groups-operations} for these operations. The transitions compose as maps of actual cosets.

When $S$ is elementary abelian the action on the children is affine. For a nonabelian layer we give a way to identify a child by symbols of several kinds. In particular a diagonal condition on two simple factors can be recorded without choosing independent maps on the two factors.

\begin{lemma}\label{lem:basics-implicit-nonabelian}
In Definition~\ref{def:basics-implicit-refinement} suppose $H$ has mixed width $h$ and $S$ is a product of isomorphic nonabelian simple groups $T_j$. We can choose $P$ as follows. Given representatives of a prefix and one child, we can encode that child by a list of symbols indexed by tags with explicit transported action. The list identifies the child.
\begin{itemize}[leftmargin=1.8em]
\item For large alternating $T_j$ each list uses graphs on domains of size polynomial in $b+2$ with explicit actions on these domains.
\item In the remaining cases a tag uses a finite set of symbols on which the action of its stabilizer has order $(b+2)^{O(h)}$. Its entire local image can be traversed at this cost times a polynomial in the descriptions.
\end{itemize}
Tag counts per prefix are polynomial in $b+2$, and all graph domain degrees are bounded by an absolute power of $b+2$. Choosing $P$ and encoding one supplied child take $(b+2)^{O(h)}$ times a polynomial in the input.
\end{lemma}

\begin{proof}
The full projections of $K$ split off as a product of diagonals on disjoint strips of coordinates by Lemma~\ref{lem:basics-triples-projection}. In a strip write $\varphi_{ij}:T_i\to T_j$ for the identification. On every other coordinate write $U_j<T_j$ for the projection. Keep the diagonal strips, and take the independent product of the $U_j$ on the other coordinates, with one possible enlargement described below. This subgroup contains $K$ and is proper before the enlargement. In the absence of proper coordinates at least one strip has size at least two since $K<S$.

For $T_j=\Alt(q)$ with $q\Ge24$ take the natural action given by Lemma~\ref{lem:basics-classical-alternating}. For every proper coordinate enlarge $U_j$ to $U_j^+\Le T_j$ fixing every orbit of $U_j$ on the ordered six-tuples of natural letters setwise. The enlargement is proper, since otherwise $U_j$ would be six-transitive, contrary to Lemma~\ref{lem:basics-primitive-closure}. It is computable by Theorem~\ref{thm:basics-mixed-strings} applied to the orbit coloring under $T_j$. This group has the given width bound by inheritance, and $q\Le b$ by order and Proposition~\ref{thm:basics-groups-operations}. Isomorphisms between the natural alternating groups are transported bijections on their letters, so this enlargement is equivariant.

The choices of strips and proper factors are invariant as a system under $L$, which normalizes $K$. Indeed conjugation permutes the simple factors and transports all projections and all pair identifications. Thus the chosen product $P$ is $L$-invariant. Simple factors, pure projections and the strip identifications are computable by Proposition~\ref{thm:basics-groups-operations}. For example pair projection of a subdirect pair is either full or the graph of the link isomorphism, detectable by order and recovered by lifts. For the transport of a link compute images of its generators in the actual quotient.

\emph{The symbols.} For a proper coordinate take $x_j U_j$ or $x_j U_j^+$ as needed. For ordered pairs $i,j$ in a strip use
\begin{equation*}
    x_j\varphi_{ij}(x_i)^{-1}.
\end{equation*}
Attach the prefix and coordinate or ordered pair as the tag. Equal symbols for representatives $x,y$ mean that $x^{-1}y\in P$. In a strip the equality $y_j\varphi_{ij}(y_i)^{-1}=x_j\varphi_{ij}(x_i)^{-1}$ gives $x_j^{-1}y_j=\varphi_{ij}(x_i^{-1}y_i)$, the required identification in all the coordinates. Conversely right multiplication by $P$ preserves all symbols.

In \eqref{eq:child-transition} write $\bar d=(d_j)_j$ and let $\alpha_j:T_j\to T_{j'}$ be the isomorphism induced by $l$. Then $x'_{j'}=d_{j'}\alpha_j(x_j)$. On a strip symbol $v$ it acts by
\begin{equation*}
    v\longmapsto d_{j'}\alpha_j(v)
                  \varphi_{i'j'}(d_{i'})^{-1},
\end{equation*}
using the fact that $\alpha$ transports the links. For a proper coordinate the rule is left multiplication after an automorphism on the coset set. Thus in the nonalternating or bounded case at most $|\Aut(T_j)|\,|T_j|^2$ local permutations are possible for a fixed tag. One has $\log |T_j|=O(h\log(b+2))$ by Lemma~\ref{lem:basics-primitive-classical-size} or bounded order. Use Lemma~\ref{lem:basics-classical-outer} and traverse the action on the full local alphabet of size at most $|T_j|$, by explicit permutations and actual lifts. The local action is well-defined since the underlying child action is genuine and every possible symbol of a fixed tag occurs for some child. This costs the asserted bound with an absolute exponent.

\emph{Graphs in the alternating case.} Write $\sigma_j$ for the letter bijection giving $\alpha_j$ and put $\tau_j=d_{j'}\sigma_j$. Then $x'_{j'}=\tau_j x_j\sigma_j^{-1}$. Let $\delta_{ij}$ be the letter bijection giving $\varphi_{ij}$. Use as a pair symbol the graph of the bijection $x_j\delta_{ij}x_i^{-1}$ between the two sets of letters. The equality $\delta_{i'j'}=\sigma_j\delta_{ij}\sigma_i^{-1}$ makes this graph transport by $\tau_i,\tau_j$ on the two arguments. Composing the bijection with $\delta_{ij}^{-1}$ on the right recovers the earlier group element $x_j\varphi_{ij}(x_i)^{-1}$.

For a proper coordinate use the graph on six-tuples and their orbit names given by
\begin{equation*}
    v\longmapsto \operatorname{Orb}_{U_j}(x_j^{-1}v).
\end{equation*}
This identifies $x_jU_j^+$ by definition. Tuple positions move by $\tau_j$, orbit names by $\sigma_j$, because $(x_{j^\prime}^\prime)^{-1}\tau_j v=\sigma_j x_j^{-1}v$ with letter permutations acting on tuples entry by entry. Changing the decomposition by $u\in L\cap D$ fixes $\tau_j$ and changes $\sigma_j$ by a left element of the target proper projection on these names. Such an element fixes the names. The same change on strips preserves the link and does not change the transported graph domain. These formulas therefore give actual actions, with composition following from multiplication of decompositions. All domain sizes are polynomial since only fixed powers of $q$ occur.
\end{proof}
\fi

\section{Comparing the lists}\label{sec:residual-implicit}
\ifoutline\else

For any node $aC$ in the refinement chain, the sum of the multiplicities at its descendant leaves gives the multiplicity of its prefix. A positive prefix has at least one occupied descendant. At any one level we therefore have at most $m$ positive prefixes if the original list has at most $m$ occupied labels. We can afford to keep a row for each of them.

\begin{proposition}\label{thm:basics-implicit-implicit}
In Definition~\ref{def:basics-implicit-data} suppose $H/N$ has mixed width $h$. Complete comparison in $\tau J$ of lists with at most $m$ occupied labels on each side takes deterministic time
\begin{equation*}
    (b+m+2)^{O(h)}\poly(\text{input length}).
\end{equation*}
This includes comparison of two multisets of objects with complete pair map cosets having $N$ in every object stabilizer. When the physical positions must be transported, include them in the pair map conditions.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:basics-implicit-denominator} so the whole $H$ now has mixed width $h$. For objects choose one reference $r$ in each connected class and reference maps $t_y:r\to y$. The label $t_y U_r$ with $U_r$ the entire reference group is carried to $t_z U_r$ exactly by maps in $t_z U_r t_y^{-1}$. Thus weights on these typed labels express precisely the object problem. Process the types in succession, imposing each exact answer inside the coset returned for the preceding types. Failure for any type implies failure for the whole comparison.

\emph{The chain.} For the subgroup $L$ of the current type use Definition~\ref{def:basics-implicit-refinement} repeatedly, with the choice of $P$ in Lemma~\ref{lem:basics-implicit-nonabelian} for a nonabelian layer and $P=0$ in an elementary abelian layer. In the latter case $K$ is zero. Indeed $L$ preserves $K$ and $D$ acts trivially on $S$, so $K$ is $C$-invariant and proper in the minimal normal section. Each strict descent preserves $L$. Each descent at least halves the order. After at most $\log|H|$ steps the chain ends at $L$. Choose the chain inside the original ambient group, independently of all later restrictions of the allowed set.

At each level aggregate weights by membership tests and addition on the supplied occupied list. For example, $aC=a^\prime C$ is the test $a^{-1}a^\prime\in C$. Begin by checking the totals. At a given level assume we have aligned all occupied prefixes $aC$ with these weights. Positivity means both occupied sets are identified by this match. Pull the target back by the actual representative. The current subgroup acts on the common prefix set, so the transitions in \eqref{eq:child-transition} give genuine actions above these prefixes.

\emph{Elementary layer.} There is one vector in $S$ per child, on which a prefix move acts by an affine transformation. At any fixed prefix the conjugated tag stabilizer is a subgroup of $C$ and the linear part on $S$ is its actual chief action, since $D$ acts trivially by conjugation there. Compute the pair map cosets of the weighted lists above two prefixes as follows. First find one permitted map of these tags or return empty.
After pulling back by this map use Lemma~\ref{lem:basics-linear-sparse} for the prefix stabilizer. The ambient group of that lemma is $C$ with chief factor $D/E$. For a prefix $aC$ we use the stabilizer conjugated into $C$ by $a^{-1}$. The child action in \eqref{eq:child-transition} has translation $\bar d$ and linear part given by conjugation on $D/E$. Restore the tag map. Compute these answers for all tag pairs on both sides and between them. Impose them by Lemma~\ref{lem:basics-implicit-diagonal}. This aligns the weighted children since their single coordinate already identifies them.

\emph{Nonabelian layer.} Use the symbols of Lemma~\ref{lem:basics-implicit-nonabelian}. In the enumerated case first align the marginals of the weighted symbols at every tag. Obtain a pair table by first trying tag transport and then enumerating the local image of the stabilizer of the tag on its symbol alphabet. For each successful permutation retain its lift and the full pointwise kernel on the alphabet.
The legal permutations give the exact pair coset by Proposition~\ref{thm:basics-model-answer}. They act on the original permutation cover. Compress there, and apply Lemma~\ref{lem:basics-implicit-diagonal} to impose all the marginals. The resulting coset identifies the occupied symbol sets at corresponding tags, since all their multiplicities are positive. They have size at most $m$ per tag. In the graph case keep the tagged polynomial-size graph domains directly.

Now use one row per occupied child, giving its multiplicity as a row color. Add an explicit prefix indicator and encode each symbol either by its indicator on the occupied set at that tag or by its graph. Leave the columns of other prefixes blank, using a special color. All columns are transported by the actual remaining group. If the row counts of some color differ, reject the cross-comparison. Otherwise choose a bijection within colors and allow the full symmetric group on each row color class.
Use Proposition~\ref{thm:basics-mixed-rectangle}. Matching rows in full imposes all the symbols of one and the same child, hence identifies the child by Lemma~\ref{lem:basics-implicit-nonabelian}. The projected answer is exactly the weighted-list answer for this level, including the whole kernel on unused labels. At $C=L$ this compares the original labels.

\emph{Cost.} The number of types, levels, tags and pair computations is polynomial in $b+m+2$ apart from input reading. At every fixed level the domain of the final rectangle and those of the diagonal tests have size polynomial in $b+m+2$. The larger traversals of cost $(b+2)^{O(h)}$ are performed only for local comparisons.
Their full alphabets are removed before the width-dependent tests, which would otherwise raise an already expanded size to a power proportional to $h$ one more time. Repeated levels act on the original domains with compressed generators and multiplicities no longer than the bit length of the total weight. Thus costs add over the levels, with the stated uniform bound. For an empty list the total weight test already decides the comparison. Return both homogeneous comparisons if the cross fails.
\end{proof}

This finishes the preliminary group algorithms. In Part~\ref{part:alternating} we return to a graph. As in Chapter~\ref{ch:width} we will test small sets of letters of an alternating section. Several such tests must now be carried out together. We begin by deriving their parameters and describing the actions on which they are made.
\fi
\space%
\fi

\ifnum\LastChapter>6
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{Large alternating sections}\label{part:alternating}
\chapter{Permutations of the letters of a section}\label{ch:axes}
\ifoutline\else
Consider first the adjacency table of a graph. A permutation of the vertices prescribes the image of every ordered pair, and each pair carries a single bit. At a later stage we will have a similar table on longer tuples. Its group may be specified on the vertices of a different structure, with only some of these vertices occurring in the tuples. Even the letters of an alternating quotient may be absent from the structure.

We want to put such letters into the table. As an example, let $\Sym(q)$ act on the edges of the complete graph on $q$ vertices. In the edge action a point stabilizer leaves a \emph{pair} of letters distinguished. For two incident edges the two pairs have exactly one letter in common. We can recognize the image of a vertex from the images of these two edges and record this rule by a ternary relation.

Whenever a large alternating section occurs we will find a chief factor of the group and recover its letters from pairs of triples. We obtain the triples from Chapter~\ref{ch:quotients} and bound the number of letters distinguished by each triple using Chapter~\ref{ch:width}. The resulting relation has arity seven. We retain the action on the original points, so we can use the same arity again when another section occurs.

This part follows \citet[Section~4 and Appendices~C and~D]{HJSub26}. In this chapter we construct the letter actions, deal with the signs of the permutations on different alphabets and specify the comparisons on these alphabets which we need. In Chapter~\ref{ch:tests} we construct the tables to be compared. Chapters~\ref{ch:neighbors}--\ref{ch:dense} solve the resulting local problems, and Chapter~\ref{ch:outer} counts the calls.
\fi

\section{The size of a test}\label{sec:alternating-ports}
\ifoutline\else

When the degree $q$ of an alternating group is large we can afford to test only a few letters at a time. When $q$ is smaller we will test longer tuples. We arrange that $q$ raised to the tuple length is always bounded by a fixed power of the original input size.

For the remainder of this part the integer $N$ refers to the original problem. Every logarithm is binary. We take $x$ as in Definition~\ref{def:basics-model-scale}, with the final choice in Chapter~\ref{ch:algorithm}. The dependence on $x$ of the constants in the exponents will matter.

\begin{definition}\label{def:alternating-ports-scale}
For graphs of larger order $n\Ge2$, put
\begin{equation*}
 K=\lceil\log(2n+2)\rceil,\qquad N=4n,\qquad K_g=\lceil\log(N+2)\rceil .
\end{equation*}
Fix an integer $\kappa>\max\{\mu_*,12\}$, with $\mu_*$ as in Definition~\ref{def:basics-triples-factor}, and a sufficiently large absolute integer $a$. For a power of two $x\Ge2$ take positive rational numbers $\delta,\eta$ of order $x^{-3}$ with $\delta\Le a\eta$. Their numerators and denominators are polynomially bounded in $x$. Define
\begin{equation}\label{eq:axes-scale}
    k=aK_g,\qquad Q=\lceil N^\delta\rceil,\qquad B=2^{\lceil x/\delta\rceil}.
\end{equation}
For $Q\Le q\Le N$ write $k_q=\lceil\log(q+2)\rceil$ and put
\begin{equation}\label{eq:axes-lengths}
    r=1+\lceil8\log N/\log q\rceil,\quad h=6+\lceil18\log N/\log q\rceil,\quad m=\max\{2h,h-2+4r\},
    \quad t=\kappa m.
\end{equation}
We use $L=\lceil1000\kappa(1+\delta^{-1})\rceil$ as an upper bound on the number of operands of an address.
\end{definition}

The integer $Q$ is the least alternating degree to which this part applies. The required factor of decrease at a change of alphabet is $B$. We use $k$ for the padded scale in a comparison leaving this part of the algorithm. We keep $k,Q,B$ throughout the recursion. The lengths $r,h,m,t$ refer to the \emph{current} $q$. We will use tests on $\kappa$ letters, collecting as many as $m$ disjoint tests in a tuple of length $t$.

All ceilings can be computed exactly. For instance the integer following $1+$ in the formula for $r$ is the least $e$ with $q^e\Ge N^8$. Similarly, for $\delta=u/v$ we compare $Q^v$ with $N^u$ in a binary search. These operations have polynomial cost in the bit lengths of the results, $x$ and $K$.

We specify the order in which constants for this part are chosen. We can take $a$ above an absolute threshold independent of the constant multipliers in the cuts. Having fixed the constants in the cuts, tests and numerical constructions, choose an integer $C_W$ large enough for the bounds of order $2^{O(x^4)}$ used for scale separation. Put
\begin{equation}\label{eq:axes-window}
        W_*=2^{C_W x^4},\qquad C_{\mathrm{out}}>2C_W+2,\qquad
        K\Ge 2^{C_{\mathrm{out}}x^4}.
\end{equation}
For a doubly exponential list bound $J$ it is $\log(J+2)$ which we bound by $W_*$. We include the fixed products and powers needed in these estimates. We shall prove the required bounds with constants independent of $C_{\mathrm{out}}$. We assume $x$ sufficiently large throughout this part.

\begin{lemma}\label{lem:alternating-ports-sizes}
Under \eqref{eq:axes-window}, uniformly for $Q\Le q\Le N$ we have
\begin{equation*}
    k_q\Ge\delta\log N,\quad \log B=O(x^4),\quad t+3\Le L,\quad (t+3) k_q=O(\kappa K_g),
    \quad q^{t+1}\Le N^{65\kappa+1},\quad W_*^2=o(k_q),
\end{equation*}
as $x$ tends to infinity. For positive integers $W,J$ with $W\Le W_*$ and $\log(J+2)\Le W_*$ one has
\begin{equation*}
    (1+W\log q)(J+5)<Q,\qquad
    K_g^2=o(Q),\quad W k_q=o(k_q^2/x),\quad q^{W}=2^{o(K^2/x)}.
\end{equation*}
\end{lemma}

\begin{proof}
The bounds on $\log B$ and $k_q$ follow from their definitions. Since $1\Le\log N/\log q\Le1/\delta$, we have $r\Le10\log N/\log q$, $h\Le25\log N/\log q$, $m\Le65\log N/\log q$. This gives the two estimates for $t+3$ and the bound $q^{t+1}\Le N^{65\kappa+1}$.
Using $\log N\Ge K-1$, we obtain
\begin{equation*}
    \frac{W_*^2}{\delta\log N}
      \Le O\Bigl(x^3\,2^{(2C_W-C_{\mathrm{out}})x^4}\Bigr)=o(1).
\end{equation*}
For the product involving the list length we have
\begin{equation*}
    \log((1+W\log q)(J+5))\Le O(1)+\log K_g+\log W+\log(J+5).
\end{equation*}
The right side is $o(\delta\log N)$, since $x^3\log K_g/K_g=o(1)$. This also proves $K_g^2=o(Q)$. Since $xW_*=o(\delta\log N)$, we have $W k_q=o(k_q^2/x)$. Finally $k_q\Le K_g\Le K+1$, giving the estimate on $q^W$.
\end{proof}
\fi

\section{The question passed to the recursion}\label{sec:axes-literal}
\ifoutline\else

A comparison already has a known group and a set of allowed maps. The distinction we need is between the data defining this group and the data which we still have to match. We first make this distinction precise.

\begin{definition}\label{def:alternating-ports-literal}
A \emph{literal presentation} consists of explicit finite sets, with distinguished sorts and relations or fixed colors on tuples from them. We allow a fixed blank outside any displayed list. The allowed group must be the \emph{full} group of all permutations preserving these data. We require its generators as part of the input. For two such presentations with a nonempty allowed coset we also supply one isomorphism of the presentations.
It identifies both sides and all subsequent comparisons can be done on the same sets, with the second query pulled back by this map. The arity of a presentation is the maximum number of operands of a single relation or color.
\end{definition}

We call $a(G)$ of Definition~\ref{def:basics-primitive-mixed} the \emph{cap} of $G$ and also write it as $\operatorname{cap}(G)$. It bounds the degrees of all nonabelian simple alternating sections of $G$. A cap for a coset means the cap of its source group. Counting sections allows us to pass this bound to arbitrary subgroups, including the stabilizers of successful tests.

For a \emph{directed} comparison it suffices to give the empty set on failure, and otherwise a representative and generators of the entire homogeneous source group of solutions. The homogeneous target group then follows by conjugation. A \emph{complete} comparison gives both homogeneous groups even on failure. A directed algorithm gives a complete one by including the two directed self-comparisons on failure.

For example, the full group on an uncolored set of size $q\Ge3$ has the empty list of relations as a literal presentation. The even permutations on this same set do not have a literal presentation by relations of arity at most $q-2$ on the set alone. On tuples of such arity we can adjust the parity of any prescribed permutation by exchanging two unused images. Thus every relation preserved by the alternating group is preserved by the whole symmetric group. We will use auxiliary points and keep the group which acts on them.

\begin{definition}\label{def:alternating-ports-instance}
For an outer question designate an \emph{active set} $X$ of at most $N^2$ points of a literal presentation. This invariant set carries a faithful action of the allowed group $G$, of cap at most $N$. The full presentation can have auxiliary points. Every allowed map is determined by its action on $X$, and we give the actual generators and correspondences on the entire presentation. We use arity at most seven for the presentation.

The pending question is to compare fixed colors on an invariant list $\Omega$ of distinct ordered addresses. Preservation of this coloring is the new test. Earlier predicates may already constrain the same addresses or even imply some of their values. Each address consists of a fixed tag and a tuple of at most $L$ points of $X$, allowing repetitions. A moving qualifier must occur as an operand of the tuple. In particular, for a tag $c$ the address action is
\begin{equation*}
    g(c;x_1,\ldots,x_b)=(c;gx_1,\ldots,gx_b),
        \qquad 0\Le b\Le L.
\end{equation*}
The order used to store the addresses has no further significance. There are at most $N^{c_0}$ addresses, for a sufficiently large fixed absolute $c_0$. The task is directed. An empty list asks for the whole current coset.
In the initial question and when starting on a new alphabet the presentation size is bounded by a fixed power of $N$. In bounding later lengths we count any retained additions to those presentations explicitly.
\end{definition}

For the graph problem on equal numbers of vertices take the vertex set for $X$, its full symmetric group for $G$, and the ordered pairs for $\Omega$. Give each address its adjacency bit. We have to recover the entire coset carrying one such table to the other.

There are three ways of proceeding. We can keep the question and restrict the group, ask a question on fewer addresses, or start on an alphabet with a smaller bound on the alternating degrees. In the first case we shall need a \emph{single} continuation and a rule restoring the answer. Only in the other two cases do we allow branching. When the cap is small we will call the following operation. We specify the required time here and prove the bound in the later parts.

\begin{definition}\label{def:alternating-ports-exits}
A \emph{small-cap request} is the following operation at scale $k=aK_g$, for sufficiently large absolute $a$. We are given a literal presentation on at most $2^k$ points, of arity at most seven. The cap of the supplied group is less than $Q$. The query consists of ordinary unary colors on its points, with a blank allowed. Return a complete comparison in $2^{O(K^2/x)}$ bit operations.
We require a total input length of at most $2^k$ bits, including the query and generating list. On a domain of size $b$ each output group is given by at most $b^2$ generators. We include compression in the request. By Proposition~\ref{thm:basics-groups-operations} it takes a fixed polynomial in the original running time, which preserves the bound.

\end{definition}

To see how this operation fits the later comparisons, write $G$ for the supplied group. Whenever an action on a quotient is required we can take that quotient to be trivial. Its kernel is therefore all of $G$, exactly the group defined by the relations. The query domain is the presentation itself, so the identity map decodes its positions. The required alternating bound follows from
\begin{equation*}
    \operatorname{cap}(G)\Le Q-1<N^\delta
        \Le 2^{a\eta K_g}=2^{\eta k}.
\end{equation*}
The next construction allows us to pass from a list of addresses to this unary format.
\fi

\section{Adding records and output vertices}\label{sec:alternating-encodings}
\ifoutline\else

There are two ways to add points to a presentation. A record for an address is forced by the old permutation. A list of outputs at that address may be permuted. We first allow all permutations within such lists, then test which occurrences denote the same vertex.

For example, suppose an address $u$ has outputs $a,b$ and another address $v$ has outputs $b,c$. There are four occurrences. Exchanging the two entries of the first list alone preserves both lists as sets of occurrences. But one occurrence of $b$ now represents $a$ and the other still represents $b$. A single relation on pairs of occurrences will impose precisely the identifications we need.

We first give a bound on the alternating groups which can appear when we allow additional permutations.

\begin{lemma}\label{lem:alternating-encodings-cap}
Caps do not increase on taking sections. The cap of an extension is the maximum of the caps on the kernel and quotient. A group acting faithfully on $b$ points has cap at most $b$. A subgroup of a direct product has cap at most the maximum of the individual caps. Finally if $H\Le G$ has index at most $I$ and cap less than $s$ with $s\Ge5$ an integer, then
\begin{equation*}
    \operatorname{cap}(G)<s(1+\log_s I).
\end{equation*}
\end{lemma}

\begin{proof}
Sections of sections are sections by taking preimages. If $G$ has normal subgroup $M$ and $V/U$ is a simple section of $G$, the image of $M\cap V$ in $V/U$ is trivial or full. In the first case the section occurs in $G/M$ and in the second it occurs in $M$. This proves the extension and product assertions.
The minimum index in $\Alt(d)$ is $d$ for $d\Ge5$, by the order bound on a smaller faithful action and simplicity. Now use Lemma~\ref{lem:basics-triples-projection} for the degree assertion.

In $V/U\cong\Alt(d)$ the image $T$ of $H\cap V$ has index at most $I$. Indeed the cosets of $V\cap H$ in $V$ inject into the cosets of $H$ in $G$, and passage to the quotient by $U$ can only decrease their number.
Inside $\Alt(d)$ take the product $P$ of $\lfloor d/s\rfloor$ alternating groups on disjoint $s$-sets. The intersection $P\cap T$ projects properly on each factor, since every section of $T$ is a section of $H$. Each projection therefore has index at least $s$ in its factor. Bounding the order of the intersection by the product of the projection orders gives
\begin{equation*}
    I\Ge [P:P\cap T]\Ge s^{\lfloor d/s\rfloor}.
\end{equation*}
Now $d/s<1+\lfloor d/s\rfloor\Le1+\log_s I$, as desired.
\end{proof}

\begin{lemma}\label{lem:alternating-encodings-address}
Suppose the allowed coset of a literal presentation transports a list of distinct addresses, each consisting of a fixed tag and an ordered tuple of points in the presentation. The queries may have variable arity. Comparing the values on all addresses reduces to a unary comparison on the old presentation with one new point per address and additional relations of arity at most two. Restriction to the old points is an isomorphism of the old-data stabilizer on the enlarged presentation onto the original group.
Once tested, the values can remain as unary predicates in the presentation.

In particular a call to the operation of Definition~\ref{def:alternating-ports-exits} implements this comparison if the previous arity, resulting lengths and cap are within its limits.
\end{lemma}

\begin{proof}
Use a separate sort of records. A record $r_u$ for $u=(c;x_1,\ldots,x_b)$ carries the fixed tag and length $(c,b)$ and, for each $i$, a binary link of type $i$ to $x_i$. These predicates omit the pending value. The unique possible extension of an old map $g$ is
\begin{equation*}
    g r_{(c;x_1,\ldots,x_b)}
            =r_{(c;g x_1,\ldots,g x_b)}.
\end{equation*}
It exists because the lists are transported, and it is unique by distinctness of the addresses, including when $b=0$. Conversely every extension restricts to a previous map. This gives the generators and the allowed coset on the enlarged set.

The unary value on $r_u$ is the desired query at $u$, with blank on the old sorts. Retaining it after a successful comparison makes the answer the full literal group of the enlarged presentation. To read a group back to the old points restrict each generator to them. The construction and both readings are polynomial in the supplied data.
\end{proof}

\begin{definition}\label{def:alternating-encodings-outputs}
After identifying the two presentations, let $Z$ be their common point set with a designated set of vertices $S\subseteq Z$ in distinguished sorts. Use a list of distinct old addresses transported by the old coset as in Lemma~\ref{lem:alternating-encodings-address}. For each address $u$ there are at most $J$ distinct output vertices $y$, with values $c(u,y)$. Empty lists are allowed. Outputs may repeat across addresses or belong to $S$. New vertices lie outside $Z$. Let $S'$ be $S$ together with all outputs.
The desired maps on $Z\cup S'$ preserve $Z$ and $S$, the old presentation and every list, including the values. We may also prescribe further tests on $Z\cup S'$ after this step.
\end{definition}

\begin{lemma}\label{lem:alternating-encodings-occurrences}
For an old group of cap at most $c$ the complete comparison with lists of outputs reduces to two complete literal comparisons of cap at most $\max\{c,J\}$. Apart from forced address records, the first acts on $Z$ and tests the list sizes, and the second acts on $Z$ with one additional point per occurrence. Its queries have arity at most two. The resulting group on $Z\cup S'$ also has this cap.
If the addresses have length at most $b$, the resulting literal presentation can use the old relations, sort distinctions and new relations of arity at most $b+1$. Each comparison includes the original incidence constraints. Apart from the comparisons the cost is polynomial in the data.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Lists before coincidences.} Test sizes on the old addresses, using Lemma~\ref{lem:alternating-encodings-address} if necessary. Keep the size table with the old predicates, on the forced records or directly on the addresses when the arity allows. The induced group on $Z$ preserves both. For each list make a new point for each of its entries. Give it the occurrence sort and a link to the address record. If we retained sizes directly, give the occurrence the tag, length and ordered position links of its address instead. At this stage we give no link to $y$ as an output. An old generator or representative has a lift by arbitrary list bijections.
Together with independent full symmetric groups on the fibers, the lifts give every map preserving these links. Indeed any two maps over the same old action differ only by list permutations. This proves fullness of the presentation and the bound by Lemma~\ref{lem:alternating-encodings-cap}.

\textup{(2)}\enspace \emph{The test.} On occurrences use the unary values, the binary equality of their outputs and the binary relation to $S$ specifying equality to old vertices. Equivalently, color pairs in the disjoint union of occurrences and $S$ according to whether they have the same actual output, where each element of $S$ denotes itself.
Require exact preservation of this coloring in both directions. If there are $M$ occurrences, we need at most $M+(M+|S|)^2$ additional records to make all these queries unary. At this stage the value and equality tests together form one unary query by Lemma~\ref{lem:alternating-encodings-address}, using different tags for singletons and pairs. Every successful map induces a bijection on output vertices consistent with the one on $S$. It thus gives a bijection on $Z\cup S'$ carrying precisely the old data and all output lists.
Conversely any such bijection extends on occurrences by
\begin{equation*}
    (u,y)\longmapsto(gu,gy).
\end{equation*}
Uniqueness uses distinct outputs at a fixed address. Empty lists were already tested and require no added points. This proves equality of the solution sets, with all lifts.

\textup{(3)}\enspace \emph{Reading back.} Compute the induced generator and representative actions on actual vertices. This is a group image, so the cap persists. Directly on $Z\cup S'$ the output table on $(u,y)$, with a symbol for no output and the old sort distinguished, presents exactly these maps. Every extension satisfying that table also preserves the size test. This permits dropping the temporary copies and intermediate size records before the next layer.
Any further constraint is tested in the returned whole coset. If a cross fails at the size test, perform the second comparison on the disjoint union of the two sides with different sorts, as a single self-comparison. The group is then a direct product with the same cap bound and the two projections return the homogeneous groups. If only a directed answer was requested, we may of course stop at the first cross failure.
\end{proof}

A different use of auxiliary points is to prescribe a temporary choice. For instance we may try all images of a marked letter. We will recover the answer after forgetting the letter, so the final presentation need contain none of its temporary predicates.

\begin{lemma}\label{lem:alternating-encodings-union}
Suppose a directed literal comparison is divided into a covering family of directed comparisons with extra marks. Each branch returns, on projection to the original points, exactly the maps carrying the original data and its prescribed marks. Then the directed answer on the original data can be computed with the sum of the branch costs and an additional polynomial in the total size of their answers.
For a complete comparison apply the same hypothesis to both self-comparisons and include their branch costs and answers in these totals. The temporary marks need no place in the returned presentation.
\end{lemma}

\begin{proof}
An empty union gives an empty directed answer. Otherwise every success preserves all the permanent data and all their solutions occur. Only the projected cosets matter, so a kernel acting solely on auxiliary points causes no change. In the left-action convention, let $a$ be the first successful representative and $b$ any other one. The difference $a^{-1}b$ preserves the source. If a branch returns $bH_b$, its solutions all lie in $a\langle a^{-1}b,H_b\rangle$. Thus the successful source generators and all these differences generate the entire source group by Proposition~\ref{thm:basics-model-answer}. Compress it by Proposition~\ref{thm:basics-groups-operations}.
On cross failure the separate coverings on the two self-comparisons yield both full homogeneous groups even in this case. During each run only the compressed source generators and one successful representative need to be kept between branches.
\end{proof}
\fi

\section{Recovering the letters from triples}\label{sec:alternating-axes}
\ifoutline\else

We turn to a group with a large alternating section. We will find such a section in a chief factor. This gives a family of alphabets of the same size, permuted transitively. On these alphabets we have all the independent even permutations. Other permutations in the group may couple the destinations and the signs.

Let us quantify the observation about incident edges in the introduction. If we distinguish an ordered triple of active points, its stabilizer in any subgroup has index at most $|X|^3\Le N^6$. The following consequence of the index bound of Chapter~\ref{ch:width} will enable us to mark a short list of letters from that information.

\begin{lemma}\label{lem:alternating-axes-small-index}
If $Q\Le q\Le N$ and $D<\Alt(q)$ has index at most $N^6$, it has a unique orbit larger than $q/2$. Its complement is nonempty and has size at most $12\log N/\log q$.
\end{lemma}

\begin{proof}
We have $[\Sym(q):D]\Le 2N^6$. By Lemma~\ref{lem:basics-primitive-index} there is an alternating support $U$ with
\begin{equation*}
                       b=q-|U|=O(1+\log N).
\end{equation*}
Indeed the alternative $U=\varnothing$ is excluded by $K_g^2=o(Q)$ in Lemma~\ref{lem:alternating-ports-sizes}. Take the maximal such support. It is invariant under $D$ and transitive under $\Alt(U)\Le D$. Thus $U$ is the unique orbit of size greater than $q/2$. Since $D$ is proper we have $0<b<\sqrt q$ for sufficiently large $x$. The $b$-sets form one orbit of $\Alt(q)$, since a permutation taking one $b$-set to another can be adjusted in sign on its complement. The complement of $U$ is preserved by $D$, giving
\begin{equation*}
        N^6\Ge[\Alt(q):D]\Ge\binom qb\Ge(q/b)^b\Ge q^{b/2}.
\end{equation*}
Taking logarithms proves the assertion.
\end{proof}

\begin{definition}\label{def:alternating-axes-axes}
In a group $G$ of an outer question, consider a chief factor
\begin{equation*}
    G_1/G_0=\prod_{i\in I}\Alt(A_i),
       \qquad |A_i|=q\Ge Q.
\end{equation*}
We call $i$ an \emph{axis} and $A_i$ its \emph{alphabet}. Use disjoint alphabets, each with a chart from $\{1,\ldots,q\}$. Conjugation permutes the factors and gives bijections of the alphabets. Let $\lambda$ be this action on their disjoint union. An \emph{oriented axis} is a pair of an axis and a sign. Write $C$ for the image of $G$ on these pairs under
\begin{equation*}
    (i,\epsilon)\longmapsto (g i,e_i(g)\epsilon),\qquad
     \epsilon\in\{+1,-1\},
\end{equation*}
where $g i$ is the destination axis and $e_i(g)$ is the sign of the alphabet bijection in the charts of $i$ and $g i$. The identity $e_i(hg)=e_{g i}(h)e_i(g)$ gives an action. Write $\pi:G\to C$ for its homomorphism. Thus $\ker\lambda$ fixes every letter. The kernel of $\pi$ may move letters by even permutations within each alphabet. After aligning the two copies by an allowed map, all these definitions use the same group, charts and factors on both sides.
\end{definition}

\begin{lemma}\label{lem:alternating-axes-chart}
If $\operatorname{cap}(G)\Ge Q$ we can find a chief factor as in Definition~\ref{def:alternating-axes-axes}. For the highest such factor in a chief series, meaning the one nearest $G$, $C$ has cap less than $Q$. More generally, if a specified normal subgroup $R$ has cap at least $Q$, one can use a chief factor of $G$ within $R$, with $G_1\Le R$.

For each chosen factor the action $\lambda$ and the map $\pi$ can be computed. The image $\lambda(G_1)$ consists of all independent even permutations of the alphabets. For $c\in C$ any assignment of letter bijections with the destinations and signs given by $c$ lifts to an element of $G$. One can adjoin the alphabets and axes as forced points to the literal presentation using relations of arity at most seven. The letter images are determined by the action on $X$ alone. All constructions are polynomial in the supplied data and $N$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Chief factors.} Compute a chief series, through $R$ when required, and the simple coordinates of its nonabelian factors by Proposition~\ref{thm:basics-groups-operations}. In a nonabelian chief factor the simple subgroups that are minimal normal in that factor form one conjugacy class under the ambient group. Indeed the product of the distinct conjugates of a minimal normal subgroup is the entire factor.
They commute, and the nonabelian factor has trivial center. Hence the product is direct and each member is simple. An abelian chief factor has no nonabelian section.

An alternating section of degree at least $Q$ occurs in a simple coordinate by Lemma~\ref{lem:alternating-encodings-cap}. Use the faithful action on $X$. A nonalternating simple coordinate has least index at most $N^2$ by Lemma~\ref{lem:basics-triples-projection}. Its log order is $O(\log^2 N)$ by Lemma~\ref{lem:basics-classical-minimum}. This is less than $\log(Q!/2)$ by Lemma~\ref{lem:alternating-ports-sizes}.
An alternating coordinate containing such a section has degree at least $Q$ by the same cap bound. Thus the required factor exists. For the highest such factor $G/G_1$ has cap less than $Q$.

\textup{(2)}\enspace \emph{The actions.} The factor degree is at most $N$ by the cap assumption. Its simple coordinates have order greater than $(N^2)^{128}$ and log order exceeding any fixed multiple of $\log^2 N$ at this scale. We obtain the natural alternating representations by Lemma~\ref{lem:basics-classical-alternating}.
Each isomorphism of two such coordinates is induced by a unique bijection of the alphabets by Lemma~\ref{lem:basics-classical-outer}. To compute it, send generators of each point stabilizer over by the isomorphism and find their common fixed letter. This is unique as the stabilizer is transitive on all other letters.

Conjugation therefore gives $\lambda$ on generators. The $G_1$-action is the whole inner group of the product. In particular $G_1\Le\ker\pi$, so $C$ is a quotient of $G/G_1$ and has the asserted cap for the highest choice. Over every attained oriented action one may prescribe any alphabet bijections with exactly its destinations and signs. After lifting that oriented action the discrepancy is a tuple of even permutations.
It lifts through $G_1$ by Proposition~\ref{thm:basics-groups-operations}.

\textup{(3)}\enspace \emph{Forced points.} For $v\in X^3$ project $(G_1)_v$ to each simple coordinate by the given quotient map. The index in each is at most $|X|^3\Le N^6$. Mark in that alphabet the complement of the largest orbit if the projection is proper, and mark nothing if full. Use Lemma~\ref{lem:alternating-axes-small-index} and write $M(v)$ for the union of marks. The assignment is equivariant under $G$.
For every axis some triple gives a proper projection by Corollary~\ref{cor:basics-triples-single}, applied to $G_1$ and that coordinate. Indeed the least index of $\Alt(A_i)$ is $q>\mu_*$ as in Lemma~\ref{lem:alternating-encodings-cap}, and $G_1$ acts faithfully on $X$. For $K_i$ the kernel in $G_1$ of projection to that coordinate, the stabilizer in $G_1$ of $K_i v$ is $K_i(G_1)_v$. The orbit $K_i v$ moves precisely when the triple stabilizer has proper projection.

Every letter can therefore be marked, by the independent even motions. For a prescribed marked letter in $M(v)$ choose a tuple of even motions fixing it and making every other mark avoid the old marks. In each coordinate this is possible since each alphabet has fewer than $(q-2)/2$ marks. We can choose fresh images for the other marks, then adjust parity by exchanging two unused images. Apply a lift to get $w$. The intersection $M(v)\cap M(w)$ consists of the prescribed letter.

Define the partial map
\begin{equation*}
    X^3\times X^3\rightharpoonup \bigsqcup_{i\in I}A_i,
       \qquad (v,w)\longmapsto a
         \quad\text{if }M(v)\cap M(w)=\{a\}.
\end{equation*}
This map is equivariant and onto. Record its graph as a relation on \emph{six active inputs and one letter}. Add a binary link from each letter to its axis. Given the action on $X$, the graph forces every letter image, and the links force every axis image since each alphabet is nonempty. Conversely every old map preserves these relations with exactly these images.

We obtain the projected stabilizers by applying the quotient maps to generators. Since $|\Alt(q)|^{|I|}\Le |X|!$, we have $|I|\Le\log(|X|!)$. In particular the total number of letters is polynomial in $N$. Searching all pairs of triples and writing the graph and links takes polynomial time. Later charts use the same $X$, so their inputs never depend on the arities of earlier chart relations.
\end{proof}
\fi

\section{Signs on different alphabets}\label{sec:axes-oriented}
\ifoutline\else

An oriented axis distinguishes the two parity classes of orderings of its alphabet. To keep just these two choices we shall give the letters temporary names. In an alphabet with five letters the list of names could be
\begin{equation*}
                     *,\ *,\ 3,\ 4,\ 5.
\end{equation*}
A map preserving these names is completely determined by its sign. For a large alphabet we use the same rule. We will also have to ensure that after imposing the names the remaining group has small cap. Other large sections may still be acting on the original points.

\begin{lemma}\label{lem:alternating-axes-oriented}
Use a factor as in Lemma~\ref{lem:alternating-axes-chart} with $\operatorname{cap}(C)<Q$. Comparing unary or binary tables on the oriented axes under $C$ reduces to one small-cap request and polynomial work on the presentation, provided the size bound for the request holds. It gives the actual coset on $C$, with preimages available in the original $G$. The intermediate presentation adds at most an absolute polynomial in $N$ to the old one.
Here and below a small-cap request uses Definition~\ref{def:alternating-ports-exits} with the lengths there.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Keep the whole image.} Adjoin the chart from Lemma~\ref{lem:alternating-axes-chart} and give letters with the same number in every axis the same name, using one common name for $1,2$ together. Over each $c\in C$ there is exactly one tuple of alphabet bijections preserving these names. In the given charts its maps are the identity or $(1\,2)$ according to the sign. This tuple lifts as in the chart proof.
The new group is generated by such lifts for generators of $C$ and the old kernel of $\lambda$. Indeed, after removing a word in the lifts with the same oriented action, the alphabet action is trivial. Thus it is the full literal group with the names imposed and still covers $C$. Its action on the two letters named together in each axis realizes $\pi$ literally. The group is strictly smaller since it loses the independent even motions.

\textup{(2)}\enspace \emph{Remove other large factors.} At any stage let $G'$ be the current group mapping onto $C$. If it has cap at least $Q$, then $R=G'\cap\ker\pi$ has such cap by Lemma~\ref{lem:alternating-encodings-cap}. Take a chief factor in $R$ and impose the same names on its charts. Compute the group by lifting generators of its own oriented image, whether or not that image has small cap. The corrections needed for these new names can all be chosen in $R$.
Explicitly, if $g\in G'$ and the new names require bijections $b_i$ on the new alphabets, let $a_i$ be the bijections currently induced by $g$. Choose $b_i$ with the same destinations and signs as $a_i$. Then $(a_i^{-1}b_i)_i$ is a tuple of even permutations. A lift $r$ belongs to the new chief subgroup inside $R$, so $gr$ respects the new names and $\pi(gr)=\pi(g)$.
The new group still covers $C$. Each strict drop costs one new chart on the original $X$, and there are at most $\log(|X|!)$ drops. These charts and names are temporary.

\textup{(3)}\enspace \emph{Read the answer.} At cap less than $Q$ use Lemma~\ref{lem:alternating-encodings-address} on the table, represented on the original chart's distinguished pairs. Surjectivity shows that the projected answer is precisely the requested comparison in $C$. Every lift of a successful $C$-map satisfies the table condition, so the whole original preimage can also be recovered by Proposition~\ref{thm:basics-model-answer}.
This conclusion concerns the oriented table only. For instance an arbitrary original lift of a successful $C$-map may move earlier unnamed letters and change the pending query. We use the full preimage only to impose the oriented test.
\end{proof}

For example, suppose we have two axes. Give the first axis the same tag in the two aligned copies and the second a different common tag. Thus each axis must go to itself. Suppose the elements fixing both axes permit exactly the two sign patterns $(+,+)$ and $(-,-)$. On the first alphabet a local comparison may admit only even maps, and on the second only odd maps. There is then no joint solution, although both local comparisons succeed. We use the two orientations of each axis to impose the sign conditions simultaneously, before lifting any answers.

\begin{lemma}\label{lem:alternating-axes-join}
Let each axis in each copy carry a structure on its $q$ letters. Suppose we know all pairwise isomorphism cosets of these structures, without a sign condition, together with their automorphism groups. A local structure may include fixed tags, unary colors, an equivalence relation or a coloring on injective tuples of length $t$ from Definition~\ref{def:alternating-ports-scale}.

For the highest choice of factor one can restrict the original allowed coset to maps carrying all the local structures, with one comparison on oriented axes and polynomial work in the supplied data and $N$. The restricted group is literal when the local structures are adjoined using their actual relations and forced records. Whenever a source structure excludes some even permutation, the restriction is proper on the source side.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Tests on $C$.} In each isomorphism class choose a reference $o$ with group $U$ and maps $g_i:o\to i$. All maps $i\to j$ in this class are $g_j U g_i^{-1}$ by Proposition~\ref{thm:basics-model-answer}. Give $(i,\epsilon)$ the class name and the label
\begin{equation*}
    \epsilon\,\sgn(g_i)\sgn(U).
\end{equation*}
This is a coset in the two-element sign group. With matching class names, equality with the label of $(j,e\epsilon)$ is equivalent to
\begin{equation*}
    e\in\sgn(g_j)\sgn(U)\sgn(g_i)^{-1}
     =\sgn(g_j U g_i^{-1}).
\end{equation*}
It therefore tests existence of a local map of exactly the prescribed sign. If $U$ contains an odd permutation both signs occur, and otherwise exactly one sign occurs. Read the labels on all axes at once by Lemma~\ref{lem:alternating-axes-oriented}.

\textup{(2)}\enspace \emph{Lift and complete the local tests.} For each successful representative and each homogeneous generator in $C$, choose in each axis a map of the required sign. This takes at most a sign correction in the actual reference group. The alphabet tuple lifts in $G$ by Lemma~\ref{lem:alternating-axes-chart}. Over the identity in $C$ use the product of the even parts of the local automorphism groups.
Lift generators of this product and include the whole old kernel of $\lambda$. For any solution remove the chosen representative and the word for its $C$-image, then remove its even tuple. What remains is in that kernel. The same construction on either side gives the two groups independently on a failed cross.

\textup{(3)}\enspace \emph{The permanent presentation.} On each axis retain its type tag. Keep unary colors by name and a component partition by its equivalence relation. For tables of values on injective tuples, use the same list of addresses on every axis, putting the same reserved blank at every address of an absent table. This list is transported by all parent maps. Use Lemma~\ref{lem:alternating-encodings-address} to record the values. The resulting predicates require exactly that the induced bijections be local isomorphisms. Thus they present the computed group. The sign labels and temporary names need not be retained.
The old group induces every even permutation of one alphabet while fixing the other alphabets pointwise, which proves the strictness assertion.
\end{proof}
\fi

\section{A common refinement of the tuple colors}\label{sec:alternating-palette}
\ifoutline\else

We now specify the local structures to which we will apply Lemma~\ref{lem:alternating-axes-join}. We will have a nonconstant coloring on an alphabet. A partition preserved by all isomorphisms of these tables could already suffice, since it can exclude some even permutations. If the first useful partition appears only after fixing points, it may depend on those points. In this case we try their possible images and must compare the entire table within each trial.

Following \citet[Appendix~D]{HJSub26}, we refine the colors simultaneously over all the alphabets. In particular, all choices of a distinguished letter use one common palette. This permits counting at one letter and using the same counts at another without assuming that an isomorphism sending one to the other exists.

\begin{definition}\label{def:alternating-palette-local}
We have a collection of alphabets of size $q$, with a coloring by fixed colors of the injective ordered $t$-tuples on each alphabet, where $t=\kappa m$ is from \eqref{eq:axes-lengths}. We call the coloring the \emph{selected table}. Only a nonconstant such table needs a local restriction. A local comparison ignores all restrictions on the sign of the alphabet bijection.

A \emph{fresh request} for this comparison is an outer question with a new active set of at most $q^2$ points and cap at most $q/B$. Its presentation, groups and query together have size $q^{O(t+1)}$ with an absolute exponent, using integer color names shared within the comparison. It has just these data, with no other part of the enclosing presentation.
We ask for the exact directed answer on this new problem, including the full source stabilizer on success.

In an exact local comparison, prescribing an ordered list of distinct source points means trying all their possible images, respecting the order, and keeping the prescription until the whole colored table has passed. Such points are called \emph{pins}. Further prescriptions must be consistent with earlier ones.
We may use a fixed point for each prescribed pair, or keep only unpinned vertices and use fixed labels for pin occurrences in an address.
\end{definition}

\begin{definition}\label{def:alternating-palette-stable}
The \emph{stable palette} is obtained as follows. Use all ordered tuples of lengths $0$ through $t+3$ on each alphabet, allowing repetitions. Start with the length and the equality pattern, and the given value for an injective $t$-tuple. Refine simultaneously by retaining the old color and adding the following two records.
\begin{itemize}[leftmargin=1.8em]
\item For every choice of an ordered list of coordinates, possibly with repetitions, of length at most $t+3$, record the old color of the tuple read in those coordinates.
\item For length less than $t+3$, record the counts of the old colors obtained by adjoining one more letter.
\end{itemize}
Use the same ordered color names on the whole collection, sorting distinct signatures at each round. Stop when two tuples have the same new color exactly when they had the same old color, across the entire collection. Use the final names and their order for all subsequent choices. The pins in a tuple are its indicated prefix. A pair color at that prefix means the color with the two entries appended, on the remaining letters.
\end{definition}

\begin{lemma}\label{lem:alternating-palette-pointed}
For colors given by their ranks among all occurring values in the collection, the stable palette can be computed with $q^{O(t+1)}$ work times an absolute polynomial in the number of alphabets. Every isomorphism of the given colored tables carries the palette. Equal colors give equal counts of continuations of every specified longer color within the length bound. Restrictions on equality, other ordered reads within that bound and exclusion of pins may be included in these counts.

At a prefix of at most $t$ distinct pins, the real span of the indicator matrices of the pair colors on the remaining letters contains the identity and the all-ones matrix and is closed under transposition and matrix multiplication. We call it the pair algebra. Equal-colored prefixes have identical lists of nonempty colors and multiplication constants.
If the diagonal is a single color, every matrix in this algebra has constant row and column sums, equal to each other.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Refinement.} For $A$ alphabets there are at most $Aq^t$ original values. We charge any initial sorting of longer names to the explicit input size. In each subsequent round a rank is at most the total number of tuples. The number of tuples on one alphabet is at most $(t+4)q^{t+3}$. Each signature needs at most $(t+4)^{t+4}$ coordinate lists and $q$ extensions. These bounds are $q^{O(t+1)}$ by Lemma~\ref{lem:alternating-ports-sizes}. Every nonterminal round increases the number of colors. Thus direct sorting and repeated scans suffice. A table isomorphism preserves every signature by induction, so it preserves the final names.

At stability write $n(c,d)$ for the number of one-letter extensions of a tuple of color $c$ with resulting color $d$. This depends only on $c,d$. For example the number of two-letter extensions ending at color $e$ is $\sum_d n(c,d)n(d,e)$. Iteration gives the longer extension counts. The final color of the longer tuple determines all specified coordinate reads and equality tests, so one may sum just the allowed colors.

\textup{(2)}\enspace \emph{Pair algebra.} Equality gives the diagonal as a union of colors, and the full sum is the all-ones matrix. Transposition reads a permutation of coordinates. For the prefix $p$ let $A_c$ be the indicator matrix of pair color $c$. Write $\chi$ for the stable color. For remaining letters $i,j$ we have
\begin{equation*}
          (A_c A_d)_{ij}
          =|\{w:\chi(p,i,w)=c,\ \chi(p,w,j)=d,\ w\notin p\}|.
\end{equation*}
This cardinality is a sum of extension counts from $(p,i,j)$, using the colors of $(p,i,j,w)$. Here $w\notin p$ excludes the letters of $p$. These tuples have length at most $t+3$.
Hence it depends only on that pair color and is the same for equally colored prefixes. We obtain the list of nonempty colors by two extensions from the prefix itself. With a single diagonal color the diagonal of $A\mathbf 1\mathbf 1^{\mathsf T}$ is constant for each matrix $A$ in the algebra. This gives the row sums. Transposition gives the column sums, and the total sum shows they agree.
\end{proof}

Thus, with a prefix fixed, we can calculate a common-neighbor count without knowing the points of a representative pair. The same holds for the number of walks of any length in a graph given by a union of pair colors, by taking powers of its adjacency matrix.

\begin{definition}\label{def:alternating-palette-primitive}
Use the stable pair coloring at a prefix of at most $t$ distinct pins. With a single diagonal color, call the coloring \emph{primitive} if for every nonempty off-diagonal color the graph of that color together with its transpose is connected. This includes a single color on all distinct pairs. Valency of a color means its row sum. An \emph{endpoint cell} at a fixed letter $z$ is the set of remaining letters $y\ne z$ of a given color on $(z,y)$.
\end{definition}

\begin{lemma}\label{lem:alternating-palette-components}
For a nonempty off-diagonal color in a pair coloring with one diagonal color, the components of its symmetrization are given by a union of pair colors. They have constant size. The union of color names and the component size are identical for equal-colored prefixes. In a primitive pair coloring every nonempty union of off-diagonal colors gives a strongly connected directed graph.
\end{lemma}

\begin{proof}
On the $v$ remaining points let $A$ be the adjacency matrix of the symmetrization. The support of $I+A+\dots+A^{v-1}$ is the component equivalence. By Lemma~\ref{lem:alternating-palette-pointed} its set of color names depends only on the prefix color. The row sum of its indicator matrix is constant and gives the component size. For the last assertion the directed union has the same in-degree and out-degree at each point.
In the acyclic graph of its strongly connected components a source can have no outgoing edges by summing these equalities over that component. Iterating shows there are no edges between components. The symmetrization is connected, proving the claim.
\end{proof}
\fi

\section{The first nonconstant color}\label{sec:axes-regimes}
\ifoutline\else

A nonconstant selected table gives at least one unequal pair of colors on injective $t$-tuples. We ask how many entries a tuple needs before we can distinguish two such colors. Before giving the reduction, we specify two cases which need further analysis in Chapter~\ref{ch:neighbors}. There we will compare rows of a matrix by scalar products, and we will refer to these as the \emph{scalar cases}.

\begin{definition}\label{def:alternating-palette-regimes}
Fix a prefix of at most $t-2$ distinct letters. Write $V$ for the remaining $v=q-O(t)$ letters. The following are the two scalar cases.
\begin{itemize}[leftmargin=1.8em]
\item The pair coloring is primitive, with at least two off-diagonal colors.
\item The pair coloring has a single off-diagonal color. Its diagonal color is then also constant by repeating the first coordinate. At each $z\in V$ there is a prescribed equivalence $E_z$ on $V\setminus\{z\}$ given by a common union of pair colors at the extended prefix. It has $b_0\Ge2$ classes of size $u>q/B$, with $b_0 u=v-1$. For every distinct $y,y'$ there are exactly $u-1$ centers $z$ away from them with $yE_z y'$.
\end{itemize}
In both cases the matrices used are those on $V$ with the current prefix. We have all the colors through five further entries beyond it. In the second case, the unpointed pair algebra on $V$ and the equivalences at the separate centers $z$ serve different purposes. The former controls averages over $V$, while the latter distinguish subsets within the alphabet.
\end{definition}

\begin{proposition}\label{prop:alternating-palette-stable}
For each nonconstant selected table the common palette gives one of the following.
\begin{itemize}[leftmargin=1.8em]
\item A unary coloring with at least two colors, or an equivalence with at least two classes of size at least two. These are obtained without pins and must be transported by any isomorphism.
\item The problem of comparing the full table. After at most $t-2$ pins, the available data give either a fresh request for that table, one of the scalar cases of Definition~\ref{def:alternating-palette-regimes}, or a symmetric nonnegative rational weight $w$ on triples of the remaining $v=q-O(t)$ letters, with
\begin{equation*}
    \sum_z w(i,j,z)=1,\qquad w(i,i,i)=1.
\end{equation*}
The weight vanishes for repetitions other than all equal and has at most $3B$ positive completions per pair.
\end{itemize}
In the first case the local automorphism group omits some even permutation. The choice between the alternatives, and all rules except the prescribed point choices, are invariant under true table isomorphism. Comparing two operands in the second case takes at most $q^{O(t+1)}$ pin trials before the indicated subproblems.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{The first split.} On the given alphabet write $s<t$ for the greatest length with constant stable color on injective tuples. The empty tuple is unique on each side, and the selected $t$-table is nonconstant. Constancy propagates to shorter tuples by ordered reads and extension to an injective tuple. If $s=0$, take the unary colors.

If $s=1$, the pair coloring has one diagonal color and at least two off-diagonal colors.
If some nonempty off-diagonal color on this alphabet has disconnected symmetrization, take the first such nonempty color in the common order and use its component equivalence. Every class has size at least two by positive valency. In either partition case the transitivity of the alternating group on letters and on distinct ordered pairs proves the strict exclusion.
The full partition groups and maps are immediate from matching color names or component sizes, with all within-class permutations and all permitted class swaps.

If $s=1$ and no such split is possible, this is the first scalar case with no pin. In making comparisons one may first require equal empty-tuple colors of the two operands. These colors give the same counts at each length by Lemma~\ref{lem:alternating-palette-pointed}, and thus the same $s$ and relevant palette names.

\textup{(2)}\enspace \emph{Pointing when $s\Ge2$.} Prescribe an ordered prefix of length $s-2$ and let $V$ be the remaining set. Its distinct ordered pairs have one color. At every further point $z$ the pair coloring on $V\setminus\{z\}$ has a single diagonal color, because all injective $s$-tuples have one color and the last letter can be repeated. There are at least two off-diagonal colors.
Indeed every injective $(s-1)$-prefix has the same extension counts, and at least two injective $(s+1)$-colors occur.

If these pointed pair colorings are primitive, prescribe $z$ as well and use the first scalar case on the new remainder. Otherwise take the first nonempty off-diagonal color whose symmetrization is disconnected. By Lemma~\ref{lem:alternating-palette-components} the component rule gives for each $z$ an actual equivalence $E_z$ on $V\setminus\{z\}$ with $b_0\Ge2$ classes of size $u\Ge2$, $b_0u=v-1$, in the same colors and sizes at every $z$.
For distinct $y,y'$ the number $\lambda_0$ of centers $z$ with $yE_z y'$ is independent of that ordered pair. This is an extension count of their single unpointed color. With $y$ fixed, counting first $y'$ and then $z$, or in reverse order, gives
\begin{equation*}
    (v-1)\lambda_0
       =\sum_{z\ne y}|\{y'\notin\{y,z\}:yE_z y'\}|
       =(v-1)(u-1).
\end{equation*}
Thus $\lambda_0=u-1$.

\textup{(3)}\enspace \emph{The sizes of the classes.} When $u,b_0\Le q/B$, prescribe one center $z$ and use the full class wreath group on $V\setminus\{z\}$ with the pins fixed. This is the literal group preserving the equivalence and fixing each pin. It has a normal subgroup $\Sym(u)^{b_0}$ of permutations within the classes, with quotient $\Sym(b_0)$. Pair the classes arbitrarily across copies, then use all internal permutations and class swaps. The cap is at most $q/B$ by Lemma~\ref{lem:alternating-encodings-cap}. Compare the original selected table by a fresh request.

At most one of $u,b_0$ exceeds $q/B$, since $\log q\Ge\delta\log N>2\log B$ by Lemma~\ref{lem:alternating-ports-sizes} and $ub_0<q$. If $u>q/B$ keep $V$ at the current prefix, without prescribing the additional center $z$. Its equivalences give the second scalar case.

The remaining possibility $b_0>q/B$ forces $u<B$. The many classes exclude using arbitrary class permutations in a fresh request at this stage. Instead use their small size to bound the number of completions of any pair. For distinct $i,j,z$ put
\begin{equation*}
    w(i,j,z)=
     \frac{\mathbf 1_{jE_i z}+\mathbf 1_{iE_j z}
                    +\mathbf 1_{iE_z j}}{3(u-1)}.
\end{equation*}
Set equal triples to one and all other repetitions to zero. The expression is symmetric. For distinct fixed $i,j$ each numerator term occurs for exactly $u-1$ values of $z$, by the class sizes and the center count. This gives the stated sums and support bound.

\textup{(4)}\enspace \emph{Choices.} The same palette rules work across the collection by Lemma~\ref{lem:alternating-palette-pointed}. At each trial compare the colors of the two chosen prefixes, discarding the trial if these differ. Every pin list is chosen on the source and all possible target images are tried. Its length is at most $s-1\Le t-2$ when pins are used. A genuine map occurs in a trial, with exactly the same induced data. The number of trials is bounded by $q^t$.
Only the partition alternative supplies a restriction without a whole table comparison. In all other cases we retain the original table in the trial. We recover the coset by Lemma~\ref{lem:alternating-encodings-union}.
\end{proof}

Here is an instance of the last construction. Take the $q=2^d-1$ nonzero vectors of $\F_2^d$ for $d$ large, with $3\Le t\Le q$. Give an injective tuple the bit saying whether its first three entries sum to zero. Every invertible linear map preserves the table. Since any two distinct nonzero vectors are linearly independent, these maps are transitive on ordered pairs of distinct letters. The stable palette therefore has one color on such pairs. On triples both values are detected by extending to length $t$. Thus $s=2$.

After fixing $z$, two distinct remaining letters $y,y'$ have one color if $y'=y+z$, and another otherwise. Indeed in the second case the ordered triples $z,y,y'$ are linearly independent and are all equivalent under invertible linear maps fixing $z$, and in the first case the images of $z,y$ determine the image of $y'$. The disconnected color is a perfect matching. The classes have size two and every pair $i,j$ of distinct letters has the unique center $i+j$. For $B$ sufficiently large we are in the case $b_0>q/B$. The resulting weight on a triple of distinct letters is one if its entries sum to zero and zero otherwise. This is one way a table on long tuples leads to a relation with just one completion per pair.

In the next chapter we return to the original action on $X$. We have so far assumed the availability of a nonconstant selected table. We must either produce such a table or use the agreement of all the tests to reduce the original comparison.
\fi
\space%
\fi

\ifnum\LastChapter>7
\chapter{Simultaneous tests on disjoint sets}\label{ch:tests}
\ifoutline\else
We have an alphabet of $q$ letters and a test on a fixed number $\kappa$ of these letters. Initially all even permutations on the test can be lifted to the group of the given presentation. We seek lifts that also preserve the colors of the pending question. Imposing all the colors to find such lifts could be as costly as the original comparison.

We will inspect the list $\Omega$ of addresses a little at a time. At the beginning of a round each test $D$ asks for a set $V(D)$ of new addresses. It chooses the set using only the previously inspected values. We call this set its next \emph{slice}. Our aim for a collection $\cD$ of at most $m$ tests on one side, with $m$ as in \eqref{eq:axes-lengths}, is to prove
\begin{equation*}
            \Bigl|\bigcup_{D\in\cD} V(D)\Bigr|\Le q^{-1/2}|\Omega|.
\end{equation*}
This makes the comparisons of the new values sufficiently short.

We use the simultaneous tests of \citet[Section~4 and Appendix~C]{HJSub26}. We will compare ordered placements of disjoint tests, requiring one lift for a whole placement. As soon as two length-$m$ placements on one axis on the same side cannot be matched, we obtain a nonconstant coloring of long tuples for Chapter~\ref{ch:axes}. Until this happens, the agreement of placements will give us the bound on the union of the slices. The proof of this bound will use real functions on triples, even though the algorithm itself only computes orbits and compares lists.

If the tests finish without producing such a coloring, the lifts may still be coupled across several alphabets. We determine the couplings and use them to continue with one smaller group.
\fi

\section{One lift for several tests}\label{sec:alternating-tests}
\ifoutline\else

Fix an outer question in Definition~\ref{def:alternating-ports-instance} with group $G$ of cap at least $Q$. We call it the \emph{parent} of the comparisons made in this chapter. Assume its allowed coset is nonempty. Use the highest chief factor with alternating degree at least $Q$ as in Lemma~\ref{lem:alternating-axes-chart}, and align the two copies by an allowed map. We have the same $G$, active domain $X$ and list of addresses $\Omega$ on both sides, but the pending values can differ. A \emph{parent map} is an element of $G$, viewed as a map between the indicated copies. A \emph{solution} carries all pending values as well.

\begin{definition}\label{def:alternating-tests-pack}
A \emph{test} is an unordered $\kappa$-subset $D$ of a single alphabet. We run a common sequence of rounds for all tests on all axes on both sides.
The \emph{history} of one test at a round records, separately for each preceding round, an inspected subset of the original $\Omega$ and the original values on it. On any one test the inspected subsets are disjoint. Histories start empty.

An \emph{ordered pack} of length $s$ consists of $s$ disjoint tests on one axis in a specified sequence, with an ordering of the letters in each test. It is an injective tuple of length $\kappa s$. A map between two packs of the same length must be a parent map, carry the ordered tuple as specified and transport each test's history to that of the corresponding test, with every domain, round and value. The same parent element must satisfy these requirements for all tests of the pack.
\end{definition}

We call the resulting tuples \emph{placements}, including their choice of side. We also compare two placements on the same side. Composition and inversion preserve all these requirements, so the existence of a map defines an equivalence on the placements. Its classes are their colors. An axis is \emph{uniform} at the round if all its ordered packs of length $m$ have the same color on that side. We do not require different axes to have the same color.

For a test $D$ write $H_D$ for the subgroup of the parent group preserving $D$ setwise, acting evenly on $D$ and preserving its current history. Let $K_D$ be the pointwise stabilizer of $D$ in $H_D$. There is no sign condition elsewhere. In particular the sign tested on $D$ need not equal the sign on its entire alphabet.

\begin{lemma}\label{lem:alternating-tests-transport}
On a uniform axis any two ordered placements of the same length at most $m$ are related by an actual parent element carrying the indicated histories. In particular $H_D/K_D=\Alt(D)$ for every test there. For any $s\Le m$ disjoint tests with chosen orders one can permute those tests arbitrarily and prescribe, independently on each, any even bijection in those orders.
There is a simultaneous lift preserving all the indicated histories with their destinations.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:alternating-ports-sizes} we have $q\Ge \kappa m+2$. Pad each placement to length $m$ by disjoint tests, possibly with different padding. Equal colors give the desired map on the full placements, hence on the specified ones. To realize given permutations of the tests and bijections within them, use the given order in the first placement and its prescribed image order in the second. The resulting map induces the desired bijections. In particular, for a single test we can realize all its even permutations in $H_D$.
\end{proof}

Assume for now that every axis is uniform on both sides. For each test we have a quotient $\Alt(D)$ of its history stabilizer with the sign condition. We would like to impose the additional requirement of fixing every unread address. We first consider the effect of fixing one orbit of addresses pointwise.

\begin{definition}\label{def:alternating-tests-visible}
At a round with all axes uniform, fix $D$ and write $\theta_D:H_D\to\Alt(D)$ for the restriction. On any $H_D$-set a whole orbit $Y$ is \emph{visible} if
\begin{equation*}
    \theta_D\!\Bigl(\bigcap_{y\in Y}(H_D)_y\Bigr)
                     \ne\Alt(D).
\end{equation*}
Thus some even permutation of $D$ cannot be realized while fixing every point of $Y$. A different lift for each individual point would not settle this question. We call a point of a visible orbit \emph{visible}. The next slice $V(D)$ is the union of all visible orbits on $\Omega$ not yet inspected by this test. It is well defined because every earlier inspected domain is $H_D$-invariant.
If some slice is nonempty, append one slice, with its actual values, to every test's history. Empty slices at individual tests are permitted. If all are empty, stop. We check uniformity again after each update, before computing any further slices.
\end{definition}

\begin{lemma}\label{lem:alternating-tests-invariance}
At a round with all axes uniform, any parent map carrying a test to another and preserving its previous history conjugates the two test groups and transports the next slice. Thus any map of packs transports their next slices individually, including overlaps. Every solution on the whole original $\Omega$ transports the entire history construction, hence all the pack colors.
All the groups and slices in the assertion refer to the individual test even inside a pack.
\end{lemma}

\begin{proof}
The definition of $H_D$ uses only the given test and history within the same parent. Evenness is invariant under change of coordinates, so those groups and their pointwise subgroups are conjugated. This conjugacy transports the action on $\Omega$, its orbits and the images of their kernels. It also transports the earlier inspected domains. This proves the assertion about slices.
Induction starting at the empty histories shows the assertion for every solution since it carries the new values as well.
\end{proof}

\begin{lemma}\label{lem:alternating-tests-positions}
At a uniform round an address is visible exactly when some operand of its ordered tuple is in a visible orbit on $X$. When $V(D)$ is empty, put
\begin{equation*}
    J_D=\{g\in H_D:\ g\omega=\omega
        \text{ for each uninspected }\omega\in\Omega\}.
\end{equation*}
The subgroup $J_D$ maps onto $\Alt(D)$ and consists of automorphisms of the full query on that side. Given $H_D$, these tests and the subgroup computation are polynomial in the presentation and list lengths.
\end{lemma}

\begin{proof}
Write $M(Y)$ for the pointwise kernel on an $H_D$-orbit $Y$. For $\omega=(c;x_1,\ldots,x_b)$ one has
\begin{equation*}
    M(H_D\omega)=\bigcap_{j=1}^b M(H_D x_j).
\end{equation*}
Indeed the tuple orbit projects onto each operand orbit, and all moving parts occur as operands. Each of these kernels is normal in $H_D$. If one has proper image then the intersection has proper image. Conversely, for normal subgroups $A,B$ with full image we have
\begin{equation*}
       [A,B]\Le A\cap B,\qquad
       \theta_D([A,B])=[\Alt(D),\Alt(D)]=\Alt(D).
\end{equation*}
Induct on the number of subgroups.
The empty intersection means $H_D$. Thus visibility on tuples is exactly as stated.

On stopping at test $D$ each uninspected orbit has pointwise kernel mapping onto $\Alt(D)$. Their intersection has the same property. Its elements preserve every inspected value by the history requirement and all other values by pointwise fixation. Compute orbits, kernel generators and restrictions by Proposition~\ref{thm:basics-groups-operations}.
\end{proof}
\fi

\section{A point and its orbit}\label{sec:alternating-packing}
\ifoutline\else

We need to bound the number of visible points for a given test $D$. There are two different questions about a point $y$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Can we lift every even permutation of $D$ while fixing $y$?
\item Can we lift every even permutation of $D$ while fixing every point of $H_Dy$?
\end{enumerate}
The second question is stronger. For example, let a nonabelian simple group $T$ replace the alternating group, and let $T\times T$ act on $T$ by $(a,b)y=ayb^{-1}$. Every point stabilizer projects onto the first factor, since one may take $b=y^{-1}ay$. The pointwise kernel of the entire orbit is trivial, since the center of $T$ is trivial.

First we treat the point question for many actions at once. We will apply the bound not only to individual tests but also to pairs of tests, including their interchanges. For the orbit question the extra permutations will let us use transitivity on the simple factors as required in Corollary~\ref{cor:basics-triples-centered}.

\begin{lemma}\label{lem:alternating-packing-index}
Let $G$ act on a finite set $X$. For $1\Le j\Le M$ let $H_j\Le G$ have a quotient $T_j$ with kernel $K_j$. Write $E_j$ for the points \emph{affected} by this quotient, that is, those $z\in X$ for which the stabilizer $(H_j)_z$ fails to map onto $T_j$. Let $r\Ge1$ be an integer. Suppose for all $A\subseteq\{1,\ldots,M\}$ with $|A|\Le2r$ that the following simultaneous quotient map is onto.
\begin{equation*}
       \bigcap_{j\in A} H_j\longrightarrow \prod_{j\in A}T_j.
\end{equation*}
At every $z\in X$ we have
\begin{equation}\label{eq:tests-point}
                      |\{j:z\in E_j\}|\Le r|X|^{1/r}.
\end{equation}
In particular if the $E_j$ have equal mass $\epsilon$ in a probability measure on $X$, then $M\epsilon\Le r|X|^{1/r}$.
\end{lemma}

\begin{proof}
The set $E_j$ is a union of $H_j$-orbits, precisely those containing more than one $K_j$-orbit. Indeed $H_j=K_j(H_j)_z$ is equivalent to $H_j z=K_j z$. Within such an orbit choose a nonzero value on each $K_j$-orbit, with sum zero over those orbits. This is possible by using ones and one negative value. Use zero on the other $H_j$-orbits.
The resulting real function $f_j$ is kernel-invariant and its average under the quotient vanishes at every point, since the quotient permutes each family of kernel-orbits transitively. In particular the support of $f_j$ is exactly the affected set for $j$.

For each $r$-subset $A$ of $\{1,\ldots,M\}$ put $F_A=\prod_{j\in A}f_j$. For $A\ne B$ take $i\in A\setminus B$. For each $u\in T_i$ choose a lift $g_u$ in the common intersection for $A\cup B$ with image $u$ at $i$ and identity on the other coordinates there. These lifts exist since $|A\cup B|\Le 2r$. They fix every $f_j$ in the two products except possibly $f_i$. Thus
\begin{equation*}
    \sum_z F_A(z)F_B(z)=\frac{1}{|T_i|}\sum_{u\in T_i}\sum_z F_A(g_u z)F_B(g_u z)
    =\sum_z\Biggl(\prod_{j\in A\setminus\{i\}}f_j(z)\Biggr) F_B(z)\,\frac{1}{|T_i|}\sum_{u\in T_i}f_i(g_u z)=0.
\end{equation*}
This uses counting measure for the inner product. The probability in the statement need not be invariant.

The nonzero products are pairwise orthogonal, so there are at most $|X|$ of them. If $z$ lies in $u$ of the affected sets, each of the corresponding $\binom ur$ products is nonzero at $z$. For $u\Ge r$ we have
\begin{equation*}
                     (u/r)^r\Le\binom ur\Le |X|,
\end{equation*}
by comparing the factors $(u-i)/(r-i)$. This gives \eqref{eq:tests-point}, which is immediate for $u<r$. Integrating gives the last assertion.
\end{proof}

The simultaneous quotient hypothesis will follow from uniformity. From now on $r,h,m$ are as in \eqref{eq:axes-lengths}. Return to a fixed uniform axis on one side of the comparison. Here and in the rest of this counting argument $I$ will index tests within that one axis.

\begin{definition}\label{def:alternating-packing-joint}
At a uniform axis take a set $I$ of $h$ disjoint tests and choose orders on them. The group $P_I$ consists of parent maps permuting the tests, preserving their histories with their destinations and acting by even maps in the indicated orders. Within $P_I$ let $H_I$ be the subgroup fixing each test setwise and $K_I$ the subgroup fixing all their letters pointwise. By Lemma~\ref{lem:alternating-tests-transport},
\begin{equation*}
    P_I/K_I\simeq\Alt(\kappa)^I\rtimes\Sym(I),\qquad H_I/K_I\simeq\Alt(\kappa)^I.
\end{equation*}
Call a point $z\in X$ \emph{bad for $I$} when $K_I z\ne P_I z$, and good otherwise. Equivalently, a good point can be fixed while realizing any element of $P_I/K_I$, including the permutations interchanging tests.
\end{definition}

\begin{lemma}\label{lem:alternating-packing-affected}
On a uniform axis, for every $G$-invariant probability measure on $X$, the mass affected by the individual quotient $H_D/K_D$ is $O(rq^{-3/4})$. For any $I$ the mass of bad points is $O(h^2 r q^{-3/4})$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Individual actions.} Use $\lfloor q/\kappa\rfloor$ disjoint tests including $D$. This number is $\Omega(q)$ since $\kappa$ is absolute. They have the same affected mass by Lemma~\ref{lem:alternating-tests-transport}, which conjugates their actions. Up to $2r$ lift jointly by the same result since $2r\Le m$. The bound follows from Lemma~\ref{lem:alternating-packing-index} since $|X|^{1/r}\Le N^{2/r}\Le q^{1/4}$.

\textup{(2)}\enspace \emph{Pairs with a fixed context.} For two tests $D,E\in I$ take in $P_I$ the subgroup fixing all other test letters pointwise. Its quotient by $K_I$ is
\begin{equation*}
    (\Alt(\kappa)^2)\rtimes C_2 ,
\end{equation*}
supported on the pair. Fix the other $h-2$ tests as context and choose $\lfloor(q-(h-2)\kappa)/(2\kappa)\rfloor$ disjoint fresh pairs, including $D,E$. For each pair use its union with the fixed context in place of $I$, then take the corresponding pair group. The kernels for different pairs need not be the same. There are $\Omega(q)$ pairs, since $\kappa$ is absolute and $q\gg h\kappa$ by Lemma~\ref{lem:alternating-ports-sizes}.

The affected masses agree, by placing pairs with the context fixed and their orders transported. Up to $2r$ pairs lift independently on their entire quotients. This needs $h-2+4r\Le m$ tests and follows from Lemma~\ref{lem:alternating-tests-transport}, including the prescribed pair swaps. Thus the affected mass for this pair is $O(rq^{-3/4})$.

\textup{(3)}\enspace \emph{All interchanges.} A point unaffected by every such pair for $I$ has stabilizer image in $P_I/K_I$ containing each full pair group. These generate the whole quotient, because they give all individual factors and all transpositions of tests. We use here that the image of a point stabilizer is a group. The separate maps can be multiplied while still fixing the point. The point is therefore not bad. Summing the bound for the $\binom h2$ pairs proves the assertion.
\end{proof}
\fi

\section{Bounding the visible part of the list}\label{sec:tests-support}
\ifoutline\else

The preceding estimate controls points at which a lift fails. We still have to treat visible orbits where every single point can be fixed while lifting an arbitrary even permutation. We use the difference exhibited by the two-sided action of $T$ at the beginning of Section~\ref{sec:alternating-packing}. Even in this case a lift of a nonidentity element has to move a substantial fraction of the orbit.

\begin{lemma}\label{lem:alternating-packing-support}
At a uniform axis let $Y\subseteq X$ be a visible $H_D$-orbit on which $K_D$ is transitive. Every $g\in H_D\setminus K_D$ moves at least $|Y|/3$ points of $Y$.
\end{lemma}

\begin{proof}
The kernel on $Y$ has normal proper image in $\Alt(D)$ and hence trivial image. Take $g$ outside $K_D$ of smallest support size $u$ on $Y$, so $u>0$. Choose a conjugate $g'$ with noncommuting quotient image. Otherwise the image of $g$ commutes with all its conjugates, which generate the simple group, contradicting its trivial center.
Conjugate $g'$ by a uniformly chosen element of $K_D$, obtaining $v$. Its quotient image is unchanged. By transitivity of $K_D$, each point of $Y$ has probability $u/|Y|$ of belonging to the support of $v$. Thus the expected size of the intersection of the supports of $g$ and $v$ on $Y$ is $u^2/|Y|$.

Write $A$ for a realized intersection of the supports. Outside $A\cup g^{-1}A\cup v^{-1}A$ the two products $gv$ and $vg$ agree. For example, if only $g$ moves $z$, then $gz\in\supp(g)$ and $gz\notin A$ since $z\notin g^{-1}A$. Thus $v$ fixes $gz$. The commutator $gv(vg)^{-1}$ thus moves at most $3|A|$ points, since its support is the image under $vg$ of the points where the products differ. It is outside $K_D$, so $u\Le 3u^2/|Y|$ on averaging.
\end{proof}

We now use all the tests of one family $I$. An orbit on which their kernel acts transitively is especially useful when the quotient still has all its simple factors there. To see why, we will construct functions on triples, one for each choice of the family. Two families can overlap. We arrange for a lift to act nontrivially in just one test which distinguishes them, as in Figure~\ref{fig:tests}. This will give the required orthogonality.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
   tst/.style={draw=Ink!70,minimum width=1.1cm,minimum height=6mm,
                inner sep=1pt,rounded corners=1.2pt},
   test interval/.style={draw=Accent,line width=.8pt,rounded corners=2pt}]
   \node[anchor=east] at (-.86,0) {Test};
   \node[anchor=east] at (-.86,-.75) {Action};
   \foreach \i/\a in {0/D_1,2/D_3,3/D_4,4/D_5,5/D_6,6/D_7}{
     \node[tst] at (1.46*\i,0) {$\a$};
     \node at (1.46*\i,-.75) {$1$};}
   \node[tst,fill=Accent!13,draw=Accent] at (1.46,0) {$D_2$};
   \node[text=Accent] at (1.46,-.75) {$u$};
   \draw[test interval] (-.54,.48) -- (-.54,.68) -- (4.92,.68) -- (4.92,.48);
   \node[above] at (2.19,.68) {$I_1$};
   \draw[test interval] (3.84,-1.09) -- (3.84,-1.29) -- (9.30,-1.29) -- (9.30,-1.09);
   \node[below] at (6.57,-1.29) {$I_2$};
\end{tikzpicture}

    \caption{Two families shown schematically with four tests each, sharing $D_4$. The prescribed action is $u\in\Alt(D_2)$ on $D_2$ and the identity on each other test.}
    \label{fig:tests}
\end{figure}

\begin{lemma}\label{lem:alternating-packing-visibility}
When all axes are uniform, for any test $D$ and any $G$-invariant probability measure on $X$, visible $H_D$-orbits have total mass $O(h^2 r q^{-3/4})$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A common good orbit.} The visible orbits with intransitive $K_D$ are counted by Lemma~\ref{lem:alternating-packing-affected}. Fix one family $I$ of $h$ disjoint tests containing $D$, for use with \emph{all} the remaining visible orbits. This is possible by Lemma~\ref{lem:alternating-ports-sizes}. Take such a visible orbit $Y$, so $K_D$ is transitive on $Y$. Suppose fewer than $|Y|/3$ of its points are bad for $I$. For a good point $y\in Y$,
\begin{equation*}
    K_I y=H_I y=P_I y,\qquad H_I y\subseteq H_D y=Y.
\end{equation*}
The equalities follow from $K_I\Le H_I\Le P_I$, and the inclusion from $H_I\Le H_D$. The whole displayed orbit is good since $K_I$ is normal in $P_I$. This does not require $P_I$ to preserve $Y$.

Some such common orbit $Z$ of good points has pointwise kernel in $H_I$ with trivial projection on the $D$ factor. Indeed each such kernel is normal in $H_I$, so the projection is trivial or full. If all were full, an iterated commutator would still have full projection and fix all good points of $Y$.
This would give an element of $H_D\setminus K_D$ moving fewer than $|Y|/3$ points there, contrary to Lemma~\ref{lem:alternating-packing-support}.

\textup{(2)}\enspace \emph{A function on triples.} The pointwise kernel on $Z$ in $H_I$ is normal under $P_I$ as well, since $Z$ is a $P_I$-orbit and $H_I$ is normal there. Its projection is therefore trivial on every factor, by transitivity on $I$. In particular it is contained in $K_I$. Denoting induced permutation groups by a superscript $Z$, we obtain
\begin{equation*}
    H_I^Z/K_I^Z\simeq H_I/K_I
                  =\Alt(\kappa)^I.
\end{equation*}
Both groups in the quotient are normal in $P_I^Z$, which still permutes the factors transitively. The $H_I$-action here is transitive and the least index in $\Alt(\kappa)$ is $\kappa>\mu_*$.
By Corollary~\ref{cor:basics-triples-centered} there is a nonzero $K_I$-invariant function on $Z^3$ with average zero under each pure factor. Extend it by zero to $X^3$. The function is still invariant under $K_I$ and has the same vanishing averages, since $Z$ is invariant under $H_I$.

\textup{(3)}\enspace \emph{Too many orthogonal functions.} Extend the tests in $I$ to a disjoint family of $M=\lfloor q/\kappa\rfloor$ tests on this axis. For every $h$-subset $I'$ of the family use Lemma~\ref{lem:alternating-tests-transport} to move the function to one for $I'$, using the chosen orders. The groups are conjugated as required by preservation of the test histories.
For distinct $h$-subsets $I_1,I_2$, write $f_1,f_2$ for these functions and choose $D_0\in I_1\setminus I_2$. For each $u\in\Alt(D_0)$ lift $u$ with identity on all other tests of $I_1\cup I_2$, preserving all their histories. This is possible on at most $2h\Le m$ tests. The lift $g_u$ belongs to $H_{I_1}\cap K_{I_2}$. Thus $f_2(g_u z)=f_2(z)$ for every $z\in X^3$ and the average of $f_1(g_u z)$ over $u$ is zero. Averaging the counting inner product over these lifts gives $\langle f_1,f_2\rangle=0$.

For sufficiently large $x$ we have $M/h\Ge q^{1/2}$ since $h=O(x^3)$ and $\kappa$ is absolute. Thus
\begin{equation*}
    \binom Mh\Ge(M/h)^h\Ge q^{h/2}\Ge N^9>|X|^3 ,
\end{equation*}
impossible for nonzero orthogonal functions. This proves that at least a third of each remaining visible orbit is bad for the same $I$. The probability is constant per point on each $H_D$-orbit. Summing and using the joint estimate in Lemma~\ref{lem:alternating-packing-affected} proves the bound.
\end{proof}

\begin{corollary}\label{cor:alternating-packing-slices}
When all axes are uniform the union of the next slices at up to $m$ tests on one side has size at most $q^{-1/2}|\Omega|$.
\end{corollary}

\begin{proof}
Partition the list by length and fixed tag. For each nonempty part consider its uniform distribution. Each coordinate has a $G$-invariant marginal on $X$. Use Lemma~\ref{lem:alternating-tests-positions} and Lemma~\ref{lem:alternating-packing-visibility}, summing over at most $L$ coordinates and at most $m$ tests. Zero-operand addresses are invisible.
The resulting fraction on each part is at most $O(m L h^2 r q^{-3/4})\Le q^{-1/2}$ by Lemma~\ref{lem:alternating-ports-sizes}, since the prefactor is polynomial in $x$. Summing the parts proves the result.
\end{proof}
\fi

\section{Updating the comparisons}\label{sec:alternating-rounds}
\ifoutline\else

We can now run the rounds. We keep two tables of exact answers. The first compares one test at a time to compute the next slices. The second compares whole ordered packs to decide uniformity. From either table a query will go to the same outer algorithm on a shorter list. Recall that even an auxiliary point occurring in the current presentation has its image determined by the action on $X$.

\begin{definition}\label{def:alternating-rounds-prefix}
At a question with large factor degree $q$, a \emph{prefix request} is a directed outer question on the same active $X$ with cap no greater than the old cap, using a subgroup of the parent and a subset of at most $q^{-1/2}|\Omega|$ original addresses. We augment the presentation with the current chart data, prescribed placements and histories. The new question compares the old values on that subset.
Here the prefix is a stage of the history. Its new addresses may lie anywhere in the old list. The length bound is on the new list of addresses. We keep all earlier inspected domains in the presentation.
\end{definition}

\begin{lemma}\label{lem:alternating-rounds-round}
With $N^{O(1)}$ prefix requests one can either find a nonuniform axis and obtain the exact colors of the length-$m$ placements on all axes on both sides, or reach a round with all axes uniform and every next slice empty. In the second case one obtains all the groups $J_D$ of Lemma~\ref{lem:alternating-tests-positions}. All additional work is polynomial in $N$ and the current presentation length.
Each prefix request adds at most $N^{O(1)}$ bits to the presentation and uses the old active set. The exponents are absolute.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The ordered comparisons.} For lengths $1$ and $m$ store the directed comparison of every pair of placements, on either side or across sides. At the start these are just ordered point prescriptions on actual chart letters. Compute each coset or emptiness by successive point sifts and pointwise stabilizers using Proposition~\ref{thm:basics-groups-operations}.
The chart letters are forced by the active set by Lemma~\ref{lem:alternating-axes-chart}.

At any later round the stored comparisons are to be exactly those of Definition~\ref{def:alternating-tests-pack}. Their nonemptiness gives equivalence classes on the placements of length $m$. Give the classes distinct common names across the two sides. If any axis is nonuniform, return these colors. A solution of the original question carries all of them by Lemma~\ref{lem:alternating-tests-invariance}.

\textup{(2)}\enspace \emph{Single-test groups.} Otherwise every axis is uniform. From one ordering of a test $D$, take the union of its length-one comparison cosets to all orderings of that same test obtained by an even permutation. These cosets are on the same side. Their union is exactly $H_D$ by definition. One gets generators by taking the stabilizer of the original ordering and the successful representatives. Pointwise stabilization gives $K_D$.
Use Lemma~\ref{lem:alternating-tests-positions} to find each next slice and to compute $J_D$ if all slices are empty. This is why we kept the separate comparisons for one test. The maps of a whole pack could have imposed extra history conditions from its other tests.

\textup{(3)}\enspace \emph{One child for an update.} Suppose some slice is nonempty. For each stored nonempty comparison, all its maps carry the next domains individually by Lemma~\ref{lem:alternating-tests-invariance}. Thus their union on the source is invariant under the source group of this comparison and is transported by its representative. Its size satisfies Corollary~\ref{cor:alternating-packing-slices}, also for length one.

Explicitly, let $aU$ be the stored comparison for packs with source tests $D_1,\ldots,D_s$ and target tests $D'_1,\ldots,D'_s$. Let $c,c'$ denote the pending colors. Replace that comparison with
\begin{equation*}
    \Biggl\{g\in aU:\ c(\omega)=c'(g\omega)
               \text{ for all }\omega\in\bigcup_{j=1}^s V(D_j)\Biggr\}.
\end{equation*}
This is one prefix request unless the union is empty. Even for overlapping slices, a single comparison suffices, since every $g\in aU$ already carries each $V(D_j)$ to $V(D'_j)$ and the value at a shared address is the same. A previously empty comparison stays empty.
Use the slices fixed at the start of the round for \emph{all} updates before beginning the next round.

To present a stored comparison use the parent data, the ordered point prescriptions as named colors, and records of the inspected domains and values from the tests in the placement. For example, on one copy of the address list add one color per test position specifying absence, or the round and value. These use Lemma~\ref{lem:alternating-encodings-address}.
This presentation imposes precisely the previous comparison. The prefix return supplies its new actual group and representative. Only the prescribed histories and values need to be retained for the next update, since the child was exact on those data. No internal restrictions used by the child are added.

\textup{(4)}\enspace \emph{Count.} There are at most $2|I|q^{\kappa m}$ placements of length $m$ and at most that many of length one, where $I$ is the set of axes. Here $|I|\Le\log(|X|!)$ and the lengths satisfy Lemma~\ref{lem:alternating-ports-sizes}. The number of updates is at most the number of tests times $|\Omega|$, summing over the two copies, since each update inspects a new address somewhere.
Each update of the two tables uses at most one prefix request for each ordered comparison. The new records use only old addresses with round numbers, values and test positions. They have the claimed bound after replacing equal fixed values by the same integer. The algorithms can compress the returned generators on the active $X$ and keep their forced actions on all auxiliary points.
\end{proof}
\fi

\section{One continuation when all tests agree}\label{sec:tests-agreement}
\ifoutline\else

Suppose the rounds stop with every axis uniform and every slice empty. The groups $J_D$ consist of genuine automorphisms on their own side. The even permutations on each test are all available, but the lifts we have found may move other letters. We investigate which of these motions can be made independently.

In the notation of Definition~\ref{def:alternating-axes-axes}, return to $I$ as the set of axes, with $\lambda$ the action on letters and $\pi$ the action on oriented axes. Thus $\ker\pi$ fixes all axes and acts evenly on the individual alphabets.

\begin{lemma}\label{lem:alternating-rounds-agreement}
At termination with every axis uniform and every slice empty, let $F_i$ be generated by $J_D$ for the tests on axis $i$, and $F=\langle F_i:i\in I\rangle$. On each side these groups preserve the full query. Put
\begin{equation*}
    M=\lambda(F\cap\ker\pi).
\end{equation*}
The alphabet action $M$ is a subdirect product of the alternating groups. It is a product of independent diagonal alternating groups for a partition of the axes and actual identifications of alphabets within each part. All true maps transport the partition and identifications between the two sides. The groups, identifications and lifts to $G$ are computable in polynomial time in the supplied presentation and all tests.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{On one alphabet.} These groups preserve the entire pending query by Lemma~\ref{lem:alternating-tests-positions}, and $F_i$ preserves its axis. Write $F_i^+$ for the subgroup acting evenly on $A_i$. A map even on a test could act oddly on its complement. For a $3$-cycle $\tau$ on a test $D$, take $g\in J_D$ inducing $\tau^{-1}$ there. Then $g^2$ acts evenly on $A_i$ and induces $\tau^{-2}=\tau$ on $D$.
Such cycles generate $\Alt(D)$, so $F_i^+$ realizes every even permutation of each test.
As $\kappa\Ge12$, Lemma~\ref{lem:basics-primitive-closure} gives the full alternating group on $A_i$ as the image of $F_i^+$.

The image of $F_i^+\cap\ker\pi$ on that alphabet is normal in the simple image. If trivial, the latter would be a section of $C$, impossible by Lemma~\ref{lem:alternating-axes-chart}. This proves subdirectness.

\textup{(2)}\enspace \emph{Identifications.} Use Lemma~\ref{lem:basics-triples-projection} for the diagonal partition. Two coordinates in a common part are identified by an isomorphism of their alternating groups, hence by a unique bijection of their alphabets as in Lemma~\ref{lem:alternating-axes-chart}.
On the product of these alphabets the graph of that bijection is an orbit of size $q$ and the complement is a single orbit of size $q(q-1)$ by two-transitivity. Coordinates in different parts have a transitive product action. Thus the actual pair orbits of $M$ recover the partition and each bijection, with no arbitrary choice within a pair. They agree on triples of identified alphabets by the diagonal description.

\textup{(3)}\enspace \emph{Transport.} Every solution carries $J_D$ to the group at its image test by Lemma~\ref{lem:alternating-tests-invariance} and the definition by pointwise fixation. It also conjugates the parent kernel of $\pi$ to itself after alignment. It therefore transports $M$ and all its pair orbits. Compute the kernel on $F$, the image, orbit lists and any needed lifts by Proposition~\ref{thm:basics-groups-operations}.
\end{proof}

For example, suppose $M$ links the first two of three alphabets and leaves the third independent. In compatible coordinates we have
\begin{equation*}
                M=\{(a,a,b):a,b\in\Alt(q)\}.
\end{equation*}
A solution from these alphabets to another three with the same identifications must carry the linked pair to the linked pair. Its two maps there agree in compatible coordinates. We can compose on the right with $(a,a,1)$ to make both the identity if they are even, or both $(1\,2)$ if they are odd. We may do this independently with the third map. We still have to choose the signs and the destinations, including any possible exchange of the first two alphabets. The action of $C$ already records precisely this information.

\begin{lemma}\label{lem:alternating-rounds-normalize}
In the second outcome of Lemma~\ref{lem:alternating-rounds-round} a directed comparison reduces to one oriented table comparison and at most one continuation on a proper literal subgroup with the same active set and query. The directed answer to that continuation suffices to recover the original directed answer, including the kernel invisible on the alphabets.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The normalized group.} In each part of Lemma~\ref{lem:alternating-rounds-agreement}, choose charts $z_i:\{1,\ldots,q\}\to A_i$ compatible with all identifications. Choose separately on the two sides. Let $\sigma_i$ be the sign of $z_i$ in the initial chart. The normalized maps must transport the parts and all identifications, and in the chosen charts preserve each number, except that $1,2$ form one unordered pair.
These are literal conditions on the axis and alphabet points, using the part equivalence, the correspondence graphs and unary colors.

On the oriented axes of each side put
\begin{equation*}
    (i,\epsilon)\sim (j,\epsilon')
    \quad\Longleftrightarrow\quad
    i,j\text{ lie in one part and }\epsilon\sigma_i=\epsilon'\sigma_j.
\end{equation*}
A map in $C$ of signs $e_i$ transports this equivalence precisely when it transports the parts and the products $\sigma'_{g i}e_i\sigma_i$ are constant on each source part. Here $\sigma'$ denotes the signs in the target charts. In fact a pair of axes lies in one part just when some two orientations are equivalent. Transporting the matching signs on such pairs then gives the stated products.

\textup{(2)}\enspace \emph{Constructing all lifts.} Use Lemma~\ref{lem:alternating-axes-oriented} on this equivalence. Over each allowed image in $C$ the unique normalized tuple on the alphabets acts by the identity or $(1\,2)$ according to the common adjusted sign in the part. These tuples lift by Lemma~\ref{lem:alternating-axes-chart}. Use the source and target charts for the representative. For each generator of the source stabilizer use the source charts at both ends, giving the adjusted sign $\sigma_{g i} e_i\sigma_i$. Adjoin generators of the full kernel of $\lambda$.
This is the whole literal group and coset of normalized maps by uniqueness of those alphabet tuples. The group is proper since a nonidentity even motion on one alphabet violates the number names. In case of success continue once on the normalized coset with the entire original query.

\textup{(3)}\enspace \emph{Restoration.} A solution $g$ transports the identifications. On each source part $P$ it thus has one common alphabet permutation $b_P$ in the chosen charts. Let $d_P$ be the identity or $(1\,2)$ of the same sign. The correction $b_P^{-1}d_P$ is even. By Lemma~\ref{lem:alternating-rounds-agreement} all the corrections together are an element of $M$. Lift it to $\ell\in F\cap\ker\pi$. This is a true source automorphism and $g\ell$ acts on each part by $b_P(b_P^{-1}d_P)=d_P$, as required.
Conversely any normalized solution times such a source automorphism is a true map.

Writing $\cT$ for the original solutions and $\cT_0$ for the normalized solutions, we have
\begin{equation*}
    \cT=\cT_0 (F\cap\ker\pi).
\end{equation*}
Thus an empty normalized comparison proves failure, including when the necessary oriented test fails. If $\cT_0=aU_0$, keep $a$ and generate the full source group from $U_0$ and $F\cap\ker\pi$ by Proposition~\ref{thm:basics-model-answer}. The equality already gives the whole answer as a coset because the original problem is a transport of data in the parent group. This uses just one continuation, even when the number of omitted diagonal motions is large. All costs outside the comparisons are polynomial.
\end{proof}

There remains the outcome in which the ordered pack colors first differ on some axis. On each alphabet the injective $t$-tuples are precisely the ordered placements of length $m$, so we now have the selected tables of Definition~\ref{def:alternating-palette-local}. Every solution carries these tables. We already know how to impose the partition alternative of Proposition~\ref{prop:alternating-palette-stable}. The next chapters give the local comparisons needed for the other alternatives.
\fi
\space%
\fi

\ifnum\LastChapter>8
\chapter{Small neighborhoods and sparse comparisons}\label{ch:neighbors}
\ifoutline\else
Let $\chi$ be one of the nonconstant selected tables of Chapter~\ref{ch:tests}. Its arguments are ordered lists of $t$ distinct letters in an alphabet of size $q$. After prescribing images of some letters, we have pair colors on the remaining set $V$ of $v$ letters. We continue the comparison in the two scalar cases of Definition~\ref{def:alternating-palette-regimes}. In each case the pair coloring is primitive.

Suppose a letter has few neighbors in some color. Once we give the image of the letter, we can try to extend to these neighbors, to their neighbors in turn and so on. Trying all the possible maps at each step could be very costly. We will keep them together as a coset. This leads to comparisons on up to $q^2$ points, but with cap at most $q/B$. We can also use the procedure when there are many neighbors, provided we have suitable graphs on the neighbors themselves.

When the colors all have large valencies, we use a different way to recognize the letters. We form a matrix of zeros and ones in which each letter has its own row. The matrix is defined by the colors and has constant row and column densities. We subtract this density, obtaining rows $Z_i$. Consider
\begin{equation*}
                  \mathbb E\,Z_i Z_j Z_k Z_l,
\end{equation*}
where we average over the columns. Fixing three indices, we will have few choices for the fourth if we want the absolute value of this moment to be large. When few quartets have large moments, the bound on the other quartets will allow us to identify \emph{all} the rows from a short list of columns. In the remaining case we get many short lists of completions. We will use these lists to extend a partial map in Chapter~\ref{ch:dense}.

These are the neighborhood and fourth moment arguments of \citet[Appendix~D]{HJSub26}. For the case with equivalences at the individual letters we will use just one equivalence class at a time. This gives a uniform lower bound on the absolute values of the centered entries. We can use products of whole blocks of columns and choose the columns one by one on the source by conditional expectation.
\fi

\section{Extending a map to the neighbors}\label{sec:alternating-neighborhoods}
\ifoutline\else

Recall from Definition~\ref{def:alternating-palette-local} that a fresh request is an outer question on a new active set of at most $q^2$ points, with group of cap at most $q/B$. All its data must fit in $q^{O(t+1)}$ bits. We take the colors of the local data by their ranks on the objects being compared. Throughout this chapter, polynomial counts of requests are in $q$. We account separately for pin trials already made.

\begin{definition}\label{def:alternating-neighborhoods-data}
On either side let $V$ consist of at most $q$ vertices. For each $z\in V$ there is a subset $Y_z\subseteq V\setminus\{z\}$ carrying a vertex-colored graph, possibly with just one color and no edges. Call this colored graph on $Y_z$ the \emph{neighbor structure} at $z$. The arcs $z\to y$ for $y\in Y_z$ give a strongly connected directed graph on $V$. The desired maps must transport the neighbor structures and a specified final table on $V$, possibly with additional pins up to a total alphabet of size $q$.
We use ordinary graph and color data or a selected table for this last test.

A \emph{rooted comparison} prescribes the image of one source vertex, the root. For an unrooted comparison on nonempty vertex sets choose one source vertex and try every possible image. Pins prescribed before that choice are always respected. We may represent them by separate fixed points outside $V$. In particular we may use neighbor structures defined by the final table and the previous pins.
\end{definition}

\begin{lemma}\label{lem:alternating-neighborhoods-propagation}
Suppose we have the complete comparisons of the neighbor structures for all pairs of centers on both sides. Suppose also their automorphism groups have cap at most $c\Le q/B$. Complete comparison of the data in Definition~\ref{def:alternating-neighborhoods-data} reduces to polynomially many fresh requests, with $q^{O(t+1)}$ further work. In a rooted comparison both homogeneous groups of the answer have cap at most $c$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One reached set.} Do the directed computations separately, including the self-comparisons. If the vertex sets have different sizes there are no maps between them. For two empty sets, test the prescribed pins and final table directly. In the remaining directed comparisons let $S$ consist first of the root, with its unique correspondence. We keep a literal presentation on $S$, starting with the marked root. At every step we have the full group for this presentation and a representative carrying it to the corresponding presentation on the second side. Inductively the group has cap at most $c$. To grow, compare on $S$ the vertex colors specifying the isomorphism types of the neighbor structures, obtained from their supplied cosets. This is a fresh request. Keep the colors.
In a directed run an empty cross finishes that run.

\textup{(2)}\enspace \emph{The extension before testing equality.} For every $z\in S$ attach one occurrence $(z,y)$ for each $y\in Y_z$, with its link to $z$, the vertex color and all edges of the prescribed graph on this one fiber. For now only the first coordinate links the occurrence to a point of $S$, even if $y$ also lies in $S$. In each type choose a reference object and maps $d_z$ from it to the fibers. For every allowed generator and representative $g$ on $S$, lift to the fiber at $z$ by $d_{g z}d_z^{-1}$.
This respects the center links and all local data. Over the identity on $S$ take the independent full automorphism groups of the neighbor structures. Every allowed extension differs from a chosen lift by such independent maps. Thus the described generators give the full literal group, of the stated cap by Lemma~\ref{lem:alternating-encodings-cap}. The domain has size at most
\begin{equation*}
    |S|+\sum_{z\in S}|Y_z|\Le |V|^2.
\end{equation*}

\textup{(3)}\enspace \emph{Equality and the actual vertices.} Test in a fresh request the binary equality of second coordinates and their equality with members of $S$. Both can be read as a single equivalence on the disjoint union of $S$ and the occurrences. The same argument as for Lemma~\ref{lem:alternating-encodings-occurrences} gives an exact induced group and coset on
\begin{equation*}
    S'=S\cup\bigcup_{z\in S}Y_z.
\end{equation*}
The direct presentation there is the old one on $S$, with $S$ distinguished, and the actual memberships, vertex colors and adjacency predicates on $(z,y)$ and $(z,y,y')$ for $z\in S$. Indeed a bijection preserving these data extends to occurrences by the indicated two coordinates, with a valid graph isomorphism on every fiber. Conversely the equality test makes each successful map into such a bijection.
Every new predicate has arity at most three. Keep this direct presentation for the next step. The occurrence points have served only to compute the full group and the maps between the two presentations on $S'$. They do not become centers in another expansion.

\textup{(4)}\enspace \emph{Completion.} Strong connectivity ensures strict enlargement until all vertices have been reached. The vertex group inherits the cap bound $c$ at every step by Lemma~\ref{lem:alternating-encodings-cap}. Test any remaining neighbor data and the whole final table on the actual vertices, including earlier fixed pins with their prescribed images. This is a fresh request. The pins may now be reinserted as distinctly named points since the occurrence points are gone and the full original alphabet has at most $q$ points.
All genuine maps with the root correspondence preserve every reached set with its induced data by induction. Thus we obtain exactly the part of the answer carrying the root to its prescribed image. There are at most $q$ steps per root trial and at most $q$ trials. For an unrooted problem combine the finished fibers by Lemma~\ref{lem:alternating-encodings-union}, including independent self-comparisons.
Compress all returned lists by Proposition~\ref{thm:basics-groups-operations}. All the intermediate queries have at most two operands per address. The final test uses at most $\max\{t,3\}\Le L$ operands. We store only polynomially many predicates of bounded arity on the reached sets and at most $q^{O(t+1)}$ entries for the final test. Thus the requests meet the active set, presentation and query bounds.
\end{proof}

Following \citet[Appendices~C and~D]{HJSub26}, when the neighbor structure at a vertex is itself a graph of small degree, we can compute its maps by another application of the lemma, now using arbitrary permutations of the immediate neighbors. There is a point to check. To use the resulting group as input to the original comparison, we need a cap bound for the full group after forgetting the temporary root.

\begin{lemma}\label{lem:alternating-neighborhoods-component}
For vertex-colored graphs on at most $q$ points of maximum degree $\Delta\Le q/(32B)$ and at most $q/B$ connected components, the unrooted isomorphism cosets and full groups can be found by polynomially many fresh requests and $q^{O(t+1)}$ additional work. The full groups have cap at most $q/B$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One component.} For a connected component use its ordinary neighbor sets with arbitrary permutations and impose its actual graph and vertex colors as the final test. The input groups on the neighbors are full symmetric groups of cap at most $\Delta$, and all maps there are immediate. Use Lemma~\ref{lem:alternating-neighborhoods-propagation}, including every image of a temporary root, to compute all component maps.
The point stabilizer on any component has cap at most $\Delta$ by the rooted assertion.

Put $s=\lfloor q/(4B)\rfloor$. By Lemma~\ref{lem:alternating-ports-sizes} we have $s\Ge5$, $s>\Delta$ and $s^2>q$. The point stabilizer has index at most $q$ in the full component group. By Lemma~\ref{lem:alternating-encodings-cap} the latter has cap less than
\begin{equation*}
                       s(1+\log_s q)<3s<q/B.
\end{equation*}

\textup{(2)}\enspace \emph{All components.} Compute a catalogue of component types by all pair comparisons. The counts per type decide if an isomorphism exists. Pair equal types using their actual isomorphisms. Within one type the direct product of the component groups and swaps lifted via reference maps give all maps by Proposition~\ref{thm:basics-model-answer}, since any two lifts of a fixed component permutation differ by the product.
Components of different types cannot be permuted. The cap is at most $q/B$ by the component bound and the bound on the number of components. The number of pairs, trials and operations besides the fresh requests satisfies the assertion.
\end{proof}
\fi

\section{Graphs defined by the colors}\label{sec:neighbors-degrees}
\ifoutline\else

We can now recognize two situations in which we can finish the local comparison using fresh requests. A small pair color will give the sets of neighbors directly. A relation on triples will give graphs on such sets. We use the latter reduction for two relations defined by the sizes of completion lists at the end of this chapter.

Fix equally colored prefixes in the common stable palette, in either scalar case of Definition~\ref{def:alternating-palette-regimes}. The endpoint cells at $z$ are the color classes of $y\mapsto\chi_2(z,y)$ for $y\ne z$, where $\chi_2$ is the stable pair color at the given prefix.

\begin{definition}\label{def:alternating-neighborhoods-degrees}
Put $b=8B$ and $b'=4b^2$. For a symmetric relation in the last two entries of $(z,i,j)$ on distinct points of $V$, specified by a union of palette colors after the fixed prefix, a \emph{directed cell degree} is the number of neighbors $j$ in a prescribed endpoint cell at $z$ for one $i$ in another prescribed cell. We allow the two cells to be the same.
This number is constant for $i$ in its cell and for all centers $z$, by extension counts.
\end{definition}

\begin{proposition}\label{prop:alternating-neighborhoods-anchor}
The full selected comparison with its current pins can be done with $q^{O(t+1)}$ additional work and polynomially many fresh requests in either of these circumstances.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Some nonempty off-diagonal color has valency at most $q/B$.
\item All nonempty off-diagonal colors have valency greater than $v/b$, and an indicated symmetric relation as above has a directed cell degree in $[b',v/b']$.
\end{enumerate}
We call either reduction a \emph{graph exit}. When the first circumstance fails the valency hypothesis in the second holds. All tests use the same palette choices on both sides, choosing the first admissible color or ordered pair of cells in the common order.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Small sets.} For the chosen color take the out-neighbors at each vertex, with their full symmetric groups. The arcs are strongly connected by Lemma~\ref{lem:alternating-palette-components}, since the pair coloring in each scalar case is primitive. The groups have cap at most $q/B$. The final test is the actual selected table with its earlier pins.
It forces all these neighbor relations by Lemma~\ref{lem:alternating-palette-pointed}. Thus Lemma~\ref{lem:alternating-neighborhoods-propagation} suffices. If no such color exists, $q/B\Ge v/b$ proves the last valency claim.

\textup{(2)}\enspace \emph{A graph at each center.} For a chosen relation and pair of cells retain their union at every $z$. Include exactly the indicated edges between them, preserving the roles of the cells. These are simple colored graphs. The directed degree $d$ between the two cells is constant by Lemma~\ref{lem:alternating-palette-pointed}.
For cells $C_1,C_2$, let $d'$ denote the reverse degree. Counting ordered edges in both directions gives
\begin{equation*}
    |C_1|d=|C_2|d',\qquad d/b\Le d'\Le bd,
\end{equation*}
since each cell has size between $v/b$ and $v$. This also holds when the cells coincide. Thus the minimum degree is at least $b'/b$ and the maximum degree is at most
\begin{equation*}
    bv/b'=v/(4b)\Le q/(32B).
\end{equation*}
Each component contains at least $1+b'/b=1+4b$ vertices, so there are at most $q/B$ components. Use Lemma~\ref{lem:alternating-neighborhoods-component} to compute their full combined comparison and groups, over all pairs of centers.

The arcs from $z$ to this union of endpoint cells form a nonempty union of off-diagonal pair colors, so they are strongly connected. Apply Lemma~\ref{lem:alternating-neighborhoods-propagation} with the obtained neighbor structures. Their data are forced by the selected table and pins. Every solution transports the chosen colors and the two cells with their roles. Thus the final comparison is exact.
\end{proof}
\fi

\section{A matrix of membership bits}\label{sec:alternating-scalar}
\ifoutline\else

In either scalar case suppose from now on that the first graph exit is unavailable. Every nonempty off-diagonal color therefore has valency greater than $q/B\Ge v/b$. In particular there are fewer than $b$ such colors. We will use this both to separate the rows of our matrix and to show that a certain averaging operation on the letters is close to uniform.

\begin{definition}\label{def:alternating-scalar-columns}
With the given prefix and $v=|V|$, define a finite domain $\cC$ with its uniform probability and a matrix of bits $A_i(c)$, $i\in V$, $c\in\cC$.
\begin{itemize}[leftmargin=1.8em]
\item In the primitive case with at least two off-diagonal colors choose the first nonempty off-diagonal color of valency $d\Le v/2$. Such a color exists since the sum of their valencies is $v-1$. Set $\cC=V$ and $A_i(c)=1$ just when $(i,c)$ has this color. Put $\theta=d/v$.
\item In the case with equivalences $E_z$ having classes of size $u>q/B$ take $\cC=\{(z,y)\in V^2:z\ne y\}$ and $A_i(z,y)=1$ just when $i\ne z$ and $iE_z y$. Put $\theta=u/v$.
\end{itemize}
In both cases set $Z_i(c)=A_i(c)-\theta$, with normalized inner product of rows given by uniform expectation over $\cC$. In the class case all $u$ representatives of a given class yield equal bit columns. We keep their separate addresses, so that an image of the two operands always determines the image column.
\end{definition}

For instance, at a fixed $z$ suppose $V\setminus\{z\}$ consists of three classes of size $u$. All $u$ columns corresponding to the first class take the value $1-u/v$ after centering on that class. They take the value $-u/v$ on the other two classes and also at $z$. Thus even on the row of the center the absolute value is at least $1/b$. Using a representative $y$ lets us read the image of the class as soon as we know the images of $z,y$. We will never need to order the classes.

\begin{lemma}\label{lem:alternating-scalar-moments}
The bits and columns are transported by every isomorphism carrying the selected table and the prefix. The domain has at most $v^2$ elements, and each operand of a uniform column is uniform on $V$. The proportion of ones in each row and each column equals $\theta$, with $1/b<\theta\Le1/2$. Hence
\begin{equation*}
    \frac1b\Le |Z_i(c)|\Le1,\qquad
    \sum_{i\in V} Z_i(c)=0,\qquad
    \mathbb E Z_i^2=\theta(1-\theta)\Ge 1/(2b).
\end{equation*}
For $j=2,4$ the moment $\mathbb E\prod_{a=1}^j Z_{i_a}$, with repetitions allowed, is a function of the palette color of the indicated ordered tuple after the prefix. Its exact computation uses $O(\log q)$-bit numerators and denominators.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Densities.} In the first case the row and column sums agree by Lemma~\ref{lem:alternating-palette-pointed}. In the second case each class has $u$ representatives. A row indexed by $i$ can take $v-1$ centers $z\ne i$, with $u$ successful second operands per center. Its density is $u/v$, the same as in each column. The bounds on $\theta$ follow from the degrees or $q/B<u\Le(v-1)/2$.
Each operand of a uniform ordered pair of distinct letters is uniform. Both kinds of bit are determined from the common palette by Lemma~\ref{lem:alternating-palette-pointed}. The formulas for the centered rows now follow by subtraction.

\textup{(2)}\enspace \emph{Moments.} In the first case one extension by $c$ gives all the bits on the specified rows, hence the sum of products by extension counts. In the second case extend just by $z$. This extension determines the entries equal to $z$ and the partition of the other entries according to their $E_z$-classes.
Each class meeting the tuple produces one bit pattern with multiplicity $u$, and each remaining class gives only zeros, also with multiplicity $u$. Thus the sum over $y$ is determined without a further extension. At most five positions after the prefix are used, since the second operand $y$ has already been summed out. The prefix has length at most $t-2$. Multiplying the factors by $v$ makes them integers of magnitude at most $v$. There are at most $v^2$ summands, giving the bit bound.
\end{proof}

Define the Gram matrix $M_{ij}=\mathbb E Z_i Z_j$ of the rows. It lies in the pair algebra by the lemma, since the colors on pairs determine these expectations. We know its diagonal entries, and we want a strong bound on all other entries. We use the dimension of the eigenspaces to bound the spectral norm of $M$ by a small fraction of its trace. The argument will also apply to a second matrix in the dense case.

\begin{lemma}\label{lem:alternating-scalar-rank}
Let $D$ be a real matrix in the pair algebra on $V$, with zero row and column sums. Every spectral projection of $D D^{\mathsf T}$ for a positive eigenvalue has rank at least $v^{1/b}/2$. If $D$ itself is symmetric positive semidefinite, the conclusion holds also for the positive eigenvalues of $D$.
\end{lemma}

\begin{proof}
A spectral projection $P$ in question is a polynomial in the relevant matrix by interpolation on its distinct eigenvalues, including the zero eigenvalue. Hence it belongs to the pair algebra by Lemma~\ref{lem:alternating-palette-pointed}. It annihilates $\mathbf 1$ and has positive constant diagonal. The rows have common squared norm $P_{ii}$ and pairwise inner products $P_{ij}$ since $P^2=P=P^{\mathsf T}$.

Row equality is a union of pair colors, by the squared norm of a difference. If two distinct rows agree, the graph of their off-diagonal color and its transpose would force equality along every path. Both cases in Definition~\ref{def:alternating-palette-regimes} are primitive, including the one with a single off-diagonal color. Hence all rows would agree. This is impossible since $\mathbf 1^{\mathsf T}P=0$ and $P\ne0$. Thus the rows are distinct.
Their possible inner products on distinct rows form a set $\Theta$ of fewer than $b$ values, by the lower bound on each valency. No such inner product is the squared norm.

Identify the row space isometrically with $\R^d$, $d=\rank P$. For each row $w$ form the polynomial
\begin{equation*}
    p_w(X)=\prod_{\xi\in\Theta}(\langle w,X\rangle-\xi).
\end{equation*}
It vanishes on the other rows and is nonzero on $w$. The evaluation matrix of these polynomials on the $v$ rows is diagonal and nonsingular. Counting monomials of degree at most $b$ in $d$ variables therefore gives
\begin{equation*}
    v\Le\binom{d+b}{b}\Le(d+b+1)^b.
\end{equation*}
Since $v=q-O(t)$, $b\Le W_*$ and $W_*^2=o(k_q)$ by Lemma~\ref{lem:alternating-ports-sizes}, we have $b+1\Le v^{1/b}/2$. This gives the rank bound.
\end{proof}
\fi

\section{Quartets with large fourth moment}\label{sec:neighbors-thresholds}
\ifoutline\else

To illustrate the use of the fourth moment, consider just the functions $Z_i(c)=(-1)^{i\cdot c}/2$ on $\F_2^a$ with $i\in\F_2^a\setminus\{0\}$. These bits are centered in each row. The column at $c=0$ is constant, so here we are illustrating only the fourth moment. The rows are pairwise orthogonal, yet there are many nonzero fourth moments. Indeed,
\begin{equation*}
      \mathbb E_c Z_i(c) Z_j(c) Z_k(c) Z_l(c)
           =\tfrac1{16}\,\mathbf 1_{i+j+k+l=0}.
\end{equation*}
For fixed $i,j,k$ the fourth moment is nonzero only for $l=i+j+k$. This row exists exactly when the sum is nonzero. We will have a list instead. We seek a threshold small enough to be useful when we multiply the entries across many columns, yet large enough that the completion lists can still be used in fresh requests.

\begin{definition}\label{def:alternating-scalar-thresholds}
Use the following rational numbers and integers.
\begin{equation}\label{eq:neighbors-thresholds}
    \begin{gathered}
        h_0=6 k_q,\quad n_0=2^{h_0},\quad \beta=1/(4b),\quad r_0=\beta/x,\quad a_0=r_0/8,\\
        \zeta=\frac{r_0}{128 x\log b},\quad \ell=\lceil\zeta h_0\rceil,\quad \tau=2^{-\lceil 4/\zeta\rceil},\quad J=2/\tau^2.
    \end{gathered}
\end{equation}
Here $b$ is a power of two. A \emph{heavy quartet} is an ordered $(i,j,k,l)$ with $i\ne j$, $k\ne l$ and
\begin{equation*}
    |\mathbb E Z_i Z_j Z_k Z_l|>\tau.
\end{equation*}
The \emph{sparse case} has at most $v^2 n_0^{a_0}$ heavy quartets, counting the permitted repetitions as well. Otherwise we are in the \emph{dense case}. The \emph{dense relation} $\cH$ consists of the heavy quartets with all four entries distinct. We will use the unrestricted count when expanding a square. The two ordered pairs of different indices in that square can overlap. We will use $\cH$ for extending a partial bijection.
\end{definition}

\begin{lemma}\label{lem:alternating-scalar-quartets}
Any two distinct rows differ in their bits on a fraction at least $\beta$ of the columns. For fixed entries in three roles there are at most $J$ heavy completions in the fourth. In the dense case $\cH$ is symmetric, specified by palette colors, and
\begin{equation*}
    |\cH|>v^2 n_0^{a_0}/2.
\end{equation*}
All tests on the given columns, moments and thresholds can be performed in $q^{O(t+1)}$ bit operations.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Separation.} Recall $M_{ij}=\mathbb E Z_i Z_j$. This positive semidefinite matrix lies in the pair algebra and has zero row sums by Lemma~\ref{lem:alternating-scalar-moments}. Its trace is at most $v$. By Lemma~\ref{lem:alternating-scalar-rank} its largest eigenvalue is at most $2v^{1-1/b}$. Since $M^2\Le\|M\|M$ in the positive semidefinite order, each row has sum of squares at most $2v^{1-1/b}$.
Each off-diagonal entry occurs more than $v/b$ times in its row by the valency of its pair color. Thus, for $i\ne j$,
\begin{equation*}
    \frac vb M_{ij}^2\Le\sum_l M_{il}^2
              =(M^2)_{ii}\Le\|M\|M_{ii}\Le 2v^{1-1/b}.
\end{equation*}
Hence
\begin{equation*}
    |M_{ij}|\Le (2b)^{1/2} v^{-1/(2b)}\Le\tau^2/4
            \qquad(i\ne j).
\end{equation*}
For the last inequality, by \eqref{eq:neighbors-thresholds} both $\zeta^{-1}$ and $b$ are $2^{O(x^4)}$. For all sufficiently large $x$, Lemma~\ref{lem:alternating-ports-sizes} gives $\log v/(2b)>2\log(1/\tau)+2+\frac12\log(2b)$. In particular $\tau^2/4\Le1/(4b)$. The bit disagreement fraction is $M_{ii}+M_{jj}-2M_{ij}\Ge1/(2b)\Ge\beta$.

\textup{(2)}\enspace \emph{List sizes.} A product $f$ of three specified rows has norm at most one. Suppose $a>0$ rows have $|\langle f,Z_i\rangle|>\tau$. Choose their signs to make these correlations positive. The signed sum has squared norm greater than $a^2\tau^2$ by Cauchy--Schwarz and at most $a+a^2\tau^2/4$ by the preceding estimate, since the off-diagonal terms have total absolute value at most $a(a-1)\tau^2/4$. Thus $a<2/\tau^2$. This calculation is independent of the order of the roles and allows coincidences in $f$.

\textup{(3)}\enspace \emph{Distinct entries and exact arithmetic.} For each equality between two positions, the number of heavy quartets is at most $v^2J$. Fix the repeated value and one other value and use the completion bound. Thus the dense case loses at most $6v^2J$ on requiring distinctness. We have $\log(J+2)=O(\zeta^{-1})$ and both $1/a_0$ and $\log(J+2)$ are at most $W_*$. Hence $a_0 h_0/\log(J+2)\to\infty$ by $W_*^2=o(k_q)$ in Lemma~\ref{lem:alternating-ports-sizes}. This proves the stated strict lower bound.
The remaining condition is symmetric in the four entries by the product and is determined by Lemma~\ref{lem:alternating-scalar-moments}.

All moments have the bit bounds there. The powers $n_0^{a_0}$ and other powers with rational exponent can be compared by raising both sides to the denominator. For instance if $a_0=a_1/a_2$ we compare the $a_2$-th power of the quartet count with $v^{2a_2}2^{h_0 a_1}$. The denominators in the parameters except for $\tau$ have size $2^{O(x^4)}$ or smaller, and $\tau$ has $2^{O(x^4)}$ bits. These and a polynomial number of operations per tuple are within the stated bound.
\end{proof}
\fi

\section{Choosing columns in the sparse case}\label{sec:alternating-decoding}
\ifoutline\else

A short list of columns can fail to distinguish all the rows by their bits. Instead we will use the list to ask a question about \emph{columns}. Is there a pair of columns differing in many entries which we still cannot distinguish? We first give a test using the cells of rows cut out by an initial list. On each such cell we sum the bits of the column under consideration, with weights obtained from a further block of columns. We will then estimate the probability of a collision in all these sums.

Only the images of the chosen columns will be tried. For each trial we will recognize nearly all the letters, and knowing their images will in turn determine the images of many more columns.

\begin{definition}\label{def:alternating-decoding-profile}
An initial ordered list of columns partitions the rows by their bit vectors, which serve as cell names. For an ordered block $R$ of $\ell$ further columns, with repetitions allowed, define
\begin{equation*}
    w_R(i)=\prod_{a=1}^\ell Z_i(R_a),\qquad
    P_R(T,c)=\sum_{i\in T} A_i(c) w_R(i),
\end{equation*}
for each row cell $T$ and column $c$. A column's \emph{profile} is the vector of these rational numbers indexed by block number and cell name, using all chosen blocks. Thus the profile of a single column uses sums over whole cells, which can be read before knowing the individual row images. Columns $c,d$ are \emph{far} if their Hamming distance across rows is at least $v n_0^{-r_0/16}$.
\end{definition}

\begin{lemma}\label{lem:alternating-decoding-sample}
In the sparse case one can choose an initial list of $\lceil h_0/x\rceil$ columns and $\lceil8/r_0\rceil$ further blocks such that no two far columns have the same profile. The total list length is $O(k_q/x)$, and all the choices on the source can be made deterministically in polynomial time in $q$ once the bit matrix is given. There are $2^{O(k_q^2/x)}$ trials of the ordered images of this list.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Initial refinement.} Start with all heavy quartets. Keep a quartet $(i,j,k,l)$ if $i,j$ still share a cell and $k,l$ still share a cell. A uniform new column separates $i,j$ with probability at least $\beta$ by Lemma~\ref{lem:alternating-scalar-quartets}. Inspect all actual columns and choose one minimizing the number still kept. By averaging, the remaining count is at most $1-\beta$ times the previous one.
Starting with at most $v^2 n_0^{a_0}$ quartets, after $\lceil h_0/x\rceil$ steps we have at most
\begin{equation*}
    v^2 n_0^{a_0}(1-\beta)^{\lceil h_0/x\rceil}
           \Le v^2 n_0^{-7r_0/8},
\end{equation*}
since $1-\beta\Le2^{-\beta}$. Freeze the resulting cells.

\textup{(2)}\enspace \emph{Testing two far columns.} For the estimate choose the $\ell$ entries of a block $R$ independently and uniformly. Fix far columns $c,d$ and set $f_i=A_i(c)-A_i(d)$. Equal profiles on this block would give
\begin{equation*}
    0=\sum_T\Big(\sum_{i\in T}f_iw_R(i)\Big)^2=D_R+V_R,\qquad D_R=\sum_i f_i^2 w_R(i)^2,
    \qquad V_R=\sum_T\sum_{\substack{i,j\in T\\i\ne j}} f_i f_j w_R(i)w_R(j).
\end{equation*}
The deterministic entry bound of Lemma~\ref{lem:alternating-scalar-moments} gives
\begin{equation*}
    D_R\Ge v n_0^{-r_0/16} b^{-2\ell}\Ge v n_0^{-3r_0/32}.
\end{equation*}
Indeed \eqref{eq:neighbors-thresholds} and Lemma~\ref{lem:alternating-ports-sizes} give
\begin{equation*}
       2\ell\log b\Le r_0 h_0/(64x)+2\log b\Le r_0 h_0/32.
\end{equation*}

In $\mathbb E V_R^2$ the two ordered pairs may share an index, but the positions within each ordered pair differ. For the resulting quartet the column choices are independent over the block, so
\begin{equation*}
    \mathbb E\,[w_R(i)w_R(j)w_R(k)w_R(l)]
        =\bigl(\mathbb E_{\omega\in\cC}
                 [Z_i(\omega)Z_j(\omega)Z_k(\omega)Z_l(\omega)]\bigr)^\ell.
\end{equation*}
This term is multiplied by $f_i f_j f_k f_l$, of absolute value at most one. Heavy quartets that occur in this sum were kept by the first step. All other terms have absolute expectation at most $\tau^\ell\Le n_0^{-4}$. Consequently
\begin{equation*}
    \mathbb E V_R^2\Le v^2 n_0^{-7r_0/8}+v^4 n_0^{-4}.
\end{equation*}
Equality of profiles forces $V_R=-D_R$. We thus have the following upper bound on its indicator, valid for every block, with no condition on the individual products.
\begin{equation*}
    \mathbf 1_{\text{equal on }R}
         \Le \frac{V_R^2}{v^2 n_0^{-3r_0/16}}.
\end{equation*}
The expectation on the right is at most
\begin{equation*}
      n_0^{-11r_0/16}+v^2 n_0^{-4+3r_0/16}\Le n_0^{-r_0/2},
\end{equation*}
since $v^2\Le n_0$ and $r_0 h_0$ tends to infinity.

\textup{(3)}\enspace \emph{Choosing the next block.} Let $F$ be the set of far pairs of columns with equal profiles for the blocks chosen so far. To make this set small we minimize successively the conditional expectations of
\begin{equation*}
             U(R)=\sum_{(c,d)\in F} V_R(c,d)^2,
\end{equation*}
where we have indicated the dependence of $V_R$ on $c,d$. The denominator in the indicator bound is the same for all pairs. Given the first $s$ columns of the block, the factor from a quartet in the expansion of each squared term has conditional expectation
\begin{equation*}
    \prod_{a=1}^s \bigl[Z_i(R_a) Z_j(R_a) Z_k(R_a) Z_l(R_a)\bigr]
        \cdot (\mathbb E Z_i Z_j Z_k Z_l)^{\ell-s}.
\end{equation*}
The factor after the product is one at $s=\ell$. The coefficients $f_i f_j f_k f_l$ are known. Thus for the next column we can scan all choices in $\cC$, compute the conditional expectation with this column fixed and keep a minimum. Its value is at most the previous conditional expectation by averaging. After $\ell$ choices $U(R)$ itself is at most its original expectation.
The new number of collisions in $F$ is therefore at most $|F|n_0^{-r_0/2}$. Recompute $F$ by the actual profiles before choosing another block. Initially $|F|\Le n_0^2$, so after $\lceil8/r_0\rceil$ blocks fewer than one pair remains.

\textup{(4)}\enspace \emph{Length and cost.} The number of columns used is at most
\begin{equation*}
    h_0/x+1+(8/r_0+1)(\zeta h_0+1)=O(h_0/x).
\end{equation*}
Here $1/r_0=2^{O(x^4)}=o(h_0/x)$ and $\zeta/r_0\Le1/x$. Each conditional expectation sums over at most $v^4$ pairs of columns and at most $v^4$ quartets for each pair. A common denominator after $s$ choices is
\begin{equation*}
                       v^{4\ell}|\cC|^{\ell-s}.
\end{equation*}
This and all intermediate numerators use $O((\ell+1)\log v)$ bits. The profile entries satisfy the same bit bound. Testing whether a pair is far uses the integer denominator of $r_0/16$, of size $2^{O(x^4)}$, and integer powers of the Hamming distance and $v$. Thus all choices on the source take polynomial time in $q$. Trying the ordered images costs at most $|\cC|^{O(h_0/x)}=2^{O(k_q^2/x)}$ trials.
\end{proof}
\fi

\section{Recovering all the row images}\label{sec:neighbors-decode}
\ifoutline\else

We now have a partition of the columns into classes of small diameter. In a trial for the images of the chosen columns, every class has a prescribed image since all its profile entries can be read without knowing the map on rows. On each class we use the more frequent bit as a prediction for each row. Both this prediction and its error are preserved by any table isomorphism in the trial. We can therefore restrict the first matching to rows of small error.

\begin{proposition}\label{prop:alternating-decoding-decode}
In the sparse case the full comparison of the selected table with its current pins has the following bound in bit operations.
\begin{equation*}
    2^{O(k_q^2/x)} q^{O(t+1)}.
\end{equation*}
Each trial for the images of the chosen column list leaves at most one possible map.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Rows of small error.} Use Lemma~\ref{lem:alternating-decoding-sample}. Partition the actual column domain by profiles, keeping multiplicities of columns as indexed. For each row use as its name the vector of more frequent bits on these classes, with ties resolved to zero. Define its error as the fraction of columns where its bit differs from this modal prediction.

Within any profile class the distance from a fixed member to every member is less than $v n_0^{-r_0/16}$. Using the fixed member as the prediction for that whole class gives this bound on the mean number of wrong rows. The modal choice can only improve it. Thus the sum of row errors is less than $v n_0^{-r_0/16}$. Let $S$ be the set of rows of error strictly less than $\beta/2$. Then
\begin{equation*}
    |V\setminus S|<2v n_0^{-r_0/16}/\beta <\beta v/4.
\end{equation*}
The last inequality follows from $r_0h_0/\log(1/\beta)\to\infty$ by Lemma~\ref{lem:alternating-ports-sizes}. If two distinct rows of $S$ had the same name, the fraction of their disagreements would be at most the sum of their errors, strictly less than $\beta$. This contradicts Lemma~\ref{lem:alternating-scalar-quartets}.

\textup{(2)}\enspace \emph{Reading all rows.} In a trial use the ordered images of the genuine column operands. Check all coincidences and earlier prescriptions. Compute target cells using the tried initial columns and the profiles using the tried blocks. These data have common names from bit strings and exact rational values, so a true map must transport them and the modal names with their multiplicities. Furthermore the error of each row is transported, since a bijection of the columns preserves their uniform distribution. Reject any mismatch in these data.

Compute the rows of error below $\beta/2$ on the target as well, and match them to $S$ by their names. If this does not give a bijection between the two sets, reject. Otherwise we have the images of $S$.

A uniform column has probability less than $\beta/2$ of having any operand outside $S$, by Lemma~\ref{lem:alternating-scalar-moments} and a union bound on at most two operands. Therefore the columns using only $S$ still distinguish every two rows by Lemma~\ref{lem:alternating-scalar-quartets}. Those columns have known images, and can be read directly on the target.
On the source, list the columns supported on $S$ in any order. On the target use their prescribed images in that order. Now match rows with identical bit strings. The source strings are distinct, so a target mismatch rejects the trial and a match gives exactly one candidate bijection.

\textup{(3)}\enspace \emph{Exact return.} Check the entire original table, pins and column prescriptions on that bijection. All the tests used to find it are preserved by any isomorphism carrying the chosen columns to their prescribed images. Conversely a successful bijection has passed the original comparison. Every solution supplies one of the tried target lists. We never ask the target to repeat a minimizing choice made on the source. The cost per trial is $q^{O(t+1)}$.
Merge the singleton successes by Lemma~\ref{lem:alternating-encodings-union}, doing separate self-comparisons as needed. This proves the bound and recovers all the groups.
\end{proof}
\fi

\section{Triples at a marked letter}\label{sec:alternating-anchor}
\ifoutline\else

We turn to the dense case. We first hold one letter $z$ in a heavy quartet fixed and use the triples which complete it. We will put a probability measure on a large subcollection of these triples. The two coordinates of a pair in this measure need not be independent. We want a bound on how much more likely a pair is than under independent sampling from the marginal.

As in \citet[Appendix~D]{HJSub26}, we will delete triples containing a pair which is too frequent, then delete vertices which have become too infrequent. The completion bound $J$ controls each individual deletion of a pair. To bound the total loss we use the graphs of Section~\ref{sec:neighbors-degrees}.

\begin{definition}\label{def:alternating-anchor-raw}
In the dense scalar case let $z\in V$ be the letter to be held fixed, called the \emph{anchor}. For $i,j\in V$ write
\begin{equation*}
    d_z(i,j)=|\{k:\cH(z,i,j,k)\}|,\qquad
    M_0=\sum_{i,j} d_z(i,j),\qquad G_0=576bb'.
\end{equation*}
The value $M_0$ and the number of ordered pairs with $d_z(i,j)>0$ are independent of $z$. Indeed $\cH$ is a union of common palette colors by Lemma~\ref{lem:alternating-scalar-quartets}, all letters have the same prefix color, and $d_z(i,j)$ is a function of the color of $(z,i,j)$ after the prefix by Lemma~\ref{lem:alternating-palette-pointed}.
\end{definition}

\begin{lemma}\label{lem:alternating-anchor-prune}
We can either apply a graph exit of Proposition~\ref{prop:alternating-neighborhoods-anchor} or obtain the following conclusions. For every $z$ we have
\begin{equation*}
    |\{(i,j):d_z(i,j)>0\}|\Ge v^2/(bb').
\end{equation*}
Prescribe a source anchor and try its possible images. At that anchor one can extract a nonempty symmetric relation $\cR$ of ordered triples on some $V_0\subseteq V\setminus\{z\}$. It has at most $J$ completions per pair. Its uniform law $R$ has marginal $\pi$ on $V_0$ with
\begin{equation*}
        \frac1{12v}\Le\pi(i)\Le\frac{2b}{v},
    \qquad R(i,j,V_0)\Le G_0 \pi(i)\pi(j).
\end{equation*}
Here and below a set in a mass argument denotes a sum over its entries. All the choices after fixing the anchor are preserved by isomorphisms respecting this choice. Construction costs $q^{O(t+1)}$ work apart from the graph exits.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The positive pairs.} There are $M_0=|\cH|/v>v n_0^{a_0}/2$ triples at each anchor. Thus the relation $d_z>0$ has more than $v n_0^{a_0}/(2J)>vbb'$ ordered pairs, using Lemma~\ref{lem:alternating-ports-sizes} and the bounds in Lemma~\ref{lem:alternating-scalar-quartets}. This is a symmetric relation after the center, on distinct entries. There are fewer than $b$ endpoint cells. We use one graph on $V\setminus\{z\}$ for each $z$, putting an edge between $i,j$ when $d_z(i,j)>0$.
If any directed cell degree lies in $[b',v/b']$, apply Proposition~\ref{prop:alternating-neighborhoods-anchor}. Otherwise some degree exceeds $v/b'$, since degrees below $b'$ throughout would give total size less than $vbb'$. Its source cell has size greater than $v/b$. This proves the positive pair bound and $M_0\Ge v^2/(bb')$.

\textup{(2)}\enspace \emph{Deleting excessive pair counts.} Now consider a second threshold on the same counts. Both thresholds are common across centers since $M_0$ is independent of $z$. The degree $\sum_j d_z(i,j)$ is constant on each endpoint cell by extension counts and at most $b M_0/v$ since the cell has size greater than $v/b$. Consider the relation
\begin{equation*}
    d_z(i,j)>2bb'M_0/v^2.
\end{equation*}
Its row degrees are therefore less than $v/(2b')$. Apply the same graph exit if some directed cell degree is at least $b'$. Otherwise every row of this relation has fewer than $bb'$ entries. Delete all ordered triples having any of their three pairs in this relation. By symmetry the loss is at most $3vbb'J\Le M_0/4$.
For the last inequality use $v\Ge12b^2(b')^2J$ from Lemma~\ref{lem:alternating-ports-sizes} and $\log(J+2)=2^{O(x^4)}$.

\textup{(3)}\enspace \emph{Deleting small vertex degrees.} On the remaining vertices simultaneously delete all vertices of current degree below $M_0/(12v)$ and all their incident triples. Iterate to stability. Each deleted vertex accounts for fewer than $3M_0/(12v)$ triples at its deletion step, so the additional loss is at most $M_0/4$. Let $V_0$ be the surviving vertices and $\cR$ the remaining triples. At least $M_0/2$ triples survive.
Dividing the lower and upper vertex degree bounds by $M_0$ and $M_0/2$ respectively gives the marginal inequalities. Each pair now has mass at most $4bb'/v^2$, which is at most $G_0\pi(i)\pi(j)$ by the lower marginal bounds. All support lists are sublists of the original ones. Both threshold relations are prescribed color unions at every center, and the deletions use only the transported counts.
Each operation can be performed by direct scans.
\end{proof}
\fi

\section{Returning to all the letters}\label{sec:neighbors-cover}
\ifoutline\else

In deleting pairs and vertices we can lose some of the letters altogether. Even the anchor $z$ belongs to no surviving triple. Suppose we have acquired the images of a positive fraction of the original letters, where the fraction may depend on $x$. This correspondence may have been built using just the surviving triples. To extend the map we use the \emph{full} relation $\cH$ at all centers, as in \citet[Appendix~D]{HJSub26}.

By a read at a triple of letters we mean forming the list of all letters completing it to a member of $\cH$. For example, if $(y,a,c)$ is sent to $(y',a',c')$, we know that the list at the first triple must go to the whole list at the second. Choosing the individual images consistently is another question. The following lemma tells us when two rounds of such reads reach the entire alphabet.

\begin{lemma}\label{lem:alternating-anchor-cover}
Assume the positive pair bound in Lemma~\ref{lem:alternating-anchor-prune} at every center. Suppose a set of actual letters $S_0\subseteq V$ has size at least $v/W_0$, with $1\Le W_0\Le2^{O(x^4)}$. One can choose at most $2^{O(x^4)}$ ordered pairs of letters on the source so the following two reads cover $V$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Start with $S_0$ and the letters of the chosen pairs. Add every completion $i$ in $\cH(y,a,c,i)$ for $y\in S_0$ and $(a,c)$ a chosen pair. Call the resulting set $S_1$.
\item Add every completion of every ordered triple in $S_1^3$ under $\cH$.
\end{enumerate}
The source search is polynomial in $q$, and each address in either read has at most $J$ completions. This is a statement about coverage. Computing the maps on these sets also requires the occurrence tests.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Mixing and the first read.} Define a nonnegative substochastic matrix
\begin{equation*}
    P_{iy}=v^{-2}\sum_{a,c\in V}
        \frac{\mathbf 1_{\cH(i,a,c,y)}}{d_i(a,c)},
\end{equation*}
with zero summand at zero denominator. In a row one samples $a,c$ uniformly and then a uniform completion if it exists. Thus the common row sum $p$ is the fraction of positive ordered pairs at a center, at least $1/(bb')$. Each entry is a weighted sum of extension counts of the pair $(i,y)$, since both the full relation and the denominator are determined by the color on the four entries.
Hence $P$ lies in the pair algebra and has column sums $p$ as well. It has zero diagonal and every off-diagonal color occurs more than $v/b$ times in each row, so every entry is at most $b/v$.

The matrix $D=P-p\mathbf 1\mathbf 1^{\mathsf T}/v$ has zero row and column sums and squared Hilbert--Schmidt norm at most $\sum_{i,y}P_{iy}^2\Le b$. By Lemma~\ref{lem:alternating-scalar-rank}, $D D^{\mathsf T}$ has largest eigenvalue at most $2b v^{-1/b}$, also if $D=0$. Thus
\begin{equation*}
    \sum_i\Bigl(\sum_{y\in S_0}P_{iy}-p|S_0|/v\Bigr)^2
        \Le 2b v^{-1/b}|S_0|.
\end{equation*}
Let $E$ consist of the rows with $\sum_{y\in S_0}P_{iy}<p/(2W_0)$. Each has deviation at least $p/(2W_0)$ from $p|S_0|/v$. Therefore
\begin{equation*}
    |E|\Le 8bW_0^2p^{-2}v^{1-1/b}
            <\epsilon,\qquad \epsilon=\frac{pv}{8(b+2)}.
\end{equation*}
The strict inequality follows from Lemma~\ref{lem:alternating-ports-sizes}, because $(\log v)/b$ dominates $\log(bW_0/p)$.

\textup{(2)}\enspace \emph{Choosing pairs.} For each $i\notin E$, a fraction at least $p/(2W_0)$ of all pairs $(a,c)$ have some completion $y\in S_0$ in row $i$. Indeed each pair contributes at most $v^{-2}$ to $\sum_{y\in S_0}P_{iy}$. By symmetry we can read $i$ at $(y,a,c)$ for any such pair.

Keep a list of the letters still missing from the first read, initially $V\setminus S_0$. While more than $2\epsilon$ are missing, at least half of them lie outside $E$. By averaging, one pair will cover at least a fraction $p/(4W_0)$ of the missing letters. Choose a pair covering the greatest number and update the list. By $(1-s)^r\Le 2^{-sr}$ for $0\Le s\Le1$, the number of pairs used is
\begin{equation*}
                      O\bigl(W_0 p^{-1}\log((b+2)/p)\bigr).
\end{equation*}
This number is $2^{O(x^4)}$ since $p\Ge1/(bb')$. The rule only counts actual completions and uses the rational stopping threshold $2\epsilon$. It requires neither $E$ nor a spectral computation.

\textup{(3)}\enspace \emph{The last read.} For fixed missing $i$ the summands defining its row, with the factor $v^{-2}$ included, give a mass $p$ on triples $(a,c,y)$. Its first and second marginals are bounded by $1/v$ at each letter, and its last by $b/v$ by the entry bound. The mass outside $S_1^3$ is at most
\begin{equation*}
    (b+2)\,2\epsilon/v=p/4.
\end{equation*}
Thus some triple inside $S_1^3$ gives $i$ as a genuine completion by symmetry. The completion bound in both steps follows from Lemma~\ref{lem:alternating-scalar-quartets}.
\end{proof}

We have finished the comparison in the two graph exits and in the sparse case. In the dense case we still have to reach a set $S_0$ of the size required by Lemma~\ref{lem:alternating-anchor-cover}, keeping all the possible maps on it. For this purpose we have the triples at one anchor. We will also have to deal with the weight $w$ in Proposition~\ref{prop:alternating-palette-stable}, arising before either scalar case. Its pair sums are exactly one. In the next chapter we will first modify the probability measure on the triples at the anchor so that it has a similar property, with a small loss of mass.
\fi
\space%
\fi

\ifnum\LastChapter>9
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{Large alternating sections}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Weighted sites and triples}\label{ch:sites}
\ifoutline\else
A symmetric relation on triples may look like an addition table. For example, take $I=\F_2^a$ and give weight $1/|I|^2$ to each triple
\begin{equation*}
                    (u,y,u+y).
\end{equation*}
The weight sums to $1/|I|^2$ on each ordered pair and determines the third entry. Fixing one letter $y$ gives the permutation $u\mapsto u+y$, and passing to the cosets of $\langle y\rangle$ makes this permutation trivial. We would like to use these features of an addition table without having a group, or even a unique output at an input pair.

There are two sources of triples in the comparison. The weight in Proposition~\ref{prop:alternating-palette-stable}, on division by $v^2$, already gives the same pair sums as in the example. The uniform law on the triples retained at an anchor in Lemma~\ref{lem:alternating-anchor-prune} can have very different pair sums. We change this law so we can prescribe a probability $\mu$ on the letters so that every pair mass is at most $\mu(i)\mu(j)$ and the sum of the masses is close to one.

We then study an abstract problem about such measures, following the weighted site lemma of \citet[Appendix~D]{HJSub26}. We mark points and partition the given set into parts called \emph{sites}. The guiding example is again the vector space, with the sites the cosets of the span of the marked points. If a large part forms we can enlarge a partial correspondence. In the other case we will have a random operation on small parts, with a rule for recovering certain sites from their images in coarser partitions.

The main estimate of this chapter compares performing several transitions in order with performing each one separately from the starting site. We give a joint coupling after taking suitable projections. It lets us change the order and parentheses in a short expression of the operation, with a small error in the joint distribution of its inputs and output. In Chapter~\ref{ch:operation} we will use the same coupling to pass to a single-valued operation, and from there to an abelian group.
\fi

\section{Reducing excess pair masses}\label{sec:alternating-smoothing}
\ifoutline\else

Consider a probability on triples whose marginal at any one position is $\mu$. If each pair mass is at most the product of the individual masses, equality must hold everywhere, by summation. We want to allow a small error. We keep the upper bound on every pair but allow the total mass to fall below one. For the first construction we will bound the deficit at each point separately.

\begin{definition}\label{def:alternating-smoothing-law}
On a finite set $I$ with a strictly positive probability $\mu$, let $T$ be a symmetric nonnegative measure on ordered triples, including repetitions. We say it satisfies the \emph{pair bounds} with \emph{row deficit} at most $e$ if
\begin{equation*}
    T(i,j,I)\Le\mu(i)\mu(j),\qquad
    T(i,I,I)\Ge(1-e)\mu(i).
\end{equation*}
The pair bound implies $T(i,I,I)\Le\mu(i)$ by summing over $j$. Thus the total mass of $T$ is between $1-e$ and $1$, and it need not be one. In the algorithms these numbers are rational. A \emph{projected law} on a partition sums each measure over the corresponding parts in all coordinates.
\end{definition}

\begin{lemma}\label{lem:alternating-smoothing-delete}
If $T$ satisfies Definition~\ref{def:alternating-smoothing-law} with deficit at most $e$, so does each projected law. On deleting points of total $\mu$-mass $d<1$ and dividing both restricted measures by $1-d$, the bounds still hold with deficit at most $e+2d$.

For any nonnegative measure $U$ on triples with prescribed positive probability $\mu$, possibly without symmetry, one can \emph{clip} the entries to enforce all three pair bounds by dividing each entry by the maximum of one and its three pair densities relative to $\mu\otimes\mu$. The lost mass is at most the sum of the positive excesses of the three pair marginals above $\mu\otimes\mu$. This operation preserves symmetry when present.
\end{lemma}

\begin{proof}
Summation gives the first assertion. For a retained point $i$, deletion from the two other positions loses at most $2d\mu(i)$ by the pair bounds. Divide by $1-d$. For instance, writing $\nu$ for the new probability on the retained set $J$, the pair bound becomes
\begin{equation*}
           \frac{T(i,j,J)}{1-d}\Le\frac{\mu(i)\mu(j)}{1-d}
                    =(1-d)\nu(i)\nu(j).
\end{equation*}
The lower row bound becomes $(1-e-2d)\nu(i)$.

For clipping, the maximum divisor for every entry of a given pair is at least the density of that pair. Its new marginal is therefore at most the target product.
If the maximum is a density $a>1$, charge the loss to that pair. Even charging all its entries a fraction $1-1/a$ costs just its positive excess. Sum over the three pairs.
\end{proof}
\fi

\section{Smoothing with a list of marked vertices}\label{sec:sites-move}
\ifoutline\else

The initial pair masses can exceed the products of the marginals by a large factor $G_0$. Clipping at once might lose most of the mass. Instead we use the averaging argument of \citet[Appendix~D]{HJSub26}. One marked vertex gives a move on the other vertices. If we often move between two vertices with different transition probabilities, applying this move can reduce the sum of squared densities. Eventually we find a set on which the transition probabilities are close to one common distribution. We can then restrict to this set and clip.

\begin{definition}\label{def:alternating-smoothing-move}
Start with the uniform probability on $\cR$ from Lemma~\ref{lem:alternating-anchor-prune}. At any step let $R$ be the current symmetric probability on $V_0^3$, with marginal $\pi$ and pair density bounded by $G_0$. Use the pair transition and its row density
\begin{equation*}
    Q(i,j)=R(i,j,V_0)/\pi(i),\qquad r_i(j)=Q(i,j)/\pi(j).
\end{equation*}
We use $Q$ locally for this transition and $I$ for the identity operator when acting on functions on $V_0$. For a specified $c\in V_0$ define a transition $M_c$ by
\begin{equation*}
    M_c(i,j)=\frac{R(i,c,j)}{2G_0\pi(i)\pi(c)}
                    \quad(i\ne j),
    \qquad M_c(i,i)=1-\sum_{j\ne i}M_c(i,j).
\end{equation*}
Apply $M_c$ independently in all three positions of the current law. In particular the new law is
\begin{equation*}
    R'(u_1,u_2,u_3)=\sum_{i,j,l} R(i,j,l)M_c(i,u_1)M_c(j,u_2)M_c(l,u_3).
\end{equation*}
Record $c$ as a \emph{marker}, an actual vertex whose image we will prescribe. An off-diagonal change from $i$ to $u_1$ can occur only if $R(i,c,u_1)>0$. The support condition refers to the law just before this move.
\end{definition}

\begin{lemma}\label{lem:alternating-smoothing-energy}
Every move preserves the marginal and the bound $G_0$ on pair density. For a fixed rational $0<\epsilon<1$ one can choose at most $4G_0^2/\epsilon^3$ moves so that
\begin{equation*}
    \sum_{i,j}\pi(i)Q(i,j)
        \|r_i-r_j\|_{L^2(\pi)}^2\Le\epsilon^3.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The transition.} The off-diagonal row sum of $M_c$ is at most $1/2$ by pair domination with factor $G_0$. The matrix $2M_c-I$ is stochastic and reversible for $\pi$ by symmetry of $R$. It is therefore a self-adjoint contraction on $L^2(\pi)$, by averaging squares and stationarity. Hence $0\Le M_c\Le I$ as an operator. The move preserves symmetry and $\pi$.
In fact, dividing the new pair mass at $i,j$ by $\pi(i)\pi(j)$ gives
\begin{equation*}
    \sum_{s,t}\frac{\pi(s)M_c(s,i)}{\pi(i)}
             \frac{\pi(t)M_c(t,j)}{\pi(j)}r_s(t)
          =\sum_{s,t} M_c(i,s)M_c(j,t)r_s(t).
\end{equation*}
Thus the new transition is $M_c Q M_c$ and each new density is an average of old densities. This preserves the upper bound.

\textup{(2)}\enspace \emph{Averaging the decrease.} The squared Hilbert--Schmidt norm of $Q$ on $L^2(\pi)$ is
\begin{equation*}
    \sum_{i,j}\pi(i)\pi(j)r_i(j)^2\Le G_0,
\end{equation*}
since $r_i(j)\Le G_0$ and the first power has average one. In the norm formula one may use the orthonormal basis $\mathbf 1_{\{i\}}/\sqrt{\pi(i)}$. Put $D_{ij}=\|r_i-r_j\|_{L^2(\pi)}^2$. Right multiplication by $M_c$ is a contraction and $M_c^2\Le M_c$. Thus
\begin{equation*}
    \|M_c Q M_c\|_{\mathrm{HS}}^2
       \Le\|M_c Q\|_{\mathrm{HS}}^2
       =\langle Q,M_c^2 Q\rangle_{\mathrm{HS}}
       \Le\langle Q,M_c Q\rangle_{\mathrm{HS}}.
\end{equation*}
The decrease in squared norm is therefore at least
\begin{equation*}
    \langle Q,(I-M_c)Q\rangle_{\mathrm{HS}}=\tfrac12\sum_{i,j}\pi(i)M_c(i,j)D_{ij}
    =\frac1{4G_0\pi(c)}\sum_{i,j} R(i,c,j)D_{ij}.
\end{equation*}
The first equality follows by expanding the squared differences and using stationarity. The second uses $D_{ii}=0$. Averaging over $c$ with law $\pi$ gives the target sum divided by $4G_0$. Whenever the target sum exceeds $\epsilon^3$, choose a marker maximizing the displayed score. The decrease is greater than $\epsilon^3/(4G_0)$, giving the claimed count.
\end{proof}

In particular $Q(i,\cdot)$ and $Q(j,\cdot)$ are close for most $(i,j)$ drawn from the pair law. We need this conclusion only on one set of sufficiently large marginal mass. The choice of its center will cost us one more marker.

\begin{lemma}\label{lem:alternating-smoothing-smooth}
For each fixed $e>0$, we can choose $2^{O(x^4)}$ actual source markers in $V_0$, a subset $L_0\subseteq V_0$ and measures $\nu,T$ on it satisfying the pair bounds with deficit at most $e$. They satisfy
\begin{equation*}
    \frac1{12v}\Le \nu(i)\Le \frac{8b G_0}{v}
                      \qquad (i\in L_0).
\end{equation*}
The support of $T$ is obtained by deleting triples from the support after the specified moves. All choices after the markers are supplied are transported by every map of the original relation respecting the ordered markers. The computations have polynomial bit cost in $q$ for a specified marker list or for finding the source list.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Concentrate near one row.} Choose fixed positive rationals $\epsilon_1,\epsilon$ such that $\epsilon_1+26\epsilon/\epsilon_1\Le\min(e,1/4)$ and $\epsilon<1/4$. Use Lemma~\ref{lem:alternating-smoothing-energy}. For an edge $(i,j)$ of law $\pi(i)Q(i,j)$, the probability of $\|r_i-r_j\|_{L^1(\pi)}>\epsilon$ is at most $\epsilon$, by Cauchy--Schwarz and the energy bound. Thus there is a center $a$ with
\begin{equation*}
    Q(a,I)\Ge1-\epsilon,\qquad
    I=\{i:\|r_i-r_a\|_{L^1(\pi)}\Le\epsilon\}.
\end{equation*}
Record $a$ as a marker. The density bound gives $\pi(I)\Ge(1-\epsilon)/G_0$. Every row in $I$ leaves $I$ with probability at most $2\epsilon$. Averaging the transition rows on $I$ with weights $\pi(i)/\pi(I)$ gives the distribution $\pi(j)Q(j,I)/\pi(I)$ by reversibility. Its distance in the sum of absolute values from $\mu=\pi(\cdot\mid I)$ is at most $4\epsilon$.
Indeed the inside deficit equals the outside mass, at most $2\epsilon$. Each row in $I$ is within $2\epsilon$ of the average, hence within $6\epsilon$ of $\mu$.

\textup{(2)}\enspace \emph{Enforce the pair bounds.} First restrict the current triple law in its first position to $I$ and divide by $\pi(I)$. Its first two positions now have distribution $\mu(i)Q(i,j)$ on $i\in I$, $j\in V_0$. Extend $\mu$ by zero off $I$. Restricting both remaining positions to $I$ loses at most $4\epsilon$ mass, since each lies outside with probability at most $2\epsilon$.
Before these last two restrictions the positive excess of $\mu(i)Q(i,j)$ above $\mu(i)\mu(j)$ is at most $3\epsilon$ by the row distance bound and equality of the two total masses. Further restrictions cannot increase this excess. By symmetry the same estimate holds for all pairs. Clip by Lemma~\ref{lem:alternating-smoothing-delete}, losing at most another $9\epsilon$.

The total missing row mass is now at most $13\epsilon$, with no row above $\mu$. Delete the vertices with row mass below $(1-\epsilon_1)\mu(i)$. Their total $\mu$-mass $d$ is at most $13\epsilon/\epsilon_1<1/2$. On each retained row the further loss is at most $2d\mu(i)$ by the deletion argument. Write $L_0$ for the remaining set. Divide the restrictions of $\mu$ and the clipped measure by $1-d$ to get $\nu,T$. This gives deficit at most $\epsilon_1+2d\Le e$.
The lower bound on $\nu$ follows from $\nu(i)\Ge\pi(i)$. The upper bound follows from $\pi(i)\Le2b/v$, $\pi(I)\Ge(1-\epsilon)/G_0$ and $1-d\Ge1/2$.

\textup{(3)}\enspace \emph{Transport and cost.} Each move is defined by the current rational data and the actual marker. The center and all transition markers are chosen on the source and their images prescribed in a comparison. The target need only reproduce the formulas and pass the indicated tests. No maximization tie is part of the object. The operation count is polynomial in $q$ since $G_0=2^{O(x^4)}$ and Lemma~\ref{lem:alternating-ports-sizes} applies.

For bit length use a common denominator of the entries of $R$. The fixed marginals $\pi(i)$ come from integer counts of polynomial size in $q$. The parameter $G_0=576bb'$ is an integer of polynomial size in $q$ by Lemma~\ref{lem:alternating-ports-sizes}. If the denominator uses $s$ bits, all entries of the move can have common denominator of bit length at most $s+q^{O(1)}$, by taking a product over the fixed divisors. The new law multiplies one old entry and three move entries before summing.
Its denominator therefore uses at most $4s+q^{O(1)}$ bits. For $f=2^{O(x^4)}$ moves we have $4^f\Le q$ since $f=o(k_q)$ by Lemma~\ref{lem:alternating-ports-sizes}. Clipping and deletion take a fixed number of stages of rational arithmetic on polynomially many entries. In each stage the product of the denominators gives a common denominator of polynomial bit length for each sum. Clipping and deletion introduce no new positive entries.
\end{proof}

The support of the smoothed law can have much longer completion lists than the original relation $\cR$. We will keep both. The comparison uses the lists from $\cR$, and all the markers used in the moves will be present when we make it. We will use the support statement of Definition~\ref{def:alternating-smoothing-move} to explain in Chapter~\ref{ch:dense} how to pass between the two at a partition defined by the original relation.
\fi

\section{Partitions from marked points}\label{sec:alternating-partitions}
\ifoutline\else

We begin the abstract problem. In the application the points of our new set $I$ will themselves stand for sets of vertices. We want either a large set determined by a few marked points or a partition into small parts. In the latter case we use a collection of these parts, of total mass greater than $3/4$, to label elements of an abelian group table. Every map we seek must induce an isomorphism of these labeled tables. The precise conclusion will be Theorem~\ref{thm:alternating-sites-sites}.

We use only the pair bounds and a bound on the \emph{total} deficit. The error tolerances in this argument will be absolute constants. We write $x,y,z$ for actual points when there is no risk of confusion. Lists of marks are ordered, can have repetitions and are transported to the target. Numerical choices such as a level or a round remain unchanged.

\begin{definition}\label{def:alternating-partitions-weights}
On a finite nonempty $I$ let $\mu$ be a strictly positive rational probability and $T$ a symmetric nonnegative rational measure on $I^3$ satisfying
\begin{equation*}
    T(i,j,I)\Le\mu(i)\mu(j),\qquad
    T(I,I,I)\Ge1-\epsilon_0,\qquad \epsilon_0=2^{-500}.
\end{equation*}
Let $L_*$ bound the number of positive completions of a pair, and let $D\Ge2$ be a power of two. A map of the data is a bijection preserving both measures and the indicated marks. Write
\begin{equation*}
    \xi=2^{-1000},\qquad
    \eta_i=2^{-480+20i}\quad(0\Le i\Le6).
\end{equation*}
These are local error bounds, independent of the cuts used in group algorithms. The successive $\eta_i$ allow room for a bounded number of probability comparisons at each step.

A \emph{growth choice} consists of $r\Ge1$ marks and a set containing them, of size greater than $D^r$. The set must be recovered in each copy by a common rule from the data, numerical choices and actual marks.
\end{definition}

Here is the partition rule at the first level. Put all marked points in a single part, the neutral part. Whenever $y$ is neutral, identify $x$ with $z$ if $T(x,y,z)>0$. If this brings additional points into the neutral part, use them as well. In our example on $\F_2^a$, the neutral points for a nonempty list of marks are closed under addition, so they contain the span. All these identifications stay within its cosets. Each coset becomes a part, since we can add any point of the span.

At higher levels we also anticipate identifications which occur frequently after adding a few more marks. We need this rule when adding the marks makes two possible outputs indistinguishable. If anticipating the identification has cost little information, we can usually still recover the correct output.

\begin{definition}\label{def:alternating-partitions-hierarchy}
Set
\begin{equation*}
    S=64(1+\log D)/\xi,\quad M=D^{S+8},\quad \tau=\xi/(2M\log M),\quad j_*=\lfloor 2(S+3)\log M/\xi\rfloor+1.
\end{equation*}
The integer $S$ bounds the lengths of the lists on which we will finally seek a good partition. The construction uses some longer lists at the earlier levels.

At level $0\Le j\Le j_*$ take every list $A$ of length at most $S+6+3(j_*-j)$ in $I$. Use the following simple undirected graph on $I\cup\{*\}$ with one extra point. The component of $*$ is called \emph{neutral}. Count only points of $I$ when specifying its actual size.
\begin{itemize}[leftmargin=1.8em]
\item Start with edges from $*$ to all entries of $A$.
\item If $j>0$, include all pairs equivalent at level $j-1$ for $A$. For each $\ell\in\{1,2,3\}$ also include all pairs whose probability of equivalence at level $j-1$ for the concatenation $(A,B)$ is at least $\tau$, where $B$ consists of $\ell$ independent $\mu$-points. Here equivalence uses the completed components, including $*$.
\item Starting with these initial edges, add edges between distinct $x,z$ whenever $T(x,y,z)>0$ for a currently neutral $y\in I$. Use parallel rounds, recomputing the neutral component before the next round. Continue until no edge is added.
\end{itemize}
At every stage check if a component has more than $D^{|A|+1}$ actual points, including the check just after the initial edges. In constructing the hierarchy we may stop on such a violation. Without a violation write $P_j(A)$ for the partition of $I$ given by the components, removing $*$ and deleting its part if empty.
\end{definition}

\begin{lemma}\label{lem:alternating-partitions-hierarchy}
The construction either gives a growth choice with $r=O((1+\log D)^3)$ and set size at most
\begin{equation*}
    2^{O((1+\log D)^4+\log(L_*+2))},
\end{equation*}
or completes the hierarchy. In a completed hierarchy the partitions coarsen as $j$ increases or marks are added, whenever the relevant lists are in range. Reordering a list does not change its partition. The corresponding claims hold before removing $*$.

The finite computation uses at most $(|I|+2)^{O((1+\log D)^3)}$ operations times a fixed polynomial in the input bit length. With the marks and numerical parameters supplied, the reproduction of each designated graph stage and growth set is invariant under maps carrying those data.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A growth choice.} Take the first violation, completing earlier levels first. The maximum degree of its graph is at most
\begin{equation*}
    D^{|A|+1}
    +3(D^{|A|+4}+1)/\tau
    +|A|+L_*D^{|A|+1}.
\end{equation*}
The preceding equivalence contributes at most the first term, since the point itself is excluded when counting its neighbors. For each random extension the expected size of the earlier component of a specified point, including a possible $*$, is at most $D^{|A|+4}+1$. Each neighbor from the probability rule contributes at least $\tau$ to that expectation. The direct mark links contribute at most $|A|$.
The edges added in the parallel rounds of saturation have their middle point in one of the preceding neutral components, nested up to this round. These contribute the last term by the completion bound.

Mark the list $A$ followed by one actual point in the offending component. Take the first ball around that point in the graph of this stage with more than $D^{|A|+1}$ actual members. It exists by connectedness. Keep its actual members and the marks. Counting $*$ if present, the preceding ball had at most $D^{|A|+1}+1$ members. Multiplication by one plus the degree bound and addition of the marks bound the returned size.
Since $S=O(1+\log D)$, $\log M=O((1+\log D)^2)$ and $j_*=O((1+\log D)^3)$, these choices have the stated bounds. The last mark determines the ball by the common rule, with the indicated level and round. The target does not have to select this violation first.

\textup{(2)}\enspace \emph{Monotonicity.} Adding marks retains the direct edges. By induction it preserves all previous-level equivalences including those after adding the same random list. Thus it preserves probability edges as well. If one neutral component contains the other before a saturation round, each triple supplying an edge for the smaller one also supplies that edge for the larger one. Inducting over the rounds proves monotonicity for adding marks. The explicit preceding-level edges give monotonicity in $j$.
These arguments depend only on which points the list contains, subject to the length range, and give order independence.

\textup{(3)}\enspace \emph{Computation.} All probabilities in an edge test use at most three sampled points and can be summed exactly. If a round of saturation does not enlarge the neutral component then the next round adds no further edge. There are at most $|I|+2$ rounds. Store the completed component tables for all lists in range, using a common denominator for the input probabilities when needed. Its cube works for all the probability comparisons. The total number of lists is bounded by the asserted expression.
The integers in the thresholds have bit lengths polynomial in $1+\log D$. The remaining work per list is polynomial in the input bit length. The operations are transported by all maps of the data with the given choices.
\end{proof}
\fi

\section{A random operation on sites}\label{sec:sites-transition}
\ifoutline\else

Suppose we have completed the hierarchy. The triple measure defines a transition with two inputs on each partition, except for a small amount of missing mass. We can complete the transition by using the first input as output whenever the measure gives no answer. This breaks the symmetry between the inputs but keeps an exact symmetry between the first input and the output. We shall use the exact symmetry to keep one distribution fixed throughout a whole sequence of transitions.

\begin{definition}\label{def:alternating-partitions-transition}
Assume there was no violation. At a fixed $A,j$, call the parts of $P_j(A)$ \emph{sites}. Write $[x]$ for the site of an actual point $x$, $p(X)=\mu(X)$ for site mass, and $T_A$ for the projection of $T$ to the sites. The level is implicit. Define the probability kernel $K$ by
\begin{equation*}
    p(X)p(Y)K(X,Y;Z)
      = T_A(X,Y,Z)
         +\mathbf 1_{Z=X}\big(p(X)p(Y)-T_A(X,Y,I)\big).
\end{equation*}
Here $I$ in a projected marginal means all sites. We fill the missing pair mass by returning the first input. With this choice the total mass conditional on $X,Y$ is exactly one, and the added mass is unchanged by exchanging first input and output. The symbol $K$ in this argument denotes a transition on sites.

For a list of extra marks $B$ write $\pi_B$ for the map to the coarser sites at $(A,B)$ on the same level, when defined. A subscript $y$ alone means the one-point list. A random representative of a site $Y$ is an actual point of law $\mu$ conditioned on $Y$.
\end{definition}

\begin{lemma}\label{lem:alternating-partitions-transition}
At $|A|\Le S+2$ the following properties hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For independent site inputs $X,Y$ of law $p$ and $Z$ drawn by $K$, the law of $(X,Y,Z)$ is invariant under interchange of $X$ and $Z$, and within $\epsilon_0$ in total variation of every permutation of the three positions. For every fixed $Y$ the transition $K(\cdot,Y;\cdot)$ preserves $p$.
\item Projecting the joint law to coarser sites gives exactly the law built there by the same rule. Every transition with second input $[y]$ preserves the projection $\pi_y$ on its input and output, for every representative $y$. It preserves every further coarsening as well.
\item For $|B|\Le3$ each fiber of $\pi_B$ has size at most $M$. Consider a binary tree with at most four leaves carrying fixed input sites and a draw by $K$ at each internal node. The list of possible output sites has size at most $M$, even taking the union over all orders and bracketings of those inputs.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Symmetries.} The added measure is nonnegative by the pair bound, is supported on $Z=X$ and has total mass at most $\epsilon_0$. The measure before that addition was fully symmetric. With total variation defined as half the sum of absolute differences of probabilities, the per-permutation discrepancy is thus at most $\epsilon_0$.
The first two inputs have joint law $p\otimes p$. Therefore exact interchange of first and last gives
\begin{equation*}
    p(X)K(X,Y;Z)=p(Z)K(Z,Y;X).
\end{equation*}
Summing over $X$ gives stationarity for every fixed second input $Y$.

\textup{(2)}\enspace \emph{Coarsening.} Summing the displayed law of Definition~\ref{def:alternating-partitions-transition} over parts gives exactly the coarse formula. All missing mass placed at the first input still projects to that input. If $K(X,[y];Z)>0$, either $Z=X$ or there are representatives of $X,[y],Z$ with positive triple. In the partition for $(A,y)$ every member of $[y]$ is neutral. Saturation therefore gives $\pi_y X=\pi_y Z$.
Use Lemma~\ref{lem:alternating-partitions-hierarchy} for further coarsening. In particular, the equality of projected \emph{joint laws} compares experiments with random site inputs. It need not say that a transition at any fixed pair of fine inputs projects to the coarse transition there.

\textup{(3)}\enspace \emph{Sizes.} A fiber is bounded by the actual size of one coarser part, at most $D^{|A|+|B|+1}\Le M$. For the tree add one representative per leaf as an extra list, of permitted length. Every input site becomes neutral, and then so does every possible output of a gate with neutral inputs. Indeed a positive triple at a pair of neutral points joins the output to the first of them, and the added mass simply returns that first input. The final neutral part has at most $D^{|A|+5}\Le M$ actual points.
This argument works simultaneously for all choices of tree and all possible draws of the gates.
\end{proof}

For an actual point $y$ define
\begin{equation}\label{eq:sites-kernel}
                      M_y(X,Z)=K(X,[y];Z).
\end{equation}
Thus $y$ has two uses. Its \emph{site} determines the transition and its own identity determines the coarsening $\pi_y$. In particular $M_y$ uses an average over the whole second site even when $y$ itself has been specified. A step from $X$ to $Z$ under $M_y$ gives $\pi_y Z=\pi_y X$. We will say that the projection \emph{erases} this step.
\fi

\section{Recovering a site from a coarser partition}\label{sec:alternating-exchange}
\ifoutline\else

We will compare two ways of drawing an output from two inputs. In one we draw on the sites for $A$ and project the output to the sites for $(A,B)$. In the other we project the inputs and use the transition there. We have exact agreement when we average over the fine inputs within each coarse pair. We would like to retain the individual fine inputs as well.

There is also a question of recovery. Having projected the output of a transition, we might still want to know the actual site. We will have a short list of possibilities before the extra marks $B$ are chosen. The rule for adding edges according to their probabilities will limit the ambiguity within this list.

The entropy estimates of \citet[Appendix~D]{HJSub26} give one choice of level and marks which works for both questions. The entropy argument proves existence. The algorithm will check a finite set of rational inequalities in Chapter~\ref{ch:operation}. We recall the probability estimates we need, including a coupling rule used in the comparison of several transitions.

\begin{definition}\label{def:alternating-exchange-distance}
On finite sets write $d(P,Q)=\frac12\sum_i|P_i-Q_i|$ for total variation of two probabilities. Use the following entropy and relative entropy in bits.
\begin{equation*}
    H(P)=\sum_i P_i\log(1/P_i),\qquad
    D_{\mathrm{KL}}(P\Vert Q)=\sum_i P_i\log(P_i/Q_i).
\end{equation*}
Terms at $P_i=0$ are zero and a positive mass over a zero denominator gives $+\infty$. Conditional entropy is the expectation of the entropies of the conditional laws. A \emph{coupling} is a joint distribution realizing given marginal laws. An error in joint law means a bound on $d$ on all the displayed variables together. A failure of a decoder means that its output differs from the specified value. A decoder can use a symbol $\bot$ for failure.
\end{definition}

\begin{lemma}\label{lem:alternating-exchange-calculus}
The total variation bounds all event discrepancies and contracts under a randomized rule common to both laws. When a retained variable has the same law in two experiments, the distance of the joint laws equals the mean distance of the conditional laws given that variable. Replacing a variable by a prediction with error probability at most $a$ changes its joint law with any retained variables by at most $a$.

The least possible disagreement probability in a coupling of $P,Q$ is $d(P,Q)$. For specified projections of the two variables to a common set we can couple the variables so that their projections disagree with probability exactly the distance of their projected laws.

Relative entropy is nonnegative, and $2d(P,Q)^2\Le D_{\mathrm{KL}}(P\Vert Q)$. The entropy of a law supported on $m$ values is at most $\log m$. For a coarsening $U$ of a random variable $W$ and any $Z$,
\begin{equation*}
    H(Z\mid U)-H(Z\mid W)
          =\mathbb E D_{\mathrm{KL}}(\operatorname{Law}(Z\mid W)\Vert\operatorname{Law}(Z\mid U)).
\end{equation*}
Here $\operatorname{Law}$ denotes conditional law evaluated at the actual conditioning value.
\end{lemma}

\begin{proof}
Total variation is the sum of positive differences and also the largest absolute event difference. Applying a common transition contracts the sum of absolute differences by the triangle inequality. Factoring out a common marginal proves the conditional formula. On replacing a variable the indicator of any event can change only on a prediction error.

In any coupling the probability of agreement at $i$ is at most $\min(P_i,Q_i)$. Give agreement exactly this mass at every $i$. If there is mass left over, the two residual measures have equal mass and disjoint supports. Use independent draws from their normalizations on this remaining event. This gives the coupling assertion since $\sum_i\min(P_i,Q_i)=1-d(P,Q)$. For projections, couple the projected variables first and draw from the conditional laws within the two fibers.

Nonnegativity of relative entropy follows from $\ln z\Le z-1$ applied to $Q_i/P_i$. This proves the entropy bound on comparison with the uniform distribution. Group the positive differences of $P-Q$ and their complement into two cells. Expanding the logarithms shows that relative entropy equals the relative entropy on the two cells plus the average conditional relative entropy, hence is at least the first term.
For binary laws with fixed second parameter $b\in(0,1)$ the relative entropy as a function of the first parameter $a$ has its minimum zero at $a=b$ and second derivative $1/(a(1-a)\ln 2)\Ge4$. It is at least $2(a-b)^2$, with endpoints by limits. The cell mass difference here is $d(P,Q)$. The displayed conditional identity follows by writing out the two logarithms and averaging.
In particular conditioning on more data can only reduce entropy. We also use the entropy chain rule, obtained by factoring a joint probability into a marginal and a conditional probability inside its logarithm.
\end{proof}

There are two ways of passing to coarser sites. The first keeps the marks $A$ and increases the level. The second keeps the level and adds marks $B$. Suppose we wish to recover a site from its image under the second coarsening, using a list of at most $M$ candidates. If a competitor on the list has an appreciable chance of projecting to the same site after the addition, the two already agree under the \emph{first} coarsening. We will pay for this ambiguity by a conditional entropy.

\begin{definition}\label{def:alternating-exchange-budget}
For $j<j_*$, $|A|\Le S+2$ and a site $Z$ of law $p$ write $Z^+$ for its image at level $j+1$ with the same marks. With $A,j$ fixed set
\begin{equation*}
    c_j(A)=H(Z\mid Z^+)+M\tau\log M.
\end{equation*}
For a list of sites and a coarsened image use the following \emph{decoder}. Take the unique site of highest mass $p$ in the list with that image. On a tie for the highest mass or an empty choice, output $\bot$. The list is treated as a set.
\end{definition}

\begin{lemma}\label{lem:alternating-exchange-recover}
Fix $A,j$ as in Definition~\ref{def:alternating-exchange-budget}. Let $Z$ have law $p$, and let $\cL$ be a random set of at most $M$ sites containing $Z$, with arbitrary joint law with $Z$. Take a list $B$ of at most three independent $\mu$-points, of fixed length, independent of $(Z,\cL)$. Then
\begin{equation*}
    H(Z\mid\cL,B,\pi_B Z)\Le c_j(A).
\end{equation*}
The decoder of Definition~\ref{def:alternating-exchange-budget} from the same data has failure probability at most $c_j(A)$. There is a level $j<j_*$ with $\mathbb E_A c_j(A)\Le\xi$ for every length $s=0,\ldots,S+2$ of an independent $\mu$-list $A$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The ambiguity event.} For fixed $Z,\cL$, a site in the list outside the next-level class $Z^+$ has probability less than $\tau$ of having the same $\pi_B$-image. Otherwise its representatives would have been joined at level $j+1$ by the probability rule in Definition~\ref{def:alternating-partitions-hierarchy}. For the empty $B$ this probability is zero. The probability of ambiguity between different $Z^+$-classes is at most $M\tau$.
The event is known from the displayed data. Indeed one forms the set of candidates in $\cL$ projecting to $\pi_B Z$ and tests whether they meet more than one next-level class. Outside this event $Z^+$ is determined, and on it there are at most $M$ choices. Thus the remaining entropy of $Z^+$ is at most $M\tau\log M$. After $Z^+$ is supplied, the remaining entropy of $Z$ is at most $H(Z\mid Z^+)$ by Lemma~\ref{lem:alternating-exchange-calculus}.

Outside that event the decoder succeeds whenever the realized $Z$ has more than half the mass of its whole $Z^+$-class. The complementary probability is at most $H(Z\mid Z^+)$ since its conditional information $-\log\Pr(Z\mid Z^+)$ is at least one. Thus the error is at most $H(Z\mid Z^+)+M\tau\Le c_j(A)$, including possible ties.

\textup{(2)}\enspace \emph{Selecting a level.} At fixed $A$, take one point $z\sim\mu$ and denote its site at level $j$ by $Z_j$. Each $Z_{j+1}$ is a function of $Z_j$ by Lemma~\ref{lem:alternating-partitions-hierarchy}. The chain rule gives
\begin{equation*}
    \sum_{j<j_*}H(Z_j\mid Z_{j+1})
     =\sum_{j<j_*}\big(H(Z_j)-H(Z_{j+1})\big)
     =H(Z_0\mid Z_{j_*})\Le\log M,
\end{equation*}
since a final part contains at most $M$ initial parts. Sum the expectations over the $S+3$ list lengths. At some level every expected entropy is at most $(S+3)\log M/j_*\Le\xi/2$. Add $M\tau\log M=\xi/2$.
\end{proof}
\fi

\section{Comparing two transitions after projection}\label{sec:sites-coarse}
\ifoutline\else

The recovery estimate used a sum over levels for each length of the list $A$. We now hold the level fixed and vary this length. When we add a random mark $y$, each transition with second input $[y]$ stays in one of the new sites. A large uncertainty in the output is therefore possible only when this addition has increased the uncertainty of a point inside its site. We use this relation to find a length at which the uncertainty in a transition cannot increase much on adding one or two further marks.

\begin{definition}\label{def:alternating-exchange-coarse}
For $j<j_*$ and a list $A$ of length at most $S$, let $B$ consist of $\ell=1$ or $2$ independent fresh $\mu$-points. With $X,Y$ independent of $B$ and of each other, of law $p$, set
\begin{equation*}
    e_\ell(A)=
    \mathbb E_{B,X,Y}d\big((\pi_B)_*K(X,Y;\cdot),
               K_{A,B}(\pi_B X,\pi_B Y;\cdot)\big).
\end{equation*}
Here $K_{A,B}$ is the actual coarse site transition at $(A,B)$ on this level, and $(\pi_B)_*$ projects a distribution. Call a choice of $A,j$ \emph{good} if $|A|\Le S$ and
\begin{equation*}
    c_j(A)+e_1(A)+e_2(A)\Le\eta_0.
\end{equation*}
\end{definition}

\begin{lemma}\label{lem:alternating-exchange-coarse}
If the hierarchy is completed without a growth choice, there is a good choice of $A,j$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Entropy as marks are added.} Use the level of Lemma~\ref{lem:alternating-exchange-recover}. For a length $s\Le S+3$ let $A$ consist of independent $\mu$-points. Define
\begin{equation*}
    f_s=H(x\mid A,[x]_A),\qquad
    h_s=H(Z\mid A,X,Y),
\end{equation*}
where $x$ is another independent $\mu$-point and $X,Y$ are independent $p$-sites conditional on $A$, with $Z$ drawn from $K(X,Y;\cdot)$. The site laws and kernels here depend on $A$. We have $f_s\Le(s+1)\log D$ by the part sizes, and for $s\Le S+2$,
\begin{equation*}
    h_s\Le f_{s+1}-f_s.
\end{equation*}
Indeed, choose an actual representative $y$ of $Y$ independently of the transition given $A,X,Y$. Then $\pi_y Z=\pi_y X$ by Lemma~\ref{lem:alternating-partitions-transition}. Given $A,y$, the site $X$ has law $p$ and the transition to $Z$ is $M_y$ of \eqref{eq:sites-kernel}. By stationarity $Z$ also has law $p$ given $A,y$. Hence
\begin{equation*}
    h_s=H(Z\mid A,X,Y,y)
       \Le H(Z\mid A,y,\pi_y Z)=f_{s+1}-f_s.
\end{equation*}
To see the last equality explicitly, put $Z_0=[x]_A$ for a fresh point $x$, independent of $A,y$. The pair $(Z_0,\pi_y Z_0)$ has the same conditional law as $(Z,\pi_y Z)$ given $A,y$. Also
\begin{equation*}
    H(x\mid A,y,\pi_y Z_0)=H(Z_0\mid A,y,\pi_y Z_0)+H(x\mid A,y,Z_0)=H(Z\mid A,y,\pi_y Z)+f_s.
\end{equation*}
The left side is $f_{s+1}$, since the marginal list $(A,y)$ consists of $s+1$ independent $\mu$-points.

\textup{(2)}\enspace \emph{A plateau for two increments.} There is an $s\Le S$ with $h_{s+1},h_{s+2}\Le h_s+\xi$. Otherwise, starting at zero, take jumps of one or two that increase $h$ by more than $\xi$ until first exceeding $S$. This makes at least $(S+1)/2$ jumps, stopping by $S+2$. The sum of the terms $h_0,\ldots,h_{S+2}$ would be greater than $\xi(S+1)^2/8$.
This exceeds $(S+4)\log D$ by the choice of $S$, contradicting the telescoping bound by $f_{S+3}$.

\textup{(3)}\enspace \emph{Conditioning on coarse inputs.} For this $s$, use a fresh $B$ of length $\ell=1,2$. The conditional law of $\pi_B Z$ given $A,B,\pi_B X,\pi_B Y$ is exactly the coarse transition by Lemma~\ref{lem:alternating-partitions-transition}, of mean entropy $h_{s+\ell}$. Given instead $A,B,X,Y$ its conditional entropy is at least $h_s-\xi$.
Indeed before projection the entropy is $h_s$ and the lost entropy is at most $\xi$ by Lemma~\ref{lem:alternating-exchange-recover} averaged over $A$, using the support of the transition from $X,Y$ as a list. This list is independent of $B$ and of size at most $M$, and $Z$ has marginal $p$ conditional on $A$.

More explicitly, for the list $\cL$ of possible outputs we have
\begin{equation*}
    H(Z\mid A,B,X,Y,\pi_B Z)
      \Le H(Z\mid A,B,\cL,\pi_B Z)\Le \mathbb E_A c_j(A)\Le\xi.
\end{equation*}
Subtracting this from $h_s=H(Z\mid A,B,X,Y)$ gives the desired lower bound.

Write $P=(\pi_B)_*K(X,Y;\cdot)$ and $Q=K_{A,B}(\pi_B X,\pi_B Y;\cdot)$. Apply Lemma~\ref{lem:alternating-exchange-calculus} with fine information $(A,B,X,Y)$ and coarse information $(A,B,\pi_B X,\pi_B Y)$. This gives
\begin{equation*}
    \mathbb E D_{\mathrm{KL}}(P\Vert Q)= h_{s+\ell}-H(\pi_B Z\mid A,B,X,Y)\Le2\xi,
    \qquad (\mathbb E_A e_\ell(A))^2=(\mathbb E d(P,Q))^2\Le\mathbb E d(P,Q)^2\Le\xi.
\end{equation*}
Therefore some actual list satisfies $c_j(A)+e_1(A)+e_2(A)\Le\xi+2\sqrt{\xi}<\eta_0$.
\end{proof}
\fi

\section{Successive and independent draws}\label{sec:sites-exchange}
\ifoutline\else

Fix a good $A,j$ and recall the transition $M_y$ in \eqref{eq:sites-kernel}. For $y_1,y_2,y_3$ we can start from a site $X$ and make three successive moves. Or we can use each of the three transitions from $X$ separately. At level zero in the example on $\F_2^a$ the two computations would give, in additive notation,
\begin{equation*}
   X+Y_1+Y_2+Y_3,\qquad (X+Y_1,\ X+Y_2,\ X+Y_3),
\end{equation*}
where $Y_i=[y_i]$. Modulo the span of $Y_2,Y_3$, the first answer agrees with the first entry of the second answer, and there are two more such agreements.

We compare the three projections jointly. At each step we will couple a draw from the current state to a draw from the original state. We include all the points $y_i$ in the conditioning before the first step. This argument will give both an exchange of two successive inputs and the independence estimate needed in Chapter~\ref{ch:operation}.

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:alternating-exchange-chain}
For a good $A,j$, take $1\Le r\Le3$, independent $\mu$-points $y_1,\ldots,y_r$ and an independent site $X$ of law $p$. Let $\pi_{-i}$ be projection after adding all $y_k$ with $k\ne i$. On these inputs compare
\begin{equation*}
     W_0=X,\quad W_i\sim M_{y_i}(W_{i-1},\cdot),
     \qquad U_i\sim M_{y_i}(X,\cdot)
             \quad(1\Le i\Le r),
\end{equation*}
with fresh draws in the chain and conditionally independent draws $U_i$ in the second experiment. There is a coupling, using common inputs, such that
\begin{equation*}
  \Pr\bigl\{(\pi_{-i}W_r)_{i=1}^r\ne(\pi_{-i}U_i)_{i=1}^r\bigr\}
            \Le 2(r-1)\eta_0.
\end{equation*}
This bounds the distance of the two joint laws including $X,y_1,\ldots,y_r$. The probability in the bound averages over these inputs.
\end{lemma}

\begin{proof}
Sample the inputs first. Every move except the $i$-th is erased by $\pi_{-i}$, since that projection includes the mark for the move. Thus in the chain
\begin{equation*}
       \pi_{-i}W_{i-1}=\pi_{-i}X,\qquad
       \pi_{-i}W_r=\pi_{-i}W_i.
\end{equation*}
Set $U_1=W_1$. For $i>1$, condition on all the inputs and all earlier draws in both experiments. By Lemma~\ref{lem:alternating-exchange-calculus} we can draw $W_i,U_i$ with the two specified laws so that their $\pi_{-i}$-images disagree with probability exactly the distance between the two projected transition laws. Each marginal at this step is the one prescribed even given the joint past. In particular the $U_i$ are independent given the inputs.

Put $B=(y_k:k\ne i)$. Compare both projected transitions with
\begin{equation*}
          K_{A,B}(\pi_{-i}X,\pi_{-i}[y_i];\cdot).
\end{equation*}
This is the same transition for both, by the first projection equality. The mean cost of each comparison is $e_{r-1}(A)$. Indeed, given the points $y_1,\ldots,y_r$, the starting site $X$ has law $p$, and so does $W_{i-1}$ by stationarity of each earlier step. Thus, conditional on $B$, each of the pairs $(X,[y_i])$ and $(W_{i-1},[y_i])$ has law $p\otimes p$. The conditional distances just used depend only on $B$, the argument and $[y_i]$. Integrating over the whole history therefore gives the required mean distances.

The probability of disagreement at any one step after the first is at most $2e_{r-1}(A)\Le2\eta_0$. The union bound and the second projection equality give the result.
\end{proof}

With two points $y,z$ the independent experiment has the same projected answers in either order if we keep their names. We can then recover the unprojected answer to either ordered experiment by using the other projection to give a list.

\begin{lemma}\label{lem:alternating-exchange-exchange}
Fix a good $A,j$. Let $X$ be of law $p$ and $y,z$ independent $\mu$-points, all independent. Starting with $X$, draw by $K$ with second inputs $[y]$ and then $[z]$, or with $[z]$ and then $[y]$.
The two final laws, jointly with $X,y,z$, are within $6\eta_0$ in total variation.
\end{lemma}

\begin{proof}
Write $W,W'$ for the endpoints in the orders $y,z$ and $z,y$. Let $U,V$ be independent draws from $M_y(X,\cdot),M_z(X,\cdot)$ given $X,y,z$. Retain $X,y,z$ and compare the following two pairs of projections.
\begin{equation*}
                     (\pi_y W,\pi_z W),\qquad
                     (\pi_y W',\pi_z W').
\end{equation*}
By Lemma~\ref{lem:alternating-exchange-chain} each law is within $2\eta_0$ of the law of $(\pi_y V,\pi_z U)$, so they differ by at most $4\eta_0$.

In both orders the endpoint has law $p$ conditional on $y,z$ by stationarity. It and the list consisting of its whole fiber under $\pi_z$ are therefore jointly independent of $y$. The list has size at most $M$ and is determined by $z$ and the second projection. Apply Lemma~\ref{lem:alternating-exchange-recover} to it with the fresh mark $y$. The same decoder from the two projections and $y,z$ recovers the endpoint except with probability at most $\eta_0$ in either experiment. These two errors and the distance of the projections give $6\eta_0$, including the retained inputs.
\end{proof}
\fi

\section{Subtotals on a binary tree}\label{sec:alternating-patterns}
\ifoutline\else

A binary tree of transitions gives a random total for its leaf values. For three leaves $X_1,X_2,X_3$ we would like to assign values to all three pair subtotals in one experiment. Each tree in Figure~\ref{fig:subtotals} explicitly draws only one of them. We will predict the other two from the leaves and the total alone.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
   parent/.style={draw=Accent!80,rounded corners=2.5pt,fill=Accent!9,
                 minimum width=10mm,minimum height=6.3mm,inner sep=1pt},
   gate/.style={draw=Ink!75,rounded corners=2.5pt,minimum width=10mm,
                 minimum height=6.3mm,inner sep=1pt},
   branch/.style={draw=Ink!70,line width=.55pt}]
   \foreach \a/\b/\c/\off in {1/2/3/0,1/3/2/4.65,2/3/1/9.3}{
     \begin{scope}[xshift=\off cm]
       \node (a) at (0,0) {$X_{\a}$};
       \node (b) at (1.45,0) {$X_{\b}$};
       \node (c) at (2.9,0) {$X_{\c}$};
       \node[parent] (p) at (.725,1.03) {$Z_{\a\b}$};
       \node[gate] (w) at (1.81,2.15) {$W$};
       \draw[branch] (a)--(p)--(b) (p)--(w)--(c);
     \end{scope}}
\end{tikzpicture}

    \caption{Three orders of the leaves, with the intermediate gate shaded. The subscript $ij$ stands for the set $\{i,j\}$.}
    \label{fig:subtotals}
\end{figure}

We use the joint decoding argument of \citet[Appendix~D]{HJSub26}. For symmetry in the positions we mix over trees before each prediction. Trees with up to four leaves suffice.

\begin{definition}\label{def:alternating-patterns-tree}
Use $A,j$ with $|A|\Le S$, $j<j_*$ in the completed hierarchy, with their site measure $p$ and transition $K$. The probability estimates in this section and the beginning of Chapter~\ref{ch:operation} assume a good $A,j$. All formulas defining the experiments, decoders and partial operations are available without this extra assumption. For a set $\Lambda$ of one to four distinct positions assign independent site labels of law $p$.
Coincidences of their values are allowed. Use an ordered full binary tree with each position at one leaf, in any order. At each gate draw the output from $K$ on the two inputs in that order, with independent randomness per gate. Call the root value the \emph{total}.
The children of a gate may themselves be whole subtrees. Write $Z_J$ for the actual \emph{subtotal} on any nonempty subset $J\subseteq\Lambda$ occurring as the leaves of a subtree. The leaves and total together will be called the \emph{data} of that tree draw. The leaf values are indexed by $\Lambda$. We do not include the choice of tree in the data.
\end{definition}

\begin{lemma}\label{lem:alternating-patterns-trees}
For a good choice the total has law $p$, and the data laws for any two trees on the same positions differ by at most $\eta_1$. For two trees containing the same subset $J$ as a subtree, the laws of the data together with $Z_J$ differ by at most $2\eta_1$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Changing one gate arrangement.} Every subtree has total of law $p$ by Lemma~\ref{lem:alternating-partitions-transition} and independent leaf sets give independent subtrees. Interchanging the inputs of one gate costs at most $\epsilon_0$ on the joint law of its inputs and output.
For three independent inputs $X,Y,Z$, replacing $((X Y) Z)$ by $((X Z) Y)$ costs at most $6\eta_0$ by Lemma~\ref{lem:alternating-exchange-exchange}, after forgetting the extra representatives. Parentheses indicate transition draws.

These comparisons retain the actual input labels. Thus for subtrees as inputs one may append the conditional laws of their interior leaves given these labels, identical in both experiments. Independent outside subtrees and all computations above the change then use common probability rules. This preserves the bound by Lemma~\ref{lem:alternating-exchange-calculus}.

\textup{(2)}\enspace \emph{Reaching all trees.} The two moves give the following rotation.
\begin{equation*}
         ((X Y) Z)\longrightarrow ((Y X) Z)\longrightarrow
              ((Y Z) X)\longrightarrow (X (Y Z)).
\end{equation*}
Rotations can make a single chain, for instance by shortening each left subtree at the root and proceeding on the remaining right subtree. To swap adjacent leaves, rotate until they are siblings, interchange them and undo the rotations.
Hence these moves connect all ordered labeled trees. There are five ordered binary tree shapes on four leaves, two with a single leaf on the left, two with a single leaf on the right and one balanced. Thus there are at most $4!\cdot5=120$ such trees on a fixed set of at most four leaves. A path of at most $119$ single moves therefore suffices and the error is at most $119\cdot 6\eta_0<\eta_1$.

\textup{(3)}\enspace \emph{A specified subtotal.} Change the tree within $J$ first, retaining its leaves and total. Next use $Z_J$ as one input to the upper tree and change the upper tree. Its law is $p$ and the conditional data inside $J$ can be retained as in the first step. Each change costs at most $\eta_1$.
\end{proof}

For a given $J$ we will predict the subtotal on $J$ even on trees which did not draw it. In computing the prediction we use only trees which do draw it. When two trees give different probabilities to the specified data, the more likely one will have more weight after conditioning.

\begin{definition}\label{def:alternating-patterns-pattern}
For $J\subseteq\Lambda$ with $2\Le |J|<|\Lambda|$, choose uniformly among the ordered labeled trees having $J$ as a subtree, then run the tree experiment. For specified data $d$ of leaves and total, use the conditional distribution of its subtotal $Z_J$ given those data. Set $D_J(d)$ to the unique most probable value, or $\bot$ if the conditioning event is null or the maximum is tied.
In particular the mixture of trees is taken \emph{before} conditioning on the data. For the whole set and the singletons read the total and leaves themselves.

A \emph{pattern} on $\Lambda$ uses a uniformly chosen ordered labeled tree on $\Lambda$, draws its data, and assigns the deterministic labels
\begin{equation*}
           P_J=D_J(\text{data})
    \qquad (\varnothing\ne J\subseteq\Lambda).
\end{equation*}
The decoder for each subset uses the specified restricted family of trees regardless of how the data were drawn. These rules are invariant under relabeling the sites by a map of the input and under any permutation of the leaf positions.
\end{definition}

\begin{lemma}\label{lem:alternating-patterns-predict}
For a good choice, on any actual tree containing $J$ the probability that $D_J$ differs from $Z_J$ is at most $\eta_2$.
\end{lemma}

\begin{proof}
For singletons and the whole set the prediction is exact. Otherwise take a tree built first on $J$ and append the remaining leaves one at a time as second inputs. Give the outside leaves independent actual representatives conditional on their sites. Their list $B$ has at most three entries and consists unconditionally of independent $\mu$-points. Given the leaves in $J$, use the list of possible values of the subtotal on the chosen subtree.
This list has size at most $M$ by Lemma~\ref{lem:alternating-partitions-transition}. The subtotal has marginal $p$ and both it and its list are independent of $B$. Each later gate preserves the projection $\pi_B$ on its running total. The data with $B$ therefore give the projection of the subtotal.

Concretely, if the total is $W$, then $\pi_B W=\pi_B Z_J$. The decoder in Lemma~\ref{lem:alternating-exchange-recover} uses the candidate list, $B$ and $\pi_B W$, with error at most $\eta_0$. This is a randomized prediction from the data alone since the auxiliary representatives are sampled conditional only on their leaf sites, independently of the gate draws.
The prediction rule, using the same possible-value list construction, has mean error at most $\eta_0+2\eta_1$ under the mixture of trees containing $J$ by Lemma~\ref{lem:alternating-patterns-trees}. A most probable value minimizes error, since conditional success of any randomized guess is at most the largest conditional atom.
On a tie the minimum error is at least $1/2$, so returning $\bot$ at ties costs at most twice that minimum. On every actual tree containing $J$ transfer the bound back by the same lemma. The result is at most $2(\eta_0+2\eta_1)+2\eta_1<\eta_2$. 
\end{proof}
\fi

\section{Combining patterns}\label{sec:sites-graft}
\ifoutline\else

Take four positions, grouped into the two blocks $\{1,2\}$ and $\{3,4\}$. We can construct a pattern within each block, then combine the two totals. This gives labels for the singletons, the two blocks and their union. We compare these labels jointly with those of a pattern on all four positions.

\begin{definition}\label{def:alternating-patterns-graft}
For a partition of $\Lambda$ into nonempty blocks take independent patterns on its blocks. On the block totals form another pattern using these totals as its input leaves, with fresh tree choices and gate draws. Its inputs are independent with law $p$. The resulting data consist of the original leaves and the last total.
Labels are available within a single block from the lower patterns, and on unions of whole blocks from the upper pattern. The label of a whole block agrees under both rules. We call this the \emph{experiment on blocks}.
\end{definition}

\begin{lemma}\label{lem:alternating-patterns-graft}
For a good choice the experiment on blocks and a single pattern on all positions have joint laws within $\eta_3$ on their data and all the available labels at once. In particular, keeping a nonempty subset of the positions of a pattern and just the labels on those positions gives the ordinary pattern on those positions within $\eta_3$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One available label.} Fix $J$ inside one block. For this comparison replace the tree in that block by one containing $J$. Its data law changes by at most $\eta_1$ by Lemma~\ref{lem:alternating-patterns-trees}. The decoded label within the block uses only those data, and the operations above the block depend on it only through its total.
In this modified experiment the block label agrees with the actual subtotal with error at most $\eta_2$ by Lemma~\ref{lem:alternating-patterns-predict}. Every combined tree now contains $J$ as a subtree, so the global $D_J$ from the original leaves and the last total also agrees with that same subtotal with error at most $\eta_2$.
Consequently the available label in the original experiment on blocks differs from that global decoder with probability at most $\eta_1+2\eta_2$.

For a union of blocks make the change to the upper tree instead. The block totals are independent $p$-inputs and the conditional laws of the block interiors given their totals can be appended without increasing the distance. The same two decoder estimates apply to the upper and the combined tree. This gives the same bound.

\textup{(2)}\enspace \emph{Common data.} The modified tree in the preceding argument can depend on $J$. The comparison it proves is an error bound for the same original experiment on blocks in every case. There are at most $15$ nonempty subsets. Replace all the available labels in that experiment by their global deterministic decoders on the \emph{same} data. The joint error is at most $15(\eta_1+2\eta_2)$ by the union bound. The original leaves and last total have the data law of a mixture of ordered labeled trees. It differs from the data law of a single pattern by at most $\eta_1$.
Appending all deterministic decoders cannot increase the distance. The sum is less than $\eta_3$.

For the marginal assertion take the retained set as one of the blocks and forget all labels except those within that block. Their block experiment is an ordinary pattern there.
\end{proof}

The bound here is joint for labels that can be computed within a block or on a union of whole blocks. In our example it says nothing directly about the label of $\{1,3\}$. In the next chapter we will need to compare several labels with one position in common. For these overlapping sets we will return to the projections of Lemma~\ref{lem:alternating-exchange-chain}.
\fi
\space%
\fi

\ifnum\LastChapter>10
\chapter{Completing a partial abelian operation}\label{ch:operation}
\ifoutline\else
Suppose we choose two sites $X,Y$ independently. The transition $K(X,Y;\cdot)$ of Chapter~\ref{ch:sites} tells us how to draw a third site $Z$. When we vary the order and parentheses we have seen that short expressions have nearly the same distributions of the inputs and total. This still allows many choices for $Z$ at the same $X,Y$.

The weighted site argument of \citet[Appendix~D]{HJSub26} adds one position $R$ shared by the expressions. Alongside $X$ keep the predicted subtotal $U$ of $R,X$. Do the same for $Y$. We will show that the two resulting pairs usually determine the corresponding pair for the product. Our rule will be a partial function, with no choice at all on a tie. This lets us move directly from a probability measure to partial permutations.

The partial function will satisfy associativity and commutativity on most inputs. We want an exact abelian group for use in a comparison. We will keep many of the pairs, complete a table of permutations on a slightly larger set and use short products of these permutations to construct the group. An isomorphism respecting the original data and our marks will induce an isomorphism of the resulting groups.

At the end of the chapter we state the full weighted site reduction and give an explicit algorithm to generate all isomorphisms of the abelian tables before testing their site labels.
\fi

\section{A shared position}\label{sec:alternating-decoration}
\ifoutline\else

Continue with the site probabilities $p$ and the patterns of Definition~\ref{def:alternating-patterns-pattern}. With one position held in common, the new pairs share a source of randomness even after we condition on the label there. They use predictions from the \emph{same} tree data. We begin by showing that these predictions can be replaced, with small error, by independent draws conditional on that label.

\begin{definition}\label{def:alternating-decoration-labels}
Use a good choice of $A,j$ as in Definition~\ref{def:alternating-exchange-coarse} for the estimates through Proposition~\ref{prop:alternating-decoration-orient}. In a pattern take one position with site label $R$ and up to three other positions, with labels $X_i$. In subset subscripts we use the names of positions even if their realized values coincide. Put
\begin{equation*}
    H_J=(P_J,P_{\{R\}\cup J}),\qquad
    p_R(X,U)=p(X)K(R,X;U),\qquad S_R=\supp p_R,
\end{equation*}
for nonempty sets $J$ of other positions. Thus $H_J$ records the predicted subtotal of $J$ and the one obtained when $R$ is also included. A pair label is \emph{valid} if it belongs to $S_R$. Write $H_i$ for the pair at position $i$, which we call the \emph{decorated input}. It is $(X_i,P_{\{R,i\}})$. All estimates with $R$ random use $R\sim p$. In particular a bound on joint laws including $R$ gives a mean conditional bound, and does not by itself give a bound for every fixed $R$.
\end{definition}

\begin{lemma}\label{lem:alternating-decoration-independent}
For $1\Le d\Le3$ the joint law of $R,H_1,\ldots,H_d$ is within $\eta_4$ of the law of $R$ and $d$ independent draws from $p_R$ conditional on $R$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Compare a chain of projections.} Draw $x_1,\ldots,x_d$ independently from $\mu$ and take $X_i=[x_i]$. Start at $W_0=R$ independent of these points. Let $W_i$ be obtained by the transition $K(W_{i-1},X_i;\cdot)$. For each $i$ let $\pi_{-i}$ denote the projection after adjoining all $x_k$ with $k\ne i$. The empty list gives the identity. Apply Lemma~\ref{lem:alternating-exchange-chain} with $R$ as the starting site. Retaining $R,x_1,\ldots,x_d$, we obtain the comparison
\begin{equation*}
       (\pi_{-i}W_d)_{i=1}^d
         \quad\text{with}\quad
       (\pi_{-i}U_i)_{i=1}^d,
           \qquad U_i\sim K(R,X_i;\cdot),
\end{equation*}
with error at most $2(d-1)\eta_0$. On the right the $U_i$ are independent given the retained inputs. Every step except possibly step $i$ preserves $\pi_{-i}$. The coupling compares the projected draw at that step with the one from $R$, in the mean over the inputs.

\textup{(2)}\enspace \emph{Decode the projected tuple in a pattern.} For the actual pattern add fresh representatives $x_i$ independently given the leaf sites, and write $W$ for its total. The law of the leaves and total differs by at most $\eta_1$ from the chain law by Lemma~\ref{lem:alternating-patterns-trees}, also with these representatives. For each $i$, take the list of possible outputs of $K(R,X_i;\cdot)$.
Use the decoder of Definition~\ref{def:alternating-exchange-budget} from this list, the representatives other than $x_i$ and the projection $\pi_{-i}W$.

Consider a tree which first combines $(R,X_i)$ in that order and then appends the remaining leaves successively. Its first subtotal has law $p$. That subtotal and its list are independent of the other representatives. Its projection is exactly $\pi_{-i}W$ in this tree. The decoder therefore succeeds with error at most $\eta_0$ by Lemma~\ref{lem:alternating-exchange-recover}.
On this same tree $P_{\{R,i\}}$ agrees with the actual subtotal except with probability at most $\eta_2$ by Lemma~\ref{lem:alternating-patterns-predict}. The event that these two decoders disagree depends only on the data and appended representatives, so the bound transfers to the actual pattern at additional cost $\eta_1$.

\textup{(3)}\enspace \emph{All the inputs together.} In the independent experiment of the first step the same projection decoders return $U_i$ from $\pi_{-i}U_i$ with error at most $\eta_0$ each, by the same list argument. The data for applying all decoders simultaneously consist of $R$, the representatives and their tuple of projections. Replace the pattern projections by the chain projections, then use the first step.
The total error from these replacements and from all the decoders is at most
\begin{equation*}
    \eta_1+2(d-1)\eta_0+d(2\eta_0+\eta_2+\eta_1)<\eta_4.
\end{equation*}
On the independent side, averaging each draw over its own representative $x_i$ gives independent pairs $(X_i,U_i)$ of law $p_R$ conditional on $R$.
\end{proof}
\fi

\section{Predicting the product of two pairs}\label{sec:operation-product}
\ifoutline\else

Return to a single pattern with positions $R,X,Y$. We will know $R$ and the two decorated inputs. If we knew also the total $W$, then the leaves and total would give the whole pattern, including the label of $XY$. To predict $W$ we will use two different projections. The one which erases the effect of $Y$ can be read from the decoration of $X$, and conversely.

\begin{definition}\label{def:alternating-decoration-product}
In subscripts use concatenation for union of position names. In the three-position pattern with labels $R,X,Y$ write
\begin{equation*}
    U=P_{RX},\quad V'=P_{RY},\quad O=P_{XY},\quad W=P_{RXY},\quad H_X=(X,U),\quad H_Y=(Y,V'),\quad H_{XY}=(O,W).
\end{equation*}
Given $R,H_X=a,H_Y=b$ with $a,b\in S_R$, let $F_R(a,b)$ be the unique most probable \emph{valid} value of $H_{XY}$. If the conditioning event is null, there is no valid value of positive probability, or the maximum among valid values is tied, the product is undefined. Use $\bot$ in this case and whenever an operand is invalid.
The operation is commutative, including its domain of definition, by symmetry of the pattern in $X,Y$.
\end{definition}

\begin{lemma}\label{lem:alternating-decoration-product}
Except with probability at most $\eta_5$ in the three-position pattern, $H_X,H_Y,H_{XY}$ are valid and $F_R(H_X,H_Y)=H_{XY}$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Predicting $W$.} Attach fresh representatives $x,y$ independently given $X,Y$. In the tree beginning with $(R,X)$ and appending $Y$, the projection $\pi_y$ is unchanged at the last step. The decoder for $U$ agrees with the actual first subtotal except with probability at most $\eta_2$ by Lemma~\ref{lem:alternating-patterns-predict}.
Since $U$ is computed from the data, the event $U\ne\bot,\ \pi_y U=\pi_y W$ transfers to the pattern with loss at most $\eta_1$ by Lemma~\ref{lem:alternating-patterns-trees}. The analogous assertion holds for $\pi_x V'$.

In that same tree $W$ has law $p$ conditional on $x,y$, since it starts with an independent $R$ of law $p$ and uses the two stationary transitions. Thus $W$ and its $\pi_x$-fiber list are independent of $y$.
The decoder from $\pi_x W,\pi_y W$ given $x,y$ has error at most $\eta_0$ by Lemma~\ref{lem:alternating-exchange-recover}, and at most $\eta_0+\eta_1$ in the pattern, by retaining the representatives when comparing tree data. Substituting $\pi_x V',\pi_y U$, with failure if either argument is $\bot$, gives a predictor for $W$ given $R,H_X,H_Y$ with failure at most $2\eta_2+3\eta_1+\eta_0$. The representatives can be sampled from those inputs alone, since they were appended independently given the two sites.
From a correct $W$ the full pattern data $(R,X,Y,W)$ are available. Apply the deterministic decoder for $XY$ to get $O$. This predicts both coordinates of $H_{XY}$.

\textup{(2)}\enspace \emph{Validity and ties.} The two decorated inputs are both valid except with probability at most $\eta_4$ by Lemma~\ref{lem:alternating-decoration-independent}. For the output use the tree making $(X,Y)$ first and then applying $K(R,\cdot\,;\cdot)$. Its first subtotal has law $p$ independent of $R$, and its pair of subtotal and total has law $p_R$ conditional on $R$.
By the decoder and data comparisons, the pattern output is invalid with probability at most $\eta_2+\eta_1$.

Thus a randomized guess from the two inputs and $R$ succeeds with a valid output and valid inputs outside error at most $\eta_4+3\eta_2+4\eta_1+\eta_0$. Conditional on the inputs the best success probability is the highest probability among valid outputs, or zero for invalid inputs. Requiring a unique maximum costs at most a factor two in the error since at a tie each largest probability is at most $1/2$.
We have $2(\eta_4+3\eta_2+4\eta_1+\eta_0)<\eta_5$.
\end{proof}

The operation we recover should behave like addition. For two independent uniform elements of a finite abelian group each input is independent of the sum. We need a similar assertion for the input $H_X$ and the output $H_{XY}$, and hence by symmetry for the other input.

Interchange the leaf $Y$ and the total $W$ in the data. The pair $(O,W)$ then corresponds to the decoration of the new leaf $W$, with its two entries in reverse order. We will verify this by using two different trees, arranging both trees so that only exact reversals of the first and last entries of a gate are needed. The two trees first give two separate marginal comparisons. It is important that the labels in the pattern are deterministic functions of the data. This permits us to pass from the two comparisons to a single one.

\begin{lemma}\label{lem:alternating-decoration-reverse}
Each of $(R,H_X,H_{XY})$ and $(R,H_Y,H_{XY})$ has law within $\eta_5$ of $R$ with two independent $p_R$-draws.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Reversing while keeping $U$.} Compare the original pattern with one having leaves $R,X,W$ and total $Y$, and labels $U'=P_{RX}$ and $O'=P_{RW}$. In both experiments use the same order of displayed data $(R,X,Y,W)$. We first compare the distributions of these data and just the label $U$ or $U'$. For this use the actual tree with first gate $K(R,X;U)$ and last gate $K(Y,U;W)$. Its joint mass is
\begin{equation*}
    p(R)p(X)K(R,X;U)\,p(Y)K(Y,U;W).
\end{equation*}
By exact interchange of the first and last entries in Lemma~\ref{lem:alternating-partitions-transition}, $p(Y)K(Y,U;W)=p(W)K(W,U;Y)$. This is exactly the reversed tree with the same value at its $RX$ gate.
Each pattern with this single decoded label differs from its corresponding tree by at most $\eta_1+\eta_2$, by Lemma~\ref{lem:alternating-patterns-trees} and Lemma~\ref{lem:alternating-patterns-predict}.

\textup{(2)}\enspace \emph{Reversing while keeping $O$.} With the order of inputs again chosen to use exact interchange, the mass on the old tree is
\begin{equation*}
    \begin{aligned}
        p(R)p(X)p(Y)K(Y,X;O)K(O,R;W)&=p(R)p(X)p(O)K(O,X;Y)K(O,R;W)\\
        &=p(R)p(X)p(W)K(W,R;O)K(O,X;Y).
    \end{aligned}
\end{equation*}
The last tree has $O$ at the $RW$ gate. The same marginal bound $2(\eta_1+\eta_2)$ holds for the data and label.

\textup{(3)}\enspace \emph{The two labels together.} In the new pattern write the two labels as $U'=f(d),O'=g(d)$ for $d=(R,X,Y,W)$ in the displayed order. The events $U'\ne f(d)$ and $O'\ne g(d)$ have probability zero. The two bounds on the laws with each single label therefore imply in the old experiment
\begin{equation*}
    \Pr\{U\ne f(d)\text{ or }O\ne g(d)\}
                        \Le 4(\eta_1+\eta_2).
\end{equation*}
Replace them simultaneously by the new functions and compare the data, at cost at most another $2(\eta_1+\eta_2)$. This proves the joint comparison on $R,X,Y,W,U,O$.

In the reversed experiment $(X,U')$ and $(W,O')$ are independent $p_R$-draws up to joint error $\eta_4$ with $R$, by Lemma~\ref{lem:alternating-decoration-independent}. Switching $(W,O')$ to $(O',W)$ in the independent law costs at most $\epsilon_0$ in the mean. Indeed $p(R)p_R(W,O')=p(R)p(W)K(R,W;O')$, and the swap exchanges the second and third positions in the permutation estimate of Lemma~\ref{lem:alternating-partitions-transition}.
Given $R$, one can append the first pair by the same independent draw in this comparison. The sum $6(\eta_1+\eta_2)+\eta_4+\epsilon_0$ is less than $\eta_5$. Exchangeability of the original $X,Y$ gives the other assertion.
\end{proof}
\fi

\section{Choosing the shared site}\label{sec:operation-errors}
\ifoutline\else

For a fixed value of $R$ we now have a partial operation on $S_R$. We will evaluate it under independent inputs with law $p_R$. In the mean over $R$ we obtained estimates for the input and output laws. To estimate associativity we use a pattern with four leaves, one of them the shared position.

\begin{definition}\label{def:alternating-decoration-errors}
For a commutative partial operation $F$ on a finite set of positive law $\nu$, use independent $a,b,c\sim\nu$ and put $z=F(a,b)$, allowing $\bot$. We use the following four errors, extending $\nu$ to give $\bot$ zero mass and declaring products involving $\bot$ undefined.
\begin{itemize}[leftmargin=1.8em]
\item The probability $z=\bot$.
\item The two distances of $(a,z)$ and $(b,z)$ from $\nu\otimes\nu$.
\item The probability that $F(F(a,b),c)$ and $F(a,F(b,c))$ are not both defined and equal.
\end{itemize}
\end{definition}

\begin{proposition}\label{prop:alternating-decoration-orient}
For some $R$, the sum of the errors of $F_R$ on $S_R$ with law $p_R$ is at most $\eta_6$. One can mark this site by a single actual point of it. All operations after choosing the site use only rational probabilities on bounded trees and are transported by any map respecting the marks.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Pairs.} In the mean over $R$ the first error is at most $\eta_4+\eta_5$ by Lemma~\ref{lem:alternating-decoration-independent} and Lemma~\ref{lem:alternating-decoration-product}. Each pair distance is at most $\eta_4+2\eta_5$ by the same replacement and Lemma~\ref{lem:alternating-decoration-reverse}.

\textup{(2)}\enspace \emph{Three inputs.} Take a pattern on $R$ and three other positions. For any two disjoint nonempty subsets $J,J'$ of the three positions, the law of $(R,H_J,H_{J'},H_{J\cup J'})$ differs from the corresponding three-position law by at most $2\eta_3$. Indeed discard any unused position by the marginal part of Lemma~\ref{lem:alternating-patterns-graft}, then apply the block comparison to $\{R\},J,J'$. Each required label is indexed by a union of these blocks. In the experiment on blocks, the totals on $\{R\},J,J'$ are independent with law $p$. Hence the upper pattern has exactly the required three-position law. Thus the indicated product equation, with validity, holds except on error $\eta_5+2\eta_3$.

Apply this assertion with $(J,J')$ equal to $(1,2),(12,3),(2,3),(1,23)$, using concatenation for union of position names. On their common success event,
\begin{equation*}
    F_R(F_R(H_1,H_2),H_3)=F_R(H_{12},H_3)=H_{123},\qquad F_R(H_1,F_R(H_2,H_3))=F_R(H_1,H_{23})=H_{123}.
\end{equation*}
The two final labels are the same because all four equations hold on this one pattern, with a single value of $H_{123}$. Hence the fourth error on independent decorated inputs, in the mean over $R$, is at most $\eta_4+4(\eta_5+2\eta_3)$ by the union bound and Lemma~\ref{lem:alternating-decoration-independent}.

\textup{(3)}\enspace \emph{Choice and computation.} The sum of the mean bounds is less than $\eta_6$. Thus some $R$ has the required error bound. The site is nonempty, so an actual point specifies it. Every distribution used in the definitions comes from at most four leaf positions and at most three transition draws at a time. One can enumerate all assignments, average over the bounded tree families, and compare conditional probabilities by integer operations on rationals.
The products and errors can then be read from the finite tables. These rules use no order on site names.
\end{proof}
\fi

\section{Concentration of the weights}\label{sec:alternating-completion}
\ifoutline\else

We now work with a partial operation on an arbitrary finite set. The goal of the completion argument of \citet[Appendix~D]{HJSub26} is to construct an abelian group, keeping a large fraction of the input letters and respecting all isomorphisms of the data. For a genuine group, write $R_a b=ab$ for the permutation given by the row at $a$. We have
\begin{equation*}
               R_aR_b=R_{ab},\qquad
               w=R_{wb}R_b^{-1},
\end{equation*}
for every product $w$ of translations and their inverses and every $b$. The second identity expresses any such product by just two rows. We shall use approximate versions of both identities.

There are two different measures involved. Our estimates concern independent letters under the given probability. The permutations we will use preserve the uniform measure on a subset of the letters. We first show that most of the given probability is carried by points with nearly equal weights.

\begin{definition}\label{def:alternating-completion-near}
Let $F$ be a commutative partial operation on a finite set $S$ with strictly positive rational probability $\nu$. For the completion suppose the sum of the four errors of Definition~\ref{def:alternating-decoration-errors} is at most $e=\eta_6=2^{-360}$. Write $\nu_a=\nu(a)$ and $\nu_\bot=0$. A map of these data means a bijection preserving the weights and the partial operation, including its domain of definition in both directions.
\end{definition}

Suppose a product of two independent letters has the same law as each input, independently of that input. If $F(a,b)=c$, the event of seeing $a,c$ together has mass at least $\nu_a\nu_b$. Independence would give this event mass $\nu_a\nu_c$. Thus $\nu_c\Ge\nu_b$, and likewise $\nu_c\Ge\nu_a$. Since all three weights have the same distribution, this is possible only when the weights are constant.

Here is a quantitative form of this observation. We truncate the weights at twice a median. A drop of the truncated weight from an input to the output is paid for by the excess mass on the pair consisting of the \emph{other} input and the output. This gives a direct bound for both tails.

\begin{lemma}\label{lem:alternating-completion-core}
Let $F$ be any deterministic partial operation on a finite probability space $(S,\nu)$ with positive weights. For independent $a,b$ of law $\nu$ put $c=F(a,b)$ with $c=\bot$ when the product is undefined. Let $\epsilon$ be the sum of the two distances of the laws of $(a,c)$ and $(b,c)$ from $\nu\otimes\nu$. Let $m$ be the least weight with cumulative mass at least $1/2$ from below. For $0<\rho\Le1$ we have
\begin{equation*}
           \nu\{a:|\nu_a-m|>\rho m\}\Le 12\epsilon/\rho.
\end{equation*}
In particular under Definition~\ref{def:alternating-completion-near} the following set has mass greater than $1-2^{-90}$.
\begin{equation*}
             S_0=\{a:0.99m\Le\nu_a\Le1.01m\}.
\end{equation*}
\end{lemma}

\begin{proof}
Write $h(a)=\min\{\nu_a/(2m),1\}$, including $h(\bot)=0$. For $\nu_b>\nu_c$ we have
\begin{equation*}
              \nu_b\bigl(h(b)-h(c)\bigr)\Le \nu_b-\nu_c.
\end{equation*}
Indeed $h(c)\Ge (\nu_c/\nu_b)h(b)$ and $h(b)\Le1$. For fixed $a,c$ let $B_{ac}$ be the set of $b$ with $F(a,b)=c$, including the undefined case at $c=\bot$. Writing $u_+=\max\{u,0\}$, we obtain
\begin{equation*}
    \sum_{b\in B_{ac}}\nu_a\nu_b\bigl(h(b)-h(c)\bigr)_+
        \Le \biggl(\sum_{b\in B_{ac}}\nu_a\nu_b-\nu_a\nu_c\biggr)_+.
\end{equation*}
If there is any positive term, the preceding inequality subtracts $\nu_a\nu_c$ at least once. The right hand side is the positive excess of the joint law of $(a,c)$ over the product law at this pair. Summing and then using the analogous argument with $a,b$ interchanged gives
\begin{equation*}
     \mathbb E\bigl[(h(b)-h(c))_+ + (h(a)-h(c))_+\bigr]\Le\epsilon.
\end{equation*}
The law of $c$ has distance at most $\epsilon/2$ from $\nu$, by projecting the closer of the two pair laws. Since $h$ takes values in $[0,1]$, its expectation changes by at most this distance. Consequently
\begin{equation*}
    \tfrac12\mathbb E |h(a)-h(b)|=\mathbb E\max\{h(a),h(b)\}-\mathbb E h(a)
    \Le\mathbb E h(c)+\epsilon-\mathbb E h(a)\Le 3\epsilon/2.
\end{equation*}
For a fixed $a$ outside the stated interval, the independent weight $\nu_b$ is on the opposite side of $m$, including equality, with probability at least $1/2$. Then $|h(a)-h(b)|\Ge\rho/2$ since $0<\rho\Le1$. Thus the left side is at least $\rho/8$ times the exceptional mass, proving the bound. With $\rho=0.01$ and $\epsilon\Le e$ we have $1200e<2^{-90}$.
\end{proof}
\fi

\section{Completing the rows to permutations}\label{sec:operation-permutations}
\ifoutline\else

In each row of a group table every output occurs exactly once, and the same holds for columns. We will enforce injectivity in both directions by a simultaneous deletion. It is important to do this before completing any of the rows to permutations.

\begin{definition}\label{def:alternating-completion-permutations}
Use $S_0$ of Lemma~\ref{lem:alternating-completion-core}. Keep the triples $(a,b,c)$ with $F(a,b)=c\ne\bot$ with all entries in $S_0$. Among these triples mark a pair $(a,c)$ whenever it occurs with at least two $b$'s, and likewise $(b,c)$ with at least two $a$'s. Remove all triples involving either kind of mark, simultaneously. We call the triples left at this stage \emph{retained}.

For fixed $a\in S_0$ the retained arrows $b\to c$ form a partial injection on $S_0$. Complete it to a permutation $R_a$ by closing each directed path from its last vertex to its first, preserving cycles and fixing isolated vertices. Use $d$ for normalized Hamming distance of permutations on $S_0$, the fraction of disagreements. In particular $d$ is a metric invariant under multiplication on either side.
Write $\sigma$ for the uniform law on $S_0$.
\end{definition}

To illustrate the path rule alone, consider the partial injection on $\{1,\dots,6\}$ with arrows
\begin{equation*}
                 1\longmapsto 3\longmapsto 4,\qquad
                 2\longmapsto 5\longmapsto 2.
\end{equation*}
We get $(1\,3\,4)(2\,5)$, fixing $6$. Both missing images were chosen using only the retained partial injection. The commutativity of $F$ implies that $R_a b=R_b a$ at every retained entry. We do not require this equality at the added entries.

\begin{lemma}\label{lem:alternating-completion-keep}
Put $\zeta=10^{-5}$. Keep as $G$ the letters $a\in S_0$ for which each of the following four quantities is at most $\zeta$, with $b$ uniform on $S_0$.
\begin{itemize}[leftmargin=1.8em]
\item The probability that the pair $(a,b)$ has no retained triple.
\item The probability $R_a b\ne R_b a$.
\item $\mathbb E_b d(R_a R_b,R_{R_a b})$.
\item $\mathbb E_b d(R_a R_b,R_b R_a)$.
\end{itemize}
Then $\sigma(G)\Ge1-\zeta$ and $\nu(G)>3/4$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Deleted mass.} For $a,b$ independent of law $\nu$, the missing mass after imposing the three core memberships is at most $3\cdot2^{-90}+e$ by Lemma~\ref{lem:alternating-completion-core} and the output law. At a marked $(a,c)$ the original joint mass is at least $1.98m\nu_a$, while the comparison product mass is at most $1.01m\nu_a$. The excess therefore pays more than one third of the actual mass.
The distance bound gives loss at most $3e$ on these marks and at most $3e$ on the others. Thus the missing probability after all deletions is at most $3\cdot 2^{-90}+7e<2^{-88}$.

\textup{(2)}\enspace \emph{Changing to uniform inputs.} For three independent $\nu$-inputs the original two bracketings agree with all their four gates retained, except with probability at most
\begin{equation*}
    e+2\cdot2^{-88}+2(2^{-88}+e)<2^{-85}.
\end{equation*}
Indeed the two first gates have independent input pairs of the required law in their separate marginal calculations. At each last gate the unused leaf is independent of the other input, which has law within $e$ of $\nu$. This also handles undefined products.

For $a\in S_0$ the ratio $\sigma(a)/\nu_a$ is at most $1.01/(0.99\nu(S_0))<2$. Thus under uniform pairs the probability of a missing entry is at most $2^{-86}$. In particular the mean of the second quantity is bounded by the same number, by commutativity at retained entries. Under uniform triples the probability of failure of the two retained bracketings to agree is at most $2^{-82}$. Whenever they agree with all gates retained,
\begin{equation*}
    R_a R_b c=R_{R_a b}c.
\end{equation*}
This uses $R_a b=F(a,b)$ and $R_b c=F(b,c)$ at the two first gates. Averaging proves the bound $2^{-82}$ for the mean of the third quantity. The fourth has mean at most $2\cdot 2^{-82}+2^{-86}$ by the triangle inequality through $R_{R_a b}$ and $R_{R_b a}$.

\textup{(3)}\enspace \emph{The kept set.} The sum of the four means is less than $2^{-78}$. Hence at most $2^{-78}/\zeta<\zeta$ of the letters fail a threshold. The lost $\nu$-mass within $S_0$ is at most $(1.01/0.99)\zeta$ by comparability of the weights. This gives the claim.
\end{proof}
\fi

\section{A group on classes of short words}\label{sec:operation-table}
\ifoutline\else

The rows are now permutations, but their products can generate a very large group. We need only the words of length at most two as representatives of group elements. To define the product we will approximate a word of length at most four by a word of length two. An equality of classes will follow from agreement of representatives on half the points. The main observation is that such agreement already gives agreement on almost all points.

\begin{proposition}\label{thm:alternating-completion-table}
One can construct the full table of a finite abelian group $E$ of order at most $2|S|$ and an injection of the kept letters $G$ into $E$. Every map of the partial operation and weights induces a group isomorphism carrying those injections. The construction takes time polynomial in the explicit data.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Witnesses.} Use words in the permutations $R_a$, $a\in G$, and their inverses. For any word $w$ of length at most four,
\begin{equation*}
    \mathbb E_{b\sim\sigma}d(wR_b,R_{wb})\Le |w|\zeta.
\end{equation*}
For $R_a$ this is the third condition of Lemma~\ref{lem:alternating-completion-keep}. For $R_a^{-1}$ substitute $b=R_a u$ and use left invariance of the distance. For a product $w=uv$ use
\begin{equation*}
       d(uvR_b,R_{uvb})\Le d(vR_b,R_{vb})+d(uR_{vb},R_{u(vb)}).
\end{equation*}
The letter $vb$ is again uniform, which proves the bound by induction.

Call $(b,wb)$ a \emph{witness} for $w$ if both letters are in $G$ and
\begin{equation*}
                         d(w,R_{wb}R_b^{-1})\Le0.005.
\end{equation*}
By right invariance this distance is $d(wR_b,R_{wb})$. Also $w$ is a permutation, so $b$ or $wb$ is outside $G$ with probability at most $2\zeta$. The fraction of witnesses is at least $1-2\zeta-4\zeta/0.005>0.98$.

\textup{(2)}\enspace \emph{The classes.} Form the set of words of length at most two, including the empty word. Declare two such words equivalent if their distance is at most $1/2$. Indeed, if $u,v$ have this distance bound, at least half of all $b$ have $ub=vb$. Some such $b$ gives a witness for both words. They are then both within $0.005$ of $R_{ub}R_b^{-1}$, so
\begin{equation*}
                         d(u,v)\Le 0.01.
\end{equation*}
Transitivity follows from this stronger bound and the triangle inequality. We write $E$ for the set of classes.

No two different classes can use the same witness pair, since the pair supplies the same two-letter word. Counting the pairs for one representative in each class gives
\begin{equation*}
                     0.98|S_0||E|\Le |S_0|^2.
\end{equation*}
For $a,a'\in G$ distinct, $R_a$ and $R_{a'}$ differ at every $b$ for which both entries were retained, by the deletion of collisions at $(b,c)$. The fraction of these $b$ is at least $1-2\zeta>1/2$. Thus $a\mapsto[R_a]$ is an injection into $E$.

\textup{(3)}\enspace \emph{The group law.} To multiply $[u],[v]$, take a witness for the word $uv$ of length at most four. Use as product the class of the resulting two-letter word, at distance at most $0.005$ from $uv$. Changing the representatives changes $uv$ by distance at most $0.02$ by invariance on both sides. Hence any two choices of product representatives are within $0.005+0.02+0.005<1/2$, giving the same class.

For three representatives $u,v,w$ consider their actual composite permutation $uvw$. If $t$ is the two-letter word supplied for $uv$, then $d(tw,uvw)\Le0.005$. Applying the rule once more produces a word at distance at most $0.01$ from $uvw$. The other bracketing gives the same bound and therefore the same class. This proves associativity. We used no witness for $uvw$. The empty word gives the identity and reversal with signs changed gives inverses, since in each case the unreduced product already acts as the desired representative.

\textup{(4)}\enspace \emph{Commutativity and computation.} Fix $a\in G$. By the fourth condition of Lemma~\ref{lem:alternating-completion-keep} at least a fraction $1-3\zeta$ of the $b\in S_0$ belong to $G$ and satisfy
\begin{equation*}
                      d(R_aR_b,R_bR_a)\Le1/2.
\end{equation*}
Each such $[R_b]$ commutes with $[R_a]$, since the two products of length two belong to the same class and the multiplication rule preserves that class. By injectivity and the count of witness pairs we have
\begin{equation*}
         |C_E([R_a])|\Ge(1-3\zeta)|S_0|
                    \Ge0.98(1-3\zeta)|E|>|E|/2.
\end{equation*}
A subgroup of index less than two is the full group. Thus $[R_a]$ is central. The classes of these rows generate $E$ by the multiplication rule on words of length at most two, so $E$ is abelian.

Every map of the original data respects the median, the simultaneous deletions and the path completion. It conjugates the rows to the corresponding rows, so it preserves all four tests, the distances of words and the witness condition. The induced bijection of classes is a group isomorphism respecting the injection. All the sets of words, scans for witnesses and tests of rational weights have polynomial cost in the explicit data.
\end{proof}
\fi

\section{The weighted site theorem}\label{sec:alternating-sites}
\ifoutline\else

We will label elements of the group table by sites. There are two reasons why information can be lost at this step. A site might have no kept pair, and several kept pairs can have the same first component. We keep all the group elements, even if the map we are ultimately interested in concerns just the sites.

\begin{definition}\label{def:alternating-sites-output}
A \emph{table choice} on $I$ is a partition into sites and a finite abelian group table $E$. There is a set of \emph{occupied elements} of $E$ with a surjection onto a collection of \emph{visible sites}. These sites have total $\mu$-mass greater than $3/4$. A \emph{transport} of such tables and sites must be a group isomorphism on $E$ sending occupied elements to occupied elements and carrying the surjection to the target one.
The unoccupied elements and possible kernel on site names remain part of this description. For example, if two distinct occupied elements carry the same site name, a table automorphism interchanging them may fix that name. We keep the two elements distinct.
\end{definition}

Recall from Definition~\ref{def:alternating-partitions-weights} that a growth choice with $r$ marks specifies a set containing them with more than $D^r$ members. This and the table choice are the two outcomes of the weighted site argument of \citet[Appendix~D]{HJSub26}.

\begin{theorem}\label{thm:alternating-sites-sites}
On the input of Definition~\ref{def:alternating-partitions-weights} one can choose $O((1+\log D)^3)$ actual point marks giving either a growth choice or a table choice. The size of the growth set and of each individual site is at most
\begin{equation*}
    2^{O((1+\log D)^4+\log(L_*+2))}.
\end{equation*}
With $s$ sites the table has order at most $2s^2$. After specifying the marks and numerical choices on the source, the construction on the target with their tried images retains every actual map of the data compatible with those choices. In the table case each such map of the data induces a table transport. For the source computation and each reproduction the cost is at most a fixed polynomial in the input length times
\begin{equation*}
    (|I|+2)^{O((1+\log D)^3)}.
\end{equation*}
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Existence.} Apply Lemma~\ref{lem:alternating-partitions-hierarchy}. In the case of a growth choice this proves all assertions, using the indicated level, saturation round and last mark to reproduce the set. Otherwise by Lemma~\ref{lem:alternating-exchange-coarse} there are a level $j<j_*$ and a list $A$ of length at most $S$ giving a good comparison. The sites of $P_j(A)$ have size at most $D^{|A|+1}$.
Proposition~\ref{prop:alternating-decoration-orient} supplies one more actual mark determining $R$. The finite set supporting the partial operation $F_R$ consists of ordered pairs of sites, so has size at most $s^2$.

Apply Proposition~\ref{thm:alternating-completion-table} to this operation and the probability $p_R$. If $\iota:G\hookrightarrow E$ is the resulting injection of kept pairs, mark $\iota(G)$ as occupied. Use the map
\begin{equation*}
    \iota(G)\longrightarrow\{\text{visible sites}\},
              \qquad \iota(X,U)\longmapsto X,
\end{equation*}
with image defining the visible sites. It is well defined by injectivity. The first marginal of $p_R$ is exactly $p$, the original distribution on the sites.
The kept letters have mass greater than $3/4$ by Lemma~\ref{lem:alternating-completion-keep}, so the visible sites have at least this much mass. The table order bound follows from the bound on the number of pairs.

\textup{(2)}\enspace \emph{Finding a choice without computing entropies.} In a completed hierarchy enumerate $j,A$ within the ranges just given and one further point for $R$. For each compute the patterns, the partial operation and its errors by their finite formulas. Accept a choice with the four errors summing to at most $\eta_6$. This uses only rational comparisons. Existence follows from the good choice, and the completion proof needs only these checked errors.
In particular the accepted list itself need not satisfy a separately tested entropy bound. For every list the mixture of trees is symmetric in the leaf positions and therefore the partial product is commutative. The four rational errors give the remaining hypotheses for completion.

The target uses the indicated list images and numerical choices. Recompute the corresponding partitions and formulas, requiring the stated tests to hold there. No target-preferred order of lists is used. All prescriptions before passing to the table are transported by every map of the original data supplying those images.
The computation of Proposition~\ref{thm:alternating-completion-table} then gives the required induced table map. In the growth case it suffices to compute the prescribed graph stage and ball and check the size and marks. A failure in reproducing the source construction excludes that trial.

\textup{(3)}\enspace \emph{Cost.} The list enumeration and partition computation have the stated bound by Lemma~\ref{lem:alternating-partitions-hierarchy}. For a given list the site and pattern calculations use at most four leaf positions and a bounded number of transitions on at most $|I|$ site values. Conditional masses are obtained by summing finite tables before division, and only a fixed number of rational arithmetic stages are needed.
At each stage the product of all denominators in a sum suffices for exact addition. The bit length of the product is polynomial since the table contains polynomially many entries of polynomial bit length. A fixed number of stages preserves this bound. The remaining table construction is polynomial.
\end{proof}
\fi

\section{All maps of an abelian table}\label{sec:operation-abelian}
\ifoutline\else

Suppose we have obtained a table choice. Given a map of the weighted data which respects the chosen marks, we know that the visible sites move as prescribed by a table isomorphism. To turn this statement into a restriction on the allowed maps we first want \emph{all} isomorphisms of the group tables, ignoring the site labels. The tables are explicit. In particular we can afford polynomial work in the order of the group, even if its automorphism group is much larger.

\begin{lemma}\label{lem:alternating-sites-abelian}
For an abelian group $E$ of order $m$ given by its table one can compute generators of its full automorphism group, and all isomorphisms to a second such table as a coset or the empty set, in deterministic polynomial time in the table sizes. The logarithm of the automorphism group order is at most $(\log m)^2$. The ternary graph of addition presents exactly that group.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Cyclic bases.} Use trial division of $m$ and compute element orders by iterating the table. For each prime $p$ dividing $m$ take the subgroup of elements of $p$-power order, including the identity. These primary subgroups form a direct sum equal to the whole group. Indeed the projections to prime powers are integer multiples of each element obtained by the Chinese remainder theorem on the order, and different primary subgroups have trivial intersection with the sum of the others.

On a nontrivial primary subgroup $B$ of exponent $p^e$ form the elementary abelian groups $W_i=p^i B/p^{i+1}B$ for $0\Le i\Le e$, with $W_e=0$. For each $i$ multiplication by $p^i$ gives a surjection $W_0\to W_i$, since it sends $pB$ into $p^{i+1}B$. Its kernel grows with $i$. Compute this flag of kernels. Choose a basis of $W_0$ adapted to this flag by extending successively. All these groups and subspaces are in the explicit table, so one can also extend a basis by listing each current span.

For a basis vector first killed at $i$ take any lift $x\in B$. Then $p^i x=p^{i+1}y$ for a table element $y$. Use $x-py$, killed by $p^i$ and of order exactly $p^i$ by the definition of the first kernel containing that vector. The chosen lifts generate $B$ because their span $C$ satisfies $C+pB=B$ and iteration gives $C+p^eB=B$.
Let $i_r$ be the first index killing basis vector $r$. At each $j$ the number of $r$ with $i_r>j$ equals $\dim W_j$. Thus
\begin{equation*}
    \prod_r p^{i_r}
      =p^{\sum_{j=0}^{e-1}\dim W_j}=|B|.
\end{equation*}
The lifts therefore give a direct sum of cyclic groups, and coordinates of every element can be tabulated. The multiset of cyclic orders is intrinsic by the dimensions, so it decides isomorphism and gives one matching by the chosen bases.

\textup{(2)}\enspace \emph{Generating the full group.} In these coordinates take unit scalings of individual cyclic factors, pairwise swaps of factors of equal order and additions from one distinct factor to another by any homomorphism between them. For example, adding from a cyclic group of order $p^i$ to one of order $p^j$ permits as coefficient any multiple of $p^{\max\{0,j-i\}}$ modulo $p^j$. All these maps are invertible. There are at most $\log m$ factors, each homomorphism is determined by a single image and the swaps generate all permutations of equal factors. This gives a polynomial list.
To reduce an arbitrary automorphism of $B$, split off the factors of largest order $p^e$.
Its diagonal block on them is invertible modulo $p$ by the action on $p^{e-1}B$. It is invertible over $\Z/p^e\Z$ by successive unit pivots, and Gaussian elimination uses only the displayed moves.

After turning this block into the identity, write $C,F$ for the two off-diagonal blocks and $D$ for the remaining block. Use row and column operations in the following order.
\begin{equation*}
    \begin{pmatrix}I&0\\-F&I\end{pmatrix}
    \begin{pmatrix}I&C\\ F&D\end{pmatrix}
    \begin{pmatrix}I&-C\\0&I\end{pmatrix}
       =\begin{pmatrix}I&0\\0&D-FC\end{pmatrix}.
\end{equation*}
These are permitted homomorphisms between the direct summands, since $F,C$ arise from the automorphism itself. Both operations are products of the displayed generators.
The remaining smaller block is invertible, so induction applies. Taking the product over the intrinsic primary groups proves generation. A single isomorphism and this group give the complete isomorphism coset. If the two tables fail to match, compute the automorphism groups on both sides independently.

\textup{(3)}\enspace \emph{Bounds.} The cyclic basis has at most $\log m$ elements, each with at most $m$ images. The empty basis covers $m=1$. This proves the order bound. A bijection preserving the graph of addition respects the group law and hence is a group automorphism, and conversely.
\end{proof}

In the next chapter we return to actual letters and their possible images. The points of $I$ will represent the set of letters already reached and certain disjoint sets connected to it by triples. We need to show that a growth choice gives enough new letters to pay for trying its marks, and that in the table case the visible sites suffice to extend to every letter.
\fi
\space%
\fi

\ifnum\LastChapter>11
\chapter{Growth and the dense comparison}\label{ch:dense}
\ifoutline\else
Suppose we have prescribed the images of some letters. If two of them occur in a triple, the third must go to a short list of letters. We would like to use these lists to reach every letter of the alphabet, keeping all possible images at each step as a coset. There are two difficulties. The lists may close up on a small set, and trying a fresh image each time this happens may cost too much.

Let $U$ be the set reached so far, closed under completion of pairs. A triple with one member in $U$ joins its other two members. An entire connected component of such joins can therefore be reached from one of its members. These components will be our units. If marking $r$ units were always to increase the mass already reached by a factor greater than $2^{xr}$, we could afford to try all the images of the marks. Under slower growth we will use the abelian group of Chapter~\ref{ch:operation} to compare many units together.

We give the dense comparisons of \citet[Appendix~D]{HJSub26}. The probability measures and the abelian table tell us which sets to use. The groups returned to us must still act on the vertices and come with the required presentations. For a group on an enlarged set, we will show how to forget the temporary choices of individual vertices without accumulating a loss in the cap. For the simultaneous comparisons at the sites, we will ensure that the local maps all use the same map on $U$. We use small-cap requests as in Definition~\ref{def:alternating-ports-exits} throughout.
\fi

\section{The sets to be reached}\label{sec:alternating-growth}
\ifoutline\else

We have a selected table with its current pins and the common palette of Chapter~\ref{ch:axes}. We consider the two local problems which are still open. Both give symmetric relations on triples. In one case we will make extensive use of a different relation on the same points, obtained by the smoothing of Chapter~\ref{ch:sites}. We will call the original triples \emph{raw}. These are the ones with short completion lists.

\begin{definition}\label{def:alternating-growth-input}
Write $V$ for the $v=q-O(t)$ remaining letters. Use a symmetric raw triple relation on $V_0\subseteq V$ with at most $J$ positive completions per pair. Use also a set $L_0\subseteq V_0$ with a strictly positive probability measure $\nu$ and a symmetric measure $T$ there, satisfying the pair bounds with row deficit at most $e$ as in Definition~\ref{def:alternating-smoothing-law}.
\begin{itemize}[leftmargin=1.8em]
\item In the \emph{exact case} of Proposition~\ref{prop:alternating-palette-stable}, take $V_0=L_0=V$, use the positive support of $w$ as raw relation with the actual weights retained, and set $\nu(i)=1/v$, $T(i,j,k)=w(i,j,k)/v^2$. This gives pair equality and $e=0$. Here one can take $J=3B$.
\item In the \emph{anchored case} use $V_0,\cR$ from Lemma~\ref{lem:alternating-anchor-prune}, with the indicated anchor $z$ prescribed outside $V_0$. Use $L_0,\nu,T$ from Lemma~\ref{lem:alternating-smoothing-smooth} with $e=2^{-504}$. The raw relation is $\cR$ and the bound $J$ is the one from Definition~\ref{def:alternating-scalar-thresholds}. Prescribe the actual ordered list of smoothing markers, including the center.
\end{itemize}
In both cases $\nu(i)\Ge1/(12v)$ on $L_0$. Put $D_0=2^x$. Use $W=W_*=2^{C_W x^4}$ of \eqref{eq:axes-window}. Choose $C_W$ large enough for the bounds in this calculation, all of which depend only on the fixed cuts and numerical constructions. In particular $W$ bounds $\log(J+2)$, the number of smoothing markers plus one, and the number of marked pairs in Lemma~\ref{lem:alternating-anchor-cover} with $W_0=32 bG_0$.
These bounds follow from the formulas and Lemma~\ref{lem:alternating-ports-sizes}. The list bound $J$ itself may exceed $W$.
\end{definition}

\begin{definition}\label{def:alternating-growth-units}
The \emph{raw closure} of a set of vertices in $V_0$ is obtained by repeatedly adjoining every raw completion of a pair already in the set, allowing repeated inputs. Start with $U$ the raw closure of the smoothing markers and one prescribed point of $L_0$, and at later steps keep $U$ closed and containing these marks.

The \emph{units} at a given $U$ are $U$ and the components on $V_0\setminus U$ with an edge between distinct $i,j$ when $(u,i,j)$ is raw for some $u\in U$. For each unit $C$ let $a_C=\nu(C\cap L_0)$, where weights outside $L_0$ count as zero. Write $m_1=a_U$. The \emph{raw projected relation} on unit names contains precisely the ordered triples of units having a witness in the raw relation.
It includes repeated names and units of mass zero. Thus even a unit missed by $L_0$ can participate in a raw closure. We distinguish a \emph{unit}, determined by the raw relation at this $U$, from a \emph{site}, which may group several unit names together after applying Theorem~\ref{thm:alternating-sites-sites}.
\end{definition}

For instance, in the example at the end of Chapter~\ref{ch:axes}, a raw closure is a linear span with zero omitted. For $U$ the nonzero members of a subspace $H$, the exterior units are the cosets of $H$ other than $H$ itself, since any two distinct members of such a coset sum to a member of $U$. Adding one exterior vertex brings in the whole corresponding coset.

The following lemma explains why the new triples introduced by smoothing also give information about these units, even though we cannot generally use them for an enlargement on vertices.

\begin{lemma}\label{lem:alternating-growth-witness}
Every enlargement of $U$ closed under the raw relation contains every unit it meets. A union of units containing $U$ is closed exactly when its names are closed under the raw projected relation. Every positive triple of $T$ projects to a tuple of unit names in this raw projected relation. In particular, in a positive triple with one entry in $U$ the other two are in the same unit.
\end{lemma}

\begin{proof}
If a larger closed set meets an exterior unit, it contains all its vertices by following its edges with the corresponding points of $U$. If a projected tuple has its input units in a chosen union, both input vertices of a raw witness are already present. Closure then forces its output unit. Conversely every actual raw completion is such a witness. This proves the equivalence.

A raw triple with one entry in $U$ has its other entries both in $U$ or both outside $U$, by symmetry and closedness. If outside, they are in one component. This proves the assertion about $T$ in the exact case. In the anchored case start with the unsmoothed law and induct over the moves of Definition~\ref{def:alternating-smoothing-move}. Suppose each present positive triple has a raw witness on its projected units.
An off-diagonal transition from $i$ to $j$ at marker $c$ requires a current positive triple $(i,c,j)$. Its projected witness has middle entry in $U$. Thus $i,j$ belong to the same unit. Each transition in each role preserves the projected tuple, and every new positive entry arises from an old positive entry by such moves. The final restrictions and clipping only delete support.
This argument works afresh at every current $U$ containing the markers.
\end{proof}
\fi

\section{Choosing units for growth}\label{sec:dense-growth}
\ifoutline\else

Fix a closed $U$. We can test directly whether adding two units and closing gives a large increase in mass. If this fails, each pair of large units has few large completions in the projected measure. This is where we will use the weighted site theorem. The power of two supplied to that theorem will be $4D_0$, so that even a growth statement in numbers of units will suffice for our estimate in mass.

\begin{proposition}\label{prop:alternating-growth-growth}
At every $U$ we can make one of the following choices. Every isomorphism of the selected tables respecting the pins and prescribed marks carries the result to the one obtained on the target with the same numerical choices.
\begin{itemize}[leftmargin=1.8em]
\item Stop with $m_1\Ge1/4$.
\item Prescribe $r\Ge1$ additional unit names and obtain a set of at most $W$ units containing those names. The closure $U^+$ of their union with $U$ has mass greater than $m_1D_0^r$.
\item Stop with a table choice on a set of units containing $U$. Each site contains at most $W$ units. The union $S$ of $U$ and all exterior units in visible sites has mass greater than $3(1-2e)/4$. The number of additional marks is at most $W$.
\end{itemize}
In every case an earlier unit mark is retained as an actual subset of the vertices at the visit where it was made. The number of additional unit marks along any sequence of growth steps, excluding a final table choice, is at most $\log_{D_0}(12v)$. Each visit and the corresponding target reproduction with tried images use $q^{O((1+x)^3)}$ work before computing any vertex maps.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Mass on the large units.} If $m_1\Ge1/4$ stop. Otherwise use Lemma~\ref{lem:alternating-growth-witness}. For a unit $C$, using symmetry and extending $T$ by zero outside $L_0$, we have
\begin{equation*}
    T(C,U,V_0)=T(C,U,C)\Le a_C\min(m_1,a_C),
\end{equation*}
by the pair bounds on $(C,U)$ and on $(C,C)$. The sum over units is at least $(1-e)m_1$. Write $d$ for the combined mass of units of mass below $m_1/2$. Comparing the deficits from $a_C m_1$ gives
\begin{equation*}
    d\,m_1/2\Le
      \sum_C \big(a_C m_1-T(C,U,V_0)\big)
       =m_1-T(V_0,U,V_0)\Le e m_1.
\end{equation*}
Thus $d\Le2e$ as $U$ contains a prescribed point of $L_0$ and $m_1>0$. Keep $U$ and all units of mass at least $m_1/2$.

\textup{(2)}\enspace \emph{The two-unit test.} For every ordered pair of retained units, allowing equal names, compute the raw closure of the pair together with $U$. Use all units in the raw projected relation for this computation. If any such closure has mass greater than $m_1 D_0^2$, use those two names as the additional marks and take just them as the selected set. This gives the growth assertion with $r=2$.

If no pair passes the test, delete the units of mass below $m_1/2$ from $\nu,T$ by Lemma~\ref{lem:alternating-smoothing-delete} and project onto the retained units. The resulting probability and measure have pair domination and row deficit at most $e+2d\Le5e<\epsilon_0$. Every positive completion is in the raw closure of its two input units together with $U$, by Lemma~\ref{lem:alternating-growth-witness}.
This closure has mass at most $m_1D_0^2$ and each retained unit has mass at least $m_1/2$ before normalization. The projected law therefore has at most $2D_0^2$ positive completions per pair. This bound is obtained on the retained units even when the original smoothed law has long support lists on vertices.

\textup{(3)}\enspace \emph{Use the site reduction.} Apply Theorem~\ref{thm:alternating-sites-sites} with $D=4D_0$ and $L_*=2D_0^2$. A growth choice gives more than $(4D_0)^r$ retained units. Their total mass is greater than $(4D_0)^r m_1/2\Ge m_1D_0^r$ for $r\Ge1$. On a table choice the total mass of visible sites exceeds $3/4$ after normalization. Before normalization it is greater than $3(1-d)/4$.
Including the global $U$ preserves this lower bound even when its site is invisible. The individual size and additional mark bounds of that theorem are absorbed by $W$. The test on pairs uses at most $q^2$ closures of explicit relations of polynomial size. With the polynomial bit lengths of Lemma~\ref{lem:alternating-smoothing-smooth}, the site computation and reproduction have cost
\begin{equation*}
          (q+2)^{O((1+\log(4D_0))^3)}q^{O(1)}
                  =q^{O((1+x)^3)}.
\end{equation*}

\textup{(4)}\enspace \emph{Growth and correspondence.} A prescribed unit is a particular actual subset at the current visit, specified by its image among the target units. For a growth step the new closed set contains all selected units, so every such permanent mark is available in full there. A later change of partition does not rename these old subsets.
Isomorphisms respecting the preceding marks send the current closure, units, mass tables and all constructions from the prescribed data to their counterparts. At a final table choice we must still keep any marked unit outside the reached union for the final vertex test.

Initially $m_1\Ge 1/(12v)$. For growth moves with numbers of marks $r_1,\ldots,r_l$, the final mass is at least $D_0^{\sum_i r_i}/(12v)$ and never exceeds one. This gives the stated mark bound.
\end{proof}

The choice of a unit name and the choice of one vertex inside that unit serve different purposes. For $r$ permanent unit marks we can try up to $q^r$ lists of target names. These choices stay with the comparison and have been counted against the increase in mass. We may also use vertices to begin a search inside a unit. There could be as many as $W$ such vertices even in one growth step. We must eliminate these extra choices before the next step.
\fi

\section{Temporary roots and the cap of an enlargement}\label{sec:alternating-closure}
\ifoutline\else

A growth choice gives a set of units from their prescribed marks, with no prescribed correspondence on the unmarked members. We will try all images of one vertex in each exterior unit of the chosen set. We call these vertices roots. The roots generate the whole enlargement from the old set by completion of pairs.

Here and in the rest of this chapter an assertion about the number of small-cap requests assumes that the padding constant $a$ in \eqref{eq:axes-scale} is sufficiently large. We verify a common bound on the sizes of the requests at the end. We count the cost of finding the incoming groups and representatives separately from the cost of the requests. By Definition~\ref{def:alternating-ports-exits} each request includes compression of the answer, so the returned lists have polynomial length in the size of their domain.

\begin{definition}\label{def:alternating-closure-expansion}
Use $q,J,W$ of Definition~\ref{def:alternating-growth-input} and set
\begin{equation*}
    C_{\mathrm{loc}}=(J+5)(1+W\log q)<Q,
\end{equation*}
where the inequality holds by Lemma~\ref{lem:alternating-ports-sizes}. This is a local cap for all enlargements in the same comparison. The old data are a literal presentation on a distinguished $U$ with a supplied complete comparison of cap at most $C_{\mathrm{loc}}$. We allow an empty $U$ with the trivial group. The old predicates have arity at most three.

Suppose we are given an enlargement on $V^+\supseteq U$ with $|V^+|\Le q$. It includes all old data on $U$, the distinction of $U$, a symmetric raw triple relation of list bound $J$, and additional explicit relations of arity at most three. Raw entries can carry weights as values. Here the raw relation is precisely the one on $V^+$, possibly a restriction of a relation on a larger set.
A specified ordered list of at most $W$ distinct new source points together with $U$ generates $V^+$ by raw completion of pairs. These points are the \emph{roots}. The list is a witness of generation. Only explicitly marked roots have to be carried after the temporary prescriptions are removed. For a complete comparison each side has such a generating list, and these two lists need not have the same length. The signatures of the old structures agree on the two sides, and the same holds for the enlargements. All explicit lengths in this section are polynomial in $q$.
\end{definition}

\begin{lemma}\label{lem:alternating-closure-fixed}
For prescribed images of the roots the directed comparison of enlarged structures reduces to polynomially many small-cap requests on presentations of polynomial size in $q$. All group caps in these requests are at most $C_{\mathrm{loc}}$. A target list not generating the target enlargement can be rejected. At each nonempty step one gets the whole group and coset of the data imposed so far. An empty cross ends that directed trial.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Start and grow.} Check distinctness, membership in the new vertices, generation on the target and the existence of a map carrying the old data. In a successful trial give the additional roots separate matching names. On their disjoint union with $U$, the full allowed group acts as the old group on $U$ and fixes the roots individually. Denote the actual reached set by $S$. For every ordered pair of $S$ take its raw completion list inside $V^+$, including all actual weight values.
All such input addresses are present and transported. Use Lemma~\ref{lem:alternating-encodings-occurrences} to reach the union of $S$ and the outputs.

Its comparisons use the list lengths and the actual output weights and equalities. Before the equalities and weights are imposed, we have independent full permutation groups on the lists of occurrences. The occurrence comparisons have cap at most $\max(C_{\mathrm{loc}},J)=C_{\mathrm{loc}}$. Implement their tests by Lemma~\ref{lem:alternating-encodings-address} and Definition~\ref{def:alternating-ports-exits}.
There are at most $q^2$ input addresses and at most $q$ outputs per address since these are actual vertices. The occurrence presentation therefore has polynomial size. The direct presentation returned on the enlarged reached set uses arity at most three.

\textup{(2)}\enspace \emph{Finish the data on $V^+$.} A map preserving the last data of the trial, including the prescribed roots, must carry every intermediate reached set and list because they are computed by the raw rule within the prescribed enlargement. Thus an unequal stopping stage or size mismatch excludes the trial. Each nonfinal round strictly enlarges $S$ until all of $V^+$ has been reached, by the generation hypothesis.
At the end impose the entire raw relation and all other required relations of the enlargement, including the old data and any marked subsets. Read full tuples with distinct symbols for absence, using Lemma~\ref{lem:alternating-encodings-address} on invariant domains, for instance all triples. These tests again use Definition~\ref{def:alternating-ports-exits}.

This gives precisely the coset of isomorphisms of the enlarged structures with prescribed root images. The intermediate reached sets and list records are forced by these structures and roots, so they need not be retained in the output presentation. Use Proposition~\ref{thm:basics-groups-operations} to return generators on $V^+$ itself.
\end{proof}

We have to show that the cap bound $C_{\mathrm{loc}}$ applies again after removing the temporary names. An index argument for the whole group, of the kind used in Lemma~\ref{lem:alternating-neighborhoods-component}, could give a larger cap each time we remove roots. We use the index estimate only for the kernel on $U$. In this group, fixing the roots pointwise leaves cap at most $J$, independently of how many earlier steps have been taken.

\begin{lemma}\label{lem:alternating-closure-release}
The full comparison of the enlarged objects with no additional root conditions can be computed with at most $q^{W+O(1)}$ small-cap requests and $q^{W+O(1)}$ further bit operations. Its two automorphism groups have cap at most $C_{\mathrm{loc}}$. This last assertion applies to each object having such a generating list and the stated old group bound. The output presentation is just the prescribed literal enlargement.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Exact union.} Use every target image list for the chosen source list, with the directed procedure of Lemma~\ref{lem:alternating-closure-fixed}. Every map of the enlarged objects transports the root-generated closure to the entire target and occurs in its trial. Conversely each success has passed all the specified data.
After forgetting only temporary root prescriptions, Lemma~\ref{lem:alternating-encodings-union} gives the full answer. Keep permanent predicates, including any given permanent names. Compute the two independent self-comparisons as well, with lists generating their respective objects. There are at most $q^W$ trials for each directed comparison, including the case of the empty generating list.
Updating and compressing the cumulative list of generators on $V^+$ after each success is polynomial in $q$ per trial.

\textup{(2)}\enspace \emph{Cap of the new kernel.} Let $G^+$ be the full group on one enlargement and $N_U$ its kernel on $U$. The quotient is a subgroup of the old group. Inside $N_U$ let $H$ fix all the roots pointwise. Then $[N_U:H]\Le q^W$. The cap of $H$ is at most $J$. Indeed successively fix each reached set pointwise, starting with $U$ and the roots. The current pointwise stabilizer acts on the lists of completions from pairs in that set.
More explicitly, write $S_i$ for the reached sets after $i$ rounds from $U$ and the roots, $H_i$ for their pointwise stabilizers in $H$, and $L(u)$ for the completion list at $u\in S_i^2$. Then $H_0=H$ and
\begin{equation*}
    H_i/H_{i+1}\ \hookrightarrow\
          \prod_{u\in S_i^2}\Sym(L(u)).
\end{equation*}
Indeed an element of $H_i$ fixes every list entry if and only if it fixes $S_{i+1}$ pointwise, so the kernel is $H_{i+1}$. Each list has degree at most $J$, and the final kernel is trivial. Use Lemma~\ref{lem:alternating-encodings-cap} for all these extensions.

Apply the index bound of the same lemma \emph{inside $N_U$} with $s=J+5$. We get
\begin{equation*}
    \operatorname{cap}(N_U)<(J+5)(1+\log_{J+5}(q^W))
                            \Le C_{\mathrm{loc}}.
\end{equation*}
The cap of $G^+$ is at most the maximum of the cap of $N_U$ and that of the image on $U$. Both are at most $C_{\mathrm{loc}}$, which proves the claim.
\end{proof}
\fi

\section{The three enlargements}\label{sec:dense-stages}
\ifoutline\else

We specify the literal objects for the initial closure, a growth choice and a site at a table choice. At a growth step a temporary root starts an entire component. At a table stop we can do the same thing inside a single site, even though the union of that site and $U$ need not be closed.

\begin{proposition}\label{prop:alternating-closure-stages}
The following comparisons meet the hypotheses and conclusion of Lemma~\ref{lem:alternating-closure-release}. In each case retain the entire new literal data indicated below.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Form the initial closed set $U$ with the actual marked points and the raw relation on $U$.
\item At a growth step, compare the new closure $U^+$ with all old data on $U$, the raw relation on $U^+$, the selected unit union, the partition of its exterior portion into units and every prescribed unit mark as an actual subset.
\item At a site choice, let $X_s$ be the union of the exterior units in a site $s$. Compare the local objects on $U\sqcup X_s$, with the old data on $U$, the raw relation induced on $U\sqcup X_s$, the distinction of the two parts, and the unit partition of $X_s$. Use as a type tag whether $s$ contains the unit $U$. This applies between any two such sites in either object, including when $X_s$ is empty.
\end{enumerate}
The cost bound is per comparison. A previous directed failure in the old data excludes the whole corresponding directed run.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Initial set.} Take the empty old set. Use the smoothing markers and the one chosen point of $L_0$ as roots, merging repeated positions only after checking their exact equality pattern. The earlier pins and the anchor when present are outside $V_0$. The roots generate $U$ by Definition~\ref{def:alternating-growth-units}. Their closure inside $U$ is the same since $U$ is closed. Give the at most $W$ distinct roots permanent names.

\textup{(2)}\enspace \emph{Growth.} Take one temporary root in each selected exterior unit, at most $W$ by Proposition~\ref{prop:alternating-growth-growth}. Within $U^+$ the roots and $U$ reach every selected unit along its paths using pairs $(u,x)$ with $u\in U$. Their closure therefore gives all of $U^+$. The procedure of Lemma~\ref{lem:alternating-closure-release} applies. Only the completed comparison on $U^+$ is used at the next visit.
The old distinguished subset, unary marks and unit relations are preserved. The new group need not induce the entire previous group on $U$.

\textup{(3)}\enspace \emph{A site.} Use the same temporary root choice for the exterior units in the site, again at most $W$. Their anchored paths lie wholly in $U\sqcup X_s$. They therefore generate that entire domain even under the induced relation. An isomorphism of the original data respecting the choices and carrying the sites induces an isomorphism of these local objects. On the copies of $U$ use the full old comparison for the relevant pair of sides.
In particular for two sites on one side use the old homogeneous group on that side. The comparison of the induced raw data is exact by the preceding lemmas including when there is no exterior root. It uses only the raw triples all of whose vertices lie in the local object. Attach the tag about $U$ by respecting its value when comparing types.

In all three uses the permanent data have arity at most three. Each growth step keeps the old data once and adds a constant number of raw tables, unit relations and at most $W$ unary marks. There are at most $O(\log q)$ growth steps. All bounds on $W$ imply $W\Le q$ at the standing scale. Replacing temporary records by the completed presentation at each step keeps the explicit size polynomial in $q$.
\end{proof}
\fi

\section{One map on the old vertices}\label{sec:alternating-host}
\ifoutline\else

At a table stop two visible sites can both require information about the old set $U$. Even when each local comparison succeeds, their maps on $U$ may be incompatible. For instance an unmarked letter might have two possible images under the old comparison, with one local comparison requiring the first image and another requiring the second. We will give each site a separate copy of $U$ and then make one joint comparison to impose agreement.

We keep the whole abelian table of Chapter~\ref{ch:operation}. This will let us work in a concrete group containing all the required permutations of site names, even when different table maps act identically on those names.

\begin{definition}\label{def:alternating-host-copies}
Use the table output of Proposition~\ref{prop:alternating-growth-growth}. Keep a global $U$ with its entire old data. At each visible site $s$ keep a disjoint copy $U_s$ of that object, and the exterior part $X_s$ of the site, with the local data of Proposition~\ref{prop:alternating-closure-stages}. Only $U$ is copied. In the disjoint union the actual reached vertex set is
\begin{equation*}
    S=U\sqcup\bigsqcup_s X_s.
\end{equation*}
Every copy $U_s$ is auxiliary, as are the table and the site names. If the site containing the unit $U$ is visible, its tag distinguishes it. Otherwise no site of the family has this tag. Each private point in $U_s$ has a prescribed global counterpart in $U$.
\end{definition}

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
   obj/.style={minimum width=13mm,minimum height=6.8mm,inner sep=1pt,
               draw=Ink!70,rounded corners=1.8pt},
   prv/.style={obj,draw=Accent,fill=Accent!9},
   lnk/.style={line width=.5pt,draw=Ink!65}]
   \draw[Ink!62,rounded corners=2.5pt] (-1.59,2.25) rectangle (10.25,3.10);
   \node[anchor=east] at (-1.68,2.675) {$E$};
   \foreach \j/\x in {1/0,2/4.33,3/8.66}{
      \node (s\j) at (\x,1.49) {$s_{\j}$};
      \node[prv] (u\j) at (\x-.68,.25) {$U_{s_{\j}}$};
      \node[obj] (x\j) at (\x+.68,.25) {$X_{s_{\j}}$};
      \draw[lnk] (u\j.north)--(s\j)--(x\j.north);
      \draw[Ink!65,line width=.4pt,rounded corners=2pt,densely dashed]
         (\x-1.49,-.26) rectangle (\x+1.49,.77);}
   \foreach \j/\k in {1/-.53,1/.53,2/3.80,2/4.33,2/4.86,3/8.66}{
      \node[gi point,fill=Ink] (p) at (\k,2.67) {};
      \draw[lnk] (p)--(s\j);}
   \foreach \k in {1.97,6.33,6.71}{\node[gi point] at (\k,2.67) {};}
   \node[prv] (u) at (3.65,-1.70) {$U$};
   \foreach \j in {1,2,3}{\draw[gi arrow] (u\j.south)--(u);}
\end{tikzpicture}

    \caption{Selected elements of the group table $E$ and three visible sites with their local objects in dashed boxes. Filled points carry site names. The arrows indicate the links from the three private copies to $U$.}
    \label{fig:sites}
\end{figure}

There are three different sets of maps in Figure~\ref{fig:sites}. We first compare the tables with the indicated fibers of occupied elements and the isomorphism types of the boxes. We then attach the local objects, allowing independent maps in different boxes. Finally we test the links to the old vertices.

\begin{lemma}\label{lem:alternating-host-top}
Given all pair comparisons of the visible local objects on the two sides, the full table transports preserving the local types, including the tag about $U$, can be computed with one small-cap comparison and polynomial work. Each homogeneous group acts faithfully on the full table and has cap less than $Q$. Its presentation with the visible site names uses arity at most three and is polynomial in $q$.
\end{lemma}

\begin{proof}
Classify the objects by the supplied isomorphisms, using one collection of names on both sides. First construct all abelian table isomorphisms by Lemma~\ref{lem:alternating-sites-abelian}. Each table has $m\Le2q^2$ elements since the number of sites is at most $q$. Its automorphism group has log order at most $(\log m)^2=O(K_g^2)$.
Since $d!/2\Ge 2^d$ for $d\Ge5$, the degree of every nonabelian simple alternating section is at most the binary logarithm of the group order. Hence the cap is $O(K_g^2)<Q$ by Lemma~\ref{lem:alternating-ports-sizes}. The full graph of addition, including the output coordinate, presents this group.

On the table elements read membership in the occupied set and, for occupied elements, the type at their visible site. On ordered pairs read the relation that both are occupied and have the same site. Retain these unary and binary data directly.

If the underlying tables admit an isomorphism, use it to align them. One joint test by Lemma~\ref{lem:alternating-encodings-address} and Definition~\ref{def:alternating-ports-exits} gives a complete comparison, including both homogeneous groups. Otherwise the cross is empty. In this case use the one request for a self-comparison of the disjoint union, using different sorts for the two tables and the same tests. The initial group is the direct product by the sort distinctions and its cap stays below $Q$ by Lemma~\ref{lem:alternating-encodings-cap}. The projections of this answer are the required groups.

The nonempty classes of occupied elements now define precisely the visible site names. Adjoin one point per class in a new sort, with a binary link from each occupied element to its class. Write $E_s$ for the nonempty set of elements linked to $s$. If a tested table map is $h$, the only possible image of $s$ is the class $s'$ with $hE_s=E_{s'}$. Such a class exists by the pair test. The resulting action on the site points is therefore forced, including on the generators we have just computed.
Keep the entire action on the table even if two maps induce the same site permutation.
\end{proof}

\begin{proposition}\label{prop:alternating-host-host}
On the disjoint domain of Definition~\ref{def:alternating-host-copies} one can compute the complete comparison imposing all of the following.
\begin{itemize}[leftmargin=1.8em]
\item A table transport with its visible site action.
\item An isomorphism of the old data on $U$ and local object maps over each indicated site image.
\item Agreement of every private $U_s$-map with the same global $U$-map.
\end{itemize}
The resulting literal domain has polynomial size in $q$, arity at most three and cap less than $Q$. The comparison needs $q^{W+O(1)}$ small-cap requests and $q^{W+O(1)}$ other operations. Every isomorphism of the original selected tables consistent with the earlier transport and the site construction lifts to this answer. The comparison can be continued on this whole domain with $S$ as its distinguished subset of actual vertices.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Compare the pieces.} Compute the local map table by Proposition~\ref{prop:alternating-closure-stages} on every ordered pair of visible sites within and across the two sides. This takes only a polynomial number of such comparisons and returns actual maps, including their restrictions to the old object. It is meaningful to compare all these structures because the allowed maps on $U$ are exactly its old literal isomorphisms.
They compose and invert in the shared family. Apply Lemma~\ref{lem:alternating-host-top} using the resulting local types. If either the old sets or the typed tables have no map between them, there is no map of the combined data. In that case continue for each self-comparison within its own family.

\textup{(2)}\enspace \emph{The full group before identification.} Keep the table and site predicates, a separate copy of every old relation on global $U$, and the local predicates on each attached object. Link every attached point to its visible site. Distinguish global points, private old points and actual exterior points. Use the same symbol for each corresponding predicate on all local objects, supported on tuples within a single object, and separate symbols on the global data.
No predicate here yet links a private point to its global counterpart.

For every local type fix a reference and isomorphisms $d_s$ from it to the corresponding objects, including both sides in one catalogue. For a table generator carrying $s$ to $s'$ take $d_{s'}d_s^{-1}$ on the attached object, independently at every site, with identity on global $U$. Use the same construction on a cross-representative, taking one allowed old cross on global $U$.
Over the identity on the table take the independent product of the full local groups together with the old global group. A local map need not fix its private $U_s$ pointwise.

These lifts and kernel generators generate the full group of the described data on either side and give a representative whenever the two sides can be matched. For example, on one side let $A$ be the table group computed in Lemma~\ref{lem:alternating-host-top}, $L_s$ the full group on $U_s\sqcup X_s$, and $L$ the full group on the global $U$. The group $P$ before the joint test satisfies
\begin{equation*}
    1\longrightarrow L\times\prod_s L_s
           \longrightarrow P\longrightarrow A
           \longrightarrow 1.
\end{equation*}
Indeed a map projects to a table map transporting types, and after its chosen lift is removed it is exactly a tuple in the indicated product. Conversely all these choices preserve the displayed predicates. Only the table generators and a cross-representative need to be lifted explicitly.
The cap is less than $Q$ by Lemma~\ref{lem:alternating-encodings-cap}, since the table action has that bound and each kernel factor has cap at most $C_{\mathrm{loc}}$. This argument computes a literal group before any agreement is assumed.

\textup{(3)}\enspace \emph{The joint test.} Read the binary relation linking each point of each $U_s$ to its actual global counterpart. Use the small-cap comparison on all these links at once by Lemma~\ref{lem:alternating-encodings-address}. In any map over $s\mapsto s'$ the link for $u_s$ forces its image to be the private copy of the global image of $u$. This is exactly the condition that all the private restriction maps agree with the one global map.
To write this condition explicitly let $\iota_s:U\to U_s$ and $\iota'_{s'}:U'\to U'_{s'}$ be the prescribed copy bijections. For a global map $g$ and local maps $g_s$ over a site bijection $h$, we require
\begin{equation*}
    g_s\iota_s=\iota'_{h s} g \qquad\text{for every visible }s.
\end{equation*}
These equations are exactly preservation of the displayed links. In particular the full solution is tested for one $g$ common to every $s$. Retain the links in the literal presentation. If the two sides already failed to match before the joint test, make one self-comparison on their disjoint union with different sorts for the two sides. The allowed group is the product of the two groups before the link test. As in Lemma~\ref{lem:alternating-host-top}, the two projections of the answer give the required homogeneous groups.

Every original isomorphism respecting the marks carries the table by Theorem~\ref{thm:alternating-sites-sites}, including the induced site images. Its actual restrictions transport all the local objects, and all agree on the old object. This proves the asserted inclusion. No other identifications are required at this stage because the $X_s$ are disjoint and the old object was copied in its entirety.
We have used the measures to choose sites. We need no additional predicate imposing their values here. Any remaining interaction on actual vertices, including agreement with marks outside the visible sites, remains subject to the final original tests.

\textup{(4)}\enspace \emph{Size and use.} There are at most $q$ visible sites, with at most $q$ vertices in each local object. The old data are copied at most $q$ times at this single stop. The table has at most $2q^2$ elements. This gives the asserted polynomial size, and the time follows from the local comparison count and the two joint comparisons. The returned actions on the whole domain have cap less than $Q$ by restriction.
We may keep all auxiliary points and predicates during subsequent vertex tests. Only at the end do we project to the requested vertices.
\end{proof}

Consider the case where the site of $U$ is visible and has no exterior vertices. Its local object contains a copy of $U$ alone. This site still has a name and occupied elements in the table. It also has its own test of the links. If the site of $U$ is invisible, we still have the global $U$, and we test the links for all the other visible sites. In both cases the actions returned are on the entire enlarged set and are faithful there. They need not act faithfully on $S$.
\fi

\section{From a large set to the full alphabet}\label{sec:alternating-dense}
\ifoutline\else

We have reached a set of mass at least $1/4$ and have a literal presentation with a cap bound on its group. We now return to the completion lists. In the exact case the weights themselves give the necessary coverage estimate. In the anchored case the relation on triples at a single anchor may miss many of the vertices at this point. As in Lemma~\ref{lem:alternating-anchor-cover}, we use the full relation on quartets.

\begin{definition}\label{def:alternating-dense-state}
Fix the choices on the source and a trial of their images on the target. Assume the preceding comparisons in this trial have succeeded. If growth stops at $m_1\Ge1/4$, take $S=U$ on the literal object of Proposition~\ref{prop:alternating-closure-stages}. At a table stop take $S$ on the larger object of Proposition~\ref{prop:alternating-host-host}. In both cases the actual reached vertices $S$ are distinguished. The other points of the presentation are auxiliary and are disjoint from the entire $V$.
The group has cap less than $Q$.

Keep as prescriptions the earlier pins, the anchor if present, the actual point marks and the unit marks as subsets of their actual domains. Include all additional final choices when made. Repetitions and overlaps within these data retain their equality. An original isomorphism in the trial must carry the full selected table and these prescriptions.
\end{definition}

\begin{lemma}\label{lem:alternating-dense-read}
At a trial one may prescribe additional vertices with their images and read the lists of all actual completions at pairs or triples of reached vertices. Suppose the list of addresses is transported by the current allowed maps after the point prescriptions, each address has at most $J$ completions, and the sets and completion tables are polynomial in $q$.
Each read takes at most two small-cap requests. The resulting full presentation on the reached vertices and all old auxiliary points has arity at most four and cap less than $Q$.
\end{lemma}

\begin{proof}
Impose point prescriptions on vertices already present by the ordered point stabilizers and transporters of Proposition~\ref{thm:basics-groups-operations}. Add new prescribed vertices as uniquely marked points. Check the equality patterns, including membership in the previous reached set, before doing this. Remember the previous set as a distinguished subset when needed.
We keep the prescribed points as individually named points. This gives the full literal group after each prescription and does not increase the cap.

Apply Lemma~\ref{lem:alternating-encodings-occurrences} on the current whole domain using Lemma~\ref{lem:alternating-encodings-address} and Definition~\ref{def:alternating-ports-exits} for its two comparisons. In the list tests use all actual completions and their values, keeping the output equalities to all old vertices, including held vertices outside any analytic set.
The old auxiliary points are retained with their full data. The direct presentation of the readback adds at most four-operand predicates. Its cap is at most the maximum of the old cap and $J$, hence less than $Q$ by Lemma~\ref{lem:alternating-ports-sizes}. The group and coset so obtained are the full ones for the old data and the prescribed read. Size and list tests on the target use the same actual scopes.
\end{proof}

\begin{lemma}\label{lem:alternating-dense-finish}
In a trial on either input of Definition~\ref{def:alternating-growth-input}, all actual vertices of $V$ can be reached in at most two more completion reads after prescribing $O(W)$ further source vertices. Try all their eligible images, with at most $q^{O(W)}$ trials. These steps and an exact final test give precisely the original maps of the trial on projection, including all earlier point and unit prescriptions.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Exact weights.} At a table stop the reached set has $|S|>3v/4$ by Proposition~\ref{prop:alternating-growth-growth} and $e=0$. At a mass stop $S=U$ has $|U|\Ge v/4$. In this latter case only, if $U\ne V$, choose one $y\notin U$ and try its images. Read all weight lists at $(u,y)$ for $u\in U$ by Lemma~\ref{lem:alternating-dense-read}. Every positive completion lies outside $U\cup\{y\}$.
A completion in $U$ would force $y$ into the raw closure of $U$ by symmetry, and a completion at $y$ would be a forbidden repetition. The total weight is $|U|$, and each output $z$ receives at most $\sum_{u\in V}w(u,y,z)=1$. Thus there are at least $|U|$ distinct new outputs and the next reached set has size at least $2|U|+1>v/2$.

In either case a reached set $S'$ of size greater than $v/2$ suffices. If needed read all pairs from $(S')^2$. For any missing $z$, the table $w(i,j,z)/v$ on $(i,j)$ has mass one and both marginals uniform by symmetry and the pair sums. In particular
\begin{equation*}
    \sum_{(i,j)\in(S')^2}w(i,j,z)/v
          \Ge 1-2(v-|S'|)/v>0.
\end{equation*}
Thus at least one of the read lists contains $z$.

\textup{(2)}\enspace \emph{Anchored relation.} From Proposition~\ref{prop:alternating-growth-growth} the reached set has $\nu$-mass at least $1/4$. The upper bound $\nu(i)\Le8bG_0/v$ of Lemma~\ref{lem:alternating-smoothing-smooth} gives $|S|\Ge v/(32bG_0)$. Apply Lemma~\ref{lem:alternating-anchor-cover} with $S_0=S$, $W_0=32bG_0$. Use its actual chosen pairs and try their ordered images. Keep the anchor $z$ with its prescribed image as a held vertex. It is outside $V_0$.
The anchor is thus available in the equality comparisons. We continue to use $S_0$ for the set in the coverage argument. If the anchor is also one of the pair marks, the prescriptions must coincide.

The first read uses the triples $(y,a,c)$ with $y\in S_0$ and $(a,c)$ a chosen pair. Distinguish $S_0$ and the pair marks. In particular if the prescribed anchor occurs as an output, its occurrence must be linked to this same held point. The second read uses the entire cube of the resulting set of actual vertices, which contains the $S_1$ of Lemma~\ref{lem:alternating-anchor-cover}. Including the held anchor can only enlarge that cube.
Both reads use the full relation $\cH$ and are exact by Lemma~\ref{lem:alternating-dense-read}. The coverage lemma guarantees all source vertices. In either input, failure to cover all target vertices excludes a true global map in this trial, since a true map transports the same scopes and all their outputs.

\textup{(3)}\enspace \emph{All the original data.} Now keep all auxiliary sorts. Restore the original pins as named vertices, with the chosen images. Read the complete selected table on the original alphabet including those pins. Include also every prescribed point and every prescribed unit as a unary relation on its actual vertices, including units absent from the visible sites.
The addresses for the selected table are all the injective $t$-tuples, transported before testing the values. Use Lemma~\ref{lem:alternating-encodings-address} for these and the additional tests. This joint small-cap comparison is on at most $q^{O(t+1)}$ points, with the same cap because the record images are forced.

Every solution of the enlarged comparison projects to an original isomorphism carrying its prescribed marks. Conversely an original isomorphism with those marks preserves the palette and both choices of raw relations when applicable. It transports every growth step by Proposition~\ref{prop:alternating-growth-growth}, since all earlier point and unit images and numerical choices are respected.
All its intermediate restrictions therefore belong to the full returned cosets by Proposition~\ref{prop:alternating-closure-stages}. At a table stop it lifts to a single joint map by Proposition~\ref{prop:alternating-host-host}. Its images of actual vertices carry all the final completion lists in the prescribed trials, so it extends on every addressed copy and passes the joint test.
This proves equality on projection, regardless of whether the action on unoccupied elements of the abelian table was determined by the vertices. Restrict the representative and generators to the actual alphabet, using Proposition~\ref{thm:basics-groups-operations}.
\end{proof}
\fi

\section{Cost of the dense comparisons}\label{sec:dense-dense}
\ifoutline\else

We distinguish two counts. The permanent choices lead to different continuations. The temporary trials for images of roots take place inside a single computation of a coset. A successful temporary trial contributes generators or a representative to that answer, and subsequent steps use only the combined answer.

\begin{proposition}\label{prop:alternating-dense-dense}
Assuming the small-cap operation of Definition~\ref{def:alternating-ports-exits}, we can make the complete comparison of the selected tables with their prescribed pins in either case of Definition~\ref{def:alternating-growth-input} in $2^{O(K^2/x)}$ bit operations. Neither comparison makes any fresh request. Every enlarged presentation submitted to the small-cap operation has at most $q^{O(t+1)}$ bits with an absolute exponent and arity at most four.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Directed search.} In the anchored case choose the source anchor and smoothing markers. In both cases choose the initial point in $L_0$. Try all actual target images in those roles, using the same moves in the same order. In particular the target need not prefer these markers among the choices in Lemma~\ref{lem:alternating-smoothing-energy}. Test that the required estimates and sizes hold on the target. At a growth step use Proposition~\ref{prop:alternating-growth-growth} for the source choice. Enumerate all corresponding target unit lists and reproduce the numerical rules on those images.
Check all size and mass requirements used to justify a successful branch, for instance matching the masses of the prescribed units and the sizes of the selected sets. On the other units we may compare the multisets of masses. These checks hold for every genuine map. The other units need no prescribed order. Complete the actual vertex comparison at each stage by Proposition~\ref{prop:alternating-closure-stages} before resuming growth.

At a table choice use Proposition~\ref{prop:alternating-host-host} for the indicated site action. Use Lemma~\ref{lem:alternating-dense-finish} in both stopping cases. Every original isomorphism lifts in its trials, and every projected success has passed the original test. Merge by Lemma~\ref{lem:alternating-encodings-union}, including the two independent self-comparisons.

\textup{(2)}\enspace \emph{Number of choices.} A sweep of temporary root images uses $q^{W+O(1)}$ requests and additional operations per enlargement. By Lemma~\ref{lem:alternating-closure-release} it returns one complete coset or failure for that scope. Each later visit receives that combined result. Hence a sweep contributes to the work per visit and creates no separate history for each of its successful trials. The number of permanent growth marks along a branch is at most $\log_{D_0}(12v)=O(k_q/x)$. The initial, smoothing, site and final marks together use $O(W)$ further images on that branch.
At each prescription there are at most $q$ possible target names or vertices. Given the answers to previous choices, the algorithm determines the next source choice by fixed rules. The possible histories, including partial ones, therefore number at most $q^{O(W+k_q/x)}$, allowing delimiters for lists. This also bounds the total number of visits times a polynomial in $q$.
Each site stop has at most polynomially many pairwise local objects to compare. The extra computation of Proposition~\ref{prop:alternating-growth-growth} per visit, $q^{O((1+x)^3)}$, is within $q^{O(W)}$.

\textup{(3)}\enspace \emph{Individual calls and total cost.} Before the final table test each presentation has size polynomial in $q$. In particular the old history has only one copy per visible site at the single table stop, and a root sweep is compressed to the direct presentation before new conditions are imposed. Every comparison uses the actual explicit data and generators on its domain, with no extra domain indexed by trials.
The final addressed positions cost $q^{O(t+1)}$ bits, with an absolute exponent, by Lemma~\ref{lem:alternating-encodings-address} and the rational length bounds in the construction. Arity is at most four. By Lemma~\ref{lem:alternating-ports-sizes} this is an absolute polynomial in $N$, so the common $a$ can include all these lengths. Caps are strictly below $Q$ throughout.

The logarithms of the number of requests and of the additional work are bounded by
\begin{equation*}
    O\big((t+1+W)k_q+k_q^2/x\big)=O(K^2/x),
\end{equation*}
by Lemma~\ref{lem:alternating-ports-sizes}. Adding the log time for one small-cap request gives the same order.
\end{proof}

This completes the local comparisons arising from the first nonconstant table. We used two different changes of size. A small neighborhood gave fresh questions with cap at most $q/B$, to which we must apply the outer algorithm again. The completion lists in this chapter led directly to small-cap questions at the fixed threshold $Q$. In the next chapter we account for both kinds of calls, together with the shorter lists of addresses from Chapter~\ref{ch:tests}.
\fi
\space%
\fi

\ifnum\LastChapter>12
\chapter{Recursion on the alternating degree}\label{ch:outer}
\ifoutline\else
Return to the question of Chapter~\ref{ch:axes}. We have a group $G$ on the active set $X$, a coset of allowed maps, and a list $\Omega$ of addresses with colors which we have yet to compare. The quantity that first decreases can depend on the answer to a comparison. For example, we can ask many questions on short sublists of $\Omega$ and use their answers to find a restriction to a proper subgroup of $G$. We can then have the \emph{entire} list $\Omega$ left to compare.

We follow the count of \citet[Section~9 and Appendices~C and~D]{HJSub26}. The two kinds of recursive calls on which we branch will be counted by the size of the pending list and by the cap. At a change of group with the same list, we will resume the pending comparison just once. In particular we have to specify when to ask for the two automorphism groups in the event of a failed comparison.

We will also bound the size of each presentation sent to the small-cap operation of Definition~\ref{def:alternating-ports-exits}. We use this operation for the abelian tables and their attached data as well as for the comparisons on the original action. The same value of $k$ will suffice throughout.
\fi

\section{What to retain on an alphabet}\label{sec:alternating-local}
\ifoutline\else

Suppose the tests of Chapter~\ref{ch:tests} have produced the selected tables on all the alphabets. An isomorphism has to preserve these tables. Before we prescribe the image of any letter, we may decide to retain only a partition from a table. This gives a necessary condition on the maps for the remainder of the comparison. Once we prescribe the image of a letter to obtain a partition, that partition may depend on the chosen point. In that case we will recover the whole table comparison before returning to the parent.

Every local comparison is under all bijections of the alphabets, as in Definition~\ref{def:alternating-palette-local}. We impose the joint sign condition only after computing their cosets.

\begin{proposition}\label{thm:alternating-local-local}
Consider a family of alphabets of size $q$ with their selected tables, including the axes on both sides. Suppose the size of the family is bounded by a fixed absolute power of $N$. Give the colors by their common ranks among the values in the family. Assume the operation of Definition~\ref{def:alternating-ports-exits}. One can assign to each alphabet an explicit structure with fixed tags and provide the full isomorphism cosets and groups between all these structures under unrestricted alphabet bijections, with the following guarantees.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Every isomorphism of the original selected tables carries the assigned structures. A nonconstant table receives a structure excluding some even permutation. The types of constant and nonconstant tables are kept separate.
\item Each assigned structure is a tagged constant, a tagged partition with named or unnamed classes, or a tagged copy of the entire selected table. All have presentations by their actual data and forced records.
\item The construction makes at most $N^{O(1)}$ fresh requests, each with at most $q^2$ active points and cap at most $q/B$. The remaining work, including all small-cap comparisons, takes $2^{O(K^2/x)}$ bit operations. The exponents in the polynomial size and count bounds are absolute.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Choose the structures.} Keep the value of each constant table as a tag and leave its alphabet otherwise unrestricted. Compute the common palette of Lemma~\ref{lem:alternating-palette-pointed} and use Proposition~\ref{prop:alternating-palette-stable} on each nonconstant table. Include the empty-tuple color and the kind of choice in its tag.
A unary coloring gives a partition with named classes and a component equivalence gives one with unnamed classes. If neither is available without pins, take the whole original selected table. This selection is made before any trial of a pin image. It is transported by every true isomorphism. The partition cases exclude some even map by Proposition~\ref{prop:alternating-palette-stable}.
A nonconstant table itself excludes some even map because $q\Ge t+2$ by Lemma~\ref{lem:alternating-ports-sizes}, so $\Alt(q)$ is transitive on ordered injective $t$-tuples.

\textup{(2)}\enspace \emph{Compare all pairs.} The assigned data have the claimed presentations by Lemma~\ref{lem:alternating-encodings-address}. Compare equal tags only. For a constant use all bijections. For a named partition we match corresponding classes according to their names. For an unnamed partition we match them according to size. In each case we allow arbitrary bijections inside the classes, and in the second case also all permutations of classes of equal size. This gives both the test for a match and generators for the full groups. For the whole-table case compute directed comparisons on every needed pair, including both self-comparisons. We describe how to obtain the entire coset with all the pins removed.

Choose a source prefix by Proposition~\ref{prop:alternating-palette-stable}. Try all ordered target images of its letters. We keep the pins of a trial throughout the following comparisons.
\begin{itemize}[leftmargin=1.8em]
\item \emph{Classes.} If both the size and number of the pointed classes are at most $q/B$, the full group on the classes with the pins fixed has cap at most $q/B$. Use a fresh request on the class structure with the full table as its query.
\item \emph{Exact weights.} When there are more than $q/B$ classes, the resulting symmetric weight on triples is the exact-weight input of Proposition~\ref{prop:alternating-dense-dense}.
\item \emph{Scalar comparison.} Use the small valency case of Proposition~\ref{prop:alternating-neighborhoods-anchor} when possible. Otherwise form the columns and apply Lemma~\ref{lem:alternating-scalar-quartets}. For sparse quartets use Proposition~\ref{prop:alternating-decoding-decode}. For dense quartets use Lemma~\ref{lem:alternating-anchor-prune}. At each center consider first the relation on pairs of positive count and then the relation on pairs of excessive count. For each relation test for a graph exit by Proposition~\ref{prop:alternating-neighborhoods-anchor}. When neither test gives an exit, the pruned relation gives the anchored input of Proposition~\ref{prop:alternating-dense-dense}.
\end{itemize}
The decisions using degrees and heavy quartets are invariant under every table isomorphism carrying the previous pins. The relations used for graph exits are chosen as common color rules at all centers. With a true map the corresponding data are transported by Lemma~\ref{lem:alternating-palette-pointed}. One may reject any trial in which the corresponding conditions or named choices fail on the target.
Each of the three cases ends with the entire original table tested and the pins still imposed. A successful trial therefore gives only original isomorphisms. Each such isomorphism occurs in the trial for its images of the prescribed letters. Thus Lemma~\ref{lem:alternating-encodings-union} gives the full table group and coset in this case.

\textup{(3)}\enspace \emph{Time and boundary of recursion.} Only the class comparison with pins and the graph exits give fresh requests. The graph exits include the intermediate degree tests in Lemma~\ref{lem:alternating-anchor-prune}, which are evaluated before any smoothing or growth. The possible initial prefix trials number at most $q^t$ per comparison, and the neighbor procedures make only polynomially many fresh requests per trial.
In the graph cases use Lemma~\ref{lem:alternating-neighborhoods-propagation} and Lemma~\ref{lem:alternating-neighborhoods-component} with the full final color on the actual vertices. In these procedures the reached vertices and all temporary occurrences together use at most $q^2$ active points. The pins can be treated as fixed tags for these tests, by Definition~\ref{def:alternating-palette-local}. The class case uses at most $q$ active points. After the graph exits have been tested, all searches over longer lists lead either to direct checks or to small-cap requests.

By Lemma~\ref{lem:alternating-ports-sizes}, $q^{O(t+1)}$ is an absolute polynomial in $N$. This bounds the number of fresh requests and includes the palette and explicit structure costs per comparison. The sparse and dense procedures take time $2^{O(K^2/x)}$ since $k_q\Le K_g$. Multiplication by the polynomial number of alphabets, pairs and initial pin trials preserves this bound.
\end{proof}

For instance, when the comparison of a connected graph starts at a chosen vertex, its final test is still under a group fixing the root. Removing this condition may leave a group of larger cap. It causes no problem here. We use the returned groups and representatives to describe all maps between the local structures and impose these conditions on the parent by Lemma~\ref{lem:alternating-axes-join}. Only the fresh requests \emph{inside} this computation have to meet the bound $q/B$.
\fi

\section{One step on the current list}\label{sec:alternating-recursion}
\ifoutline\else

The three ways to use the outer algorithm recursively are listed in Table~\ref{tab:outer}. A prefix request is a question about the next slice of a history, as in Definition~\ref{def:alternating-rounds-prefix}. A fresh request starts a new comparison as in Definition~\ref{def:alternating-palette-local}. We count all small-cap comparisons among the operations completed at the current node.

\begin{definition}\label{def:alternating-recursion-start}
Fix bounds on the initial presentation and query lengths by sufficiently large absolute powers of $N$. Call a question of Definition~\ref{def:alternating-ports-instance} within these bounds a \emph{starting question}. The bounds include all the fresh requests of Proposition~\ref{thm:alternating-local-local}, with their active points and address lists. We use a common $a$ in \eqref{eq:axes-scale} large enough for these fixed exponents.
We will obtain fixed exponents for the graph application independently of any later group comparison parameters.

A \emph{strict continuation} has the same active set and original list of positions. It is on a proper subgroup of the source group with its allowed cross in the old coset. It is used only with a proof that the exact original answer is recovered from the one continuation. A failed directed cross entails no further self-comparison within that directed run.
\end{definition}

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llllr@{}}
\toprule
Question & Active set & Pending length & Group condition & Number\\
\midrule
Strict continuation & $X$ & $|\Omega|$ & Proper subgroup of $G$ & $\Le1$\\
Prefix & $X$ & $\Le|\Omega|/\sqrt q$ & Subgroup of $G$ & $N^{O(1)}$\\
Fresh & At most $q^2$ points & $q^{O(t+1)}$ & Cap at most $q/B$ & $N^{O(1)}$\\
\bottomrule
\end{tabular*}
\caption{Recursive questions at a node of factor degree $q$. Group conditions refer to the source after identifying the two copies by the given map.}
\label{tab:outer}
\end{table}

In a directed run we can terminate a comparison immediately on failure. For example, a strict continuation which returns no map may still have a large group preserving the source data. If we need that group, we compare the source with itself at the start of the chain. This single computation suffices for the source group even if failure occurs at the last link.

\begin{lemma}\label{lem:alternating-recursion-step}
For a current directed outer question, assuming the required small-cap operation, one can finish it or reduce it to at most one strict continuation, using also at most $N^{O(1)}$ prefix and fresh requests. A request may use the answers of earlier completed directed computations. The remaining work, including all small-cap comparisons, takes $2^{O(K^2/x)}$ bit operations when the sizes in Definition~\ref{def:alternating-ports-exits} hold and the current description has polynomial length in $N$.
Every prefix request, fresh request and strict continuation has a full literal presentation as in Definition~\ref{def:alternating-ports-instance}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Trivial and small-cap cases.} If the allowed coset is empty, return failure. For an empty list return the old coset. Otherwise pull the target back by the supplied representative. Use Lemma~\ref{lem:alternating-axes-chart} to find the highest large alternating chief factor if one exists.
If none exists, the cap is less than $Q$ and Lemma~\ref{lem:alternating-encodings-address} gives a unary question for Definition~\ref{def:alternating-ports-exits}. Read its answer back to the original points.

\textup{(2)}\enspace \emph{The tests.} With the factor present, add its chart, and run Lemma~\ref{lem:alternating-rounds-round}, obtaining all comparisons on the indicated shorter lists by prefix requests. These retain the old active set. For each request the ordered placements on the chart and the histories restrict the parent group, and the union of the next slices is invariant in that restriction.
If all axes are uniform when the slices are exhausted, apply Lemma~\ref{lem:alternating-rounds-normalize}. Test the agreement of the signs in the indicated coordinates. Failure rules out a solution. On success impose the normalized alphabet maps, which gives one strict continuation.

Write $F$ for the source group of true automorphisms generated from the tests in Lemma~\ref{lem:alternating-rounds-agreement}, and $\pi$ for the action on oriented axes. From the solution set $\cT_0$ of the continuation return
\begin{equation*}
                        \cT_0(F\cap\ker\pi).
\end{equation*}
By the restoration in Lemma~\ref{lem:alternating-rounds-normalize} this is exactly the set sought, including when it is empty.

\textup{(3)}\enspace \emph{A nonconstant pack table.} In the other case the colors of Definition~\ref{def:alternating-tests-pack} are a selected table on the injective ordered $t$-tuples of each axis. At least one is nonconstant. We use the common integer names for the placement classes from Lemma~\ref{lem:alternating-rounds-round}. Use Proposition~\ref{thm:alternating-local-local} to construct and compare the assigned structures, using its fresh requests. A true map carries every pack color by Lemma~\ref{lem:alternating-tests-invariance}.
Hence it must carry the assigned structures. Use Lemma~\ref{lem:alternating-axes-join} to impose those exact local conditions, with the full oriented comparison on $C$.

If there is no compatible cross, the original directed answer is empty. Otherwise some source alphabet has a nonconstant selected table, since constant and nonconstant tags are separate. The assigned structure there excludes some even motion. Lemma~\ref{lem:alternating-axes-chart} gives a lift of this motion, acting trivially on the other alphabets, in the old group. The restriction on the source group is therefore proper. Adjoin to the chart the assigned tags and local structures, with any forced records. This is one strict continuation on the entire original query.
A solution there is a solution in the old group, and every original solution is retained. In particular if we imposed just a partition, we still test the entire original query in the continuation. Return with all initial identifications undone.

\textup{(4)}\enspace \emph{Access to the groups.} All operations on the presentation before and after the requests are polynomial in $N$ and the current presentation length by Proposition~\ref{thm:basics-groups-operations} and the chart construction, apart from the accounted local reductions and small-cap requests. Each such request pays for compressing its returned generators by Definition~\ref{def:alternating-ports-exits}. On undoing each identification we restrict the representative and generators to the original sorts. All auxiliary actions added to the parent were forced by the action on $X$. On success we therefore return a representative and the whole homogeneous source group.
For the smaller questions, a failed entry in a table of comparisons eliminates just that entry. The separately computed homogeneous entries are smaller questions too. None of them requires another strict continuation of the current directed question. The counts follow from Lemma~\ref{lem:alternating-rounds-round} and Proposition~\ref{thm:alternating-local-local}.
\end{proof}
\fi

\section{A common bound on the presentations}\label{sec:outer-lengths}
\ifoutline\else

There is a length issue even along a chain of single continuations. For example, from $b$ points we might add $b^6$ records for a chart. If these records were freely available as inputs for a later chart, a fixed bound on the arity would give little control on the size of the domain. We use the same active set throughout such a chain.

\begin{lemma}\label{lem:alternating-recursion-lengths}
In the computation of a starting question all active domains have size at most $N^2$. Every current presentation, including the group, auxiliary sorts, query and temporary additions at a small-cap request, can be kept within a fixed polynomial in $N$. All comparisons asked of Definition~\ref{def:alternating-ports-exits} have arity at most seven, cap less than $Q$ and a unary query.
Thus a single sufficiently large absolute $a$ accommodates them. This polynomial bound is for each presentation separately. The number of temporary trials of Chapter~\ref{ch:dense} can be much larger.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Bound the changes along a path.} A strict continuation lowers the order of a group acting faithfully on $X$. Along an edge to a prefix request the child group is also a subgroup of the parent on this set, and fresh requests reset the active domain to at most $q^2\Le N^2$ and the cap to at most $q/B$. Neither a prefix nor a strict continuation increases the cap by Lemma~\ref{lem:alternating-encodings-cap}. In particular $q\Le N$ throughout, as the degree of an alternating section is bounded by the cap.
Between fresh requests the active domain stays fixed. There are at most $\log((N^2)!)$ strict drops in that interval by Lemma~\ref{lem:basics-model-restart}. A prefix request strictly shortens a nonempty list. A strict continuation leaves its length unchanged. Thus there are at most $N^{c_0}$ edges to prefix requests in the interval.

\textup{(2)}\enspace \emph{Bound the additions at each change.} For every fresh question the underlying sizes are $q^{O(t+1)}$ with absolute exponents by Proposition~\ref{thm:alternating-local-local}. Each selected arity $t$ is recalculated from the current $q$, so this is $N^{O(1)}$ by Lemma~\ref{lem:alternating-ports-sizes}. We may thus fix the initial powers of $N$, including $c_0$ for the list length, large enough for these bounds before choosing $a$. Prefixes always take subsets of the existing list, so the old length bound and operand bound $L$ persist.
A strict continuation uses precisely that list again. In particular the next chart, even at a different $q$, uses triples and pairs of triples of the \emph{active} $X$. It never takes triples of a longer list of past records. The partial map defining a chart has at most $|X|^6$ input tuples. Its graph has arity seven. The alphabet points output by the chart are bounded by the number of these tuples. The number of axes is at most $\log(|X|!)$ as in Lemma~\ref{lem:alternating-rounds-round}.

Along an edge to a strict continuation or prefix child we can add the data of one chart, names, prescribed ordered placements, part or correspondence data, a selected table on actual alphabets, or an inspected history on old positions. For instance the selected tables over all axes of this chart have at most $\log(|X|!)q^t$ entries. Thus their size bound is independent of the existing accumulated presentation.
The history records use only the old addresses, $m$ test positions, and actual round numbers and values by Lemma~\ref{lem:alternating-rounds-round}. A successful prefix return imposes that history exactly. Further material used to compute the child answer is not installed. The positions of variable arity use the unary records with binary links of Lemma~\ref{lem:alternating-encodings-address}.
All other additions on chart points use the indicated unary or binary relations. The history on the former list can be retained on one record per address with an extra color for each test position.

Fixed tags, relation names and equality classes of literal values can be replaced by matching integers on a comparison, retaining all equality and distinction information. For clarity, let $p(N)$ bound the numbers of points, relation symbols and displayed tuples at the start and the corresponding additions in any one change. If $l$ changes have been made without a fresh request, the resulting counts are at most
\begin{equation*}
             (1+l)p(N)\Le \bigl(1+\log((N^2)!)+N^{c_0}\bigr)p(N).
\end{equation*}
Both sides refer to counts after the temporary data in each change are removed. The indices into the resulting lists have polynomial bit lengths. One may store only nonblank records or write out fixed-arity tables after this count.
Compress each group on its acting points by Proposition~\ref{thm:basics-groups-operations}, retaining the actions on the reported sorts. This costs a fixed polynomial in the accumulated domain and table size. No recursive presentation of a word is needed to describe the returned actions.

\textup{(3)}\enspace \emph{Terminal presentations.} It remains to count the data used temporarily for one small-cap request. There are three cases.
\begin{itemize}[leftmargin=1.8em]
\item \emph{A parent already below the cap.} In the first case of Lemma~\ref{lem:alternating-recursion-step} use the supplied literal group. Each pending address adds one forced point and one binary link per operand. Increasing the number of operands leaves the arity of each link unchanged.
\item \emph{An oriented comparison.} The temporary group of Lemma~\ref{lem:alternating-axes-oriented} still covers the required oriented action. There are at most $\log((N^2)!)$ additional charts on the same $X$. Each graph of the partial decoder of Lemma~\ref{lem:alternating-axes-chart} has arity seven. The queried oriented table can be read on forced records.
\item \emph{A dense local comparison.} The dense procedures of Proposition~\ref{prop:alternating-dense-dense} have arity at most four, size $q^{O(t+1)}$ per request and cap below $Q$. They keep the actual table and auxiliary points, so the full literal group is available even if its action on the vertices alone has a kernel.
\end{itemize}
In every case we supply the whole group of the current relations on its actual points. Each new test is unary after Lemma~\ref{lem:alternating-encodings-address}, and no step requires a comparison under a proper subgroup of the group defined by those relations. This is the common operation of Definition~\ref{def:alternating-ports-exits}.

All length bounds are absolute powers of $N$ at sufficiently large $x$. The constants in the cuts affect only how large $x$ must be for the scale separations. If $N^b$ bounds the resulting bit lengths and point counts, we can take any integer $a\Ge b$, since $N^b\Le2^{aK_g}$. This choice can be made before fixing the constants in $\delta$ and $\eta$ in Definition~\ref{def:alternating-ports-scale}.
\end{proof}
\fi

\section{Counting the calls}\label{sec:outer-outer}
\ifoutline\else

Suppose several strict continuations are followed by an answer below the cap. Each comparison on a smaller list needed for a continuation has already returned by the time we know that the continuation is possible. We count all these comparisons as children of the chain, even when the choice of a later query uses one of their answers.

\begin{theorem}\label{thm:alternating-recursion-outer}
With the small-cap operation of Definition~\ref{def:alternating-ports-exits}, a starting question has a complete deterministic answer in $2^{O(K^2/x)}$ bit operations. The operation is used only at scale $k=aK_g$.
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Contracting the strict continuations.} Consider the tree of invocations of Lemma~\ref{lem:alternating-recursion-step}, with Lemma~\ref{lem:alternating-recursion-lengths} for its domain and length conditions. For the moment suppose each smaller question returns its directed answer. Contract each consecutive chain of strict continuations into one node, attaching all its prefix and fresh requests as children.
Since the chain has only polynomial length, the number of these children per contracted node is $N^{O(1)}$, and the cost besides the children is still $2^{O(K^2/x)}$. The bound on the number of children is a sum over the links of the chain. Each completed request returns one coset or failure, so there is no branching on the individual maps inside a returned coset.

\textup{(2)}\enspace \emph{Depth.} Along a path, consider a fresh request from a group of cap $c$. The new cap is at most $q/B\Le c/B$. Restrictions on other edges cannot increase the cap. If the cap becomes zero the child is terminal. There are thus at most $1+\log N/\log B$ fresh edges. In a segment between them, strict continuations leave the address count unchanged and prefixes shorten the list by factors at least $q^{1/2}\Ge N^{\delta/2}$.
After $i$ prefix edges in that segment, the length is at most $N^{c_0-i\delta/2}$. Thus at most $1+2c_0/\delta$ such edges occur in the segment, including a possible last edge to an empty list. The contracted depth is therefore
\begin{equation*}
    O\big((1+\delta^{-1})(1+K/\log B)\big).
\end{equation*}
These bounds hold for every finite path of successive requests and continuations, regardless of the earlier answers used to make the requests. They prove termination. Induction from the children, then backwards along each strict chain, justifies the directed computations in Lemma~\ref{lem:alternating-recursion-step}.

\textup{(3)}\enspace \emph{Total.} The logarithm of the number of contracted nodes is at most
\begin{equation*}
    O\big(K(1+\delta^{-1})(1+K/\log B)\big)=O(K^2/x).
\end{equation*}
Indeed the contribution with both factors of depth is bounded by
\begin{equation*}
               K^2/(\delta\log B)\Le K^2/x.
\end{equation*}
This also bounds the term $K^2/\log B$ since $\delta\Le1$ for large $x$. The remaining terms sum to $O(Kx^3)$, which is $o(K^2/x)$ by \eqref{eq:axes-window}. Multiplying by the cost per node preserves the claimed bound. For a complete answer include the two directed self-comparisons at the start. This multiplies the upper bound by at most three.
\end{proof}
\fi

\section{The reduction for graphs}\label{sec:alternating-graph}
\ifoutline\else

On the two graphs the only given relation, apart from equality, is adjacency. It will be the pending test in our starting question. We thus need generators only for the full symmetric groups on the vertex sets.

\begin{theorem}\label{thm:alternating-graph-graph}
For two simple graphs with larger order $n\Ge2$, take
\begin{equation*}
    K=\lceil\log(2n+2)\rceil,\qquad N=4n,\qquad
    K_g=\lceil\log(N+2)\rceil,\qquad k=aK_g.
\end{equation*}
Here $a$ is a sufficiently large fixed absolute integer. For a sufficiently large power of two $x$ satisfying $K\Ge2^{C_{\mathrm{out}} x^4}$ with $C_{\mathrm{out}}$ fixed as in Definition~\ref{def:alternating-ports-scale}, use $\eta,\delta\asymp x^{-3}$ as in the outer scale with $\delta\Le a\eta$. Assume the small-cap operation of Definition~\ref{def:alternating-ports-exits} at this $k$ and $x$.
Then deterministic time $2^{O(K^2/x)}$ suffices to decide isomorphism, return a vertex bijection on success and give generators of both full automorphism groups on either outcome.

In every small-cap request we can take the kernel to be the entire group defined by the given relations and the quotient to be trivial. The group has cap below $\lceil N^\delta\rceil$ and satisfies the alternating bound of Definition~\ref{def:basics-model-cuts}. There are at most $2^k$ points and at most $2^k$ bits. The arity is at most seven and the query is an ordinary unary coloring.
\end{theorem}

\begin{proof}
For equal orders take the vertices as active points. The literal presentation has no restrictions beyond the vertex sort, and its group is the whole symmetric group, given for example by adjacent transpositions after numbering the vertices. Identify the two sets by any bijection. For a graph $A$ use the list of all ordered vertex pairs with value
\begin{equation*}
    c_A(u,v)=
       \big(\mathbf 1_{u=v},\mathbf 1_{\{u,v\}\in E(A)}\big).
\end{equation*}
The list is invariant under the allowed group and uses just two coordinates.
The group has cap at most $n$ by Lemma~\ref{lem:alternating-encodings-cap}, the active size is at most $N^2$, and the entire question has fixed polynomial size. It satisfies the starting conditions of Theorem~\ref{thm:alternating-recursion-outer}.

A vertex bijection $g$ solves the question for graphs $A,A'$ exactly when $c_A(u,v)=c_{A'}(gu,gv)$ for all pairs, so precisely when it is a graph isomorphism. With $A'=A$ the same test defines the entire automorphism group. Apply Theorem~\ref{thm:alternating-recursion-outer} to get the complete answer. For unequal orders the cross is empty and the homogeneous questions alone use the same original scale and bounds, including the case of a graph with zero vertices. Its automorphism group is trivial.

The claims on the requests follow from Lemma~\ref{lem:alternating-recursion-lengths} and Definition~\ref{def:alternating-ports-exits}. The defining relations recognize the entire group by the literal presentation. For the map to the trivial group the kernel is therefore recognized by these same relations. At every small-cap request the alternating bound follows from
\begin{equation*}
     \operatorname{cap}(G)\Le \lceil N^\delta\rceil-1<N^\delta\Le 2^{\eta k}.
\end{equation*}
Finally $K\Le K_g\Le K+1$, so this common padding is by a fixed factor.
\end{proof}

The quotient is trivial when we first use this reduction. It need not stay so. For example, to compare the parts of an invariant partition of the domain we could first specify the action on the parts. All lifts of this action must still be compared on the individual points. In the next part we set up this more general comparison, including the case where different sets of points require the same lift on a common set.
\fi
\space%
\fi

\ifnum\LastChapter>13
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{The comparison on a prescribed action}\label{part:comparison}
\chapter{The action on records and paths}\label{ch:readings}
\ifoutline\else
Let $E$ act on two pairs of points. Suppose its only nonidentity element flips both pairs together. We want to match colors on one pair and fix the two points of the other pair. It may be possible to match the colors, and of course we can fix the points. Yet if matching the colors requires the flip, the two tasks are incompatible. We can see the reason by taking the action on the second pair as a quotient. We need a lift of the identity there, and the only such lift is the identity on both pairs.

The same question arises when we specify part of a permutation of a much larger set. We will organize the set in a forest. Each of several comparisons may require its map to agree with the others down to a given level of this forest. We have to find all choices on those levels admitting \emph{simultaneous} lifts. In particular we cannot allow a new choice of lift each time a position is read.

We use the common paths and changes of coordinates of \citet[Section~6 and Appendix~I]{HJSub26}. We first describe the information about the maps which we will use, and then construct the paths. We will be able to arrange that at an affine step the choice of a map in a quotient already prescribes the linear part. This will allow us to use linear equations for many of the remaining choices.
\fi

\section{The two inputs for lifting}\label{sec:interfaces-model}
\ifoutline\else

Theorem~\ref{thm:alternating-graph-graph} leaves a comparison in a group with bounded alternating sections. We still have to deal with its other nonabelian simple sections. When the large ones have been put in a quotient with an order bound, the problem is to compare a string over that quotient. Here we specify the inputs we will use at that stage. A small-cap request by itself need not have the required bounds on its nonalternating sections.

We will use a second version of the lifting problem when comparing coefficients of equations. In both versions we are given the group in which we seek the answer. In the first version we also have relations defining a normal subgroup as their full group on the given letters. In the second version we are given that subgroup by generators and have a bound on the simple sections of the quotient as well.

We use Definition~\ref{def:basics-model-transport} for both homogeneous comparisons and the comparison between the two sides. In particular $ba$ means first $a$, then $b$. Here $k$ denotes the scale at the start of the comparison, and $K$ in a group calculation will denote a kernel. On returning to graphs we will explicitly restore the graph size notation.

\begin{definition}\label{def:interfaces-model-cut}
Fix the scale $k$, speed $x$, constants $D_{\mathrm{cut}},C_{\mathrm{test}}$ and cut parameters of Definition~\ref{def:basics-model-cuts}. In this chapter $a$ in a degree bound denotes an absolute retained degree coefficient. A \emph{retained} permutation domain has size at most $2^{ak}$ with an allowed absolute change in $a$ at a bounded number of constructions. A compact coordinate is a supplied faithful action from $\mathfrak C(k;a,c)$, where $c$ is at most a fixed polynomial in $x$. Here and below the inherited alternating bound is understood in each low class.

The terms fine and medium are as in Table~\ref{tab:cuts}. We will use the following bounds. In the table the kernel over the compact coordinate includes any second low coordinate.
\par\medskip\noindent\begin{minipage}{\linewidth}
\small\centering\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Requirement & Literal input & Generated input\\
\midrule
Kernel over the compact coordinate & Low at $\rho$ & Fine\\
Alphabet at a stationary step & Low at $\alpha$ & Fine\\
Local comparison group & Medium & Fine\\
Extra condition on the compact group & None & Medium\\
\bottomrule
\end{tabular*}
\end{minipage}\par\medskip

The threshold along a path is $u=\alpha$ for the literal input and $u=\gamma$ for the generated input. The word \emph{stationary} refers to a bound on sections of the group acting at a fixed parent. Points in such an alphabet can move. The bound concerns the action on the specified alphabet and gives no faithful retained action for an arbitrary quotient of that group.

The \emph{auxiliary degree} counts the explicit permutation domain on which actual preimages are kept. It can be much larger. If this domain has size $m$, its log size coefficient is $\log(2+m)/k$. A table index in this domain is used in a retained comparison only when its retained alphabet has been specified separately.
\end{definition}

\begin{definition}\label{def:interfaces-model-entry}
There are permitted map groups $E$ on the two original sides and possibly an allowed coset between them. On a side one has a retained faithful action, a normal subgroup $K\triangleleft E$ given on it, and a specified quotient map
\begin{equation*}
    E\longrightarrow G\Le C\times L,\qquad \ker(E\longrightarrow G)=K.
\end{equation*}
Both projected domains are supplied faithfully. The factor $C$ is compact. The query is a string on retained positions in a specified action. We keep the actual incidence data defining these positions. An initial cross-map transports the specified domains, actions and kernels. All restrictions of a quotient are pulled back in full.

In the \emph{literal} input $K$ and $L$ are low at $\rho$. The stipulated local relations on the faithful domain \emph{recognize} the kernel. More precisely, on that domain we require
\begin{equation*}
    K=\Aut(\text{designated sorts, incidences and defining tests}).
\end{equation*}
The right hand side includes every permutation of the given domain passing the tests. We keep all earlier defining tests of the ambient domain. The top at entry is the quotient $G$. Over each admitted top $g$ a single genuine lift $\widetilde g$ of $g$ therefore gives the entire fiber $\widetilde g K$.

Alternatively, take the ordered lists of operands of the defining tests, including all their translates. On each such family use a separate color for each orbit of the kernel. A map preserving each such color preserves every original predicate, since each predicate is constant on these orbits. Normality makes equality of orbit colors equivariant under the whole input group. The defining tests can distinguish the kernel even when arbitrary maps of $E$ do not preserve their colors. We use the following \emph{padded input} convention.

Every defining predicate has a list of absolutely bounded length consisting of actual operands on retained sorts. Decoded letters, admissible maps and chart tests keep their original incidence with these operands. A tuple on which a decoder is verified need not itself be a new retained alphabet. Added query positions are actual output sorts with their given $E$-action. The decoder graph in the kernel is equivariant there and forces their action.

A selected table can have variable arity when each complete input is already an addressed retained entry with its separate ordered coordinate links. Raw enumeration slots keep their actual input addresses. Blank values, private and global copies, their incidence and pending identifications keep their own roles. A pending output equality does not identify two operands in the entering domain.

Separate predicates can be numerous. At large $x$ assume that the initial auxiliary log degree coefficient and the logarithm of the total table length divided by $k$ are at most $2^{x^4}$. If any ordered index or marking words are supplied at entry, each such word has length at most $2^{x^4}$, counting its successive letters. The number of distinct entries is counted in the table length. For instance a family of bounded-arity predicates can have many entries and use no such words. These requirements are in addition to the retained degree and compact order bounds.

Words supplied with the input are data of these addressed predicates. Each moving entry must already have its stipulated retained address and links. There is no pending comparison with a separate private witness for each such word at this entrance. In the application all original defining arities and decoder arities are bounded.

In the \emph{generated} input $C$ is medium, $K$ is fine and we may take $L=1$. If a fine second coordinate is supplied, project onto $C$. The enlarged kernel is an extension of $K$ by a subgroup of the second coordinate and is again fine. A subgroup restriction replaces $K$ by its intersection with the subgroup, namely the kernel of its restricted projection. This case permits an arbitrary supplied retained string action and requires no literal recognition. Its normal kernel is specified by generators only.

The objective in either case is the complete answer in the entering permitted maps, with every required preimage on the original letters.
\end{definition}

The two projections will be used on retained domains. This is automatic for $C$. In the generated case we have already seen how to remove $L$. There is a useful reduction in the literal case even if the given faithful domain for $L$ is larger.

\begin{lemma}\label{lem:interfaces-model-low-cover}
A literal input can be replaced in polynomial time in the input length by one in which the second coordinate acts faithfully on a retained domain. The compact coordinate and its action stay unchanged. The original kernel acts as before and fixes one extra copy of the faithful domain pointwise. The two initial log size coefficients may increase by $O_a(1)$. The supplied word lengths do not increase. Projection of the complete answer gives the complete answer to the original problem.
\end{lemma}

\begin{proof}
Write $X$ for the faithful set of $E$, and $\pi:E\to C$, $\lambda:E\to L$ for the two projections. By Lemma~\ref{lem:basics-groups-supplement} choose $S\Le E$ such that
\begin{equation*}
               \lambda(S)=\lambda(E),\qquad
               S\cap\ker\lambda\text{ is nilpotent}.
\end{equation*}
Then $S$ is low at $\rho$. Indeed a surjection from a subgroup of $S$ onto a nonabelian simple group kills its intersection with this nilpotent kernel. Thus the simple section already occurs in $L$. We have a faithful action of $S$ on $X$.

On two disjoint copies of $X$ take the group
\begin{equation*}
           \widehat E=\{(e,s)\in E\times S:\lambda(e)=\lambda(s)\}.
\end{equation*}
Use the joint map $(e,s)\mapsto(\pi(e),s)$ to $C\times S$. Its kernel is $K\times1$. Keep the old predicates on the first copy and distinguish all points of the second copy by separate unary colors. Together with the distinction between copies these tests recognize exactly the new kernel. Use the old query and the first projection $\widehat E\to E$ for its action, with all old incidences and decoders. No new word is needed. The extra domain and its singleton colors have retained size. They can be supplied by their point indices, adding at most $O_a(1)$ to the initial log size coefficients.

For each generator $e$ of $E$ find one $s\in S$ with the same $\lambda$-image. The resulting pairs and generators of $1\times(S\cap\ker\lambda)$ generate $\widehat E$, by surjectivity on the first coordinate. Use Proposition~\ref{thm:basics-groups-operations} on the given explicit actions for these calculations. The original domain for $L$ is needed only in the preprocessing.

For a cross-comparison first identify the sides by the given map and transport the new copy by the same identification. Every allowed first map has a lift, and success depends only on that first map. Project the answers, including both homogeneous groups, and restore the identification. This returns every original solution.
\end{proof}

In what follows we use this normalization at entry. The extra summand in the size coefficients is absorbed in $O_a(2^{x^4})$. In the terminal graph applications the second group is already trivial.

For example, let $E$ be the affine group on $\F_p$ and let $K$ be its translations. Give $(v,w)$ the color $w-v$. All these colors together recognize $K$, since the images of $(0,w)$ determine every image from that of zero. An affine map of multiplier $\lambda$ multiplies the names of the colors by $\lambda$. It transports the partition into color classes, and over a prescribed multiplier all the maps differ by translations. This is how we will use tests recognizing just the kernel of a projection.

A list of six-tuples used to define a new set of letters gives a different example of padding. If the letters themselves are queried, we include them and their action. On the old points a tuple need only be an input of the relation giving its letter. There may be many tuples for one letter. The letter has a single image, which all its tuples have to give.
\fi

\section{The shared map and its kernels}\label{sec:readings-roles}
\ifoutline\else

Imagine the positions as the leaves of a rooted tree. A map of the tree can be specified by a map on the root followed by bijections on successive sets of children. In a permutation group on the leaves we already know some tuples of such bijections which are allowed, for instance those induced by the generators. To work back from the root we must keep track of which tuples occur. We specify the local data before giving the construction of the tree.

\begin{definition}\label{def:interfaces-model-roles}
Present an original family of positions by a rooted forest of height $H$. It may use several leaves to represent a position. At height zero the root names move by the higher action, called the \emph{top}. Children at a level over an occupied parent are of one of two kinds.
\begin{itemize}[leftmargin=1.8em]
\item A stationary alphabet carries the whole bijection of its letters. Its automorphism group at a fixed parent is stationary at the chosen cut.
\item An affine alphabet is a prime-field vector space. Its transport is $v\mapsto Lv+t$. The transported linear part is specified by the top and the indicated parent data. At top identity and a fixed parent the linear part is identity, so the remaining action is by translations. Once source and destination of one actual child are prescribed, $t$ is determined by $L$.
\end{itemize}
Each occurrence of a position designates its ancestor path with the ordered incidences. A \emph{decorated path} retains the actual whole maps down the path. For stationary alphabets this specifies all child images. For affine alphabets it specifies the prescribed linear part and the image of the indicated child. All isomorphic copies have actual interpretation maps on the original letters.

A \emph{role} specifies an occurrence and what is to be read there. For example, at one parent we can ask for the image of a given child or for the whole action on the child alphabet. An \emph{address} consists of an occupied path endpoint and the required qualifiers, including its original sort. A fixed number of additional retained descriptors can occur. They are genuine endpoints, incidences, sibling indices, or coefficient and frame labels. A bare address does not list the possible values of an alphabet map. Different addressed occurrences have different slots even when their queried colors are identical.

Through height $s$ the shared data are the full action on the designated reference forest down to that height, including ancestors. A prefix ending at an earlier parent carries the corresponding restriction. We count these parent sets on the original forest. An auxiliary copy of a comparison does not enlarge this set of active parents.
\end{definition}

In a comparison we may have already imposed an equation on one of the maps. If we temporarily drop that equation, the set of maps increases. We use a second group to say precisely which restrictions we keep. In particular we must distinguish the kernel that fixes all the shared data from the one that just fixes the top.

\begin{definition}\label{def:interfaces-model-system}
Use $\Gamma$ for the actual permitted maps after the restrictions already imposed. Its shared map and top have the form
\begin{equation*}
    \Gamma \xrightarrow{\ h\ } \Lambda \longrightarrow G,\qquad
    \nu:\Gamma\longrightarrow G.
\end{equation*}
Use the same letters for maps on each side and between the sides, writing the kernels on a homogeneous side. The top at a particular call can include stipulated projected maps at fixed positions. It always retains the original compact coordinate, denoted by $c$ when taking a value there.

Here $\nu$ is the composition of the two displayed arrows. The shared map includes the entire top, all shared paths through $s$, and every additional map already required to be common.

In a literal computation keep a second group of maps $\Gamma^\circ$ on the same actual comparison, called its \emph{literal envelope}. It contains $\Gamma$ and has the same attained top image. Its shared image may be larger. Its kernel at the top is recognized by the actual relations with their interpretations and any already completed witness conditions. These conditions require the existence of the maps already asked for in earlier comparisons. At any admitted top it uses a true lift and this entire top-identity kernel. In particular it is equivariant under true transports. In a generated computation take $\Gamma^\circ=\Gamma$.

We also write $h$ and $\nu$ for the shared and top maps on $\Gamma^\circ$. Their restrictions to $\Gamma$ are the maps above. We compare shared values in the same ambient space. On a homogeneous side write
\begin{equation*}
    V=\ker(\nu|_\Gamma),\quad T=\ker(\nu|_{\Gamma^\circ}),\quad A_0=\ker(h|_\Gamma),
    \quad B=\ker(h|_{\Gamma^\circ}).
\end{equation*}
Thus $A_0\Le V\Le T$, $A_0\Le B\Le T$, and $V\cap B=A_0$. For $a\in\Gamma$ the four fibers are
\begin{equation*}
    \begin{array}{c|cc}
     & \nu=\nu(a) & h=h(a)\\ \hline
     \Gamma & aV & aA_0\\
     \Gamma^\circ & aT & aB.
    \end{array}
\end{equation*}
For example, witnesses in the envelope agreeing just on their top can differ by an arbitrary element of $T$. After agreement of the whole shared map their difference belongs to $B$. The same notation is used with auxiliary copies, always on the actual group at the stated moment.

We use the term \emph{pure translation} when $B$ acts by translations on the coefficients being tested. At such an entrance we also require every additional common value to be determined by the whole top and the original shared paths. If a mark awaits a comparison in an enclosing problem we keep it outside this shared map.

A literal computation can keep an ordered list of affine point conditions on \emph{one designated reference}, the copy used to supply the common values. Each condition requires a specified affine action to carry one prescribed point to another. The domain of a condition is the group left by its predecessors, with its own recorded projections. The envelope omits those point conditions only.

Earlier literal predicates, actual incidences, completed projections with their witness conditions, attained top and all stipulated narrowings remain. Imposing this ordered list on the envelope recovers the true comparison. This last statement is on the designated joint observations of the comparison. It does not identify the two shared images before imposing the conditions.
\end{definition}

Here is a small example in which all four kernels have different orders. Let $\Gamma^\circ$ be the translations on $\F_p^4$ with translation vector $(r,s,t,u)$. Let $\Gamma$ require $t=u=0$, a point condition on the last two coordinates. Use the trivial top and share the value of $r$. Then $T$ is the full translation group, $B$ is given by $r=0$, $V$ has free coordinates $r,s$, and $A_0$ has just $s$. If we also share $t$, the shared images differ in the two groups, even though their images at the top are the same.
\fi

\section{Reading a map at one or more positions}\label{sec:readings-reading}
\ifoutline\else

Suppose the point at $i$ has children in an alphabet $X_i$. We can follow the image of one specified letter, or keep the entire bijection $X_i\to X_{ai}$. The second observation still uses just the alphabet $X_i$ at the source. For instance the observation for two alphabets of size $b$ can be represented on $2b$ points even when there are $(b!)^2$ possible maps.

\begin{definition}\label{def:interfaces-model-reading}
A reading records a source occurrence, its actual destination, the relevant top, the specified paths with decorations, and the required local maps $x_i$. A pair reading takes the two occurrences together in the same map. We include all roles and their types. A reading used as an action is compatible with composition. Writing $x_i(a)$ for the induced map between the indicated alphabets, we have
\begin{equation*}
    x_i(ba)=x_{ai}(b)x_i(a).
\end{equation*}
In particular $x_i$ gives a homomorphism on the stabilizer of $i$. A scalar read from an affine map can instead be a value of a function of these observations.

At a fixed source and destination, identify the corresponding alphabets using one actual transport when available. A \emph{fixed-role table} carries the complete maps at this reading, together with the projected subgroup and coset of higher maps. On a stationary alphabet keep its actual permutation action.

For a prescribed affine child and its image use the common linear part. Extra linear readings use their specified generating maps and preimage kernels, with a separate faithful representation when required for a cost bound. We do not index a permutation domain by all possible values of a whole map.

A \emph{legal table} is a subgroupoid of the actual map table on occurrences. Thus it contains the identity at each occurrence, is closed under inverses and composition, and between two occurrences with legal maps it specifies a full coset between the two legal automorphism groups. The table may separate previously connected classes. In computing a restriction, every new entry is intersected with its old permitted entry.
\end{definition}

The formula for composition explains why we record destinations. For example, suppose $a$ interchanges the two copies of an alphabet and $b$ applies a permutation only in the second copy. On the first copy $ba$ uses that permutation. Looking up the first copy for both operations would miss it.

\begin{definition}\label{def:interfaces-model-joint}
At a role that will be used, retain the true projected action on its whole reading. At a pair that will be used, retain the simultaneous true projection on its two readings. In particular retain the pair of one local endpoint with each designated shared path and with every extra shared reading. In a test on a coefficient this includes the two indicated endpoints of the test before the new pin is imposed.

A \emph{narrowing} on one such observation requires the envelope reading to be attained by the true maps there. Always include the same higher map in that projection and specify the occurrence move. A bounded observation may have several operands. If it is narrowed as a whole, that projection uses one common true lift. Individual projections do not certify the projection on a larger observation. To restrict the entire group use the table on all transported sources. For one prescribed move work in its stabilizer coset.

For a fixed decorated role $i$, let $F_i$ be the true automorphism image there including the specified top. After narrowing the envelope image there is the same. Write $A_i,B_i$ for the images of $A_0,B$ on that role. We use this notation where shared identity fixes the role and its higher path. It follows that
\begin{equation*}
    A_i\Le B_i,\qquad A_i\triangleleft F_i,\qquad B_i\triangleleft F_i.
\end{equation*}
Indeed the stabilizers at $i$ in the two groups both project onto $F_i$, and each image is normal using its own source group. No normality of $A_0$ in $\Gamma^\circ$ is required. In forming $A_i$, first take the kernel of the \emph{entire} shared map in $\Gamma$, then project. A local image with trivial displayed part of the shared map may still require a lift moving a path outside that display.

Return to the two pairs at the start of the chapter. Take $\Gamma$ to be the group flipping them together. This time let the top be trivial and $h$ be the action on the first pair. At a role displaying just the second pair the nontrivial flip occurs at top identity. Yet $A_i=1$, since fixing the first pair pointwise forces both pairs fixed.
\end{definition}

Even asking for all pairs need not determine a triple. On three pairs of points allow the choices of flips
\begin{equation*}
             (e_1,e_2,e_3)\in\F_2^3,\qquad e_1+e_2+e_3=0 .
\end{equation*}
Any two choices are possible, and all three choices equal to one are impossible. Narrowings on pairs say exactly which pairs lift. Recovering larger projections from pairs needs a separate argument.
\fi

\section{The comparisons on a path}\label{sec:readings-task}
\ifoutline\else

There are three ways we will use the data. We can impose a table of allowed maps at each position. We can impose affine equations on the maps. We can also have several affine equations whose linear parts are required to come from the same earlier map. This last requirement arises when two children refer to the same parent.

\begin{definition}\label{def:interfaces-model-task}
An active list $I$ uses the designated positions at this height, retaining all its indicated roles even if a later group restriction splits the list into orbits. Include blanks explicitly when needed. Each operation asks for both homogeneous answers and every allowed comparison between the two sides.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Local maps.} At each occurrence require its actual tuple $(g,i\mapsto i',x_i)$ to be legal. Here $g$ is the top value. A comparison of colors is included by requiring the transported terminal colors to agree. An extra one-letter stationary step is allowed for this convention.
\item \emph{Affine point conditions.} Use chosen origins on the two sides. On the transported coefficient spaces over one prime field $\F_p$ the action is
\begin{equation*}
    v\longmapsto m(a)v+d(a),\qquad
    d(ba)=d(b)+m(b)d(a).
\end{equation*}
In this formula $a$ denotes the full map being tested and $m$ includes permutation of the summands. Require $d=0$ for the specified origins. In a \emph{translation} (or \emph{pure translation}) call $m(B)=1$ on the coefficient space now being compared. Thus $d|_B$ is additive. Its image can be larger than $d(A_0)$. In a general affine call the true kernel can act nontrivially. Multiple primes are processed successively on the attained restrictions.
\item \emph{Shared linear maps.} For occurrences $(i,j)$ with a displayed immediate sibling $j$, the linear part for all $j$ at $i$ is read from one common tuple $(g,i\mapsto i',x_i)$. The offset may additionally use the indicated map at $(i,j)$. The tuple at $i$ is shared across all its incidences. A test specifying the common map is not a prescription of an independent offset witness.
\end{enumerate}
Only the affine actions arising from actual path comparisons, stationary normal sections and their retained coefficient operations are needed. In particular an arbitrary new unbounded-support linear functional is not an extra literal operand.
\end{definition}

Decorations serve a group theoretic purpose. A point stabilizer can fail to be normal, and can even be a maximal subgroup with trivial normal core. In the kernel of the top we can get a chain of normal steps by fixing the whole map whenever we pass a stationary alphabet.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:interfaces-model-kernel-order}
In the kernel of the top, the subgroup fixing a decorated path is subnormal, meaning that it is reached by a chain of subgroups each normal in the preceding one. The same holds if one next takes the kernel on a designated stationary reading or its indicated linear image at that path. This conclusion persists for intersections of such fixed lists, restrictions to subgroups, and images under homomorphisms.
\end{lemma}

\begin{proof}
Order the requirements along the path. Once the parent and its preceding readings are fixed, identity on its stationary alphabet is a kernel of a permutation action. At an affine parent the remaining action is by translations. These act freely unless trivial, so fixing one child is the translation kernel. At a fixed decorated endpoint a further map requirement of the stated kind is another kernel. Each subgroup is therefore normal in its predecessor.

Intersection with a subgroup preserves this chain of normalities. If $U,W$ are subnormal in $H$, intersect a chain from $H$ to $U$ with $W$ and concatenate with a chain from $H$ to $W$. This proves the finite intersection claim. A homomorphism sends each normal step to a normal step on its image. This argument does not apply to an arbitrary point stabilizer on a stationary alphabet.
\end{proof}

For example, in the natural action of $\Sym(3)$ the stabilizer of one point has order two. It lies in no intermediate proper subgroup and is not normal. Fixing the full alphabet gives the trivial subgroup in one normal step.
\fi

\section{Testing the maps on a bounded list of operands}\label{sec:interfaces-records}
\ifoutline\else

We use two constructions from \citet[Appendix~J]{HJSub26} for tests at an occurrence. In one we color short tuples in the alphabet. We will use this for a subgroup of automorphisms of a classical simple group $S$. The letters at which we observe $S$ are themselves subgroups of $S$. In the other we form one record of several observations, keeping each of the alphabets on which they are made.

We give the numerical bound we will need in Chapter~\ref{ch:series}. There the subgroup to be tested will meet every prescribed outer class. The small order of the subgroup will allow us to use a base of bounded length even when the ranks of the classical groups are unbounded.

\begin{lemma}\label{lem:interfaces-records-bases}
Let $S$ be a simple classical group as in Definition~\ref{def:basics-classical-models}, with form parameter $q$ (matrix field of order $q^2$ in the unitary case). Exclude the alternating simple groups, the two-dimensional linear groups and $\PSp_4(3)$. Let
\begin{equation*}
    S\Le F\Le\Aut(S),\qquad W\Le F,\qquad |W|\Le q^{12}.
\end{equation*}
A base for $W$ is an ordered tuple with trivial pointwise stabilizer in $W$. On a supplied $F$-invariant set of subgroups of $S$ containing the conjugacy class under $S$ of a proper nonidentity subgroup, $W$ has a base of length at most $21$ in this orbit. Membership of a permutation of the entire set in the induced $W$-action is equivalent to preserving each $W$-orbit color on ordered tuples of length $22$. The base and the orbit colors are computable in polynomial time in the size of the supplied set and the permutation data.
\end{lemma}

\begin{proof}
Let $\Delta$ be that inner orbit. If $w\in W$ does not preserve it setwise, it has no fixed point on $\Delta$, since $w$ carries inner orbits to inner orbits. If it does preserve it, then $D=\langle S,w\rangle$ acts transitively there. The $S$-action is nontrivial since a proper nonidentity subgroup of $S$ is not normal, and is faithful by simplicity. The kernel for $D$ therefore centralizes $S$ and is trivial, since an automorphism of $S$ centralizing all inner automorphisms fixes every element.

Let $P$ be a point stabilizer in $D$ and $R$ a maximal proper subgroup containing $P$. As $SP=D$, $R$ does not contain $S$. The action on $D/R$ is again faithful by the same argument, and is primitive. The maximal subgroup $R$ is self-normalizing, since it is not normal. Hence the action on $D/R$ is the action on the conjugates of $R$. The projection $D/P\to D/R$ has equal fibers. Every fixed point upstairs maps to a fixed point downstairs, so
\begin{equation*}
    \frac{|\operatorname{Fix}_{D/P}(w)|}{[D:P]}
    \ \Le\ \frac{[R:P]\,|\operatorname{Fix}_{D/R}(w)|}{[D:P]}
    \ =\ \frac{|\operatorname{Fix}_{D/R}(w)|}{[D:R]}.
\end{equation*}
The fixed-point ratio estimate of Liebeck and Saxl as recorded by \citet[Theorem~2.3]{GK00} applies to this almost simple group with socle $S$. Thus a nonidentity $w$ fixes at most the fraction $4/(3q)$ of $\Delta$. For $21$ independent uniform choices with repetition, the probability that any nonidentity $w$ fixes all the points is at most
\begin{equation*}
    (|W|-1)\bigg(\frac{4}{3q}\bigg)^{21}
     \Le q^{12}\bigg(\frac{4}{3q}\bigg)^{21}
     \Le \frac{2^{33}}{3^{21}}<1 .
\end{equation*}
A base therefore exists and can be found by deterministic tuple enumeration and stabilizer tests. When $W=1$ any single point suffices.

Let $B$ be a base padded by repetitions if needed. A color-preserving permutation agrees with some member of $W$ on $(B,y)$ for every $y$, and the member agreeing on $B$ is unique. Thus it agrees with one member on the whole set. The converse is immediate. Compute all colors by orbit traversal on the fixed tuple power.
\end{proof}

For an equation on different alphabets a more direct construction is possible. Suppose the equation says that $z=f(x,y)$ for two readings $x,y$, and $z$ is a third reading. We can require the equation on one record carrying all three readings, and require the value in each of its three places to be the one at the original operand. The advantage is that we can use the same operand in many equations without changing its alphabet.

\begin{definition}\label{def:interfaces-records-packet}
A \emph{clause} is one specified condition on a bounded list of addressed operands and their indicated readings. Instances are transported, including their occurrence and copy labels. An operand can carry a whole permutation between designated alphabets. A \emph{packet} for a clause is the ordered list of its operands with the actual incidences and the kind of reading (the \emph{mode}) at each one.

Its bare destination is determined by the destinations of the operands. Its alphabet is the disjoint union of the indicated old alphabets, tagged by ordinal and mode. An occurrence of an already addressed relation can retain all its ordered links by separate incidences to its operands.

When an address is transported, a packet asks for the indicated joint images at that address. An alternative reading of the same output uses its own actual packet, with equality on the specified overlap. The carrier of a whole permutation is its original tagged alphabet. For instance a packet reading maps on $X$ and $Y$ carries the two maps on
\begin{equation*}
    (\{1\}\times X)\ \sqcup\ (\{2\}\times Y).
\end{equation*}
Testing equality after an identification of $X$ with $Y$ uses these two tagged sets, even if the two operands happen to use the same alphabet. A requirement of identity on one operand concerns just its part of the packet.
\end{definition}

\begin{lemma}\label{lem:interfaces-records-recognition}
On either homogeneous side, replacing each clause by its packet test and the individual incidences with the old operands gives exactly the original action on those operands, with a unique compatible extension. The construction commutes with transport, including the transport of simultaneous projections. An optional test for equality of two readings needs just their ordered union with the overlap specified.
\end{lemma}

\begin{proof}
Adjoin one record for each occurrence of the clause in its transported family. For an old solution the ordered operand images determine the record image. They also give the map on the tagged disjoint union. Require each incidence to agree on both its endpoint and its entire specified map. The packet test on this map is exactly the old predicate, so every old solution extends.

Conversely, the incidences force the record image and its map from the proposed old images. The packet test therefore enforces the original clause. Occurrences with identical operand values but different addresses or modes retain their distinguishing labels. This proves uniqueness. The same proof with two lists uses a single candidate for the ordered union and hence preserves joint projections. A simultaneous projection cannot in general be replaced by a product of its separate images.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:interfaces-records-input-addresses}
In the padded input, a packet for an original defining clause, its ordered incidences or an original comparison of two readings has a bounded list of retained address descriptors. Its bare orbit has log size $O_a(k)$, also before any pending output comparison is imposed. This statement includes an entry of a variable-arity selected table supplied with its separate ordered links.
\end{lemma}

\begin{proof}
An ordinary predicate has bounded arity by the input condition. This condition is preserved by a fixed number of bounded-length chart decoders. For instance a tuple-color test from Lemma~\ref{lem:interfaces-records-bases} on letters given by six-coordinate decoders uses at most $6\cdot22$ old coordinates in that one test. Tests at different stages are separate predicates. One does not recursively substitute every earlier defining clause into a later predicate.

For a selected entry, the entry itself is already a retained position. Its $j$-th link uses this one entry and the indicated $j$-th endpoint. Every link uses the same entry in a proposed map. A separate slot or output position is counted as another operand, even if eventually identified with an earlier one.

This argument applies to every raw record before any deletion of inactive outputs. The role, the ordinal of a link and any fixed names are transported as specified. They do not contribute new choices of destination. The number of descriptors in one scope or in two such scopes is bounded absolutely. Each has at most $2^{O_a(k)}$ possible destinations, so successive stabilizers give the claimed log bound.
\end{proof}
\fi

\section{Building the levels from the bottom up}\label{sec:interfaces-paths}
\ifoutline\else

We now construct the forest. Take one transitive family of positions of the original action. All positions in one orbit of the original kernel will be below the same root. We first seek a single stationary alphabet containing the given position and as many others as possible. We will see that this is well defined. If we still have more than one such alphabet in the orbit, we will obtain a vector space in the next step.

In this construction $E,K$ always refer to the original group and kernel or their induced images. We keep the forest even after passing to a subgroup. Use the parameters of Definition~\ref{def:interfaces-model-cut} and take $k$ above a sufficiently large fixed polynomial in $2+x$. As in Definition~\ref{def:basics-residual-cut}, require a polynomial time comparison of a given log order with $D_{\mathrm{cut}}u^2k^2$. In particular $u\Ge\eta$, and uniformly as $k$ grows we have
\begin{equation*}
   k\log(2+k)=o(u^2k^2).
\end{equation*}
Indeed $u^{-1}=O(x^3)$ and we can take the degree of the polynomial greater than six.

\begin{lemma}\label{lem:interfaces-paths-stationary}
Work on one transitive orbit of $E$, or on a quotient by an invariant equivalence on that orbit. Write $K$ for the image of the original normal kernel. Among the $E$-invariant equivalences refining the $K$-orbit relation there is a greatest one for which every class stabilizer in $E$ induces a low group at $u$ on the class. It is computable in polynomial time on the given domains.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Testing the actions.} The alternating exclusion holds on $E$. For the compact factor, an alternating section of degree above $2^{\eta k}$ would have order larger than $2^{c k^2}$ since $\eta\asymp x^{-3}$, $c=x^{O(1)}$ and $k$ is above a sufficiently large polynomial in $x$. The other factors satisfy the exclusion by hypothesis. A simple section of an extension is a section of the kernel or of the quotient. Indeed, in a subgroup mapping onto the simple group the image of its intersection with the kernel is normal, hence trivial or full. Thus the exclusion persists on induced actions.

With this exclusion it suffices to inspect the orders of nonalternating simple composition factors. Indeed a nonalternating section inside a nonalternating simple factor has no larger order. A nonalternating nonabelian simple section $S$ inside an alternating factor of degree $b$ has $\mu(S)\Le b$. To see this, take a subgroup mapping onto $S$, stabilize the $b$ points successively and use the first step where the image becomes proper. Its index in $S$ is at most the point-orbit size. Hence
\begin{equation*}
    \log |S|\Le D_{\mathrm{cut}}(\log b)^2\Le D_{\mathrm{cut}}\eta^2 k^2\Le D_{\mathrm{cut}}u^2 k^2,
\end{equation*}
by Definition~\ref{def:basics-model-cuts}. The extension argument then proves the assertion for a composition series. The group and factor tests use Proposition~\ref{thm:basics-groups-operations}.

\textup{(2)}\enspace \emph{Joining classes.} An invariant refinement of a successful equivalence is successful by restriction. For a join of two successful relations, connect all pairs belonging to a class of either. Let $B$ be a component and $v\in B$. In the stabilizer of $v$, fix the successive distance balls about $v$ pointwise. The pointwise stabilizer of a ball preserves each class of either relation meeting the ball. Its action on the next ball is a subgroup of a product of the indicated low actions, since those classes cover the next shell. The kernel of the final restriction fixes $B$ pointwise. Taking extensions shows that $E_v$ induces a low group on $B$.

Write $E_B,K_B$ for setwise stabilizers. Since $B$ lies in a single $K$-orbit, any element of $E_B$ sends $v$ to some $zv$, $z\in K$. This $z$ preserves $B$, as the translates of $B$ partition the orbit. Thus $E_B=K_B E_v$. Here $K_B=K\cap E_B$ is normal in $E_B$ and is low by the hypothesis on the original kernel. Modulo its image on $B$ the class action is a quotient of the action of $E_v$ there. Thus the full action of $E_B$ on $B$ is low.

\textup{(3)}\enspace \emph{Constructing the relation.} For each pair of points lying in a common $K$-orbit take the equivalence generated by its $E$-translates, test its class actions and join all successes. Every admissible relation is included by the refinement property. Orbits of pairs and connected components are polynomial on the retained domain.
\end{proof}

Suppose the greatest equivalence just found has more than one class in each $K$-orbit. A next level inside a kernel orbit must have a group above the cutoff. At the same time it must admit a low transitive normal subgroup. These two requirements rule out every primitive case with nonabelian socle.

\begin{lemma}\label{lem:interfaces-paths-primitive}
If the greatest stationary equivalence is strictly finer than the $K$-orbit relation, take a minimal strictly coarser invariant relation inside that orbit relation. In each new class the action on its stationary children has the form
\begin{equation*}
    G_w=V\rtimes C_1,\qquad N_w=V\rtimes M,\qquad
       V=\F_p^d,\quad M\triangleleft C_1\Le\GL(V).
\end{equation*}
Here $G_w$ and $N_w$ are the images of the new class stabilizers in $E$ and $K$, respectively. The first is primitive and above the $u$ cut, the second transitive and low, and $C_1$ is irreducible.
\end{lemma}

\begin{proof}
The next relation can again be found by adjoining a pair and testing minimality. Indeed every strict coarsening contains the relation obtained by adjoining one of its new pairs and taking invariant equivalence closure. A nontrivial intermediate system of imprimitivity in one new class would transport to all classes, contrary to minimality. The stabilizer in $K$ is transitive by the same block argument as in Lemma~\ref{lem:interfaces-paths-stationary}. The kernel on the stationary children restricts on their union to a subgroup of the product of their low actions. A low induced action on these children would make the enlarged relation stationary. Thus $G_w$ is above the cut.

Let $m$ be the number of children. Every nontrivial normal subgroup of a faithful primitive group is transitive, by its orbit partition. Suppose a minimal normal subgroup $R$ is a product of $b$ copies of a nonabelian simple group $S$. Then $R\Le N_w$ or $[R,N_w]=1$. In the second case a permutation centralizing a transitive group is determined by its value at one point, so $|R|\Le m$. In either case $S$ is low. Here $\log m\Le ak$ is smaller than the order cutoff at the stated floor.

Let $H$ be a point stabilizer in the transitive $R$. Apply Lemma~\ref{lem:two-projections} to $H\Le R$. No pure factor can lie in $H$, by normality in $R$ and faithfulness. Hence every $D_i$ in that lemma is proper by perfection of $S$. Thus \eqref{eq:projections} gives
\begin{equation*}
       2^b\Le \prod_{i=1}^b [S:D_i]\Le[R:H]^2=m^2.
\end{equation*}
This argument includes diagonal stabilizers, where each individual projection of $H$ can be onto.

The centralizer of $R$ in $G_w$ has size at most $m$, and the group modulo this centralizer embeds in
\begin{equation*}
    \Aut(S)^b\rtimes\Sym(b).
\end{equation*}
The outer group is solvable by the finite simple group facts (see Lemma~\ref{lem:basics-classical-outer}). As $b\Le 2\log m$, the log order of the last symmetric group is $O_a(k\log(2+k))$, below the path cutoff. Hence $G_w$ would be low, a contradiction.

We obtain a transitive elementary abelian minimal normal subgroup $V$. Its action is regular, since a point stabilizer in a transitive abelian group is the kernel. A permutation commuting with it is a translation, so $C_{\Sym(m)}(V)=V$. Hence $V$ is the unique minimal normal subgroup and lies in $N_w$. Choose an origin.

Point stabilizers give the asserted decompositions and normality of $M$. A proper nonzero $C_1$-invariant subspace would supply an invariant block system. This proves irreducibility. All constructions use the primitive action, its minimal normal subgroup and elementary coordinates, available by Proposition~\ref{thm:basics-groups-operations}.
\end{proof}
\fi

\section{The linear ambiguity at a parent}\label{sec:readings-commutant}
\ifoutline\else

In the previous lemma the top determines a coset of linear parts at $w$, with ambiguity $M$. In order to specify a linear part from the top, we will use vectors with trivial stabilizer in $M$. Here we show that we can find such vectors by looking at the multiplicities of simple modules. We will also need the product of the orders of the groups $M$ along one path.

\begin{lemma}\label{lem:interfaces-paths-commutant}
On the successive affine levels of one original path,
\begin{equation*}
    \begin{gathered}
        \sum d\log p\Le ak,\quad d^2\log p>D_{\mathrm{cut}}u^2 k^2,\\
        \#\{\text{affine levels}\}=O_a(1/u),\quad \log p=O_a(u^{-2}),\quad \sum\log|M|=O_a(u^{-2}).
    \end{gathered}
\end{equation*}
At each level $M$ has a free orbit of vectors. These statements hold for $k$ above a fixed polynomial in $2+x$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The number of levels.} Each direction consumes $\log|V|=d\log p$ in log degree. The product of all child counts on the path is bounded by the transitive family size. The order gap of Lemma~\ref{lem:interfaces-paths-primitive} must occur in $C_1$, so $d^2\log p$ is above the cutoff. It follows that each $d\log p$ is $\Omega_a(uk)$ and that
\begin{equation*}
    \log p=\frac{(d\log p)^2}{d^2\log p}=O_a(u^{-2}).
\end{equation*}

\textup{(2)}\enspace \emph{The commuting actions.} The irreducible $C_1$ has trivial normal $p$-core, since a nonzero module of a $p$-group in characteristic $p$ has a nonzero fixed vector and the normal core has an invariant fixed space. By the index part of Lemma~\ref{lem:basics-linear-components}, in $C_1$ there is a normal central product of defining-characteristic quasisimple components with log index
\begin{equation*}
    O(d\log(2+d)+d\log p)=O_a(k\log(2+k)).
\end{equation*}
Retain the product $R$ of the components whose simple quotients are above the path cutoff. It is normal and nontrivial. Indeed all omitted components and the small-index remainder are low. Since $M$ is low, its intersection with $R$ maps trivially to each retained simple quotient. Indeed that image is normal in the simple group and a full image is excluded by the cutoff. It follows that $[M,R]\Le Z(R)$, and a central commutator with a fixed element of $M$ is a homomorphism on the perfect group $R$. Consequently $M$ centralizes $R$.

\textup{(3)}\enspace \emph{Counting the multiplicities.} The restriction of $V$ to $R$ is semisimple. The sum of its simple $R$-submodules is invariant under $C_1$ and nonzero, and the isotypic spaces form one orbit by irreducibility. On every simple type the image of $R$ is above the cutoff. Otherwise by transitivity all the images would be low, and their product would contain the faithful action of $R$. For a type write $b_i$ for its multiplicity, $\F_{p^{f_i}}$ for its commuting field and $m_i$ for its simple dimension over that field. Put $v_i=b_i f_i m_i\log p$. We have
\begin{equation*}
    f_i m_i^2 \log p> D_{\mathrm{cut}}u^2k^2,\qquad \log |M|\Le \sum_i f_i b_i^2\log p
    \Le \frac{\sum_i v_i^2}{D_{\mathrm{cut}}u^2k^2}.
\end{equation*}
The first inequality compares the image on one simple copy with its general linear group. For the second, the commutant on the $i$-th isotypic space is $\Mat_{b_i}(\F_{p^{f_i}})$. Its units act on the multiplicities as $\GL_{b_i}(p^{f_i})$, and
\begin{equation*}
    f_i b_i^2\log p=\frac{v_i^2}{f_i m_i^2\log p}.
\end{equation*}
Across all levels together the $v_i$ sum to $\sum d\log p\Le ak$. Hence the sum of their squares is at most $a^2 k^2$, proving the required bound without a further factor for the number of levels.

\textup{(4)}\enspace \emph{A vector with trivial stabilizer.} In fact the whole group of invertible maps commuting with $R$ has a free orbit. For each type,
\begin{equation*}
             \frac{m_i}{b_i}
                =\frac{f_i m_i^2\log p}{v_i}
                >\frac{D_{\mathrm{cut}}}{a}u^2k>1 .
\end{equation*}
Identify the $b_i$ copies of one simple module and choose the components of a vector in them to be linearly independent over the commuting field. If a multiplicity matrix fixes this vector, every row is forced to be the corresponding row of the identity matrix. Doing this on all types gives the assertion, and in particular a free orbit for $M$. We can find all the free $M$-orbits by traversal on the actual vector set and comparison of the orbit sizes with $|M|$.
\end{proof}
\fi

\section{Displaying the affine coordinates}\label{sec:readings-paths}
\ifoutline\else

Suppose for a moment that we had a whole group of linear parts $M$ at one parent, without any top action. We could use a different copy of the children for each $\sigma\in M$, displaying the child $v$ in that copy by its coordinates $\sigma v$. Under an old linear move $L$ send the copy $\sigma$ to $\sigma L^{-1}$. Then the coordinates of the displayed child stay fixed. An old translation would act by a translation in the new coordinates.

In the actual problem the top may move the parent and the alphabet. A choice of representatives of the linear cosets need not respect multiplication. To resolve this we use a whole family of representatives indexed by free orbits, and let the top move the indices.

\begin{lemma}\label{lem:interfaces-paths-paths}
Before restrictions, one original transitive family admits a retained path presentation in which the top is the original quotient, all affine linear parts are prescribed by that top at the corresponding parent, and the map on old letters has a unique expansion. One can use the same construction in generated mode. When a cross-map is supplied, the path presentation can be transported to the other side.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The old levels.} Iterate Lemma~\ref{lem:interfaces-paths-stationary} and Lemma~\ref{lem:interfaces-paths-primitive} until the original kernel orbits are the roots. Use the stationary equivalence to give stationary children and the next coarsening to give affine children. Continue on the induced quotient. If there is no coarsening, just take the remaining stationary step.

The top acts on the roots. Keep these levels from now on. When there is an admitted cross, transport the entire choice across it, including any arbitrary minimal coarsenings. Different admitted crosses differ by automorphisms preserving these choices. With no cross the two systems can be built independently.

\textup{(2)}\enspace \emph{The linear cosets.} Every genuine map on the old levels carries the unique minimal normal subgroup of an affine step to the corresponding subgroup on the other side. This preserves the prime and gives a linear isomorphism of the translation groups over the prime field. In coordinates using any choice of origins the map on the children is therefore affine.

For an orbit $I$ of parents under the original $K$, choose one reference parent. Choose an origin there and use genuine $K$-transports to carry it to the other parents and to identify the direction spaces with $V_I$. Since $N_w$ contains all translations, we can also adjust a transport to carry the origin to any specified origin without changing its linear part. This determines the reference linear group $M_I$. If a map $e$ over $g\in G$ carries $w\in I$ to $ew$, transport it back to the two reference parents.
Write $k_w$ and $k_{ew}$ for the chosen transports to the two parents. In reference coordinates the affine map is induced by $k_{ew}^{-1}e k_w$. If its linear part is $L$, all possible linear parts over $g$ form one coset
\begin{equation*}
    L M_I=M_{gI}L.
\end{equation*}
For any two such transported maps $f_1,f_2$ over the same $g$, the ratio $f_1^{-1}f_2$ lies in $K$ and fixes the reference parent of $I$. Conversely we can use the whole linear image of its stabilizer in $K$. At the target reference parent, $f_2f_1^{-1}$ gives the description $M_{gI}L$. This describes the projection at a single parent. Linear parts at two parents can still constrain one another.

\textup{(3)}\enspace \emph{Choosing representatives.} Take the free $M_I$-orbits of vectors and choose one representative $s_j$ for each. They are nonempty by Lemma~\ref{lem:interfaces-paths-commutant}. All members of the coset take the orbit of $s_j$ to the same free orbit, so the top transports these orbit labels. We denote the resulting label by $gj$, with the parent orbit understood. The coset over $g$ has a unique member $\ell_{g,I,j}$ sending $s_j$ to $s_{gj}$.

The linear cosets compose, by cancellation at the intermediate reference parent. It follows that
\begin{equation*}
    \ell_{g_2g_1,I,j}=\ell_{g_2,g_1 I,g_1j}\ell_{g_1,I,j}.
\end{equation*}
Both sides belong to the same coset and take $s_j$ to $s_{g_2g_1j}$. Freeness gives the equality. For each root make a copy of its subtree for each tuple of choices of $j$ for its successive affine levels. Each required orbit of parents is determined by that root, since the images of the descendants of an original $K$-orbit form one $K$-orbit at each intervening level.

\textup{(4)}\enspace \emph{The tag.} In the copy for $j$, insert a stationary alphabet of tags $\sigma\in M_I$ immediately before the affine child. Under each tag place a copy of the old child alphabet, displaying $v$ by $y=\sigma v$. Suppose the old action in the indicated charts is $v\mapsto Lv+t$. Write $\ell=\ell_{g,I,j}$. We claim that the required new action is
\begin{equation}\label{eq:readings-tag}
          \sigma'=\ell\sigma L^{-1}\in M_{gI},\qquad
          y'=\ell y+\sigma't .
\end{equation}
Indeed, $\ell\sigma\in M_{gI}L$, and matching the two linear parts forces $\sigma' L=\ell\sigma$. Applying $\sigma'$ to the old image then gives $y'$, as in Figure~\ref{fig:readings-tag}. The formulas compose, by composition of $\ell$ and of the old affine maps.
\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
        data/.style={minimum height=.72cm,minimum width=3.1cm,inner sep=3pt,
                     rounded corners=2pt,draw=Ink!60},
        show/.style={data,draw=Accent,fill=Accent!7}]
    \node[data] (s) at (0,2.08) {$v$};
    \node[data] (t) at (6.6,2.08) {$v'=Lv+t$};
    \node[show] (ds) at (0,0) {$y=\sigma v$};
    \node[show] (dt) at (6.6,0) {$y'=\sigma'v'$};
    \draw[gi arrow] (s)--node[above] {old action} (t);
    \draw[gi arrow] (ds)--node[below] {$y\mapsto\ell y+\sigma't$} (dt);
    \draw[gi arrow] (s)--node[left] {$\sigma$} (ds);
    \draw[gi arrow] (t)--node[right] {$\sigma'$} (dt);
    \node at (3.3,1.04) {$\sigma' L=\ell\sigma$};
\end{tikzpicture}
\space%
    \caption{The old child displayed under a tag. Vertical arrows change coordinates at source and target.}
    \label{fig:readings-tag}
\end{figure}

At top identity we have $\ell=1$, by freeness. The kernel can still change the tag by $\sigma'=\sigma L^{-1}$, but the displayed map is the translation $y\mapsto y+\sigma't$. At a fixed parent of the tag alphabet the permutations of the tags lie in the group generated by the automorphisms and the right translations of $M_I$. Indeed the tag map is conjugation by $\ell$ followed by right multiplication by $\ell L^{-1}$. As $M_I$ has a generating list of length at most $\log|M_I|$, the log order of this group is at most
\begin{equation*}
                 \log|M_I|+(\log|M_I|)^2=O_a(u^{-4}).
\end{equation*}
This is below the cutoff at the polynomial floor, and the alternating bound on the induced tag group is inherited from the old group.

\textup{(5)}\enspace \emph{Literal tests.} Retain the old defining tests and incidences. Include the links identifying each class with its old members. On copies keep the parent links and the links of interpretation on old positions. At the top identity require every root copy to be fixed. At a stationary step on the old levels the ordered incidences with the old objects already force the map on the children.

At a tag step keep the graph of $v=\sigma^{-1}y$ specifying the interpretation of each displayed child. Give each ordered pair of children $y,z$ of that tag the color $(I,j,z-y)$ in the reference coordinates. Use these same names throughout the $K$-orbit $I$ of old parents. A kernel map carrying the tag to $\sigma'$ has old child map $v\mapsto Lv+t$. On the entire displayed alphabet the interpreting graph forces its action to be
\begin{equation*}
                    y\longmapsto \sigma' L\sigma^{-1}y+\sigma't .
\end{equation*}
The pair colors require this map to preserve differences. Hence $\sigma' L\sigma^{-1}=1$, forcing both parts of \eqref{eq:readings-tag} at top identity. Conversely that formula passes all of these tests. The higher map $g$ transports this partition of pairs since the corresponding new color is $(gI,gj,\ell_{g,I,j}(z-y))$.

Starting at the roots, this proves by induction that each old kernel map has exactly one extension. The tests use a bounded number of actual operands at a time, even when the path is long. At an admitted top value take one true lift followed by the entire kernel. In the generated input we simply induce the action on the generators, preserving their original permutations as well.

\textup{(6)}\enspace \emph{Independence of the charts.} We allow different reference transports, origins and free representatives on the same old partition systems. Write $v\mapsto A_wv+t_w$ for a coordinate change at $w$ and put $A_I=A_w$ at one chosen parent in $I$. Comparing a genuine kernel transport between this parent and $w$ in both sets of coordinates gives
\begin{equation*}
                M_I'=A_I M_I A_I^{-1},\qquad A_w A_I^{-1}\in M_I'.
\end{equation*}
In fact the linear part of the transport in the old coordinates belongs to $M_I$, and in the new coordinates it belongs to $M_I'$. The first equality follows by taking the whole stabilizer at the chosen parent.

Set $j'=[A_I s_j]$ and choose the unique $D_{I,j}\in A_I M_I$ with $D_{I,j}s_j=s'_{j'}$. For the new coordinates use
\begin{equation*}
             \tau=D_{I,j}\sigma A_w^{-1}\in M_I',\qquad
             y_{\mathrm{new}}=D_{I,j}y+\tau t_w .
\end{equation*}
Indeed $\tau^{-1}y_{\mathrm{new}}=A_w\sigma^{-1}y+t_w$, so the interpretation is carried to the new one. The new prescription for the linear part is $D_{gI,gj}\ell_{g,I,j}D_{I,j}^{-1}$ by its value at the chosen free representative. This gives precisely the action in the new displays, by the uniqueness of the tag and child images. Applying the change at successive levels intertwines the entire actions. Subsequent restrictions keep the same presentations. Recomputing a stationary relation with a smaller kernel could change the paths.
\end{proof}

\begin{lemma}\label{lem:interfaces-paths-cost}
The resulting forest has height $H=O_a(1+1/u)$, total retained size $2^{O_a(k)}$, and the same bound on the degree of its action with a genuine covector alphabet at a specified affine parent. Its construction takes polynomial time on these supplied and expanded domains.
\end{lemma}

\begin{proof}
Each affine level uses only a bounded number of stationary, tag and affine levels. Root duplication has factor at most $\prod|V|\Le 2^{ak}$. Along a path the product of all tag sizes is at most $2^{O_a(u^{-2})}$ by Lemma~\ref{lem:interfaces-paths-commutant}. This is absorbed in a fixed power of retained degree. The number of ancestors of one endpoint is at most $H+1$. A covector alphabet has the same size as its direction. On covectors use the inverse transpose of the prescribed linear part, on the whole dual. The resulting action distinguishes any two linear parts with the same source and target. The original positions are still present. On each generator of the original group we know the action on root orbits and on the old parents. Determine the corresponding $gj$ by one application of $L$ to $s_j$ and find $\ell$ by transport within the resulting orbit. Thus no enumeration of the top group is used. The group and vector operations use Proposition~\ref{thm:basics-groups-operations} and traversal on these explicit domains.
\end{proof}
\fi

\section{Normalizing simple factors}\label{sec:readings-transport}
\ifoutline\else

There is a second use of a reference chart in lifting permutations. An action on a nonabelian simple group $S$ can use inner and outer automorphisms. Suppose a small subgroup $W$ of $\Aut(S)$ meets each outer class we need. We can correct a map to lie in $W$ by multiplying it by an inner automorphism. We have to specify which other data can survive this correction.

For instance, the inner group of $\Alt(b)$, $b\Ge7$, has a supplement generated by a single transposition acting by conjugation. If the only further datum is a sign, correction by an inner automorphism does preserve it. If there is a colored letter whose image is also prescribed, a correction can violate that prescription. We distinguish preserving an entire quotient from recovering the answers to a query.

\begin{lemma}\label{lem:interfaces-paths-transport}
Suppose a family of permitted maps carries charts of nonabelian simple groups $S_i$, with a normal section $L/B=\prod_i S_i$ on each side. Here $B$ is the denominator of this section. Elements of $L$ preserve the indices and this quotient gives exactly their independent inner actions, with kernel $B$. The admitted crosses transport these data. The chart at each index has a supplied faithful action including all inner maps.
In reference coordinates let $F_i$ be the automorphism image of the index stabilizer. In the same reference coordinates suppose one has a computable supplement $W_i\Le F_i$ to the inner group and outer-class representatives in it. Use a single choice in each connected family of transported charts, with the indices denoting its copies. Thus $F_i=S_i W_i$ in the reference chart.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Requiring the chart maps in transported coordinates to lie in these supplements is a subgroupoid restriction. It preserves the whole image modulo $L$ and can be constructed by lifting inner corrections. When the supplements have the short bases of Lemma~\ref{lem:interfaces-records-bases}, this restriction has a bounded-arity literal test on chart letters. With bounded-arity decoders it gives a bounded-arity test on the original operands.
\item A prescribed \emph{joint image} is unchanged if the corrections can be made in its kernel. This holds when the required motions in $L$ on the joint data form a quotient of $L$ with no section isomorphic to any $S_i$.
\item For a query, assume the correcting right factors can be chosen in a given subgroup of genuine source query automorphisms, at least for maps solving the query. From the normalized answers and this correcting subgroup one recovers the entire solution coset and the two automorphism groups.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Actual charts and generators.} Use the connected components of the graph of chart indices under homogeneous generators and the admitted cross and its inverse when available. In each choose a reference and one actual map $r_i$ from the reference to $i$. An arrow taking $i$ to $j$ reads on the reference chart as
\begin{equation*}
    r_j^{-1}\theta_i(g)r_i ,
\end{equation*}
where $\theta_i(g)$ is its genuine factor isomorphism. These expressions compose because the intermediate charts cancel. For an imposed move of an index first take its actual stabilizer coset, so the reference coordinates describe genuine arrows. If a supplement $W_0$ was built in the full automorphism group, we may take $W=W_0\cap F$ at the reference. Indeed a representative of the outer class of $f\in F$ differs from $f$ by an inner element, all of which are in $F$. This intersection still covers the required outer classes. In our applications the list $W_0$ can be enumerated and we can test its elements for membership in $F$ on a common faithful permutation domain.

Write $f_i$ for the map of a candidate in the indicated reference coordinates at $i$. For a chosen representative $w_i$ in its outer class we have
\begin{equation*}
    f_i(f_i^{-1}w_i)=w_i,\qquad f_i^{-1}w_i\in S_i.
\end{equation*}
The right ratios form \emph{one tuple} of source inner elements. Lift this tuple through $L$, and correct the map by this one lift. Every map is therefore represented modulo $L$ by a normalized one. For a homogeneous group, correct its generators.

The normalized kernel in $L$ is the preimage of $\prod_i (W_i\cap S_i)$ in the reference charts. To compute $W_i\cap S_i$ take the kernel of the specified projection $W_i\to F_i/S_i$. Adjoining $B$ and lifts of generators of this product to the corrected generators gives the full normalized group by the quotient rule in Proposition~\ref{thm:basics-model-answer}. Correct an admitted cross in the same way. These operations use Proposition~\ref{thm:basics-groups-operations} and the supplied quotient lifts.

To implement the test literally, under the short-base hypothesis carry the orbit labels of $W$ in the reference chart and compare these labels on every ordered base-plus-one tuple. The proof of Lemma~\ref{lem:interfaces-records-bases} forces exactly one supplement map on a whole chart. Pull back the test along the actual bounded decoder incidences. This transports outer choices as well as inner maps.

\textup{(2)}\enspace \emph{Joint preservation.} A correction in the kernel of the joint data leaves their image unchanged. For the sufficient condition, write $N$ for this kernel inside $L$. Its image in $L/B$ is normal. The quotient by this image is simultaneously a quotient of $L/N$ and of $\prod S_i$. A nontrivial quotient of the latter has one of those simple sections. The exclusion gives $NB=L$, so all the tuples in part 1 lift through $N$. Upon comparing only the preserved joint image take its full preimage in the original permitted group. The kernel restored is the original joint kernel.

\Needspace{9\baselineskip}
\textup{(3)}\enspace \emph{Query restoration.} Denote the solution sets by $\cS_{ab}$ and the normalized maps by $\cN_{ab}$. Let $Q_a$ be the supplied source automorphism subgroup in the corresponding comparison. By hypothesis, every solution can be right corrected into the normalized solutions. Conversely every product of a normalized solution with a source automorphism solves the query. Hence
\begin{equation*}
    \cS_{01}=(\cS_{01}\cap\cN_{01})Q_0,\qquad
    \cS_{aa}=\langle\cS_{aa}\cap\cN_{aa},Q_a\rangle.
\end{equation*}
This argument applies when the correctors are obtained by multiplying pure-factor lifts known to preserve the \emph{whole} query. Correctors for separate marginals would require a further argument. The homogeneous computations use their own groups even if there is no cross.
\end{proof}

We will use normalization on the original charts, where the simultaneous inner lifts are supplied by a section. After a restriction to a smaller group, all the readings in this chapter are taken on its actual elements. In the next chapter we will work out what happens to those readings when a comparison has several private choices over the same shared map.
\fi
\space%
\fi

\ifnum\LastChapter>14
\chapter{Common data and private choices}\label{ch:private}
\ifoutline\else
Consider two equations over $\F_2$,
\begin{equation*}
                     s+t_1=0,\qquad s+t_2=1.
\end{equation*}
If only $s$ is common, both values of $s$ work. If the two occurrences of $t$ must have the same value, no choice of $s$ works. Now suppose we solve the first problem and retain just its answer on $s$. Imposing $t_1=t_2$ afterwards would require information which the answer has discarded.

In the comparisons of Chapter~\ref{ch:readings} the common data can include a permutation of a large set together with several maps on smaller sets. The private choices over this common value can likewise be permutations. We will be particularly interested in the case in which their effect on a list of equations is by translations. Then we can express the condition for the existence of the private choices by linear forms. Which forms occur depends on the order of the quantifiers, as in the two equations above.

We follow \citet[Section~6 and Appendices~J, K and~N]{HJSub26}. We will need both the effect of eliminating a private choice and a way of representing the same calculation while still having permutations on the original sets. We also specify the three comparisons on coefficients and on prescribed maps which we have to solve in later chapters.
\fi

\section{The data visible outside a comparison}\label{sec:interfaces-products}
\ifoutline\else

Suppose we give each of several tests its own copy of the original comparison. We are to find one map on specified common data with a successful lift in every copy. We start with identities about the sets of allowed maps. Computing the common image will be a separate task.

\begin{definition}\label{def:interfaces-products-exterior}
An \emph{exterior} $e$ is the joint value of every observation of a comparison that is shared or used outside it. Include the top, the destinations of the relevant positions, every required earlier reference observation, the designated whole path and endpoint maps and any common marks. The restriction to these data is required to respect composition and inversion on the given map table. Thus for composable maps $a,b$ we have $e(ba)=e(b)e(a)$, using $e$ also for restriction. An \emph{interior} is the remaining choice over a fixed $e$.

Use a single actual map on every shared observation. A predicate using two children either observes their exterior data or belongs to a single joint child containing all the tied data. We may expose more data before projection, provided that the comparison over that enlarged exterior is the one actually performed. Quantification over a private variable precludes observing that variable later. A new independent copy is then allowed only with its own full witness requirement.
\end{definition}

In the simplest product the copies are indexed by a fixed list. The common data may also carry a permutation of the list. If a child is attached at $a$, its possible images then depend on where the common map sends $a$.

\begin{definition}\label{def:interfaces-products-child}
An \emph{attachment} is an index of a child comparison on an object, including the data distinguishing its copy. Let $a$ range over these indices. Each complete exterior map $e$ induces a bijection $a\mapsto ea$ of the attachment sets in its component. At $a$ let $\cP_a(e)$ denote all allowed maps of its \emph{entire} child to the child at $ea$, inducing the prescribed observations of $e$ there.

The child can itself be a product, but its internal constraints are part of $\cP_a$. Include the corresponding reference fiber $\cP_0(e)$, with a separate index $0$. All sets include their actual transport laws. If $e'$ follows $e$, the composition on child $a$ is
\begin{equation*}
    b'_{ea} b_a\in\cP_a(e'e),\qquad
    b_a\in\cP_a(e),\quad b'_{ea}\in\cP_{ea}(e').
\end{equation*}
Thus projection to the map at a given child is a homomorphism on its index stabilizer.

Take disjoint copies away from the common data. The product imposes the indicated predicates on $e$ and takes a tuple of compatible maps from these fibers. At an \emph{open} comparison only some observations are common. Other values, such as the next map of each immediate child, have separate variables. If these variables are part of the current exterior of a child, they remain so when computing that child's fiber. There is no equation identifying them until it is imposed.
\end{definition}

\begin{lemma}\label{lem:interfaces-products-independence}
Over a prescribed common map $e$ passing the exterior predicates, the product fiber is
\begin{equation*}
    \cP_0(e)\times\prod_a\cP_a(e).
\end{equation*}
At exterior identity its kernel is the direct product of the kernels on the fixed children and reference. Equality of the image on the complete exterior survives a further predicate on that exterior, a composition of projections, and a further product with other children using only this exterior.
\end{lemma}

\begin{proof}
Restriction maps the product injectively into the displayed set on the disjoint copies, because agreement on the common entries was prescribed. For a tuple there, combine the maps by their given action on each copy and on the common data. The specified attachments have distinct images. All internal conditions hold on their own copies and all outside conditions use exactly $e$. Thus the combined map belongs to the product, and its inverse is assembled on the transported copies in the same way.

At identity this composition is coordinatewise. If the exterior image is $D$, a further exterior predicate with truth set $R$ leaves the image $D\cap R$. A projection $\pi$ gives $\pi(D)$, and attaching a new child over $e\in D$ just requires the corresponding fiber to be nonempty. These operations depend only on the common exterior image of the replaced piece. In particular they preserve images cut by simultaneous kernels of exterior actions or by a decoration with a prescribed destination.
\end{proof}

The product formula is a statement over a \emph{fixed} common value. Even for two children the set of all common values must satisfy conditions coming from both groups. Once we have that set, we can use maps from the factor groups to recover every lift.

\begin{lemma}\label{lem:interfaces-products-returned}
Suppose the attained exterior subgroup and a cross-representative when available have been computed, with the complete maps at the reference and each used child supplied in the entering domains. Require the exterior projections and their prescribed values after undoing a representative in compatible permutation sections as in Definition~\ref{def:basics-model-cover}. Alternatively supply the projection kernels and programs to lift the required values. One can recover the entire product on these domains in polynomial time in their disjoint size and explicit descriptions. The same holds for a projected image with its original preimage data.
\end{lemma}

\begin{proof}
For each generator of the common image take one lift on the reference and one compatible map in every child fiber. To lift a prescribed exterior value at an entry first undo its stored representative and lift in the source automorphism group by Proposition~\ref{thm:basics-groups-operations}.

At exterior identity adjoin generators of every child and reference kernel, each extended by identity on the other copies. By Lemma~\ref{lem:interfaces-products-independence} these generate the entire kernel. They and the generator lifts generate all maps because every word lifting the required exterior differs from a given lift by a member of that kernel.

Use the same procedure on a successful cross-representative and compose with the source group. The two homogeneous constructions are independent when the cross is empty. For a projected result keep the original permutations and generators of the discarded kernel. If a further requirement uses only the projected data, lift the entire new answer in the entering comparison, as in Proposition~\ref{thm:basics-model-answer}.
\end{proof}
\fi

\section{Eliminating a private choice by linear forms}\label{sec:private-prezero}
\ifoutline\else

We now impose an affine point condition on a list of coefficient positions. Changing the two origins makes this a test for zero displacement. We may need many tests on different sublists. Each sublist gets one private choice of lift. In particular every equation on a sublist must use that same lift.

\begin{definition}\label{def:interfaces-products-prezero}
When an affine condition is first introduced, retain the comparison $P$ \emph{immediately before} imposing the condition, called the \emph{pre-zero} comparison. The original coefficient space is a direct sum of spaces at specified positions, called \emph{slots}. A \emph{selector} $F$ specifies a sublist $J_F$ of the slots with its original incidences. The selection is transported, so an exterior value $e$ carries the sublist to $J_{eF}$. Let $M_F$ be the direct sum over $J_F$, with action
\begin{equation*}
    v\longmapsto m_F(b)v+d_F(b),\qquad b\in P(e),
\end{equation*}
to the slots for $eF$. Here $P(e)$ denotes the full pre-zero fiber. We require $K=P(1)$ to fix the slots with linear part one. This holds, for example, for the exterior given by the whole shared map $h$ of a translation call. The affine image of $K$ consists of translations. The direction belonging to $F$ is the \emph{joint} additive image
\begin{equation*}
    U_F=d_F(K)\Le M_F.
\end{equation*}
A \emph{pin} prescribes the source and target of designated data. A \emph{marked selector} can require the transport of a word whose action is through the top alone. An \emph{augmented selector} has a genuine bare anchor, the stipulated whole maps and the actual selected slots. The anchor is a specified bare record whose destination is part of the selector move and may vary at fixed top. We keep the indicated whole maps separately. In applying an elimination formula we specify whether a pin is already determined by the complete exterior. We never shrink a translation image by adding a new independent pin after it has been used.
\end{definition}

\begin{lemma}\label{lem:interfaces-products-eliminate}
Consider a family of zero tests over one common exterior in the attained pre-zero image. For $b\in P(e)$ put
\begin{equation*}
    \Delta_F(e)= d_F(b)+U_{eF}\quad\text{in }M_{eF}/U_{eF}.
\end{equation*}
The following facts hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The exterior acts by the induced affine maps on the transported quotients, with these displacements. The condition $\forall F\ \exists b_F\in P(e)$ with $d_F(b_F)=0$ holds precisely when $\Delta_F(e)=0$ for every $F$. For different selectors the witnesses can be different. All slots of one selector have one witness.
\item Suppose the coefficients are over $\F_p$, the pre-zero group is the literal envelope of the current translation comparison and the exterior is the whole $h$ of Definition~\ref{def:interfaces-model-system}. Allow additional pins already determined by $h$. In the full slot dual write
\begin{equation*}
    D=d(A_0)^\perp,\qquad
    D'=d(B)^\perp,\qquad
    D_+=\sum_F D'[J_F],
\end{equation*}
where $D'[J]$ consists of elements supported on $J$. For a true input map whose $h$ satisfies all prescribed pins, the zero tests with separate lifts in the envelope hold precisely when the displacement of the true map vanishes against $D_+$ on the target. The residual dual for comparison modulo $d(A_0)$ is $D/D_+$ and has the exact sequence
\begin{equation*}
    0\longrightarrow D'/D_+
     \longrightarrow D/D_+\longrightarrow D/D'\longrightarrow 0.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One quotient per selector.} Conjugation by $b$ identifies the source and target exterior kernels and carries a translation vector to its image under $m_F(b)$. Hence $m_F(b)U_F=U_{eF}$. Two lifts of $e$ differ by a left factor in the target kernel, which changes the displacement by exactly a member of $U_{eF}$ and leaves the linear part unchanged. Denote the resulting linear part on the quotients by $\overline m_F(e)$. The affine composition law gives
\begin{equation*}
    \Delta_F(e'e)=
      \Delta_{eF}(e')+\overline m_{eF}(e')\Delta_F(e).
\end{equation*}
The actual set of displacements as the lift varies is
\begin{equation*}
    \{d_F(kb):k\in K_{\mathrm{target}}\}
        =d_F(b)+d_{eF}(K_{\mathrm{target}})
        =d_F(b)+U_{eF}.
\end{equation*}
When the class is zero, take a target kernel element with displacement $-d_F(b)$ on the entire selected family and multiply on the left. Conversely any successful lift has zero class. This gives both implications by Lemma~\ref{lem:interfaces-products-independence}. An empty family adds no condition but still retains any required pre-zero existence.

\textup{(2)}\enspace \emph{Dual calculation.} For a sublist $J$ let $\pi_J$ denote coordinate projection and extend its dual covectors by zero via $\iota_J$. For any subspace $U$,
\begin{equation*}
    \iota_J\bigl((\pi_J U)^\perp\bigr)
    = U^\perp\cap\im\iota_J.
\end{equation*}
Indeed $\iota_J(\lambda)(u)=\lambda(\pi_Ju)$ for each $u$. Use this with $U=d(B)$, since the additional specified pins do not change the kernel at $h=1$. Vanishing of all the classes in part 1 is exactly vanishing against the sum of these supported annihilators. The tests have only constrained $h$. For a true lift the entire original kernel $A_0$ at fixed $h$ remains available, since $A_0\Le B$. Their displacements in that fiber vary by precisely $d(A_0)$.

Thus the remaining direction is $D_+^\perp/d(A_0)$, whose dual is $D/D_+$. The sequence follows from $D_+\Le D'\Le D$. Use the original three subspaces throughout this return. Taking the kernel of a successful subset witness in place of the original $B$ would give a different computation. In particular $d(B)$ need not vanish modulo $d(A_0)$.
\end{proof}

One example will illustrate the two quotients in the sequence. Use six slots over $\F_2$, in two triples, and an extra bit $t$. Write $a(v),b(v)$ for the respective sums within the triples of $v\in\F_2^6$. All actions are translations, and the displacement we test is just $v$. Take
\begin{equation*}
     \Gamma^\circ=\F_2^6\times\F_2,\qquad
     h(v,t)=(a(v)+b(v),t),\qquad
     \Gamma=\{(v,t):a(v)=t\}.
\end{equation*}
The top is trivial. The last equality is a single earlier point condition, requiring zero translation on the bit with displacement $a(v)+t$. We write the exterior additively with identity $(0,0)$. Both groups have the full image on $h$. At any value of $h$ they also have the same projections to any two slots. We can still set the parity in each triple by an unspecified coordinate.

For the two kernels at shared identity we have
\begin{equation*}
       d(B)=\ker(a+b),\qquad d(A_0)=\ker a\cap\ker b,\qquad
       D'=\langle a+b\rangle,\quad D=\langle a,b\rangle .
\end{equation*}
Thus the singleton selectors give $D_+=0$. A single selector containing all six slots gives $D_+=D'$. Consider the following values.
\begin{itemize}[leftmargin=1.8em]
\item At $h=(1,0)$ each singleton can be made zero, but the full selector cannot be made zero, even in the envelope. The sum $a+b$ detects this obstruction.
\item At $h=(0,1)$ the full selector in the envelope can be made zero. Every true lift has both triples of odd parity, so no true lift gives zero. This time the obstruction is given by the class of $a$ in $D/D'$.
\end{itemize}
In particular we cannot replace $d(A_0)$ by $d(B)$ in the comparison to be made on the remaining equations.
\fi

\section{Products at successive prefixes}\label{sec:private-suffix}
\ifoutline\else

The same list of selectors can be used in a sequence of comparisons. For example, the selectors may be specified by words $(a,b,c)$. To compare them we can first group all words with the same $a,b$, then group those with the same $a$. Even when we have fixed a common map for all the words beginning with $(a,b)$, it may still differ from the map for the words beginning with $(a,b')$. We will call a prefix \emph{completed} when the designated common map has been imposed throughout the comparison at that prefix.

\begin{lemma}\label{lem:interfaces-products-suffix}
Consider a prefix tree of transported ordered selector words. Suppose that a completed prefix has imposed the \emph{whole} designated exterior on all its immediate descendants and that the leaf for a word $F$ tests the selected zeros in its actual pre-zero system. Require that each completed child used in the substitution below has its entire exterior determined by the parent exterior and the specified word move. All clauses before projection stay on their designated operands.

At a completed prefix fix the entire exterior $e$. The condition is equivalent to the exterior predicates, the required reference and pre-zero existence conditions and, for each eligible descendant word $F$, a member of the appropriate full $P_F(e)$ satisfying the zeros on $J_F$. Common data are fixed only once. If a further value is shared just within one child, apply the statement there with that value fixed and quantify it once at the child. At an open prefix the same description applies separately below each completed immediate child, with that child's own remaining exterior. In particular on a completed subtree we can use the full word of a leaf as one index of a test over the prescribed exterior.
\end{lemma}

\begin{proof}
Use induction on the finite prefix tree. At a completed leaf this is its definition. At an internal node fix $e$ and use Lemma~\ref{lem:interfaces-products-independence}. Every child has its actual destination and its own full fiber. Substitute the induction statement on that fiber. Immediate words ending at the current node keep their own obligations. Conditions of the reference on $e$ survive, as does any pre-zero existence at a node with no further words. This gives the stated conjunction, with each tied set of slots using its original one witness.

Before completing the node, keep the reference, separate values $e_j$ for the immediate children $j$ and just the equalities attained so far. The prefix of the index already has a prescribed destination in this comparison. Apply the same induction at $e_j$. Only after equality has been imposed can we substitute the reference value. Thus only the next sibling is a new movable index. A completed word is used as a whole selector of its earlier comparison. Nothing in this argument substitutes projections on separate endpoints for the required whole $e_j$.
\end{proof}

In the marked case we can use fewer copies of an earlier comparison. Suppose there are ten selectors at the same attachment, each asking for its own lift. Over a supplied exterior we can retain a single unrestricted lift in the system before the zero tests. The ten displacements modulo their respective directions give ten conditions on the exterior. We still need to know which permutations are possible on the one retained copy.

This replacement is made only for completed marked families. In particular an augmented selector whose anchor is moved by a top-kernel element can have a condition involving that very movement. We keep the actual comparison at such a selector.

\begin{lemma}\label{lem:interfaces-products-private}
Suppose a completed family of marked selectors acts on one and the same pre-zero system and the same exterior, including all previous dependencies. At each genuine attachment requiring a lift, allow one freely varying pre-zero lift, with the joint affine defects of Lemma~\ref{lem:interfaces-products-eliminate} imposed for all its eligible selectors. For an earlier completed augmented family retain its literal children with the actual zero conditions. The resulting auxiliary comparison has the same joint image on all the surviving exterior observations. For a transported collection $i$ of marked interiors the private group is
\begin{equation*}
    K_i=\widehat T\cap\ker(\text{all observations outside that collection}),
\end{equation*}
where $\widehat T$ is the auxiliary top-identity group. The group $K_i$ is the product of the pre-zero kernels on the genuinely independent attachments, with each coupled block kept as one whole factor. It is normal in the stabilizer of the collection and is carried to the corresponding subgroup under transport of the collection.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:interfaces-products-suffix} each required zero lift is a lift of the entire same exterior over its attachment. Forgetting the zero gives a pre-zero lift. Choosing any one pre-zero lift and taking the ratios of the required lifts with this one gives exactly the conditions in Lemma~\ref{lem:interfaces-products-eliminate}.

Conversely each of those conditions supplies a correcting kernel element and thus a successful lift on the entire selected family. The corrections need not be simultaneous over distinct words. A family with no demanded lift adds no artificial private variable. If pre-zero existence was required, retain it. Different systems of preceding conditions have different copies.

The affine quotient law makes this a groupoid. Its map on the retained exterior is exactly the old one. Keeping the augmented children without changing them preserves their witnessed zero condition at moving anchors. By Lemma~\ref{lem:interfaces-products-independence} both operations remain valid inside further exterior restrictions, products and projections. Iterating from older to newer comparisons proves the assertion on the full joint image.

At outside identity the attachment indices and the complete exterior at each selected attachment are fixed. A pre-zero kernel element on a marked interior preserves every affine defect because it changes the displacement by its own projected translation. Thus all these elements can be used independently on the independent factors, including the full pre-zero constraints on each factor.

Conversely an element supported on the collection must restrict to such an element on each fixed attachment. This proves the formula. Conjugation transports the entire collection and its exterior identities, giving normality for an invariant collection. A single moved attachment need not have a normal kernel.

A test on the interior added after this replacement would change the argument if it observed a discarded choice. The hypothesis on the complete exterior rules out such a test.
\end{proof}

We have to control section sizes on these larger permutation domains. In particular, replacing an attained image by a product with the same image on the common data need not preserve the group order. To prove the bound on sections we will successively fix the destinations before taking the maps on the children.

\begin{lemma}\label{lem:interfaces-products-low}
Start with either input of Definition~\ref{def:interfaces-model-entry}. Consider the synchronized action uniquely forced by its original letters, restrictions, projected images retaining the compact coordinate, and products as above. At open products take every new pin from an actual projection over the same compact coordinate. Keep all previous literal conditions when omitting the ordered point tests on the designated reference.

A newly exposed local map with independent freedom must come from a specified actual projection over that coordinate. Under these operations and Lemma~\ref{lem:interfaces-products-private}, the kernel over the original compact coordinate alone is low at the entering kernel cut. This includes the auxiliary representation retaining the pre-zero systems. A compatible witness cover with additional nilpotent kernel retains the bound.
\end{lemma}

\begin{proof}
The original kernel over $C$ contains $K$ with quotient isomorphic to a subgroup of $L$, hence is low at the required cut. In generated mode the same argument uses the fine cut. The unique synchronized expansion has no independent motion over its original action. Use the closure under sections and extensions proved in the first step of Lemma~\ref{lem:interfaces-paths-stationary}.

To bound the product at compact identity we must first account for the movement $a\mapsto ea$ in Definition~\ref{def:interfaces-products-child}. Project to the reference and the earlier whole projections prescribing the index movement of the first extra pins. These images are low by induction. In the kernel the indicated indices are fixed individually. The projection \emph{there} to the maps at each of those pins is a homomorphism. Jointly they embed the remaining pin image in a product of the corresponding earlier low images. This uses the full true projection at each established position.

If there are more stages of pins, apply the same argument in exterior order, taking each kernel only after the parent movements have been accounted for. The remaining kernel fixes all attachment indices. Its action embeds in the product of their earlier low kernels, even if further predicates restrict that product. This handles the group moving the indices as well as the one fixing them. Taking quotient images or further restrictions retaining the coordinate preserves the assertion.

For an envelope use the system before the ordered affine tests, whose kernel has already been bounded. New literal constraints restrict it. Adjoining true lifts of the newly attained top remains within that earlier system. In the auxiliary representation of Lemma~\ref{lem:interfaces-products-private} first project to the joint public image, then to the fixed private factors at identity of that image.

Each is contained in an earlier kernel over the same compact coordinate. Induction is on the order in which the templates were created. A further extension by a nilpotent kernel adds only abelian simple sections.
\end{proof}
\fi

\section{Coprime actions on the private choices}\label{sec:interfaces-hall}
\ifoutline\else

There will be a point in the calculation at which we want only the translations fixed by a group $A$ of order prime to the characteristic $p$. For example, if $A$ interchanges two coefficient positions and $p$ is odd, we want displacements of the form $(v,v)$. Knowing that a displacement of this form is possible does not by itself specify a permutation inducing it which commutes with $A$.

We give the coprime reduction of \citet[Appendices~J and~N]{HJSub26}. We first lift invariant displacements to genuine permutations. We then show how their point actions can be read from orbits of $A$. We take shared kernels on the original system, since $A$ can move shared observations.

\begin{definition}\label{def:interfaces-hall-data}
On one homogeneous side use the top kernel $T$ of the literal envelope of Definition~\ref{def:interfaces-model-system}, a Sylow $p$-subgroup $\Pi$ of $T$, and a subgroup $A\Le N_T(\Pi)$ of order prime to $p$. The arguments here use just these properties of the chosen group $A$. Write
\begin{equation*}
    C=C_\Pi(A),\qquad K_0=C\cap B ,
\end{equation*}
where $B$ is the kernel of the whole current shared action in the literal envelope. Here $C$ denotes the centralizer inside $\Pi$. We refer to the compact coordinate in words. A pre-zero auxiliary representation may be used in place of the entering one when its entire required joint image has been preserved. Take all these groups on that one representation.

At a current translation the displacement $d:B\to M$ is additive. Its target is the sum of the original slot groups, with the induced linear transport, including the permutation of slots. We allow finite abelian $p$-groups in the lemmas on averaging. For an older completed marked family write $K_i$ for its true private kernel over all its independent attachments, taking coupled attachments as one block. The marked selector $F$ is specified by a word transported through the top, so its value is fixed by $T$, although the attachments at which it is used can move. We will always take the whole transported collection at $F$.
\end{definition}

\begin{lemma}\label{lem:interfaces-hall-fixed}
Let a finite $p'$-group $A$ act by automorphisms on a finite $p$-group $P$. If $N\triangleleft P$ is invariant, every $A$-fixed coset in $P/N$ contains an $A$-fixed element of $P$.
\end{lemma}

\begin{proof}
Induct on $|N|$. The trivial kernel is immediate. Otherwise the elements of order dividing $p$ in $Z(N)$ form a nontrivial characteristic elementary abelian group $Z$. It is normal in $P$ and $A$-invariant. By induction modulo $Z$ choose an $A$-invariant coset $xZ$ in the desired fiber. Identify $xZ$ with $Z$ by $xz\mapsto z$. In additive coordinates on $Z$ the action on this coset has the form
\begin{equation*}
    v\longmapsto a(v)+x^{-1}a(x),\qquad a\in A,
\end{equation*}
where $x^{-1}a(x)$ is interpreted in $Z$. The barycenter of the orbit of zero, counted once per element of $A$, is a fixed point since affine maps preserve this average and $|A|$ is invertible on $Z$. It gives the required lift.
\end{proof}

The subgroup $A$ of Definition~\ref{def:interfaces-hall-data} need not centralize the shared kernel. For the following argument we only need preservation of that kernel under conjugation and equivariance of its image on the slots.

\begin{lemma}\label{lem:interfaces-hall-centralize}
Let $N$ be $B$ or a whole private kernel $K_i$ normal in $T$ and preserved by $A$. Let $d_N$ be its translation homomorphism into a finite abelian $p$-group, equivariant for conjugation by $A$. Then
\begin{equation*}
    d_N(C\cap N)=d_N(N)^A.
\end{equation*}
For the current translation this gives $d(K_0)=d(B)^A$. If the $A$-action is trivial on the measured image, this equals $d(B)$.
\end{lemma}

\begin{proof}
The homomorphism on the current kernel is equivariant because conjugating a translation by an affine transport takes its vector to the linear image. The same calculation uses the complete pre-zero comparison at a marked attachment, with the entire transported family of selected slots retained.

The subgroup $P=\Pi\cap N$ is Sylow in $N$. Indeed $[N:P]=[N\Pi:\Pi]$ is prime to $p$. Its image is all of $d_N(N)$ since the latter is a $p$-group and the index of the image divides $[N:P]$. Apply Lemma~\ref{lem:interfaces-hall-fixed} to $P$ and the kernel of the restricted homomorphism. Every invariant vector therefore comes from $C_P(A)=C\cap N$. The other inclusion follows from equivariance.

For a direct product of independent attachments the Sylow group in $N$ is the product of its projections, since orders multiply and each projected group is a $p$-group. When the output is also the direct product of the indicated images on the independent attachments, evaluation of a fixed vector at one attachment $a$ of an $A$-orbit identifies its choices with the vectors fixed by $A_a$ in the actual image there. The other coordinates on this orbit are the transported values. Choose independently on distinct orbits. For a coupled collection carry out the same proof on the joint $N$, with no claim of a direct product inside that collection.
\end{proof}
\fi

\section{Choosing the affine origins}\label{sec:private-origins}
\ifoutline\else

A displacement under a map depends on the origins at the two ends. On a translation subgroup the displacement is unchanged if the one origin on its space is changed. We will use this freedom to prescribe a common affine origin for all the old lists of a marked family.

We record how to compute an average when the group is given by generators. This will avoid a cost depending on the order of that group.

\begin{lemma}\label{lem:private-average}
Let a finite group $Y$ act by affine maps $v\mapsto m(y)v+d(y)$ on a finite abelian group $M$, with $\gcd(|Y|,|M|)=1$. Given the maps on a generating set $S$, form the subgroup
\begin{equation*}
                  L=\sum_{s\in S}(m(s)-1)M .
\end{equation*}
There is a unique fixed point of the affine action in $L$. It is the average of the affine translates of zero. In vector spaces we can find it by linear equations on the supplied maps. In a direct sum of finite cyclic groups we can use linear congruences.
\end{lemma}

\begin{proof}
Writing $u$ for the stated average, each affine map fixes $u$ by permuting the summands. Here multiplication by $|Y|^{-1}$ means inversion of the automorphism of $M$ given by multiplication by $|Y|$. We have $(m(y)-1)M\Le L$ for every $y$. In fact
\begin{equation*}
     m(yz)-1=(m(y)-1)m(z)+(m(z)-1),
\end{equation*}
and inversion does not change the difference image. Thus $d(y)=(1-m(y))u\in L$, and averaging gives $u\in L$.

The linear averaging map $|Y|^{-1}\sum_{y\in Y}m(y)$ is identity on the fixed subgroup of the linear action and zero on each summand of $L$. The difference of any two affine fixed points in $L$ has both properties and is zero. To find $u$, impose $m(s)u+d(s)=u$ on the generators and express $u$ as a sum of the indicated differences. In cyclic coordinates these are ordinary linear congruences, one modulus for each output coordinate. This computation never forms the list of translates.
\end{proof}

For the old tests the choice of which group to average over depends on the characteristic of the old coefficient. We must average on the whole transported family before projecting to any selected list.

\begin{lemma}\label{lem:interfaces-hall-origins}
For a completed marked type use its whole transported collection before imposing that selector's zeros. Its exterior has already passed the projected test for each eligible $F$. Assume that the private kernel $K_i$ on the collection is normal in $T$ and acts by translations on this output. Put $U_F=d_F(K_i)$ in the full selected space, including all its coupled slots. Suppose the sets of slots, their linear actions and the private collection are transported.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item If the old characteristic is $p$, choose an $A$-fixed affine origin with projection in $U_F$ on every selected family. Every genuine parent transport $g$ carrying the source $A$ onto the target $A$ by conjugation has displacement in $d_{gF}(C\cap K_i)$ at the destination in these coordinates. Left multiplication by a single element of $C\cap K_i$ clears the whole displacement for that selector.
\item If the old characteristic is different from $p$, choose a $\Pi$-fixed affine origin with projection in $U_F$ on every selected family. All $C$-maps pass the rebased zero tests. For an assignment already recognized on the pre-zero system, agreement on the actual operands of all those tests with genuine $C$-maps suffices to recover the original projected tests. The original projected tests here require no further correction in the old characteristic.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Same characteristic.} Use the full old affine output on the transported pre-zero family and average the orbit of zero under $A$ there. With $\cdot$ denoting the affine action, put
\begin{equation*}
    o=|A|^{-1}\sum_{a\in A}a\cdot 0,\qquad
    o_F=\pi_{J_F}o.
\end{equation*}
By Lemma~\ref{lem:private-average} this origin is fixed by $A$ and is determined by the affine generator equations on the indicated difference subgroup. Each $F$ is fixed as a selector. At $F$ the projection of each translate of zero lies in $U_F$ by Lemma~\ref{lem:interfaces-products-eliminate}. The projected average $o_F$ therefore lies there, even when different selected lists overlap. This does not require an element of $K_i$ producing all the corrections for different $F$ simultaneously.

For a genuine transport $g$ to another attachment or label, write the new displacement as
\begin{equation*}
    d_F^o(g)=m_F(g)o_F+d_F(g)-o_{gF}.
\end{equation*}
It is in $U_{gF}$ by the projected condition and transport of the directions. Both endpoint origins are fixed by $A$. For $a\in A$ on the target, the displacements of $a$ and $g^{-1}ag$ on the respective families vanish, so
\begin{equation*}
    m_{gF}(a)d_F^o(g)=d_F^o(ag)=d_F^o\bigl(g(g^{-1}ag)\bigr)=d_F^o(g).
\end{equation*}
Hence Lemma~\ref{lem:interfaces-hall-centralize} supplies one element of $C\cap K_i$ with translation $-d_F^o(g)$ there. Changing origin does not change the translation homomorphism on $K_i$. Multiply on the left by this genuine element, which fixes everything outside the collection.

\textup{(2)}\enspace \emph{Different characteristic.} The current $\Pi\Le T$ fixes each old selector as a top word. Average its affine translates of zero on the old output. The same projection argument gives a $\Pi$-fixed origin in the required direction at every $F$, since $|\Pi|$ is now invertible. Only $\Pi$ is used, even if a larger Sylow subgroup is available over a top $p$-core. Every genuine $C$-map fixes the resulting affine origin.

For a recognized pre-zero map, its rebased equality at one actual slot follows when all operands for that equality agree jointly with one such map. Include the full destination and the real stationary or linear reading wherever needed. The equality holds for every slot, so the whole rebased vector is zero.

In the old coordinates the displacement belongs to the whole target direction because the origin vectors belong to those directions and the recognized pre-zero map transports them. Now use Lemma~\ref{lem:interfaces-products-eliminate}. Here it is agreement with genuine $C$-maps that we use as a test. The chosen $\Pi$-fixed origin need not be carried by any other transports.
\end{proof}
\fi

\section{Reading a centralizer on orbit names}\label{sec:private-pairs}
\ifoutline\else

In passing to orbits of $A$ we will always keep the orbits of \emph{ordered tuples} when we need simultaneous agreement. For example, let the same involution interchange the two members of each of two pairs. A tuple with one point in each pair has two possible orbits, even though each point individually has just one orbit in its pair. We will use a second family of ordered pairs to check membership in a Sylow subgroup.

\begin{lemma}\label{lem:interfaces-hall-pairs}
For a finite $p$-group $P$ acting on a finite set $\Omega$, the group of all permutations preserving every $P$-orbit in $\Omega^2$ individually is a $p$-group. If $P$ is Sylow in a permutation group $T$ on that set, its ordered-pair orbit preserver inside $T$ equals $P$.
\end{lemma}

\begin{proof}
Pass to the faithful image. If that image is trivial, the diagonal pairs force the identity. Otherwise choose a central element $z$ of order $p$. Its graph is a union of ordered-pair orbits, so each preserver commutes with $z$. It induces a permutation on the orbits of $\langle z\rangle$ preserving all the induced ordered-pair orbits of $P$. Indeed one can lift a pair of orbit names to a pair of points and then project the witnessing $P$-move.

There are strictly fewer orbit names than points. By induction this image is a $p$-group. Its kernel embeds in the product of the centralizers of the individual $p$-cycles in their symmetric groups, hence in a product of cyclic groups of order $p$. The singleton orbits contribute no kernel factor. The final assertion follows by containment of $P$ and its Sylow property.
\end{proof}

In the next lemma $\Pi$ is Sylow in $T$, and $C=C_\Pi(A)$. We take genuine observations of $C$ as the tests. The assertion about recognition applies only once the original membership in $T$ has been established.

\begin{lemma}\label{lem:interfaces-hall-decode}
Use the actual diagonal $A$-orbits of the specified bare records. For a pair the record is $A(t,u)=\{(at,au):a\in A\}$. Keeping only $(At,Au)$ could forget an incidence. Include children tagged by their actual parents, and any reference needed to determine the indicated map at a fixed attachment.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A genuine $C$-move on an $A$-orbit is uniquely determined as a point map there by its destination orbit. For a whole alphabet over a parent $t$ the quotient alphabet consists of the $A_t$-orbits at that parent. The invariant coefficient over a slot orbit is its $A_t$-fixed part at a representative.
\item A bijection of the orbit names whose individual moves agree with genuine $C$-moves has a unique lift of that kind on each orbit. Simultaneous agreement on any prescribed packet gives this same lift on all its operands, including the required whole maps. Suppose that the lift has been recognized in $T$ on the original system. On one faithful $T$-domain require for every ordered pair that a single $C$-move realize both images compatibly with the pair record. This move may depend on the pair. Then the lift lies in $C$. Requiring shared identity then gives $K_0$.
\item Let $Y$ normalize $A$. At a fixed joint orbit $At$, the action of $Y_{At}$ on the corresponding quotient readings is a section of the action of $(AY)_t$ on the original readings. The number of possible destinations of $At$ under $Y$ is at most $|Yt|$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Orbit lift.} If $cAt=c'At$ for $c,c'\in C$, the ratio $c^{-1}c'$ lies in the $p$-group $C$ and preserves $At$ setwise. This ratio centralizes a transitive $A$-action there. A centralizing permutation fixing one point fixes all its translates. The centralizer in the symmetric group on $At$ therefore acts freely. Its order divides $|At|$, which is prime to $p$. Thus the ratio is identity on the entire orbit.

An orbit of parent-child pairs above $At$ has a representative $(t,y)$. Two such representatives agree in the quotient exactly when their second entries differ by $A_t$. This proves the alphabet assertion. For the invariant summand transport a vector fixed by $A_t$ to every other member of the slot orbit. The stabilizer condition is exactly what makes it independent of the transport.

\textup{(2)}\enspace \emph{Joint tests.} The unique point maps from part 1 combine to a bijection commuting with $A$. A genuine simultaneous representative on a packet restricts to this same map on all the individual orbits. For a whole alphabet, use each parent-tagged child as well. Its orbit determines its point transport at the specified parent. This reconstructs the entire actual alphabet map.

A pair representative on an indicated pair therefore gives a genuine $\Pi$-move on its original ordered pair. Once original membership in $T$ is known, Lemma~\ref{lem:interfaces-hall-pairs} gives membership in $\Pi$, hence in $C$ by centralization. This last inference requires the original recognition first, including all private conditions on the corresponding exterior. Shared identity is tested on the real lifted observations, before passing to a quotient of groups.

\textup{(3)}\enspace \emph{Section at a representative.} The group $AY$ induces the same quotient action as $Y$. Work in $(AY)_{At}=A Y_{At}$. Correct any element by a single left factor in $A$ carrying its image of the joint representative back to that representative. This does not affect the quotient action, so the representative stabilizer still maps onto the orbit stabilizer modulo $A$.

Its action on the quotient alphabet is induced from the original one. The same is true for its invariant coefficient. Thus the joint quotient action factors through the original joint action at $t$. Use full preimages of quotient stabilizers for further restrictions downstairs. Successive stabilizers of actual readings can be used to bound the original joint action. Finally, on the orbit of $t$ the projection $y\mapsto Ay$ maps onto the orbit of $At$ by normalization of $A$. This gives the count even for a normalizing group which does not contain $A$.
\end{proof}
\fi

\section{Three comparison problems}\label{sec:interfaces-contracts}
\ifoutline\else

We return to $C$ for the compact coordinate and use $A$ again for a degree coefficient. The three problems below are based on the coefficient comparisons of \citet[Appendices~K--M]{HJSub26}. Consider a constraint on a group element $g$ of the form
\begin{equation*}
    \rho(g)v+d(g)=w.
\end{equation*}
Here $\rho$ is a linear representation and $d(gh)=d(g)+\rho(g)d(h)$, so these formulas define an affine action. We need the complete transport of one point. Even a permutation module on a retained alphabet can have too many vectors to list. We test an affine equation through smaller quotients, retaining the attained subgroup and the offset after each test.

Two inputs play different roles. A \emph{permutation witness} locates each linear grade on an original alphabet. A \emph{support bound} limits which characters of disjoint coordinate cycles can occur on certain large classical factors. The latter is needed only in the general affine problem. Between the two affine problems we need a comparison of objects at moving positions, where the permissible maps for each pair are already known.

The size conventions are those of Definitions~\ref{def:basics-model-scale} and~\ref{def:basics-model-cuts}.

\begin{definition}\label{def:interfaces-contracts-sizes}
Take $x$ sufficiently large in the conventions of Definition~\ref{def:basics-model-cuts}, so the two normalized nonalternating cutoffs satisfy
\begin{equation*}
    0< D_{\mathrm{cut}}\gamma^2 < C_{\mathrm{test}}\alpha^2\Le 1.
\end{equation*}
A retained domain has at most $2^{Ak}$ elements, with $A$ fixed. A fixed power or a disjoint union of at most a fixed power of this many domains is allowed by increasing $A$ by a fixed amount. The compact coordinate $C$ belongs to $\mathfrak C(k;A,C_0)$. A second coordinate $L$ has a specified faithful retained action. The actual group is a subgroup $G\Le C\times L$ given by joint generators. A further permutation presentation may be used for preimages.

Let $U\Ge 2+x+C_0$ bound the order, threshold, support and auxiliary size parameters of the call. These include the inverse proportions in the thresholds, the support bound when required, and the coefficients $b$ of the auxiliary log sizes $bk$. The characteristic of a coefficient space is governed separately by $p\Le 2^{Ak}$. For $k\Ge x$ even $p^{O(1)}$ is absorbed by $2^{O_A(k^2/x)}$. The explicit input length in bits is $I$, including the group presentations and the numerical data. We use cutoffs with polynomial time order tests as in Definition~\ref{def:basics-residual-cut}. We count deterministic bit operations. The requested bound is
\begin{equation*}
    2^{O_A(k^2/x)}I^{O(1)}
    \qquad\text{for}\qquad k\Ge U^{O_A(1)}.
\end{equation*}
The exponent in the floor may depend on $A$ and is fixed before the choice of $U$. Any additional floor of a compact comparison must be specified separately. In particular $2^{bk}$ with a variable $b$ can be an auxiliary size. It cannot be used as a retained degree by absorbing $b$ into $A$. A retained count of positions is separate from the length of one value at a position.
\end{definition}

An alphabet $\Omega$ witnesses a linear module when we can obtain that module by taking a subspace and a quotient in $\F_p[\Omega]$, with the actual induced action. The test is on the sizes of the alphabets for the individual quotients of a flag. In particular it will make sense even when there are many copies of a module.

\begin{definition}\label{def:interfaces-contracts-witness}
The direction $V$ of a genuine affine action is a vector space over $\F_p$, with $p\Le 2^{Ak}$. A \emph{permutation witness} for the direction consists of an explicit invariant flag of the linear module on a permutation cover $D\to G$ of retained degree with fine kernel. Each successive quotient is explicitly a subquotient of a permutation module for $D$ on a retained alphabet.
Supply the alphabet action, the two invariant subspaces of the permutation module giving the subquotient and its equivariant identification with the specified grade of the flag. Separate copies and direct sums are allowed by refining the flag. Thus many grades can be used without a single permutation domain enlarged by the total length of the flag.

We also allow the dual presentation, using the orthogonal complement flag and the dot product on a permutation module. The scalar extensions used in proofs are represented by field bases. They preserve the same permutation action on each copy. The linear action of $D$ on $V$ itself factors through the displayed map to $G$. No extra choice of a witness changes an affine offset.
\end{definition}

For the other hypothesis, consider a permutation group on $d$ letters and a set of disjoint odd cycles of equal prime length different from $p$. In the permutation module every coordinate vector lies in a space on which at most one cycle acts. The product of the differences from the identity for two distinct cycles is zero. On the $b$-th tensor power the analogous assertion holds for $b+1$ different cycles, by taking the basis of ordered $b$-tuples. We will specify a condition of this kind on the \emph{actual} remaining modules at certain classical factors.

\begin{definition}\label{def:interfaces-contracts-support}
Suppose $L$ is medium. In a current subgroup $H\Le G$ let $C_H$ be its projection to $C$. Take the residual of $C_H$ in Lemma~\ref{lem:basics-residual-least} with $\theta=C_{\mathrm{test}}\alpha^2$. Thus the quotient has no nonalternating nonabelian simple composition factor above the medium cutoff. Call this least normal subgroup the \emph{heavy residual}. Use its defining-$p$ part $R_p$ of Lemma~\ref{lem:basics-residual-primes}, with $P_p=O_p(R_p)$. By Lemma~\ref{lem:basics-residual-natural} we can use the natural classical groups over the simple factors of the perfect central product $R_p/P_p$.
The test is made on the pure copy $(R_p,1)\Le H$. To see the inclusion put $K=\{c\in C_H:(c,1)\in H\}$. The quotient $C_H/K$ is an image of the second projection of $H$, hence a section of $L$. It has no factor above the medium cutoff among the nonalternating simple factors. Thus $K$ contains the heavy residual.

For each simple factor of this product take an ordinary or paired natural block initially having at least $d/4$ axes or pairs, where $d$ is the natural dimension of the factor. The chosen axes must accommodate the cycles below and leave the stipulated spare axis or pair. For a block of $h$ axes use the prime-field group $\SL_h(p)$ there, with the contragredient action on the partners when present. On a unitary block the conjugation on the prime entries is trivial.
The block and its maps are chosen on this very factor. Use the natural chart of the current test, including a chart composed with a central projection from a further compact action when this is how the test is made. Leave at least one spare axis or paired axis in the ambient natural space.

For an odd prime $\ell\in\{3,5\}$ different from $p$, take a family of disjoint $\ell$-cycles on its axes, with their partners. Take more than $b_*$ such cycles, where $0\Le b_*\Le U$ is an integer. Use an elementary abelian group of simultaneous lifts through the $p$-kernel over the specified cycle matrices.

In the linear action on the direction or its dual extend scalars to diagonalize this group. The \emph{support size} of a character is the number of listed generators on which it is nontrivial.

Every character that occurs must have support size at most $b_*$. Equivalently, if the listed simultaneous lifts are $e_1,\ldots,e_m$ and $\rho$ is the linear action, then
\begin{equation*}
    \prod_{i\in J}\bigl(\rho(e_i)-1\bigr)=0
    \qquad (J\subseteq\{1,\ldots,m\},\ |J|=b_*+1).
\end{equation*}
Indeed each character space contributes the product of its scalar differences, and the order of the cycle group is prime to $p$. A list of independently chosen, possibly noncommuting lifts would not give this test.

The block is used in the natural perfect cover before projecting to the central product. The tested permutation matrices give a faithful copy of the cycle group in that product. Indeed a nonidentity product is nonscalar even before using the spare axis. We can lift through $P_p$ by taking a Sylow $\ell$-subgroup of the preimage of this cycle group, since the kernel is a $p$-group. A supplied paired image over these same cycle matrices in $\SL_h(p)$ suffices. The true linear action and the natural block action must be read on common elements over the indicated pure copy. Require a $p$-group kernel over the cycle group in this joint image.
Where physical lifts are used one first retains the actual subgroup and the old reference projections. Each test is per factor, with no simultaneous choice of physical lifts across different factors.

The support hypothesis asks for the stated bound on a family of cycles for each such factor. It applies on the current affine restrictions used by a call and on the two homogeneous sides. In particular it may be supplied uniformly for all subgroups of the original $G$ on the given direction. No support input is required for factors of another defining characteristic or for a medium compact coordinate.
\end{definition}

Here is how we use the support hypothesis on a direction of the kind returned in Lemma~\ref{lem:interfaces-products-eliminate}. Let $W$ be an affine direction with offset map $d$. Suppose a normal subgroup $A_0$ acts by translations with image $M_0=d(A_0)$ and write $D_{\mathrm{row}}=M_0^\perp\Le W^*$. An earlier test on an invariant set of linear forms spanning $E\Le D_{\mathrm{row}}$ can leave exactly the maps $g$ satisfying $d(g)\in E^\perp$. The translations by $M_0$ are still available. Thus on the remaining group the direction after removing those translations is
\begin{equation*}
    E^\perp/M_0,\qquad (E^\perp/M_0)^*\cong D_{\mathrm{row}}/E.
\end{equation*}
The identification restricts linear forms in $D_{\mathrm{row}}$ to $E^\perp$. At a fixed group element $g$ the returned offset is $d(g)+M_0$.

A support bound on the row quotient $D_{\mathrm{row}}/E$ suffices for the returned direction, since the characters on the dual are the inverse characters. The test must use the group still acting after the preceding point conditions. A bound on selected lifts in the group before those conditions requires a separate argument to apply here.

The following is a list of tasks, whose cost we will have to prove. In the middle task, a position can already carry a complete answer to an earlier comparison. This lets us state the new comparison without specifying how the old one was solved.

\begin{definition}\label{def:interfaces-contracts-comparison}
Use the actual group on the two coordinates and an arbitrary allowed subcoset. Each operation must give a complete answer with real preimages, including the two self-comparisons if the cross fails. The size requirement is Definition~\ref{def:interfaces-contracts-sizes}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Medium compact coordinate and fine second coordinate.} Assume $C$ medium and $L$ fine. Compare two points for a genuine affine action with Definition~\ref{def:interfaces-contracts-witness}. The offsets on generators may be arbitrary subject to the cocycle law.
\item \emph{Prescribed positions.} Assume $L$ medium, with no additional restriction on the kernel over $C$. A retained position set has an explicit action of $G$. At each position on either side there is one object. A blank may be used as an object with its own type. The complete maps between each pair of objects are supplied as cosets in the group of allowed maps, or as empty sets.
They have identity, composition and inverse laws and send the indicated position to the indicated position. Find all maps satisfying the prescribed object maps simultaneously.
\item \emph{General compact coordinate and medium second coordinate.} Assume $L$ medium and $\ker(G\to C)$ fine. Compare affine points as in the first operation, now with Definition~\ref{def:interfaces-contracts-support} at the heavy defining factors. No support bound is imposed on the medium factors above the fine cutoff.
\end{enumerate}
In the second operation the complete maps may first be given in an ambient group of the stated form. An allowed subgroup or subcoset then requires restriction to the exact intersections. In all three operations a supplied map between copies of the input can first be used to identify their coordinates.

The order of the operations matters. The first problem uses a position comparison with a fine second coordinate. This gives the medium string calculations needed in the second problem. We use the full second operation for the affine tests in the third problem.
\end{definition}
\fi

\section{Permutation witnesses on the original letters}\label{sec:interfaces-cover}
\ifoutline\else

Consider an elementary abelian chief factor $E/F$ of a group $A$ acting on $\Omega$. Lemma~\ref{lem:basics-linear-witness} gave us a realization on the letter module, with the desired conjugation matrices. There is a difficulty in using this realization. It applies to a subgroup $X\Le A$. The physical permutation needed in a comparison may lie outside $X$.

Following \citet[Appendix~K]{HJSub26}, we keep the physical permutation and use a second permutation for the matrix. We will make the extra kernel nilpotent. This is important in applying Lemma~\ref{lem:interfaces-products-low}. All programs below are straight-line programs in the supplied group generators, using multiplication and inversion.

\begin{lemma}\label{lem:interfaces-cover-cover}
Suppose $A$ acts faithfully on $\Omega$ and $E/F$ is an elementary abelian $p$-chief factor. Write $r:A\to\GL(E/F)$ for conjugation. In polynomial time one can construct $X_0\Le A$ satisfying
\begin{equation*}
    r(X_0)=r(A),\qquad X_0\cap\ker r\text{ is nilpotent}.
\end{equation*}
Each $a\in A$ given as a permutation has a computable $x_0\in X_0$ with $r(x_0)=r(a)$. The module $E/F$ and its dual for $X_0$ have explicit subquotient witnesses on $\Omega$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:basics-linear-witness} with a Sylow $p$-subgroup of $E$. It gives $X$ on $\Omega$ and, for every generator $a_i$ of $A$, a corrected generator $x_i=e_i a_i\in X$ with $e_i\in E$. Thus $r(x_i)=r(a_i)$ since $E$ centralizes $E/F$.
Express $a$ by constructive membership in the $a_i$ and evaluate the same program in the $x_i$. The resulting $x$ has matrix $r(a)$.

Compute $D_X=\ker(r|_X)$ by Proposition~\ref{thm:basics-groups-operations}. Take $X_0$ with $X=X_0D_X$ and nilpotent intersection $X_0\cap D_X$ by Lemma~\ref{lem:basics-groups-supplement}. Express $x$ in the joint generating list of $X_0,D_X$. In the program replace the generators of $D_X$ by the identity. In the image of $r$ this substitution changes none of the inputs to the program. Evaluation therefore yields $x_0$ with the required matrix. No homomorphic choice of $x_0$ as a function of $a$ is needed.
The original witnesses restrict to $X_0$. All membership calculations have been on permutation groups.
\end{proof}

For a single role, the extra permutations give the group
\begin{equation*}
        \{(a,x_0)\in A\times X_0:r(a)=r(x_0)\}.
\end{equation*}
Its projection onto $A$ is surjective. For a family of roles we will take a copy of the second coordinate for each role, with transport between these copies when the roles move.

\begin{lemma}\label{lem:interfaces-cover-lifts}
Let a given permutation group $G$ permute roles with genuine maps of their alphabets transporting the specified elementary abelian chief factors. For each orbit choose a representative $o$ and actual maps $t_i:o\to i$ identifying the corresponding chief factors. Assume that at $o$ all resulting self-maps belong to the given group $A$ there. One can compute a permutation cover $D\to G$ retaining $G$ as its first action, with one witness copy per role and nilpotent kernel.
Take the witness coordinates from the groups $X_0$ of Lemma~\ref{lem:interfaces-cover-cover}. Within these coordinates the cover consists exactly of the lifts whose witness matrices agree with the physical maps on each transported chief factor. The same conclusion applies to an allowed representative between two systems after a supplied genuine identification.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:interfaces-cover-cover} once per orbit. For a generator $g$ with component $g_i:i\to gi$ the self-map to be lifted at the representative is
\begin{equation*}
    a_i(g)=t_{gi}^{-1}g_i t_i.
\end{equation*}
Choose $x_i(g)\in X_0$ with $r(x_i(g))=r(a_i(g))$. Let the resulting lift act on the first domain by $g$ and between the copies indexed by $i,gi$ by $x_i(g)$. Include the independent kernels $X_0\cap\ker r$ at the roles.

The identity $a_i(hg)=a_{gi}(h)a_i(g)$ gives compatibility of products. In fact, in the product of two lifts the matrix of $x_{gi}(h)x_i(g)$ is $r(a_i(hg))$, even if the product differs from another representative over $hg$. Every legal first action has a word in the generators, hence a lift by this construction. Two lifts over the same element differ by a tuple of the listed independent kernels. This proves both claims about the cover. A product of the independent kernels is nilpotent, since each is nilpotent. The same lift procedure for the given representative and subsequent composition supply the entire permitted coset.

The subquotient maps in the transported charts identify the direct sum of the coefficient modules equivariantly. The witness alphabet is the disjoint union of the indicated copies. The construction takes polynomial time in the list of roles, the permutation domains and the supplied coefficient data. For an elementary abelian normal section of an image one can first refine the preimage with a chief series, use its elementary factors and the resulting flag. The lifts just constructed only assert compatibility of the linear actions.
All offsets are retained on the original coordinates.
\end{proof}

For example, after comparing an affine coordinate there is a smaller group and there may be a new simple quotient to consider. We can continue to use the old alphabets by retaining the preimage of the subgroup under the same cover.

\begin{lemma}\label{lem:interfaces-cover-inherit}
A permutation witness flag for a linear module pulls back to subgroups on the same cover. It induces a flag on invariant subquotients, duals, finite scalar extensions and any fixed tensor power. A constituent of a restriction can always be sourced on a specific original alphabet, or, for tensor powers, on a Cartesian product of the corresponding original alphabets. The linear flag assertions are independent of the kernel size of the cover.
The fine-kernel condition for a witness is used separately where needed. All operations have fixed polynomial cost for fixed tensor arity, measured in the data and the displayed field degrees.
\end{lemma}

\begin{proof}
Pull back generators and their actual actions. Let $V_i$ be the original flag and $R\Le S$ invariant for the current subgroup. Use the flag
\begin{equation*}
    \bigl((S\cap V_i)+R\bigr)/R\quad\text{on }S/R.
\end{equation*}
The map from $S\cap V_i$ to a new grade kills $S\cap V_{i-1}$. It therefore exhibits that grade as a quotient of the image in $V_i/V_{i-1}$. The witness subquotient follows by ordinary inverse images and quotients on the supplied permutation module. The identification with the original matrices is preserved at each step.

Take annihilators in reverse order for duality. A field basis for scalar extension uses copies of the old alphabet. Filter tensor products in one coordinate at a time and use exactness over a field. The tensor of permutation modules is the permutation module on the Cartesian product of the alphabets. Each factor of an invariant tensor subquotient thus has a source on one such product.
If a simple submodule is given, its first nonzero intersection with the flag injects it into the corresponding grade. General simple sections follow by applying the subquotient construction first.

In particular a new simple quotient selected after imposing an affine condition uses the preimage of the \emph{new} group on the original witnesses. Each word still projects to the same first action, and the transported equations for its matrices from Lemma~\ref{lem:interfaces-cover-lifts} restrict and pass to the quotient. Recomputing a Sylow correction on a newly chosen group is unnecessary.
Once the subgroup actions are given, the remaining maps are obtained by linear algebra on the supplied flags.
\end{proof}
\fi

\section{Comparing successive affine quotients}\label{sec:private-translations}
\ifoutline\else

Two different reductions in dimension will be useful. We can divide out the translations belonging to a normal subgroup, or we can first test for agreement on an invariant quotient. In the first operation the remaining correction can always be made. In the second we still have an affine comparison to solve.

\begin{lemma}\label{lem:interfaces-cover-translations}
Let $J$ act on a prime-field affine space by $jv=\rho(j)v+d(j)$. Suppose $N\triangleleft J$ and $\rho(N)=1$. Write $U_N=d(N)$. Given the action on generators and the permutations for $J$ and $N$, the affine transport of $v$ to $w$ can be solved by quotient transport modulo $U_N$ through $J/N$ followed by polynomial work with the original permutations. In particular one may use any supplement of $N$ for the quotient.
If the direction is simple for $J$, then either $U_N=0$ or $N$ is transitive on the affine space.
\end{lemma}

\begin{proof}
The map $d|_N$ is additive and
\begin{equation*}
    d(jnj^{-1})=\rho(j)d(n).
\end{equation*}
Thus $U_N$ is an invariant prime subspace. To store lifts of a basis, express its vectors as combinations of generator displacements and use the same coefficients as exponents in products of generators of $N$. Their order in the product does not affect the displacement. On the quotient the action factors through $J/N$. Lift a successful element $a$, choose $n\in N$ with $d(n)=w-av$, and use $na$. For the source-group generators correct instead to $v$ and for the target-group generators to $w$. Include the full kernel of $d|_N$ in each group.
Indeed we have the following matrix homomorphism on $N$.
\begin{equation*}
                    n\longmapsto
                    \begin{pmatrix} I & d(n)\\ 0 & 1\end{pmatrix}.
\end{equation*}
Its kernel is precisely the required subgroup. Use Proposition~\ref{thm:basics-groups-operations} on the permutation cover.

Every corrected map satisfies the equation. Every solution maps to a quotient solution. Two solutions with the same quotient label differ by the kernel just adjoined. If a supplement is used, take the image of its completed answer in $J/N$ and lift back to all of $J$ before the correction. Simplicity gives the last claim by invariance.
\end{proof}

\begin{lemma}\label{lem:interfaces-cover-successive}
For an affine direction of dimension $r$ over the prime field, complete transport can be computed using at most $r$ quotient comparisons on each of the source, target and cross runs. Each comparison can use a simple direction for its current group. Alternatively it can use a specified invariant flag of the initial group throughout, one whole grade at a time.
\end{lemma}

\begin{proof}
If the direction is zero, return the entire permitted set. Otherwise, after pulling the target back along an allowed representative, choose an invariant proper subspace $W$ of the current direction. In the simple option take it maximal by Proposition~\ref{thm:basics-groups-operations}. Compare the images of the current points $v,w$ modulo $W$. On success let $a$ be the returned map and $J_1$ the source stabilizer of $v+W$.
On the affine space $v+W$ compare $v$ to $a^{-1}w$ under $J_1$. In the coordinates $v+u\leftrightarrow u$ the action is
\begin{equation*}
    u\longmapsto \rho(j)u+(jv-v),\qquad j\in J_1.
\end{equation*}
The term in parentheses belongs to $W$. Thus the remaining operation is genuine affine transport, even if the previous action was linear. For instance, for the linear shear $(x,y)\mapsto (x+y,y)$ over $\F_p$, the fixed quotient value $y=1$ leaves the translation $x\mapsto x+1$ on the fiber.

A map $b\in J_1$ succeeds on that fiber exactly when $ab$ sends $v$ to $w$. Every solution $g$ of the original comparison gives such a $b=a^{-1}g$ since $g(v+W)=a(v+W)=w+W$. Restore $a$ on the left. For a flag use the next lower space at each step. Strict dimension decrease proves termination, also for the zero space.

Every step returns the full group on the entrance domains. Recompress generators on the original permutations and restrict any old witness flag by Lemma~\ref{lem:interfaces-cover-inherit}. There is no product of search trees across completed quotients. The two homogeneous computations are carried out from their own initial groups, independently of a failure of the cross.
\end{proof}

The shear in the last proof shows why arbitrary offsets occur in our first and third comparison problems. Even the second problem, with no vector space in its statement, will use affine comparisons inside its solutions. We next study an action needed for comparisons at the nonalternating simple factors, the action of a classical group on a restricted list of positions.
\fi
\space%
\fi

\ifnum\LastChapter>15
\chapter{Short orbits in a matrix group}\label{ch:matrices}
\ifoutline\else
Consider a transitive action of a matrix group $Q$ on a set of colored points. Suppose $Q$ contains $\SL_r(p)$, and some element of this special linear group changes a color. If the points are the one-dimensional subspaces of $\F_p^r$, we can read their colors on the nonzero vectors. This gives us a function on the vector space which is changed by the special linear group. Inspecting all the entries costs only $p^r$ evaluations. Listing the possible changes of basis would cost $p^{\Theta(r^2)}$.

In this chapter the points can be given by quite different actions. What matters is that the orbit is short, in the sense that its log size is small compared with $r^2\log p$. We will obtain the analogous function of a short tuple of vectors for several classical groups acting together. The issue is to retain a color change even when the same tuple could be used for several points.

This begins the matrix comparison used at the large nonalternating factors. Its hypotheses and running time will be local to Chapters~\ref{ch:matrices}--\ref{ch:phases}. The application to the comparisons of Chapter~\ref{ch:private} starts in Chapter~\ref{ch:core}.
\fi

\section{A comparison with several primes}\label{sec:matrix-parameters}
\ifoutline\else

We use the separation by characteristic in \citet[Section~5 and Appendix~F]{HJSub26} and the matrix method of \citet[Theorem~5.1 and Appendix~E]{CL26}. In the latter theorem the set of primes is fixed and the joint matrix representation is faithful. Here the characteristics may grow with the dimension. Also an element acting trivially on all the matrix spaces can still permute the colored points.

Our goal in Theorem~\ref{thm:matrix-matrix-strings} will be to compare two strings on a set $\Omega$ in bit time
\begin{equation*}
                  2^{O(M^{2-1/256})}(I+2)^{O(1)},
\end{equation*}
where $M$ bounds the total dimension and $I$ is the input length. We specify the parameters now so that the losses due to the characteristics will be visible throughout.

The search keeps the original matrices even as the group decreases. On a small simple layer of their algebra we can try all possible actions and pass to the kernel. On large layers we test whether the group realizes a product of elementary classical groups. If some part of that product is missing, we shall find a short table on vectors witnessing its absence. Even if the product is present, a comparison through the remaining nilpotent kernel may give such a table. The table may rule out a match or force one correspondence of quadratic refinements. Otherwise we choose a target object and list possible preimages covering all matches. The drop in a dimension sum pays for trying this list.

\begin{definition}\label{def:matrix-parameters-scale}
Take an integer $M$ tending to infinity and a finite nonempty set $\cP$ of primes. Let
\begin{equation*}
    L=\max(2,\max_{p\in\cP}\log p),\qquad
    |\cP|,\ L\Le M^{1/8192}.
\end{equation*}
We call dimension over the prime field the prime dimension. The parameter $M$ bounds the sum of these dimensions in the representation being used, including a dual and a trivial line for each prime. The same upper bound may be used if the representation is much smaller. Define
\begin{equation*}
    \begin{gathered}
        D=\lfloor M^{1/128}\rfloor,\quad C=\lfloor M^{3/128}\rfloor,\quad w=\lfloor M^{119/128}\rfloor,\quad j=\lfloor M/(100C)\rfloor,\\
        J=\lfloor j/1000\rfloor,\quad u=\lfloor M^{1/6}\rfloor,\quad t_0=\lfloor w/(100DC)\rfloor,\quad t_*=t_0+4DC.
    \end{gathered}
\end{equation*}
These letters are local to the matrix calculation. Their roles are as follows.
\begin{itemize}[leftmargin=1.8em]
\item $M/D$ separates small and large dimensions over endomorphism fields. The number of large directions is at most $D$.
\item $w$ is the maximum tuple length for color refinement. The short tables supplied to refinement have arity at most $t_0/10$. The larger $t_*$ leaves room to extend the tuples.
\item $p^j$ is the cutoff for small classes of one-vector extensions in characteristic $p$. The factor $C$ bounds how fast their span is allowed to grow. $J$ controls the later density estimates, and a shrinkage by a factor greater than $p^u$ makes it economical to adjoin another vector to the tuple.
\end{itemize}
All logs are binary except those marked by a base. The cutoffs involving rational powers can be implemented by integer comparisons. The condition on $L$ bounds bit lengths. We shall be able to enumerate the field elements, but the losses in our density estimates will have to be polynomial in $L$.
\end{definition}

\begin{lemma}\label{lem:matrix-parameters-slack}
Uniformly in the primes, the following bounds hold for sufficiently large $M$.
\begin{equation*}
    \begin{gathered}
        LD^2 Cw=o(j),\quad D^2C=o(w),\quad j=o(M/D),\quad (2DC+1)t_*\Le w/8,\quad DC(t_*+1)\Le w/50,\\
        M/u=o(t_0),\quad (1+u)^4(1+L)^6=o(J),\quad M^{7/4}=o(Mw),\quad L M w=o(M^{2-1/256}).
    \end{gathered}
\end{equation*}
Moreover $LM^2/D$ and $LM^2D^2/C$ are $O(M^{2-1/256})$.
\end{lemma}

\begin{proof}
The exponents of $j,w,t_0$ are $125/128,119/128,115/128$. In the first estimate $D^2 Cw$ has exponent $124/128$, leaving more than $1/8192$. In the two estimates with fixed fractions of $w$, the ratios tend to $2/100$ and $1/100$.

The exponents $5/6$ and $2/3+6/8192$ are smaller than those of $t_0$ and $J$, respectively. The local cost uses $LMw$, of exponent at most $1+119/128+1/8192$. For the two cumulative branching costs use $D^{-1},D^2/C=O(M^{-1/128})$. The loss from two in each is at least $1/128-1/8192>1/256$.
\end{proof}

\begin{definition}\label{def:matrix-parameters-inputs}
A group $\Gamma$ is given by generators on a faithful permutation domain, with matrices on $V_p$ over $\F_p$ for each $p\in\cP$. The matrices form homomorphisms and the spaces satisfy
\begin{equation*}
    \sum_p(2\dim V_p+1)\Le M.
\end{equation*}
Another given action is on a set $\Omega$ with $\log(2+|\Omega|)\Le M^{3/2}$. An \emph{invisible} normal subgroup $K$ fixes $\Omega$ and is killed by all the matrix maps. The effective group $\Gamma/K$ embeds in a product $\prod_p\Gamma_p$ so that each matrix map is induced by $\Gamma_p\to\GL(V_p)$ with a $p$-group kernel. Assume $\log|\Gamma/K|\Le M^3$.

The actions on $\Omega$ and on the $V_p$ are given on the same generators. The action on $\Omega$ need not factor through the matrices. The embedding and the individual $\Gamma_p$ serve only as promises. In fact one may use as $K$ the actual joint kernel on $\Omega$ and the matrices whenever there is a possibly smaller invisible kernel with the stated embedding property. We explain this replacement below.

All computations use actual generators on the cover, or the paired faithful action of the resulting image on $\Omega$ and the vector domains. The bit length $I$ counts the supplied actions, the matrices and the explicit input colors. If a domain is empty its action condition is void.
\end{definition}

We will repeatedly change the representation by factoring out a normal $p$-subgroup in one characteristic. Nilpotence of the joint matrix kernel alone does not suffice. Take $\cP=\{2,3\}$ and let $\Sym(3)$ act regularly on $\Omega$. Over $\F_2$ send the odd permutations to a fixed nonidentity two-dimensional unipotent matrix of order two and the even permutations to the identity. Use a trivial representation over $\F_3$. The joint matrix kernel has order three and is nilpotent. Killing the image in characteristic two is a change with $2$-group kernel on that image. The resulting joint kernel is all of $\Sym(3)$ and is no longer nilpotent. The embedding in Definition~\ref{def:matrix-parameters-inputs} fails here. The projection at two would have $2$-group image, and that at three would be trivial since $\Sym(3)$ has no nontrivial $3$-group quotient.

\begin{lemma}\label{lem:matrix-parameters-kernels}
Restrict to any subgroup of the input group. In each characteristic compose the matrix projection with an arbitrary homomorphism of its current image having a $p$-group kernel. On the joint faithful image on $\Omega$ and the original matrices the resulting kernel is nilpotent, has all prime divisors in $\cP$, and has log order at most $M^3$.
\end{lemma}

\begin{proof}
Work first with the image of the current subgroup $G$ in $\Gamma/K$. For a prime $p$ let $G_p$ be its projection to $\Gamma_p$ and write the coordinate maps as
\begin{equation*}
    G_p\xrightarrow{\;\pi_p\;}\pi_p(G_p)\Le\GL(V_p),
    \qquad \tau_p:\pi_p(G_p)\longrightarrow Q_p,
\end{equation*}
where $\tau_p$ is the further homomorphism. Both $\ker\pi_p$ and $\ker\tau_p$ are $p$-groups, so $\pi_p^{-1}(\ker\tau_p)$ is a $p$-group. The simultaneous kernel embeds into the product of these groups.

Its individual primary components are recovered by powers, using the Chinese remainder theorem, so it is a direct product of its Sylow groups. This proves nilpotence. A quotient retains this property. Passing to the joint faithful image only divides by elements already killed by the resulting matrix projection. The size bound follows by restriction and quotient.

For the promised replacement of $K$, take the image in $\Gamma/K$ of the kernel on $\Omega$ and all the original matrices. This normal subgroup lies inside the joint matrix kernel and splits as the product of its primary components by the same powering. Each component is supported in only its own factor and is normal in that factor's attained projection. Quotient the attained factors by these components. The original matrix maps still factor, each with a kernel of prime power order in its own characteristic. Inside the effective group the kernel of the resulting product action is precisely the product removed.
\end{proof}
\fi

\section{Extending a match of vectors}\label{sec:matrix-geometry}
\ifoutline\else

The large layers will be taken over extensions of the prime fields. We use the geometry of \citet[Appendix~E.2]{CL26}. The linear maps below are over the specified field $F$ of order $p^f$, even when we count dimensions over $\F_p$. We allow a polynomial in the size of the vector domain in our cost. In particular we can find elements of specified norm, or construct an involution by field powering, by direct computation.

\begin{definition}\label{def:matrix-geometry-factors}
Use the following full groups $P$ on a space $X$ of dimension $r$ over $F$.
\begin{itemize}[leftmargin=1.8em]
\item For $\GL(X)$ take two named directions $X,X^*$, acted on by a matrix and its inverse transpose. Use the evaluation pairing.
\item For a nondegenerate alternating or Hermitian form $B$ take the full isometry group. There is one direction. In the Hermitian case the field has a specified nonidentity involution $a\mapsto\bar a$. In the other cases the bar means the identity.
\item For a quadratic form $Q$ with nondegenerate polar form $B$ take the full group preserving $Q$, again on one direction. Its polar form is $Q(x+y)-Q(x)-Q(y)$.
\end{itemize}
In a space with a form, $B$ is linear in the second slot and $B(y,x)=\epsilon\overline{B(x,y)}$, with $\epsilon=-1$ for alternating forms and $1$ otherwise. A singular vector means any vector in the alternating case, a vector with $B(x,x)=0$ in the Hermitian case, and one with $Q(x)=0$ in the quadratic case. A hyperbolic pair $e,h$ consists of singular vectors with $B(e,h)=1$. A \emph{hyperbolic frame} is an ordered list of hyperbolic pairs, distinct pairs orthogonal. A hyperbolic basis is such a frame spanning the space. The two halves are the spans of the first and second members of the pairs.
\end{definition}

We record the cancellation argument, including the case of a quadratic form in characteristic two. All dimensions and determinants in the classification are over $F$.

\begin{lemma}\label{lem:matrix-geometry-split}
A nondegenerate space with form splits as a sum of hyperbolic planes and a remainder of dimension at most two. The isometry class of any nondegenerate orthogonal complement is determined by the full space and the summand removed. Existence tests and constructions cost $p^{O(f(r+1))}$ bit operations.
\end{lemma}

\begin{proof}
A singular nonzero vector can be supplied with a partner. First arrange pairing one and then add a multiple of the singular vector to the partner. For example, in the Hermitian case replacing a tentative partner $h$ by $h+ce$ adds $c+\bar c$ to its norm. In the quadratic case it adds $c$ to its quadratic value. Split off the resulting plane and continue on the perpendicular space. This finishes the alternating case. A Hermitian form has a vector of nonzero norm whenever the form is nonzero, since otherwise evaluating on $x+ay$ for every scalar and using the trace pairing forces every pairing to vanish.

For the Hermitian case diagonalize and use the surjectivity of the norm to change each nonzero entry to one. Two such entries have a nonzero isotropic vector. Here trace is surjective because $t+\bar t$ is a nonzero linear map to a one-dimensional space over the fixed field, and the norm is onto by cyclicity of the finite-field multiplicative group. These descriptions classify alternating and Hermitian spaces by dimension.

In the quadratic case $r\Ge3$, sum $1-Q(x)^{|F|-1}$ over $x\in F^r$, computing the sum in the coefficient field. Each expanded monomial has a variable of degree less than $|F|-1$. Summing over it gives zero, including for degree zero. Thus the number of zeros is divisible by the characteristic and is greater than one. Continuing splits off hyperbolic pairs.

In odd characteristic diagonalization classifies these nondegenerate quadratic forms by dimension and determinant square class. Indeed two identical nonsquare entries can be replaced by two ones. Every scalar is a sum of two squares since the set of squares and a translated reflection of it each have size $(|F|+1)/2$. Find a vector of value one on that plane and diagonalize its complement, which has square coefficient. Determinant square classes multiply under orthogonal sums.

In characteristic two any anisotropic residual plane has a basis $e,h$ with $Q(e)=1$ and $B(e,h)=1$. Changing $h$ by $ce$ changes its value by $c^2+c$. Anisotropy forces the value outside the image of that additive map, which has index two, proving uniqueness. Put $q=|F|$ and let $Z(U)$ be the number of zeros in $U$.

Adjoining a hyperbolic plane changes $Z(U)$ to $qZ(U)+(q-1)|U|$, by counting products of two coordinates. Thus adjoining a hyperbolic plane multiplies $Z(U)-|U|/q$ by $q$. This difference starts positive for the zero space and negative for an anisotropic plane. It distinguishes the two possible types in each positive even dimension. All nonzero values have equal multiplicity by scaling, so
\begin{equation*}
    Z(U\perp W)=Z(U)Z(W)
      +\frac{(|U|-Z(U))(|W|-Z(W))}{q-1}.
\end{equation*}
The coefficient of $Z(W)$ is $(qZ(U)-|U|)/(q-1)\ne0$. This proves cancellation in the last case as well. Vector scans, field arithmetic, and elimination suffice in the stated time.
\end{proof}

The subspace spanned by a short tuple can be degenerate. We give the construction for a short tuple because the resulting enlargement of its span will be useful as well.

\begin{lemma}\label{lem:matrix-geometry-extension}
For a tuple of total length $t$ in the named directions, assume $r>20(t+1)$. A match of its linear relations within each direction, all its pairings and, where present, its quadratic values extends to an element of the full group. The extension can be found in $p^{O(f(r+1))}$ bit operations.
\end{lemma}

\begin{proof}
For two dual directions take bases of the two specified spans. Put their pairing matrix into a rectangular identity block with zeros elsewhere, doing identical basis changes for the two tuples. For the remaining vectors on the first side choose new dual partners by solving the pairing equations. The chosen partners are independent modulo the old dual span, since the old span annihilates those remaining vectors. Supply primal partners of the remaining old dual vectors, requiring zero evaluation by the dual vectors paired so far. Finish with dual bases.

For a form, let $U$ be the subspace spanned by a tuple. Its restricted polar or sesquilinear pairing has a radical $D$. Choose a complement $U_0$ of $D$ in $U$, so $U_0$ is nondegenerate. In $U_0^\perp$ choose partners of the radical basis with the required identity matrix of cross pairings. Together they give a nondegenerate enclosure of dimension at most $2t$, by the nonsingular cross pairing. In characteristic two the quadratic form need not vanish on the radical. Its values there are fixed by the data, since the pairings and quadratic values on a spanning list determine the form on its span.

In the complement of that enclosure take fresh hyperbolic pairs by Lemma~\ref{lem:matrix-geometry-split}. Add vectors from these pairs to the chosen partners to make the partners singular and mutually orthogonal. To realize prescribed correction values on $d=\dim D$ vectors take $v_i=e_i+\sum_j c_{ji}h_j$ on $d$ pairs. There are this many pairs since $r-2t>2d+2$. Then
\begin{equation*}
    B(v_i,v_j)=c_{ij}+\epsilon\overline{c_{ji}}.
\end{equation*}
Fill the off-diagonal entries triangularly to obtain the required pairings. The diagonal entries control quadratic values directly or Hermitian norms by trace. Use zero for unused entries. This preserves the original cross pairings and gives matching enclosures on both sides. Their complements match by cancellation. These choices prove the assertion with the stated cost.
\end{proof}
\fi

\section{Short roots and the last hyperbolic plane}\label{sec:matrices-roots}
\ifoutline\else

When we lift an action to the natural spaces, we will usually know the group only up to an abelian quotient. We need to extend a short match in the smaller group. We also need a generating family which the full group permutes, with each generator described by just two vectors.

\begin{definition}\label{def:matrix-geometry-roots}
For a general linear factor call the following maps \emph{short roots}. Take all nonidentity maps $1+x\varphi$ with $\varphi(x)=0$, acting also on the dual. With a form the \emph{short roots} are the maps
\begin{equation*}
    w\longmapsto w+B(e,w)z-\epsilon B(z,w)e,
\end{equation*}
for independent perpendicular singular $e,z$. Denote by $E$ the subgroup generated by the short roots. These descriptions use every permissible pair of arguments. For $g\in P$, conjugating a form root replaces $(e,z)$ by $(ge,gz)$. Conjugating a linear root replaces $(x,\varphi)$ by $(gx,\varphi g^{-1})$. Thus $P$ normalizes $E$.
\end{definition}

In characteristic two, restricting to coordinate pairs can give a proper subgroup of the symplectic group.

\begin{lemma}\label{lem:matrix-geometry-natural}
For all sufficiently large $r$, $E$ is the natural perfect group $C_X$ of Definition~\ref{def:basics-classical-models} on $X$. In particular for an alternating form in characteristic two we have $E=P$.
\end{lemma}

\begin{proof}
The linear roots have determinant one. For a form, extend the two perpendicular vectors of a root to distinct hyperbolic pairs, using the construction of Lemma~\ref{lem:matrix-geometry-extension}. Keep $e$ first in pair one. If $z'$ is the partner supplied with $B(z,z')=1$, take $(\epsilon z',z)$ as pair two. Then $B(\epsilon z',z)=1$, including for an alternating form in odd characteristic. In coordinates $(x,y)$ on the two halves the root makes the changes
\begin{equation*}
                         x_1\longmapsto x_1-x_2,\qquad
                         y_2\longmapsto y_2+y_1 .
\end{equation*}
It acts trivially on the perpendicular summand. It therefore lies in the copy of $\SL_2(F)$ on one half with its inverse adjoint on the partners. Adjoin a third hyperbolic pair. The resulting copy of $\SL_3(F)$ is perfect and therefore lies in the derived group of the isometry group. Thus $E\Le C_X$ in each case.

The subgroup $E$ is normal and contains a nonscalar element. Simplicity modulo the center gives $E Z(C_X)=C_X$, and taking derived groups gives $E=C_X$.
\end{proof}

We next give a version of transitivity that keeps the supporting space small even near the end of an ordered frame.

\begin{lemma}\label{lem:matrix-geometry-partners}
In a space with form of sufficiently large dimension, fix an orthogonal splitting into $s$ hyperbolic pairs and an anisotropic remainder. Any ordered hyperbolic frame of $s-1$ pairs can be mapped to the first $s-1$ by an element of $E$, likewise for shorter frames. This takes $p^{O(f(r+1))}$ bit operations.
\end{lemma}

\begin{proof}
Fix a pair $e,h$. For $z$ perpendicular to this pair put
\begin{equation*}
    U_e(z,a)w=w+B(e,w)z+
             \bigl(aB(e,w)-\epsilon B(z,w)\bigr)e.
\end{equation*}
Take $a$ arbitrary for an alternating form, $a+\bar a=-B(z,z)$ for a Hermitian form and $a=-Q(z)$ for a quadratic form. The map fixes $e$ and takes $h$ to $h+z+ae$. These are exactly the singular partners of $e$. On a vector $w$ perpendicular to the pair it adds $-\epsilon B(z,w)e$, restoring orthogonality to the new partner. It preserves all pairings and any quadratic values on the complement. Hence it is an isometry.

For alternating and Hermitian forms it belongs to $E$ by Lemma~\ref{lem:matrix-geometry-natural}, since it is unipotent and has determinant one. For a quadratic form direct composition gives
\begin{equation*}
    U_e(z,-Q(z))U_e(z',-Q(z'))
                 =U_e(z+z',-Q(z+z')) .
\end{equation*}
For nonzero singular $z$ the map is a short root. Singular vectors span the perpendicular space. Indeed, its hyperbolic pairs consist of singular vectors, and we can cancel the quadratic value of any vector of the anisotropic remainder by adding a vector on a hyperbolic pair. This proves membership in $E$ also in this case.

Now work in the orthogonal complement of the pairs already matched. It still contains at least two hyperbolic pairs. All partner changes with parameters in this complement fix the earlier pairs and belong to the group $E$ of the \emph{whole} space by the preceding argument. This avoids any minimum dimension requirement for an isometry group on the complement.

Let $x,y$ be independent singular vectors in the complement. We claim they have a common singular partner $v$ with
\begin{equation*}
                         B(v,x)=B(v,y)=1.
\end{equation*}
If $B(x,y)=0$, solve the two equations and add a multiple of $x$ to $v$ to make it singular. This keeps both equations, and the correction uses the trace in the Hermitian case. If $B(x,y)\ne0$, their span is a hyperbolic plane. Solve the equations in that plane and correct the value on a perpendicular hyperbolic plane, available by Lemma~\ref{lem:matrix-geometry-split}. Such a plane represents every required value, by a product of coordinates or a trace. An alternating form needs no correction.

A partner change at $v$ now takes $x$ to $y$. For dependent nonzero vectors go through a third singular vector independent of them. This matches first members. A partner change fixing the matched first member matches the second. Repeating proves the lemma. The operations use linear systems, the splittings and field scans, with at most $r$ pairs to match.
\end{proof}

\begin{lemma}\label{lem:matrix-geometry-elementary}
For all sufficiently large $r$, with an absolute threshold, $E$ is perfect and irreducible on each named direction over the prime field, and $P/E$ is abelian of order $p^{O(f)}$. The extension in Lemma~\ref{lem:matrix-geometry-extension} can be made in $E$ when $t=o(r)$. Such extensions and generating sets of both groups can be found in time $p^{O(f(r+1))}$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:matrix-geometry-natural}. For $\GL(X)$ the special linear group is transitive on nonzero vectors. The determinant gives the quotient and can be adjusted on one spare coordinate of the completed dual bases. Enumerate the roots and scalings of that coordinate to generate the two groups. The dual action is irreducible as well, either by transitivity or by taking annihilators for the trace of evaluation.

For a form the singular vectors span $X$, by cancellation on a hyperbolic pair as above. For $v\ne0$ take a singular $e$ with $B(e,v)\ne0$. Take a nonzero singular $z$ perpendicular to $e,v$ and independent of $e$, using a pair perpendicular to a nondegenerate enclosure of their span. For the root $u$ on $e,z$,
\begin{equation*}
                             (u-1)v=B(e,v)z .
\end{equation*}
Thus every nonzero invariant prime-field subspace contains a nonzero singular vector. By Lemma~\ref{lem:matrix-geometry-partners} it contains all nonzero singular vectors, including every nonzero multiple of any one of them. This proves the prime-field assertion.

The quotient is abelian by the determinant in unitary type, equality in symplectic type and the definition of $\Omega(X)$ in orthogonal type. Fix a splitting as in Lemma~\ref{lem:matrix-geometry-partners}. For $g\in P$ apply that lemma to the images under $g$ of all but the last pair. After left multiplication by an element of $E$, the resulting map is supported on the last plane and the anisotropic remainder, of total dimension at most four. Enumerating the isometries there gives the order bound and, together with all roots, generators for $P$.

Finally let $g\in P$ match the two tuples. Enclose the first tuple in a nondegenerate space $W$ of dimension at most $2t$ as in Lemma~\ref{lem:matrix-geometry-extension}. Enlarge $W$ to a hyperbolic space of dimension $2\dim W$. Indeed on $\dim W$ fresh perpendicular pairs the triangular construction in that lemma realizes a copy of the negative of the form on $W$, by prescribing its matrix and any quadratic values on a basis. The diagonal in the sum of the two copies is totally singular of half the dimension. Supplying hyperbolic partners successively, clearing the remaining diagonal basis vectors against each new partner, gives the desired splitting. There is room for these choices since $t=o(r)$.

Put the pairs of the enlargement first in a splitting and call their ordered frame $\cF$. Since at least one pair is left over, Lemma~\ref{lem:matrix-geometry-partners} supplies $a\in E$ with $a(g\cF)=\cF$. Thus $a^{-1}$ agrees with $g$ on $W$. All enumerations and constructions are within the stated bound.
\end{proof}

\begin{lemma}\label{lem:matrix-geometry-coordinate-roots}
In a fully hyperbolic space of sufficiently large dimension, take just the short roots whose two vectors are multiples of members of different coordinate pairs. These generate $E$, except for the even-characteristic symplectic space, where they generate the elementary group for the quadratic refinement declaring the given basis singular.
\end{lemma}

\begin{proof}
Opposite halves give the Levi maps for elementary shears as in Lemma~\ref{lem:matrix-geometry-natural}, with arbitrary coefficient by scaling one of the vectors. Two vectors from the same half give an off-diagonal pair of entries of an upper or lower shear in Definition~\ref{def:basics-classical-packets}. The free entry runs over $F$. Products therefore give both linked rectangles of Lemma~\ref{lem:basics-classical-linked}. That lemma and Lemma~\ref{lem:matrix-geometry-natural} prove the assertion. In the exceptional case the coordinate generators all preserve the refinement and give exactly the orthogonal choice of rectangles.
\end{proof}
\fi

\section{A small frame with a large stabilizer}\label{sec:matrix-windows}
\ifoutline\else

Here the goal differs slightly from the one in Chapter~\ref{ch:classical}. We will encode a frame on the original directions, allowing a quadratic form as an additional argument. We can drop the orientation imposed by the additional vector of Lemma~\ref{lem:basics-classical-orientation}, provided we account for the remaining choices. They form an abelian group. This is the use of frames in \citet[Appendix~E.2.4]{CL26}.

\begin{definition}\label{def:matrix-windows-supports}
Write $E\Le P$ for the elementary and full groups. In the linear case split the space as a direct sum of two spaces and use the dual splitting on its dual. With a form, take a nondegenerate orthogonal decomposition with the retained part fully hyperbolic. A frame specifies ordered bases of the deleted space, and in the linear case also of its dual summand.

In the even-characteristic alternating case specify in addition a quadratic refinement with the given polar pairing, hyperbolic on the retained space. Such refinements differ by squares of linear forms, because their difference is additive and homogeneous of degree two and squaring is an automorphism of $F$. Conversely adding the square of any linear form gives a refinement of the same pairing, possibly of a different type.

The supported group is the elementary group on the retained space, fixing the deleted space pointwise. For the even-characteristic alternating space take the elementary orthogonal group of the retained refinement. We call the dimension of the deleted space $h$.
\end{definition}

\begin{proposition}\label{thm:matrix-windows-support}
Let $H\Le E$ and $a=\log_p[E:H]$. If $r=\dim_F X$ is large and $a=o(fr^2)$, then $H$ contains a supported group with
\begin{equation*}
    h=O(1+a/(fr)).
\end{equation*}
All constants are absolute, including for varying fields. Here we assert existence. Below we will find such a frame by searching in order of increasing $h$.
\end{proposition}

\begin{proof}
If $H=E$, keep the entire space in the linear case. For a form keep all hyperbolic pairs of a splitting, taking a split refinement on them in the symplectic case in characteristic two. This costs at most two dimensions by Lemma~\ref{lem:matrix-geometry-split}.

Otherwise apply Lemma~\ref{lem:basics-classical-single-frame} using $E=C_X$ from Lemma~\ref{lem:matrix-geometry-natural}. Its bound on the deleted dimension is
\begin{equation*}
                  O\bigl((\log_{p^f}[E:H])/r\bigr)
                         =O(a/(fr))=o(r).
\end{equation*}
Thus the frame cannot be a full basis. It cannot be empty since its stabilizer lies in $H$. The supported group of Definition~\ref{def:matrix-windows-supports} fixes that earlier frame. Indeed it fixes the specified vectors and covectors, and in the exceptional symplectic case the derived orthogonal group fixes also the vector for the split refinement. Hence it lies in $H$. We keep the refinement in that case, with no orientation entry.
\end{proof}

\begin{lemma}\label{lem:matrix-windows-frame}
For a frame with $h=o(r)$, let $R$ be its supported group and let $H$ be the stabilizer of the frame data in any intermediate group $E\Le Q\Le P$. Then
\begin{equation*}
    R\triangleleft H,\qquad H/R\text{ is abelian},\qquad
    |H/R|\Le p^{O(f)},\qquad [Q:R]\Le p^{O(fr(1+h))}.
\end{equation*}
One may use a product of such frames and the simultaneous stabilizer in an intermediate subgroup between the products of the elementary and full groups, multiplying the indicated upper bounds.
\end{lemma}

\begin{proof}
Fixing the two bases in linear type preserves the dual decomposition. In a space with form, fixing the deleted space pointwise preserves its perpendicular. Hence the frame stabilizer acts faithfully on the retained part in its full group, respecting any specified refinement. It contains the corresponding elementary group. This last inclusion also holds for a quadratic refinement inside a symplectic factor because its short roots are symplectic short roots. The restriction of $H/R$ to the quotient of the retained full group by that elementary group is injective. Apply Lemma~\ref{lem:matrix-geometry-elementary} on the retained part. Counting the ordered vectors and dual vectors costs at most $p^{2frh}$ choices, and any refinement argument costs at most $p^{fr}$ more. Multiplying this bound on $[Q:H]$ by $[H:R]$ gives the index estimate. The simultaneous quotient embeds in the product of the individual abelian quotients.
\end{proof}
\fi

\section{Reading a color on vectors}\label{sec:matrix-cosets}
\ifoutline\else

A frame nearly specifies a point of the orbit. It leaves an abelian group of choices which must be made compatibly at different frames. We use the paired arrays of \citet[Lemma~E.2.6]{CL26}. The root descriptions above let us use two additional vectors to form an array, even when a form is present.

\begin{definition}\label{def:matrix-cosets-tuples}
Take a product $P=\prod_iP_i$ of full groups, with named directions and pairings as in Definition~\ref{def:matrix-geometry-factors}. Write $E=\prod_i E_i$ for the product of their elementary subgroups. A named table assigns a color to every ordered tuple of vectors of designated direction types. Its arity is the tuple length.

A list of tables includes their names as part of the input. An element acts simultaneously on all arguments in its respective directions, fixing table names and colors. A restricted domain can be recorded by a separate membership bit and an arbitrary common entry outside that domain.
\end{definition}

\begin{lemma}\label{lem:matrix-cosets-vector-reading}
Suppose $E\Le Q\Le P$ is given by generators, and an explicit $Q$-orbit $Qx$ has two colorings with the target not invariant under $E$. Write $r_i$ for the natural dimensions, $p_i^{f_i}$ for the field sizes and
\begin{equation*}
    a_i=\log_{p_i}|Qx|=o(f_i r_i^2),
\end{equation*}
uniformly as $\min_i r_i\to\infty$. Put $h_i=O(1+a_i/(f_i r_i))$ for the deletion allowances in Proposition~\ref{thm:matrix-windows-support}.

One can construct two tables of the same name and argument types, one for each coloring. Every original match in $Q$ matches the tables, and $E$ still changes the target table. Their arity is at most $2\sum_i h_i$ plus one argument for each required refinement and two additional arguments. The construction has bit cost at most
\begin{equation*}
    2^{O(\sum_i f_i r_i(1+h_i)\log p_i)}
              (I+2)^{O(1)},
\end{equation*}
where $I$ bounds the explicit input size.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A lifted action.} Since $[E_i:E_i\cap Q_x]=|E_i x|\Le |Qx|$, applying Proposition~\ref{thm:matrix-windows-support} on each factor gives a product $R$ of supported groups fixing $x$. Find the frames by increasing the number of deleted coordinates on each factor. Enumerate the indicated vectors and possible refinements, and test the actual root generators of each candidate complement at $x$. The complementary spaces come from linear equations. Test the type by Lemma~\ref{lem:matrix-geometry-split}. This finds a suitable choice without making any assumption about compatibility of independently chosen coset representatives.

Use the same point and frames for both colorings. Let $H$ stabilize the full frame data in $Q$. Then $A=H/R$ is abelian by Lemma~\ref{lem:matrix-windows-frame}. Give the coset sets $D=Q/H$ and $D'=Q/R$ the left $Q$-action.

We have two $Q$-maps out of $D'$,
\begin{equation*}
    D\longleftarrow D'\longrightarrow Qx,\qquad
    gH\longleftarrow gR\longmapsto gx.
\end{equation*}
Pull a coloring back to $\widetilde c$ on $D'$ along the second map. The fibers of the first are right $A$-torsors by $(gR)(hR)=ghR$, since $R$ is normal in $H$. This action commutes with the left $Q$-action. Only $R$ is required to fix $x$, so the coloring need not descend to $D$.

\textup{(2)}\enspace \emph{Removing the abelian choices.} For $b\in D$, a short root $u$ on one factor, and a lift $d$ of $b$ to $D'$, record the following array up to a single common translation on its indices,
\begin{equation*}
    \bigl(\widetilde c(da),\widetilde c(uda)\bigr)_{a\in A}.
\end{equation*}
The orbit of the array under translation is independent of $d$. The two entries use the same shift. For example, if $A$ has order two and each fiber has one dark and one light point, a single fiber up to translation always has the same record. The paired array also detects whether the root carries dark to dark, as in Figure~\ref{fig:shifts}. Transport of the original colors implies transport of these records, with conjugation on the roots.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    point/.style={circle,minimum size=9pt,inner sep=0pt,draw=Ink,line width=.65pt},
    dark/.style={point,fill=Ink},light/.style={point,fill=white},
    box/.style={draw=Accent!65,rounded corners=5pt,fill=Accent!4}]
  \foreach \a/\b in {0/0,5.75/1} {
    \begin{scope}[xshift=\a cm]
      \foreach \x/\name in {0/b,3/ub} {
        \draw[box] (\x-.54,-.04) rectangle (\x+.54,1.70);
        \node at (\x,2) {$\name$};
      }
      \node[dark] (l) at (0,1.26) {};
      \node[light] (m) at (0,.4) {};
      \ifnum\b=0
        \node[dark] (r) at (3,1.26) {};
        \node[light] (t) at (3,.4) {};
      \else
        \node[light] (r) at (3,1.26) {};
        \node[dark] (t) at (3,.4) {};
      \fi
      \draw[gi arrow] (l)--node[above] {$u$}(r);
      \draw[gi arrow] (m)--node[above] {$u$}(t);
      \node[below=3pt] at (0,-.04) {$dA$};
      \node[below=3pt] at (3,-.04) {$udA$};
    \end{scope}
  }
\end{tikzpicture}

\caption{The fibers $dA$ and $udA$ for $|A|=2$. Each row joins $da$ to $uda$ for a common index $a$. Filled and open circles denote the two colors.}
\label{fig:shifts}
\end{figure}

Suppose the records of the target were invariant under $E$. Compare the records at $(b,u)$ and $(gb,gug^{-1})$ using $d$ and $gd$ as lifts. Let $A_b$ be the period subgroup of $a\mapsto\widetilde c(da)$. The first entries give, in additive notation for the shift and for each $g\in E$,
\begin{equation*}
    A_{gb}=A_b,\qquad
    \widetilde c(gda)=\widetilde c\bigl(d(a+\delta_g(b))\bigr),
             \qquad \delta_g(b)\in A/A_b.
\end{equation*}
The shift is unique modulo periods and, since $A$ is abelian, independent of $d$. In particular the shift found from the first entries is independent of $u$. The second entries compare the lifts $ud$ and $(gug^{-1})gd=gud$ with this same shift. Thus $\delta_g(ub)=\delta_g(b)$ since $A_{ub}=A_b$. Roots generate $E$. On each $E$-orbit of $b$ the shifts are therefore constant in $b$.

For $g,k\in E$, applying the two shift rules gives
\begin{equation*}
    \delta_{gk}(b)=\delta_k(b)+\delta_g(kb)
                   =\delta_k(b)+\delta_g(b)\quad\text{in }A/A_b.
\end{equation*}
Hence $g\mapsto\delta_g(b)$ is a homomorphism to an abelian group. It is zero by perfection of every factor in Lemma~\ref{lem:matrix-geometry-elementary}. This would make $\widetilde c$ invariant under $E$, contradicting the target condition by surjectivity of $D'\to Qx$.

\textup{(3)}\enspace \emph{Ordinary vectors only.} Use a bit indicating one record color whose target class is moved by $E$, with the same name on the source. Enumerate $D$ as the orbit of the frame data. For a general linear root use the vector and functional of Definition~\ref{def:matrix-geometry-roots}, and for a form use the two root arguments there.

Use every valid description, including different descriptions of a single root. Restrict to one factor name witnessing failure and set the indicator to zero on invalid descriptions and outside the orbit of the chosen frame. The enlarged domain still witnesses failure since every element of $Q$ transports descriptions.

On a symplectic factor $i$ over a field $F_i$ of characteristic two, a refinement variable can be converted to a vector variable by the matrix
\begin{equation*}
    \bigl((-1)^{\Tr_{F_i/\F_2}(Q_0(v))}\bigr)_{Q_0,v}.
\end{equation*}
Include every refinement as a row. There are as many rows as columns. The entrywise product of distinct rows is the sign of the absolute trace of the square of a nonzero linear functional. Since trace is invariant under squaring, its entries sum to zero by additive character orthogonality. This is an invertible matrix over the rationals and it intertwines the natural actions on refinements and vectors. Indeed replacing $(Q_0,v)$ by $(Q_0\circ g^{-1},gv)$ fixes the displayed entry. Apply this matrix in each such coordinate, summing over the refinement index. The resulting integer values serve as ordinary colors and preserve both the necessary matches and the noninvariance.

\textup{(4)}\enspace \emph{Cost.} The bounds in Lemma~\ref{lem:matrix-windows-frame} permit explicit orbit traversal, lifting the generators of the frame stabilizer and traversing its quotient by $R$. Membership in $R$ uses its generators on the natural spaces. To test a root at $x$, first express it in the given generators on the vector domains. Then evaluate the same program on $Qx$, by Proposition~\ref{thm:basics-groups-operations}. All factor choices are tested before their product is taken.

One can find a moved record class by checking the root generators. Sorting over the common translations, traversing the indicated root arguments and carrying out the integer transforms all cost a fixed power of the sizes of these arrays. Transform entries need only the sum of the logarithms of the numbers of refinement choices plus a constant number of bits. These bounds give the stated time.
\end{proof}

A match of the tables need not match the original colors. We will use the tables to restrict a search in which each remaining case is still tested on the original strings. Our next task is to keep track of the dimension lost in such restrictions, even when the fields and the simple layers change.
\fi
\space%
\fi

\ifnum\LastChapter>16
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{The comparison on a prescribed action}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Changes of dimension and forms}\label{ch:dimension}
\ifoutline\else
An invertible prime-field linear map $T$, acting on both coordinates, preserves the graph of a linear endomorphism $F$ precisely when $TF=FT$. If $F$ supplies multiplication by a generator of a larger field, fixing its graph imposes linearity over that larger field. There need be no invariant proper nonzero subspace. For example, the group of invertible $2$-by-$2$ matrices over $\F_{p^2}$ is transitive on the nonzero vectors of $\F_p^4$ and hence irreducible. The prime dimension is still four. The dimension over the commuting field has dropped from four for $\GL_4(p)$ to two for this subgroup.

We will allow three kinds of objects in a matrix search, lists of points, subspaces and graphs. We must be able to find all maps taking one proposed object to another. We must also be able to pay for the number of proposals, using a decrease on the same spaces throughout the search. For this we keep both dimensions of every distinct simple type. The example explains one of the terms in our sum. There is another issue when the graph identifies two different simple types. After imposing that graph, counting the same type twice could miss the decrease altogether.

We first establish monotonicity under arbitrary restriction. We then give the transporter algorithm, including the corrections for forms in characteristic two, and prove a decrease for the lists, subspaces and graphs used for branching.
\fi

\section{Two dimensions of a simple module}\label{sec:matrix-dimension}
\ifoutline\else

We follow \citet[Appendices~E.1.1 and~E.3]{CL26}. All modules in the dimension counts are over the prime field at first. For each simple module the commuting linear maps form a field. Both the field and the simple modules can change when we restrict the algebra. We include the algebra argument to specify what we can compute within the dimension bound.

\begin{definition}\label{def:matrix-dimension-layers}
For a unital algebra $B\subseteq\End_{\F_p}Z$ with $n=\dim_{\F_p}Z>0$, take a composition series of $Z$ as a left $B$-module. Call its successive quotients the \emph{simple layers}. Take one representative $X_i$ of each type among these layers. Write
\begin{equation*}
    K_i=\End_B X_i,\quad
    f_i=[K_i:\F_p],\quad
    r_i=\dim_{K_i}X_i,\quad
    m_i=\dim_{\F_p}X_i=f_i r_i.
\end{equation*}
We use the word type for the isomorphism class as a $B$-module. Its multiplicity in a composition series of $Z$ is denoted by $e_i$. The field assertion and independence of the series are proved below.
\end{definition}

\begin{lemma}\label{lem:matrix-dimension-algebra}
Each $K_i$ is a field. The multiplicities are independent of the series. Taking the simultaneous action on the distinct types gives
\begin{equation*}
    B/\mathfrak r=\prod_i\End_{K_i} X_i,\qquad
    \mathfrak r^n=0,\qquad
    \sum_i m_i\Le n.
\end{equation*}
The kernel $\mathfrak r$ is the largest nilpotent two-sided ideal, the radical of $B$. It is preserved by all anti-automorphisms. Any lift of a unit in the quotient is a unit. The description, including flags, fields, projections, ideal powers and lifts of matrix units, costs $p^{O(n)}(I+2)^{O(1)}$ deterministic bit operations from a spanning list or algebra generators for $B$, of input bit size $I$. Here lifts mean preimages, without a requirement to preserve products.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Flags.} Two simple submodules are identical or have direct sum. In the latter case compare flags starting with the two submodules by first going to that direct sum in either order and continuing by the same flag above it. Induction on dimension in the quotients by the two first submodules gives independence for arbitrary flags. Thus counting one copy of each type gives the asserted bound on the sum.

\textup{(2)}\enspace \emph{The fields.} A nonzero endomorphism of a simple module has zero kernel and full image. Thus each endomorphism ring is a finite division ring. To see that it is a field let a finite division ring have center of order $q$ and dimension $a$ over that center. If $a>1$, the dimension $b$ of the centralizer of any noncentral element is a proper divisor of $a$, by taking a basis over this division subring. The class equation of the unit group then gives
\begin{equation*}
    q^a-1=q-1+\sum_{\text{noncentral classes}}\frac{q^a-1}{q^b-1}.
\end{equation*}
The value at $q$ of the $a$-th cyclotomic polynomial divides the left side and every term of the sum, by factoring $X^a-1$ and $X^b-1$ into the monic factors for exact orders. Those factors have integer coefficients by induction and monic division. Each primitive root $\xi$ of order $a$ has $|q-\xi|>q-1$, so the cyclotomic value exceeds $q-1$. This contradicts the equation and proves commutativity.

\textup{(3)}\enspace \emph{Surjectivity.} Choose a $K_i$-basis in each $X_i$. Prescribe the images of their members in succession, using a single algebra element. Assuming earlier images are arbitrary, the changes at the next member obtainable by killing the earlier members form a submodule. If this submodule is zero, the last image is a $B$-linear function of the earlier images.

Indeed addition and left multiplication of the prescribing algebra elements give the linearity and equivariance. A nonzero map between simple modules is an isomorphism. Hence this function uses only the earlier members of the same type, with coefficients in the endomorphism field. Evaluation at the identity contradicts independence. The submodule of changes therefore fills the next simple module, proving surjectivity.

\textup{(4)}\enspace \emph{Kernel and construction.} Every kernel element lowers the flag, so $n$ factors suffice for zero. A nilpotent ideal kills every simple module, since otherwise its action on that module would be surjective as a span, remaining so under all powers. Thus the kernel contains every nilpotent ideal and is invariant under all anti-automorphisms. A lifted inverse modulo this ideal gives both a left and a right inverse after finite geometric series corrections.

Starting with the identity and the generators, enlarge a basis by products with the generators until the span stops growing. There are at most $n^2$ enlargements. On each successive quotient scan nonzero vectors and take a generated submodule of least dimension. It is simple since a proper nonzero submodule contains a vector with a smaller generated submodule. Solve linear systems for homomorphisms of layers, endomorphism fields and the simultaneous projection. A field obtained this way has at most $p^n$ elements, since $f_i\Le m_i\Le n$.

Bases and identifications can be computed by independence tests and a search over the images of a multiplicative generator. The multiplicative group of a finite field is cyclic since a finite abelian group has an element of order its exponent and the number of roots of a polynomial bounds its order in this case. The remaining operations on ideals and lifts are linear algebra in dimension at most $n^2$.
\end{proof}

We will sometimes know a field commuting with the new action before we know its simple layers. We give the estimate with any such field. In particular the dimension over a larger field can be used directly, even when that field does not preserve a chosen composition series.

\begin{lemma}\label{lem:matrix-dimension-restriction}
Suppose $X$ is one old simple type with dimensions $m=f r$ and endomorphism field $K$. Let $B'\subseteq B$ be a unital subalgebra with the same identity. Write $Y$ for the distinct new types occurring in $X$ on restriction to $B'$. For any field $F\subseteq\End_{B'} X$ containing the identity,
\begin{equation*}
    \sum_Y m_Y\Le m,\qquad \sum_Y r_Y\Le\dim_F X.
\end{equation*}
In particular $\sum_Y r_Y\Le r$ by taking $F=K$. If $Y$ occurs with multiplicity one in $X$, then $F$ embeds in $K_Y$.
\end{lemma}

\begin{proof}
The first bound counts distinct types in a composition series. For the second, a chosen flag of $B'$-submodules need not be stable under the old scalar field. Put $g=[F:\F_p]$ and take a composition series for the algebra generated by $B'$ and $F$ on $X$. On each layer take a simple $B'$-submodule. Its translates by $F^\times$ span the layer by simplicity for the larger algebra. These translates are isomorphic as $B'$-modules, and each has intersection zero with the preceding sum or is already contained there. Hence the layer has the form $Y^a$ as a $B'$-module. The action of $F$ gives a unital embedding
\begin{equation*}
    F\hookrightarrow\Mat_a(K_Y).
\end{equation*}
This proves the last assertion when $Y$ has total multiplicity one. For arbitrary multiplicity the column space $K_Y^a$ is an $F$-space, so $a f_Y/g$ is a positive integer. The dimensions of the layer satisfy
\begin{equation*}
    \dim_F(Y^a)=\frac{\dim_{\F_p}(Y^a)}{g}
                 =\frac{a f_Y}{g}\, r_Y\Ge r_Y.
\end{equation*}
Summing over these $F$-stable layers and retaining each $Y$ just once proves the second inequality.
\end{proof}

We now fix the spaces used for the entire search. Passing from a group to its linear span may create many new maps. We are interested here in the action of that span on each simple layer. Later we shall compute with the actual group of allowed maps.

\begin{definition}\label{def:matrix-dimension-charges}
For the input of Definition~\ref{def:matrix-parameters-inputs} use
\begin{equation*}
    Z_p=\F_p\oplus V_p\oplus V_p^*,
\end{equation*}
with the nondegenerate symmetric form
\begin{equation*}
       \bigl\langle(a,v,\lambda),(b,w,\mu)\bigr\rangle
                    =ab+\lambda(w)+\mu(v).
\end{equation*} The action is trivial on the line and inverse transpose on the last summand. The resulting adjoint involution is denoted by $\#$. For a subgroup $G$ take $B_p(G)$ to be the prime-field linear span of its represented matrices on $Z_p$. It is a unital algebra closed under $\#$ since the group elements have $g^\#=g^{-1}$. The scalar on the distinguished line gives a homomorphism $\epsilon_p$ fixed by $\#$.

For such algebras or unital subalgebras on the same spaces define the following quantities, with separate types for different primes.
\begin{equation*}
    \Psi=\sum_p \sum_{i\ne\epsilon_p}e_i m_i,\qquad
    \Phi=\sum_p\sum_i(m_i^2+r_i^2).
\end{equation*}
Here $\epsilon_p$ in the first sum denotes the type of the distinguished line. The distinction uses the actual line even when some former nontrivial types restrict to it. If two distinct old types restrict to the same simple module, their two contributions to $\Phi$ become one. In $\Psi$, each nontrivial copy still contributes its prime dimension.
\end{definition}

\begin{corollary}\label{cor:matrix-dimension-decreasing}
One has $\Psi\Le M$ and $\Phi\Le 2M^2$. Neither increases along a descending chain of unital subalgebras of these algebras, including chains from subgroup restrictions.
\end{corollary}

\begin{proof}
The bounds follow by summing prime dimensions. An old layer is refined by taking a new composition series on it. An old copy of the distinguished type remains such a copy, proving monotonicity of $\Psi$. For $\Phi$ apply Lemma~\ref{lem:matrix-dimension-restriction} separately below each old type. The sum of squares of nonnegative numbers is at most the square of their sum. New types arising under different old ones are then counted only once.
\end{proof}

When a subgroup acts trivially on a formerly nontrivial simple layer, its copies contribute nothing further to $\Psi$. Fixing a graph can leave all layers below a nontrivial type nontrivial. For $\Phi$ we shall be able to use just the containment of the span in a suitable subalgebra.
\fi

\section{Isometries in an algebra with involution}\label{sec:matrix-adjoint}
\ifoutline\else

Suppose we want all isometries preserving a list of specified subspaces of a space with a form. The endomorphisms preserving each subspace by containment form an algebra. Requiring their adjoints to do the same gives an algebra with involution. It still contains every desired isometry since the adjoint of an isometry is its inverse. However, even inside a full matrix algebra this new algebra may have a large radical.

We adapt the algorithm of \citet[Appendix~E.3.1 and Theorem~E.4.1]{CL26}. For a space of prime dimension $n$ we can afford to traverse $p^{O(n)}$ vectors. A layer of the radical can have dimension of order $n^2$. We will first remove the errors correctable by a linear equation. The remaining obstruction is a module for a product of full matrix algebras. Its small direct summands will let us use a single permutation action on their disjoint union.

\begin{definition}\label{def:matrix-adjoint-adjoint}
Take a unital algebra $B\subseteq\End_{\F_p} Z$ given by a linear basis, where $n=\dim_{\F_p}Z\Ge1$. It has an involutive anti-automorphism $a\mapsto a^*$ given on a basis. For a unit $b=b^*$ set
\begin{equation*}
    \cU(b)=\{u\in B^\times:u^* u=b\}.
\end{equation*}
For this calculation we use the right action $c\cdot v=v^*cv$. Its corresponding left action uses $v^{-1}$. For $u_*\in\cU(b)$ the answer is $u_* P$ where $P$ stabilizes $b$ under this right action, equivalently $(u_* P u_*^{-1})u_*$.
\end{definition}

\begin{lemma}\label{lem:matrix-adjoint-quotient}
In the quotient $S=B/\mathfrak r$ of Lemma~\ref{lem:matrix-dimension-algebra} the involution either interchanges two simple factors by transposes or acts on one by the adjoint of a nondegenerate bilinear or Hermitian form, after compatible field and basis choices.

In $S$ one can decide the equation for $\cU(b)$ and compute a representative and homogeneous generators on success in $p^{O(n)}(I+2)^{O(1)}$ deterministic bit operations for bit size $I$. The full homogeneous group at $1$ consists of independent general linear groups with inverse transpose on their paired directions and independent form groups on the self-paired directions.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Involution.} The radical $\mathfrak r$ of Lemma~\ref{lem:matrix-dimension-algebra} is invariant, so the involution descends. It permutes the minimal central idempotents, identifying the fields in each interchange. After accounting for the action on centers, an anti-isomorphism followed by transpose is a linear matrix algebra isomorphism.

Such an isomorphism is conjugation by a basis change. Indeed, for a nonzero vector in the image of the first diagonal matrix unit, the images of the matrix units $E_{i1}$ applied to it give independent basis vectors with the prescribed action, as multiplication by $E_{1i}$ shows. This puts an exchanged pair into transpose form in the two bases.

On a fixed factor the formula and its square give
\begin{equation*}
    a^*=D^{-1}\bar a^{\mathsf T} D,\qquad
    \bar D^{\mathsf T}=cD,\qquad c\bar c=1.
\end{equation*}
Indeed applying the formula twice gives conjugation by a matrix which must commute with all matrix units, so is scalar. The bar has order dividing two. For a nonidentity bar choose $d/\bar d=c$ by cyclicity of field units. The kernel of $d\mapsto d/\bar d$ consists of the nonzero fixed scalars, so its image has the order of the norm-one subgroup. Replacing $D$ by $dD$ then gives a Hermitian matrix. With trivial bar the matrix is symmetric or, in odd characteristic, skew-symmetric. These choices use linear equations and field scans.

\textup{(2)}\enspace \emph{Matching forms.} On an exchanged pair with $b=(b_1,b_1^{\mathsf T})$ take $(1,b_1^{\mathsf T})$. The two equations agree by self-adjointness. The homogeneous pairs are $(a,a^{-\mathsf T})$. On a fixed factor solve
\begin{equation*}
    \bar a^{\mathsf T}D a=Db.
\end{equation*}
The right side is a nondegenerate form with the same symmetry. For symmetric forms in characteristic two first distinguish alternating and nonalternating forms. A mismatch gives emptiness. Apply Lemma~\ref{lem:matrix-geometry-split} when both forms are alternating, in the Hermitian case and for symmetric forms in odd characteristic. In the last case use half the self-pairing as the quadratic form. In characteristic two every nondegenerate nonalternating symmetric bilinear form is isometric to the identity form of its dimension.

Split off lines of nonzero self-pairing, normalizing by square roots. An alternating plane together with one such line is isometric to three identity lines, since in the identity form in dimension three the perpendicular complement of $(1,1,1)$ is an alternating plane. Repeating converts any residual alternating summand.

\textup{(3)}\enspace \emph{Generators.} Elimination gives generators for a general linear group. For a form treated in Lemma~\ref{lem:matrix-geometry-split}, choose one hyperbolic pair if possible. Enumerate its candidate images and extend each valid match by splitting and cancellation. Recurse on the single complement for the pointwise stabilizer. By the orbit formula these generators and one representative for each image suffice. On an anisotropic remainder of dimension at most two enumerate the group.

For the identity form $B_0$ in characteristic two put
\begin{equation*}
    v=(1,\ldots,1),\qquad
    \lambda(x)=\sqrt{B_0(x,x)}=B_0(v,x).
\end{equation*}
Every isometry fixes $v$. In odd dimension its perpendicular is nondegenerate alternating by the formula for $\lambda$, and each symplectic transformation there extends by the identity on $v$. In even dimension put $A(x,y)=B_0(x,y)+\lambda(x)\lambda(y)$. This is alternating and satisfies $A(v,x)=\lambda(x)$. A radical vector has $\lambda(x)=0$ and hence vanishes by nondegeneracy of $B_0$. The isometries of $B_0$ are exactly the stabilizer of $v$ in the symplectic group of $A$, since fixing $v$ there preserves $\lambda$. Compute this stabilizer on vectors by Proposition~\ref{thm:basics-groups-operations}.

Each matrix factor has natural vector space of prime dimension at most $n$, with all these dimensions summing to at most $n$. There is one recursive complement at each step, with the vector scans charged additively. This gives the time bound. For a representative $u_*$ with $u_*^*u_*=b$, the homogeneous group at $b$ is $u_*^{-1}\cU(1)u_*$.
\end{proof}
\fi

\section{Correcting an approximate isometry}\label{sec:dimension-lift}
\ifoutline\else

For the first lift, a unit modulo the radical has an invertible preimage. The error of its equation will be in the radical. An example shows why solving one linear equation at each power of the radical might not suffice.

Take $B=\F_2[t]/(t^3)$ in its regular representation, with $*$ the identity and $b=1+t^2$. Modulo $t^2$ we can take $u=1$. Every lift $1+ct^2$ of this choice still has square $1$. Yet the other approximate solution $1+t$ has square $b$ exactly. The following calculation finds exactly the part of the error which cannot be changed by the current linear correction and lets the stabilizer of $b$ at the preceding precision act on it.

\begin{proposition}\label{thm:matrix-adjoint-lift}
For the data of Definition~\ref{def:matrix-adjoint-adjoint} of bit length $I$, an empty answer or the full coset $\cU(b)$ can be found in $p^{O(n)}(I+2)^{O(1)}$ deterministic bit operations with absolute exponents.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Initial approximation.} Put $\mathfrak r=\rad B$. For $1\Le i\Le n$ write
\begin{equation*}
    P_i=\{v\in B^\times:v^*bv-b\in\mathfrak r^i\},\qquad U_i=\{u\in B^\times:u^*u-b\in\mathfrak r^i\}.
\end{equation*}
A nonempty $U_i$ equals $u_iP_i$. The case $i=1$ follows from Lemma~\ref{lem:matrix-adjoint-quotient} by lifting all matrices involved and including $1+\mathfrak r$ in the stabilizer. To generate $1+\mathfrak r$, add one to lifts of additive bases in $\mathfrak r^a/\mathfrak r^{a+1}$ for all $a\Ge1$, since multiplication becomes addition on adjacent layers. The quotient lifts are units by Lemma~\ref{lem:matrix-dimension-algebra}.

\textup{(2)}\enspace \emph{An obstruction module.} Given $U_i=u_i P_i$ with $i<n$, work modulo $\mathfrak r^{i+1}$. Put
\begin{equation*}
    V=\mathfrak r^i/\mathfrak r^{i+1},\qquad
    D=\{z\in V:z=z^*\}\big/\{y+y^*:y\in V\}.
\end{equation*}
We use $D$ here for the obstruction space, locally in the proof. The square of $V$ vanishes and the radical annihilates it on both sides. Changing an approximate solution by a right factor $1+y$ with $y\in V$ changes its error by $by+(by)^*$. These are exactly the traces we divide out in $D$, since $b$ is a unit. Thus $D$ records the part still requiring a group action.

There is a unital right module structure over $S=B/\mathfrak r$ given by
\begin{equation*}
    [z]\bar a=[a^*za].
\end{equation*}
Here the bar denotes the quotient. The expression is independent of the lift of $a$. A trace $y+y^*$ is sent to the trace of $a^*ya$. The cross term for $a+a'$ equals $a^*za'+(a^*za')^*$ and thus vanishes in the quotient. This proves additivity in the acting scalar, and multiplication gives the module law. In odd characteristic $D=0$. In characteristic two this construction includes any squaring of extension-field scalars.

We can compute a decomposition into right $S$-modules
\begin{equation*}
                     D=\bigoplus_{\nu=1}^l D_\nu,\qquad
               \dim_{\F_p}D_\nu\Le n,\qquad l\Le n^2.
\end{equation*}
Apply the central idempotents. On each matrix component $\Mat_r(K)$ take a basis of $D E_{11}$ over $K$ for this right action. Each basis vector $z$ gives one summand, the $K$-span of the $z E_{1t}$ for $1\Le t\Le r$. It is a submodule by matrix multiplication. Multiplication by $E_{t1}$ reads the corresponding coefficient at every basis vector. This proves independence. The sum exhausts the component because $\sum_t E_{t1}E_{1t}$ is its identity. Each prime dimension is $r[K:\F_p]\Le n$ by Lemma~\ref{lem:matrix-dimension-algebra}.

\textup{(3)}\enspace \emph{One ordered list.} For $v\in P_i$ the right affine action on $D$ is
\begin{equation*}
    z\cdot v=c(v)+z\bar v,\qquad c(v)=[v^*bv-b].
\end{equation*}
Indeed $c(vv')=c(v')+c(v)\bar v'$. If $z_i=[u_i^*u_i-b]$, the obstruction for $u_i v$ is $z_i\cdot v$. Write $\pi_\nu$ for projection onto the summand $D_\nu$. This projection commutes with right multiplication. The right affine action on the coordinate $D_\nu$ is therefore given by
\begin{equation*}
   \pi_\nu(z\cdot v)=\pi_\nu c(v)+(\pi_\nu z)\bar v.
\end{equation*}
We use the coordinate action. The affine maps need not preserve the summand as a subset of $D$.

Use the disjoint union of the $D_\nu$, of size at most $n^2 p^n$. Transport the ordered list of $\pi_\nu z_i$ to the list of zeros, one in each summand. Fix the images successively by orbits and point stabilizers in Proposition~\ref{thm:basics-groups-operations}, retaining all earlier images. This asks for one element of $P_i$ on the entire list. For a left action use $v^{-1}$ on the right and invert the returned representative. The answer is empty or
\begin{equation*}
              v_*P_i^0,\qquad P_i^0=\{v\in P_i:c(v)=0\}.
\end{equation*}
In the opening example $1+t\in P_2$ translates the obstruction by $[t^2]$. When $D=0$ use $v_*=1$ and $P_i^0=P_i$. Emptiness precludes any lift since every exact solution has zero obstruction.

\textup{(4)}\enspace \emph{Final correction.} For $u'=u_i v_*$ the error $e=(u')^*u'-b$ is a trace in $V$. In the current quotient,
\begin{equation*}
    (1+y)^*(b+e)(1+y)=b+e+by+(by)^*
                     \qquad (y\in V).
\end{equation*}
Since $bV=V$, solve a linear equation for $y$ canceling $e$. Lift $y$ into $\mathfrak r^i$ and use $u'(1+y)$ as $u_{i+1}$. Correct each generator $v$ of $P_i^0$ in the same way with $e=v^*bv-b$.

The corrected generators lie in $P_{i+1}$ and have the full image of $P_i^0$ modulo $\mathfrak r^i$. Since $P_{i+1}\Le P_i^0$, it remains precisely to add the kernel
\begin{equation*}
    \{1+y:y\in\mathfrak r^i,\ by+(by)^*\in\mathfrak r^{i+1}\}.
\end{equation*}
This uses a basis modulo the next ideal power and generators of $1+\mathfrak r^{i+1}$. Conversely a solution at level $i+1$ had to have zero obstruction at step 3. This proves both failure detection and exactness of the new coset.

\textup{(5)}\enspace \emph{Cost.} At level $n$ the ideal power is zero. There are at most $n$ lifting steps. All group operations are on the faithful $p^n$ vectors of $Z$ paired as needed with the action of degree at most $n^2p^n$ on the summands. Use Proposition~\ref{thm:basics-groups-operations} and compress generators to matrices after every operation. A generating list can be pruned by membership since the log order is at most $n^2\log p$. The ideals and the decomposition of the obstruction space use linear algebra in polynomially many coordinates. Thus the cost is as claimed.
\end{proof}
\fi

\section{Transport of specified objects}\label{sec:matrix-objects}
\ifoutline\else

Given subspaces $U$ and $W$ of equal dimension, the condition $a U\subseteq W$ is linear in a matrix $a$. For an isometry taking $U$ to $W$ we have also $a^*W\subseteq U$, another linear condition. The two conditions together will let us apply Proposition~\ref{thm:matrix-adjoint-lift} to a problem involving \emph{two} systems of subspaces. We adapt \citet[Corollary~E.4.2]{CL26}, normalizing the scalar on the extra line directly and keeping the index of the allowed group in the cost.

\begin{definition}\label{def:matrix-objects-setup}
Fix algebras $B_p(G)$ as in Definition~\ref{def:matrix-dimension-charges}. For each prime let the nontrivial distinct types be precisely the directions $X_i$ of a product of full classical groups $P$, with the involution induced by $\#$ on the quotient as in Lemma~\ref{lem:matrix-adjoint-quotient}. Use the field $K_i$ from the type, and $p_i$ for its characteristic.

Assume $r_i>M/D$ for every nontrivial direction. In particular the number of directions and every $f_i$ are at most $D$. On a self-paired direction in characteristic two, distinguish the action of the involution on $K_i$. A nontrivial field involution gives a Hermitian form. For the identity on $K_i$ require an alternating form, possibly with a specified quadratic refinement. On two directions exchanged by the involution take the common field by the identification from the involution. Write $E$ for the elementary product.

For transport in $P$, allow point lists and subspaces in finite direct sums of directions in one characteristic per constraint. Subspaces are over the prime field. Repetitions of the same direction use the same matrix. For a prime-linear map $F:U\to X_j$ on a subspace $U\Le X_i$, its graph $\{(x,Fx):x\in U\}$ is one such subspace. We allow $i=j$. On an alternating direction in characteristic two also allow transport of specified quadratic refinements with that polar form.
\end{definition}

Here the conditions may be given on sums of many repeated spaces. The computation with an involution will count each distinct direction only once. The repetitions occur in the linear equations.

\begin{proposition}\label{thm:matrix-objects-transporter}
Given source and target pairs of the objects of Definition~\ref{def:matrix-objects-setup} and $Q\Le P$ by generators, one can find the complete transporter in $Q$, in deterministic bit time
\begin{equation*}
    2^{O(LM)}(I+2)^{O(1)} [P:Q]^{O(1)}.
\end{equation*}
Here $I$ includes all supplied pairs, the direction data and the generators of $Q$. The index factor is absorbed in the exponential when $Q$ contains $E$.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Polar conditions.} First work in each characteristic separately and keep only polar conditions in place of quadratic forms. Check all dimensions and direction labels. An empty product of groups can be handled directly. On the sum of one line and one copy of each direction of this characteristic form
\begin{equation*}
    A=\F_p\times\prod_{p_i=p}\End_{K_i}X_i.
\end{equation*}
Use its adjoint $*$, identity on the extra line and the prescribed adjoints and transpose exchanges on directions. Let $\epsilon$ be projection to the line. The full polar group in this characteristic consists of $T$ with $T^*T=1$ and $\epsilon(T)=1$.

Form the subalgebra $B$ of $a\in A$ requiring both $a$ and $a^*$ to preserve all target subspaces by containment and to act on each target point as $\epsilon(a)$. It is unital and $*$-closed. In a second linear space $X$ require $a$ to send source subspaces into target subspaces, $a^*$ to send target subspaces into source subspaces, and
\begin{equation*}
    a z_s=\epsilon(a) z_t,\qquad
    a^* z_t=\epsilon(a) z_s,
\end{equation*}
for paired points. We act componentwise on direct sums. These are linear equations with $B X\subseteq X$. Indeed the forward condition is closed under applying a target map last, and the reverse one under applying its adjoint first. For any genuine polar transporter $T$, one has $X=BT$. Indeed $BT\subseteq X$ and for $a\in X$ both $aT^{-1}$ and $(aT^{-1})^*=Ta^*$ satisfy the target conditions. Thus $a=(aT^{-1})T\in BT$. Conversely a member of $X$ with the two unit conditions is a transporter by invertibility and the dimension tests.

\textup{(2)}\enspace \emph{An invertible generator.} Put $\mathfrak r=\rad B$ by Lemma~\ref{lem:matrix-dimension-algebra}. Under $X=BT$, the quotient $X/\mathfrak r X$ is a left regular module of $B/\mathfrak r$. In a component $\Mat_r(K)$ of this latter algebra, the image of $E_{11}$ must therefore be of dimension $r$ over $K$. Test this and choose a basis $b_1,\ldots,b_r$ there. This calculation uses the matrix units of the new semisimple quotient, acting on the module $X/\mathfrak r X$ by any lifts in $B$.

The sum $\sum_t E_{t1} b_t$ generates this component, since acting by $E_{1t}$ reads back $b_t$. Add these sums over components and lift to $a_0\in X$. Given a genuine $T$, write $a_0=cT$. Under the identification with the left regular module, $c$ generates modulo $\mathfrak r$. Hence each matrix coordinate of its image has a left inverse and is a unit. Units lift by Lemma~\ref{lem:matrix-dimension-algebra}. Thus one may test without loss that
\begin{equation*}
    a_0\text{ is a unit},\qquad
    X=B a_0,\qquad a_0a_0^*\in B.
\end{equation*}
The third test follows in the presence of $T$ from $a_0a_0^*=cc^*$. Inverses of invertible elements in a finite unital matrix algebra remain in the algebra, by finite multiplicative order.

\textup{(3)}\enspace \emph{Equation and scalar.} The isometries $T=u a_0$ inside $X$ now correspond exactly to
\begin{equation*}
    u^* u=(a_0 a_0^*)^{-1}\qquad (u\in B^\times).
\end{equation*}
This follows by multiplying $a_0^*u^*u a_0=1$ on both sides by the corresponding inverse factors. Solve by Proposition~\ref{thm:matrix-adjoint-lift} and put the stabilizer on the left. In this coset each $T$ has $\epsilon(T)^2=1$. Normalize by
\begin{equation*}
                         T\longmapsto \epsilon(T)^{-1}T .
\end{equation*}
This is a homomorphism on the polar isometries with either scalar sign. The normalized representative remains in $X$ by linearity. Apply the same homomorphism to the generators of the left group. We obtain exactly the solutions with scalar one, since every such solution is fixed by normalization. Each surviving match is genuine and for any two matches $T_1,T_2$ the element $T_1T_2^{-1}$ stabilizes the target. Conversely all target stabilizers multiply any match to another one, proving completeness. Take the product over characteristics.

\textup{(4)}\enspace \emph{Refinements and index.} For quadratic forms in odd characteristic the polar form determines the quadratic form. On an alternating direction in characteristic two the difference of refinements with the same polar form is the square of a linear functional, by additivity and taking square roots. There are as many refinements as vectors. Impose the required pairs, including preservation of refinements already in $P$, one at a time by orbit and point stabilizer computations with $g\cdot F=F\circ g^{-1}$. Translate each source by the representative already obtained.

It remains to impose membership in the joint group $Q$. For the current coset $A_t x\subseteq P$ seek $a\in A_t$ sending $xQ$ to $Q$. Traverse this orbit of size at most $[P:Q]$ using $Q$-membership to recognize equal cosets. This works also when the projections of $Q$ in different characteristics are coupled. On success return $(A_t\cap Q)ax$ with the stabilizer from this traversal. Use Proposition~\ref{thm:basics-groups-operations} on paired actions throughout, compressing to the original vector actions at each stage.

The dimensions in the algebra computation count each direction only once. Repeated occurrences just enlarge the linear systems by a polynomial in the input. Self-comparisons on both sides can be performed separately. Finally Lemma~\ref{lem:matrix-geometry-elementary} bounds $\log[P:E]$ by $O(\sum_i f_i\log p_i)=O(LM)$.
\end{proof}
\fi

\section{Decrease from a single restriction}\label{sec:dimension-paid}
\ifoutline\else

We have bounded the cost when a single preimage is specified. In Chapters~\ref{ch:orbits} and~\ref{ch:density} the number of preimages tried will depend on an integer $h$. We prove the decrease in the sum of squares of Definition~\ref{def:matrix-dimension-charges} used by \citet[Theorem~E.1.3 and Appendix~E.6.8]{CL26}. The arbitrary commuting field in Lemma~\ref{lem:matrix-dimension-restriction} lets us handle each graph directly.

\begin{definition}\label{def:matrix-objects-paid}
With Definition~\ref{def:matrix-objects-setup} in force, for an integer $1\Le h\Le\lfloor M/(3D)\rfloor$ take one of the following in a single characteristic.
\begin{itemize}[leftmargin=1.8em]
\item An ordered list in one direction with prime-field rank at least $h$.
\item A prime-field subspace of a direction with dimension and codimension at least $h$.
\item The graph of a prime-linear isomorphism between distinct directions, or of a map $F$ on one direction $X_i$ for which $K_i[F]$ is a field strictly larger than $K_i$ in the endomorphism algebra over the prime field.
\end{itemize}
For such an object $O$ write $B[O]$ for the original algebras restricted in the indicated characteristic by the linear conditions for the target subalgebra in Proposition~\ref{thm:matrix-objects-transporter}, using the actions on the corresponding layers, $\epsilon_p$ and $\#$. Write $B$ for the whole family $(B_p(G))_p$. Each resulting algebra is unital. It contains the span of any restricted group whose induced action stabilizes $O$.
\end{definition}

\begin{lemma}\label{lem:matrix-objects-drop}
For every object as just specified,
\begin{equation*}
    \Phi(B)-\Phi(B[O])\Ge \frac{Mh}{2D}.
\end{equation*}
This remains a lower bound for the decrease to any further unital restriction.
\end{lemma}

\begin{proof}
Refine each old layer as in Corollary~\ref{cor:matrix-dimension-decreasing}. The argument there shows that we can count a loss in just one of the two sums, or on just one old type. For an affected direction $i$ we have $m_i\Ge r_i>M/D\Ge3h$.

For an ordered list, its span becomes a sum of copies of the scalar type, and the quotient has prime dimension at most $m_i-h$. For a subspace, take the layers in the subspace followed by the layers of the quotient. Again each new layer has prime dimension at most $m_i-h$. Thus in either case, counting distinct new types $Y$ below $i$,
\begin{equation*}
               \sum_Y m_Y^2\Le(m_i-h)\sum_Y m_Y
                              \Le (m_i-h)m_i.
\end{equation*}
This loses $m_i h$ or more.

For the graph of an isomorphism between distinct directions $X_i$ and $X_j$, preservation of the graph makes the restricted modules isomorphic. Every new type below $i$ already occurs below $j$. We can omit the entire old contribution $m_i^2+r_i^2$ before bounding the new sum by the old one.

For a graph within one direction the restricted algebra commutes with the field $K_i[F]$. This field has degree at least two over $K_i$. Lemma~\ref{lem:matrix-dimension-restriction} gives directly
\begin{equation*}
         \sum_Y r_Y^2\Le\Bigl(\sum_Y r_Y\Bigr)^2
             \Le \bigl(\dim_{K_i[F]} X_i\bigr)^2\Le r_i^2/4 .
\end{equation*}
Thus we lose at least $3r_i^2/4$. All three estimates exceed $Mh/(2D)$. Any further unital restriction preserves the lower bound by Corollary~\ref{cor:matrix-dimension-decreasing}.
\end{proof}

The transporter calculation allows a quadratic refinement as well. We made no assertion about the decrease from such a condition. We will use it only when the object has at most one proposed preimage, so there is no need to pay for a choice of preimages.
\fi
\space%
\fi

\ifnum\LastChapter>17
\chapter{Short tuples and their extensions}\label{ch:orbits}
\ifoutline\else
Suppose that a color table on two copies of a vector space distinguishes the pairs $(x,Fx)$, where $F$ is an unknown invertible linear map. Given the first argument $x$, the second lies in a singleton class. If the two spaces are different named directions, fixing the graph of $F$ gives the decrease in Lemma~\ref{lem:matrix-objects-drop}. If the two directions coincide and $F$ is multiplication by a known scalar, the class gives only a linear relation.

We shall have to distinguish these possibilities when we are given much less information. Over a short tuple $b$, group the possible next entries $x$ by the color of $(b,x)$. In each direction take the span of all small classes. This contains the ordinary span of the entries of $b$ in that direction. We shall prove that either the two spans are equal for every sufficiently short tuple, or we can choose one target object and give a short enough list of possible preimages. The result is Proposition~\ref{thm:matrix-growth-ordinary}.

There are three steps. Fast growth of a span supplies a list of independent points. If growth is bounded, we use the graphs of linear maps, looking first for a subspace or graph we can fix. Finally we consider the maximum possible increase in dimension on adjoining a single vector. The differences of points attaining the maximum may give another subspace we can fix. If this last test also gives no output, an increase greater than one would supply one of the maps already excluded.
\fi

\section{Small classes of extensions}\label{sec:matrix-spans}
\ifoutline\else

We use the short-tuple refinement of \citet[Theorem~E.1.3 and Appendix~E.6]{CL26}, with the parameters of Definition~\ref{def:matrix-parameters-scale} to allow the characteristics to vary. We keep the product $P$ and the directions of Definition~\ref{def:matrix-objects-setup}. We count the preimages that must be tried under a solution, even in cases in which the full orbit of the target object would be too large to list.

\begin{definition}\label{def:matrix-spans-target}
Consider two lists of named vector tables of arity at most $\lfloor t_0/10\rfloor$, with the elementary product $E$ failing to preserve the target list. A solution is a simultaneous transporter in $P$. We call any of the following a \emph{permitted output}. Only the last alternative can require more than one branch.
\begin{itemize}[leftmargin=1.8em]
\item Certify that there is no solution.
\item Give one pair of quadratic refinements that every solution must match on a single unrefined symplectic direction in characteristic two.
\item Choose a target object $O$ and parameter $h$ of Definition~\ref{def:matrix-objects-paid} and return a list containing $g^{-1}O$ for every solution $g$, with
\begin{equation*}
    \log\max(1,\#\text{list})\Le 12LDM h/C.
\end{equation*}
\end{itemize}
In the last case the object and parameter are chosen using the target data alone. The same holds for the target refinement when requested. The working time allowed throughout the target computation is $2^{O(L M w)}(I+2)^{O(1)}$ with absolute constants. Here $I$ includes the tables and the given action data.
\end{definition}

For a simple example of the cost of a list, fix the directions of $s$ arguments. Guessing their preimages can cost $2^{LMs}$. For each further entry in a class of size at most $p^j$ over those arguments we pay at most $2^{Lj}$. We will use the latter rate for vectors which are independent of one another. We need a partition into classes for which the rates are valid also on the source.

\begin{definition}\label{def:matrix-spans-refinement}
Take all ordered tuples of up to $w$ vectors in the disjoint union of the named directions, including the empty tuple. The initial colors record the directions, all linear relations in each direction over its named field, all applicable pairings, any specified form values and all input colors on matching tuples.

A direction has a paired direction representing its full prime-field dual by taking the field trace of the pairing. Indeed the trace is a nonzero map, since its defining polynomial has degree less than the field size. Composing the pairing with trace is therefore nondegenerate over the prime field, also for a Hermitian pairing. It includes self-pairing.

In each round keep the current color and record all colors on projections with repetitions and reorderings of length at most $w$. For length below $w$ record counts of one-vector extensions by direction and old color. The \emph{cells over} $b$ in direction $i$ are the classes of $x\in X_i$ by the old color of $(b,x)$. For $|b|<w$ define
\begin{equation*}
    S_b^i=\Span_{K_i}
         \bigcup_{\substack{A\text{ a cell over }b\text{ in }X_i\\|A|\Le p_i^j}} A,
    \qquad S_b=\bigoplus_i S_b^i,\qquad
    \nu(S_b)=\sum_i\dim_{K_i} S_b^i.
\end{equation*}
Use the direct sum of additive groups, and apply $\nu$ also to directionwise subspaces and quotients. Record the separate dimensions at $b$ and membership in $S_b^i$ at $(b,x)$.

Other marks are deterministic functions of the old data on one side. They must respect transport by $P$ and renaming of old colors. Any keys involving color names refer to colors occurring on that side, with absent entries read as empty. Use the same rule on both sides. Compress the records by equality on both sides together. Repeat until no class of the joint partition splits. At stability use the final cells to define $S_b$.
\end{definition}

The additional marks are those of Definition~\ref{def:matrix-graphs-medians} and Definition~\ref{def:matrix-density-spectra} in this chapter and the next, respectively, with each mark calculated from the data of the preceding round.

\begin{lemma}\label{lem:matrix-spans-stability}
Every solution transports all the stable records. If any joint color has different counts on the two sides one may report failure. The induced partition on the target can be computed from that side alone. At stability, for tuples of length less than $w$, extension to another such tuple can only increase the separate spans, and reordering leaves them unchanged.

The spans contain the entries of the tuple. A prescribed linear combination of entries in a direction has its extension color determined by the tuple color whenever the needed extension fits. Basic refinement is within the working time if each additional round of marks is within that time.
\end{lemma}

\begin{proof}
The initial data and all updates are preserved under any solution, including the entries of maps between color names. On either side each equality of records is tested using just the local partition and the original data. By renaming invariance, joint compression with the other side induces the same equality relation.

A stable individual partition remains stable since recomputing the data with renamed colors just renames the keys. Thus witness choices restricted to the target may use fixed orders of coordinates and the target partition independently of the source.

A tuple color determines the color of every subtuple with repetitions allowed. Appending entries to $b$ therefore refines the cells over $b$, since we can project away the new arguments while retaining the last variable. A reordering allows projection in both directions. A small cell splits only into small cells, so spans increase. An entry of the tuple is determined by its equality, giving a singleton cell. A prescribed linear combination is the unique extension having its defining linear relation. Counts and the relations in extension colors determine its color.

When $I$ counts the given lists and colors, enumeration of all tuples, projections and initial data takes at most a fixed power of $(1+D\,2^{LM})^{O(w)}w^{O(w)}$, times a polynomial in $I+2$. Indeed all coefficient lists on at most $w$ entries in a direction have at most $2^{LDw}$ choices, and $w\log w=O(LMw)$. The number of strict rounds is at most the number of tuples on both sides. Sorting and integer counts only require polynomial overhead.
\end{proof}

We first test the dimensions in the final records. The additional marks will be defined even at intermediate rounds at which this test fails.

\begin{definition}\label{def:matrix-spans-slow}
The bounded-span test requires
\begin{equation*}
    \dim_{K_i} S_b^i\Le C |b|\qquad (|b|\Le w-10),
\end{equation*}
in every direction. In particular $S_{\varnothing}=0$ whenever the test passes. At stability write
\begin{equation*}
    D_{b,x}=S_{b,x}/S_b,\qquad
    D_{b,x}^a=S_{b,x}^a/S_b^a,
\end{equation*}
for the increments under adjoining a single entry. A projection to a named direction is used in every such quotient.
\end{definition}

\begin{lemma}\label{lem:matrix-spans-fast}
A failure of the bounded-span test at stability yields a permitted target output.
\end{lemma}

\begin{proof}
Assume first the target has a violation of dimension $d$ over $b$ in direction $i$. Choose
\begin{equation*}
    d'=\min(d,Cw)>C|b|,\qquad h=\min(d',\lfloor M/(3D)\rfloor).
\end{equation*}
Use an ordered list of $d'$ vectors from the generating cells, independent over $K_i$ and hence over the prime field. This is an object of Definition~\ref{def:matrix-objects-paid}. For each source tuple with the color of $b$ list independent entries having the individual extension colors of this target list. These classes have the same sizes by the recorded counts. We use the tuple only to generate the list of proposals. Each solution is covered by the inverse image of the witnessing tuple. The number of tuples with prescribed directions is at most $2^{LM|b|}$ and each entry costs at most $2^{Lj}$. Thus
\begin{equation*}
    \log\max(1,\#\text{list})
        \Le L(M|b|+jd')\Le 2LMd'/C\Le 8LDMh/C.
\end{equation*}
Here $d'\Le M$ and $d'\Le4Dh$ for large $M$. Listing fits the working time since $jd'\Le jCw$. A violation only on the source excludes any solution by Lemma~\ref{lem:matrix-spans-stability}.
\end{proof}
\fi

\section{The increment from one vector}\label{sec:orbits-probability}
\ifoutline\else

For the rest of the chapter suppose that the bounded-span test passes. If a vector $v$ is outside the old span, all points in its cell over $b$ look the same to the extension counts. This allows us to bound the chance of catching even a prescribed $v$ when we enlarge the tuple.

\begin{lemma}\label{lem:matrix-spans-probability}
At stability with bounded spans, take $|b|+1\Le w-10$ and $v\in X_a\setminus S_b^a$. For a uniform $x$ in any nonempty union of cells over $b$ in one direction,
\begin{equation*}
    \Pr[v\in S_{b,x}^a]\Le p_a^{f_a C(|b|+1)-j}.
\end{equation*}
Whenever $x\in S_b^i$, one has $S_{b,x}=S_b$.
\end{lemma}

\begin{proof}
Take one cell $A$ of $x$ and the cell $B$ of $v$ over $b$. Count pairs $(x,y)\in A\times B$ with $y\in S_{b,x}^a$. Their number for fixed $y$ is constant on $B$. Indeed at $(b,y)$ the record counts each color of $(b,y,x)$. That color determines membership of $x$ in $A$ by projection, and the bit for $y\in S_{b,x}^a$ by reordering.

Each fixed $x$ permits at most $p_a^{f_a C(|b|+1)}$ choices of $y$ by the span bound. Therefore
\begin{equation*}
    \Pr_{x\in A}[v\in S_{b,x}^a]
         \Le \frac{p_a^{f_a C(|b|+1)}}{|B|}
         \Le p_a^{f_a C(|b|+1)-j}.
\end{equation*}
Here $|B|>p_a^j$ since $v$ is outside the old span. Average over the cells to get the assertion for unions.

If $x\in S_b^i$, its entire old cell lies there by the bit at $(b,x)$. For $y\in S_{b,x}^a$ every point of the old cell of $y$ has some witness in that cell of $x$. Thus its old cell has size at most
\begin{equation*}
    p_i^{f_i C |b|}p_a^{f_a C(|b|+1)}
            \Le 2^{2LDCw}<p_a^j,
\end{equation*}
by Lemma~\ref{lem:matrix-parameters-slack}. Hence $y$ was already in $S_b^a$. The reverse inclusion follows by Lemma~\ref{lem:matrix-spans-stability}. In particular one may exchange lists generating the same ordinary linear spans in the named directions by adjoining and deleting entries whenever the intermediate lengths satisfy the bounds.
\end{proof}

Although the allowed bound on $\nu(S_b)$ grows with $|b|$, we need a bound for one more entry independent of $|b|$. To get it we repeat the extension with the same color, arranging that the new dimensions add.

\begin{lemma}\label{lem:matrix-spans-increment}
At stability with bounded spans and $s=|b|\Le w/8$, one has
\begin{equation*}
    \nu(D_{b,x})\Le2DC.
\end{equation*}
\end{lemma}

\begin{proof}
Choose $s+1$ vectors successively from the cell of $x$ over $b$. Require the individual increments modulo $S_b$ to form a direct sum. For this it suffices to avoid every vector in a single direction of the previously combined span outside $S_b$ in that direction. Sum the bound of Lemma~\ref{lem:matrix-spans-probability} over all such vectors.

The failure probability is at most $D\,2^{-j+O(LDCw)}<1$ by Lemma~\ref{lem:matrix-parameters-slack}. Indeed the sum of earlier increments lies in the span over $b$ and all the earlier points, taken modulo $S_b$. It decomposes by direction, so a nonzero intersection would have a witness in one direction. Only $D$ directions and $2^{O(LDCw)}$ vectors per direction need be avoided.

The individual dimensions of each chosen increment agree with those of $D_{b,x}$ by the records. The combined span has total dimension at most $DC(2s+1)$ by the bounded-span test. Thus $(s+1)\nu(D_{b,x})\Le DC(2s+1)$, as required.
\end{proof}
\fi

\section{Local maps and distance in rank}\label{sec:matrix-graphs}
\ifoutline\else

Fix a tuple $b$. A linear rule sending $x$ to a vector of $S_{b,x}^a$ might have no evident meaning away from a subspace $U$ on which we observed it. We also want to remove the dependence on $b$. To do so we shall group the rules by rank distance and mark certain graphs, as in \citet[Appendix~E.6.3]{CL26}. Stability of the colors will give a single linear rule on all of $X_i$. Distances, ranks and codimensions in the rest of this chapter are over the prime field unless a different field is indicated.

\begin{definition}\label{def:matrix-graphs-maps}
For directions $i,a$ of the same characteristic $p$, take the following sets of $\F_p$-linear maps from $X_i$ to $X_a$, computed from the old data of a refinement round.
\begin{equation*}
    \begin{aligned}
       \cE_{ia}
         &=\{F:F x\in S_x^a\text{ for every }x\in X_i\},\\
       \cL_{ia}
         &=\{T:\text{there exist a tuple }b\text{ and }U\Le X_i,\ |b|\Le t_*,\
                  \codim U\Le w,\
                  T x\in S_{b,x}^a\text{ for all }x\in U\}.
    \end{aligned}
\end{equation*}
A member of $\cE_{ia}$ is called global and a member of $\cL_{ia}$ local. A local map is specified on all of $X_i$, including its unrestricted values off $U$. A witness is the pair $b,U$. Entries of $b$ may even have characteristics different from $p$. The constraints defining $\cE_{ia}$ are homogeneous linear equations. The local witnesses need not agree for two different maps. The empty tuple and full domain witness every global map. For directions of different characteristics set $\cE_{ia}=0$.
\end{definition}

Two extensions of a single rule on $U$ agree there, so their rank distance is at most $w$. We will need to compare extensions from different domains, including domains specified with different tuples. A much larger distance cutoff will still imply close agreement.

\begin{lemma}\label{lem:matrix-graphs-gap}
At stability with bounded spans take $k\Le2DC+1$ maps in $\cL_{ia}$, concatenate witnessing tuples into $b_*$, and intersect witnessing domains to get $W$. For every $K_a$-linear combination $T$ of the maps one has
\begin{equation*}
    \rank T\Le j/2
    \quad\Longrightarrow\quad
        T W\subseteq S_{b_*}^a\quad\text{and}\quad
        \rank T\Le\codim W+ f_a C|b_*|.
\end{equation*}
The relation $\rank(T_1-T_2)\Le j/2$ gives equivalence classes in $\cL_{ia}$ of rank diameter at most $3w$, and the number of classes is at most $p^{2D^2 C}$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Gap.} For all $x\in W$ one has $Tx\in S_{b_*,x}^a$ by monotonicity. The length of $b_*$ is at most $w/8$ by Lemma~\ref{lem:matrix-parameters-slack}. If $v\in TW$ were outside $S_{b_*}^a$, the uniform distribution on the whole $X_i$ would satisfy
\begin{equation*}
    \Pr[x\in W,\ Tx=v]\Ge p^{-kw-j/2}>p^{f_a C(|b_*|+1)-j},
\end{equation*}
for large $M$. Indeed $\codim W\Le kw$ and the fibers of $T|_W$ have codimension at most $j/2$ in $W$. This contradicts Lemma~\ref{lem:matrix-spans-probability}, since the whole $X_i$ is a union of cells over $b_*$. This proves the containment and then the rank bound. Two maps at distance at most $j/2$ therefore have distance at most $2w+2DCt_*<3w$. The triangle inequality for rank and $6w<j/2$ give transitivity of this relation.

\textup{(2)}\enspace \emph{Number of classes.} Select maps successively at rank distance greater than $j/2$ from every element of the $K_a$-span of those already chosen. If $k=2DC+1$ maps are reached, every nonzero combination has rank greater than $j/2$ by the last nonzero coefficient. Even restricted to $W$ and taken modulo $S_{b_*}^a$, its rank exceeds
\begin{equation*}
    j/2-kw-f_a C|b_*|> f_a k.
\end{equation*}
The probability that such a combination vanishes there at uniform $x\in W$ is less than $p^{-f_a k}$. There are fewer than $p^{f_a k}$ nonzero combinations. Consequently for some $x\in W$ the $k$ maps would have $K_a$-independent values in $D_{b_*,x}^a$, contradicting Lemma~\ref{lem:matrix-spans-increment}.

A maximal selection thus has at most $2DC$ members. Each local map is within $j/2$ of a span element. By the gap applied to the difference, its distance to that element is at most $(2DC+1)w+DCw/8=o(j)$. Consequently two local maps assigned to the same span element are equivalent. The size of the span is at most $p^{2D^2 C}$, proving the bound without assuming that the span consists of local maps.
\end{proof}
\fi

\section{Marking the graphs of global maps}\label{sec:orbits-medians}
\ifoutline\else

Choosing an arbitrary local map from each class could discard a transporter. The graphs of all maps in a class are close as subspaces. We use a subspace minimizing the sum of distances to them. This is an intrinsic construction once we specify which minimizer to use. It need not initially give the graph of a map.

\begin{definition}\label{def:matrix-graphs-medians}
Write $[T]$ for the graph of $T$ in $X_i\oplus X_a$ and put
\begin{equation*}
    d(H,R)=\dim H+\dim R-2\dim(H\cap R).
\end{equation*}
For each ordered pair of directions of the same characteristic use the following marks in every round. A unary mark gives a membership bit on the indicated one-entry tuples, and a binary mark gives a bit on the indicated ordered pairs.
\begin{itemize}[leftmargin=1.8em]
\item Leave the median marks blank if the bounded-span test fails, or the rank distance relation of Lemma~\ref{lem:matrix-graphs-gap} is not an equivalence relation with the stated count and diameter bounds. Otherwise for each class $\cB$ take the greatest minimizer under inclusion of $\sum_{T\in\cB}d(H,[T])$, over prime-field subspaces $H$ of the sum. Call this subspace the \emph{median} of the class. Mark three unions for this ordered pair.

For a selected subspace $H$, its vertical kernel is $\{y:(0,y)\in H\}$ and its domain is its projection to $X_i$. On $X_a$ mark the union of the vertical kernels. On the direction paired with $X_i$ mark the union of annihilators of the domains. On $X_i\times X_a$ mark the union of the selected subspaces which are graphs of maps on all of $X_i$.
\item Leave the following two unary marks blank if $\dim_{\F_p}\cE_{ia}>2D^2 C$. Otherwise over nonzero $F\in\cE_{ia}$ mark the union of kernels of dimension at most $w$, and separately the union of annihilators of images whose annihilator has dimension at most $w$. Use the direction paired with $X_a$ in the latter case.
\end{itemize}
\end{definition}

\begin{lemma}\label{lem:matrix-graphs-median}
The stated greatest minimizers exist, and these rules are equivariant marks within the working time of Definition~\ref{def:matrix-spans-target}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Greatest minimizer.} For fixed $R$, the function $\dim(H\cap R)$ is supermodular on subspaces, since
\begin{equation*}
    (H_1\cap R)+(H_2\cap R)\subseteq(H_1+H_2)\cap R.
\end{equation*}
Dimension itself satisfies equality in the modular identity. Thus the objective is submodular and its minimizers are closed under sum and intersection. This gives the unique greatest one. The distance satisfies the triangle inequality by intersecting $H\cap R$ and $R\cap S$ inside $R$. On graphs it satisfies $d([T],[T'])=2\rank(T-T')$ since their intersection projects isomorphically onto the kernel of the difference. When marks are made, the graph diameter is at most $6w$. Comparing with one graph bounds the optimal average by $6w$. Thus each minimizer is within $6w$ of some graph and within $12w$ of every graph of the class by the triangle inequality.

\textup{(2)}\enspace \emph{Enumeration.} When the bounded-span test passes, list all eligible tuples $b$ and list the domains $U$ by common kernels of at most $w$ functionals. For each choose a basis of $U$ and extend it. Every basis vector of $U$ has at most $p^{DC(t_*+1)}$ choices of image by the span bound.

The others have at most $p^M$ choices each. Enumerate and test the local condition on all of $U$, then deduplicate matrices. These enumerations cost at most $2^{O(LMw)}(I+2)^{O(1)}$ since $DC(t_*+1)\Le w/50$ by Lemma~\ref{lem:matrix-parameters-slack}. The global space is also given directly by linear equations, whether or not the span bound passes. Its members are enumerated for the last two unary marks only if its dimension is at most $2D^2 C$.

Check the equivalence, number and diameter conditions by comparisons of these lists. In each eligible class take any member graph. Enumerate its subspaces of codimension at most $12w$ by linear equations and add at most $12w$ ambient vectors in all ways. The distance bound shows that every minimizer is included, by first taking its intersection with the member graph and then extending a basis of the intersection.

Compute the objectives by linear algebra and take the greatest minimizing subspace. This costs a further fixed power of the same time bound. None of the choices of bases or starting graph affect the result. The intrinsic definitions, together with transport of the trace pairings, give the required equivariance.
\end{proof}

The two unary marks on a median address the two ways in which a subspace can fail to be the graph of a map defined everywhere. Both failures are witnessed by a nonzero vector, using the paired direction for a proper domain.

\begin{lemma}\label{lem:matrix-graphs-lift}
At stability with bounded spans and the stated marks, $|\cE_{ia}|\Le p^{2D^2 C}$ in equal characteristic, and the binary median mark is exactly the union of the graphs in $\cE_{ia}$. For $b,U$ of the sizes in Definition~\ref{def:matrix-graphs-maps}, consider a prime-linear map
\begin{equation*}
    f:U\to X_a/S_b^a,\qquad f(x)\in D_{b,x}^a.
\end{equation*}
Exactly one member of $\cE_{ia}$ induces $f$ on that domain and quotient.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:matrix-graphs-gap} the median marks are made. The intersection of each greatest minimizer with a class graph has codimension at most $12w$ in both spaces by Lemma~\ref{lem:matrix-graphs-median}. That intersection projects injectively to the first coordinate.

It follows that the vertical kernel has dimension at most $12w$ and the domain has codimension at most $12w$. Each unary union thus has size at most $p^{2D^2 C+12w}<p^j$. Stable unary marks define unions of cells over the empty tuple. These two unions must lie in $S_{\varnothing}=0$. Thus each domain has zero annihilator and every vertical kernel vanishes. All medians are therefore full graphs.

For each fixed $x$ the forward fiber of the binary mark has size at most $p^{2D^2 C}$. It is a union of cells over $x$ and so lies in $S_x^a$. This puts every selected graph in the global space, and by the distance bound it belongs to its original class. Indeed the rank distance of the selected map to a class member is at most $6w<j/2$. Two global maps in one class agree by Lemma~\ref{lem:matrix-graphs-gap} with empty witnesses and full domains. Every global map is local, proving the first assertions.

Lift $f$ linearly to $X_a$, then extend to the whole $X_i$. For $x\in U$ all representatives of $f(x)$ lie in $S_{b,x}^a$ because $S_b^a\subseteq S_{b,x}^a$. Thus this extension has witness $b,U$. Apply Lemma~\ref{lem:matrix-graphs-gap} to its difference from the unique global map in its class, using the empty witness for that global map. They agree on $U$ modulo $S_b^a$. Two global lifts of the same $f$ differ on $U$ by a map into $S_b^a$. Their rank distance is at most $w+f_a C |b|<j/2$, so the two lifts coincide.
\end{proof}

We can already select a target if the global maps give anything beyond the scalar multiplications on individual directions. Doing this before considering maximum growth will leave just one possible nonzero increment to account for.

\begin{lemma}\label{lem:matrix-graphs-fields}
At stability with bounded spans one can give a permitted output or assume that on both sides the only global maps are the ordinary scalar multiplications in each direction. More precisely,
\begin{equation*}
       \cE_{ia}=0\quad(i\ne a),\qquad \cE_{ii}=K_i .
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:matrix-graphs-lift} the last two unary marks are made. Their sizes are bounded by $p^{2D^2 C+w}<p^j$, so they contain no nonzero vectors by the empty span. Also any nonzero global map has rank greater than $j/2$ by Lemma~\ref{lem:matrix-graphs-gap}. Thus any noninvertible nonzero target map has a kernel of dimension greater than $w$ or an image of codimension greater than $w$.

In either case select this subspace with $h=w$. The other dimension or codimension is the rank, greater than $j/2>w$. Also $w\Le M/(3D)$ by Definition~\ref{def:matrix-parameters-scale}. List the corresponding subspaces of all global source maps of the same rank for this pair of directions. Transport carries global maps by $F\mapsto g_a F g_i^{-1}$, so the list covers every solution. Its log size is at most $2 L D^2 C\Le12LDM w/C$. Failure of invertibility only on the source excludes a solution.

Thus we may assume all nonzero global maps on both sides are isomorphisms. The set $\cE_{ii}$ contains $K_i$ since $S_x^i$ contains $x$ and is $K_i$-linear. It is closed under addition. For $F,H\in\cE_{ii}$ we have
\begin{equation*}
            H(Fx)\in S_{Fx}^i\subseteq S_{x,Fx}^i=S_x^i,
\end{equation*}
by Lemma~\ref{lem:matrix-spans-probability}. Thus it is closed under products. Every nonzero member has its inverse among its powers. The resulting finite division ring is a field by the class equation argument in Lemma~\ref{lem:matrix-dimension-algebra}.

If there is a nonzero global map between different directions on the target, use its graph. If some $\cE_{ii}$ on the target contains $F\notin K_i$, use the graph of $F$. The graph is eligible in the latter case since $K_i[F]$ is a field strictly larger than $K_i$. In either case use $h=w$. List the graphs of the corresponding source maps, all computable by Lemma~\ref{lem:matrix-graphs-lift} and the linear equations. The same log bound as for the subspace applies. Indeed transport conjugates the endomorphisms and preserves the scalar field. If the source alone has such a map, there is no solution. In the remaining case the assertion holds on both sides.
\end{proof}
\fi

\section{Consecutive equal maxima}\label{sec:matrix-growth}
\ifoutline\else

Suppose from now on that the preceding tests have given no output. At stability the bounds on the spans hold and the global maps are exactly those in the conclusion of Lemma~\ref{lem:matrix-graphs-fields}. One more subspace test will be needed. If it too gives no output, adjoining one vector to a tuple of length less than $t_0$ adds at most one dimension in total. The argument uses the maximum increments and the seven evaluations in \citet[Appendix~E.6.4]{CL26}. Testing the graphs first will let us read off the maximum increment directly from one evaluation in each input direction.

\begin{definition}\label{def:matrix-growth-plateau}
Fix an input direction $i$. For integers $0\Le t\Le t_*$ put
\begin{equation*}
    m(t)=\max_{|b|\Le t,\ x\in X_i}\nu(D_{b,x}).
\end{equation*}
These nondecreasing integers are at least one by the empty span and at most $2DC$ by Lemma~\ref{lem:matrix-spans-increment}. Since $t_*-t_0=4DC$, choose $t_0\Le t<t_*$ with $m(t)=m(t+1)=r$. Take a tuple $b$ of length at most $t$ attaining the maximum for some $x$. We use $r$ locally for this maximum. The point of the equality $m(t)=m(t+1)$ is that we can append a second vector after the first and still have the same upper bound on the increment. Use the notation
\begin{equation*}
    S=S_b,\qquad D_x=D_{b,x},\qquad
    A=\{x\in X_i:\nu(D_x)=r\},\qquad U=A-A.
\end{equation*}
\end{definition}

Thus $A$ is nonempty. A lower bound on its cardinality would by itself be insufficient. We need a set almost filled by $A$ on which addition is always defined. That set will be $U$.

\begin{lemma}\label{lem:matrix-growth-overlap}
The set $A$ is a union of cells over $b$, disjoint from $S^i$. If $x,y\in A$ and $D_x\cap D_y=0$, then
\begin{equation*}
    S_{b,x,y}/S=D_x\oplus D_y,\qquad
    x+y\in A,\qquad D_{x+y}\subseteq D_x\oplus D_y.
\end{equation*}
Put $\delta_0=2^{-j/2}$. For fixed $x\in A$ the disjointness condition fails for uniform $y\in A$ with probability at most $\delta_0$. For three independent uniform points of $A$ their increments fail to form a direct sum with probability at most $2\delta_0$. Moreover $U$ is a $K_i$-subspace containing $A$ and $S^i$, with
\begin{equation*}
    |A|\Ge(1-2\delta_0)|U|,\qquad \dim_{\F_{p_i}} U>j.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Equal maxima.} Membership is determined by the recorded dimensions. A member cannot lie in $S^i$ by Lemma~\ref{lem:matrix-spans-probability}, so $|A|>p_i^j$. For $c\in K_i^\times$ and $v\in S^i$, the spans over $b,x$ and $b,cx+v$ agree. Indeed each contains the other added point, so adjoining both gives the same span by that lemma. This proves invariance of $A$ under both operations.

For disjoint increments the span after adjoining both points already has dimension at least $2r$ modulo $S$. The two consecutive maxima bound the two increments by $r$ each, proving equality. Replacing $x,y$ by $x+y,x$ gives the same span by Lemma~\ref{lem:matrix-spans-probability}, since each list generates the other linearly. The two increments again sum to $2r$ in dimension, so each has dimension $r$. This proves the asserted inclusions.

\textup{(2)}\enspace \emph{Disjointness.} Apply Lemma~\ref{lem:matrix-spans-probability} for $y$ to every vector in one of the directions in the span over $b,x$ outside the old span. The total failure probability is at most $D\,2^{-j+O(LDCw)}\Le\delta_0$. For the third point $z$, condition on $x,y$. Bound the probability that $v\in S_{b,z}^a$ for each $v\in S_{b,x,y}^a\setminus S_b^a$ in each direction $a$. The same count gives at most $\delta_0$ in total, hence $2\delta_0$ including the first pair.

\textup{(3)}\enspace \emph{Differences.} For every $x\in A$ the overlap $|A\cap(A+x)|$ is at least $(1-\delta_0)|A|$. In particular every such $x$ belongs to $U$. For $v=x-x'$ with $x,x'\in A$, the symmetric difference satisfies
\begin{equation*}
    |A\mathbin{\triangle}(A+v)|
       \Le |A\mathbin{\triangle}(A+x)|+
           |A\mathbin{\triangle}(A+x')|\Le4\delta_0 |A|.
\end{equation*}
Thus every $v\in U$ has overlap at least $(1-2\delta_0)|A|$.

The sum of any two such shifts still has overlap at least $(1-4\delta_0)|A|>0$ by the same triangle inequality, so $U$ is closed under sums. It is closed under negatives and $K_i$-scalars by construction. Translation invariance of $A$ under $S^i$ puts $S^i$ in $U$. Summing overlaps over $U$ counts $|A|^2$ ordered pairs, giving the density assertion. The dimension bound follows from $|A|>p_i^j$.
\end{proof}
\fi

\section{An increment determined by evaluation}\label{sec:orbits-evaluate}
\ifoutline\else

If $U$ has small codimension, we can try to construct a local map with a prescribed value at a point $z\in A$. The point must work for every direction and every prescribed value. We will choose it by considering the seven nonempty sums of three inputs.

\begin{lemma}\label{lem:matrix-growth-evaluate}
If the prime-field codimension of $U$ is at most $w$, then for some $z\in A$ and every direction $a$
\begin{equation*}
    D_z^a=\{Fz+S^a:F\in\cE_{ia}\}.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Choice before fixing the value.} For independent uniform $z,x,y\in U$ consider the seven points
\begin{equation*}
    z,\ x,\ y,\ z+x,\ z+y,\ x+y,\ z+x+y.
\end{equation*}
Require all to be in $A$, their increments pairwise disjoint, and the first three increments a direct sum. The three decompositions of the last sum are shown in Figure~\ref{fig:cube}. Every pair of the seven forms is independent over the prime field, including in characteristic two, since their nonzero coefficient patterns are distinct. Thus any pair is uniform on $U^2$, and conditional on membership of that pair in $A^2$ it is uniform there. The same conditioning is valid for the three inputs together. By Lemma~\ref{lem:matrix-growth-overlap} failure has probability at most $(14+21+2)\delta_0$, accounting for seven memberships, all pairs and the first triple. Thus fix $z\in A$ with conditional success probability at least $1-\theta$, where $\theta=1/1000$. Only now fix a direction $a$ and $u_0\in D_z^a$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
  term/.style={draw=Ink!55,fill=white,rounded corners=2pt,
     minimum width=1.65cm,minimum height=.58cm,inner sep=2pt},
  sum/.style={term,fill=Accent!7,draw=Accent}]
  \node[term] (z) at (0,0) {$z$};
  \node[term] (x) at (4.45,0) {$x$};
  \node[term] (y) at (8.90,0) {$y$};
  \node[sum] (zx) at (0,1.62) {$z+x$};
  \node[sum] (zy) at (4.45,1.62) {$z+y$};
  \node[sum] (xy) at (8.90,1.62) {$x+y$};
  \node[term] (zxy) at (4.45,3.22) {$z+x+y$};
  \foreach \v/\u in {z/zx,x/zx,z/zy,y/zy,x/xy,y/xy}
    \draw[gi edge] (\v)--(\u);
  \draw[gi arrow] (zx)--node[above,sloped] {$+y$} (zxy);
  \draw[gi arrow] (zy)--node[right] {$+x$} (zxy);
  \draw[gi arrow] (xy)--node[above,sloped] {$+z$} (zxy);
\end{tikzpicture}

\caption{The seven sums used for evaluation. Each of the three middle sums joins its two summands below. The three arrows give the decompositions used to compare components of a vector in $D_{z+x+y}^a$.}
\label{fig:cube}
\end{figure}

\textup{(2)}\enspace \emph{A partial addition rule.} For $x$ with $z,x,z+x\in A$ and increments pairwise disjoint, the projections of $D_{z+x}$ onto $D_z,D_x$ in their direct sum are injective by disjointness and the containment in Lemma~\ref{lem:matrix-growth-overlap}. They are isomorphisms in every direction, since their sums of dimensions are equal and no direction can gain dimension under projection. Define $g(x)$ in $X_a/S^a$ by
\begin{equation*}
    g(x)\in D_x^a,\qquad u_0+g(x)\in D_{z+x}^a.
\end{equation*}
These conditions determine $g(x)$ uniquely. Set $g(x)=0$ elsewhere on $U$. On the successful seven-point event, Lemma~\ref{lem:matrix-growth-overlap} applied to the three decompositions of $z+x+y$ puts $u_0+g(x+y)$ in each of the sums
\begin{equation*}
    D_{z+x}^a+D_y^a,\qquad D_{z+y}^a+D_x^a,\qquad D_z^a+D_{x+y}^a.
\end{equation*}
In $D_z^a\oplus D_x^a\oplus D_y^a$ the first component of $u_0+g(x+y)$ is $u_0$. The first two displayed sums therefore force the other components to be $g(x),g(y)$. Thus the additivity test on $x,y$ fails with probability at most $\theta$.

\textup{(3)}\enspace \emph{Correction of all values.} For any $v\in U$ the differences $g(x+v)-g(x)$ and $g(y+v)-g(y)$ agree with probability at least $1-2\theta$ by the two additivity tests at $(x+v,y)$ and $(x,y+v)$. The two differences are independent and identically distributed. The largest atom has probability at least this collision probability. Define $f(v)$ to be the resulting strict majority.

For fixed shifts $v,v'$ the following three identities hold simultaneously at a uniform starting point $x$ with probability at least $1-6\theta>0$,
\begin{equation*}
    f(v)=g(x+v)-g(x),\qquad f(v')=g(x+v+v')-g(x+v),\qquad f(v+v')=g(x+v+v')-g(x).
\end{equation*}
Thus $f(v+v')=f(v)+f(v')$.

We use the majority property directly, without estimating the fraction of values at which $f$ and $g$ agree. For every fixed $v\in U$, a fraction at least $1-2\theta$ of all $x\in U$ have
\begin{equation*}
        f(v)=g(x+v)-g(x)\in S_{b,v,x}^a/S^a .
\end{equation*}
Indeed $g(x)\in D_x^a$ and $g(x+v)\in D_{x+v}^a$ even when either value was set to zero. Adjoining $x+v$ to $b,v,x$ does not enlarge its span by Lemma~\ref{lem:matrix-spans-probability}.

If a representative of $f(v)$ were outside $S_{b,v}^a$, it would belong to $S_{b,v,x}^a$ for at least a fraction $1-2\theta/(1-2\delta_0)$ of all $x\in A$, by the density of $A$ in $U$. But $A$ is a union of cells over $b,v$ by projection. The same probability lemma bounds this fraction by
\begin{equation*}
              p_a^{f_a C(|b|+2)-j}=o(1).
\end{equation*}
Thus $f(v)\in D_v^a$ for every $v\in U$.

\textup{(4)}\enspace \emph{Evaluation.} Choose $x$ meeting the requirements in part 2 with $f(z)=g(x+z)-g(x)$. Such an $x$ exists since the two failure probabilities are at most $\theta$ and $2\theta$. Then
\begin{equation*}
            f(z)-u_0=g(x+z)-\bigl(u_0+g(x)\bigr)
                    \in D_z^a\cap D_{z+x}^a=0.
\end{equation*}
The first membership uses $f(z)\in D_z^a$, the second the defining condition for $g(x)$. In different characteristics an additive map from $U$ to $X_a/S^a$ is zero, so $u_0=0$. In equal characteristic $f$ is prime-linear and has a global lift by Lemma~\ref{lem:matrix-graphs-lift}. The reverse inclusion follows by monotonicity of the spans. The random choices were only used for existence.
\end{proof}

The right side in Lemma~\ref{lem:matrix-growth-evaluate} now has a very simple form. This is where we use the earlier choice of a graph whenever there was a nonstandard map.

\begin{proposition}\label{thm:matrix-growth-ordinary}
One can give a permitted target output, or use the following equality on both sides for every tuple of length at most $t_0$.
\begin{equation*}
    S_b^a=\Span_{K_a}\{x\in b:x\in X_a\}.
\end{equation*}
Here direction names distinguish all occurrences even on isomorphic spaces.
\end{proposition}

\begin{proof}
Fix a direction $i$ and the two equal maxima in Definition~\ref{def:matrix-growth-plateau}. Use the first admissible $t$ in the indicated range, a choice determined on either side by that side alone. Consider all tuples $b$ witnessing the maximum at this $t$. If one on the target has $\codim_{\F_{p_i}}U>w$, take its subspace $U$ with $h=w$. This is permitted since $\dim_{\F_{p_i}}U>j>w$ by Lemma~\ref{lem:matrix-growth-overlap}. For each source tuple of the same color, at the same direction and increment value, form the difference set and keep subspaces of the required dimension. By transport every preimage is covered. By Lemma~\ref{lem:matrix-parameters-slack} the logarithm of the list size, with zero replaced by one, is at most
\begin{equation*}
                LMt_*\Le 12LDMw/C.
\end{equation*}
We only use $b$ to generate this list. The checks and scans are within the working time of Definition~\ref{def:matrix-spans-target}. If only the source admits such a witness, or the two sequences of maxima differ, there is no solution.

Otherwise on each side take any witnessing $b$. We may use Lemma~\ref{lem:matrix-growth-evaluate}. At the point $z$ supplied there the increment is zero outside $i$ by Lemma~\ref{lem:matrix-graphs-fields}. In direction $i$ it is
\begin{equation*}
                 (K_i z+S^i)/S^i ,
\end{equation*}
of dimension one since $z\in A$ is outside $S^i$. But $z$ attains the maximum. Thus $m(t)=1$, and $t\Ge t_0$.

Repeat for each input direction. For $|b'|<t_0$ and $x\in X_i$ outside $S_{b'}^i$, the line of $x$ modulo $S_{b'}^i$ already accounts for one dimension in $D_{b',x}$. It is therefore the entire increment. For $x\in S_{b'}^i$ the increment vanishes by Lemma~\ref{lem:matrix-spans-probability}. Start at the empty span and adjoin the entries of a tuple in order. This gives the asserted equality.
\end{proof}

For example, a vector appearing in a small class over $b$ is now a linear combination of the entries of $b$ in its own direction. A vector in $X_i$ outside this span lies in a cell over $b$ of size greater than $p_i^j$. We still have to decide whether the geometry of the pairings and form values alone determines that color. We turn to the sizes and intersections of the remaining cells.
\fi
\space%
\fi

\ifnum\LastChapter>18
\chapter{Entropy and intermediate color classes}\label{ch:density}
\ifoutline\else
In a given direction, an extension outside the ordinary span of a tuple now has more than $p^j$ choices of the same color. We will show that, unless we can select a target for the search, the number of choices must be much larger. We use the following observation. Fix a color class $A$ and let $v$ be the difference of two of its members. Adjoining $v$ to the tuple lets us recognize the intersection $A\cap(A+v)$. If that intersection is small, we may be able to work with a smaller class. If most differences have large intersections, the number of differences is small.

A set with few differences gives us a subspace which we can try to match. It matters that the choice be determined by the set. On each proposed preimage of the new tuple and its class we then have just one proposed preimage of the subspace. The first part of the chapter gives such a choice, uniformly over the primes. The second part treats the remaining large classes by comparing their correlations with the ones predicted by the given forms.

This will complete the choice of a geometric target in Proposition~\ref{thm:matrix-cells-target}. We retain the hypotheses and notation of Chapter~\ref{ch:orbits} for that application. The estimates on subsets of $\F_p^n$ in the first two sections hold for every prime and dimension.
\fi

\section{Entropy gain with a variable prime}\label{sec:matrix-entropy}
\ifoutline\else

In the subspace construction of \citet[Appendix~E.5]{CL26} the prime is fixed. We need to bound the loss in terms of its bit length. Chen and Li compare the squared Euclidean distance of a marginal law from uniformity with $1/(4p)$. We use the $\ell^1$ distance with the fixed threshold $1/2$. A difference-set argument gives one logarithmic factor in the entropy estimate. An example below shows why such a factor is necessary.

\begin{definition}\label{def:matrix-entropy-entropy}
Use the entropy $H$ and relative entropy $D_{\mathrm{KL}}$ in bits of Definition~\ref{def:alternating-exchange-distance}. For a random variable $X$ with law $\mu$ write $H(X)=H(\mu)$. For laws on the same set put
\begin{equation*}
              \|\mu-\nu\|_1=\sum_x|\mu(x)-\nu(x)|.
\end{equation*}
This is twice the total variation distance. Write $u_p$ for the uniform law on $\F_p$ and $\tau_t\mu$ for the law of $X+t$ when $X$ has law $\mu$.
\end{definition}

We will use Lemma~\ref{lem:alternating-exchange-calculus}, in particular $\|\mu-\nu\|_1^2\Le2D_{\mathrm{KL}}(\mu\Vert\nu)$. Recall also the chain rule $H(X,Y)=H(Y)+H(X\mid Y)$. Adding an independent variable to $X$ cannot decrease entropy, since conditional on that variable the sum is just a translate of $X$.

\begin{lemma}\label{lem:matrix-entropy-stability}
Let $X,X'$ be independent with the same distribution $\mu$ in the additive group of $\F_p$, and put $d=H(X-X')-H(X)$. With $c=2^{-22}$,
\begin{equation*}
    d\ \Ge\ c\,\frac{\|\mu-u_p\|_1^2}{\log(2p)}H(X).
\end{equation*}
\end{lemma}

\begin{proof}
If $d\Ge 2^{-20}$, use $\|\mu-u_p\|_1\Le2$ and $H(X)\Le\log p$. Suppose $d<2^{-20}$. Let $\nu$ be the law of $X-X'$. Conditioning on $X'$ gives
\begin{equation*}
    \mathbb E_{x'\sim\mu} D_{\mathrm{KL}}(\tau_{-x'}\mu\Vert\nu)
                 =H(X-X')-H(X-X'\mid X')=d .
\end{equation*}
Put $\eta=32\sqrt{2d}$ and
\begin{equation*}
       A=\{a:\|\tau_{-a}\mu-\nu\|_1\Le\eta\},\qquad U=A-A.
\end{equation*}
Then $\mu(A)\Ge1-2^{-10}$ by the squared distance bound and Markov's inequality. If $d=0$ this holds since every translate of positive weight agrees with $\nu$.

For every $t\in U$ we have $\|\tau_t\mu-\mu\|_1\Le2\eta$ by comparing the two corresponding translates to $\nu$. For $s,t\in U$ the same distance for $s+t$ is at most $4\eta$. Thus
\begin{equation*}
                 \mu(A+s+t)\Ge\mu(A)-2\eta>1/2 .
\end{equation*}
Consequently $A$ meets $A+s+t$, so $s+t\in U$. This is the difference-set argument of Lemma~\ref{lem:matrix-growth-overlap}, now with mass in place of cardinality. Since $U$ is closed under negatives, it is a subgroup. Primality gives two cases.

If $U=\F_p$, average the translates over $t\in U$. Their average is $u_p$, so $\|\mu-u_p\|_1^2\Le4\eta^2=2^{13}d$. This gives the estimate since $H(X)\Le\log p$.

If $U=\{0\}$, $A$ consists of one point. Translate this point to zero and put $a=\Pr[X\ne0]\Le 2^{-10}$. The case $a=0$ is immediate. Write $h$ for binary entropy and $\omega$ for the conditional law on nonzero outcomes.

The event that exactly one of $X,X'$ is nonzero has probability $b=2a(1-a)$. It forces $X-X'\ne0$, and conditional on this event the difference has entropy at least $H(\omega)$ by concavity. Put $b'=\Pr[X-X'\ne0]$. Then $b\Le b'\Le 2a<1/2$, so $h(b')\Ge h(b)$. The conditional law given a nonzero difference contains the preceding event with weight $b/b'$, giving
\begin{equation*}
    H(X-X')\Ge h(b)+bH(\omega),
    \qquad H(X)=h(a)+aH(\omega).
\end{equation*}
We have $h(b)\Ge b\log(1/b)$ and $h(a)\Le a(\log(1/a)+\log e)$. Since $\log(1/a)\Ge10$,
\begin{equation*}
    \frac{h(b)}{h(a)}\Ge 2(1-a)\frac{\log(1/a)-1}{\log(1/a)+\log e}>\frac43.
\end{equation*}
Since $b/a=2(1-a)>4/3$ as well, this gives $d\Ge H(X)/3$ and finishes the last case.
\end{proof}

We now place the distance on one variable and the entropy on a second, independent variable. This asymmetry lets us average over two independent sets of conditioning data.

\begin{lemma}\label{lem:matrix-entropy-gain}
Let $X,Y$ be independent variables in $\F_p$ and let $\mu$ be the law of $X$. Then
\begin{equation*}
    H(X+Y)-\frac{H(X)+H(Y)}{2}
    \ \Ge\ c'\frac{\|\mu-u_p\|_1^2}{\log(2p)} H(Y),
\end{equation*}
with an absolute $c'>0$.
\end{lemma}

\begin{proof}
If $H(Y)>2H(X)$ the left side is at least $H(Y)/4$. Otherwise take an independent copy $X'$ of $X$, independent also of $Y$. The pair $X+Y,X'+Y$ determines $X-X'$ and has conditional entropy given that difference at least $H(Y)$, as one sees by further conditioning on $X,X'$. Therefore
\begin{equation*}
    H(X-X')+H(Y)\Le 2H(X+Y).
\end{equation*}
Apply Lemma~\ref{lem:matrix-entropy-stability} and $H(X)\Ge H(Y)/2$.
\end{proof}

What remains of a nonempty set $B$ after prescribing the values of all linear functionals whose distributions on $B$ are far from uniform? We give a bound in terms of the doubling ratio $|B+B|/|B|$.

\begin{definition}\label{def:matrix-entropy-spectrum}
For a nonempty $B$ in $G=\F_p^n$, write $q_\ell$ for the law of $\ell(\xi)$ with $\xi$ uniform on $B$ and $\ell\in G^*$. Define
\begin{equation*}
    \Sigma(B)=\{\ell:\|q_\ell-u_p\|_1\Ge1/2\},
    \qquad W(B)=\bigcap_{\ell\in\Sigma(B)}\ker\ell.
\end{equation*}
\end{definition}

\begin{proposition}\label{prop:matrix-entropy-spectrum-size}
For all primes with an absolute implicit constant,
\begin{equation*}
    \log |W(B)|\Ge \log|B|
       - O\!\Bigl(\log(2p)\log\frac{|B+B|}{|B|}\Bigr).
\end{equation*}
\end{proposition}

\begin{proof}
Take a maximal linearly independent list $\ell_1,\ldots,\ell_t$ in $\Sigma(B)$ and complete it to a basis of $G^*$. Let $\xi,\xi'$ be independent uniform samples on $B$. Put $X_i=\ell_i(\xi)$ and $Y_i=\ell_i(\xi')$.

Write $X_{<i}$ for the first $i-1$ values, and likewise for $Y$. Let $\mu_i$ be the conditional law of $X_i$ given $X_{<i}$ and $\nu_i$ the conditional law of $Y_i$ given $Y_{<i}$. These are independent random laws because their prefixes are independent. Their respective averages equal the common marginal law $q_{\ell_i}$. Conditional on both prefixes, the sum of the two entries has the convolution law $\mu_i*\nu_i$.

Both prefixes determine the prefix of the sum. Thus its $i$-th chain rule term satisfies
\begin{equation*}
    H(X_i+Y_i\mid X_{<i}+Y_{<i})\Ge\mathbb E H(\mu_i*\nu_i).
\end{equation*}
Subtract the average of the two original chain rules and use Lemma~\ref{lem:matrix-entropy-gain} for each conditional pair. All gains are nonnegative, so use just the first $t$. Independence separates the expected squared bias from the expected entropy, giving
\begin{equation*}
    H(\xi+\xi')-\log|B|\Ge \frac{c'}{\log(2p)} \sum_{i\Le t}\mathbb E\|\mu_i-u_p\|_1^2\,\mathbb E H(\nu_i)
    \Ge \frac{c'}{4\log(2p)}\,H(Y_1,\ldots,Y_t).
\end{equation*}
For the second inequality, convexity bounds the expected squared bias from below by the squared marginal bias. Fixing the first $t$ values locates $\xi'$ in a single coset of $W(B)$. Thus $H(Y_1,\ldots,Y_t)\Ge\log |B|-\log |W(B)|$. The upper bound $H(\xi+\xi')\Le \log|B+B|$ gives the assertion.
\end{proof}

The logarithmic factor in Proposition~\ref{prop:matrix-entropy-spectrum-size} is necessary for this spectrum. Take $G=\F_p$ for odd $p$ and any set $B$ of size $(p-1)/2$. Every nonzero linear functional has a law whose $\ell^1$ distance from $u_p$ is
\begin{equation*}
                   2(1-|B|/p)>1.
\end{equation*}
Thus $W(B)=0$, whereas $|B+B|/|B|\Le 2p/(p-1)\Le3$. Similarly, a uniform variable on this $B$ has entropy of order $\log p$, while the gain on taking a difference of two independent copies is at most $\log 3$. This shows the same necessity in Lemma~\ref{lem:matrix-entropy-stability}.
\fi

\section{Choosing a subspace from a difference bound}\label{sec:matrix-periods}
\ifoutline\else

We now apply Proposition~\ref{prop:matrix-entropy-spectrum-size} to a set of approximate periods. We use the construction of \citet[Theorem~E.5.1]{CL26}. The resulting common kernel must be large enough to account for the size of the given set, yet small enough to leave a substantial codimension when that set has small relative density. We use a sample to prove the first bound and a convolution to prove the second. The algorithm needs neither the sample nor the convolution powers.

\begin{lemma}\label{lem:matrix-periods-periods}
Let $\varnothing\ne A\subseteq G=\F_p^n$. Let $s\Ge0$ be the least integer for which $|A-A|\Le p^s |A|$. There is a deterministic construction of a subspace $V(A)$ such that for all $T\in\GL_{\F_p}(G)$ and $b\in G$
\begin{equation*}
    V(TA+b)=T V(A),\quad \log_p|A|-O\bigl((1+s)^4(\log(2p))^4\bigr)\Le \dim V(A)\Le \log_p|A|+2s.
\end{equation*}
Moreover $V(A)\subseteq 2A-2A$, where $2A=A+A$. The implicit constant is absolute. The construction costs $p^{O(n+1)}$ bit operations on a membership table.
\end{lemma}

\begin{proof}
Put $K=p^s$. If $s=0$, then $A-a=A-A$ for every $a\in A$. In particular $A-A$ contains zero and is closed under differences. Return this subspace. Assume $s\Ge1$ and set
\begin{equation*}
    \tau=(s+1)\lceil\log p\rceil,\quad
    R=8\tau,\quad l=4\tau+4,\quad m=2^{16}Rl^2.
\end{equation*}

\textup{(1)}\enspace \emph{Choice of periods.} Define
\begin{equation*}
    \begin{aligned}
       F(x)&=|A|^{-1}\sum_{a\in A}1_{A-A}(x-a),
        & P(v)&=|A|^{-1}\sum_{x\in A}F(x+v),\\
       \|g\|_{R,A}^R&=|A|^{-1}\sum_{x\in G}|g(x)|^R,
        & B&=\{h:\|F(\cdot+h)-F\|_{R,A}\Le(16l)^{-1}\}.
    \end{aligned}
\end{equation*}
The norm uses all of $G$, with denominator $|A|$ so that its $R$-th power bounds the average of $|g|^R$ over every translate of $A$. It is translation invariant. Since $0\Le F\Le1$, $F|_A=1$ and $\sum_vP(v)=\sum_x F(x)=|A-A|$, we have $P(0)=1$. For any sum $h$ of at most $l$ elements of $B$, translation invariance and the triangle inequality bound the norm of the change in $F$ by $1/16$. Hölder's inequality on $A+v$ gives
\begin{equation*}
    |P(v+h)-P(v)|\Le1/16.
\end{equation*}
In particular $P(h)\Ge15/16$ on $B+B$ since $l\Ge2$, giving $|B+B|\Le2K|A|$ by summing $P$.

\textup{(2)}\enspace \emph{Counting periods.} Average the same indicator as in $F$ over $m$ uniform independent samples $a_i\in A$ to get $F_a$. For fixed $x$ take a second independent sequence $a_i'$ and write
\begin{equation*}
    Z_i=1_{A-A}(x-a_i)-1_{A-A}(x-a_i').
\end{equation*}
Jensen's inequality using the second sequence and an expansion give
\begin{equation*}
    \mathbb E |F_a(x)-F(x)|^R
       \Le m^{-R}\mathbb E\Bigl(\sum_{i=1}^m Z_i\Bigr)^R
       \Le 2F(x)(R/m)^{R/2}.
\end{equation*}
Indeed, the $Z_i$ are independent and symmetric about zero, so only even multiplicities survive. Assigning a common index to each pair of a pairing of the $R$ positions gives at most $(Rm)^{R/2}$ possible terms. Each expectation is at most $2F(x)$ since the factors have modulus at most one and an index in the term must have a nonzero difference.

Sum over $x$ and use Markov's inequality. The probability that $\|F_a-F\|_{R,A}>1/(32l)$ is at most
\begin{equation*}
    2K(32l)^R(R/m)^{R/2}\Le2K\,8^{-R}<1/2.
\end{equation*}
Partition the successful sequences by their differences $a_i-a_1$ for $i>1$. There are at most $(K|A|)^{m-1}$ classes, hence one class has at least $|A|/(2K^{m-1})$ members. Fix a member $a$ of this class. Every member of the class is $a+h$, adding one common shift to each entry, and $F_{a+h}(x+h)=F_a(x)$. Thus
\begin{equation*}
    \|F(\cdot+h)-F\|_{R,A}
      \Le \|F-F_{a+h}\|_{R,A}+\|F_a-F\|_{R,A}\Le1/(16l).
\end{equation*}
The shifts are distinct members of $B$, so
\begin{equation*}
    |B|\Ge |A|/(2K^{m-1}).
\end{equation*}

\textup{(3)}\enspace \emph{Lower bound and construction.} Return $V(A)=W(B)$ from Definition~\ref{def:matrix-entropy-spectrum}. By Proposition~\ref{prop:matrix-entropy-spectrum-size},
\begin{equation*}
    \log_p|W(B)|\Ge \log_p|B| -O\!\Biggl(\log(2p)\log_p\frac{|B+B|}{|B|}\Biggr)
    \Ge \log_p|A|-O\!\Biggl(\log(2p)(1+ms)\Biggr).
\end{equation*}
Indeed $|B+B|/|B|\Le4K^m$ and $m=O((1+s)^3(\log(2p))^3)$. Multiplying the loss $O(1+ms)$ by the single logarithmic loss of Proposition~\ref{prop:matrix-entropy-spectrum-size} gives the claimed fourth power of $\log(2p)$.

For $A'=TA+b$ one has $F_{A'}(Tx+b)=F_A(x)$, writing the set as a subscript here. Its periods form $TB$, so the histograms for $\ell$ on $TB$ are those for $\ell T$ on $B$. This gives the required transport of the common kernel. To compute it, enumerate the points and the linear forms, test membership in $B$ and in the spectrum, then use elimination. The tests are rational comparisons on counts after raising the norm bound to the $R$-th power. The integers have bit length polynomial in $n+\log(2p)$ since $s\Le n$.

\textup{(4)}\enspace \emph{Upper bound.} For independent uniform $b_i\in B$, let $P_*(v)=\mathbb E P(v+b_1+\cdots+b_l)$. This differs from $P(v)$ by at most $1/16$. Use the characters $\chi_\ell(x)=\exp(2\pi\mathrm i\ell(x)/p)$ for $\ell\in G^*$. They form an orthonormal basis for uniform probability on $G$, by orthogonality in each coordinate.

Write $\widehat F(\ell)=\mathbb E_x F(x)\overline{\chi_\ell(x)}$ and $\alpha_S(\ell)=\mathbb E_{x\in S}\chi_\ell(x)$ for nonempty $S$. Then
\begin{equation*}
    P_*(v)=\sum_\ell \widehat F(\ell)\,\chi_\ell(v)\,
                       \alpha_A(\ell)\,\alpha_B(\ell)^l.
\end{equation*}
Outside $\Sigma(B)$ the character average on $B$ has modulus at most $\|q_\ell-u_p\|_1<1/2$. For $v\in W(B)$ the terms from $\Sigma(B)$ cancel in $P_*(v)-P_*(0)$. Applying Cauchy--Schwarz and Parseval to the remaining sum yields
\begin{equation*}
    |P_*(v)-P_*(0)|
      \Le 2^{1-l}\|F\|_2\,\|(|G|/|A|)1_A\|_2
      \Le 2^{1-l}\sqrt K<1/8.
\end{equation*}
Here $F^2\Le F$ and $\sum_x F(x)\Le K|A|$. It follows that $P(v)>1/2$ for every $v\in W(B)$. Positivity of $P(v)$ gives $x,a\in A$ with $x+v-a\in A-A$, so $v\in 2A-2A$. Summing $P$ gives $|W(B)|\Le 2K|A|\Le p^{2s}|A|$.
\end{proof}
\fi

\section{Marks from linear and quadratic tests}\label{sec:matrix-density}
\ifoutline\else

We return to the tuples of Chapter~\ref{ch:orbits}. We specify the remaining marks of the refinement and analyze only the final stable colors. As in \citet[Appendix~E.6.5--E.6.7]{CL26}, we need two kinds of test. The first detects large Fourier coefficients using only counts of values of linear functionals. The second concerns an alternating direction in characteristic two without a specified quadratic refinement. Here many different refinements may pass an individual test. Marking the differences of refinements, including across different tests, will force one correspondence.

\begin{definition}\label{def:matrix-density-spectra}
For each direction $i$ write $p=p_i$, $K=K_i$, $N=p^{m_i}$. In each round and for every cell $A$ in that direction over $|b|\Le t_0/5$ use the following tests on the old data.
\begin{itemize}[leftmargin=1.8em]
\item For every prime-field linear functional $\ell$ let $n_c=|\{x\in A:\ell(x)=c\}|$. At $(b,\ell^\sharp)$ mark for the old name of $A$ whether
\begin{equation*}
    p\sum_{c\in\F_p} n_c^2-|A|^2\Ge p^{-200J}N^2.
\end{equation*}
Here $\ell^\sharp$ is the vector in the paired direction representing $\ell$ by trace.
\item In an unrefined symplectic direction of characteristic two and for each $\lambda\in K^\times$, take all quadratic refinements $Q$ of the alternating form $B$ for which
\begin{equation*}
    \bigl|\mathbb E_{x\in X_i}1_A(x)(-1)^{\Tr_{K/\F_2}(\lambda Q(x))}\bigr|
                        \Ge 2^{-100J}.
\end{equation*}
Mark existence at $b$ with the name of $A$ and $\lambda$.
The individual forms are not names in a tuple color. For two such tests in one direction, including a test paired with itself, use the ordered split of $(b,b')$ and both old cell names and multipliers. At $(b,b',v)$ mark membership in the set of differences $v$ of qualifying refinements, defined by $Q-Q'=B(v,-)^2$.
\end{itemize}
An \emph{outside cell} in direction $i$ over $b$ means a cell disjoint from $S_b^i$. At stability a cell is either outside or contained in the span, by the recorded membership.
\end{definition}

\begin{lemma}\label{lem:matrix-density-spectra}
The marks are equivariant and computable within the working time. At stability every linear mark lies in the corresponding paired span over $b$. Each normalized Fourier coefficient of $1_A$ of modulus at least $p^{-100J}$ has a marked frequency. Every marked refinement difference belongs to $S_{b,b'}^i$.
\end{lemma}

\begin{proof}
Write $\zeta=\exp(2\pi\mathrm i/p)$ and normalize Fourier transforms by averaging on $X_i$. By character orthogonality,
\begin{equation*}
    p\sum_c n_c^2-|A|^2=\sum_{d\in\F_p^\times}
                             \Bigl|\sum_c n_c\zeta^{dc}\Bigr|^2.
\end{equation*}
The term $d=1$ on the right is the squared modulus at $\ell$, multiplied by $N^2$. For each $d\ne0$ the map $\ell\mapsto d\ell$ permutes the frequencies. Thus summing over $\ell$ and applying Parseval bounds the total by $(p-1)N^2$, giving at most $(p-1)p^{200J}<p^j$ marked positions. They form a union of cells over $b$ in the paired direction and hence lie in its span.

In characteristic two put $f(x)=\sqrt{Q(x)-Q'(x)}$ for two refinements. The equality of polar forms gives additivity of $f$, and quadratic homogeneity gives $f(cx)=cf(x)$ for $c\in K$. Thus $f$ is field-linear. Nondegeneracy identifies it with a unique vector by the pairing, and symplectic transport sends this vector by its linear action. For fixed nonzero $\lambda$ we have
\begin{equation*}
    \Tr(\lambda f(x)^2)
                        =\Tr(\sqrt\lambda\,f(x)).
\end{equation*}
This identity shows that changing a refinement runs through multiplication of a fixed phase by all prime-field linear characters. Thus each test has at most $2^{200J}$ qualifying forms by Parseval. The at most $2^{400J}<2^j$ differences for a pair of tests form a union of cells over the combined tuple and are in its span.

The second test uses no complex arithmetic, and in the first test one compares a sum of squares of integers with a rational number. Thus all tests use integer counts and comparisons, including the signs in the second test. The number of refinements is $N$ and all frequencies and tests may be scanned within a fixed power of the tuple bound of Lemma~\ref{lem:matrix-spans-stability}. Representatives of the origin in the affine space of forms do not affect the tests. Trace pairings are transported on paired directions and the test uses every refinement before taking differences. This proves equivariance and the time bound.
\end{proof}
\fi

\section{Cells of intermediate size}\label{sec:density-intermediate}
\ifoutline\else

We now use the subspace construction. At this point we have included all the marks of the refinement and checked the spans. A small intersection with a translate will give a new cell of smaller size, provided we can keep it outside the span. This is why we only use differences of vectors independent modulo the old span.

\begin{lemma}\label{lem:matrix-density-intermediate}
Assume the ordinary-span equality of Proposition~\ref{thm:matrix-growth-ordinary} on both sides, at stability with all marks. One can give a permitted target output or assume on both sides that for $|b|\Le t_0/2$ every outside cell $A$ in direction $i$ satisfies
\begin{equation*}
    |A|\Ge N p^{-J}.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Shrinkage.} Start from a target violation $A$. Every outside cell has size greater than $p^j$. Call a difference $v=x-y$ useful if $x,y\in A$ are independent over $K$ modulo $S_b^i$ in some such representation. If a useful $v$ satisfies
\begin{equation*}
    |A\cap(A+v)|<p^{-u}|A|,
\end{equation*}
adjoin $v$ to $b$ and replace $A$ by the new cell of $x$ for that representation. The new ordinary span is $S_b^i+K v$. It does not contain $x$, by independence modulo $S_b^i$. Its new cell determines the old cell of $x-v$ by Lemma~\ref{lem:matrix-spans-stability}, so lies in the indicated intersection. There can be at most $M/u=o(t_0)$ such steps by size decrease and Lemma~\ref{lem:matrix-parameters-slack}. Thus all intermediate lengths are below $t_0$ and the ordinary-span rule continues to apply.

\textup{(2)}\enspace \emph{A small difference set.} Use the final tuple $b$ and cell $A$. Let $B$ be the useful differences. Each has at least $p^{-u}|A|$ representations, whence $|B|\Le p^u|A|$. For each difference of $A$ fix one representation $x-y$.

At least $|A|/2$ points $z\in A$ have both $x,z$ and $y,z$ independent modulo the span. Indeed the two forbidden enlarged spans have total size at most $2p^{D(t_0+1)}<p^j/2$. The pairs $(x-z,y-z)\in B^2$ determine $x-y$ and are distinct for different $z$ at a fixed representation. Hence
\begin{equation*}
    |A-A|\Le 2p^{2u}|A|,\qquad p^j<|A|<N p^{-J}.
\end{equation*}
Use Lemma~\ref{lem:matrix-periods-periods} with $s\Le 2u+1$. In prime dimension we get
\begin{equation*}
    j-O((1+u)^4(1+L)^4)
           \Le\dim V(A)\Le m_i-J+4u+2.
\end{equation*}
Both the lower error and $4u+2$ are $o(J)$ uniformly in the prime by Lemma~\ref{lem:matrix-parameters-slack}. Thus the dimension and codimension of $V(A)$ are both at least $J/2$.

\textup{(3)}\enspace \emph{One terminal tuple.} Use $O=V(A)$ and $h=\lfloor J/2\rfloor$ on this final target cell. For each source tuple of the same stable color take the extension cell with the corresponding name and list its subspace from the same construction if the dimension agrees. The actual inverse image of the final tuple works for every solution by equivariance of Lemma~\ref{lem:matrix-periods-periods}.

The earlier steps impose no conditions on the compared tuples. The logarithm of the number of candidates, with zero replaced by one, is at most $LMt_0=o(LDMh/C)$, since $Ct_0\Le w/(100D)$ and $w=o(J)$. Also $h\Le M/(3D)$, so the subspace is an eligible object. Scan tuples, pairs and differences and compute the subspaces within the working time. An initial violation only on the source excludes a solution by invariance of the test.
\end{proof}
\fi

\section{A forced quadratic refinement}\label{sec:density-refinement}
\ifoutline\else

We next consider a successful quadratic test. We will associate a point to all the successful tests in a direction together. As in the subspace step, this choice has to be equivariant. In this case we cannot afford to propose several possible preimages.

\begin{lemma}\label{lem:matrix-density-refinement}
At stability with the ordinary spans and the outside cell bound of Lemma~\ref{lem:matrix-density-intermediate}, any successful quadratic test gives a permitted target output.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Affine cosets.} Work in the direction of a successful target test. Index the refinements of $B$ by $v\in X_i$ through $Q_0+B(v,-)^2$. This makes the set of refinements an affine space with direction $X_i$. A change of $Q_0$ just translates the index. The vectors of differences in any one test are in $S_b^i$ by Lemma~\ref{lem:matrix-density-spectra}. Thus its nonempty set of qualifying forms lies in one uniquely determined coset of $S_b^i$ in this affine space. For qualifying points $q,q'$ of any two successful tests in this direction one has
\begin{equation*}
    q-q'\in S_{b,b'}^i=S_b^i+S_{b'}^i,
\end{equation*}
by the difference mark and ordinary spans. Here the left side denotes the vector of the difference. Equivalently, $q+S_b^i$ and $q'+S_{b'}^i$ meet.

\textup{(2)}\enspace \emph{Avoiding an old space.} For any successful tuple, its stable color can be realized with span in this direction disjoint from any prescribed $K$-space of dimension at most $3t_0$. Choose entries successively by the extension counts for the required prefix colors. In this direction, an entry in the preceding span is prescribed by its linear relation.

An independent entry has at least $2^{m_i-J}$ choices by Lemma~\ref{lem:matrix-density-intermediate}, so it can avoid the sum of the prescribed space and the previous span, of size at most $2^{4D t_0}$. Here $m_i>M/D$ and $J+4Dt_0=o(M/D)$. At other directions take any valid extension. Counts guarantee the required next color at every prefix. The existence mark for the indicated test persists.

\textup{(3)}\enspace \emph{One point.} Use part 2 to choose two successful cosets $L_1,L_2$ with independent direction spaces $W_1,W_2$. They meet in a single point $q_*$. For any further successful coset $L_3$ with direction $W_3$, choose one auxiliary successful coset $L$ with direction $W$ disjoint from $W_1+W_2+W_3$. This is possible since each $W_i$ has dimension at most $t_0/5$.

For $i=1,2,3$ take $q_i\in L\cap L_i$. For any two indices $i,j$ choose a point in $L_i\cap L_j$. Subtracting this point from $q_i$ and $q_j$ shows
\begin{equation*}
              q_i-q_j\in W\cap(W_i+W_j)=0.
\end{equation*}
Hence $q_1=q_2=q_3=q_*$ and $L_3$ contains $q_*$. The argument includes zero direction spaces.

Intersect all such cosets by linear equations on each side. A solution matches the uniquely forced points, whether or not those points individually qualify in any test. Absence of the required source tests excludes a solution, as does a source-only success with no target match. All constructions are within the working time by Lemma~\ref{lem:matrix-density-spectra}.
\end{proof}
\fi

\section{Correlation on a geometry class}\label{sec:matrix-cells}
\ifoutline\else

Suppose there is still no target. Fix the pairings of an extension $x$ against a tuple and the prescribed form value, if any. If two colors are possible outside the span, one of them has density at most one half among the extensions with those readings. Following \citet[Appendix~E.6.7]{CL26}, we will intersect a set of this density with a translate, obtaining a new set of density close to the square of the old density. Repetition will contradict Lemma~\ref{lem:matrix-density-intermediate}.

An unrestricted average over translations would not account for the pairings against the new entry. To prescribe those we have to estimate the correlation also with a bilinear phase. We give the calculation, including the two different uses of the characteristic in treating such a phase.

\begin{definition}\label{def:matrix-cells-slice}
Assume joint stability with all the marks of Definition~\ref{def:matrix-graphs-medians} and Definition~\ref{def:matrix-density-spectra}, ordinary spans through length $t_0$, the outside cell lower bound of Lemma~\ref{lem:matrix-density-intermediate} on both sides, and no successful quadratic test. In a direction $X_i$ write $p=p_i$, $K=K_i$, $N=p^{m_i}$.

For $|b|\Le t_0/5$ a \emph{geometry class} $G\subseteq X_i$ prescribes the pairings against the tuple, as well as the quadratic value or Hermitian norm when specified. A general linear direction uses only the pairings against its dual. Include the points inside $S_b^i$ satisfying these readings.

For a nonempty union $A$ of outside cells contained in $G$ set
\begin{equation*}
    \delta=|A|/|G|,\qquad F=1_A-\delta\,1_G.
\end{equation*}
Use normalized averages, $\zeta=\exp(2\pi\mathrm i/p)$ and $\Tr=\Tr_{K/\F_p}$. For a self-paired direction and $\lambda\in K$ use the bilinear form
\begin{equation*}
    C_\lambda(a,x)=\Tr(\lambda B(a,x)).
\end{equation*}
This form is bilinear over $\F_p$ even in the Hermitian case. For a general linear direction use just $C_0=0$.
\end{definition}

In the next lemma all function norms and Fourier coefficients on $X_i$ use uniform probability. For clarity, if $L$ is complex valued, the two conventions are
\begin{equation*}
     \|L\|_2^2=\mathbb E_x |L(x)|^2,\qquad
     \widehat L(\ell)=\mathbb E_x L(x)\zeta^{-\ell(x)}
                          \qquad(\ell\in X_i^*).
\end{equation*}
Here $X_i^*$ denotes the prime-field dual for this calculation.

\begin{lemma}\label{lem:matrix-cells-correlation}
For either $(L_1,L_2)=(F,1_A)$ or $(\delta 1_G,F)$ put
\begin{equation*}
    T_\lambda(a)=\mathbb E_x L_1(x)L_2(x+a)\zeta^{C_\lambda(a,x)}.
\end{equation*}
The root mean square of $T_\lambda(a)$ over $a$ is at most $p^{-80J}$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Small Fourier coefficients.} We have $|G|\Ge|A|\Ge Np^{-J}$ by the outside cell bound, hence $\delta\Ge p^{-J}$. A prime-field character represented in the paired span is constant on $G$. Indeed ordinary spans express its representing vector as a combination of the paired entries of $b$. All the necessary pairings are prescribed, including conjugates if needed. The corresponding coefficient of $F$ vanishes since $F$ has mean zero.

For other characters each outside cell has normalized Fourier coefficient of modulus less than $p^{-100J}$ by Lemma~\ref{lem:matrix-density-spectra}. The class $G$ is a union of cells, of which at most $p^J$ are outside. Its points in the span have normalized mass at most $p^{Dt_0-m_i}$. Since $0\Le\delta\Le1$, all coefficients of $F$ have modulus at most
\begin{equation*}
                 2p^J p^{-100J}+p^{Dt_0-m_i}\Le p^{-90J},
\end{equation*}
using $J+Dt_0=o(M/D)$.

On an unrefined symplectic direction of characteristic two the same bound applies to $F$ multiplied by $(-1)^{\Tr(\lambda Q)}$ for any refinement $Q$ and $\lambda\ne0$. Indeed all linear characters multiplying this phase are realized by changing the refinement as in Lemma~\ref{lem:matrix-density-spectra}. No cell passed the corresponding test. Summing over the same cells and bounding the inside mass gives the assertion.

\textup{(2)}\enspace \emph{Symmetric twists.} Write $C$ for $C_\lambda$ locally in this proof. If $C$ is the polar form of a prime-field quadratic function $q$, put $\varphi=\zeta^q$. Since $q(x+a)-q(x)=q(a)+C(a,x)$, we obtain the ordinary correlation
\begin{equation*}
    \varphi(a) T_\lambda(a)
         =\mathbb E_x(\varphi^{-1}L_1)(x)(\varphi L_2)(x+a).
\end{equation*}
Substituting $y=x+a$ shows that the Fourier coefficient at $\ell$ is $\widehat{\varphi^{-1}L_1}(-\ell)\widehat{\varphi L_2}(\ell)$. By Parseval the root mean square is at most the largest Fourier modulus of $\varphi^{\pm1}F$ since the other factor has norm at most one.

For zero twist take $q=0$, and for a specified quadratic form take $q=\Tr(\lambda Q)$. In a Hermitian direction with $\lambda$ in the fixed field $K_0$, use $q(x)=\Tr_{K_0/\F_p}(\lambda B(x,x))$. Its polar form is $C$ by transitivity of trace. These phases are constant on $G$, giving the required bound from step 1. In the unrefined symplectic case in characteristic two use any refinement and the second bound of step 1.

\textup{(3)}\enspace \emph{Nonsymmetric twists.} In every remaining case the alternating form $C-C^{\mathsf T}$ is nondegenerate. We show that this forces a large multiplicity of the largest squared singular value of the correlation operator. For an alternating form in odd characteristic the multiplier in the trace becomes $2\lambda\ne0$. For a Hermitian form it becomes $\lambda-\bar\lambda\ne0$. In each case use nondegeneracy of the field trace pairing. On the complex vector spaces of functions take the matrix and unitary operators
\begin{equation*}
    R_{a,x}=N^{-1}L_2(x+a)\zeta^{C(a,x)},\qquad (U_t f)(x)=\zeta^{-C(t,x)} f(x+t),
    \qquad (V_t g)(a)=\zeta^{-C(a-t,t)} g(a-t).
\end{equation*}
The substitution $y=x+t$ gives the intertwining relation $R U_t=V_t R$. Indeed $x+a=y+(a-t)$ and the phase exponent becomes
\begin{equation*}
    C(a,x)-C(t,x)=C(a-t,y)-C(a-t,t).
\end{equation*}
Thus $R^*R$ commutes with all $U_t$. On its top eigenspace $W$ each $U_s$ restricts to an invertible operator and
\begin{equation*}
    U_t U_s U_t^{-1}=\zeta^{C(t,s)-C(s,t)} U_s.
\end{equation*}
Indeed in the two orders of the translated operators the extra phases are $\zeta^{-C(s,t)}$ and $\zeta^{-C(t,s)}$. The displayed characters in $t$ for distinct $s$ are distinct by nondegeneracy. Conjugating a linear relation and averaging against each character separately shows the $N$ restrictions are linearly independent. These restrictions lie in $\End(W)$, so $(\dim W)^2\Ge N$. Since every matrix entry of $R$ has modulus at most $1/N$,
\begin{equation*}
    \sqrt N\,\|R\|_{\mathrm{op}}^2
        \Le (\dim W)\|R\|_{\mathrm{op}}^2
        \Le \tr(R^*R)\Le1.
\end{equation*}
This bounds the operator norm by $N^{-1/4}$. The same norm bound holds with uniform probability on both function spaces. Applying $R$ to $L_1$ proves the claim since $m_i/4>80J$.
\end{proof}
\fi

\section{Squaring a relative density}\label{sec:density-unique}
\ifoutline\else

We now constrain one pairing. The modulus bound from the correlation lemma is needed only at a single suitable shift. Once it holds there for all multipliers, we can impose any prescribed pairing at that shift.

\begin{lemma}\label{lem:matrix-cells-unique}
For $|b|\Le t_0/10$ each geometry class contains at most one outside cell.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Start with density at most one half.} Suppose two outside cells occur. Take a smaller one for $A$, breaking a tie arbitrarily for this existence argument. We will maintain a nonempty union of outside cells in a geometry class, with $p^{-J}\Le\delta\Le1/2$, adjoining one entry per step. At a shift $a$ require $x,x+a\in G$, and in the self-paired case also prescribe $B(a,x)=v$.

Denote the resulting set by $G_{a,v}$, omitting $v$ for a general linear direction. A nonempty such set is exactly a geometry class over $b,a$. Indeed the new pairing and the previous readings determine the pairings and any specified value for $x+a$ by polarization. In a general linear factor $a$ and $x$ lie in the same named direction, and the evaluation pairing is only between opposite directions.

\textup{(2)}\enspace \emph{A dense slice with small error.} The mean over $a$ of $|G\cap(G-a)|/N$ is $(|G|/N)^2\Ge p^{-2J}$. Thus at least a fraction $p^{-2J}/2$ of shifts have intersection fraction at least $p^{-2J}/2$. Discard shifts in $S_b^i$ and those with $|T_\lambda(a)|>p^{-10J}$ for either function pair and any multiplier. By Lemma~\ref{lem:matrix-cells-correlation} the discarded fraction is at most
\begin{equation*}
    p^{Dt_0-m_i}+2 p^{D-140J}=o(p^{-2J}).
\end{equation*}
At a remaining good shift with intersection fraction at least $p^{-2J}/2$, choose a largest slice. Then $|G_{a,v}|/N\Ge p^{-2J-D}/2$ since $|K|\Le p^D$.

The error in replacing the intersection for $A$ by $\delta^2$ times the intersection for $G$ is controlled by
\begin{equation*}
    1_A(x)1_A(x+a)-\delta^2 1_G(x)1_G(x+a)
             = F(x)1_A(x+a)+\delta 1_G(x)F(x+a).
\end{equation*}
For the additional pairing constraint multiply by the average over $\lambda\in K$ of $\zeta^{C_\lambda(a,x)-\Tr(\lambda v)}$. Its value is precisely the constraint indicator. Thus the absolute normalized error is at most $2p^{-10J}$.

\textup{(3)}\enspace \emph{Iteration.} Delete the span over $b,a$ from the intersection for $A$ on this slice. The remaining $A'$ is a union of outside cells over $b,a$, since the old cell of $x+a$ is determined by the linear relation and Lemma~\ref{lem:matrix-spans-stability}. The error normalized by $N$ after this deletion, for $|b|+1\Le t_0/5$, is at most
\begin{equation*}
    2p^{-10J}+p^{D t_0-m_i}<0.1\delta^2 p^{-2J-D}/2.
\end{equation*}
Thus $A'$ is nonempty and its relative density $\delta'$ in $G_{a,v}$ satisfies
\begin{equation*}
    0.9\delta^2\Le\delta'\Le1.1\delta^2.
\end{equation*}
Here the denominator for $\delta'$ includes the points of $G_{a,v}$ in the new span. In particular $1.1\delta$ starts at most $0.55$ and each step bounds the next value by its square. After $O(\log(2+J L))=O(\log M)$ steps this contradicts the lower bound $p^{-J}$, with all lengths still below $t_0/5$. No enumeration of unions is required.
\end{proof}

We can assemble the procedure. The random samples and the shifts used to square a density served only to prove existence. The algorithm computes the marks and tests explicitly.

\begin{proposition}\label{thm:matrix-cells-target}
For the problem of Definition~\ref{def:matrix-spans-target}, finding a permitted target output takes deterministic bit time $2^{O(LMw)}(I+2)^{O(1)}$.
\end{proposition}

\begin{proof}
Run the refinement of Definition~\ref{def:matrix-spans-refinement} with the marks of Definitions~\ref{def:matrix-graphs-medians} and~\ref{def:matrix-density-spectra}. These marks are computable and equivariant by Lemma~\ref{lem:matrix-graphs-median} and Lemma~\ref{lem:matrix-density-spectra}. Check joint color counts. Apply Lemma~\ref{lem:matrix-spans-fast}, Lemma~\ref{lem:matrix-graphs-fields}, Proposition~\ref{thm:matrix-growth-ordinary}, Lemma~\ref{lem:matrix-density-intermediate} and Lemma~\ref{lem:matrix-density-refinement} in order, stopping at any permitted output.

The bounds on the number and cost of rounds and on every list are those in these results. The target-side witness in each case may be chosen using only the target partition and fixed coordinate orders. A mismatch on the other side can rule out a solution, without requiring any source choice to define the target.

If no output resulted, the hypotheses of Definition~\ref{def:matrix-cells-slice} hold. Induct on tuple lengths up to the input arity on the target side. Tuples with the same direction names, field-linear relations, pairings and specified form values have the same color. The empty tuple starts the induction. For the last entry, prefixes of the same color have identical counts of each extension color.

If the entry lies in the ordinary span, its linear relations determine it. The stable color then follows from Lemma~\ref{lem:matrix-spans-stability}. Otherwise consider the extension color over the first prefix. The matching counts guarantee an extension with this same color over the second prefix. It is outside and has the prescribed geometry since both are recorded. By Lemma~\ref{lem:matrix-cells-unique}, the actual second extension must also have that color. Thus the input colors, retained throughout, are invariant under $P$ and in particular under $E$. This contradicts the hypothesis and proves termination with a permitted output.
\end{proof}

The construction began with a table moved by an elementary group. We next explain where that table comes from in a matrix comparison. It may describe orbits of the current group before the colors of the original strings are used at all.
\fi
\space%
\fi

\ifnum\LastChapter>19
\chapter{Comparing a family of matrix actions}\label{ch:phases}
\ifoutline\else
We prove the matrix comparison theorem stated at the end of this chapter. Recall the two actions of Definition~\ref{def:matrix-parameters-inputs}. The colors are given on $\Omega$. A second action, on the vector spaces $V_p$, has small total dimension, but an element acting trivially on these spaces may still permute $\Omega$.

Consider a subgroup of the joint image. Its action on the nontrivial simple layers of the matrix algebras is a subgroup $Q$ of a product $P$ of classical groups, once all small layers have been dealt with. The kernel of this action is nilpotent. We use Proposition~\ref{thm:matrix-cells-target} at two different stages.
\begin{itemize}[leftmargin=1.8em]
\item First we ask whether $Q$ contains the entire elementary product $E$. If it does not, an orbit table on short tuples of vectors detects the failure. Here we can list the selected object's orbit under $Q$.
\item If $E\Le Q$, we compare the colors on $\Omega$ through the nilpotent kernel. We either answer the comparison or find short tables on vectors which every solution must match, after a known translation, and on which $E$ acts nontrivially. Here the orbit under $Q$ can be large. We have to work with the proposed preimages separately.
\end{itemize}
An object with parameter $h$ gives a smaller group in either application. A forced quadratic refinement in the orbit test changes just the ambient factor, so we repeat the test. In the second application a forced refinement gives a smaller group. In all cases we keep the original comparison on $\Omega$.

We follow the two procedures in \citet[Appendices~E.7 and~E.8]{CL26}. For the application to the algorithm of \citet{HJSub26}, the primes and their number may grow. We will need uniform bounds on the tuple lengths, the number of arguments in a correction, and the total number of comparisons issued during the calculation with the kernel.
\fi

\section{A lift of small total rank}\label{sec:matrix-detection}
\ifoutline\else

Consider two copies of a group, with the diagonal subgroup acting on their two natural spaces. The orbit tables on the separate spaces cannot distinguish this subgroup from the direct product. A mixed tuple can. We shall use a tuple containing a description of $g-1$ on all spaces together, so that agreeing on its entries suffices to give the same conjugate of $g$. We first need elements $g$ with short descriptions.

\begin{definition}\label{def:matrix-detection-cycle}
Choose an odd prime $\ell\notin\cP$ with $\ell\Le M^{1/64}$. Put
\begin{equation*}
    s=\lceil\sqrt M\rceil,\qquad b=\ell+3,\qquad t=bs.
\end{equation*}
The choice of $\ell$ ensures that cyclic groups of $\ell$-power order act semisimply over every input field.
\end{definition}

Such a choice is possible uniformly in $\cP$. Indeed for $2h$ the largest even integer at most $M^{1/64}$, the central binomial coefficient is at least $2^{2h}/(2h+1)$ by summing the row. For each prime $q$ its valuation is at most $\lfloor\log_q(2h)\rfloor$, since each power of $q$ contributes at most one by the factorial valuation formula. Thus the number of primes up to $2h$ is at least $(2h-\log(2h+1))/\log(2h)$, exceeding $|\cP|+1$. Trial division suffices.

We have $2M/s\Le t\Le t_0/10$ and $2t+2<M/D$ for sufficiently large $M$. We use the lifting lemma of \citet[Lemma~E.7.1]{CL26}. We give the argument since it shows which choice of $\ell$ works when the fields vary.

\begin{lemma}\label{lem:matrix-detection-lift}
Let $A\Le\prod_j\GL(V_j)$ over finite fields $k_j$ of characteristics in $\cP$, with $\sum_j\dim_{k_j}V_j\Le M$. Suppose $A$ maps onto $\SL_t(k)$ for a finite field $k$ of characteristic in $\cP$. Some $g\in A$ maps to a single $\ell$-cycle on coordinate vectors and satisfies
\begin{equation*}
    \sum_j\rank_{k_j}(g|_{V_j}-1)\Le M/s.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A minimal preimage.} Take $D_0\Le A$ minimal by inclusion still mapping onto the indicated special linear group, with kernel $N_0$. The quotient $\SL_t(k)$ is perfect by Lemma~\ref{lem:matrix-geometry-natural}. Hence $D_0'$ still maps onto it, and minimality gives $D_0'=D_0$. For any Sylow subgroup $R$ of $N_0$ its conjugates by $D_0$ are conjugate under $N_0$, so $D_0=N_0 N_{D_0}(R)$. Minimality gives normality of $R$ in $D_0$. Thus $N_0$ is nilpotent.

Every action of $D_0$ on at most $M^2$ points is trivial. Indeed a proper subgroup has proper image in the quotient, of index there no larger than its own index in $D_0$. In a nontrivial coset action of $\SL_t(k)$ the additive group of shears in the first row acts nontrivially because its conjugates generate. Diagonalizing this abelian group in the complex permutation module, we find a nontrivial additive character. The special linear group on the last $t-1$ vectors permutes the occurring characters and is transitive on all nontrivial ones by trace duality and elementary operations. Thus the index is at least $|k|^{t-1}-1>M^2$, using $t\Ge6\sqrt M$.

\textup{(2)}\enspace \emph{Scalar on absolute layers.} Extend each $V_j$ to the algebraic closure of its own field and take a $D_0$-composition series. On one layer $X$ let the action be $\sigma$, and write $d=\dim X$. We claim that $\sigma(N_0)$ is scalar. First, any abelian normal subgroup of $\sigma(D_0)$ acts by scalars.

To see this, successive restriction to nonzero eigenspaces gives a common eigenvector even in positive characteristic. All simultaneous eigenspaces together span by normality and irreducibility. Spaces of different characters sum directly, so at most $d$ of them occur. Their permutation by $D_0$ is trivial by step 1, and irreducibility leaves one character.

If $\sigma(N_0)$ is nonscalar take the last lower central term $F$ of $N_0$ with nonscalar image. Then $\sigma([F,F])$ is scalar. For each $x\in F$ the matrix $\sigma(x)$ is an eigenvector for conjugation by $F$ in $\End(X)$. The resulting set of characters has size at most $d^2$, by independence of distinct simultaneous eigenspaces, so each character is fixed by $D_0$.

For $a\in D_0$ the two matrices $\sigma(axa^{-1}),\sigma(x)$ therefore have the same character. Thus $\sigma(axa^{-1})\sigma(x)^{-1}$ belongs to the center of $\sigma(F)$. This center is abelian normal in $\sigma(D_0)$ since $F$ is characteristic in $N_0$, so consists of scalars. For fixed $x$ this scalar is multiplicative in $a$ by the conjugation formula, and trivial by perfectness. Thus $\sigma(x)$ commutes with the whole group. Any eigenspace of this matrix is invariant, forcing a scalar by irreducibility. This contradiction proves $\sigma(N_0)$ scalar.

\textup{(3)}\enspace \emph{Removing scalar ambiguities.} Divide the quotient basis into $s$ blocks of $b$ coordinates each. On the first $\ell$ coordinates of block $i$ take a cycle $a_i$ and an involution $b_i$ inverting it by negation modulo $\ell$. If needed multiply the involution by a swap of the next two coordinates to make it even. Use the same labels in each block. Block permutations are even since $b$ is even. All these permutations are in the special linear group.

Take any lifts $d_i,e_i$ to $D_0$ of $a_i,b_i$ and put $c_i=d_i e_i d_i^{-1}e_i^{-1}$, mapping to $a_i^2$. On an absolute layer put $A_i=\sigma(d_i)$, $B_i=\sigma(e_i)$, $C_i=\sigma(c_i)$. By step 2, $A_i^\ell$ is scalar and $B_i A_i B_i^{-1}=\lambda_i A_i^{-1}$ for a scalar $\lambda_i$. Thus
\begin{equation*}
    C_i=\lambda_i^{-1} A_i^2,\qquad
    \lambda_i^\ell 1_X=A_i^{2\ell},\qquad
    C_i^\ell=1,\qquad B_i C_i B_i^{-1}=C_i^{-1}.
\end{equation*}
The second equality follows by conjugating the scalar $A_i^\ell$ by $B_i$. A lift of any quotient element centralizing both $a_i,b_i$ conjugates the two lifts up to scalars, which cancel in their commutator. Consequently the $C_i$ commute, each $B_j$ fixes $C_i$ for $i\ne j$, and the lifts of block permutations permute the $C_i$ exactly.

\textup{(4)}\enspace \emph{Rank.} The commuting $C_i$ act semisimply as $\ell$ is different from the characteristic. A joint character with $h$ nontrivial entries forces at least $2^h\binom{s}{h}$ characters by the independent inversions and permutations, since $\ell$ is odd. For $2\Le h\Le s-2$ this is at least $2s(s-1)>M$, and for $s-1\Le h\Le s$ at least $2^{s-1}>M$. Hence each character has at most one nontrivial entry. Thus $\sum_i\rank(C_i-1)\Le d$.

A rank bound on the layers alone could miss motion between layers in a nonsplit module. Take a common positive integer $m$ prime to $\ell$ divisible by the prime-to-$\ell$ part of each order of $c_i$. Then $g_i=c_i^m$ has $\ell$-power order, hence acts semisimply on each original space. On every absolute layer $C_i$ has order dividing $\ell$, so this power preserves the rank just counted.

The multiplicity of eigenvalue one adds along any composition series and equals the fixed dimension for these semisimple elements. Extending scalars preserves ranks. Summing the rank inequalities over all layers with multiplicity gives total rank at most $M$ over all $g_i$ and spaces. Some $g_i$ meets the desired bound, and its image is still a single $\ell$-cycle.
\end{proof}
\fi

\section{A single orbit table}\label{sec:phases-orbits}
\ifoutline\else

We keep the setup of Definition~\ref{def:matrix-objects-setup}. In particular the sum of the dimensions of the natural spaces over their respective fields, counting just one member of each general linear pair, is at most $M$. Each of these dimensions is greater than $M/D$. The elementary group in each factor is the natural perfect group of Lemma~\ref{lem:matrix-geometry-natural}.

\begin{lemma}\label{lem:matrix-detection-orbits}
For $Q\Le P$ give every orbit on ordered tuples of up to $t$ vectors its own color, including mixed directions and all dual directions. Then $E$ preserves this table if and only if $E\Le Q$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Conjugating a small change.} Assume invariance. Take one natural component $V_j$ per factor. This determines any general linear dual. For $g\in Q$ satisfying the total rank bound of Lemma~\ref{lem:matrix-detection-lift}, write
\begin{equation*}
    g_j-1=\sum_{\nu=1}^{h_j} v_{j\nu}\lambda_{j\nu},\qquad
    h_j=\rank(g_j-1),
\end{equation*}
by choosing a basis of its image. In a general linear factor record each image vector and dual functional. For a form use the unique vector representing the functional by $B(w,-)$. An isometry transports this vector as required for the inverse dual action on functionals, also for the Hermitian form. One tuple of length at most $2M/s\Le t$ records all components. For every $x\in E$ some $q\in Q$ agrees on this tuple, by the assumed invariance. Thus $x$ and $q$ act the same way by conjugation on all the rank-one summands. Therefore $xgx^{-1}=qgq^{-1}\in Q$.

\textup{(2)}\enspace \emph{Producing a normal subgroup in one factor.} In a chosen factor $i$ use the span $W$ of $t$ coordinate vectors, in the first hyperbolic half for a form. Such a half has dimension at least $t$ by Lemma~\ref{lem:matrix-geometry-split} and the bound $2t+2<M/D$. The stabilizer of this span in $E_i$ induces at least $\SL(W)$ by shears. Preservation of the orbit of its ordered basis implies that the stabilizer in $Q$ also induces all of these maps. In the $Q$-stabilizer take the subgroup inducing determinant one on $W$. It maps onto $\SL(W)$. By Lemma~\ref{lem:matrix-detection-lift} it has an element $g$ with the small total rank bound across all factors and inducing one cycle on $W$.

Although this lift may act on other factors, for $x\in E_i$ supported on just this factor the commutator $[x,g]=xgx^{-1}g^{-1}$ is trivial on all the others. By step 1 and normality in the full factor we obtain $[x,g]\in Q\cap E_i$. These commutators generate a normal subgroup $N$ of $E_i$ since for $x,y\in E_i$ we have
\begin{equation*}
    y[x,g]y^{-1}=[yx,g][y,g]^{-1}.
\end{equation*}
Use a shear sending a basis vector $e$ outside the cycle to $e+v$ with $v$ in the cycle and fixing the other basis vectors of $W$. Since $g_i$ fixes $e$ and moves $v$, the extension $x$ of this shear gives $[x,g]e=e+v-g_iv$. This moves a line, singular in the case of a form.

\textup{(3)}\enspace \emph{Recovering the factor.} An element moving a line is nonscalar. By Lemma~\ref{lem:matrix-geometry-natural}, $E_i$ is perfect with simple quotient by its scalar center. Thus $N Z(E_i)=E_i$, and taking commutators gives $N=E_i$. This proves $E_i\Le Q$ for every $i$. The converse follows directly from the orbit definition.
\end{proof}

We can now use the orbit table to find a proper subgroup if a desired elementary factor is missing. Write $\Psi(G),\Phi(G)$ for the two sums of Definition~\ref{def:matrix-dimension-charges}, computed for the spans $B_p(G)$ in the \emph{original} representations. We keep those representations fixed under passage to subgroups. By a large direction we mean one with $r_i>M/D$ as in Definition~\ref{def:matrix-objects-setup}.

\begin{proposition}\label{thm:matrix-detection-detect}
For a subgroup $G$ of the joint faithful image in Definition~\ref{def:matrix-parameters-inputs}, either produce a proper subgroup $G'<G$ satisfying one of
\begin{equation*}
    \begin{aligned}
      \log[G:G']&\Le (LM/D)\bigl(\Psi(G)-\Psi(G')\bigr),\\
      \log[G:G']&\Le 12LDM h/C,\qquad
                      \Phi(G)-\Phi(G')\Ge Mh/(2D)
                          \quad(1\Le h\Le M/(3D)),
    \end{aligned}
\end{equation*}
or produce a surjection $\rho:G\twoheadrightarrow Q$ with $E\Le Q\Le P$ in large directions. In the quotient case the projection of $\rho$ to all its factors in a given characteristic $p$ factors through the original matrix image there by a map with $p$-group kernel. Its total kernel is nilpotent with prime divisors in $\cP$. An empty product is allowed. Setup and the cost per representative of right cosets of $G'$ are at most $2^{O(LMw)}(I+2)^{O(1)}$ deterministic bit operations.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Small layers.} Form the algebras and simple actions by Lemma~\ref{lem:matrix-dimension-algebra}. For any nontrivial type with $r_i\Le M/D$ take $G'$ to be the kernel of its action. This is proper because trivial action of the group would give scalar action through $\epsilon_p$ of its entire span.

The index is at most $|\GL_{r_i}(K_i)|$. Thus
\begin{equation*}
    \log[G:G']\Le L f_i r_i^2
                   \Le (LM/D)m_i\Le (LM/D)(\Psi(G)-\Psi(G')).
\end{equation*}
The last inequality uses that the whole layer becomes trivial under restriction. Compute the kernel on the vectors of this layer. Right cosets can be issued by stabilizer-chain enumeration of the image with actual lifts and inversion as necessary by Proposition~\ref{thm:basics-groups-operations}.

\textup{(2)}\enspace \emph{Large layers.} Otherwise read the joint image on the nontrivial types. By Lemma~\ref{lem:matrix-adjoint-quotient} the factors give large directions. A nonalternating symmetric self-pairing in characteristic two is impossible, since the square root of self-pairing gives a nonzero linear functional represented by a unique nonzero fixed vector.

This would contradict simplicity of the layer in its large dimension. The trivial line is a fixed type under the involution. In odd characteristic a symmetric form is represented by its quadratic form, dividing self-pairing by two.

The kernel on the original matrix image in characteristic $p$ of the map to the actions on the selected types acts trivially on every simple layer of $Z_p$, including all repeated and trivial ones. Hence the kernel embeds in a unitriangular group over $\F_p$. Apply Lemma~\ref{lem:matrix-parameters-kernels} to get the total kernel claim. The group acts trivially on all layers when the product is empty.

\textup{(3)}\enspace \emph{Orbit colors.} Use the table of Lemma~\ref{lem:matrix-detection-orbits} for this joint image $Q$ and test invariance on elementary generators. The listed tuple lengths are within the hypothesis of Proposition~\ref{thm:matrix-cells-target} by Definition~\ref{def:matrix-detection-cycle}. If invariant we have the desired quotient. Otherwise use that proposition with the orbit table on both sides.

Here $Q$ may have large index in $P$. We will use orbit traversal inside $Q$, with the length bounded by the list of possible preimages. Indeed all of $Q$ consists of solutions to this table comparison, so failure is impossible. A forced quadratic correspondence must have identical endpoints by the identity solution and is fixed by $Q$. Replace the corresponding symplectic factor by the full orthogonal group for that refinement and take the new elementary product. Repeat the test of orbit colors. The quotient map has not changed. Each direction undergoes at most one such replacement.

For an object $O$ with parameter $h$, the proposed preimages include $QO$. Compute its orbit and stabilizer and take $G'=\rho^{-1}(\Stab_Q O)$. This gives the second index bound. The span of $G'$ lies in $B[O]$ since each element and its inverse meet the linear conditions. Corollary~\ref{cor:matrix-dimension-decreasing} and Lemma~\ref{lem:matrix-objects-drop} give the stated drop in $\Phi$, proving properness. Invert orbit representatives to give right cosets and lift through $\rho$.

\textup{(4)}\enspace \emph{Cost.} The orbit table size is at most $(1+D\,2^{LM})^{O(t)}$. All algebra, root and orbit computations are within the stated time by Lemma~\ref{lem:matrix-geometry-elementary} and the layer costs. The actual orbit of an object is at most the size of the explicitly constructed list from Proposition~\ref{thm:matrix-cells-target}, itself within the working time. Equality tests use ordered coordinates or reduced subspace bases. There are at most $M$ refinement changes, and no search for the existential lifts in Lemma~\ref{lem:matrix-detection-lift} is needed.
\end{proof}
\fi

\section{The action on a fiber}\label{sec:matrix-corrections}
\ifoutline\else

Suppose that Proposition~\ref{thm:matrix-detection-detect} gives the surjection $\rho$. The kernel can still move positions and change the answer. We begin with positions on which it acts nontrivially. An orbit of a central elementary abelian subgroup of its permutation image is an affine space. On passing from a point in this space to a vector or a linear functional the translation part of the action disappears. It will reappear in the values to be compared.

This is the reason for allowing corrections in the comparison of \citet[Appendix~E.8.1]{CL26}. We use $q$ for the \emph{prime} of the translations and $s$ for the \emph{prime} of the entries, unrelated to the numbers of blocks and their sizes in Definition~\ref{def:matrix-detection-cycle}. The set $\Omega$ and group $\Gamma$ in the next few sections will be the ones at the current step of a comparison.

\begin{definition}\label{def:matrix-corrections-table}
Let $\Gamma$ be a generated group with a surjection $\rho:\Gamma\to Q$, where $E\Le Q\Le P$ is in large directions. Write $N=\ker\rho$, assumed nilpotent with prime divisors in $\cP$. Fix $H\Ge\max(1,\lceil\log|N|\rceil)$ throughout a calculation. A \emph{corrected table} is a function $v:\Omega\to\F_s$, with $s\in\cP$. Use a given action on positions and corrections $c_\gamma:\Omega\to\F_s$ with
\begin{equation}\label{eq:fiber-law}
    (\gamma\cdot v)(\gamma x)=v(x)+c_\gamma(x),\qquad
    c_{\gamma\beta}(x)=c_\beta(x)+c_\gamma(\beta x).
\end{equation}
We seek all $\gamma$ carrying the source table to the target under this action. The same correction is used on both sides and is specified on generators. It gives an action on $(x,z)$ by $(\gamma x,z+c_\gamma(x))$. Adding a function $B$ to both tables replaces $c_\gamma(x)$ by $c_\gamma(x)+B(\gamma x)-B(x)$. The new coordinates give the very same transporter. A restriction to $\Gamma'\Le\Gamma$ uses the actual image $\rho(\Gamma')$ and kernel $\Gamma'\cap N$, including when other actions are introduced.
\end{definition}

For instance, identify $\Omega$ with an affine line over $\F_s$ and suppose a translation by $t$ adds $t$ to every entry as well. With $B(x)=-x$ a comparison under translations becomes an ordinary comparison. More generally we will choose $B$ separately on each of the following fibers.

\begin{lemma}\label{lem:matrix-corrections-torsors}
Suppose $\Gamma$ is transitive on $\Omega$ and $N$ acts nontrivially. For a prime $q\in\cP$ there is a system of fibers $\Delta$ of common size $q^d>1$, each a torsor over $U_\Delta\simeq\F_q^d$. The maps between fibers are affine, written $x\mapsto L_\gamma x+t_\gamma$ after choosing bases and origins. If $Q_q$ is the Sylow $q$-subgroup of $N$, then the setwise stabilizers of $\Delta$ in $N$ and in $Q_q$ both induce the full translation group of $\Delta$. On the attached positions with action
\begin{equation*}
    (\Delta,a,u)\longmapsto(\gamma\Delta,L_\gamma a,L_\gamma^{-\mathsf T}u),
\end{equation*}
for a tuple of vectors $a$ in $U_\Delta$ and an optional linear functional $u$, every later $N'\Le N$ has
\begin{equation}\label{eq:fiber-orbit}
    |N'(\Delta,a,u)|=|N'\Delta|
            \Le |N\Delta|=|Nx|/q^d\qquad(x\in\Delta).
\end{equation}
The fibers, coordinates and translation lifts are computable in polynomial time in the explicit action sizes using the actual group.
\end{lemma}

\begin{proof}
In the permutation image of $N$ choose a nontrivial Sylow $q$-subgroup. It is characteristic since this image is nilpotent. Take the last nontrivial term of its lower central series and then the last nontrivial subgroup obtained by successive $q$-th powers in that abelian term.

The result $A$ is nontrivial, elementary abelian, characteristic in the image and central there. These computations use primary powers of generators, normal closures of commutators and powers in abelian groups by Proposition~\ref{thm:basics-groups-operations}. The number of strict changes is at most $\log|N|$.

Normality of $A$ under the full permutation image gives equal orbit sizes by transitivity. The orbits are the fibers. On the fiber $\Delta$ through $x$, the stabilizer $A_x$ fixes every point because $A$ is abelian. Thus $U_\Delta=A/A_x$ acts regularly there. The fiber is a torsor, meaning that any point can be the origin for this additive group. Coordinates come from choosing an additive basis of this regular group and an origin. The Sylow $q$-subgroup of $N$ maps onto the Sylow $q$-subgroup of the image. Lift generators of $A$ in it. Starting with the trivial group on the fiber, adjoin a generator moving the origin outside its orbit as long as one exists. This gives a basis of $U_\Delta$. Orbit traversal then gives explicit coordinates and translation lifts.

Conjugation by $\Gamma$ identifies the additive quotients and gives the linear parts of the affine maps. A kernel element stabilizing the fiber commutes with the translations there, hence acts by translation, with trivial linear part. Thus $N^\prime$ has the same stabilizer at $\Delta$ as at any of its attached positions, giving the first equality. The final equality uses the full translations present when the fibers were constructed.
\end{proof}
\fi

\section{Differences in repeated directions}\label{sec:phases-differences}
\ifoutline\else

When $s=q$ we will bound the polynomial degree of a correction, after changing coordinates as in \citet[Appendix~E.8.2]{CL26}. The order of the differences needed to kill the correction can grow linearly with $q$. On a fiber of size $q^d$, letting each of $q$ arguments range independently over $U_\Delta$ would already cost $q^{dq}$ positions. We will use repeated directions within blocks of length at most $q-1$.

The reason for this length is that a symmetric multilinear form in $r$ variables can be recovered from its diagonal when $r!$ is invertible. A difference of order $j$ is such a form in the directions if we start with a polynomial of degree at most $j$. We will also need a test valid for functions of higher degree.

\begin{definition}\label{def:matrix-corrections-differences}
For an additive group write $T_a v(x)=v(x+a)$ and $\partial_a=T_a-1$. A difference of order $j$ is a product of $j$ such commuting operators, repetitions allowed. In characteristic $q$ on $\F_q^d$, for $q$ prime, define the degree of a function by its unique polynomial of individual degrees less than $q$, using total degree. Set the degree of zero to $-\infty$. For the translation prime $q$ put
\begin{equation*}
    d_0=(q-1)\lceil\log_q(H+1)\rceil,\qquad
    b_q=d_0+q+1,\qquad R=\lceil\log(H+1)\rceil+3.
\end{equation*}
For an order $0\Le j\Le b_q$ split $j$ into as many parts $q-1$ as possible and a final positive remainder if needed. The operator specified by a tuple with one vector $a_i$ for each part $r_i$ is
\begin{equation*}
    D_a=\prod_i\partial_{a_i}^{r_i}.
\end{equation*}
Use the empty tuple and the identity for order zero. For example, at $q=3$ and $j=5$ the test uses $\partial_a^2\partial_b^2\partial_c$. The number of parts is bounded by
\begin{equation*}
    \Bigl\lceil\frac{b_q}{q-1}\Bigr\rceil
            =\lceil\log_q(H+1)\rceil+\Bigl\lceil\frac{q+1}{q-1}\Bigr\rceil
            \Le R.
\end{equation*}
At $q=2$ all parts have length one and the same bound holds.
\end{definition}

\begin{lemma}\label{lem:matrix-corrections-compression}
On $\F_q$-valued functions on $\F_q^d$, invertible affine substitution preserves degree. For $0\Le j\Le b_q$, the condition that every $D_a$ of order $j$ vanish as a function is equivalent to degree less than $j$. On functions of degree at most $j$ every $D_a$ of this order is constant.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Ordinary differences.} Existence and uniqueness of the polynomial follow by interpolation in each variable. Substituting affine-linear forms and reducing by $X^q=X$ does not increase degree. Apply the inverse for equality. In the polynomial basis
\begin{equation*}
    B_\alpha(x)=\prod_i\binom{x_i}{\alpha_i},
       \qquad 0\Le\alpha_i<q,
\end{equation*}
the basis difference $\partial_{e_i}$ lowers $\alpha_i$ by one, giving zero if it was zero. This identity holds as a polynomial over the prime field since the denominators are invertible. Every difference lowers degree by at least one. Conversely if the coefficient of $B_\alpha$ is nonzero with $|\alpha|$ maximal, applying $\alpha_i$ differences in coordinate $i$ for all $i$ extracts this coefficient. All other terms have some index smaller than the corresponding $\alpha_i$. Thus vanishing of all ordinary differences of order $j$ is equivalent to degree less than $j$.

\textup{(2)}\enspace \emph{Polarization.} For $\deg v\Le j$ consider the map
\begin{equation*}
        (a_1,\ldots,a_j)\longmapsto
              \partial_{a_1}\cdots\partial_{a_j}v.
\end{equation*}
Its values are constant functions on the fiber. The map is symmetric and multilinear in the directions. Indeed
\begin{equation*}
        \partial_{a+b}=\partial_a+\partial_b+\partial_a\partial_b,
\end{equation*}
and the extra term makes a difference of order $j+1$, which vanishes. Additivity implies linearity over the prime field. For a block of $r$ arguments, $1\Le r\Le q-1$, hold the other arguments fixed and write the resulting form as $F$. Then
\begin{equation*}
   r! F(v_1,\ldots,v_r)=
      \sum_{J\subseteq\{1,\ldots,r\}}(-1)^{r-|J|}F(v_J,\ldots,v_J),
           \qquad v_J=\sum_{i\in J}v_i .
\end{equation*}
Expansion cancels terms missing any argument. As $r!$ is invertible, applying this identity in each block recovers every ordinary difference of order $j$ from the $D_a v$.

\textup{(3)}\enspace \emph{Higher degrees.} Suppose $\deg v=e\Ge j$ and all $D_a v$ of order $j$ vanish as functions. Take $e$ ordinary differences extracting a nonzero coefficient as in part 1. Apply the first $e-j$ to $v$, obtaining a function of degree at most $j$. All the $D_a$ of order $j$ still kill this function since differences commute. By part 2 the remaining $j$ ordinary differences give zero, a contradiction. The case $j=0$ just tests $v$ itself.
\end{proof}

Testing at a single origin would not suffice in part 3. For $q=3$ and $v(x_1,x_2)=x_1^2 x_2$ we have $\partial_a^2v(0)=v(a)+v(-a)+v(0)=0$ for every $a$. Yet $\partial_{(1,0)}^2v(0,1)=-1$, and the degree is three.
\fi

\section{Changing the coordinates of the entries}\label{sec:phases-normalize}
\ifoutline\else

We still have to control the degrees used in this test. We do so first on the pointwise stabilizer of a fiber in the kernel. Its image on the entries has small dimension and is invariant under translations. This will allow us to cancel the high-degree terms of the corrections of the translations themselves.

\begin{lemma}\label{lem:matrix-corrections-normalize}
In Lemma~\ref{lem:matrix-corrections-torsors} there is a common change of coordinates $B$ on both tables such that on every fiber, for every $\gamma\in\Gamma$, the adjusted correction is constant if $q\ne s$ and has degree less than $b_q$ if $q=s$. The change is computable in a fixed polynomial in the explicit action sizes, $q,s$ and $H$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Different characteristics.} On one fiber let $Q_q$ be the Sylow $q$-subgroup of $N$. On the subgroup of $Q_q$ fixing the fiber pointwise the correction restricted to that fiber is an additive homomorphism to an $s$-group and vanishes. Thus the correction $c_a$ of a translation $a$ lifted in the fiber stabilizer in $Q_q$ is independent of the lift. Take
\begin{equation*}
    B(x)=q^{-d}\sum_{a\in U_\Delta} c_a(x).
\end{equation*}
By \eqref{eq:fiber-law}, $c_{a+t}(x)=c_t(x)+c_a(x+t)$. Summing over $a$ gives $B(x+t)-B(x)=-c_t(x)$, so adjusted corrections for these translations vanish there. Carry this out separately on every fiber. For a translation lift $\tau\in Q_q$ preserving $\Delta$ compare $\gamma\tau=(\gamma\tau\gamma^{-1})\gamma$. The conjugate is in $Q_q$ and stabilizes the image fiber. This forces the adjusted correction of $\gamma$ to be constant on the initial fiber.

\textup{(2)}\enspace \emph{The pointwise image in equal characteristic.} Suppose now $s=q$. The corrections of elements of $N$ fixing $\Delta$ pointwise, restricted to $\Delta$, form a prime-linear space of dimension at most $H$ by the homomorphism property. For $\eta$ fixing the fiber pointwise and $\tau$ a translation lift, the correction law gives
\begin{equation*}
             c_{\tau\eta\tau^{-1}}(\tau x)=c_\eta(x)
                         \qquad (x\in\Delta).
\end{equation*}
Thus this space is invariant under translations.

For a nonzero member choose a largest-degree term in the binomial basis in Lemma~\ref{lem:matrix-corrections-compression}, taking the lexicographically greatest index $\alpha$ among them. For $0\Le\beta\Le\alpha$ coordinatewise, apply $\prod_i\partial_{e_i}^{\beta_i}$. The leading term survives with index $\alpha-\beta$. Other indices either vanish or fall by the same vector, so these are distinct leading indices as $\beta$ varies. The resulting functions remain in the space and are independent by their distinct leading terms. Thus
\begin{equation*}
    H\Ge\prod_i(1+\alpha_i)\Ge q^{|\alpha|/(q-1)},
\end{equation*}
by concavity of $\log(1+t)$ on $[0,q-1]$. This bounds the degrees in the space by $d_0$.

\textup{(3)}\enspace \emph{Integrating the large terms.} Choose lifts in $N$ of the basis translations with corrections $z_i$. The $q$-th power of such a lift and the two orders of multiplying two lifts give
\begin{equation*}
    \deg \partial_{e_i}^{q-1}z_i\Le d_0,\qquad
    \deg(\partial_{e_i}z_j-\partial_{e_j}z_i)\Le d_0.
\end{equation*}
Indeed $1+T+\cdots+T^{q-1}=(T-1)^{q-1}$ in this characteristic, and the two products induce the same translation, so the difference of their corrections comes from a pointwise stabilizer. In detail, for lifts $g,h$ acting by the same translation, we have $c_g(x)-c_h(x)=c_{h^{-1}g}(x)$ on the fiber. The first bound excludes index $q-1$ in coordinate $i$ of any term of $z_i$ of degree at least $d_0+q$. In the binomial basis, write $[v]_\alpha$ for the coefficient of index $\alpha$. Set
\begin{equation*}
    [B]_\alpha=-[z_i]_{\alpha-e_i}
               \quad (|\alpha|\Ge d_0+q+1,\ \alpha_i>0),
\end{equation*}
using any eligible $i$ and taking all other coefficients zero. For two eligible indices $i\ne j$, $|\alpha-e_i-e_j|\Ge d_0+q-1>d_0$. The second bound applied at that index makes the choice independent of $i$. Thus $z_i+\partial_{e_i}B$ has degree at most $d_0+q-1$.

The same bound now holds for every lift in $N$ of a translation on that fiber, by composition and step 2. Indeed products of the chosen lifts realize all translations, and any other lift differs by an element fixing the fiber pointwise. Denote the adjusted corrections by $\widetilde c$. For a lift $\tau$ of translation by $e_i$, use $\gamma\tau=(\gamma\tau\gamma^{-1})\gamma$ to obtain
\begin{equation*}
    \partial_{e_i}\widetilde c_\gamma(x)
          =\widetilde c_{\gamma\tau\gamma^{-1}}(\gamma x)
                     -\widetilde c_\tau(x).
\end{equation*}
The conjugate acts by translation on the image fiber. Affine substitution preserves degree, so the right side has degree at most $d_0+q-1$. Applying the binomial basis rule in each coordinate shows $\deg\widetilde c_\gamma\Le d_0+q<b_q$. All polynomial coefficient calculations are on the $q^d$ function entries by interpolation and linear algebra. Translation lifts were provided by Lemma~\ref{lem:matrix-corrections-torsors}.
\end{proof}
\fi

\section{Comparing phases in the same group}\label{sec:matrix-phases}
\ifoutline\else

With the coordinates fixed, we use the Fourier comparison of \citet[Appendix~E.8.3]{CL26}. A translation on a fiber fixes the frequencies and multiplies the corresponding coefficients by phases. We can compare the coefficients up to these phases and then use the exponents as entries of new corrected tables. The phases for different frequencies have to be supplied by the same group element. We describe the convention for keeping all the conditions together.

\begin{definition}\label{def:matrix-phases-sequencing}
At any stage let $\Gamma r$ be the remaining choices in a common original group. Compare the source after translation by $r$ to the target under $\Gamma$. A successful exact comparison with coset $\Gamma' r'$ updates the choices to $\Gamma' r'r$, keeping $\Gamma'$ as the full stabilizer of the target data processed so far. Here $r'$ acts after $r$. In particular we apply $r'$ to all pending source data that were expressed in the coordinates after $r$, using their own corrections. On failure the cross-comparison is empty. All further comparisons use the actual image of $\Gamma'$ under the same $\rho$, and kernel $\Gamma'\cap N$.

A named bit table is a corrected table with zero correction, taking $0,1$ as values in any one of the allowed prime fields. Multiple bit tables use the same encoding on both sides. A call can work on one current orbit at a time, since the processed positions remain stable under later subgroups. Only unprocessed positions are split into new current orbits.
\end{definition}

For the Fourier comparison fix one orbit of positions moved nontrivially by the kernel. Work on its fibers simultaneously. When $s\ne q$ the correction on each fiber is constant. For $s=q$ we first take the differences of order $b_q$ to obtain an action with zero correction. We will recover the lost lower degrees in a separate step.

\begin{definition}\label{def:matrix-phases-transform}
Work with the transitive case of Lemma~\ref{lem:matrix-corrections-torsors} after Lemma~\ref{lem:matrix-corrections-normalize}. For a prime $h$ use the ring
\begin{equation*}
    R_h=\mathbb Q[X]/(1+X+\cdots+X^{h-1}),\qquad \xi_h=[X].
\end{equation*}
For $s=q$ use $R_q$ with just one generator, and put $j_0=b_q$. For $s\ne q$ use $R_s\otimes_{\mathbb Q} R_q$ with generators in their respective factors, and put $j_0=0$. Use $D_a$ of order $j_0$ from Definition~\ref{def:matrix-corrections-differences}. For a functional $u$ of $U_\Delta$ set
\begin{equation*}
    H_v(\Delta,a,u)
           =\sum_{x\in U_\Delta}\xi_s^{D_a v(x)}\,\xi_q^{u(x)},
\end{equation*}
in the chosen coordinates of each fiber. Exponents are read modulo the respective primes. Thus for $s\ne q$ the transform uses the entries themselves. For $s=q$ it uses a difference of order $b_q$ that kills every normalized correction. The rings represent the phases exactly by rational arithmetic.
\end{definition}

\begin{lemma}\label{lem:matrix-phases-phase}
The requirement that all values of $H_v$ match under the corrected action reduces exactly to a sequence of corrected table comparisons on positions $(\Delta,a,u)$ or invariant subsets of them. For different characteristics this solves the original table condition. In equal characteristic it imposes equality of all indicated differences as functions.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Change of variables.} Write a fiber map as $x\mapsto L_\gamma x+t_\gamma$ and put $u'=L_\gamma^{-\mathsf T}u$. The difference $D_a c_\gamma$ is constant, say $C_\gamma$ on $\Delta$, and vanishes for $s=q$ by Lemma~\ref{lem:matrix-corrections-normalize} and Lemma~\ref{lem:matrix-corrections-compression}. Translation before the map becomes translation by the $L_\gamma$-image of the direction after it. Substitution gives
\begin{equation*}
    H_{\gamma\cdot v}(\gamma\Delta,L_\gamma a,u')
                =\xi_s^{C_\gamma}\xi_q^{u'(t_\gamma)} H_v(\Delta,a,u).
\end{equation*}
Both exponents obey the additive correction law on these positions. For $C_\gamma$ use the original law if $s\ne q$, while for $s=q$ this exponent vanishes. For the translation term suppose $\beta$ acts first by $x\mapsto L_\beta x+t_\beta$, followed by $\gamma$ with linear part $L_\gamma$ and shift $t_\gamma$. With $u_1=L_\beta^{-\mathsf T}u$ and $u_2=L_\gamma^{-\mathsf T}u_1$, the composite contributes
\begin{equation*}
    u_2(L_\gamma t_\beta+t_\gamma)=u_1(t_\beta)+u_2(t_\gamma).
\end{equation*}

\textup{(2)}\enspace \emph{Free phases.} In $R_h$, $1-\xi_h^a$ is invertible for $a\ne0$ modulo $h$, since the two polynomials have no common complex root. This remains true in a tensor product. Thus a nonzero coefficient has free phase action in the single-ring case. In the two-prime case, if a product of phases fixes a nonzero coefficient, raising that product to the $q$-th power forces the $s$-exponent to vanish, and the $s$-th power does the same for the $q$-exponent. No field property of the tensor product is needed.

Encode each phase orbit by its least coefficient in lexicographic order of the integer coordinates of the power bases. Compare these names as bit tables, using Definition~\ref{def:matrix-phases-sequencing}. A completed successful comparison leaves the nonzero support matched and invariant under the remaining target group.

On that support each coefficient has unique phase exponents relative to the named representative. For example, with two primes and name $A$, there is exactly one pair $(i,j)$ with $H_v=\xi_s^i\xi_q^j A$. The action in part 1 sends the exponent pair to $(i+C_\gamma,j+u'(t_\gamma))$. Compare the entries as two corrected tables, translating the source again after the first. The single-prime case uses just one exponent table. Zero coefficients require no exponent comparison. This sequence tests exactly the Fourier requirement.

\textup{(3)}\enspace \emph{Inversion.} Multiplying the coefficients by $\xi_q^{-u(y)}$ and summing over all functionals $u$ gives
\begin{equation*}
    \sum_u H_v(\Delta,a,u)\xi_q^{-u(y)}
                      =q^d\,\xi_s^{D_a v(y)}.
\end{equation*}
For $x\ne y$ the functional values on $x-y$ take each residue equally often and the sum of the $q$-th roots is zero. The exponent on the right is uniquely determined by the free phase property, since the coefficient $q^d$ is nonzero. When $j_0=0$ these are the original adjusted values. Otherwise they are exactly the specified differences as functions.
\end{proof}

The remaining comparisons for $q=s$ can use fewer positions. At a fixed degree we take just enough differences to get a constant value on each fiber. The fiber directions suffice to index these constants, independently of the origins.

\begin{lemma}\label{lem:matrix-phases-lower}
After successful matching of the Fourier data for $s=q$, at most $b_q$ further corrected tables on positions $(\Delta,a)$ suffice to finish the comparison exactly. Each uses at most $R$ vector entries.
\end{lemma}

\begin{proof}
Keep the common coordinate change already chosen. Translate the source by the representative so far and write
\begin{equation*}
    h(x)=v_{\mathrm s}(x)-v_{\mathrm t}(x),\qquad
    c'_\gamma(x)=v_{\mathrm t}(x)+c_\gamma(x)-v_{\mathrm t}(\gamma x).
\end{equation*}
Here $v_{\mathrm s}$ and $v_{\mathrm t}$ denote the current source and the fixed target, respectively. Subtracting the target from both tables gives the new correction $c'_\gamma$ and the match equation $h+c'_\gamma=0$. The translated source and the target have matching transforms. The same holds for the target and every translate of the target by the remaining group. Their respective differences are $h(x)$ at $x$ and $c'_\gamma(x)$ at $\gamma x$. By Lemma~\ref{lem:matrix-phases-phase}, Lemma~\ref{lem:matrix-corrections-compression} and affine invariance, all these functions have degree at most $b_q-1$ on each fiber.

For $j=b_q-1,\ldots,0$ suppose all these degrees are at most $j$. Take $D_a$ of order $j$. The values of $D_a h$ and $D_a c'_\gamma$ are constants on the fiber, independent of origins by Lemma~\ref{lem:matrix-corrections-compression}. Use the former as source, zero as target, and the latter as correction. They obey the required law because the action sends directions by the linear part. For instance, if $\beta$ has linear part $L_\beta$ on $\Delta$, then
\begin{equation*}
     (D_a c'_{\gamma\beta})|_\Delta
       =(D_a c'_\beta)|_\Delta+
          (D_{L_\beta a}c'_\gamma)|_{\beta\Delta}.
\end{equation*}
If the comparison succeeds with representative $\tau$, update $v_{\mathrm s}$ by its current action. Then
\begin{equation*}
    h_{\mathrm{new}}(\tau x)=h(x)+c'_\tau(x),\qquad
    D_a(h+c'_\tau)=0,\qquad D_a c'_\eta=0,
\end{equation*}
for every indicated tuple and every $\eta$ of the returned stabilizer. Thus the degrees decrease to less than $j$ by Lemma~\ref{lem:matrix-corrections-compression} and affine invariance. At $j=0$ the tuple is empty and the differences are the fiber constants themselves. After this step only zero functions remain. Each test was necessary, and the final equation now holds for every surviving element. This covers even $b_q>d(q-1)$, when the initial high differences all vanish and the descent does the entire comparison.
\end{proof}

We give the count before subdividing any of the new tables. Their positions can have many orbits under the groups left from earlier comparisons.

\begin{lemma}\label{lem:matrix-phases-count}
Suppose the initial domain in a sequence of recursive calls has size at most $2^T$ and the current fiber size is $q^d\Le2^T$. Before splitting into current orbits, the number of tables issued by the reduction in Lemmas~\ref{lem:matrix-phases-phase} and~\ref{lem:matrix-phases-lower} is at most
\begin{equation*}
    C_0\bigl(sq(1+T)+1+b_q\bigr),
\end{equation*}
where $C_0$ is absolute. Each table receives at most $q^{d(R+1)}$ positions from this fiber. The parameter $b_q$ of Definition~\ref{def:matrix-corrections-differences} can be included as an upper bound also for $s\ne q$. Direct arithmetic is polynomial in these counts and in the explicit action sizes, $q,s,H$.
\end{lemma}

\begin{proof}
There are at most $q^{dR}$ tuples of directions at each order and at most $q^d$ functionals. A coefficient or any of its phase multiples is a sum of $q^d$ products of powers. After reducing exponents modulo the primes, only the top power needs expansion into minus the sum of all lower powers. Each summand therefore has coefficients of modulus at most one in a basis of size at most $sq$, also when using the single ring. Signed entries take $O(1+T)$ bits.

A common bound may be used for all fibers in the current transitive call. Testing the at most $sq$ possible phase multiples and comparing the names uses the asserted number of bit tables, followed by at most two exponent tables and $b_q$ further orders. Differences are computable by repeated translation and subtraction on the explicit fibers. The polynomial cost includes the factors $s,q$ themselves and is uniform in the primes.
\end{proof}
\fi

\section{Corrections at fixed positions}\label{sec:matrix-readings}
\ifoutline\else

At the end of the fiber reductions, $N$ fixes all current positions but may still change entries. Following \citet[Appendices~E.8.4 and~E.8.5]{CL26}, we divide the space of entries by the corrections supplied by $N$. If the quotient class of the target table is fixed by $E$ under the corrected action, the small index of $E$ in $Q$ will suffice for an exact answer.

Otherwise we must find a change in the quotient class that can be detected on a short orbit. A coordinate of the original table need not be well defined on the quotient. To produce a functional which is well defined we use a product of differences coming from commuting perfect groups. The following fact works over any field, even when the characteristic divides the orders of some of the groups.

\begin{lemma}\label{lem:matrix-readings-product}
For $l\Ge1$ let $B_1,\ldots,B_l$ be perfect groups with pairwise commuting actions on a vector space $W$ of dimension less than $2^l$ over any field. For $b_i\in B_i$ one has
\begin{equation*}
    (b_1-1)\cdots(b_l-1) W=0.
\end{equation*}
\end{lemma}

\begin{proof}
For a $B_i$-invariant subspace $U$ put
\begin{equation*}
              D_i U=\sum_{b\in B_i}(b-1)U .
\end{equation*}
This preserves invariance under $B_i$ and any other factors preserving $U$. On subspaces invariant under both factors the operations $D_i,D_j$ commute. Also $D_i^2 U=D_i U$. Indeed on $U/D_i^2 U$ the group $B_i$ acts trivially on the subspace $D_i U/D_i^2 U$ and on the corresponding quotient. The changes $b-1$ on this quotient have pairwise zero products, so their composition law is addition. The action is abelian, hence trivial by perfectness.

We prove by induction that $D_1\cdots D_l W\ne0$ implies $\dim W\Ge2^l$. This holds for one group since an action on a line is abelian. Extend scalars to an algebraic closure. Put $U=D_1\cdots D_l W$ and take a nonzero simple quotient $V$ of $U$ for the joint action. Each $D_i U=U$ by idempotence, so $D_i V=V$.

Some $b\in B_1$ acts by a nonscalar matrix on $V$, again by perfectness. Take an eigenvalue $\lambda$ of this matrix. The kernel and image of $b-\lambda$ are nonzero spaces invariant under $B_2,\ldots,B_l$. On either space $Y$ we must have
\begin{equation*}
                        D_2\cdots D_l Y\ne0 .
\end{equation*}
Otherwise the same product would vanish on every $B_1$-translate of $Y$ by commutation. These translates span $V$ by simplicity, contrary to $D_i V=V$ for all $i$. By induction the kernel and image both have dimension at least $2^{l-1}$. Their dimensions sum to $\dim V$ by rank-nullity. No direct sum is needed.
\end{proof}

We return to the corrected comparison. In this section a \emph{cocycle} on a group with a linear action is a function $z$ satisfying $z(ab)=z(a)+a z(b)$. We use the ordinary permutation action for this linear action even when the given comparison includes corrections.

\begin{definition}\label{def:matrix-readings-quotient}
Suppose $N$ fixes the current positions $\Omega$ pointwise in a corrected table. Let $B_0=\F_s^\Omega$ have its ordinary linear permutation action, factoring through $Q$. For any table $v$ put
\begin{equation*}
    z_v(\gamma)=\gamma\cdot v-v,\qquad
    z_v(\gamma\beta)=z_v(\gamma)+\gamma z_v(\beta),
\end{equation*}
where the dot uses the correction and the action on the right is linear. On $N$ this is an additive homomorphism independent of $v$, with image $W\Le B_0$ of dimension at most $H$. It is invariant under $Q$ by conjugation, since $z_v(\gamma n\gamma^{-1})=\gamma z_v(n)$ for $n\in N$. The target and source maps induce cocycles $z,z'$ on $Q$ in $B_0/W$, respectively. Evaluation uses any lift of the argument in $\Gamma$, since changing the lift changes the value only by an element of $W$.

Use the dual action $(t\mu)(y)=\mu(t^{-1}y)$ on linear functionals. An actual match projecting to $t$ necessarily satisfies
\begin{equation*}
    z(tat^{-1})=t z'(a) \qquad (a\in Q).
\end{equation*}
Indeed, if $\gamma$ is the match and $\beta$ lifts $a$, then
\begin{equation*}
    (\gamma\beta\gamma^{-1})\cdot v_{\mathrm t}-v_{\mathrm t}=\gamma\cdot(\beta\cdot v_{\mathrm s})-\gamma\cdot v_{\mathrm s}
    =\gamma(\beta\cdot v_{\mathrm s}-v_{\mathrm s}).
\end{equation*}
The last equality uses the linear action because the two corrections from $\gamma$ cancel. Pass to the quotient by $W$.
\end{definition}

\begin{lemma}\label{lem:matrix-readings-exact}
Suppose $z|_E=0$. The corrected comparison can be solved exactly, with the full target stabilizer mapping onto a group containing $E$. The deterministic bit cost is $2^{O(LM)}$ times a fixed polynomial in the group and corrected action descriptions.
\end{lemma}

\begin{proof}
The cocycle $z$ is constant on cosets of $E$ and has values fixed by $E$, since $z(ae)=z(a)$ and $z(ea)=e z(a)$ for $e\in E$, with $E$ normal. Put $\bar h=v_{\mathrm s}-v_{\mathrm t}$ modulo $W$. The required equation in the quotient is
\begin{equation*}
    z(t)+t\bar h=0.
\end{equation*}
Since $z(t)$ is fixed by $E$ and $t$ normalizes $E$, the equation implies $\bar h$ is fixed by $E$. Test this first. If the test passes, both terms depend only on $tE$. It suffices to traverse $Q/E$, whose size is at most $2^{O(LM)}$ by Lemma~\ref{lem:matrix-geometry-elementary}. Lift any successful representative to the current group. Its error is in $W$ and can be canceled by multiplying on the left by a member of $N$. This uses a basis from the images of kernel generators and linear equations, realizing the additive correction by products of their powers.

For the target against itself perform the same test with $\bar h=0$. Lift and correct one element for each successful quotient coset and every generator of $E$. Together with the kernel in $N$ of the additive map, found by its action on $\Omega\times\F_s$, these generate the full target stabilizer by their images and kernel. Thus the whole cross-coset is known when nonempty. To test $z|_E=0$ it suffices to take values on generators, by the cocycle rule. All group operations use Proposition~\ref{thm:basics-groups-operations}. The argument also applies to an empty product of factors.
\end{proof}
\fi

\section{Detecting a change on a short orbit}\label{sec:phases-small-orbit}
\ifoutline\else

If the target cocycle is nonzero on $E$, we will test its values by functionals of small orbit. We have to find such a functional in a subquotient of the space of tables. A position of $\Omega$ gives a coordinate functional on $B_0$. Applying enough differences first makes that functional vanish on $W$, by Lemma~\ref{lem:matrix-readings-product}. We need a second argument if this makes every coordinate vanish on the subquotient of interest as well.

\begin{lemma}\label{lem:matrix-readings-small-orbit}
Assume $H\Le M^3+1$ and take a nonzero $Q$-invariant subspace $Z\Le B_0/W$. There is a computable nonzero $\lambda\in Z^*$ with
\begin{equation*}
    \log|Q\lambda|\Le\log(2+|\Omega|)+O(LM(l+1)),
                  \qquad l=\lceil\log(H+1)\rceil.
\end{equation*}
The time for finding it and traversing the orbit is $2^{O(LM(l+1))}$ times a polynomial in the current explicit sizes.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Small groups on disjoint supports.} A block in a linear factor consists of three independent vectors and three dual vectors with identity matrix of cross pairings. Use the common kernel of the dual vectors for the complement. In a form factor take three hyperbolic pairs with their orthogonal complement.

In each case take the special linear group on the three indicated vectors, with the required inverse dual or inverse adjoint on partners, fixing the complement. It is perfect by the elementary commutator calculation and is in $E$. Every short root occurs in such a block by Lemma~\ref{lem:matrix-geometry-elementary} and completion of its defining vectors. For example, for a form root complete its two defining vectors as in Lemma~\ref{lem:matrix-geometry-natural}, taking one as a member of the second half. These choices include arbitrary adapted bases in even-characteristic symplectic spaces.

Call blocks disjoint if in different factors or each lies in the specified complement of the other, imposing the dual condition as well in the linear case. Their groups commute. Enumerate up to $l$ disjoint blocks with an element $b_i$ in each group, keeping the supporting frames in the enumeration. Each needs only a bounded number of vectors and field parameters, so the total count is $2^{O(LM(l+1))}$ including choices of factors.

\textup{(2)}\enspace \emph{A nonzero coordinate.} For each length-$l$ choice put $T=\prod_i(b_i-1)$. By Lemma~\ref{lem:matrix-readings-product}, $TW=0$ since $2^l>H$. Thus $T$ gives a map $B_0/W\to B_0$. If it is nonzero on $Z$, choose a position $x$ giving a nonzero functional $\lambda(z)=(T\widetilde z)(x)$ there, for any lift $\widetilde z\in B_0$ of $z$. For $g\in Q$ one has
\begin{equation*}
    (g\lambda)(z)=((gTg^{-1})\widetilde z)(gx).
\end{equation*}
The translates are determined by the images of $x$ and of the chosen blocks with their elements. This gives the asserted orbit bound. To make the test, lift a basis of $Z$ and apply each operator by successive differences of permuted vectors.

\textup{(3)}\enspace \emph{A fixed complement.} If every map $B_0/W\to B_0$ tested in part 2 vanishes on $Z$, each corresponding product on $Z$ itself is zero, by projecting back to the quotient. Every length-$l$ product also vanishes on $Z^*$ by replacing the elements with their inverses and transposing in reverse order. Choose a longest product of this kind acting nontrivially on $Z^*$ among lengths at most $l$, allowing the empty product. Its length is less than $l$. Take any nonzero $\lambda$ in its image. Every group on a block disjoint from the chosen ones fixes $\lambda$, since otherwise one more factor would give a nonzero product.

The complements have lost at most $6l=o(M/D)$ dimensions in each factor. Every short root there still lies in an available three-index block, so the product of the elementary groups on those complements fixes $\lambda$. The pointwise stabilizer in $Q$ of the chosen ordered frames acts faithfully in the product of the full groups on the complements. It contains their elementary product since the latter is generated by short roots of the original spaces and $E\Le Q$.

By Lemma~\ref{lem:matrix-geometry-elementary} its index over the elementary product there is at most $2^{O(LM)}$. Counting choices of frames proves the orbit bound also in this case. The enumeration, linear tests, and subsequent orbit traversal use polynomial work in the indicated bounds.
\end{proof}

We test on the short roots of the large factors. We do not have to know a functional that detects every change. We will use the full orbit of one functional and the fact that a perfect group has no nonzero homomorphism to the additive group of a field.

\begin{lemma}\label{lem:matrix-readings-reading}
Suppose $z|_E\ne0$, $H\Le M^3+1$ and $\log(2+|\Omega|)\Le M^{8/5}$. In deterministic time $2^{O(LMw)}$ times a polynomial in the explicit sizes one can reject or obtain two named vector tables of arity at most $t_0/10$, necessarily matched by the projection of every solution, with the target not invariant under $E$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Read the cocycle.} Compute
\begin{equation*}
    Z=\Span_{\F_s} Q\,z(E),
\end{equation*}
by linear closure of values on elementary generators under $Q$, sufficient by the cocycle identity. The corresponding source space must agree by Definition~\ref{def:matrix-readings-quotient} and normality of $E$. Reject if it does not. Use $\lambda$ of Lemma~\ref{lem:matrix-readings-small-orbit}. For each short root $u$ of one factor and $\mu\in Q\lambda$ record target and source colors
\begin{equation*}
    \mu(z(u)),\qquad\mu(z'(u)).
\end{equation*}
A projected match $t$ moves a position $(u,\mu)$ to $(tut^{-1},t\mu)$. The set of positions is closed under this action. By Definition~\ref{def:matrix-readings-quotient} the color there is $(t\mu)(t z'(u))=\mu(z'(u))$, proving the necessary match.

\textup{(2)}\enspace \emph{Noninvariance.} If $E$ preserved the target, compare the position with its image under $t\in E$. By
\begin{equation*}
    z(tut^{-1})=t z(u)+(1-tut^{-1}) z(t),
\end{equation*}
we get $\mu((1-u)t^{-1} z(t))=0$. Since $t^{-1}z(t)=-z(t^{-1})$, this gives $\mu((u-1)z(t))=0$ for every $t\in E$ and every root $u$. Expanding a product minus one using $uv-1=(u-1)+u(v-1)$ and translating the functional within its listed orbit gives the same identity for every $u\in E$. Thus $\mu(u z(t))=\mu(z(t))$ for $u,t\in E$. The cocycle law now makes $\mu\circ z|_E$ additive, hence zero by perfectness. As this holds on the whole orbit of $\lambda$, the latter annihilates $Z$, contrary to construction.

\textup{(3)}\enspace \emph{Short arguments.} Choose a $Q$-orbit of these positions witnessing noninvariance. Its log size is at most $M^{8/5}+O(LM(l+1))=O(M^{8/5})$ by Lemma~\ref{lem:matrix-readings-small-orbit} and the vector descriptions of roots. This is $o(f_i r_i^2)$ uniformly in the factors. In Lemma~\ref{lem:matrix-cosets-vector-reading} the deletion costs are therefore
\begin{equation*}
    h_i=O(1+D M^{3/5}),\qquad
    \sum_i h_i=O(D+D^2 M^{3/5})=o(t_0).
\end{equation*}
There are at most $D$ refinements. Thus the resulting arity is at most $t_0/10$ for sufficiently large $M$. The frame enumeration cost has logarithm $O(LM(1+D M^{3/5}))=O(LMw)$, apart from polynomial factors in explicit sizes. This proves the desired bounds and preserves noninvariance by Lemma~\ref{lem:matrix-cosets-vector-reading}.
\end{proof}
\fi

\section{The comparison through a nilpotent kernel}\label{sec:matrix-reductions}
\ifoutline\else

We now put the two cases together. A kernel moving some position gives a sequence of comparisons on new positions. At fixed positions we either solve a comparison or return a necessary condition on short tuples. In counting all comparisons we use the orbit weights of \citet[Appendix~E.8.6]{CL26}. The exponent of the weight will depend on the largest prime through its bit length.

There are two different counts. A factor polynomial in $q$ in the number of tables adds only $O(\log q)$ to the logarithm of the work per step. In the number of arguments of a single table the same factor could be too expensive. This is where we need Lemma~\ref{lem:matrix-corrections-compression}.

\begin{definition}\label{def:matrix-reductions-recursive}
Use a group $\Gamma$ on the joint faithful image as in Definition~\ref{def:matrix-parameters-inputs}, with $\rho:\Gamma\twoheadrightarrow Q$ as in Proposition~\ref{thm:matrix-detection-detect}, $E\Le Q\Le P$. For the two ordinary tables of one invocation, write $\Omega_0$ for their common domain with $\log(2+|\Omega_0|)\Le M^{3/2}$ as in Definition~\ref{def:matrix-parameters-inputs}. Put
\begin{equation*}
    H=\max(1,\lceil\log|\ker\rho|\rceil),\quad
    T=1+\lceil\log(2+|\Omega_0|)\rceil,\quad
    R=\lceil\log(H+1)\rceil+3.
\end{equation*}
Use these same parameters in all the corrected-table calls derived from the invocation. By a \emph{kernel comparison} we mean the following problem. The required output is either an exact cross-comparison or a necessary pair of named vector tables $V_{\mathrm s},V_{\mathrm t}$ and one actual translation $a\in\Gamma$ such that
\begin{equation}\label{eq:kernel-filter}
    g\text{ solves the original comparison}
              \quad\Longrightarrow\quad
                 \rho(ga^{-1}) V_{\mathrm s}=V_{\mathrm t}.
\end{equation}
In the second case $V_{\mathrm t}$ must fail invariance under $E$, and the arity is at most $t_0/10$. The displayed implication is in just one direction. We will have to compare the original data in each surviving branch. A nonempty exact result must include its full target stabilizer, with image containing $E$.
\end{definition}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:matrix-reductions-weight}
Start with one bit table. Process current orbits, replacing those moved by the kernel as in Lemmas~\ref{lem:matrix-phases-phase} and~\ref{lem:matrix-phases-lower}. Split new positions into current orbits at their turn. Allow subgroup restrictions throughout. Fiber replacements have depth at most $T$. Nonempty orbit calls and positions, counted with multiplicity, total at most
\begin{equation*}
    2^{O(T(L+\log(2+M)))}.
\end{equation*}
In particular for sufficiently large $M$ the log size $\log(2+|\Omega|)$ of each current position set is at most $M^{8/5}$.
\end{lemma}

\begin{proof}
At each replacement an attached position has current kernel orbit shorter by a factor at least $q^d\Ge2$ by \eqref{eq:fiber-orbit}. Later restrictions only decrease that size. Even if the domain grows, the product of fiber sizes along any replacement path is at most $|\Omega_0|$. This proves the depth bound and $q^d\Le 2^T$ at each fiber.

For an integer $\sigma$ to be chosen, give a position $x$ weight $|Nx|^\sigma$ using the current kernel. In Lemma~\ref{lem:matrix-phases-count} the number of tables per fiber is bounded by
\begin{equation*}
    C_0(sq(1+T)+1+b_q)\Le 2^{C_1(L+\log(2+M))},
\end{equation*}
for an absolute $C_1$, since $q,s\Le2^L$, $b_q=O(q(1+\log(H+1)))$, $H\Le M^3+1$ and $T\Le M^{3/2}+2$. Choose
\begin{equation*}
    \sigma=R+1+\lceil C_1(L+\log(2+M))\rceil.
\end{equation*}
Each child table receives at most $q^{d(R+1)}$ positions. Their total weight summed over all issued tables from one fiber is bounded by
\begin{equation*}
    2^{C_1(L+\log(2+M))}q^{d(R+1)}
                 \Bigl(\frac{|Nx|}{q^d}\Bigr)^\sigma
           \Le q^d |Nx|^\sigma.
\end{equation*}
Indeed $\sigma-(R+1)$ absorbs the table count because $q^d\Ge2$. The right side is the old fiber weight, since all $q^d$ points are in one kernel orbit.

When a table is processed in successive orbits, the remaining positions are unprocessed and invariant under the restricted group. Thus splitting never charges a position twice at this depth. At each depth the weight is bounded by the initial weight $2^{T(1+\sigma)}$, which counts all positions and bounds the number of nonempty calls there. Multiplying by $T+1$ gives the claimed bound. Finally $L\Le M^{1/8192}$ implies the exponent is $o(M^{8/5})$.
\end{proof}

We describe the order of the comparisons carefully. When a new table has been solved, the translation of the source and the restriction to a stabilizer apply also to the tables still waiting to be solved, even ones over a different prime.

\begin{proposition}\label{thm:matrix-reductions-kernel}
A kernel comparison can be performed in deterministic bit time $2^{O(L M w)}(I+2)^{O(1)}$.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Sequential procedure.} Number original colors by the same names on both sides. Use successive bit tables with zero correction over any one prime in $\cP$. Begin with the identity translation and $\Gamma$. Follow Definition~\ref{def:matrix-phases-sequencing} throughout. Work on one current orbit of the table to be imposed. The kernel of the current subgroup on the fixed quotient map is a subgroup of the original nilpotent kernel. The prime and order bounds persist. We check inductively that every successful exact operation retains an image containing $E$.

\textup{(2)}\enspace \emph{Fixed positions.} When the current kernel fixes the positions, compute the data of Definition~\ref{def:matrix-readings-quotient}. If the target cocycle vanishes on $E$ use Lemma~\ref{lem:matrix-readings-exact}, giving the required image property on success. Otherwise use Lemma~\ref{lem:matrix-readings-reading}, applicable by Lemma~\ref{lem:matrix-reductions-weight}. Either failure ends the cross-comparison. Return any necessary table immediately with the product $a$ of all source translations performed since entrance.

Indeed any original solution still belongs to the surviving coset $\Gamma' a$ at this point. Its left factor $ga^{-1}$ must match the current data since every comparison imposed along the way was necessary for a match of its parent. The subgroup projection used in the reading is the restriction of the original $\rho$. Thus the returned table has exactly the implication of Definition~\ref{def:matrix-reductions-recursive}, even though its construction used a possibly smaller subgroup.

\textup{(3)}\enspace \emph{Moving positions.} Otherwise form the fibers and normalize the coordinates by Lemma~\ref{lem:matrix-corrections-torsors} and Lemma~\ref{lem:matrix-corrections-normalize}. Invoke the procedure recursively on the tables of Lemma~\ref{lem:matrix-phases-phase}, followed in equal characteristic by Lemma~\ref{lem:matrix-phases-lower}. Each resulting recursive call has a strictly smaller kernel orbit by Lemma~\ref{lem:matrix-reductions-weight}. Each exact success translates the affected source tables and restricts to the full new target stabilizer.

If a deeper call returns a necessary table, step 2 already accounts for all earlier translations, including those inside this orbit. Coordinate changes add the same function on both sides and need no group translation. When the entire sequence succeeds, the two phase lemmas prove exact agreement on the orbit, so only remaining orbits of the parent table need to be processed. This proves the image assertion and exactness by induction on the kernel orbit size within an orbit, and then by sequential comparison over all orbits and bits.

\textup{(4)}\enspace \emph{Bit cost.} Keep the faithful entry action and the actions on current tables along the active path, using $(x,z)$ for corrected entries. Their total sizes are bounded by a polynomial in the explicit input, the count of Lemma~\ref{lem:matrix-reductions-weight}, $2^L$, and the sizes of the original vector domains. Orbit and stabilizer computations use Proposition~\ref{thm:basics-groups-operations} on these paired actions. After each operation prune generators on the faithful action by membership, giving at most $M^3$ generators that strictly enlarge a subgroup.

For each operation use the current subgroup generators on the paired actions. Evaluate the straight-line programs obtained in this computation on every action currently needed, then retain only the resulting explicit actions. Temporary orbits and phase supports need only be invariant under the subgroup at this operation. No prior temporary data become new input of successively higher polynomial degree.

Each node thus costs a fixed polynomial in these bounds apart from the stated work in Lemma~\ref{lem:matrix-readings-reading}, itself within $2^{O(LMw)}(I+2)^{O(1)}$. The number of calls per bit has logarithm $o(M^{8/5})$, less than $Mw$ for large $M$. Different original bits add at most a polynomial factor in $I+2$. This proves the deterministic time bound.
\end{proof}
\fi

\section{The matrix comparison theorem}\label{sec:matrix-matrix}
\ifoutline\else

There are now three ways of passing to a smaller group. A small layer lets us try all actions on that layer. A geometric object gives a list of proposed preimages for a single target choice. A forced quadratic correspondence gives at most one continuation. In the first two cases we bound the branching by a decrease in one of the sums $\Psi$ and $\Phi$ from Definition~\ref{def:matrix-dimension-charges}. We use the same sums throughout the search, including through changes of the large quotient. This is the accounting of \citet[Appendix~E.1.3]{CL26}, here with all the losses for the primes included.

\begin{theorem}\label{thm:matrix-matrix-strings}
Under Definitions~\ref{def:matrix-parameters-scale} and~\ref{def:matrix-parameters-inputs}, two ordinary strings on $\Omega$ have a complete deterministic comparison in bit time
\begin{equation*}
    2^{O(M^{\,2-1/256})}(I+2)^{O(1)},
\end{equation*}
with absolute constants. The answer is on the supplied group, including all kernels. A coset of allowed maps can be used by a single initial identification.
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Search states.} Pass to the joint faithful image on $\Omega$ and the original vector actions, retaining the quotient map and full kernel by Proposition~\ref{thm:basics-groups-operations}. The bounds and kernel properties persist by Lemma~\ref{lem:matrix-parameters-kernels}. It suffices to compute the exact cross-coset or report emptiness, repeating on each side for the full answer.

A node represents $G c$ in this image and asks which $g\in G$ send the original source translated by $c$ to the original target. When we take a child $G'd\subseteq G$, the new node is $G'dc$ with group $G'$. Solve the original string condition in each child. If a child returns a local coset $H y\subseteq G'$, use $H y d$ in $G$ at the parent, since $y(dc)=(yd)c$. Merge the successful cosets by Proposition~\ref{thm:basics-model-answer}. Only coverage of all solutions is needed, and children may overlap.

\textup{(2)}\enspace \emph{Branching.} Apply Proposition~\ref{thm:matrix-detection-detect}. For a restriction take all right cosets of $G'$ in $G$ as children. Otherwise use the large quotient $\rho:G\twoheadrightarrow Q$ and apply Proposition~\ref{thm:matrix-reductions-kernel}. An exact answer finishes the node. In the other case use the returned translation $a$ and the necessary vector tables in Proposition~\ref{thm:matrix-cells-target}. A certified mismatch finishes with emptiness. For the remaining outputs fix the single target object $O$ before considering any preimage and put
\begin{equation*}
    G'=\rho^{-1}(\Stab_Q O).
\end{equation*}
For a forced quadratic correspondence take its one proposed source refinement. For an object with parameter $h$ use every proposed source object. For each such $O_{\mathrm s}$ use Proposition~\ref{thm:matrix-objects-transporter} to compute
\begin{equation*}
    \{x\in Q:x O_{\mathrm s}=O\}.
\end{equation*}
This is within the stated node cost since $E\Le Q$. If nonempty choose one representative $x$ and lift it to $\tilde x\in G$. Take $G'\tilde x a$ as a child, including the full kernel.

To see coverage, let $g\in G$ satisfy the string condition at this node. By \eqref{eq:kernel-filter}, $y=\rho(ga^{-1})$ matches the vector tables. Thus $O_{\mathrm s}=y^{-1}O$ occurs on the list by Definition~\ref{def:matrix-spans-target}. The representative for it satisfies $yx^{-1}\in\Stab_Q O$. Consequently $ga^{-1}\tilde x^{-1}\in G'$, as required. No tuple used to find $O_{\mathrm s}$ is imposed in the child. Retesting the string condition removes any extra maps.

\textup{(3)}\enspace \emph{Strict descent.} In the quadratic case $E$ contains the full symplectic factor by Lemma~\ref{lem:matrix-geometry-elementary}. A refinement in these large dimensions has nonzero singular and nonsingular vectors by Lemma~\ref{lem:matrix-geometry-split}. Since the symplectic group is transitive on nonzero vectors, its refinement stabilizer is proper.

The quadratic case has at most one continuation and needs no charge for branching. For an object with parameter $h$, the span of $G'$ lies in $B[O]$ by the target conditions, so Lemma~\ref{lem:matrix-objects-drop} gives a decrease of at least $Mh/(2D)$ in $\Phi$. In the restrictions from Proposition~\ref{thm:matrix-detection-detect} properness was proved there. Thus all nonterminal steps have proper subgroups. Depth is at most $M^3$.

\textup{(4)}\enspace \emph{Total cost.} Write $b$ for the number of children actually pursued at a node with at least one child. In any charged restriction the bounds in Proposition~\ref{thm:matrix-detection-detect} and Definition~\ref{def:matrix-spans-target} give one of
\begin{equation*}
    \log b\Le (LM/D)(\Psi(G)-\Psi(G')),\qquad \log b\Le 12LDM h/C\Le(24LD^2/C)(\Phi(G)-\Phi(G')).
\end{equation*}
All children of the node use the same subgroup $G'$ because the target object, if any, was fixed before the preimage search. Both charges are nonincreasing even under the intervening restrictions by Corollary~\ref{cor:matrix-dimension-decreasing}. They start at most $M$ and $2M^2$, respectively. Along any path the sum of the log branching counts is at most
\begin{equation*}
    LM^2/D+48LM^2D^2/C=O(M^{2-1/256}),
\end{equation*}
by Lemma~\ref{lem:matrix-parameters-slack}. Give the root unit weight and split each internal node's weight equally among its children. Every leaf receives weight $\prod b^{-1}$ along its path, at least two to the negative of this bound. The leaf weights sum to one. Multiplying the resulting leaf count bound by the depth plus one bounds the number of nodes.

The cost per node plus per issued child is $2^{O(LMw)}(I+2)^{O(1)}$ by the invoked subroutines. In the proposed-object case even discarded options are bounded by the actual explicit list construction time. Compression on the original faithful actions bounds the input of every node by a fixed polynomial in the initial sizes and $2^{O(LM)}$. The same holds after lifting and merging.

By Lemma~\ref{lem:matrix-parameters-slack} this yields the claimed bound. For the bounded range of $M$ before the numerical estimates apply, enumerate the joint faithful image, of log order at most $M^3$, at an absolute constant cost times a polynomial in the supplied sizes. Finally take the full preimage of each homogeneous group and representative on the original input.
\end{proof}

The theorem uses the matrices only as representations of an acting group. A nonempty cross-comparison gives a coset in the original group even when the common kernel of the matrix actions moves string positions. This feature will be important when the positions stand for parts of a permutation action that must be extended together.
\fi
\space%
\fi

\ifnum\LastChapter>20
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{Lifting permutation actions}\label{part:extension}
\chapter{Comparisons on occupied labels}\label{ch:core}
\ifoutline\else
A group may have a short faithful permutation representation and very large orbits in other actions of interest. For instance, let it act on lists of tuples from the faithful domain. If the stabilizer of one list is trivial, its orbit has the size of the whole group. We shall often have to compare a small number of such lists, given only the automorphism groups and the possibly empty cosets of maps between the lists. It would cost too much to enumerate all lists that can be obtained under the group.

We first solve an ordinary string comparison on an explicitly given set. The acting group is compact in the sense of Definition~\ref{def:basics-model-compact}. We use the residual of Chapter~\ref{ch:residual} and the anchored action of \citet[Appendix~F.1--F.2]{HJSub26}. Applying Theorem~\ref{thm:matrix-matrix-strings} directly to this action will handle all the defining characteristics together.

We then pass to lists specified only at their occupied labels. Lastly we allow a second group of bounded mixed width to act together with the compact group, as in \citet[Appendix~F.6]{HJSub26}. The groups can restrict each other's moves. The cost of the resulting comparison is given in Proposition~\ref{thm:core-mixed-occupied}.

Two constructions below use auxiliary permutation groups. We record a useful observation about choosing their generators.

\begin{lemma}\label{lem:core-cover-choice}
Let $H$ act on a set containing both objects being compared. Suppose $A$ is an auxiliary group with a surjection $\pi:A\to H$, acting on the objects through $\pi$. Choose one lift of each member of a generating list of $H$, and let $A_*$ be the group generated by the choices. A complete comparison on $A_*$ projects to a complete comparison on $H$.
\end{lemma}

\begin{proof}
The projection $\pi|_{A_*}$ is surjective. For two objects $x,y$ the maps in $A_*$ taking $x$ to $y$ are exactly
\begin{equation*}
          A_*\cap\pi^{-1}\{h\in H:h x=y\}.
\end{equation*}
Projecting thus gives every map required in $H$. The argument applies also to the two automorphism groups.
\end{proof}

The choices need not extend to a homomorphism from $H$ to $A$. Relations among generators may produce additional elements of $A_*$ over the identity. We keep the entire kernel of each comparison made within $A_*$. The saving is that one need not generate the whole auxiliary group $A$ in order to start.
\fi

\section{The action at one defining prime}\label{sec:core-residual}
\ifoutline\else

Fix a block which is an orbit of the residual and choose a point $z$ of the block. We will try its image and then work with the group fixing $z$. An element centralizing the residual and fixing $z$ fixes the entire block. We can therefore use conjugation on the residual to account for the action of this point stabilizer.

We describe this conjugation separately for each prime. Besides the natural representation of the large factors we need only a few moved spaces in a Frattini quotient, following \citet[Appendix~F.1]{HJSub26}.

\begin{definition}\label{def:core-residual-residual}
Fix a group $G\in\mathfrak C(k;A,C)$ as in Definition~\ref{def:basics-model-compact}, a positive cutoff $\theta\Le1$, and put $a=2+A+C+\theta^{-1}$. Use the residual subgroup $R_{\mathrm{all}}$ at nonalternating log-order cutoff $\theta k^2$ with its prime subgroups as in Proposition~\ref{thm:basics-residual-residual}, including the computational convention of Definition~\ref{def:basics-residual-cut}. Take $k\Ge a^{d_0}$ for a sufficiently large absolute exponent $d_0$, increasing it as needed for the cited results. We use the following data.
\begin{itemize}[leftmargin=1.8em]
\item $R_{\mathrm{all}}=\prod_p R_p$ with characteristic commuting perfect subgroups. There need not be a direct product decomposition.
\item Write $P_p=O_p(R_p)$ and $T_p=R_p/P_p$. For a single prime abbreviate $R_p,P_p,T_p$ to $R,P,T$. Then $T$ is a perfect central cover of a product $S=\prod_i S_i$ of the high simple groups of this prime, covered in turn by the product $\cM$ of their natural perfect matrix groups. Use the homomorphism $\varpi:\cM\to T$ over $S$. Restore the subscript $p$ on $S,\cM$ and $\varpi$ when using several primes. The family of disjoint cycles in factor $i$ has length $a_i\Ge k/a^{O(1)}$. We use their simultaneous lifts of prime order as in Proposition~\ref{thm:basics-residual-residual}.
\item The number of factors and the log field sizes are at most $a^{O(1)}$. The sum of natural dimensions over the prime fields is at most $a^{O(1)}k$, by Lemma~\ref{lem:basics-classical-minimum} and the factor count.
\end{itemize}
Take $G_0\Le G$ containing $R_{\mathrm{all}}$, and let $B_p$ be the kernel of its conjugation on $T$. In the single-prime calculation write $B=B_p$ and let $C_B$ be the actual image of $B$ on $R$ by conjugation. All powers in these bounds are absolute.
\end{definition}

\begin{lemma}\label{lem:core-residual-inherited}
Set $V=P/\Phi(P)$, with $\Phi$ here denoting the group Frattini subgroup. Then $[V,T]=V$. From each family choose any one cycle and write $s_i$ for its image in $T$. Then
\begin{equation*}
    Y_i=(s_i-1)V,\qquad
    Y=\bigoplus_i Y_i,\qquad
    \sum_i\log|Y_i|\Le a^{O(1)}k.
\end{equation*}
The sum defining $Y$ is the external direct sum. The original subspaces $Y_i$ may overlap in $V$. Their translates under $T$ span $V$. The space $Y$ carries an action of $C_B$, whose kernel $U$ is a $p$-group.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Frattini quotient.} Recall from the proof of Lemma~\ref{lem:basics-residual-primes} that $\Phi(P)=P'P^p$ and every lift of a basis of $V$ generates $P$. Conjugation by $R$ on $V$ factors through $T$, since $P$ acts trivially there.

If $[V,T]\ne V$, choose a hyperplane containing $[V,T]$. Its preimage in $P$ is normal in $R$ and gives a quotient of $R$ which is a perfect central extension of $T$ by a group of order $p$. This is also a central cover of $S$. Indeed, for any preimage of an element of $Z(T)$, its commutators upstairs belong to that central kernel and define a homomorphism from a perfect group. Hence they are trivial.

By Lemma~\ref{lem:basics-cycles-covers}, the universal cover of $S$ surjects onto this extension over $S$. Its center, of order prime to $p$, must therefore surject onto the kernel of the extension over $S$. This contradicts the subgroup of order $p$ in that kernel.

\textup{(2)}\enspace \emph{Moved spaces.} The section $V$ of $P$ is invariant under all of $R$, in particular under the normalizer of the lifted cycles. By Proposition~\ref{thm:basics-residual-residual} every choice of $s_i$ satisfies
\begin{equation*}
        \log |Y_i|=\codim_V\ker(s_i-1)\,\log p
           \Le\frac{2}{a_i}\log |V|
           \Le\frac{2 C k^2}{a_i}\Le a^{O(1)}k.
\end{equation*}
Summing over at most $a^{O(1)}$ factors gives the claimed bound. The normal closure in $T$ of the $s_i$ maps onto $S$, since each cycle has nontrivial image on the corresponding simple factor and trivial image on all others. Thus the quotient of $T$ by this closure is both central and perfect, hence trivial. Let $W$ be the span in $V$ of all $T$-translates of the $Y_i$. Each $s_i$ acts trivially on $V/W$, and the $s_i$ normally generate $T$. Hence $[V,T]\Le W$, which gives $W=V$ by part 1.

\textup{(3)}\enspace \emph{Automorphism kernel.} The action of $C_B$ on $V$ commutes with that of $T$ since $B$ fixes $T$ and $P$ acts trivially on $V$. Each $Y_i$ is invariant, and the kernel on their direct sum fixes $V$.

Its image on $P$ acts freely on the lifts of an ordered basis of $V$ since every such lift generates. The number of lifts is a power of $p$, so this image is a $p$-group.

The remaining automorphisms $d$ fix $P$ and $R/P$ pointwise. For each generator $r$ of $R$ the displacement $r^{-1}d(r)$ is in $P$, and centralizes $P$ by applying $d$ to conjugation by $r$ on $P$.

The displacements multiply coordinatewise because $P$ is fixed. They embed the remaining kernel in a product of copies of $Z(P)$, completing the proof.
\end{proof}

We will combine an inner automorphism with one in $C_B$. We use the latter's action on $Y$ even though $Y$ need not be stable under the whole of $T$. The inner automorphism has its own matrix coordinate.

\begin{proposition}\label{prop:core-residual-prime}
With the above notation consider the group
\begin{equation*}
    \Gamma_p=\{(r,c,m)\in(R\rtimes C_B)\times\cM:rP=\varpi(m)\}.
\end{equation*}
Its action by automorphisms of $R$ is $\Inn(r)c$, where $\Inn(r)$ is conjugation by $r$. Its matrix action is $(m,c|_Y)$ on a prime-field space of dimension at most $a^{O(1)}k$, and this action has $p$-group kernel. Its log order is at most $a^{O(1)}k^2$.
\end{proposition}

\begin{proof}
The condition on $\Gamma_p$ is preserved by products and inverses since $C_B$ fixes $T$. In the product law
\begin{equation*}
    (r,c,m)(r',c',m')=(r\,c(r'),\,cc',\,mm'),
\end{equation*}
we have $\Inn(c(r'))=c\Inn(r')c^{-1}$. Thus both displayed actions are homomorphisms. Use the natural matrix action on the direct sum of the factor spaces by restriction of scalars, so that it is faithful on $\cM$.

The matrix kernel is exactly $P\rtimes U$ with $U$ as in Lemma~\ref{lem:core-residual-inherited}. This proves the prime and dimension assertions. For the order use $|R|,|C_B|\Le|G|$ and bound the order of each natural factor by its full general linear group. The total of the squared prime dimensions, multiplied by the maximal log characteristic, is at most $a^{O(1)}k^2$.
\end{proof}
\fi

\section{A cover of the point stabilizer}\label{sec:core-inner}
\ifoutline\else

We return to the different primes together. Before choosing a lift we have to restrict to inner actions on the $T_p$. We can afford to try all cosets of this restriction. We count the index in $G_0$, so we can use the same estimate for any subgroup left when comparing strings.

\begin{lemma}\label{lem:core-residual-inner}
The subgroup of $G_0$ inducing inner automorphisms on every $T_p$ is
\begin{equation*}
    G_{\mathrm{in}}=\bigcap_p R_p B_p.
\end{equation*}
It is normal and has index of log size at most $a^{O(1)}\log(2+k)$. It and the factorizations $j=r_pb_p$ for $j\in G_{\mathrm{in}}$ can be computed in $2^{a^{O(1)}k}$ times a polynomial in the explicit input.
\end{lemma}

\begin{proof}
An inner automorphism of $T$ has a lift in $R$, so the preimage is $RB$. Conversely that product acts by inner automorphisms. An automorphism of $T$ fixing $S=T/Z(T)$ is trivial, since the displacements into the center give a homomorphism from a perfect group. Hence the outer image injects into the outer group of $S$, since inner actions on $S$ lift from $T$.

Its order is at most the factorial of the number of factors times the product of their outer group orders. Apply Lemma~\ref{lem:basics-classical-outer} and $\log\mu(S_i)=O(Ak)$ for simple sections of the given degree by Proposition~\ref{thm:basics-groups-operations}. Summing over all primes gives the log index bound.

Compute $B_p$ by Lemma~\ref{lem:basics-groups-kernels}. These and the $R_p$ are normal in $G_0$, so all intersections are with normalized subgroups. For a factorization lift the image of $j$ in $G_0/B_p$ through $R_p$ by Proposition~\ref{thm:basics-groups-operations}. The residual charts and group operations fit the stated time.
\end{proof}

The following construction keeps the original positions in the residual orbit. It uses the same group element in the matrix coordinates at all primes, even when two of the $R_p$ have common central elements.

\begin{proposition}\label{thm:core-residual-anchor}
Suppose $G_0$ preserves an orbit $\Delta=R_{\mathrm{all}} z$ in a supplied action, with $\log(2+|\Delta|)\Le B_0 k+2$. For any $J\Le G_{\mathrm{in}}$ fixing $z$, one can construct a permutation group $\widehat J$ mapping onto $J$ with the given position action on $\Delta$ and with matrix maps in each defining prime.

Modulo a subgroup invisible on $\Delta$ and on the matrices, this group embeds into $\prod_p\Gamma_p$ of Proposition~\ref{prop:core-residual-prime}. The construction uses $2^{a^{O(1)}k}$ times a polynomial in the explicit input. In particular the paired matrix input hypotheses hold with
\begin{equation*}
    M=\lceil (a+B_0)^{d_1} k\rceil,
\end{equation*}
for a sufficiently large absolute $d_1$, provided the residual is nontrivial and $B_0\Ge1$.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{The cover.} Take the auxiliary subgroup $A_0$ of $J\times\prod_p(B_p\times\cM_p)$ defined by
\begin{equation*}
    r_p=jb_p^{-1}\in R_p,\qquad r_p P_p=\varpi_p(m_p).
\end{equation*}
For two such tuples, suppressing primes, the product has $r''=r\, b r'b^{-1}$. The second constraint multiplies since $b$ acts trivially on $T$. Thus $A_0$ is a subgroup of the indicated finite direct product. It surjects onto $J$ by Lemma~\ref{lem:core-residual-inner} and surjectivity of the natural covers. Its homomorphism to the $p$-th coordinate group is
\begin{equation*}
    (j,(b_v,m_v)_v)\longmapsto
         (jb_p^{-1},\Inn(b_p)|_{R_p},m_p),
\end{equation*}
by the same calculation. Conjugation on $R_p$ in this coordinate is precisely that of $j$.

Take one lift in $A_0$ of each generator of $J$, with a simultaneous choice of $(b_p,m_p)$ for every prime. Define $\widehat J$ to be the group they generate on the disjoint union of the supplied faithful domains of the coordinates of $A_0$. It still surjects onto $J$. The position action of $\widehat J$ is through $J$, so Lemma~\ref{lem:core-cover-choice} applies. The other actions, on the matrices, are the restrictions of the maps through the $\Gamma_p$ and may depend on the lifts.

\textup{(2)}\enspace \emph{Invisibility.} In the kernel of $\widehat J\to\prod_p\Gamma_p$, the element $j$ centralizes every $R_p$, hence $R_{\mathrm{all}}$. For $r\in R_{\mathrm{all}}$ we then have $j(rz)=r(jz)=rz$. The matrices are trivial by the coordinate maps. The quotient by this simultaneous kernel is the actual subgroup of the product of the prime coordinate groups attained by the cover. This proves exactly the embedding promise. In particular overlapping centers of the $R_p$ cause no issue. We retain the original position action, without enlarging it to an independently moving product.

\textup{(3)}\enspace \emph{Generators and lifts.} For each generator of $J$ compute $b_p$ by Lemma~\ref{lem:core-residual-inner}, then $m_p$ by lifting $jb_p^{-1}P_p$ through $\varpi_p$. The $b_p$ are taken in the full ambient $B_p$. We do not require that they lie in $J$.

For the actual map $\varpi_p$, form the fiber product of $\cM_p,T_p$ over the simple product with both kernels included. Because a covering map exists over this product, the fiber product equals its graph times the central subgroup $1\times Z(T_p)$. Its derived group is the graph itself by perfectness. This supplies all required lifts even without an initial explicit choice of the map.

Computing the Frattini quotient, its elementary coordinates, the actions and their restrictions to $Y_i$ uses Proposition~\ref{thm:basics-groups-operations} and Lemma~\ref{lem:core-residual-inherited}, with no enumeration of the points of $V$. Use the natural vector actions as faithful covers of the matrix groups. All their degrees are at most $2^{a^{O(1)}k}$.

\textup{(4)}\enspace \emph{Sizes.} Sum the order and dimension bounds of Proposition~\ref{prop:core-residual-prime} over at most $a^{O(1)}$ primes. Including the dual spaces and one scalar line per prime costs at most $a^{O(1)}k$ dimensions. The log of the effective group order is at most $a^{O(1)}k^2$. The log primes and their count are at most $a^{O(1)}$.

Let $K$ be the simultaneous kernel in part 2 and $\cP$ the set of defining primes. Increasing $d_1$ ensures the dimension bound and all the other bounds of Definitions~\ref{def:matrix-parameters-scale} and~\ref{def:matrix-parameters-inputs},
\begin{equation*}
      \log|\widehat J/K|\Le M^3,\qquad
      \max(2,|\cP|,\max_{p\in\cP}\log p)\Le M^{1/8192},\qquad
      \log(2+|\Delta|)\Le M^{3/2}.
\end{equation*}
The constructions use ordinary permutation or section algorithms with the indicated descriptions, so they fit the claimed time.
\end{proof}
\fi

\section{Ordinary strings on a compact group}\label{sec:core-retained}
\ifoutline\else

We can now perform the comparison on an explicitly given position set. There are two costs. On the set of residual orbits we pay for the mixed width of the quotient, whereas within one orbit we pay for the matrix comparison. We keep the two estimates separate since making the cutoff smaller will improve the first and increase the coefficient in the second.

\begin{definition}\label{def:core-retained-budget}
Let $A,B,C,s\Ge1$, with $s$ the requested reciprocal accuracy. A group $G$ is given faithfully in $\mathfrak C(k;A,C)$ and additionally acts on a position set $\Omega$ with $|\Omega|\Le 2^{Bk}$. The problem is complete string transport on $\Omega$ in the given group. For a given coset of a subgroup translate one of the strings and work with that subgroup. Extra permutation covers mapping onto the given group are allowed whenever the specified position action factors through it.

Put $U=2+A+B+C+s$. The \emph{compact comparison budget} is
\begin{equation*}
            2^{k^2/s}(I+2)^{O(1)}
            \qquad\text{for } k\Ge U^d.
\end{equation*}
Here $I$ is the explicit input length and $d$ and the input exponent are absolute. The threshold can be increased by an absolute power when combining a bounded number of applications with parameters polynomial in $U$. We may round $A,B,C,s$ up to integers first. This multiplies $U$ by at most two and only tightens the requested time bound.
\end{definition}

\begin{lemma}\label{lem:core-retained-block}
Take the residual data at cutoff $\theta k^2$ with $\theta^{-1}$ polynomial in $U$ of fixed absolute degree. On every orbit $\Delta=R_{\mathrm{all}} z$ one can compare arbitrary strings under every subgroup of its stabilizer in time
\begin{equation*}
    2^{\,U^{O(1)} k^{\,2-1/256}}(I+2)^{O(1)},
\end{equation*}
for $k\Ge U^{d_2}$ with a sufficiently large absolute $d_2$. The estimate is uniform over the allowed subgroup and uses the residual data of the original $G$.
\end{lemma}

\begin{proof}
A singleton is immediate. Otherwise the full block stabilizer $G_0$ contains $R_{\mathrm{all}}$. For an allowed subgroup $H\Le G_0$ try all attained images of $z$, at most $2^{Bk}$ choices. If $u\in H$ is a representative for one such image, its whole fiber is $uJ$ with $J=H_z$. Pull the target back by $u$ to leave a comparison in $J$.

Form $J\cap G_{\mathrm{in}}$ by a normalized intersection with the group from Lemma~\ref{lem:core-residual-inner}. Try its actual cosets in $J$, with index at most $2^{a^{O(1)}\log(2+k)}$ for $a=2+A+C+\theta^{-1}$. For a representative $v\in J$ the allowed maps in this branch are
\begin{equation*}
    uv(J\cap G_{\mathrm{in}}).
\end{equation*}
Pull the target back again by $v$. No element of $R_{\mathrm{all}}$ is assumed to remain in the current allowed group.

For $J\cap G_{\mathrm{in}}$ use the cover of Proposition~\ref{thm:core-residual-anchor} with $B_0=B$. Apply Theorem~\ref{thm:matrix-matrix-strings} to the resulting input with $M=\lceil(a+B)^{d_1}k\rceil$. Its size is at most $2^{U^{O(1)}k}(I+2)^{O(1)}$. The positions are still those of the original block. The action of the cover on them factors through $J\cap G_{\mathrm{in}}$.

Project all successful answers to that subgroup and restore the coset representatives. The success set is exactly the original transporter by Lemma~\ref{lem:core-cover-choice}. Combine by Proposition~\ref{thm:basics-model-answer}, including both self-comparisons separately. The log costs just given, including all trials and preprocessing, are within the stated bound.
\end{proof}

We must choose the cutoff before seeing the dimensions of the matrix groups. We use only the initial bounds and requested accuracy for that choice.

\begin{proposition}\label{thm:core-retained-ordinary}
One can compare ordinary strings as in Definition~\ref{def:core-retained-budget} within the compact comparison budget. The result includes the full preimage on any specified cover.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Initial cutoff.} Compute the residual of the original faithful action by Proposition~\ref{thm:basics-residual-residual} at cutoff $\theta=U^{-d_3}$, for an absolute $d_3$ to be fixed. The induced group on the $R_{\mathrm{all}}$-orbits in $\Omega$ is a quotient of $G/R_{\mathrm{all}}$. Its mixed width satisfies
\begin{equation*}
    h\Le c_1\bigl(1+\sqrt{\theta}\,k+\log(2+Ck^2)\bigr),
\end{equation*}
for an absolute $c_1$. Indeed a nonalternating simple composition factor below cutoff has order at most $2^{\theta k^2}$ and an alternating one has degree $O(1+C k^2)$ by its order. Apply Lemma~\ref{lem:basics-primitive-heredity}. This bound involves neither the number nor the dimensions of the later matrix factors.

\textup{(2)}\enspace \emph{Boundary.} Use Corollary~\ref{cor:basics-mixed-boundary} on the given physical partition into orbits. The terminal at any subgroup of a block stabilizer is exactly Lemma~\ref{lem:core-retained-block}. A request on a clipped set invariant under that subgroup can be padded on the full original block with the same fresh blank on both sides after the target is pulled back by its witness. This keeps the full restriction kernel. A trivial residual gives singleton blocks.

On any supplied cover use the actual subgroup image and lift by Proposition~\ref{thm:basics-groups-operations}. The log time, apart from a polynomial factor in the input, is bounded by
\begin{equation*}
    c_2(1+B) k \bigl(1+\sqrt\theta\,k+\log(2+C k^2)\bigr)
                     + U^{O(1)} k^{2-1/256},
\end{equation*}
where $c_2$ is absolute and independent of $d_3$. The terminal bound enters once, multiplied by the cost of the boundary calculation. The polynomial in the second term can depend on $d_3$, which is fixed before its degree is used.

\textup{(3)}\enspace \emph{Numerics.} Choose $d_3$ large enough that $c_2(1+B)\sqrt\theta\Le1/(4s)$ for all $U$. This fixes the degree of the polynomial in $U$ multiplying $k^{2-1/256}$ before we choose the floor exponent $d$. After raising the floor to meet the residual and matrix hypotheses, divide the remaining two terms by $k^2/s$. For some absolute $d_4$ their sum is at most
\begin{equation*}
    U^{d_4}(k^{-1/2}+k^{-1/256}),
\end{equation*}
using $\log(2+k)=O(k^{1/2})$ and $C\Le U\Le k$. Increasing $d$ makes this at most $3/4$ for every $k\Ge U^d$. This gives the promised time with absolute input exponent.
\end{proof}

As a first application we have a way of testing a single label equation. The two groups in the test can have quite different faithful actions.

\begin{corollary}\label{cor:core-retained-diagonal}
Two cosets on a common domain of log size at most $Bk$, each given by a group in $\mathfrak C(k;A,C)$ with its prescribed action there, can be intersected on that action with all original preimages in the compact comparison budget, after increasing the absolute threshold exponent. The groups need not generate a compact group together.
\end{corollary}

\begin{proof}
Use their independent direct product on disjoint faithful actions, of coefficient at most $A+1$ and log-order coefficient $2C$. On the square of the common domain compare the equality relation, using the two coset representatives to pull back the required target relation. For permutations $u,v$ on this domain the image of the diagonal consists of the pairs $(ux,vx)$, so it is the diagonal precisely when $u=v$. This is ordinary string transport with degree coefficient $2B$ by Proposition~\ref{thm:core-retained-ordinary}. Project to either group and use Proposition~\ref{thm:basics-model-answer} for the complete answer.
\end{proof}
\fi

\section{Labels given by cosets}\label{sec:core-auxiliary}
\ifoutline\else

We may need an action on an alphabet much larger than the original faithful domain. We keep the two degree coefficients separate, so we can discard the alphabet after obtaining the result of its comparison. In a list of occupied labels the alphabet itself will be constructed by orbit traversal only for those labels with sufficiently small orbit.

\begin{proposition}\label{thm:core-auxiliary-auxiliary}
For a supplied faithful $G\in\mathfrak C(k;A,C)$ acting on an auxiliary alphabet with at most $2^{Bk}$ letters, ordinary string comparison with all original preimages costs
\begin{equation*}
       2^{k^2/s}(I+2)^{O(1)}
    \qquad\text{at}\qquad k\Ge (2+A+B+C+s)^d,
\end{equation*}
for an absolute $d$. Only the returned coset on the original group is required to persist. The same holds for an explicitly supplied action through an image of log order at most $Ck^2$, using the induced action itself as a faithful action of its image and taking $A=B$.
\end{proposition}

\begin{proof}
The first assertion is Proposition~\ref{thm:core-retained-ordinary} with the supplied action on the alphabet. For the second, the permutation image on the alphabet is faithful on exactly that alphabet and has the specified order bound by passage to the image. Take its full preimage by Proposition~\ref{thm:basics-groups-operations}. Neither application changes any external faithful action on which later structural bounds are measured.
\end{proof}

We return to the representation of occupied labels in Definition~\ref{def:basics-implicit-data}. We allow a compact group in place of the group of mixed width. No normal denominator is needed in this representation.

\begin{definition}\label{def:core-auxiliary-marks}
In a generated group $C_0$ with left actions a type $i$ specifies $U_i\Le C_0$. Its labels are $xU_i$ in the left coset space, with left multiplication by $C_0$. A list records the positive integral multiplicity in binary of each listed typed label and zero elsewhere. Add multiplicities at equal labels first. The allowed maps form a specified coset of a subgroup of $C_0$.

With a right-action convention one obtains right cosets by inversion. A map table may likewise be encoded by taking a base object in each connected class and a reference map $t_y$ to each occurrence, with label $t_y U$ for the base automorphism group $U$. This records its physical position whenever $U$ fixes the base position and $t_y$ transports that position.
\end{definition}

\begin{lemma}\label{lem:core-auxiliary-occupied}
Let $C_0\in\mathfrak C(k;A,C)$ and let the two lists together have at most $2^{Bk}$ occupied labels. Then their complete comparison in any allowed subcoset has the time and polynomial threshold of Proposition~\ref{thm:core-auxiliary-auxiliary}, with an absolute increase of the exponent $d$. This applies also to complete positioned map tables with the stated reference property.
\end{lemma}

\begin{proof}
One label equation $g x U_i=y U_i$ asks for membership in $y U_i x^{-1}$. Intersect this coset with the allowed one by Corollary~\ref{cor:core-retained-diagonal} on the faithful action. Equality and images of labels use multiplication and membership. Apply Lemma~\ref{lem:basics-groups-occupied} with log-order coefficient $C$, list coefficient $B$ and
\begin{equation*}
    D=\lceil 8s(B+1)(C+1)\rceil.
\end{equation*}
Indeed a label whose orbit exceeds $2^{Dk}$ yields at most $2^{Bk}$ choices of occupied image and reduces the log order by at least $Dk$ after its image is fixed. There are at most $Ck/D$ such steps on a path. The branching term is thus at most $BCk^2/D\Le k^2/(8s)$. The union of small orbits has log size at most $(B+D)k$ and carries the genuine action of the current subgroup. Compare multiplicities, including zeros, by Proposition~\ref{thm:core-auxiliary-auxiliary} at reciprocal accuracy $4s$. Use the same precision for the single-label test. In particular, the orbit cutoff and the degree coefficient of the explicit comparison are chosen before its polynomial threshold is applied.

The cost of the orbit traversals, membership tests and list operations has logarithm at most a fixed polynomial in $2+A+B+C+s$ times $k$, apart from a fixed polynomial input factor. Increasing the threshold exponent makes these terms and the resulting sum fit the budget.

For reference maps, a move $g$ carries the label at $y$ to the one at $z$ if and only if $t_z^{-1}g t_y\in U$, exactly the map equation. Position transport is included by the reference property. The equivalence holds simultaneously since the same $g$ acts on the entire list. When necessary first impose blanks or occupancy on a separate explicit position action. Use Proposition~\ref{thm:basics-model-answer} to restore the representative of each initial identification and the homogeneous calculations on both sides.
\end{proof}
\fi

\section{Two coordinates of a label}\label{sec:core-mixed}
\ifoutline\else

Suppose now that each move has two coordinates. The first belongs to a compact group $C$ and the second to a group $L$ of controlled width. We allow an arbitrary subgroup of $C\times L$ for the moves. Also the stabilizer of an individual label need not be a direct product.

We use the two projections of \citet[Appendix~F.6]{HJSub26}, converting to left actions. If the address of an object moves through $L$, we first read a name in the compact coordinate, then recover the rest of the object at that address. For an arbitrary occupied list, we first align its projection in the second coordinate. Each occupied label of this projection gives an address, with the entire weighted fiber as object. This reduces the second problem to the first.

We keep the reduction for objects at addresses separate from the bounds on $L$. This lets us apply it again for a different class of second coordinates.

\begin{definition}\label{def:core-mixed-data}
Use joint generators for $G_0\Le C\times L$ with projections $\pi_C,\pi_L$, a faithful action for $C\in\mathfrak C(k;A,c)$ and a faithful action of $L$ of degree at most $2^{Ak}$. A further supplied group mapping to $G_0$ is allowed for actions through this map, with all returned subgroups pulled back.

For this calculation let $n_0\Ge2$ bound the retained degrees, occupied list sizes and position counts, with $\log n_0\Le Ak$ after increasing $A\Ge1$ if necessary. A fixed power of this bound is allowed by increasing $A$ by a fixed factor. We require a full answer in any given allowed subcoset, including separate homogeneous answers.

A \emph{positioned map table} has one object at each explicit address on each side, including blanks when needed. The group acts on the addresses and the table gives, for every pair of occurrences on either side or across the two sides, all allowed maps taking the first to the second as a coset in $G_0$ or the empty set. These maps carry the indicated addresses and satisfy identity, inverse and composition laws.

Hence a choice of reference occurrence in each connected class gives labels $t_y U$ as in Definition~\ref{def:core-auxiliary-marks}, with $U$ the full automorphism group there. More generally the address attached to any formal $tU$ in that class is $t y_0$, well defined because $U$ fixes its reference address $y_0$. We use \emph{second-coordinate addresses} when the address action factors through the attained $L$ projection. For a comparison between two copies, first put them in common coordinates using the given identification.
\end{definition}

The next definition specifies three comparisons that will be used in the reduction. The second is needed only on sets of names actually present at the time of the comparison. The third allows a group larger than the prescribed class, provided that all its extra freedom is invisible on the objects.

\begin{definition}\label{def:core-mixed-operations}
For a class of groups closed under sections, finite direct products and extensions at fixed bounds, assume $L$ belongs to this class. Assume the following operations on the indicated groups, with lifts to the groups on which the comparisons were requested.
\begin{itemize}[leftmargin=1.8em]
\item Ordinary string transport on explicit retained sets for groups in this class, including comparison of the equality relation on two faithful copies.
\item For a joint subgroup of $C\times L$ with explicit actions on second-coordinate addresses and on a compact palette through its $C$ projection, simultaneous transport of a map from addresses to the palette. The actions need only be available on the supplied group. A retained faithful action for the projection and the actual palette action may be used together.
\item Positioned map table transport on a retained permutation cover with an invisible normal subgroup $Z$ such that the quotient belongs to this class. Invisibility here means that $Z$ fixes addresses and lies in each occurrence's automorphism group.
\end{itemize}
All three operations are required under allowed subcosets, with the same class bounds and fixed powers of the retained sizes.
\end{definition}

\begin{lemma}\label{lem:core-mixed-diagonal}
One may intersect two cosets in the mixed action using an equality test on each of the two projections, in succession. This also restricts ambient pair maps to an allowed subgroup or coset.
\end{lemma}

\begin{proof}
Use the product of the two given cosets. Impose equality of their $C$-parts on the actual attained projection of this product, by comparing the diagonal relation on two faithful copies as in Corollary~\ref{cor:core-retained-diagonal}. Pull back the entire successful coset. Now project this restricted product to the pair of $L$-parts.

Impose equality on two faithful copies of that projection's coordinate domains by the first operation of Definition~\ref{def:core-mixed-operations}. The projection belongs to the stated class by closure. Pull back again. The resulting pairs are exactly the pairs of equal elements since both projection equalities hold. Project onto either member, retaining kernels on further covers. If there is no cross-map, do the self-comparisons separately.
\end{proof}
\fi

\section{Objects with addresses in the second coordinate}\label{sec:core-addresses}
\ifoutline\else

Consider a map table in which the addresses move through $L$. At an address $y$ let the reference label of the object be $t_y U$. The coset $\pi_C(t_y)\pi_C(U)$ retains the information visible in $C$. To find what is missing we look at two different kernels. One is the kernel on $C$ in the ambient group of labels. The other is the kernel on $L$ in the subgroup remaining after we have matched the compact names and their assignment to the addresses.

\begin{lemma}\label{lem:core-mixed-addresses}
For a positioned map table on second-coordinate addresses, simultaneous comparison under any allowed subcoset reduces to the operations just specified and compact occupied comparison. Only a polynomial number of calls on retained domains are needed. The second-coordinate comparisons use only the names occupied in the input.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Names.} Work in the ambient group $G_0$ where reference maps are represented. Let $B=\ker(\pi_C|_{G_0})$. For the occurrence at address $y$ give its label $t_yU$ the name
\begin{equation*}
    \bigl(\text{class},\,\pi_C(t_y)\pi_C(U)\bigr).
\end{equation*}
Equality of names identifies precisely one $B$-orbit of formal labels in that class. Indeed the preimage inside $G_0$ of the indicated compact coset is
\begin{equation*}
    t_y U B = B t_y U,
\end{equation*}
by normality. Passing to labels modulo $U$ on the right gives exactly $B(t_yU)$. This uses the ambient kernel, which may be larger than the kernel in the current allowed subgroup.

Align the occupied names with multiplicity in the actual compact projection by Lemma~\ref{lem:core-auxiliary-occupied}, and lift. Pull back by the successful representative to put the named sets in common coordinates. The remaining compact projection permutes the occupied palette. Compute its permutations by images and equality on these names.

Compare their assignment to the actual addresses by the second operation of Definition~\ref{def:core-mixed-operations}, using this attained palette action and the attained second-coordinate action together. Unused names from any intermediate orbit union in the compact procedure are discarded before this comparison. For blanks use all maps carrying one blank address to the other, with one class for each ambient address orbit meeting the blanks. Each alignment is necessary.

\textup{(2)}\enspace \emph{An invisible normal subgroup.} On success pull the target marks back by the whole assignment representative, including the earlier name alignment, and write $J$ for the resulting homogeneous subgroup preserving the aligned assignment. Put $T=\ker(\pi_L|_J)$. It fixes the addresses.

At each address $y$ the source label and the pulled-back target label are in the same $B$-orbit by the aligned name. The subgroup $T$ preserves that orbit since it fixes $y$ and preserves the assigned name. The union of these orbits is $J$-invariant because $J$ preserves the assignment and normalizes $B$.

Inside $C\times L$, members of $T$ have second coordinate one and members of $B$ have first coordinate one. The two groups commute. Thus a member of $T$ fixing the source label at $y$ fixes its entire $B$-orbit, including the pulled-back target label there. Consequently
\begin{equation*}
    Z=T\cap\bigcap_{y}t_y U_y t_y^{-1},
\end{equation*}
where $U_y$ is the reference automorphism group of the class at $y$, is exactly the kernel of $T$ on this entire union. It is normal in $J$ and invisible on positions and both sets of labels. To compute it, for each source automorphism group take its true kernel of $\pi_L$. That subgroup and $T$ are identified with their compact projections. Intersect in $C$ by Corollary~\ref{cor:core-retained-diagonal} and lift to the current restriction of $T$. This avoids enumerating any $B$-orbit.

\textup{(3)}\enspace \emph{Class bound and last comparison.} On each indicated orbit, $T$ acts in the centralizer of a transitive $B$-action. Such a centralizer is the opposite group of $N_B(B_y)/B_y$ with $B_y$ a label stabilizer.

Indeed a commuting bijection on $B/B_y$ is determined by the image of $B_y$, and right multiplication by a normalizer element gives precisely these bijections. Inversion identifies the opposite group with the group itself. Thus
\begin{equation*}
    T/Z\hookrightarrow\prod_y\bigl(N_B(B_y)/B_y\bigr),\qquad
    B\hookrightarrow L,\qquad J/T\hookrightarrow L.
\end{equation*}
Closure puts $J/Z$ in the specified class. We use the embedding only to prove membership.

The aligned pair cosets are obtained by composing with the representative or its inverse at the target occurrences. Restrict all these cosets to $J$ by Lemma~\ref{lem:core-mixed-diagonal} and use the third operation of Definition~\ref{def:core-mixed-operations} with denominator $Z$. Include its entire preimage. Since the labels give exactly the original pair equations, this completes the comparison after restoring the representatives. If there is no cross-map, each homogeneous calculation uses its own assignment. All preparatory steps require only polynomially many retained pair computations or list operations.
\end{proof}

We verify the second operation when $L$ has mixed width $h$. We give the argument for arbitrary retained actions, since a position of the assignment graph records both its address and its current compact name.

\begin{lemma}\label{lem:core-mixed-strings}
Let $L$ have mixed width $h$. Full string comparison on any explicit retained action of $G_0$ costs
\begin{equation*}
     2^{k^2/s+O(h\log n_0)}(I+2)^{O(1)}
    \qquad\text{for }k\Ge(2+A+c+s)^d,
\end{equation*}
with absolute constants and $s\Ge1$. In particular the assignment operation for second-coordinate addresses has this cost.
\end{lemma}

\begin{proof}
Use the actual allowed subgroup $G$ after an initial translation. Partition the positions by the orbits of $T=\ker(\pi_L|_G)$. The induced block group is a quotient of $G/T$ and has width at most $h$ by Lemma~\ref{lem:basics-primitive-heredity}. In the stabilizer of any one such block $\Delta$, the kernel of the compact projection commutes with $T$.

The image of this kernel on $\Delta$ acts semiregularly, since a commuting permutation fixing one point fixes its whole transitive $T$-orbit. The order of this kernel image is at most $|\Delta|$. Consequently the entire induced block stabilizer has log order at most
\begin{equation*}
    \log|C|+\log|\Delta|\Le c k^2+A k.
\end{equation*}
This is a bound on the image on $\Delta$. It holds for the image of every subgroup requested inside that stabilizer as well. Use the action on the block as a faithful action of the induced image and apply Proposition~\ref{thm:core-auxiliary-auxiliary} with order coefficient $c+A$. Lift back with the actual kernel. Now Corollary~\ref{cor:basics-mixed-boundary} gives the stated cost. An assignment is a two-color string on the product of the retained addresses and the retained occupied palette, so the same proof applies with a fixed power of the degree bound.
\end{proof}
\fi

\section{The weighted list above one prefix}\label{sec:core-fiber}
\ifoutline\else

For a general label the position need not move through $L$. We will create such positions by projecting each label to its second coordinate. This time we will need every map between two lists over individual positions.

For example let $C=L=\Sym(3)$ and $K=\diag(C)$. Both projections of $K$ are surjective. Consider the two lists
\begin{equation*}
     K,\ ((1\,2),1)K\qquad\text{and}\qquad
     K,\ ((1\,2\,3),1)K.
\end{equation*}
They have identical projected multiplicities in both coordinates. Nevertheless no move in $C\times L$ matches them. Indeed $(z,\ell)K$ determines the permutation $r=z\ell^{-1}$ and a move $(c,d)$ acts on this permutation by $r\mapsto c r d^{-1}$. For two permutations $r_1,r_2$ in the list the order of $r_1^{-1}r_2$ is invariant, even if the two entries are interchanged. It is two for the first list and three for the second.

\begin{lemma}\label{lem:core-mixed-fiber}
Fix a label type $K\Le C\times L$ and an allowed subgroup $G\Le C\times L$ whose action preserves the explicit occupied set of second-coordinate prefixes on the two sides after alignment. For a mark $(z,\ell)K$ its prefix is $\ell E$ with $E=\pi_L K$. One can compute the complete positioned map table of all weighted fibers above these prefixes by compact occupied comparisons. The compact action used has faithful degree at most twice the original one and log order at most $2c k^2$. The prefix position action factors through the second coordinate.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Coordinates.} Write $A_0=\pi_C K$ and $U=\{b\in C:(b,1)\in K\}$, so $U\triangleleft A_0$. Choose any representative $t_\beta$ in each occupied prefix $\beta=t_\beta E$. It need not be a projection of an allowed move. For $\ell=t_\beta e$ choose $(b,e)\in K$. Then
\begin{equation*}
    (z,\ell)K=(z b^{-1},t_\beta)K.
\end{equation*}
Hence the residue is $z b^{-1}U$. In fact $(r,t_\beta)K=(r',t_\beta)K$ is equivalent to $rU=r'U$. Thus for fixed $t_\beta$ the residue depends neither on the representative $(z,\ell)$ of the mark nor on the lift $(b,e)$. Together with the prefix it determines the mark, including any encoded address. Attach the multiplicities to these residue labels.

\textup{(2)}\enspace \emph{The actual stabilizer.} To compare the fiber at $\beta$ to that at $\beta'$ first find one true $G$-move of prefixes by traversal on the explicit set, rejecting the pair if none exists. Pull the entire target fiber back along this move. The remaining group is $G_\beta$. Form
\begin{equation*}
    J_\beta=\{(g,b)\in G_\beta\times A_0:
                         (b,t_\beta^{-1}\pi_L(g)t_\beta)\in K\}.
\end{equation*}
It maps onto $G_\beta$ since the indicated second part lies in $E$. By Lemma~\ref{lem:core-cover-choice} we can use the subgroup $J_*$ generated by just one lift $(g,b)$ of each generator $g$ of $G_\beta$. Use Proposition~\ref{thm:basics-groups-operations} to obtain $b$ through $K\to E$. To check the hypothesis of the lemma, write the action in the coordinates of part 1 as
\begin{equation*}
    rU\longmapsto \pi_C(g)\,r\, b^{-1}U.
\end{equation*}
Indeed the new second coordinate is $\pi_L(g)t_\beta=t_\beta e$ with $e=t_\beta^{-1}\pi_L(g)t_\beta$, and step 1 uses the lift $(b,e)$. This is well defined since $b$ normalizes $U$. The kernel $\{1\}\times U$ of the projection $J_\beta\to G_\beta$ acts trivially.

\textup{(3)}\enspace \emph{Compact comparison.} Use the image of $J_*$ in $C\times A_0$ under $(g,b)\mapsto(\pi_C(g),b)$. The residue $rU$ is the label represented by $(r,1)$ modulo
\begin{equation*}
    (U\times1)\diag(A_0),
\end{equation*}
in that ambient product. Indeed the stabilizer of $U$ consists of pairs $(c,b)$ with $cb^{-1}\in U$, giving precisely the displayed subgroup. The product satisfies the claimed compact bounds. Apply Lemma~\ref{lem:core-auxiliary-occupied} with these ambient labels and the actual image as allowed subgroup. Pull back the full answer to $J_*$, including its kernel on both coordinates. This kernel consists of the pairs $(g,1)\in J_*$ with $\pi_C(g)=1$ and $(1,t_\beta^{-1}\pi_L(g)t_\beta)\in K$. Project to $G_\beta$. All elements over a fixed $g$ have the same action on residue labels, since the choices of $b$ differ by $U$. Every solution $g$ has a lift in $J_*$, and all its lifts there satisfy the comparison. In particular the homogeneous answer retains every original move invisible on the residue labels, even if a particular lift of it had a nontrivial compact image.

Restore the real prefix move. Doing this for every pair, including pairs on either side, gives a complete map table, since each pair equation is precisely transport of that fiber with the indicated position. Only polynomially many prefix pairs are used.
\end{proof}
\fi

\section{Putting the two projections together}\label{sec:core-occupied}
\ifoutline\else

We can now deal with arbitrary labels and arbitrary addresses under the mixed width hypothesis. We first make an address out of each occupied prefix. The map table at these addresses is supplied by the previous lemma, and we already know how to compare such a table. We state the resulting bound with the two parameters separate.

\begin{proposition}\label{thm:core-mixed-occupied}
In the setting of Definition~\ref{def:core-mixed-data}, suppose $L$ has mixed width $h$. For weighted typed cosets in $C\times L$ with allowed maps in a subcoset of $G_0$, or for complete retained positioned map tables with arbitrary explicit address action, full comparison costs
\begin{equation*}
    2^{k^2/s+O(h\log n_0)}(I+2)^{O(1)}
       \qquad\text{for }k\Ge(2+A+c+s)^d,
\end{equation*}
with absolute constants for $s\Ge1$. This includes full intersections of supplied mixed cosets.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Operations at second-coordinate addresses.} The class with the given mixed parameters satisfies the closure conditions by Lemma~\ref{lem:basics-primitive-heredity}. Ordinary low-width comparisons use Theorem~\ref{thm:basics-mixed-strings}. The assignment to a compact palette is an explicit mixed action as in Lemma~\ref{lem:core-mixed-strings}. The final comparison with invisible denominator uses Lemma~\ref{lem:basics-implicit-diagonal}.

For the last operation the width class includes nilpotent groups, and an invisible denominator is normal on its retained permutation cover, as required there. Thus Lemma~\ref{lem:core-mixed-addresses} and Lemma~\ref{lem:core-mixed-diagonal} apply using only earlier results.

\textup{(2)}\enspace \emph{Lists.} Work one type $K$ at a time. Project each occupied mark to its prefix $\ell E$ and add the multiplicities within that prefix. Align these weighted prefixes by Proposition~\ref{thm:basics-implicit-implicit} in $L$, with the actual projected subcoset as allowed maps, then lift.

The labels can be represented in the ambient $L$ even when their representatives are outside the allowed projection. Proposition~\ref{thm:basics-implicit-implicit} allows the subgroup of moves to be smaller than this ambient group. Since all stored multiplicities are positive, successful alignment identifies the occupied prefix sets. Pull the target back by the whole representative.

The remaining actual group acts on this explicit set. Compute the full table of maps of the weighted fibers by Lemma~\ref{lem:core-mixed-fiber} and enforce it by Lemma~\ref{lem:core-mixed-addresses}. The comparison is simultaneous over the original acting group and exactly equivalent to the typed list condition. Continue to the next type in the surviving coset.

\textup{(3)}\enspace \emph{Positions and cost.} For an arbitrary positioned table encode occurrences by the reference labels of Definition~\ref{def:core-mixed-data}. Because the reference automorphism fixes its address, every label determines its address. Thus the list comparison gives precisely the positioned equations, with no permission to reassign an object to another position independently. All translations and preimages are restored by Proposition~\ref{thm:basics-model-answer}. Perform both self-comparisons even on cross failure.

Every computation using mixed width alone is on a fixed power of the retained degree, with log cost $O(h\log n_0)$ apart from polynomial input factors. Compact calls, including the fixed nesting in Lemma~\ref{lem:core-auxiliary-occupied}, can be taken at reciprocal accuracy $4s$ with degree and order coefficients bounded by a polynomial in $2+A+c+s$. Temporary compact orbit unions are discarded before every address or width computation.

Each list, prefix, diagonal or map calculation returns generators on the original domains. There are polynomially many calls at fixed nesting, so their costs add, with the multiplication by the width overhead in Lemma~\ref{lem:core-mixed-strings} already included there. Increasing the absolute threshold exponent absorbs all retained polynomial enumeration factors outside the input in the stated bound.
\end{proof}

In the next chapter the labels will record the effect of a permutation on a simple factor. The reference to an ambient group is useful there. We must still account for the restrictions linking the factors, and one allowed permutation has to produce all the effects we use.
\fi
\space%
\fi

\ifnum\LastChapter>21
\chapter{The nonalternating factors of a series}\label{ch:series}
\ifoutline\else
Recall the lifting problem in Definition~\ref{def:interfaces-model-entry}. We have a normal subgroup $K$ of a permutation group $E$, with a compact action of $E/K$. When $K$ is low, the next task is to extend maps of the quotient while satisfying the conditions on the original permutations. We shall now show how to reach a low kernel. At entrance we can have $K=E$, with no restriction on the order beyond the given permutation action.

We use the recursion on simple factors of \citet[Section~5 and Appendix~E]{HJSub26}. Roughly, one brings a large simple factor into the quotient and compares the part of the string on which this factor can be detected. This can enlarge the quotient by a group of log order $O_A(k^2)$. We need to control how often this happens. We will fix a normal series once and count the large factors appearing on one orbit in one interval of this series. A bound on the minimum degrees of simultaneous simple quotients of a transitive group will give both the length estimate for the series and the progress bound within an interval.

This chapter gives the choices of coordinates and the comparisons attached to a single simple factor. They use the whole supplied group, including the inner automorphisms which are available independently on the different factors of a layer. The next chapter addresses the problem of realizing these choices together.
\fi

\section{High factors and their automorphisms}\label{sec:core-charts}
\ifoutline\else

In a layer consisting of a product of simple groups, call an individual factor an \emph{axis}. A chart for the axis identifies it with a classical group in its simple quotient form. It includes a small faithful permutation action on which we can test the automorphisms induced by actual conjugations.

One operation will remember a whole chart in the quotient. Another will restrict all charts in a layer to small subgroups. We need these subgroups to meet every outer class, so we can impose the restrictions by correcting with inner maps. An absolute exponent in the size bound will keep the number of arguments in our predicates bounded.

\begin{definition}\label{def:core-charts-high}
Recall Definition~\ref{def:basics-model-cuts}. Fix a retained faithful set $X$ of size at most $2^{Ak}$, with $A$ constant, and an inherited alternating section bound $2^{\eta k}$. We keep $k$ and the alternating bound throughout, including when we pass to a smaller action. In the recursion use $\eta\Le u\Le1$ and set
\begin{equation*}
    \lambda=D_{\mathrm{cut}}u^2k^2.
\end{equation*}
Call a simple group high if it is nonabelian, nonalternating and has log order greater than $\lambda$. Low groups at this cutoff have no such section and meet the alternating bound. Here $k$ is larger than a sufficiently high fixed polynomial in $2+1/u$, with constants allowed to depend on $A$. All domains called retained have size at most $2^{O_A(k)}$, with a fixed degree coefficient. A classical chart uses the parameter $q=p^f$, with matrix field of size $q^2$ in unitary type and $q$ otherwise. As before, $\mu(S)$ denotes the least proper subgroup index of a nonabelian simple group $S$.
\end{definition}

\begin{lemma}\label{lem:core-charts-sizes}
Under the alternating bound, lowness is equivalent to the absence of high composition factors. It is closed under sections and extensions. A high simple section $S$ of a retained action has a computable large classical chart, and
\begin{equation*}
    \mu(S)> 2^{uk},\qquad
    \log|S|=O_A(k^2),\qquad
    d\log q=O_A(k),\qquad d\gg_A u^2 k,\qquad
    \log q=O_A(u^{-2}),
\end{equation*}
for its natural dimension $d$. Its order exceeds any needed fixed power of the retained degree, and its minimum index exceeds any fixed constant. The tests, charts and lifts are obtained in polynomial time in the retained sizes. We use cutoffs on which the order comparison is effective as in Definition~\ref{def:basics-residual-cut}.
\end{lemma}

\begin{proof}
Intersect a composition series with a subgroup surjecting onto a simple section and take images. Each image is subnormal in the simple group and thus trivial or full. The transition shows the section comes from one composition factor. A nonalternating factor below cutoff cannot supply a larger simple group by order.

In an alternating group on $a\Le2^{\eta k}$ letters any nonabelian simple section has minimum degree at most $a$ by Proposition~\ref{thm:basics-groups-operations}. If nonalternating its log order is at most $D_{\mathrm{cut}}(\log a)^2\Le\lambda$ by \eqref{eq:cut-degree}. This proves the test. The same argument on a kernel and quotient proves extension closure, and transitivity of sections gives section closure.

For the bounds use Lemma~\ref{lem:basics-classical-minimum} and Lemma~\ref{lem:basics-classical-replacement}. In a high section the minimum degree bound follows from $\log|S|\Le D_{\mathrm{cut}}(\log\mu(S))^2$. A faithful representation of retained degree exists by Proposition~\ref{thm:basics-groups-operations}. Thus the upper bounds on log order and $d\log q$ hold.

At the polynomial threshold $\lambda/k$ can be made larger than any required constant depending on $A$. In particular the enumeration alternative of Lemma~\ref{lem:basics-classical-replacement} is excluded. Now $d^2\log q\Ge\frac12\log|S|$ gives both remaining estimates. All operations are those on the retained covers and the indicated natural charts.
\end{proof}

We will test the image of a stabilizer on an axis by looking at orbits of six letters in its chart. We include the almost simple case, where a subgroup might use outer automorphisms to match the given tuples.

\begin{lemma}\label{lem:core-charts-probe}
Suppose $S$ is nonabelian simple with a faithful action on $Z$, and $S\Le F\Le\Aut(S)$ acts compatibly on $Z$, identifying $S$ with its inner group. Let $P\Le F$. If $Sv\subseteq Pv$ for every $v\in Z^6$, then $S\Le P$. In particular no proper subgroup of $S$ has its six-orbits. Even the unlabeled partition into six-orbits of a nontrivial proper subgroup of $S$ is not preserved by $S$.
\end{lemma}

\begin{proof}
Take any nontrivial $S$-orbit $\Delta$. An element of $P$ matching a tuple there within $\Delta$ stabilizes $\Delta$ since it permutes the $S$-orbits. Hence every $S$-move on a six-tuple in $\Delta$ is matched by $P_\Delta$. In particular $P_\Delta$ and $D=\langle S,P_\Delta\rangle$ have the same six-orbits there. Take a nontrivial primitive quotient of $\Delta$ under $D$, using a maximal proper invariant equivalence.

Its kernel misses $S$ by transitivity, hence intersects $S$ trivially and centralizes $S$. In $\Aut(S)$ the centralizer of the inner group is trivial, since commuting with all conjugations means fixing all elements. Thus this quotient action is faithful and its unique minimal normal subgroup is $S$.

Equality of six-orbits passes to the primitive quotient by taking images. The induced $P_\Delta$ is primitive as well, since its invariant equivalences would be unions of the same pair orbits. Apply Lemma~\ref{lem:basics-primitive-closure} to obtain the same socle. Therefore $P$ contains $S$. Finally, if $S$ preserved the orbit partition for a nontrivial proper subgroup, its kernel on the parts would contain that subgroup, hence all of $S$ by simplicity. This would imply equality of six-orbits, just excluded.
\end{proof}
\fi

\section{A small subgroup meeting every outer class}\label{sec:series-short-support}
\ifoutline\else

We construct the chart subgroups of \citet[Appendix~E.1]{HJSub26}. We use just a frame correction for the orthogonal groups. This gives one order bound for all the types without having to identify the individual outer classes in an orthogonal group.

\begin{lemma}\label{lem:core-charts-short-support}
Let $V$ be a quadratic space of sufficiently large dimension over a finite field, with nondegenerate polar form. Fix a hyperbolic splitting and put $V_0$ equal to the orthogonal sum of the last hyperbolic plane and the anisotropic remainder. Then $\dim V_0\Le4$. Any ordered hyperbolic frame of length equal to the number of pairs outside $V_0$ can be carried to those prescribed pairs by an element of $\Omega(V)$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:matrix-geometry-partners} on all but the last plane. By Lemma~\ref{lem:matrix-geometry-natural} the elementary group in this case is precisely $\Omega(V)$. The anisotropic remainder has dimension at most two by Lemma~\ref{lem:matrix-geometry-split}.
\end{proof}

\begin{lemma}\label{lem:core-charts-supplement}
For a high simple section $S$ in its classical chart and a supplied group $S\Le F\Le\Aut(S)$ there is a constructible $W\Le F$ with
\begin{equation*}
    SW=F,\qquad |W|\Le q^{12}.
\end{equation*}
One may first use the full automorphism group, then restrict to $F$. Given a nontrivial proper subgroup of $S$ of retained index, the construction uses only retained permutation actions and gives actual inner corrections to every attained outer class.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Ambient automorphisms.} By the classical automorphism theorem of \citet[Section~2.1]{KL90classical}, in these dimensions the automorphisms are induced by semilinear similarities, with inverse transpose adjoined in linear type. The exceptional symplectic dimension four and orthogonal dimension eight do not occur by Lemma~\ref{lem:core-charts-sizes}. We construct a subgroup of these automorphisms meeting all inner cosets.

\textup{(2)}\enspace \emph{Linear, unitary and symplectic types.} In linear type use all diagonal matrices with just the first entry free and nonzero, field maps, and inverse transpose. The latter two operations normalize this diagonal group, and the determinant accounts for every coset of the special linear group in the linear group. This costs at most $2f(q-1)$ elements. In a unitary orthonormal basis use first entries of norm one, together with all field maps of the matrix field.

A linear similarity can be divided by a scalar whose norm equals the multiplier, leaving an isometry. Determinants of isometries have norm one. Thus this group of at most $2f(q+1)$ maps suffices. The basis and the norm assertion use Lemma~\ref{lem:matrix-geometry-split}. In symplectic type take all multipliers on one hyperbolic half and the field maps in that basis. After removing the multiplier a linear similarity is symplectic. This construction uses at most $f(q-1)$ maps.

\textup{(3)}\enspace \emph{Orthogonal type.} Use $V_0$ of Lemma~\ref{lem:core-charts-short-support}. In the semilinear similarity group take all elements preserving $V_0$ and satisfying
\begin{equation*}
    e_i\mapsto e_i,\qquad h_i\mapsto \lambda_0 h_i,
\end{equation*}
on the remaining prescribed pairs, where $\lambda_0$ is the multiplier of the element. This is a subgroup by composition of semilinear similarities. For an arbitrary semilinear similarity of the whole space, the images of those pairs with second vectors divided by its multiplier form an ordered hyperbolic frame. By Lemma~\ref{lem:core-charts-short-support} a left correction in the natural perfect group brings it to the prescribed frame.

The corrected similarity preserves the perpendicular complement $V_0$. This proves coverage, without needing to select a particular multiplier in advance. Fix the field automorphism and multiplier, with at most $f(q-1)$ choices. Write $d_0=\dim V_0\Le4$. After $j$ independent basis images in $V_0$ have been chosen, their prescribed polar pairings with the next one impose $j$ independent linear equations by nondegeneracy. Thus before checking the quadratic values the number of possible independent lists is at most
\begin{equation*}
    \prod_{j=0}^{d_0-1} q^{d_0-j}=q^{d_0(d_0+1)/2}\Le q^{10}.
\end{equation*}
Enumerate these lists by successive linear systems. Test the similarity law on the basis, quadratic values and polar pairings. These determine the form on all vectors, including in characteristic two. The total number of lists is at most $f(q-1)q^{10}\Le q^{12}$. All three bounds in step 2 and this bound are at most $q^{12}$.

\textup{(4)}\enspace \emph{Actual subgroup and computations.} Denote the full supplement just constructed by $W_0$. Its elements are given on the simple group generators via the classical model and the maps of Lemma~\ref{lem:basics-classical-replacement}. Take $W=W_0\cap F$. For any $f_0\in F$ some $w\in W_0$ differs from $f_0$ by an inner map. Since $F$ contains the inner group, this $w$ belongs to $F$. This proves $SW=F$.

Close a supplied nontrivial proper subgroup under inner conjugation and the listed automorphisms. This orbit has size at most its subgroup index times $|W_0|$, within the retained degree bound by Lemma~\ref{lem:core-charts-sizes}. It is faithful since a nontrivial proper subgroup of $S$ is not normal, and a normal kernel missing $S$ centralizes it. All needed automorphism maps on this action are computed on subgroup generators.

Test equality by membership and construct the $F$-action there by its supplied generators. Enumerate the small $W_0$ and test membership in $F$ and agreement modulo inners by Proposition~\ref{thm:basics-groups-operations}. A word on inner generators supplies the actual correcting element of $S$. This uses no regular permutation action of $S$.
\end{proof}
\fi

\section{The entering group and its normal series}\label{sec:core-series}
\ifoutline\else

We describe the two forms of the problem to which we will apply the same recursion. The distinction concerns how to specify a subgroup of the old kernel after restricting the acting group. In the literal problem we must keep the predicates recognizing this subgroup on the original letters throughout the calculation.

\begin{definition}\label{def:core-series-state}
At entrance $E_0=K_0\Le\Sym(X)$ satisfies the alternating bound. In a current call $E\Le E_0$, $K\triangleleft E$, and $\pi:E\twoheadrightarrow H=E/K$ has a supplied faithful compact action. We call $H$ the \emph{parent} of this comparison. The query is on an explicit retained $E$-set $Y$. Keep the original $X$ and $k$. Cross-comparisons use a given identification and actual subgroup cosets. Equivalently use the two strings on a common $E$-set and the allowed group $E$, translating a target once. Both homogeneous sides are computed even if the cross fails.

In the literal case $K$ is recognized on $X$ by predicates of bounded absolute arity with their original sorts and incidence, as for the literal input of Definition~\ref{def:interfaces-model-entry}, but lowness is only required at a terminal. For every $y\in Y$ there is a decoder, a partial $K$-equivariant map from tuples on $X$ to $Y$ having $y$ in its image.

Different decoders can have separate role names. A tuple $v$ such that $K_v\Le K_y$ suffices, by defining $g v\mapsto g y$ on its orbit. All decoder lengths are bounded absolutely. In the example with $K_v\Le K_y$, if $gv=g^\prime v$ then $(g^\prime)^{-1}g$ fixes $y$, proving the decoder is well defined. A decoder whose domain and values are restricted to an invariant subfamily still works there.

If a restriction of $K$ requires preservation of predicates on decoded values, add the pulled-back predicates on all tuples where the decoders are defined. Use a separate value outside the product of their domains, which is invariant under the old $K$. For example, for a relation $R$ on pairs and two decoders $d_1,d_2$, the test on tuples $v_1,v_2$ is $R(d_1(v_1),d_2(v_2))$ on their product domain. This gives exactly the restriction because the old $K$ is recognized, its members respect the decoders, and the required values have representatives.

Multiple arguments use separate tuple copies. Only a bounded number of such arguments will occur per predicate. Recognition is needed for the kernel of the \emph{current} parent. The other case of the recursion uses generated groups without any literal or decoder requirement.
\end{definition}

From now on we keep one characteristic series of $K_0$ as in \citet[Appendix~E.2]{HJSub26}. To bound its length, consider a quotient consisting of a product of high simple groups. Instead of counting the factors by their orders, we use the product of their minimum degrees. This also gives a smaller bound for the number of steps we will take within each interval.

\begin{lemma}\label{lem:core-series-packing}
Let $P\Le\Sym(\ell)$ map onto a product $T=\prod_{a\in I}S_a$ of nonabelian nonalternating simple groups. If $P$ is transitive, with $\ell\Ge1$, then
\begin{equation}\label{eq:series-minimum}
       \sum_{a\in I}\log\mu(S_a)\Le 2\log\ell,\qquad
       \log|T|\Le4D_{\mathrm{cut}}(\log\ell)^2 .
\end{equation}
For arbitrary $P$ of retained degree and with all $S_a$ high, one has
\begin{equation*}
                   |I|\Le \ell\,2^{-uk/2}.
\end{equation*}
\end{lemma}

\begin{proof}
For a transitive permutation group the product of the minimum degrees of simultaneous nonabelian simple quotients is at most the square of the degree, by \citet[Lemma~7.13]{YeChuLin}. This proves the first inequality with no transitivity assumption on the kernel. The second follows from \eqref{eq:cut-degree} by summing the squares and using the square of the sum as an upper bound.

For arbitrary $P$, each projection to $S_a$ factors through the action on at least one orbit. Indeed the pointwise kernels in $P$ on the different orbits are normal and have trivial intersection. If all projected onto $S_a$, their iterated commutator, taken from the left, would still project onto $S_a$ by perfectness but lie in their intersection. Thus some kernel projects trivially, as required. With one orbit the kernel is trivial.

Assign each high factor to one such orbit. All projections assigned to the same orbit descend jointly to its induced group, which still maps onto their product. Each $\log\mu(S_a)$ exceeds $uk$ by Lemma~\ref{lem:core-charts-sizes}. Thus by \eqref{eq:series-minimum} at most $O_A(1/u)$ factors are assigned to each orbit. An orbit used this way has size at least $\mu(S_a)>2^{uk}$ by Proposition~\ref{thm:basics-groups-operations}. There are at most $\ell\,2^{-uk}$ such orbits. At the chosen polynomial threshold the factor $O_A(1/u)$ is at most $2^{uk/2}$.
\end{proof}

In the order bound of \eqref{eq:series-minimum} the power of the logarithm is best possible, even with trivial kernel. For sufficiently large $h$ take the simple group $\GL_h(2)=\PSL_h(2)$ acting on the $2^h-1$ nonzero vectors, and take the identity quotient. Its order is
\begin{equation*}
    \prod_{j=0}^{h-1}(2^h-2^j),
\end{equation*}
between $2^{h(h-1)}$ and $2^{h^2}$. To see directly that this group is nonalternating for large $h$, observe that the exponent of $2$ in its order is $h(h-1)/2$. Since the exponent of $2$ in $m!$ is less than $m$, equality with $m!/2$ would force $m>h(h-1)/2$, making $m!/2>2^{h^2}$ for large $h$.

For the series construction take the largest normal low subgroup, called the \emph{low radical}. We take this subgroup successively in different quotients. We also need it in subgroups of one of the intervals, where it may be larger than the visible part of the original radical.

\begin{lemma}\label{lem:core-series-radical}
In a permutation section satisfying the alternating bound the largest normal low subgroup is characteristic and computable in polynomial time. Above it the quotient acts faithfully by conjugation on its socle, a product of high simple groups. The kernel of the action on the factors is solvable modulo the socle.
\end{lemma}

\begin{proof}
The product of two normal low subgroups is low by extension closure in Lemma~\ref{lem:core-charts-sizes}. In the current quotient add a low minimal normal subgroup whenever one exists. If the solvable radical is nontrivial we can add this entire low characteristic subgroup. Otherwise list all minimal normal subgroups and test them. Use Proposition~\ref{thm:basics-groups-operations}. When this stops there is no nontrivial low normal subgroup, since it would contain a low minimal one. The preimage accumulated is therefore the unique largest one and is characteristic.

Each remaining minimal normal subgroup is a product of isomorphic high simple groups. Their product is direct, since distinct minimal normal subgroups commute and each has trivial center. Its centralizer is trivial, since otherwise it contains a minimal normal subgroup, impossible by the trivial center of the socle.

The kernel of the action on the list of simple factors is consequently a subgroup of the product of automorphism groups containing the inner product. Its quotient by the socle is solvable by Lemma~\ref{lem:basics-classical-outer}. All required actions are obtained by conjugating the computed factors and testing equality.
\end{proof}

The ambient group will shrink when we impose conditions on a single chart or on a list of charts. To be able to compare the progress in two successive groups, we keep the intervals of the initial series fixed. Within each we recompute the current radical and socle.

\begin{definition}\label{def:core-series-intervals}
At entrance use a characteristic series
\begin{equation*}
    1=N_0\Le N_1\Le\cdots\Le N_d=K_0,
\end{equation*}
as follows. Starting in $K_0$, take the low radical, then the socle modulo that radical, then the additional kernel on the simple factors modulo this socle. Repeat in the permutation group on these factors, pulling the series back. Omit redundant terms. For a current kernel $K$ and $1\Le t\Le d$ put
\begin{equation*}
    M_t=K\cap N_t,\qquad B_t/M_{t-1}=\text{low radical of }M_t/M_{t-1},\qquad L_t/B_t=\soc(M_t/B_t)
    =\prod_{a\in I_t} S_a.
\end{equation*}
Use $M_0=1$. With this notation the radical in $M_t/M_{t-1}$ has preimage $B_t$ in $M_t$. An empty product gives $L_t=B_t=M_t$. For $a\in I_t$ let $T_a\Le L_t$ be the preimage of the pure $S_a$. Use subscripts such as $E_a,K_a$ for setwise stabilizers of this factor name. Write $\theta_a(g):S_a\to S_{ga}$ for the actual isomorphism induced by conjugation. Thus $L_t$ fixes the names and acts on the simple groups as their independent inner product, with kernel $B_t$ on this product.
\end{definition}

\begin{lemma}\label{lem:core-series-depth}
One has $d=O_A(1/u)$. All current $M_t,B_t,L_t$ are normal in $E$. The intervals $N_t/N_{t-1}$ are low or products of fixed simple coordinates of log order $O_A(k^2)$ each. In every current interval $M_t/L_t$ is low. For each $M_t$-orbit $C$ in $I_t$ one has
\begin{equation}\label{eq:series-factor-orbit}
      \sum_{a\in C}\log |S_a|=O_A(k^2),\qquad |C|=O_A(u^{-2}).
\end{equation}
\end{lemma}

\begin{proof}
The constructions of Lemma~\ref{lem:core-series-radical} are characteristic, including the kernel of the action on the simple factors of the socle. The simple coordinates themselves can be permuted by the ambient group. Elements of the product interval keep their individual coordinates.

At an iteration in a permutation group of degree $\ell$, the preimage of the socle maps onto its product of high factors. By Lemma~\ref{lem:core-series-packing} the next degree is at most $\ell\,2^{-uk/2}$. Starting at $2^{Ak}$ gives the length bound. Each individual order bound follows from Lemma~\ref{lem:core-charts-sizes}. Characteristic constructions and intersections with $K$ imply the required normalities.

Each current interval $M_t/M_{t-1}$ embeds in its initial interval $N_t/N_{t-1}$ by intersection. In a nonlow interval consider any high chief factor of this subgroup or a quotient of it. Pull its numerator and denominator back to the subgroup. Intersect the numerator successively with the kernels of individual fixed coordinate projections and take the images in the chief factor.

Those images are normal under the acting subgroup, so the drop from the entire chief factor to triviality occurs at one coordinate. More explicitly, let $D$ be the preceding intersection, let $\psi$ map it onto the chief factor and let $p_a$ be the next coordinate projection. The drop means $D\cap\ker p_a\Le\ker\psi$. Thus the chief factor is a quotient of $p_a(D)$ and its log order is $O_A(k^2)$. This also applies with an additional low normal base, since the image of that base in a high chief factor must be trivial.

The simple factors in one minimal normal subgroup of $M_t/B_t$ form a single $M_t$-orbit, since the product of the factors in any such orbit is normal. The preceding bound on the whole product gives \eqref{eq:series-factor-orbit}, since each term exceeds $\lambda$. The factor action of $M_t$ thus embeds, after taking its image, into a product of symmetric groups of degree $O_A(u^{-2})$.

Each of these symmetric groups has log order $O_A(u^{-2}\log(2+1/u))<\lambda$ at the polynomial threshold. Use the inherited alternating bound, Lemma~\ref{lem:core-series-radical} for the additional outer actions and extension closure to conclude that $M_t/L_t$ is low.
\end{proof}
\fi

\section{Reading the factors on the original points}\label{sec:series-charts}
\ifoutline\else

It is useful to keep two different sets attached to a layer. The first, $\Sigma_t$, will give the arguments of our comparisons after factoring out $L_t$. The second will provide a faithful action of each chart group. We construct both sets on the original domain $X$ to keep control of the arities under iteration.

\begin{definition}\label{def:core-series-charts}
At $t$ use the $E$-set
\begin{equation*}
    \Sigma_t=(X^3/M_t)\sqcup I_t.
\end{equation*}
For $a\in I_t$ let $N(a)$ be the kernel of the projection $L_t\to S_a$. Use the list $\cU_a$ of distinct stabilizers in $S_a$ of nonfixed labels in $X^3/N(a)$. A name in this list includes its axis $a$. A label here is the $N(a)$-orbit of one triple. It is nonfixed when some member of $S_a=L_t/N(a)$ moves that orbit. On each $E$-orbit of axes use one common chart transported by actual maps from one reference axis.

Thus each $\theta_a(g)$ is read in an actual group $F$ at the reference, the image of the reference-axis stabilizer in $\Aut(S)$, containing $S$. Use the same small supplement $W\Le F$ of Lemma~\ref{lem:core-charts-supplement} at all these axes. More precisely, choose an element $r_a$ taking the reference axis to $a$ and use its induced identification. In these coordinates the chart map of $g$ at $a$ is the automorphism induced by $r_{ga}^{-1}g r_a$. Thus it belongs to $F$ and intermediate identifications cancel in compositions. We also denote this group in its action at $a$ by $F_a$.

A \emph{chart cut} at $t$ is the requirement $\theta_a(g)\in W$ in these coordinates for each axis, with the indicated supplement for its orbit. A cut through $t$ imposes the cuts for all intervals at most $t$ with their current data fixed before the cuts.
\end{definition}

\begin{lemma}\label{lem:core-series-cut}
The lists $\cU_a$ are nonempty sets of nontrivial proper subgroups. Their disjoint union and the axes admit equivariant partial decoders on $X^6$. The action on each list is faithful for its actual chart group. The set $\Sigma_t$ is fixed pointwise by $L_t$. A chart cut is computable, is literal on the kernel in the literal case, preserves the full image modulo $L_t$ and is proper when $I_t\ne\varnothing$. After a cut through $t$, writing $E'$ for the restricted group and $K'=K\cap E'$, one has
\begin{equation*}
    E'L_t=E,\qquad K'\cap M_t\text{ low}.
\end{equation*}
All these operations and their visible new domains cost a fixed power of the retained sizes.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Letters.} By Corollary~\ref{cor:basics-triples-single} the simple quotient $L_t\to S_a$ moves a triple orbit of $N(a)$, since $\mu(S_a)$ exceeds the absolute threshold by Lemma~\ref{lem:core-charts-sizes}. Every nonfixed label has proper stabilizer and its index is at most $|X|^3<|S_a|$, so the stabilizer is nontrivial. For a triple $x$ form the list $(N(b)x)_{b\in I_t}$. From a pair of triples $x,x'$ read $(a,U)$ when the two lists differ in just the coordinate $a$ \emph{and} $N(a)x$ is nonfixed by $S_a$. Take $U$ to be the stabilizer in $S_a$ of $N(a)x$.

Every such letter is read, because a pure inner move at $a$ moving the first label has a lift in $L_t$ fixing all other labels. Conjugation transports this description. Forgetting $U$ decodes the axis. The other summand of $\Sigma_t$ has the ordinary triple decoder. Both summands of $\Sigma_t$ are fixed pointwise by $L_t$. The chart letters themselves may move.

Here the list of distinct stabilizers is regarded as a set, with no order chosen on it. The inner action on $\cU_a$ is nontrivial, since a proper nontrivial subgroup is not normal in a simple group. It is faithful by simplicity. Any kernel for $F$ centralizes this inner group and is trivial in $\Aut(S)$. Use Proposition~\ref{thm:basics-groups-operations} for the triple stabilizers, subgroup equality and actual chart moves. The lists and their transported charts have retained sizes by the decoders and Lemma~\ref{lem:core-charts-supplement}.

\textup{(2)}\enspace \emph{One cut.} Apply Lemma~\ref{lem:interfaces-paths-transport} to $L_t/B_t$ with these common charts and $W$. Indeed each chart map is a product of a member of $W$ and an inner map since $WS=F$. Thus an allowed generator can be corrected on the right by one lift of its entire tuple of required inner corrections. Add $B_t$ and lifts of the pure subgroups $W\cap S_a$ to the corrected generators.

This gives exactly the new subgroup and covers every coset modulo $L_t$. In a comparison with separate sides the same correction is applied to the actual crossing representative in the prescribed reference coordinates. Properness for a nonempty layer follows from $|S_a|>|W|$ and independent inner actions.

For literal recognition color all ordered tuples of length $22$ in each $\cU_a$ by their individual $W$-orbits in the common reference chart, using the same rule across each axis orbit. By Lemma~\ref{lem:interfaces-records-bases} there is a base of length at most $21$ and these colors force exactly one allowed $W$-map on a whole chart. Pull back using the six-coordinate decoders. The arity increase for this test is bounded by $6\cdot22$ original coordinates. Existing predicates are retained separately.

\textup{(3)}\enspace \emph{A sequence of cuts.} Work in increasing interval order. Suppose the group $E_*$ after earlier cuts satisfies $E_*L_j=E$ for the last earlier layer $j<t$. Then $L_j\Le M_{t-1}\Le B_t$. For every $l\in L_t$ write $l=e_* l_j$ with $e_*\in E_*$ and $l_j\in L_j$. It follows that $e_*\in E_*\cap L_t$ and $e_*B_t=l B_t$.

Thus $E_*\cap L_t$ still supplies all inner tuples at $t$, with kernel $E_*\cap B_t$. By step 2 the new group $E'$ satisfies $E'(E_*\cap L_t)=E_*$. Hence $E'L_t=E$. Starting with one cut proves the assertion by induction.

On each layer the restricted kernel image inside $L_j/B_j$ lies in a product of the small $W$-groups. These have log order $O_A(u^{-2})<\lambda$, and the alternating bound is inherited on the restricted action. The layers below and above the socle part in that interval are low by definition and Lemma~\ref{lem:core-series-depth}. Induction using extension closure proves that $K'\cap M_t$ is low.
\end{proof}

As a first application suppose the query itself already has a low kernel image. The following reduction disposes of high factors acting trivially there. We will also use it on restrictions of the query.

\begin{lemma}\label{lem:core-series-invisible}
Suppose the image of $K$ on a supplied $E$-set $Y$ is low. One can restrict to $E'\Le E$ with $K\cap E'$ low while preserving the entire joint image on $Y$ and $H$. In the literal case the restricted kernel is again recognized by predicates of bounded arity. Restoring the kernel of the original joint action gives the full original preimage.
\end{lemma}

\begin{proof}
Let $N$ be the joint kernel. Since $\pi$ has kernel $K$, this is the pointwise kernel of $K$ on $Y$. If $K$ is not low, $N$ cannot be low by extension closure. Refine an $E$-chief series through $N$ and take a high chief product inside $N$. For this product the two-triple decoder and one chart cut of Lemma~\ref{lem:core-series-cut} use just the normal numerator and denominator and independent inner images, so apply unchanged.

The correcting subgroup is in $N$, whence both actions have the same joint image. The restriction is proper and is literally recognized in the stated sense. Repeat inside the attained group. There are at most $\log(|X|!)$ strict drops. Compute the original kernel directly from the two action maps by Proposition~\ref{thm:basics-groups-operations} and lift the projected answers with this kernel, by Proposition~\ref{thm:basics-model-answer}.
\end{proof}
\fi

\section{Progress on the orbits of the query}\label{sec:core-progress}
\ifoutline\else

In the recursion of \citet[Appendix~E]{HJSub26} a simple factor can be visible on some orbits of the query and absent on others. Its \emph{star} collects the orbits on which the full factor can be recovered. Moving the chart of this factor to the parent quotient will then remove weight from every orbit used in the star comparison.

At the first interval whose kernel is still nonlow, we therefore measure the maximum weight in a single orbit action. As long as the first interval stays fixed, restriction of the same query cannot increase this maximum. A new query could have larger weight, so for a comparison on a new domain we will arrange either to prove a decrease separately or to pass to a later interval or a low kernel.

\begin{definition}\label{def:core-progress-weight}
Use $\lambda=D_{\mathrm{cut}}u^2 k^2$. Put
\begin{equation*}
    w(P)=\sum_{S\text{ high in }P}\log|S|,
\end{equation*}
where composition factors are counted with multiplicity. In a current state take $i$ to be the first index with $M_i$ not low. If there is none, the kernel is low. Otherwise let $Y/M_i$ denote the set of $M_i$-orbits on the string domain and put
\begin{equation*}
    b_i=\max_{O\in Y/M_i}\bigl\lfloor w(M_i^O)/\lambda\bigr\rfloor ,
\end{equation*}
with value zero for an empty family. Here $M_i^O$ is the induced permutation group on the orbit $O$. Progress means increasing $i$ or, at the same $i$, decreasing $b_i$. A low kernel is terminal.
\end{definition}

\begin{lemma}\label{lem:core-progress-monotone}
The weight is additive in normal series and nonincreasing on sections. For a subgroup restriction on the same query with the new kernel contained in the old one, the order of progress never goes backwards. This also holds when the new query is a union of orbits of the restricted group on the old domain.
\end{lemma}

\begin{proof}
A composition series of the kernel concatenates with the lifted series of a quotient. Intersect a series with the chosen subgroup and refine. The part coming from a low simple factor contributes zero by Lemma~\ref{lem:core-charts-sizes}. The contribution coming from a high simple is at most its entire log order by the product of the sizes of the new layers.

This proves the weight statements, including quotient monotonicity by additivity. A restricted $M_t$ lies inside the old one, so no earlier low interval becomes nonlow. If the first index is unchanged, each new orbit lies inside an old orbit and its image is a section of the corresponding old image. This gives the last assertion.
\end{proof}

Recall that we work with one fixed series, even as the domains of comparisons change. We can bound the weight on a transitive image directly from the factors of the current layer. The point is that a single orbit of $L_i$, potentially much smaller than the given orbit of $M_i$, will suffice to account for them.

\begin{lemma}\label{lem:core-progress-orbit}
At the first nonlow interval, $B_i$ is low. For every $M_i$-orbit $O$ of retained size,
\begin{equation*}
    w(M_i^O)=O_A(u^{-1}k^2),\qquad b_i=O_A(u^{-3}).
\end{equation*}
\end{lemma}

\begin{proof}
By minimality of $i$ the group $M_{i-1}$ is low, whence $B_i$ is low by extension. Write $L=L_i$ and $M=M_i$. For an $L$-invariant subset $D$ of $O$ put
\begin{equation*}
      R_D=\ker(L\to L^D),\qquad
      J_D=\{a\in I_i:\text{ the projection of }R_D\text{ to }S_a
                    \text{ is trivial}\}.
\end{equation*}
The image of $R_D$ in $L/B_i$ is normal, so it is the product of the factors outside $J_D$. Indeed a nontrivial projection is full, and commuting $R_D$ with $T_a$ then gives the entire pure factor in the image, by perfectness.

Now $M/L$ is low by Lemma~\ref{lem:core-series-depth}. Thus $M^O/L^O$ is low, and removing the image of $B_i$ in $L^O$ leaves exactly the product on $J_O$. It follows that
\begin{equation}\label{eq:series-orbit-weight}
               w(M^O)=\sum_{a\in J_O}\log|S_a|.
\end{equation}
The set $J_O$ is $M$-invariant since $O$ is an $M$-orbit.

Fix one $L$-orbit $\Delta$ in $O$. We claim that $J_\Delta\subseteq J_O$ meets each $M$-orbit $C$ in $J_O$. The inclusion follows from $R_O\Le R_\Delta$. If $J_\Delta$ missed $C$, the image of $R_\Delta$ would contain the product on $C$. Since $M$ permutes the $L$-orbits in $O$ transitively, the same would hold for the pointwise kernel on each such orbit. The iterated commutator of these kernels would still map onto the product on $C$ under that projection. But each kernel is normal in $L$, so this commutator is contained in their intersection $R_O$, a contradiction.

Pick $a(C)\in C\cap J_\Delta$ for each $C$. The transitive group $L^\Delta$ maps onto the product of the $S_{a(C)}$. By \eqref{eq:series-minimum},
\begin{equation*}
         \sum_C\log\mu(S_{a(C)})\Le2\log|\Delta|=O_A(k).
\end{equation*}
Each term exceeds $uk$, so there are $O_A(1/u)$ classes $C$. The product on each $C$ is a minimal normal subgroup of $M/B_i$. Indeed any normal subgroup of $M/B_i$ within this product is a subproduct invariant under the transitive action on $C$. By \eqref{eq:series-factor-orbit} each such product has log order $O_A(k^2)$. Summing over $C$ in \eqref{eq:series-orbit-weight} proves the weight bound. Divide by $\lambda$ for the bound on $b_i$.
\end{proof}

In the notation of the proof, $a\in J_O$ precisely when the term for $a$ occurs in \eqref{eq:series-orbit-weight}. We will arrange to remove this term simultaneously on all such orbits.

\begin{definition}\label{def:core-progress-star}
At the first nonlow layer $i$, say the action on an $M_i$-orbit $O$ sees axis $a\in I_i$ if the pointwise kernel of $L_i$ on $O$ projects trivially to $S_a$. This kernel maps to a normal subproduct in $L_i/B_i$.

Equivalently, the projection $L_i\to S_a$ descends through the induced action $L_i^O$. Define the star $D_a$ to be the union of the orbits seeing $a$. The stars are determined by the group and the query action, before considering colors. The star at $a$ is preserved by $E_a$ and is carried to the star at $ga$ by $g$. Empty stars are allowed.
\end{definition}

\begin{lemma}\label{lem:core-progress-promotion}
The action of $T_a$ on the complement of $D_a$ is low. To compare the colored star at $a$ to another prescribed star, first require an actual axis move from the source axis to the target axis. After pulling the target back by it, a nonempty star can be compared in an ordinary state with group $E_a$, kernel $K_a\cap\ker\theta_a$ and parent the attained image in $H\times F_a$.

This advances the order of progress, adds only one retained chart to the parent domain and at most $O_A(k^2)$ to its log order. In the literal case the new kernel is again literally recognized and the star has the old decoders on its restricted domain.
\end{lemma}

\begin{proof}
For an orbit $O$ outside the star the pointwise kernel of $L_i$ on $O$ has image containing pure $S_a$. Given $g\in T_a$ choose $v$ in this kernel with $v B_i=g B_i$. Then $v^{-1}g\in B_i$ acts as $g$ on $O$. This $v$ may depend on $O$. The whole off-star action embeds in a product of such low images of $B_i$ by Lemma~\ref{lem:core-progress-orbit}. It is low by closure.

Compute the axis transporter and stabilizer on the retained set of axes. There is no condition on an empty star beyond the move itself. The kernel for a nonempty comparison is exactly the indicated kernel of the parent map on $E_a$. The parent acts faithfully on the disjoint union of the old parent domain and $\cU_a$.

Its order bound follows from $|F_a|\Le |S_a|\,|\Out(S_a)|$ by Lemma~\ref{lem:core-charts-sizes} and Lemma~\ref{lem:basics-classical-outer}. Pinning the axis and each of the decoded chart letters individually recognizes the new kernel inside the old one by Lemma~\ref{lem:core-series-cut}. The star is invariant under the new group, so the old decoders may be restricted.

For $O$ in the star the map $\theta_a$ on $(M_i)_a$ factors through its action on $O$. Indeed if $g$ in this stabilizer fixes $O$ pointwise, then $[g,L_i]$ lies in the pointwise kernel of $L_i$ there. Its projection to $S_a$ is trivial, so $\theta_a(g)$ fixes every element of $S_a$. The descended image contains the inner group supplied by $T_a$.

Let $P_O$ be the image of $(M_i)_a$ on $O$ and $N_O$ the kernel there of the descended chart map. By additivity and Lemma~\ref{lem:core-progress-monotone},
\begin{equation*}
    w(N_O)\Le w(P_O)-\log|S_a|
                   < w(M_i^O)-\lambda.
\end{equation*}
Every new $M_i$-orbit in the star lies in such an $O$ and its group is a section of $N_O$. Indeed the subgroup at the new interval is $(M_i)_a\cap\ker\theta_a$, and we take its induced group on the smaller orbit. Thus at fixed $i$ the integer $b_i$ drops by at least one. Alternatively the first nonlow index increases or there is no such index.
\end{proof}

There is another way to make progress when a comparison has already removed some candidate maps. In this case one can repeat the same problem on a smaller group. This distinction will matter when we count the cost, as we can afford many such repetitions provided we only have to continue on \emph{one} smaller group.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:core-progress-restart}
Suppose a condition necessary for the current solution gives a coset $eE'$ in the current group $E$. If $E'<E$ and $K'=K\cap E'$ has the requisite literal recognition when applicable, the same query can be restarted in $E'$ after translating the target by $e^{-1}$. The new kernel is low or its first nonlow index is at least $i$. If the index remains $i$, then $b_i$ cannot increase. Between advances there are at most $\log(|X|!)$ such restarts on a path.
\end{lemma}

\begin{proof}
A solution belongs to $eE'$ and its left translation by $e^{-1}$ satisfies the translated query. Conversely every solution there gives an actual solution on restoring $e$. The new parent is the image of $E'$ on the old parent domain. No intersection of two independently acting groups is being assumed. The new decoder requirement follows by restricting equivariance to $K'$.

Apply Lemma~\ref{lem:core-progress-monotone} on the unchanged query and count proper subgroup drops on the faithful domain. If the coset is empty the cross fails. For full answers run the original homogeneous comparisons separately, since the stabilizer of a necessary condition alone need not be the required stabilizer.
\end{proof}

The qualification on the first index is necessary. Let $S=\GL_h(2)$ and $T=\GL_{2h}(2)$ for large $h$. Take the imprimitive action of $E=K=S^m\rtimes T$ on pairs $(v,w)$ of nonzero vectors in the two natural spaces, with one copy of $S$ per $w$, so $m=2^{2h}-1$. For $k=3h$ and a sufficiently small fixed $u=\eta>0$, both simple groups are high. The alternating bound follows from the orders of the two composition factor types $S$ and $T$.

The base $S^m$ is minimal normal and has trivial centralizer in $E$. Thus it is the first nonlow term, with weight $\log|S|$ on each block. Now color $(v,w)$ by $v$. Preserving this coloring leaves exactly the subgroup $T$. Its first nonlow term is at the next index and the orbit weight there is $\log|T|$, which is larger.
\fi

\section{Comparisons on which the inner groups act trivially}\label{sec:core-above}
\ifoutline\else

There is a useful order in which to make the comparisons of \citet[Appendix~E.2--E.3]{HJSub26}. Before asking where a chart goes, we may match the axes, the parent and specified outer coordinates. The inner groups act trivially in these tests. We can therefore cut the charts temporarily, make progress and still recover all the answers in the original group. This leaves the inner corrections available for the later steps.

\begin{definition}\label{def:core-above-calls}
At a given state with first nonlow interval $i$, an advanced call is a comparison in the same format with a strictly greater first nonlow index, at the same index with strictly smaller orbit weight parameter, or at a low kernel. An invocation is charged as a subproblem with its own exact coset returned on the calling group. In statements about the number of calls, one call means one directed comparison. When a complete answer is needed, count the two homogeneous tasks and the cross task separately, even if the latter fails at an earlier alignment.

Fix $t\Ge i$. A retained set \emph{above} $t$ is one on which $L_t$ acts trivially. For literal use, require partial decoders of bounded absolute arity on $X$ for the kernel left after a chart cut through $t$.
\end{definition}

\begin{lemma}\label{lem:core-above-above}
Ordinary strings on such an above-layer set can be compared by one advanced call per direction and polynomial work in the retained sizes. We recover the complete answer in the current group. If the positions already have decoders for $K$, a necessary comparison of such strings supports a literal restart on a strict result.
\end{lemma}

\begin{proof}
Take the chart cut through $t$ by Lemma~\ref{lem:core-series-cut}. The restricted group maps onto the current image modulo $L_t$, and hence onto the original joint image on positions and parent. Its kernel over the parent intersects $N_t$ in a low subgroup. The new call therefore has first nonlow index greater than $t$ or is terminal.

Compare there and take the preimage from the joint action in the original group. This gives exactly the required coset because the test factors through that image. For an equivalent computation on positions alone, any map can first be corrected on the right into the cut by an element of $L_t$, which fixes all the data. In fact if $E_*$ denotes the cut group and $C_*$ the coset obtained there, the required set is $C_* L_t$. This is a coset when nonempty, since $L_t$ is normal. Its stabilizer description is obtained by adjoining $L_t$ to the subgroup of $C_*$.

When the original $K$ already has decoders, preserving the prescribed colors on those positions gives literal recognition inside $K$ after a successful comparison and translation, by Definition~\ref{def:core-series-state}. Use Lemma~\ref{lem:core-progress-restart} for a strict restriction. In particular this applies to fixed-length tuples in $\Sigma_t$ and tests on boundedly many such tuples. A predicate on an invariant domain can be extended to a fixed product by a membership bit and a blank outside. If the domain depends on the side, compare the membership bit as well.
\end{proof}

For an outer condition we must also keep track of which automorphism is applied at a specified axis. We can do this by adjoining a copy of the small outer group, acted on by left multiplication. Keeping separate copies for the designated axes distinguishes the different arguments of the condition.

\begin{definition}\label{def:core-above-oriented}
An occurrence $e$ uses a bounded ordered list of names in $\Sigma_t$, with fixed role names. Include every moving argument in the ordered list. It designates a bounded number of axes of $I_t$, included in its arguments. After aligning any required membership predicates, take a common invariant occurrence set of retained size, counting all fixed roles.

In transported charts write $\sigma_e(g)$ for the tuple of outer classes of the chart maps on these axes. The corresponding product of outer groups is denoted by $O_e$. One can take the full outer groups, using the reference identifications within each orbit. The product is common on each occurrence orbit. The action on oriented occurrences is
\begin{equation*}
    g(e,\omega)=(ge,\sigma_e(g)\omega),
             \qquad\omega\in O_e.
\end{equation*}
In particular the listed axes are ordered roles. For $g'$ after $g$ the product rule is $\sigma_e(g'g)=\sigma_{ge}(g')\sigma_e(g)$, with no permutation of the output slots. A local map requirement is supplied, within each possible orbit and on both sides, by empty sets or cosets
\begin{equation*}
    \Theta_{e,e'}\subseteq H\times O_e,
\end{equation*}
with identity, composition and inverse laws. Thus the local maps between two occurrences, each marked by its side, are closed under composition with compatible local maps and under reversal, and include the identity from each object to itself. The test on an actual map $g$ requires $(\pi(g),\sigma_e(g))\in\Theta_{e,ge}$ for every source occurrence. Transport of the list uses the original action on each entry in $\Sigma_t$. Take the fixed roles as separate sorts.
\end{definition}

\begin{lemma}\label{lem:core-above-outer}
All tests in Definition~\ref{def:core-above-oriented} can be imposed together in the actual comparison by retained group operations, compact occupied comparison and one advanced call per direction. This calculation does not assert literal recognition of the kernel of the resulting group.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Formal palette.} From $(e,\omega)$ to $(e',\omega')$ admit the parent elements $h$ with
\begin{equation*}
    (h,\omega'\omega^{-1})\in\Theta_{e,e'}.
\end{equation*}
Compute these cosets by the given projection to the small outer product, taking full fibers and then projecting to $H$. The projection is traversable since $|O_e|\Le2^{O_A(u^{-2})}$ by Lemma~\ref{lem:core-charts-supplement} and bounded length. These sets of parent arrows satisfy composition and inverse laws.

Here we regard each oriented occurrence on either side as an object, and an allowed $h$ as an arrow. For a reference object in each connected class take its automorphism subgroup $U$ in $H$ and reference arrows $h_y$ to the oriented occurrences. The palette value there is $h_y U$, with the connected class as its type. In particular we never compare cosets from distinct classes even if the two subgroups $U$ agree. A parent element $h$ carries that value to the one at $y'$ exactly when $h_{y'}^{-1}h h_y\in U$, precisely the arrow condition.

\textup{(2)}\enspace \emph{Actual assignment.} First align the occupied multiset of palette values with multiplicities by Lemma~\ref{lem:core-auxiliary-occupied} under the actual parent group. This is necessary because the original map permutes the oriented occurrences. Lift the full answer to $E$ and pull back the target by the actual representative, transporting both occurrences and palette.

The remaining subgroup contains $K$ and acts on the common occupied palette. Compare the graphs of the assignments from oriented occurrences to these values, with the real joint action on both coordinates. Writing $c(e,\omega)$ for the assigned value, the comparison in the original coordinates imposes
\begin{equation*}
    \pi(g)c_{\mathrm s}(e,\omega)
          =c_{\mathrm t}\bigl(ge,\sigma_e(g)\omega\bigr).
\end{equation*}
By step 1 this means $(\pi(g),\sigma_e(g))\in\Theta_{e,ge}$ since $(\sigma_e(g)\omega)\omega^{-1}=\sigma_e(g)$. Only the occupied palette is used in this graph.

\textup{(3)}\enspace \emph{Advancement and decoding.} The graph domain is above $t$, since $L_t$ fixes $\Sigma_t$, supplies only inner changes there and lies in $K$. In a chart cut through $t$, a tuple decoding the occurrence and a short $W$-base in every participating chart has stabilizer in the restricted kernel fixing that occurrence's orientation. In fact the base forces identity on the whole chart by Lemma~\ref{lem:interfaces-records-bases}.

The restricted kernel also fixes all palette names, as they are acted on through $H$. Thus for each orbit of the graph domain one can choose a representative and a tuple of bounded length with stabilizer fixing that representative. Use a separate decoder name for each orbit of this kernel, and take its orbit decoder by Definition~\ref{def:core-series-state}. The retained subgroup after the palette alignment has the same kernel $K$, so the chart corrections remain available. Use Lemma~\ref{lem:core-above-above} and restore the alignment and preimages.

The oriented occurrences, occupied palette, assignment graph and decoder domains all have retained size. The auxiliary calculations inside the occupied comparison are charged as in Lemma~\ref{lem:core-auxiliary-occupied}. The palette multiplicities alone need not encode which value goes to which occurrence. This is why the last graph comparison uses the whole assignment.
\end{proof}

\begin{remark}\label{rem:core-above-use}
A bare comparison on tuples of $\Sigma_t$ uses the final clause of Lemma~\ref{lem:core-above-above}. The result of Lemma~\ref{lem:core-above-outer} serves as an intermediate subgroup for a further lift. In a literal calculation a restart then uses recognition of the lifted condition on the original kernel. This distinction avoids assuming a bounded-tuple test for arbitrary outer classes of a simple group.
\end{remark}

At this point we can compare each star and impose conditions involving only the outer maps of several charts. The obstruction to combining the answers lies in the inner maps. A star comparison may force a particular subgroup on one chart, or it may force two chart maps to agree up to a particular identification of their simple groups. We turn to these relations next.
\fi
\space%
\fi

\ifnum\LastChapter>22
\chapter{Relations between simple factors}\label{ch:links}
\ifoutline\else
Suppose we have compared the stars at all the simple factors in one layer. We know, for each factor, the set of all maps matching the strings on its star. To see how these answers interact, let $S$ be a nonabelian simple group acting faithfully on $\Omega$. Let $S\times S$ act on $\Omega^2$ and color a pair by whether its entries are equal. Both projections of the color stabilizer are the whole group $S$. Yet its only elements are the pairs $(s,s)$, since the two permutations must agree at each point of $\Omega$.

We will use the alternatives of \citet[Appendix~E.3--E.6]{HJSub26}. We first look for a restriction on one chart, then for a relation between two charts. If the relations are inconsistent, the different maps around a closed walk can give a second action of one of the simple groups. This action is on data from which the inner maps of the layer have already been removed. Comparing the two actions will lead to a restriction, possibly after consulting higher layers of the series. When no restriction remains, we will find independent corrections on all the simple factors that preserve the entire source string.

The problem throughout is to obtain a necessary condition on the group $E$ of the original comparison. In particular, if we solve an auxiliary problem by passing to a subgroup, the answer there must first be lifted back to $E$ before it can be used to restrict the search.
\fi

\section{A restriction on one chart}\label{sec:core-links}
\ifoutline\else

Use the notation of Chapter~\ref{ch:series}. We start by describing a test on each of a family of axes. The test compares the charts together with the maps in the parent $H$. When some inner maps are missing, we will give each orbit on six letters its own color. When relating two different charts we will instead ask that the partition into orbits be preserved, allowing the individual parts to move.

\begin{definition}\label{def:core-links-tables}
At a layer $t\Ge i$ let $B=B_t$ and $L=L_t$. In the two strings we can align selected subsets of the axes by comparing the membership bits on the bare domain $\Sigma_t$. We may also align a relation on a bounded number of axes. A necessary strict answer is handled immediately by Lemma~\ref{lem:core-progress-restart} and Lemma~\ref{lem:core-above-above}. An empty answer rules out a match. If neither outcome occurs, the selected sets and bare relations agree and are invariant under the current $E$. Indeed a successful comparison giving the whole group includes the identity.

Consider source and target copies of the selected axes. For two such objects $a,b$ in one possible orbit of underlying axes use a table
\begin{equation*}
    \cT_{a,b}\subseteq H\times F.
\end{equation*}
In the common charts of Definition~\ref{def:core-series-charts} this table is either empty or a supplied coset. We require the identity, composition and inverse laws on the tables, including between copies. The component in $F$ is read as a map of simple groups, and acts from $\cU_a$ to $\cU_b$. A requirement specified by such a table asks that
\begin{equation*}
    (\pi(g),\theta_a(g))\in\cT_{a,ga},
\end{equation*}
at every selected axis, using the appropriate source and target copies. It will suffice for the requirement to be necessary for every original solution.
\end{definition}

We need a strict restriction, so it is safe to enlarge the sets of allowed maps if we can ensure that some element of $E$ is still excluded. This lets us express the new kernel by predicates of bounded arity.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:core-links-deficient}
Assume all original solutions satisfy the tables of Definition~\ref{def:core-links-tables}. For each selected axis $a$ put
\begin{equation*}
    J_a=\{f:(1,f)\in\cT_{a,a}\}.
\end{equation*}
Suppose that the selection is nonempty and that $S_a\nleq J_a$ at every selected axis on either side. In either mode one can impose a necessary, possibly enlarged, condition that gives an empty answer or a proper coset in $E$. It supports a literal restart when required. The calculation uses compact comparisons on retained actions, retained group operations and an advanced comparison.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{An enlargement by colors.} Replace $J_a$ by the subgroup $J_a^+$ of $F$ fixing every individual $J_a$-orbit on $\cU_a^6$. Use a separate color on each orbit. Finding the stabilizer of the resulting string is a compact ordinary comparison by Proposition~\ref{thm:core-retained-ordinary}, since the chart group has log order $O_A(k^2)$ by Lemma~\ref{lem:core-charts-sizes} and Lemma~\ref{lem:basics-classical-outer}, and is faithful on $\cU_a$ by Lemma~\ref{lem:core-series-cut}. We still have $S_a\nleq J_a^+$. Otherwise every $S_a$-orbit on this power is contained in a $J_a$-orbit, contradicting Lemma~\ref{lem:core-charts-probe}.

For every $(h,f)\in\cT_{a,b}$ one has
\begin{equation*}
    fJ_af^{-1}=J_b,\qquad fJ_a^+f^{-1}=J_b^+.
\end{equation*}
The first equality follows by composition and inversion with this arrow, and the second by transportation of orbit colors. The new groups are consequently transported even by the old arrows between different axes. Replace each table by
\begin{equation*}
    \cT_{a,b}^+=\cT_{a,b}(\{1\}\times J_a^+).
\end{equation*}
The resulting tables satisfy the same laws. The automorphisms over parent identity at $a$ are exactly $J_a^+$. The new subgroup lists follow by adjoining the indicated generators.

\textup{(2)}\enspace \emph{Lifting through inners.} Project these tables to the parent and outer chart. Apply Lemma~\ref{lem:core-above-outer} at the single-axis occurrences. All of $L$ is in the resulting homogeneous group since $L$ fixes the axes, has trivial parent and supplies only inners. For an actual representative satisfying the projected requirements, take at each axis an arrow of the enlarged table with the same parent and outer class.

This is a fiber of a supplied homomorphism. If $g$ is the representative and $(\pi(g),f_a)$ the chosen arrow to $ga$, then $\theta_a(g)^{-1} f_a$ is inner on the source. Lift the entire tuple of these inners at once to $l\in L$ using the full product $L/B$. We obtain
\begin{equation*}
    \pi(gl)=\pi(g),\qquad
    \theta_a(gl)=\theta_a(g)\theta_a(l)=f_a,
\end{equation*}
on the selected axes, so $gl$ satisfies the enlarged requirements.

Correct the projected homogeneous generators in the same way on the source side. Include $B$, lifts of the pure $J_a^+\cap S_a$ on selected axes, and lifts of all other pure factors. This is exactly the part of $L$ satisfying the homogeneous tests. The generated group maps onto the full projected answer modulo $L$ and contains its required kernel there. It therefore gives the full homogeneous answer to the enlarged tests. Apply Proposition~\ref{thm:basics-groups-operations} and Proposition~\ref{thm:basics-model-answer} for all the lifts.

\textup{(3)}\enspace \emph{Strictness and recognition.} A pure inner outside $J_a^+$ at any selected source axis violates its homogeneous source requirement. Such an inner is available in $E$ by the definition of $L/B$. To recognize the restriction inside $K$, take the original arrows with parent $1$ between source axes. Color each axis by its class under these arrows, and each point of the disjoint union of their sixth powers by its own class under the same arrows. Preserve the individual colors.

If the axis class allows a move from $a$ to $b$, fix one original arrow $(1,f)$ making that move. On the single source fiber the other colors are precisely the $J_a$-orbits. An actual chart $f'$ moving $a$ to $b$ preserves all the colors exactly when $f^{-1}f'$ fixes these individual orbits, or $f^{-1}f'\in J_a^+$.

This is precisely the enlarged kernel test, since multiplication by $J_a^+$ cannot create a parent-$1$ arrow where none existed. The axis colors exclude those missing moves. The classes are computable from table representatives and subgroup generators by orbit search. Pull back by Lemma~\ref{lem:core-series-cut} and Definition~\ref{def:core-series-state}. Thus the strict restriction can be used in Lemma~\ref{lem:core-progress-restart}.
\end{proof}
\fi

\section{Graphs of isomorphisms}\label{sec:links-diagonal}
\ifoutline\else

Next suppose two simple groups must act together. The following test from \citet[Appendix~E.3]{HJSub26} uses six letters of one action and a single letter of the other. We state it for arbitrary faithful actions since we will also need it for a pair of primitive quotients.

\begin{definition}\label{def:core-links-diagonal}
Let $S$ be a nonabelian simple group acting faithfully on a finite set $\cU$. Let $S'$ act faithfully on a finite set $Z$, and let $\varphi:S\to S'$ be a supplied isomorphism. On $\cU^6\times Z$ take the equivalence relation of lying in the same orbit of
\begin{equation*}
    D_\varphi=\{(s,\varphi(s)):s\in S\}.
\end{equation*}
This uses equality of parts of a partition. There is no fixed name for an individual part. For two charts we use the letters of the first for $\cU$ and those of the second for $Z$.
\end{definition}

\begin{lemma}\label{lem:core-links-diagonal}
The setwise stabilizer of the partition of Definition~\ref{def:core-links-diagonal} in $S\times S'$ is $D_\varphi$. If bijections on the two sets of letters transport the two simple actions by isomorphisms $\tau,\tau'$, they transport this partition to the partition for $\widetilde\varphi$ exactly when
\begin{equation*}
    \tau'\varphi=\widetilde\varphi\tau.
\end{equation*}
\end{lemma}

\begin{proof}
Any subgroup properly containing the graph contains a nonidentity pure element, by removing a graph element with the same first coordinate. Conjugating by the graph generates the whole second factor there by simplicity, and then one has the entire product. Hence the setwise stabilizer is either $D_\varphi$ or the whole product. Suppose this product preserves the partition. Its kernel on the parts contains $D_\varphi$ and is normal, so is the whole product. Indeed the graph is not normal, since conjugation on just the second factor by a nonidentity element changes it. Thus each graph orbit is a product orbit.

Choose a $z\in Z$ moved by $S'$. For a tuple $v\in\cU^6$ we have
\begin{equation*}
    D_\varphi(v,z)\cap(\cU^6\times\{z\})
                     =(\varphi^{-1}(S'_z)v)\times\{z\}.
\end{equation*}
If each graph orbit is a product orbit, the right side equals $(Sv)\times\{z\}$. The proper subgroup $\varphi^{-1}(S'_z)$ would have the same orbits on $\cU^6$ as $S$. This contradicts Lemma~\ref{lem:core-charts-probe}. Hence the stabilizer is the graph. Transporting partitions transports their stabilizers within the two simple actions and gives the equation. Conversely the equation carries one graph to the other and hence carries their orbits.
\end{proof}

We now treat isomorphisms prescribed between several axes. Within a class of related axes, the maps out of one axis must determine all the others.

\begin{definition}\label{def:core-links-links}
Take an aligned equivalence on selected axes. On the source, for every related pair $a,b$ supply a map $\varphi_{ab}:S_a\to S_b$ which is an isomorphism, with
\begin{equation*}
    \varphi_{aa}=1,\qquad
    \varphi_{bc}\varphi_{ab}=\varphi_{ac}.
\end{equation*}
Give the same data $\varphi'$ on the target. The link condition on an actual map $g$ is
\begin{equation*}
    \theta_b(g)\varphi_{ab}
     =\varphi'_{ga,gb}\theta_a(g).
\end{equation*}
A link between distinct axes is called nontrivial. No choice of a common reference between unrelated chart groups is required.
\end{definition}

\begin{lemma}\label{lem:core-links-linked}
A necessary system of consistent links with at least one nontrivial source link gives an empty answer or a proper coset in $E$, with literal recognition of the kernel when required. The computation uses retained operations and above-layer tests.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Outer classes.} Use ordered related pairs as occurrences. At each pair move allow all parents and precisely those pairs of outer classes that satisfy the link equation modulo inners. The test of two maps modulo inners is well-defined because an isomorphism carries the inner group to the inner group. Composition and inverses respect the equation.

One can list all outer pairs by Lemma~\ref{lem:core-charts-supplement}, using the full automorphism models in the two charts. To compare maps differing by an automorphism of one simple group, compute the difference there on generators and test membership in the inner group. The list is retained by Lemma~\ref{lem:core-charts-sizes}. Apply Lemma~\ref{lem:core-above-outer}. Again $L$ is contained in the resulting homogeneous group.

\textup{(2)}\enspace \emph{Inner correction.} For a projected representative keep its chart on one chosen root $a$ in each class. Prescribe at the other members $b$ the charts
\begin{equation*}
    \varphi'_{ga,gb}\theta_a(g)\varphi_{ab}^{-1}.
\end{equation*}
These differ from $\theta_b(g)$ by right inners by step 1. Correct by a single lift in $L$. To see consistency, write $f_b$ for the prescribed chart and let $b,c$ be in the same class. Then
\begin{equation*}
    f_c\varphi_{bc}
     =\varphi'_{ga,gc}\theta_a(g)\varphi_{ac}^{-1}\varphi_{bc}
     =\varphi'_{gb,gc}f_b.
\end{equation*}
Correct each homogeneous generator in the same way. In $L/B$ the allowed source kernel is the product of the diagonals in the classes, parametrized by an arbitrary inner $s$ at a root and $\varphi_{ab}(s)$ at each related $b$.

Unselected axes remain arbitrary. Lift these generators and include $B$. This gives the whole solution since all possible images modulo $L$ and the exact kernel in $L$ have been obtained. Any nonidentity pure inner at just one endpoint of a nontrivial link violates the homogeneous source link, by triviality of the center.

\textup{(3)}\enspace \emph{Kernel recognition.} For each ordered pair of distinct related axes use the partition in Definition~\ref{def:core-links-diagonal} on $\cU_a^6\times\cU_b$. Impose its transport by equality of parts on two ordered tuples with those axis roles, together with the bare equivalence. By Lemma~\ref{lem:core-links-diagonal} this imposes precisely the link equation, including for maps inducing arbitrary allowed outer automorphisms. The equality of parts is tested on fourteen chart letters. Hence these predicates have bounded arity on $X$ via Lemma~\ref{lem:core-series-cut}. Use the source predicates for the kernel in Lemma~\ref{lem:core-progress-restart}.
\end{proof}
\fi

\section{The stabilizers of the stars}\label{sec:core-exhaustion}
\ifoutline\else

We develop the star comparisons of \citet[Appendix~E.3]{HJSub26} in a form that we will be able to use also on a higher layer. A star comparison must first return its complete answer in the original axis stabilizer. In particular it may have promoted the chart into a larger quotient during the computation. To read the result we require identity on the \emph{old} parent, leaving the promoted chart free.

We ask successively whether the resulting star stabilizer realizes the full inner group, whether it still does so inside the given simple layer, and whether this requires a matching action on a different axis. Losing the projection inside the layer can produce another faithful action of the same simple group. In the remaining case we obtain independent inner corrections preserving the entire source.

\begin{definition}\label{def:core-exhaustion-task}
Let the original ordinary call have group $E$, kernel $K$, parent $H$, first nonlow layer $i$ and original query on $Y$. A comparison at $t\Ge i$ uses the \emph{same} $E,K,H$ and a retained $E$-set $V$ with two strings. It is necessary in the following sense. Every solution of the original comparison must match these strings on $V$.

As before $T_a$ is the preimage of the pure $S_a$ in $L_t$. For each $a\in I_t$ there is a star $D_a\subseteq V$, with $g D_a=D_{ga}$ for all $g\in E$. The action of $T_a$ on $V\setminus D_a$ is low. We have the full cosets, on both sides and between them, of all maps in $E$ making a prescribed axis move $a\to b$ and matching the strings on the corresponding stars. For the ordinary case take $t=i$, $V=Y$ and use Lemma~\ref{lem:core-progress-promotion}. Later comparisons will verify these hypotheses separately.

Write $A_a$ for the homogeneous stabilizer of the star string inside the original $K_a$. It is taken on the relevant side of the comparison. This group is obtained from the completed answer for the move $a\to a$ by taking its kernel over $H$. In particular a promoted chart value is allowed to vary here.
\end{definition}

Suppose the chart map of $A_a$ attains all inners but the part of $A_a$ in $L_t$ has trivial chart map. Then $A_a$ must realize the inners through other coordinates. In this case we will exhibit another set on which $S_a$ acts, constructed from positions fixed by $L_t$. We make precise which maps must respect this action.

\begin{definition}\label{def:core-exhaustion-second}
On a nonempty selection of axes $j\in I_t$ there are faithful actions of $S_j$ on retained sets $Z_j$ on the two sides. Elements of $Z_j$ are values of occurrences, each occurrence specified by $j$ and a bounded tuple of names in $\Sigma_t$ with finitely many fixed roles. In particular, distinct occurrences may give the same value. The lists include the relation on occurrences at $j$ of having equal values. Every solution of the comparison on $V$ transports these occurrences and equalities and carries the indicated simple actions by $\theta_j$.

Initially we require only the stated properties for solutions. After comparing the bare selection, occurrences and equality predicates by Lemma~\ref{lem:core-above-above}, a strict result permits the original call to restart. In the absence of such a return every element of $E$ acts between the occurrence lists and hence on the sets of values. The resulting bijection of value sets need not conjugate the given simple actions. In particular this step alone does not result in a second group homomorphism to the chart group.
\end{definition}

\begin{lemma}\label{lem:core-exhaustion-kernel}
Suppose $\theta_a(A_a)$ contains $S_a$ and $\theta_a(A_a\cap L_t)=1$. Let the axes of this type form a nonempty family aligned on both sides. On this family the construction of Definition~\ref{def:core-exhaustion-second} is possible.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The invisible subgroup.} Put $Q=\ker(K\to\Sym(\Sigma_t))$. We have $L_t\Le Q$ by Lemma~\ref{lem:core-series-cut}. The quotient $(Q\cap M_t)/L_t$ is low by Lemma~\ref{lem:core-series-depth}. Also $Q M_t/M_t$ is low. Otherwise there would be a normal step $U/N$ of a composition series above $M_t$ and inside $Q M_t$ with a high simple quotient by Lemma~\ref{lem:core-charts-sizes}.

Every element of $Q M_t$ preserves each $M_t$-orbit on $X^3$ by the first summand of $\Sigma_t$. Both $U$ and $N$ contain $M_t$ and preserve each $M_t$-orbit on $X^3$, so have the same triple orbits. This contradicts Corollary~\ref{cor:basics-triples-single} applied to $U\to U/N$. Thus $Q/L_t$ is low by extension closure.

\textup{(2)}\enspace \emph{Pass to the attained action.} The group $\theta_a(A_a\cap Q)$ is normal in $\theta_a(A_a)$, has low image by step 1 and the hypothesis on $A_a\cap L_t$, and is therefore trivial. Indeed a normal subgroup of a group between $S_a$ and its automorphism group either contains $S_a$ or centralizes it, and this centralizer is trivial. The map on $A_a$ thus descends through the induced permutation action on $\Sigma_t$.

Let $\overline A$ denote the induced group on $\Sigma_t$ and $\bar\theta_a$ the descended map. In this image put
\begin{equation*}
    P=\bar\theta_a^{-1}(S_a),\qquad N=\ker\bar\theta_a,
                 \qquad P/N\simeq S_a.
\end{equation*}
On $\Sigma_t^3$ take the $N$-orbits moved by $S_a$. There is at least one by Corollary~\ref{cor:basics-triples-single} applied to $P\to S_a$, and their set carries a faithful action by simplicity. The occurrences are exactly the triples having such a label. For example, the equality relation between two occurrences asks whether the two triples lie in the same $N$-orbit. All orbit, image and kernel computations use Proposition~\ref{thm:basics-groups-operations}.

\textup{(3)}\enspace \emph{Transport.} An actual solution on $V$ conjugates the two star stabilizers into each other, since $K$ is normal and all stars are transported. It conjugates the maps to the chart actions via its own $\theta_a$, hence also the kernels and the actions used in step 2. It therefore gives the specified transport of these second actions.
\end{proof}
\fi

\section{Relations among the axes}\label{sec:links-diagram}
\ifoutline\else

We are left with the case in which the stabilizer at each axis still gives us all the inner maps there, even after requiring identity modulo $L_t$. For each $a$, we examine its relation with each other factor $b$. A relation may appear from the stabilizer at $a$ or from the stabilizer at $b$. We need to remember both.

\begin{definition}\label{def:core-exhaustion-diagram}
Suppose $\theta_a(A_a\cap L_t)=S_a$ for every $a$. Write $\overline A_a$ for the image of $A_a\cap L_t$ in $L_t/B_t$. For $b\ne a$ include an arrow $a\to b$ with value $\varphi:S_a\to S_b$ if the projection of $\overline A_a$ on these two coordinates is the graph of an isomorphism $\varphi$. Include also its inverse in the other direction, recording for each arrow whether it was taken directly or obtained by inversion. Include the identity loop at every axis. This is the initial diagram. A solution on $V$ transports its endpoints and carries each value by
\begin{equation*}
    \varphi\longmapsto
     \theta_b(g)\varphi\theta_a(g)^{-1}.
\end{equation*}
The graph test uses the orders, kernels and images of the two coordinate projections and gives the map on generators by lifting. Thus it requires no search through all isomorphisms.
\end{definition}

For example, suppose the arrows along the sides of a quadrilateral are specified, but there is no arrow on either diagonal. There are two paths of length two between opposite vertices. If the two maps agree, we may supply that diagonal. If they disagree, their discrepancy is a nonidentity automorphism attached to the starting vertex. The advantage of adding many diagonals at once is that we can always express the first disagreement with at most four vertices.

\begin{lemma}\label{lem:core-exhaustion-square}
If the initial diagram has an arrow between distinct axes, one can obtain a necessary strict restriction of the original group, show that there is no solution, or construct second actions. The work uses retained group operations, compact and occupied comparisons, and above-layer tests.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Parallel paths.} If there are two arrows with the same endpoints, test equality of their values. An initial disagreement yields a closed walk of length two with nonidentity value. With no disagreement keep a single value per ordered pair. At each subsequent step form all two-step compositions, retaining old arrows by using the identity loops.

Inverses are automatically present since the reverse of a two-step path is again such a path. If two proposed paths $a\to b$ have different values $f,g$, following the first and reversing the second gives a closed walk with value $g^{-1}f\ne1$. Its length is at most four in the diagram \emph{before} this squaring. Use this preceding diagram. If no disagreement occurs, keep the extended diagram with unique values. A strict support increase adds an ordered pair, so there are at most $|I_t|^2$ such steps.

The presence of a disagreement and the stopping round are preserved by every solution. If these tests disagree on the two sides the comparison has no solution. If support and values have stabilized without disagreement, the filled pairs give an equivalence with coherent isomorphisms by the composition rule. Compare its support by Lemma~\ref{lem:core-above-above}, and then use Lemma~\ref{lem:core-links-linked}. This gives a strict restriction or failure. Even when every ordered pair was already present initially, compare the two-step values before declaring the diagram consistent.

\textup{(2)}\enspace \emph{Short walks.} In the disagreement case take all closed walks of lengths one through four with nonidentity value at each base axis $j$, in the diagram specified in step 1. Their distinct values form a set $Z_j$ of automorphisms of $S_j$. At least one set is nonempty. A walk needs at most four axis names with a bounded number of direction labels at initial parallel arrows.

At later steps the endpoints suffice since values at that step are unique. No expansion of a previously composed path is used as a new tuple. Compare occurrence membership, nonempty axes and equality of values at each base as bare predicates on $\Sigma_t$ by Lemma~\ref{lem:core-above-above}. All tests are necessary since a genuine solution carries these values by conjugation by $\theta_j(g)$.

\textup{(3)}\enspace \emph{Conjugation on values.} For each possible move between such axes compute the full set of maps in the common chart group $F$ conjugating their two sets of values to each other. To do this use a retained faithful permutation representation of $\Aut(S)$ from Lemma~\ref{lem:core-charts-supplement}, starting with a chart letter. Each value is an explicit permutation there, so its graph is a string on the square.

Equality of two values after conjugation is exactly transport of their graphs under the diagonal action of $F$. Apply Proposition~\ref{thm:core-retained-ordinary} to get the pair tables with all automorphisms. Represent each conjugacy class encountered by one reference value, its stabilizer and the actual arrows to the listed values. Apply Lemma~\ref{lem:core-auxiliary-occupied} to the two lists of such labels with multiplicity one per distinct value. This returns the stated full sets of chart maps. No enumeration of a whole conjugacy class in $F$ is used.

These sets of maps have the table laws, and can be used with the unrestricted parent $H$ by taking the direct product with $H$ at every nonempty entry. Compare the status that the homogeneous chart subgroup contains $S_j$ by Lemma~\ref{lem:core-above-above}. If the status fails at any axis, use Lemma~\ref{lem:core-links-deficient} on the failing family. Otherwise each $Z_j$ carries the conjugation action of $S_j$.

It is faithful because a nonidentity automorphism cannot centralize the whole inner group, and the inner group is simple. This gives Definition~\ref{def:core-exhaustion-second}. All the tests in the proof give the original necessary restrictions, since actual solutions transport the full diagram at each step.
\end{proof}

It remains to consider the possibility that no pair gives a relation. We will use the following observation. For a subgroup of a product mapping onto a nonabelian simple group, the kernels of individual projections have either full or trivial image. If several have full image, their intersection still has full image, by the commutator argument of Lemma~\ref{lem:core-series-packing}.

\begin{lemma}\label{lem:core-exhaustion-pure}
If the only initial arrows are identity loops then one can compute a subgroup $P\Le L_t$ preserving the entire source string on $V$ and mapping onto $L_t/B_t$. A set of generating lifts can be taken separately in the groups $T_a$.
\end{lemma}

\begin{proof}
Process the axes by decreasing $|S_a|$. Suppose all strictly larger factors already have pure lifts preserving the whole source string. Put $U=\overline A_a$ and write $p_b$ for the projection on $S_b$. In particular $p_a(U)=S_a$. We claim that
\begin{equation*}
           p_a(\ker(p_b|_U))=S_a\qquad(b\ne a).
\end{equation*}
If $|S_b|>|S_a|$, then $U$ contains pure $S_b$ by induction. Indeed the lifts just obtained lie in $L_t$, fix all axes and preserve the string on the star at $a$. Multiplication by such an element thus clears any $b$-coordinate without affecting the $a$-coordinate.

If $|S_b|\Le|S_a|$, the image on the left is normal in $S_a$. If trivial, $p_a$ would factor through $p_b$ on $U$, giving a surjection $p_b(U)\to S_a$. The orders force $p_b(U)=S_b$ and the surjection to be an isomorphism. The pair projection of $U$ would then be the graph of its inverse, an arrow from $a$ to $b$. This proves the claim.

Intersect all these kernels in $U$. Their iterated commutator still projects onto $S_a$ by perfectness, and is contained in their intersection by normality. Thus pure $S_a$ lies in $U$. With no other axes the assertion follows from $p_a(U)=S_a$ directly.

Consequently $A_a\cap T_a$ maps onto $S_a$. Its kernel on $V\setminus D_a$ still maps onto $S_a$. Otherwise the image of this kernel would be trivial, by normality, making $S_a$ a quotient of the off-star image, which is low by Definition~\ref{def:core-exhaustion-task}. This last kernel preserves the string on the star and acts identically elsewhere, completing the induction.

Generate $P$ from these last kernels over the axes. They are computed inside actual groups by taking permutation kernels and preimages under the given coordinate maps. Their images generate the required product.
\end{proof}

We collect the alternatives. We call a subgroup such as $P$ in the preceding lemma a group of \emph{source correctors}. Right multiplication by any element of this group keeps the two strings matched.

\begin{proposition}\label{thm:core-exhaustion-alternatives}
From the completed star comparisons one obtains failure, a necessary strict restart of the original ordinary comparison, a nonempty family of second actions, or full source correctors $P$ as in Lemma~\ref{lem:core-exhaustion-pure}. The procedures use a fixed polynomial number of retained tests and advanced calls. A restart is on the group of the ordinary caller even when $t>i$.
\end{proposition}

\begin{proof}
Take the pair tables of the completed star comparisons and project to $(\pi,\theta_a)$, retaining the named axis move. They satisfy the table laws because successive restrictions on a star compose on that same transported star, and inverses transport in the opposite direction. The homogeneous image over parent identity at $a$ is exactly $\theta_a(A_a)$. Compare the status of containing $S_a$ by Lemma~\ref{lem:core-above-above}. If the status is negative at some axes after alignment, use Lemma~\ref{lem:core-links-deficient} on that family.

Now $\theta_a(A_a\cap L_t)$ is a normal subgroup of $\theta_a(A_a)$ inside $S_a$, hence trivial or $S_a$. Align this status in the same way. If any is trivial use Lemma~\ref{lem:core-exhaustion-kernel}. Otherwise construct the diagram of Definition~\ref{def:core-exhaustion-diagram} and apply Lemma~\ref{lem:core-exhaustion-square} when there are nontrivial arrows.

The presence of such an arrow is itself invariant under solutions, so a discrepancy implies failure. With none use Lemma~\ref{lem:core-exhaustion-pure}. If there are no axes we may take the trivial group of correctors. Every strict outcome used the entire allowed $E$ for a necessary condition. In particular no subgroup used only to compute a star stabilizer has been substituted for $E$.
\end{proof}
\fi

\section{A simple group in two faithful actions}\label{sec:core-second}
\ifoutline\else

We now turn to a second action. The aim is to compare the isomorphisms of simple groups coming from this action with those coming from the original charts. To this end \citet[Appendix~E.4]{HJSub26} use the partition into orbits on forty-tuples. We use seven entries and the graph of an isomorphism from Lemma~\ref{lem:core-links-diagonal}. This works for any two faithful actions of nonabelian simple groups, with no size hypothesis.

On one primitive quotient we can read off the simple group as a socle. On two primitive quotients we can also read off the identification of the two copies of the group, from six entries in one quotient and one in the other. For the actual computation we will take common refinements of partitions of the given sets of letters.

\begin{definition}\label{def:core-second-partition}
Write $r$ for the layer producing second actions. For each selected $j\in I_r$ take both the equality of values on its occurrences and the relation on two ordered lists of seven occurrences saying that their value tuples are in the same $S_j$-orbit on $Z_j^7$. The relation on two tuples thus takes fourteen occurrences, with repetitions allowed. These are predicates on bounded tuples in $\Sigma_r$ with their specified roles. They do not assign a fixed name to an orbit part. All second-action tests may be restricted to an aligned nonempty subset of axes.
\end{definition}

\begin{lemma}\label{lem:core-second-intrinsic}
Let $S,S'$ be nonabelian simple groups acting faithfully on finite sets $Z,Z'$. Suppose $f:Z\to Z'$ is a bijection taking the partition of $Z^7$ into $S$-orbits to the partition of $(Z')^7$ into $S'$-orbits. Then $f$ induces an isomorphism
\begin{equation*}
                     \beta(f):S\longrightarrow S'.
\end{equation*}
These isomorphisms respect composition. If $f$ conjugates the given simple actions, it induces this conjugation.

For a generated group of such bijections or a supplied table of them with the map laws, one can compute quotient sets $Z^*$ of the sets of letters, in polynomial time in the input actions and lists. The simple groups still act faithfully on them and the given bijections implement their induced isomorphisms there. The quotient sets may depend on the family, but the isomorphism induced by $f$ depends only on $f$ and the two actions.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One primitive quotient.} Transport the source group to $Z'$ and put
\begin{equation*}
              T=fSf^{-1},\qquad G=\langle T,S'\rangle.
\end{equation*}
The groups $T$ and $S'$ have exactly the same orbits on $(Z')^7$. Indeed the orbit of $T$ on a tuple is the image of the source orbit and hence is a part of the target partition. Thus $G$ too has these orbits, also on shorter tuples by repetition. In particular the three groups have the same orbits on $Z'$ and on each such orbit the same invariant equivalences, since these are unions of pair orbits.

On any nonsingleton orbit choose a maximal proper invariant equivalence, and let $\Delta$ be the set of its blocks. Both $T$ and $S'$ act faithfully on $\Delta$, since the actions are nontrivial and the groups simple. All three actions on $\Delta$ are primitive and have the same orbits on $\Delta^6$, by taking representatives. Twice applying Lemma~\ref{lem:basics-primitive-closure} gives
\begin{equation*}
                 T^\Delta=\soc(G^\Delta)=(S')^\Delta .
\end{equation*}
Therefore for each $s\in S$ there is a unique $s'\in S'$ inducing the same permutation of $\Delta$ as $fsf^{-1}$. This gives an isomorphism from $S$ to $S'$.

\textup{(2)}\enspace \emph{Two primitive quotients.} Choose another such quotient $\Lambda$, on the same orbit or a different one. The simultaneous images of $T$ and $S'$ in $(S')^\Delta\times(S')^\Lambda$ are graphs of isomorphisms. They have the same orbits on $\Delta^6\times\Lambda$. To see this, take six representatives of blocks of $\Delta$ and one of a block of $\Lambda$ and use equality of the orbits on seven entries, then project in the indicated coordinates.

By Lemma~\ref{lem:core-links-diagonal}, the stabilizer of this partition inside this product is each of these two graphs. Hence the graphs agree. In particular $fsf^{-1}$ and $s'$ agree on $\Lambda$ whenever they agree on $\Delta$. This proves independence of the choice of primitive quotient.

Write $\beta(f)(s)=s'$. In a composition, choose a primitive quotient at the first object and transport it by the two bijections in succession. Such quotients are transported by part 1, so uniqueness on the final quotient proves the composition law. The same uniqueness proves the assertion about actual conjugation.

\textup{(3)}\enspace \emph{A common refinement.} At each object choose a primitive quotient of one nonsingleton orbit, possible by faithfulness. Extend its partition to the entire set of letters by making the complement of that orbit a single additional part if nonempty. The simple group preserves this partition and acts faithfully on its parts.

For each generating bijection and its inverse, refine the partition at the destination by the image of the partition at the source. Repeat until there is no change. A strict refinement increases the total number of parts, bounded by the sum of the sizes of the given sets. Every partition obtained is a common refinement of extended primitive partitions since the generating maps transport these partitions. Here we only keep the current partition on the letters. We need no enumeration of all the primitive quotients.

On termination every supplied arrow transports the resulting partitions, by using both directions of the refinement. Take their sets of parts for $Z^*$. The simple actions still preserve these partitions and are faithful on their parts, since the initial partitions were coarser and already gave faithful actions.

For an arrow $f$ and $s\in S$, the permutations $fsf^{-1}$ and $\beta(f)(s)$ agree on the parts of every extended primitive partition at the destination, by part 2 and invariance of the complementary part. They therefore agree on the parts of the common refinement, each such part being an intersection of parts. Thus $f$ on the quotients implements $\beta(f)$. Compute this isomorphism on generators by constructive membership in the faithful simple image on the destination quotient. This and the initial primitive quotients use the polynomial operations of Proposition~\ref{thm:basics-groups-operations}.
\end{proof}
\fi

\section{The equation between the two actions}\label{sec:links-equation}
\ifoutline\else

The preceding lemma gives a second way to map one simple group to another. For an actual solution both maps come from the same permutation. We express this agreement in the coordinates of the source. A fixed change of identification at each target axis then appears in the equation.

\begin{definition}\label{def:core-second-equation}
For a successful partition test leaving the full group we use the following data. We have a nonempty invariant index set $J\subseteq I_r$ and maps
\begin{equation*}
    \theta_j(g),\beta_j(g):S_j\longrightarrow S_{gj}
              \qquad(g\in E,\ j\in J),
\end{equation*}
with the composition laws of chart maps. The second family is implemented on the source quotients $Z_j^*$ and is trivial on $L_r$. Thus a change of the form $g\mapsto gl$ with $l\in L_r$ can change the first map by an arbitrary right inner at each axis without changing the second one. For fixed $c_j\in\Aut(S_j)$ the equation at each selected index is
\begin{equation}\label{eq:links-two-actions}
    \theta_j(g)=c_{gj}\,\beta_j(g).
\end{equation}
For a source automorphism the relative equation uses $c=1$. The $c_j$ need not belong to the actual chart subgroups $F$.
\end{definition}

\begin{lemma}\label{lem:core-second-setup}
Given the second actions, one can obtain failure or a strict restriction of the original comparison, or construct the data of Definition~\ref{def:core-second-equation} with every original solution satisfying the equation. If any $\beta_j(K_j)$ misses $S_j$, a necessary proper restriction or failure can be obtained directly.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Alignment.} The predicates of Definition~\ref{def:core-second-partition} can be computed by enumerating the bounded tuple sets and traversing the simple orbits. Any solution on the current string set $V$ transports them. Use Lemma~\ref{lem:core-above-above} on these bare predicates, taking the strict exit of Lemma~\ref{lem:core-progress-restart} when applicable. If the full group remains, every $g\in E$ transports the lists between either copy of the aligned data.

The simple groups at corresponding indices are isomorphic by $\theta$. The eligible map tables on the sets of values are given by actual axis moves in $E$ and the occurrence action. One actual reference move per connected object, with the stabilizer action there computed on generators, supplies the tables for Lemma~\ref{lem:core-second-intrinsic}. The quotient values $Z_j^*$ are decoded by the same occurrences, followed by the computed quotient map. Their equivalence is equivariant under the current group.

In the common comparison group one can use the identity map of the occurrences to identify source and target partitions. Let $c_j$ be its induced isomorphism on the two simple groups at $j$ from Lemma~\ref{lem:core-second-intrinsic}, in the common chart. The group maps $\beta_j(g)$ on the source are the induced isomorphisms for the source occurrence action under $g$.

They are trivial on $L_r$ because that group fixes $\Sigma_r$ pointwise by Lemma~\ref{lem:core-series-cut}. For a solution the cross-map between the two sets of values also implements $\theta_j(g)$, by Definition~\ref{def:core-exhaustion-second}. By composition in Lemma~\ref{lem:core-second-intrinsic} this gives precisely \eqref{eq:links-two-actions}, with $c_{gj}$ acting after $\beta_j(g)$.

Equivalently, for each source index $b$ of an actual diagram identification $e$ put
\begin{equation*}
    c_b=\theta_b(e)^{-1}\beta_b(e),
\end{equation*}
where $\beta_b(e)$ uses the cross identification. For the candidate $eg$ take $b=gj$ and cancel $\theta_{gj}(e)$ on the left to obtain \eqref{eq:links-two-actions}. We use the identity as above when the common action is already aligned.

\textup{(2)}\enspace \emph{A deficient second projection.} The status of $\beta_j(K_j)$ containing $S_j$ is invariant under $E$ by normality and the composition law. On the failing indices construct tables as follows. Use superscripts $0,1$ for source and target and put $c_j^0=1$, $c_j^1=c_j$. For a move $j\to l$ from copy $v$ to copy $w$ intersect the two cosets
\begin{equation*}
    \{(\pi(g),\theta_j(g)):g\in E,\ gj=l\},\qquad \{(\pi(g),c_l^w\beta_j(g)(c_j^v)^{-1}):g\in E,\ gj=l\}.
\end{equation*}
These are projections of the actual axis coset, with a fixed left and right translation for the second. Before intersection they each satisfy the table laws, so the intersections do also. Compute them by Corollary~\ref{cor:core-retained-diagonal} on the disjoint parent and full automorphism charts, the latter given by Lemma~\ref{lem:core-charts-supplement}. Both orders and degrees are compact, with a single chart added to the parent for this test.

In these two sets we take images separately. An element of the intersection may come from two different members of $E$. Necessity suffices here. An actual solution supplies the very same lift in both sets. The intersections lie in $H\times F$ and their homogeneous projections over $1$ in $H$ are contained in conjugates of the deficient $\beta_j(K_j)$. Thus Lemma~\ref{lem:core-links-deficient} applies to the failing indices.
\end{proof}

We have now dealt with any failure of the second action to contain the inner group. Next pass to outer automorphisms. We want to test \eqref{eq:links-two-actions} modulo the inner group even on a single invariant subfamily of the indices. Although the outer group is small, the induced action on the indices can still be large.

\begin{definition}\label{def:core-second-tags}
On any nonempty invariant selection $J'\subseteq J$, take the disjoint family of tags
\begin{equation*}
    (j,z),\qquad j\in J',\quad z\in\Out(S_j).
\end{equation*}
Use the common reference charts on the axis orbits and write $[f]$ for the outer class of an isomorphism in these coordinates. The action is
\begin{equation}\label{eq:links-tags}
    g(j,z)=\bigl(gj,[\theta_j(g)]z[\beta_j(g)]^{-1}\bigr).
\end{equation}
On each fiber mark $1$ in the source and $[c_j]$ in the target. The test is transport of these marks. This is a genuine action by the composition laws, using retained positions by Lemma~\ref{lem:core-charts-supplement} and Lemma~\ref{lem:core-charts-sizes}.
\end{definition}

\begin{lemma}\label{lem:core-second-lift}
From the full transporter in $E$ for the marked tags of Definition~\ref{def:core-second-tags} one obtains failure or a necessary proper restriction of the original comparison with literal recognition of its kernel when applicable.
\end{lemma}

\begin{proof}
By \eqref{eq:links-tags}, transport of $1$ to $[c_{gj}]$ is precisely \eqref{eq:links-two-actions} modulo inners. The source group preserving the marks contains $L_r$. For an actual success $g$ we have
\begin{equation*}
    \theta_j(g)^{-1}c_{gj}\beta_j(g)\in\Inn(S_j)\qquad(j\in J').
\end{equation*}
Choose a simultaneous right correction in $L_r$ inducing these inners, arbitrary at the unselected axes. The $\beta$ images of the correction are all trivial. For this $l\in L_r$ and $j\in J'$ we have
\begin{equation*}
    \theta_j(gl)=\theta_j(g)\theta_j(l)
                 =c_{gj}\beta_j(g)=c_{glj}\beta_j(gl).
\end{equation*}
The same prescription corrects the source generators with all $c_j=1$.

Include $B_r$ and lifts of every unselected pure factor. This is the whole subgroup of $L_r$ satisfying the homogeneous equation. As all projected solutions lift modulo $L_r$, these generators and the corrected representative give the full equation coset. It is proper since a nonidentity pure inner at a selected axis violates the homogeneous equation.

In a literal comparison take the partition relation of Definition~\ref{def:core-links-diagonal} on $\cU_j^6\times Z_j^*$ with the identity isomorphism between the two copies of $S_j$. Their actions are faithful by Lemma~\ref{lem:core-series-cut} and Lemma~\ref{lem:core-second-intrinsic}. By Lemma~\ref{lem:core-links-diagonal} preserving this family of relations gives exactly the homogeneous equation on the selected axes.

Occurrences of quotient values are decoded by bounded tuples on $\Sigma_r$ and hence on $X$. The predicates use only a bounded number of these tuples, so the pullback in Definition~\ref{def:core-series-state} supplies the required recognition. Restore the original allowed maps as in Lemma~\ref{lem:core-progress-restart}.
\end{proof}
\fi

\section{Control by a later factor}\label{sec:core-controllers}
\ifoutline\else

In the situation of \eqref{eq:links-tags} we have a comparison on small sets of outer classes with the indices subject to a large permutation group. Following \citet[Appendix~E.5]{HJSub26}, we find for each index where the second action first acquires the whole inner group. This must happen in a strictly later layer, through one specific axis. We can then group the tags by these later axes and compare a temporary string. A necessary restriction obtained in this way always refers to the original group.

\begin{definition}\label{def:core-controllers-controller}
Take \eqref{eq:links-two-actions} at $r$ with $S_j\Le\beta_j(K_j)$ on the selected axes. For $j$ let
\begin{equation*}
    t(j)=\min\{t:\beta_j(M_t\cap K_j)\supseteq S_j\}.
\end{equation*}
This exists since $M_d=K$. It is invariant under the $E$-action on indices by normality of the $M_t$, normality of $K$ and the composition laws for $\beta$. For the outer equation use all indices $J'$ at one common such $t$, for example the least value present. Use the tags for $J'$ as the new string domain $V$, with the indicator functions of the source and target marks as the two strings.
\end{definition}

\begin{lemma}\label{lem:core-controllers-unique}
One has $t>r$ and, for $j\in J'$,
\begin{equation*}
    \beta_j(B_t\cap K_j)=1,\qquad
    \beta_j(L_t\cap K_j)\supseteq S_j.
\end{equation*}
Write $U=L_t\cap K_j$ and let $p_a$ be the projection of $L_t$ to $S_a$. There is a unique axis $a=a(j)\in I_t$ such that $\beta_j|_U$ factors through $U\to p_a(U)$. We say that $a$ controls $j$. The assignment is equivariant under $E$. With
\begin{equation*}
    R_a=K_a\cap\ker\theta_a,
\end{equation*}
one has $\beta_j(R_a\cap K_j)=1$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The first layer.} All images in the definition are normal in $\beta_j(K_j)$. They are trivial or contain $S_j$, by the trivial centralizer of $S_j$ in its automorphism group. Since $L_r$ fixes the occurrences giving $\beta$ and $M_r/L_r$ is low by Lemma~\ref{lem:core-series-depth}, the image at $r$ is trivial.

This gives $t>r$. The images at $M_{t-1}$, then $B_t$, are trivial after intersecting with $K_j$. For the second assertion use the low quotient $B_t/M_{t-1}$ and the same normality. If the image at $L_t$ were trivial, the image at $M_t$ would come from a section of the low quotient $M_t/L_t$, a contradiction.

\textup{(2)}\enspace \emph{One coordinate.} Each $U\cap\ker p_a$ is normal in $U$ and has normal image in $\beta_j(U)$, so again a trivial image or one containing $S_j$. If all contained $S_j$, their iterated commutator would still have image containing it by perfection. The commutator lies in their intersection $B_t\cap K_j$, impossible by step 1. At least one coordinate therefore suffices.

If distinct $a,b$ sufficed, there would be surjections $f_a:p_a(U)\to\beta_j(U)$ and $f_b:p_b(U)\to\beta_j(U)$. The joint projection would lie in
\begin{equation*}
    \{(v,w)\in p_a(U)\times p_b(U): f_a(v)=f_b(w)\}.
\end{equation*}
For each $v$ the fraction of $w$ satisfying this equation is $1/|\beta_j(U)|$. Therefore
\begin{equation*}
    [L_t:U]\ \Ge\ |\beta_j(U)|\ \Ge\ |S_j|\ >\ |I_r|.
\end{equation*}
Here the first inequality uses surjectivity of $L_t$ to $S_a\times S_b$ and the last uses Lemma~\ref{lem:core-charts-sizes}. On the other hand $[L_t:U]$ is the orbit size of $j$ under $L_t$. This proves uniqueness.

\textup{(3)}\enspace \emph{Stabilizers.} Conjugating the factorization transports its coordinate, proving equivariance. In particular $K_j$ fixes $a$. For $g\in R_a\cap K_j$ all commutators with $U$ lie in $U$ and have trivial $p_a$ by the definition of $\theta_a$. Indeed conjugation by $g$ induces the identity on the factor $S_a$. Hence $\beta_j(g)$ centralizes $\beta_j(U)$, which contains $S_j$, so it is trivial. All tests in the proof use projections, generator images and kernels of Proposition~\ref{thm:basics-groups-operations}.
\end{proof}

Several indices can be controlled by the same axis. If the group $R_a$ can move one of them to another, we can already enforce a link on the earlier layer.

\begin{lemma}\label{lem:core-controllers-moves}
If some $R_a$ moves a $j$ with $a(j)=a$, a necessary strict restriction of the original comparison or a failure follows at the earlier layer $r$. Otherwise $R_a$ fixes all the indices with this control and acts there with trivial $\beta$. In particular $B_t$ then fixes all of $J'$ with trivial $\beta$.
\end{lemma}

\begin{proof}
On the indices assigned to $a$ take the orbits of $R_a$. This group is normal in $E_a$, and all such groups are transported by $E$. Thus the resulting partition is invariant under $E$. Within an orbit set $\varphi_{jl}=\beta_j(h)$ for any $h\in R_a$ carrying $j$ to $l$. By Lemma~\ref{lem:core-controllers-unique} two choices differ on the right by an element with trivial image, so the link is well-defined. The composition law gives consistency.

The source links obey $\varphi_{gj,gl}=\beta_l(g)\varphi_{jl}\beta_j(g)^{-1}$ for $g\in E$, by conjugation of the indicated moves. Define target links by $\varphi'_{jl}=c_l\varphi_{jl}c_j^{-1}$. Every solution of \eqref{eq:links-two-actions} therefore satisfies
\begin{equation*}
    \theta_l(g)\varphi_{jl}
          =\varphi'_{gj,gl}\theta_j(g).
\end{equation*}
A nontrivial orbit gives a strict restriction or failure by Lemma~\ref{lem:core-links-linked}. If all these orbits are singletons, use Lemma~\ref{lem:core-controllers-unique} and the inclusion $B_t\Le R_a$ for every $a$.
\end{proof}
\fi

\section{The comparison of the outer classes}\label{sec:links-temporary}
\ifoutline\else

Suppose then that the group fixing the parent, the axis and the whole chart at $a$ fixes individually all indices controlled by $a$. We can compare the corresponding tags by adding just that chart to the parent. The star now belongs to the later layer $t$, though the tags themselves come from the earlier layer $r$.

\begin{definition}\label{def:core-controllers-temporary}
In the case with no movement in Lemma~\ref{lem:core-controllers-moves}, let $D_a$ be the set of all tags $(j,z)$ with $a(j)=a$, for every axis of $I_t$. On the domain $V$ of Definition~\ref{def:core-controllers-controller}, both homogeneous comparisons and the cross-comparison use the action \eqref{eq:links-tags}. The charts for the tag fibers are at $r$, while the axes indexing the stars are at $t>r$.
\end{definition}

\begin{lemma}\label{lem:core-controllers-direct}
The stars are transported by $E$, and $T_a$ has low image off $D_a$. A prescribed star comparison reduces to one comparison with low kernel in the format of Definition~\ref{def:core-series-state}, with at most one chart added to the compact parent. The complete answer lifts to the original allowed maps for the prescribed axis move. The literal case uses only bounded-arity tests and decoders on $X$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Off the star.} Equivariance is Lemma~\ref{lem:core-controllers-unique}. If $b\ne a$ then $T_a\Le R_b$, since its image at $b$ is trivial in $L_t/B_t$. Thus off its star $T_a$ fixes the indices and has trivial $\beta$ there by Lemma~\ref{lem:core-controllers-moves}. The remaining action belongs to a direct product of outer groups by \eqref{eq:links-tags}. This is low, since the outer groups are solvable by Lemma~\ref{lem:basics-classical-outer}.

\textup{(2)}\enspace \emph{Promote and cut.} Require the prescribed axis move by an actual transporter in $E$, and translate the target once. An empty star requires only this test. Otherwise use $E_a$ with kernel $R_a$ and parent the attained image under $(\pi,\theta_a)$. As in Lemma~\ref{lem:core-progress-promotion}, this is compact with one additional chart and has the literal kernel recognition when required. Its kernel fixes the indices of the star with trivial $\beta$ by Lemma~\ref{lem:core-controllers-moves}. Its action on the star is consequently low.

For literal decoders impose the chart cut at $r$ in this group, using the earlier fixed charts. Indeed
\begin{equation*}
    L_r\Le B_t\Le R_a ,
\end{equation*}
so all chart corrections at $r$ are available. They fix the promoted parent and act trivially on the tags by \eqref{eq:links-tags}, as their earlier chart images are inner and $\beta$ is trivial there. Thus the full joint image on parent and star is preserved. This single cut suffices for the decoders. In the remaining kernel, decoding the axis $j$ and an ordered base for the supplement $W_j$ on $\cU_j$ forces the stabilizer of the decoding tuple to fix its chart and hence every tag there. Use Lemma~\ref{lem:interfaces-records-bases}, Lemma~\ref{lem:core-series-cut} and the orbit decoders of Definition~\ref{def:core-series-state}.

\textup{(3)}\enspace \emph{A low kernel.} Apply Lemma~\ref{lem:core-series-invisible} to the obtained state on this star. It preserves the whole joint image and obtains a low kernel. In a generated input one can use this step directly without needing the preceding chart decoder. A subgroup restriction preserves the already valid decoders.

Compare in the low-kernel state. Take the full preimage in the prescribed-axis stabilizer $E_a$ under the joint action on the promoted parent and $D_a$, using its kernel in $E_a$ before the cuts. Then restore the axis transporter. This yields the exact star comparisons required in Definition~\ref{def:core-exhaustion-task}.
\end{proof}

The preceding lemma works on one prescribed star. When we have independent correctors we can also recover the whole group of maps transporting the marks. We give this argument together with the one for ordinary stars. In both cases we first cut the layer with the correctors. Only for the temporary problem will we then have to cut earlier layers.

\begin{lemma}\label{lem:core-controllers-normalize}
Suppose the alternatives at layer $t$ give source correctors $P\Le L_t$, preserving the source string on $V$ and mapping onto $L_t/B_t$. In the ordinary case $t=i$, or in the temporary case of Definition~\ref{def:core-controllers-temporary}, one advanced ordinary comparison per direction suffices to recover the exact coset for the current string on $V$ in $E$. A low-kernel state is allowed for this call.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Cut at $t$.} Let $E^{(0)}$ be the chart restriction at $t$. We have $E=E^{(0)}P$. Indeed correction on the right into the prescribed supplements uses arbitrary inners at $t$ and these are supplied by $P$. Thus if $\cS$ is the transporter of the source string to the target,
\begin{equation*}
    \cS=(\cS\cap E^{(0)})P.
\end{equation*}
The same holds for the source stabilizer. On return adjoin generators of $P$ to those of the computed source stabilizer. No normality of $P$ in $E$ is needed. This step preserves every solution up to designated source corrections and does not require $L_t$ to act trivially on the string domain.

\textup{(2)}\enspace \emph{Ordinary query.} When $t=i$, the cut at $t$ makes the restriction of $M_i$ low, since $B_i$ is low by Lemma~\ref{lem:core-progress-orbit}, the simple product has been cut to small supplements, and $M_i/L_i$ is low. The original decoders still apply. Use the advanced call directly in $E^{(0)}$.

\textup{(3)}\enspace \emph{Earlier cuts for a temporary query.} Now $t>r\Ge i$. Inside $E^{(0)}$ impose the chart cuts at $s<t$ in ascending order, retaining the original layer data. All $L_s$ for $s<t$ are in $B_t$ and hence satisfy the first cut at $t$. On the tags $B_t$ fixes each index with trivial $\beta$ by Lemma~\ref{lem:core-controllers-moves}, so acts through a low product of outer groups. It fixes the parent.

Just before the cut at $s$, the intersection of the current group with $L_s$ still maps onto $L_s/B_s$. Indeed any earlier corrections at $v<s$ are available by induction and are inside $B_s$. For each $l\in L_s$ one can first bring $l$ into the cut at the least index by right multiplication from that layer, then bring the result into the next cut by a correction satisfying all previous cuts. At each stage this does not change $l B_s$. In this intersection take the kernel on the tags and parent as in Lemma~\ref{lem:interfaces-paths-transport}. Its projection to $L_s/B_s$ is normal with low quotient, because the lost tag image is low.

More explicitly, if $U$ denotes this intersection, $N$ its joint kernel on tags and parent, and $p:U\to L_s/B_s$ the attained projection, then
\begin{equation*}
    U/N\twoheadrightarrow (L_s/B_s)/p(N).
\end{equation*}
The left side is low. Every nontrivial quotient of the high simple product contains a high factor, so $p(N)=L_s/B_s$. Consequently the cut can be corrected using elements invisible to both tags and parent. It preserves their full joint image. The generating procedure of Lemma~\ref{lem:core-series-cut} is applicable at each step, since the correcting product is attained.

The final restricted kernel intersects $M_t$ in a low subgroup by the interval argument of Lemma~\ref{lem:core-series-cut}. In a literal call, for a tag $(j,z)$ use tuples decoding $a=a(j)$ and $j$ and short bases in both $\cU_a$ and $\cU_j$. An element of the restricted kernel fixing this tuple has $\theta_a=1$, hence belongs to $R_a$. It fixes $j$ with $\beta_j=1$. Also $\theta_j=1$ by the earlier base, so the tag is fixed. This supplies the bounded decoders.

\textup{(4)}\enspace \emph{Return.} In the temporary case compare the tags by the advanced call and take the entire preimage in $E^{(0)}$ under the joint action. In both cases restore the source correctors by step 1. If complete answers for the two strings are required independently, run the same calculations on their respective sides, obtaining target correctors by the homogeneous argument of Lemma~\ref{lem:core-exhaustion-pure} whenever needed. In particular the absence of arrows on a side is checked in Proposition~\ref{thm:core-exhaustion-alternatives}.
\end{proof}
\fi

\section{The recursion on stars}\label{sec:core-stars}
\ifoutline\else

We can now assemble the recursion of \citet[Appendix~E.3--E.5]{HJSub26} and estimate its cost as in their Appendix~E.6. Its endpoints are comparisons with a low kernel. One format has a literal description and the other permits a group specified only on generators.

Three types of calls must be distinguished when counting the work.
\begin{itemize}[leftmargin=1.8em]
\item A \emph{restart} uses a proper subgroup and the same query. It has just one continuation.
\item An \emph{advance} is a new ordinary comparison that increases the first nonlow index, decreases the orbit weight at that index, or reaches a low kernel.
\item A \emph{temporary comparison} tests tags for an outer equation. Its layers increase strictly within one attempt. Individual temporary stars go directly to low-kernel calls. Before using a full tag comparison to restart, we restore the inner corrections and obtain the recognition needed in the literal case.
\end{itemize}

\begin{definition}\label{def:core-stars-terminals}
Use the thresholds of Definition~\ref{def:basics-model-cuts} and a fixed retained coefficient $A\Ge1$. The input has $E_0=K_0$ given on a faithful set $X$ of size at most $2^{Ak}$. It has the alternating bound. The string domain is a supplied $E_0$-set $Y$ of size at most $2^{Ak}$. Use the comparison convention of Definition~\ref{def:basics-model-transport}, including an actual initial identification when the allowed maps are a coset. In the following two modes the terminal request is the corresponding special case of Definition~\ref{def:interfaces-model-entry} with trivial second factor.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Literal.} Set $u=\rho$. At entrance there is literal recognition of $K_0$ on $X$ by predicates of bounded absolute arity, with their incidence data. Each point of $Y$ has a bounded-arity $K_0$-equivariant decoder as in Definition~\ref{def:core-series-state}. Use an initial description of at most $2^{Ak}$ bits, increasing the fixed $A$ if needed. At a terminal, the kernel $K\triangleleft E\Le E_0$ is low at $\rho$, is still literally recognized on $X$, and the terminal string has such decoders for $K$.
\item \emph{Generated.} Set $u=\gamma=1/x$. At entrance $E_0$ is medium. Arbitrary supplied retained string actions are allowed. At a terminal, the kernel $K\triangleleft E\Le E_0$ is fine, and the attained parent is medium. Neither predicates nor decoders are requested.
\end{enumerate}
At either terminal the parent is the supplied faithful compact action $H=E/K$ with log order at most $C_A u^{-4}k^2$. The faithful degree, string degree and the bit length after normalization are bounded by $2^{A' k}$ with fixed $A',C_A$ depending only on the entering constants. The requested answer is a complete comparison in the actual allowed maps, with all preimages in those maps. Write $T$ for the maximum time of one such request at the bounds furnished by this reduction.
\end{definition}

\begin{lemma}\label{lem:core-stars-step}
At a current ordinary state with nonlow kernel one can compute the transporter or obtain one necessary strict restriction supporting a restart on the same ordinary query. The procedure uses advanced ordinary calls, terminal requests, compact comparisons and retained operations. No recursive call at unchanged order is needed inside a temporary comparison.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Start the ordinary layer.} Compute the first nonlow layer $i$ of Definition~\ref{def:core-progress-weight} and take the ordinary stars of Definition~\ref{def:core-progress-star}. The layer has nonempty socle above $B_i$ by Lemma~\ref{lem:core-series-depth} and lowness of $M_{i-1}$. Indeed an empty socle would give $M_i=B_i$, a low extension of a low group. Compute all the star tables by Lemma~\ref{lem:core-progress-promotion}. In particular the kernel for reading a finished star is the one over the parent before promotion. Apply Proposition~\ref{thm:core-exhaustion-alternatives}.

\textup{(2)}\enspace \emph{Responses to a layer.} Failure means the present transporter is empty. A necessary strict result gives the claimed restriction, using Lemma~\ref{lem:core-progress-restart} in the ordinary state. If we have source correctors, apply Lemma~\ref{lem:core-controllers-normalize}. At $i$ this gives the desired transporter. We treat a later layer in part 3.

If a second action is obtained at a layer $r$, apply Lemma~\ref{lem:core-second-setup}. Besides failure or a strict restriction, the remaining outcome is \eqref{eq:links-two-actions} with all its $\beta_j(K_j)$ containing the corresponding inner groups. Take the invariant family in Definition~\ref{def:core-controllers-controller}. By Lemma~\ref{lem:core-controllers-unique} it has a common controlling layer $t>r$.

Apply Lemma~\ref{lem:core-controllers-moves}. Unless this gives the strict exit or failure, construct the temporary stars of Definition~\ref{def:core-controllers-temporary} at $t$ and solve all their pair comparisons by Lemma~\ref{lem:core-controllers-direct}. These meet the hypotheses of Proposition~\ref{thm:core-exhaustion-alternatives}. Apply that proposition to them and repeat part 2 with the new layer.

\textup{(3)}\enspace \emph{Return from a temporary layer.} At any such layer the tag transport is necessary for the original ordinary task. Indeed a solution at the preceding layer transports all its second actions, hence satisfies the full two-action equation and in particular every selected outer equation. This proves necessity by induction over temporary layers. The direct solves only compute tables. They leave the original allowed group intact for all necessary restrictions.

If the later layer gives source correctors, Lemma~\ref{lem:core-controllers-normalize} supplies the full tag comparison in the original $E$. By Lemma~\ref{lem:core-second-lift} this gives failure or a strict necessary restriction in $E$ for the preceding equation. Even if every element satisfies the tag test, the lifted equation is proper because a pure inner at a selected index violates its homogeneous version. This already suffices to restart the ordinary query.

One need not solve the other pending temporary queries. The same immediate return applies to every other strict exit. Further second actions use strictly increasing layer indices and thus cannot continue indefinitely. This proves the reduction and the asserted order of calls.
\end{proof}

The difference between a restriction and an advance matters here. There can be a long sequence of proper restrictions before an advance. We sum the costs of the individual attempts on this sequence. We will not have to raise the branching bound of one attempt to the length of the sequence.

\begin{lemma}\label{lem:core-stars-size}
On each path of the reduction there are $O_A(u^{-4})$ ordinary advances, each adding at most $O_A(k^2)$ to the log order of the compact parent. The terminal bounds in Definition~\ref{def:core-stars-terminals} hold. Between two advances the number of direct operations and comparisons, of potential advanced children and of terminal requests is at most $2^{O_A(k)}$, counted before the time of the individual compact comparisons and terminal requests. After initial input normalization all direct permutation data have size at most $2^{O_A(k)}$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Domains.} The frozen series has $d=O_A(u^{-1})$ intervals by Lemma~\ref{lem:core-series-depth}. The sets $\Sigma_t$ and the actual letters have decoders on at most six original points by Lemma~\ref{lem:core-series-cut}. Their sizes, and all fixed powers used in the diagram comparisons, are at most $2^{O_A(k)}$.

The outer products use a bounded number of factors, each of order $2^{O_A(u^{-2})}$ by Lemma~\ref{lem:core-charts-supplement}. Their size is retained at a polynomial floor in $1/u$. The palette used with them consists only of occupied labels on the displayed occurrences by Lemma~\ref{lem:core-above-outer}. In particular it has at most their retained number of elements.

A new ordinary domain is a subset of the preceding query, a bare predicate domain on bounded tuples of $\Sigma_t$, a graph of the oriented occurrences and their occupied palette, or the tag domain of Definition~\ref{def:core-second-tags}. All the fresh domains in this list are built directly at the original scale from $X$.

Their tuple lengths are independent of the preceding query. Computation of the star tests can use the old query explicitly without making it a coordinate of the new one. This gives one fixed degree coefficient for all ordinary domains, independent of the number of calls.

\textup{(2)}\enspace \emph{Progress and compact orders.} By Lemma~\ref{lem:core-progress-orbit} the parameter $b_i$ at any first nonlow interval is $O_A(u^{-3})$ on these domains. By Lemma~\ref{lem:core-progress-monotone} and Lemma~\ref{lem:core-stars-step}, the first index can only increase and at a fixed first index the weight parameter drops at every advance. At any one of the $O_A(u^{-1})$ possible first indices there are at most $1+O_A(u^{-3})$ advances, including the exit to a later index or terminal. Thus the total number of advances is $O_A(u^{-4})$.

The image on the existing parent domain can only shrink in a restriction. An ordinary promotion adds the single faithful chart of Lemma~\ref{lem:core-progress-promotion}, of log order $O_A(k^2)$.

The temporary direct solve of Lemma~\ref{lem:core-controllers-direct} adds at most one further such chart before its low-kernel call. Temporary layers use the ordinary parent again for each direct solve. The resulting disjoint union of retained faithful charts still has retained degree, and gives the claimed order bound starting with the trivial parent. In generated mode each parent is an image of a subgroup of the entering medium group, so all its sections are medium.

\textup{(3)}\enspace \emph{Literal records.} All added predicates are separate tests on boundedly many decoded arguments. This includes pins, the $22$-tuple colors of Lemma~\ref{lem:core-series-cut}, the tests in Lemma~\ref{lem:core-links-deficient} and Lemma~\ref{lem:core-links-linked}, and the two-action test of Lemma~\ref{lem:core-second-lift}. The occurrences for a second action come from a bounded tuple of the original layer names, even when the diagram generating a value has undergone many squarings.

The extra decoders use at most a bounded number of bases of length $21$ by Lemma~\ref{lem:interfaces-records-bases}. A new decoder is formed from these original tuple roles, or by restricting an existing decoder. Earlier defining predicates are retained individually. There is no recursive substitution of predicates into the arity of a later predicate. Thus every newly written test or decoder has an absolute arity bound on $X$.

On a branch between advances there are at most $\log(|X|!)$ strict ordinary restrictions by Lemma~\ref{lem:core-progress-restart}. There are at most $d$ temporary layers per attempt, and all star, diagram, occurrence, group and predicate constructions take a fixed power of the retained degrees in number and direct data size, including the proper drops inside Lemma~\ref{lem:core-series-invisible}. Their product with the number of restrictions and advances still gives $2^{O_A(k)}$ direct data on a path.

Compress generating lists on the actual retained actions using Proposition~\ref{thm:basics-groups-operations}. Color names can be normalized to integer identifiers by sorting the original names and retaining a dictionary. In particular the initial normalization is polynomial in the input. An old predicate or decoder is copied or restricted and its name is retained. The number and size of tests added at any one location are bounded by the original domain estimates independently of the number of old records.

\textup{(4)}\enspace \emph{Terminal admission and call count.} The preceding bounds give the asserted bit length with a fixed coefficient. In the literal format this gives fixed bounds on the log degree and log table coefficients at entrance to the terminal, within the $2^{x^4}$ allowance of Definition~\ref{def:interfaces-model-entry} for sufficiently large $x$.

Kernel recognition is preserved by the literal clauses of all the restrictions and promotions. The generated case needs no recognition and has fine terminal kernel by the choice of $u$. Compact computations can always be returned by their representatives and compressed generators on the invoking domains, even if their internal auxiliary computations have larger size.

Compute a transporter on one ordered pair by a single continuation after a strict result. In particular if this transporter fails there is no request for two extra recursive self-comparisons at every previous restriction. To obtain a complete answer, run the two homogeneous tasks and the cross task separately at the beginning of a comparison.

Any direct call that needs all three results uses this convention at its own advanced or terminal entrance. Together with the fixed-power constructions counted above, the number of such children and of direct tests between advances is $2^{O_A(k)}$.
\end{proof}

In the counting argument of \citet[Appendix~E.6]{HJSub26} there are $O_A(u^{-5})$ advances. The product estimate \eqref{eq:series-minimum} and the bound \eqref{eq:series-factor-orbit} for a whole orbit of factors give the exponent four here. In the literal case the base lengths used in the tests are absolute constants.

\begin{theorem}\label{thm:core-stars-driver}
In either mode of Definition~\ref{def:core-stars-terminals} there is a deterministic reduction returning a complete answer using at most $2^{O_A(u^{-4}k)}$ terminal requests of the corresponding kind. With a precision parameter $s\Ge1$, for $x$ sufficiently large and $k\Ge (2+x+s)^{d_A}$ with a fixed $d_A$, the total time on bit length $I$ is at most
\begin{equation*}
    (I+2)^{O(1)}
     +2^{O_A(u^{-4}k)}\bigl(T+2^{k^2/s}\bigr).
\end{equation*}
Apart from the initial polynomial term, $s=x$ suffices to keep the nonterminal log cost within $O_A(k^2/x)$ for both $u=\rho$ and $u=\gamma$.
\end{theorem}

\begin{proof}
Start with the series of Definition~\ref{def:core-series-intervals}. A low kernel gives exactly a terminal, and a nonlow kernel uses Lemma~\ref{lem:core-stars-step}. After a strict result translate the target and return the restriction's transporter after restoring the representative. This gives the full original transporter, since every original solution was required to lie in the coset imposed.

When no strict result is needed the computations return the transporter with all required preimages. Termination follows from Lemma~\ref{lem:core-stars-size} and the strict subgroup bound. Perform the two self-comparisons even for a failed cross, as in Proposition~\ref{thm:basics-model-answer}.

Let $m=O_A(u^{-4})$ bound the number of advances on a path and let $D=2^{O_A(k)}$ bound both the direct calculations and the number of children between advances, including the separate comparisons. By Lemma~\ref{lem:core-stars-size} the total number of paid requests and direct calculations is at most
\begin{equation*}
    \sum_{j=0}^{m} D^{j+1}=2^{O_A(u^{-4}k)}.
\end{equation*}
Compact ordinary comparisons, coset intersections and occupied compact labels use Proposition~\ref{thm:core-retained-ordinary}, Corollary~\ref{cor:core-retained-diagonal} and Lemma~\ref{lem:core-auxiliary-occupied}.

Their retained input degree and log-order coefficients are bounded by a fixed constant and $O_A(1+u^{-4})$ respectively. They therefore cost at most $2^{k^2/s+O_A(k)}$ each at the stated polynomial floor after increasing $d_A$. The remaining arithmetic and all returned lists have the direct bounds of Lemma~\ref{lem:core-stars-size}. Summing over the requests and adding the cost of the original input gives the displayed estimate. Finally $u^{-4}=O(x^{12})$ in either mode and $x^{12}k\Le k^2/x$ at a sufficiently high polynomial floor.
\end{proof}

For a graph input we will use the literal reduction with $u=\rho$. We have retained the original points on which the kernel is described and a compact permutation action of the quotient. The next three chapters treat the lifting of a map in that quotient when the normal layer to be crossed is abelian or a product of nonabelian simple groups.
\fi
\space%
\fi

\ifnum\LastChapter>23
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{Lifting permutation actions}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Common prefixes and affine answers}\label{ch:prefix}
\ifoutline\else
Consider a common affine map over $\F_2$ with fixed linear part $1$. If a first comparison requires $0\mapsto 0$ and a second requires $1\mapsto 0$, then each comparison alone is possible. Projecting the two answers to the linear part gives the same answer. But their translations must be different. Requiring the first map to agree with a reference on its translation and making the same requirement on the second map detects the failure.

We return to the lifting problem of Definition~\ref{def:interfaces-model-entry} with the comparisons of Chapter~\ref{ch:private} available as operations. The task in this chapter is to impose compatibility on a family of comparisons. They have a whole top map in common. They must also agree at each step on every path that is to be shared. The individual answers come with all their lifts, and for each choice of common data the lifts must be taken over those very data.

There are two difficulties. First, a child comparison can itself stand for many comparisons. We will impose agreement by reading their indices in order, using only one new letter at a time. Second, the literal envelope can admit maps on the paths that the true group does not admit. We shall see that, after imposing the true projections on pairs, a certain local quotient of the two kernels is nilpotent. Its central factors lead to affine comparisons. We then explain how to return the answers to these comparisons to the original action.
\fi

\section{Comparisons at fixed positions}\label{sec:literal-prefix}
\ifoutline\else

Recall the groups $\Gamma\Le\Gamma^\circ$ and the maps $h,\nu$ of Definition~\ref{def:interfaces-model-system}. At top identity we have $V\Le T$, the true kernel and the kernel in the envelope. At identity of the whole shared map we have $A_0\Le B$ instead. We first specify which operations we can use after prescribing an address and its image. The cost of an operation will be charged on the indicated retained actions, even when we must also keep earlier witnesses in a larger auxiliary action.

\begin{definition}\label{def:literal-prefix-fixed}
Recall the stationary bounds in Definition~\ref{def:interfaces-model-cut}. Use the following fixed-address operations with a compact coordinate $C$ and actual additional retained actions.
\begin{itemize}[leftmargin=1.8em]
\item In the literal case use the prescribed-position operation of Definition~\ref{def:interfaces-contracts-comparison} with a medium second coordinate.
\item In the generated case use Proposition~\ref{thm:core-mixed-occupied} with a fine second coordinate and medium $C$.
\end{itemize}
Include intersection of two supplied cosets on one such domain. To obtain this operation from the position comparison, argue as in Corollary~\ref{cor:core-retained-diagonal}. Take two disjoint copies of the domain, allow the product of the two groups, and match corresponding letters across copies by a binary relation. Its preservation is equality of the two maps, also for two different specified cross-identifications.

The product of the compact coordinates has twice the log-order bound. The other coordinate is a product acting on disjoint sets. It is in the same section class by closure under extensions. A relation of fixed arity is a two-color string on a retained set of tuples with its actual permutation action. Sequentially intersecting many cosets uses only the two copies at a time.

An alphabet of a linear reading represented by its whole-map preimage need not be a faithful alphabet of the linear quotient. In an intersection use both specified preimages on the same whole-map domain. Whenever the only extra domains at fixed addresses are stationary alphabets with their actual inherited maps, their disjoint actions are eligible as second coordinates. This includes a subgroup acting jointly on these alphabets and the previous second coordinate. The fixed addresses are prescribed before making this assertion.
\end{definition}

A prescribed observation in the literal envelope may still come from no true map at its specified top. We begin by eliminating these observations, always using the tuple of maps read by an observation together. This is the narrowing of Definition~\ref{def:interfaces-model-joint}.

\begin{lemma}\label{lem:literal-prefix-narrow}
Let $V\Le T$ be the currently computed true and envelope kernels at top identity. Take a transported family of whole observations on an active retained list. Include a specified bounded number of paths and endpoints per observation. Assume the action on their letters, positions and incidence at top identity has a common retained domain with the original whole-map interpretations.

The simultaneous conditions requiring each observation to be attained in $V$ can be imposed by the fixed-address operations and group operations. They preserve the entire true comparison. The same holds for a fixed finite tuple of observation modes and separately for each successive family.
\end{lemma}

\begin{proof}
Project $T$ and $V$ to the indicated retained domain. Use the same letters for these images in the next computation. The image of $T$ is low at the kernel cut by Lemma~\ref{lem:interfaces-products-low}. For observation position $i$ and prescribed destination $i'$ first require a move in $V$. If none exists, allow no maps. Otherwise use one such move $a$. In this proof write $T_{(i)},V_{(i)}$ for the subgroups fixing the position $i$ in the retained action. Write $x_i(t)$ for the whole map of the indicated alphabets, from the source at $i$ to the destination at $ti$. Put $N_i=\ker(x_i|_{T_{(i)}})$. The allowed maps for this move are precisely
\begin{equation*}
    \{t\in T:t i=i',
    \quad x_i(t)=x_i(av) \text{ for some }v\in V_{(i)}\}=\{t:(av)^{-1}t\in N_i\text{ for some }v\in V_{(i)}\}
    =a V_{(i)} N_i.
\end{equation*}
Here the equality uses the composition law at the transported position. This is a subgroup coset since $N_i\triangleleft T_{(i)}$. The tests compose because the observations compose. For a pair of observations take $i$ to be the ordered pair and use the kernel on the whole pair. The same $v$ must realize both readings.

Use the position operation on the whole retained projection, with trivial compact projection if convenient. Indeed the image of $T$ at top identity is low at $\rho$ in the literal case and fine in the generated case, within the respective bounds on the second coordinate. Pull the result back in full to the original $T$. At a nonidentity top use a true lift. Dividing by this lift reduces exactly to the identity-top tests since the true comparison carries the test system. Thus adjoining the true lifts over the attained top and the tested kernel gives the required maps. Use an attained true cross if one exists. Otherwise run both self-comparisons.

The formula is also a literal test on the prescribed roles, with their own destination and whole maps. Further families can be imposed one after another without changing $V$. Only the active domains entering each call are used in the position operation. Old copies are carried by full preimages.
\end{proof}
\fi

\section{Reading an index one letter at a time}\label{sec:prefix-prefix}
\ifoutline\else

The prefix construction is from \citet[Appendix~J.3]{HJSub26}. Two orders are involved. In the tree of indices, a comparison at a word $w$ uses the completed comparisons for its extensions by one letter. At this one vertex of the tree we also follow the shared paths in order, starting with the top. These paths need not have the same length as $w$.

\begin{definition}\label{def:literal-prefix-prefix}
Fix a shared height $s$. We consider the following inputs to a \emph{prefix comparison}.
\begin{itemize}[leftmargin=1.8em]
\item An index is read in order. A letter can be a root or higher label with given action, or the next child in one of the shared paths. When a whole earlier path must be followed, give its ancestors as earlier letters. Terminal flags distinguish completed indices from their strict extensions. At one prefix the next labels form a retained set. They either move by the higher action or are children of a single parent prescribed by the prefix. The list of indices itself need not be retained.
\item The entering system supplies the two homogeneous sides and any cross. In that system the shared action $h$ carries the index system. For each index pair we have completed map tables of the actual corresponding child comparisons, with the stipulated exterior projections and full preimages. They use the same prescription on that index and its destination. Every dependence on another child is either through the designated common data or inside one joint child.
\item The prefix comparison asks for all reference maps for which a single shared map $h$ has a witness at every index, to the destination prescribed by $h$. The shared data consist first of the actual higher map, then of all designated paths of the reference through $s$. On the envelope, equality of these data must imply equality of \emph{every} component counted in $h$. In particular if a prescribed extra map is made a higher coordinate, include it in all the projections where it is to be shared. A pending mark to be compared later is outside this $h$. We use this convention at every invocation of the prefix comparison.
\item A shorter comparison at height $a<s$ receives a reference and the actual product of available maps, with equality already imposed through $a$. Its query compares the next whole maps over each designated $a$-parent to those of the reference. The only extra moving index is one next letter $j$ of the current prefix table. We call such letters the \emph{immediate siblings}. A stationary step is a local-map query. An affine step is a difference of shifts with common linear part.
\end{itemize}
The input for this reduction includes algorithms for these shorter comparisons giving exact answers. It also includes the fixed-address operations in Definition~\ref{def:literal-prefix-fixed}. At internal prefix nodes use a literal reference. At the last merge, at the root, take the designated true reference with its ordered point conditions. A literal reference here means the corresponding system of the envelope, with its maintained projections and witness conditions. In generated mode every entered reference is the actual group with no omission.
\end{definition}

In Figure~\ref{fig:prefix-tree} the answer at $wb$ has already taken account of the terminal word $wb$, marked by $\ast$, and the continuation by $d$. When we work at $w$, the additional index in a shorter comparison is $b$ or $c$. For example, write $h_{\Le a}$ for the common movement through height $a$. At an affine step of the shared path, the two conditions at $w$ equate the translations at $b$ and $c$ separately to the reference translation.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
        pref/.style={minimum height=.65cm,minimum width=1.02cm,inner sep=1.5pt,
                     rounded corners=2pt,draw=Ink!55,fill=white},
        branch/.style={pref,draw=Accent,fill=Accent!8},
        stem/.style={draw=Ink!65,semithick},
        header/.style={font=\small\bfseries,text=Ink}]
    \node[header] at (1.85,4.06) {Index words};
    \node[pref] (word) at (1.85,3.15) {$w$};
    \node[branch] (left) at (.52,1.8) {$wb$};
    \node[branch] (right) at (3.18,1.8) {$wc$};
    \node[pref] (stop) at (-.2,.4) {$wb\ast$};
    \node[pref] (l2) at (1.24,.4) {$wbd$};
    \node[pref] (r2) at (3.18,.4) {$wce$};
    \draw[stem] (word) --node[above left] {$b$} (left)
                (word) --node[above right] {$c$} (right);
    \draw[stem] (left)--(stop) (left)--(l2) (right)--(r2);
    \draw[Ink!25] (4.56,0)--(4.56,4.28);
    \node[header] at (9.8,4.06) {Shared path at $w$};
    \node at (8.05,3.36) {Reference};
    \node at (10.43,3.36) {Child $b$};
    \node at (12.81,3.36) {Child $c$};
    \fill[Accent!7,rounded corners=2pt] (6.91,2.16) rectangle (13.95,2.98);
    \node[anchor=east] at (6.77,2.57) {Through $a$};
    \node[anchor=east] at (6.77,1.57) {Step $a+1$};
    \node[anchor=east] at (6.77,.48) {Difference};
    \foreach \x in {8.05,10.43,12.81}
      \node at (\x,2.57) {$h_{\Le a}$};
    \foreach \x/\j in {8.05/0,10.43/b,12.81/c}
      \node at (\x,1.57) {$Lv+t_{\j}$};
    \draw[Ink!35] (6.91,1.04)--(13.95,1.04);
    \node at (8.05,.48) {$0$};
    \node[text=Accent] at (10.43,.48) {$t_b-t_0$};
    \node[text=Accent] at (12.81,.48) {$t_c-t_0$};
\end{tikzpicture}

    \caption{The next letters at a prefix and an affine step on a shared path.}
    \label{fig:prefix-tree}
\end{figure}

\begin{lemma}\label{lem:literal-prefix-prefix}
The prefix comparison of Definition~\ref{def:literal-prefix-prefix} reduces to its stated operations and shorter comparisons, with actual preimages. The reduction uses only immediate siblings as new moving qualifiers, including when an index is a long ordered word. At height zero no shorter comparison is needed.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Fixing a prefix.} Work from the leaves to the root of the prefix tree. At a leaf take the supplied complete maps. At each depth compute the two homogeneous tables and the table between the sides for all pairs of prefixes at that depth. Read each address consecutively from its root. Insert a sort tag before a choice between continuing that path and reading a new address or higher label. Thus any choice of a next child refers to the parent just prescribed. If a terminal is also a prefix use a distinct terminal child. A missing child is recorded by a blank distinct from all occupied types. The number of nodes is bounded by one plus the total length of the words in this encoding, including terminal flags.

Fix a prefix pair. Prescribe its source and destination, using the actual preimage over the indicated positions. We arrange that the next sibling set is moved through the higher data.
\begin{itemize}[leftmargin=1.8em]
\item A label already moved by the top needs no change.
\item At a prescribed stationary parent adjoin its \emph{whole actual} map as a higher coordinate, using the original action on its alphabet. It is a stationary coordinate at this prescribed parent.
\item At a prescribed affine parent the linear part is known from the top and the preceding path data. Prescribe one actual child and try its images, at most the retained alphabet size. Impose this image on the reference and on each child comparison carrying the shared path, before projecting to the common higher action. The image and the linear part determine all images by the affine formula. Use one source child, the indicated homogeneous stabilizers of that child and its candidate image, and the full coset for each successful branch. Union the completed answers by Proposition~\ref{thm:basics-model-answer}. An empty child list needs no such choice.
\end{itemize}
At a prefix with earlier prescribed path steps, whole stationary maps used as coordinates are taken jointly. Earlier affine steps on this path already have a child image in the prefix. All these coordinates are determined by $h$. No factorial enumeration is required. When a child table returns, we retain its maps on the actual domains. A choice made only to move its immediate siblings has already been released by the union rule.

\textup{(2)}\enspace \emph{One higher map.} Project the completed child tables and the reference to this common higher action. Let $U_{jj'}$ be the image of the maps carrying the child at $j$ to the child at $j'$. A nonempty image is a coset in the higher maps sending $j$ to $j'$. Let $U_0$ be the corresponding higher image on the reference. The higher maps needed are precisely
\begin{equation*}
    \{g\in U_0:g\in U_{j,gj}\text{ for every }j\}.
\end{equation*}
Intersect the entries with the reference action. The maps on the objects compose and invert by the original table laws and the common higher projection. Thus the position operation of Definition~\ref{def:literal-prefix-fixed} computes this set. Use Lemma~\ref{lem:interfaces-products-returned} to form the group and cross of the product over this image. When the higher map is nonidentity on the sibling set the product carries a child to its prescribed destination. Its kernel at identity has separate fixed children.

\textup{(3)}\enspace \emph{Continuing on the shared paths.} At this point the higher map is common but there can be different lifts in the different copies. Suppose that equality has been imposed through $a<s$. Use the actual reference ancestors, without making their auxiliary copies into new parents. At an occupied reference parent and sibling $j$, compare the next reference map with that of child $j$. For stationary alphabets this is the legal diagonal on the two whole maps at that parent. For affine alphabets the two maps have the form
\begin{equation*}
    v\longmapsto L v+t_0,\qquad v\longmapsto L v+t_j.
\end{equation*}
The parent and the higher data are common, so $L$ is common. Their discrepancy $t_j-t_0$ transforms by the affine law with linear part $L$. It vanishes precisely when its scalar evaluations vanish on all covectors. A covector $\lambda$ at the source moves to $\lambda L^{-1}$ at the target.

More explicitly, let $\Delta(\sigma)=t_j(\sigma)-t_0(\sigma)$ at the chosen parent and sibling, with linear map $L_\sigma$. For a following map $\tau$ take the readings at their destinations. Then
\begin{equation*}
    \Delta(\tau\sigma)=\Delta(\tau)+L_\tau\Delta(\sigma),
    \qquad (\lambda L_\sigma^{-1}L_\tau^{-1})\Delta(\tau\sigma)=(\lambda L_\sigma^{-1}L_\tau^{-1})\Delta(\tau)+(\lambda L_\sigma^{-1})\Delta(\sigma).
\end{equation*}
Thus the scalar shift composes additively at the transported covector. The full covector alphabet has the same size as the original vector alphabet. Use the shorter queries on the attained product, for every sort of next step. They impose exactly equality through $a+1$. No particular child lift is frozen for this induction.

\textup{(4)}\enspace \emph{The fiber at a completed prefix.} At $s$, every child has the same $h$. Over it the product formula of Lemma~\ref{lem:interfaces-products-independence} gives precisely a reference lift and an independent witness for every child with that whole exterior, including all the child's earlier dependencies. The induction up the prefix tree now proves the assertion at its root. At the final merge the reference factor is the true one. Its own ordered conditions therefore act once. They were never copied to the other factors.

\textup{(5)}\enspace \emph{What is stored.} At a literal product retain the actual old relations on the copies and their incidence, the common higher maps and every achieved next-map equation. A prescribed affine child is imposed on the child, and equality of stationary maps on their actual alphabets. At top identity these are tests on the corresponding physical domains. The group of the product before any ordered tests is obtained with the literal reference by the same construction.

Upon imposing further local conditions, update this group's kernel by those conditions. Where the actual comparison has a smaller attained top, use its true lifts there and retain the tested identity kernel. Apply Lemma~\ref{lem:literal-prefix-narrow} to each required new local observation. In particular we do not infer that a bare projection, after discarding its witnesses, is itself defined by bounded relations. The prescription and equations of a completed child remain conditions of its own witnessed system.

The only new movable index in each shorter query is the next sibling. The remainder of the prescribed prefix is already fixed as an ordered source and destination. Below a completed child the fiber description of Lemma~\ref{lem:interfaces-products-suffix} applies. At $s=0$ the product over the higher image already gives the common movement.
\end{proof}

There is a case in which the witnesses computed by the prefix comparison suffice to check the original condition. It is when any two witnesses with the same shared map give the same answer to the condition.

It is essential to ask for the same $h$ that was used to form the kernels. For example, let the envelope consist of three independent flips $(r,q,t)\in\F_2^3$, the true group be given by $r+q+t=0$, and the top be trivial. Every pair of the three coordinates has full projection in the true group. For $h=(r,q)$ the condition $q=0$ is unchanged by the envelope kernel. If we share just $r$, every reference has a witness $(r,0,r)$, even a reference with $q=1$. To include $q$ in $h$ one must share it as well. This can be done by making it a higher coordinate when the higher presentations allow that operation.

\begin{corollary}\label{cor:literal-prefix-blind}
Call a subgroup \emph{invisible} to a table if multiplying an entry on the left by its image at the destination leaves that entry unchanged as a set. Use the entire $h$ of Definition~\ref{def:literal-prefix-prefix} in computing the kernels. Suppose the table on the narrowed whole readings is legal and $B=\ker h$ in the literal envelope is invisible to it. Then it can be imposed on the true comparison by Lemma~\ref{lem:literal-prefix-prefix}. The same holds at a bounded tuple of roles, with its \emph{simultaneous} $B$-image.
\end{corollary}

\begin{proof}
At a fixed index alignment intersect the actual projected envelope coset with the legal maps by Definition~\ref{def:literal-prefix-fixed}. Use its entire preimage as the leaf answer. At common $h$ any two lifts in the envelope differ by an element of the destination $B$. Hence one successful leaf witness implies the reference passes that leaf. Conversely a true reference passing the table is itself a witness at each leaf. This proves both directions and the full preimage rule. A tuple uses the concatenation of the indicated paths as its index and one actual tuple table.
\end{proof}
\fi

\section{A common image of subnormal subgroups}\label{sec:prefix-clifford}
\ifoutline\else

We now examine the ambiguity left by a comparison which cannot distinguish maps over the same true shared movement, but which does distinguish some lifts in the envelope. The distinction between $A_0$ and $B$ in Chapter~\ref{ch:readings} is essential here.

The following two facts are used in \citet[Appendix~J.3]{HJSub26}. We give a proof of the intersection assertion by passing down the subnormal chains one simple quotient at a time. In a step of prime index we will have to control the composition factors of a permutation module, including in the characteristic dividing the index.

\begin{lemma}\label{lem:literal-prefix-clifford}
Let $N$ be subnormal in a finite group $H$ and use any coefficient field.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Restriction of a simple $H$-module to $N$ is semisimple. For one normal step its simple types are conjugate.
\item Every simple constituent of $\operatorname{Ind}_N^H 1$, the permutation module on $H/N$, has an $N$-fixed vector different from zero.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A normal step.} For $N\triangleleft H$ choose a simple $N$-submodule in the restriction. All its $H$-translates are simple for $N$, and their sum is a nonzero $H$-submodule. It is the whole module by simplicity. A sum of simple submodules is semisimple, and the types here form one orbit. Iterating the semisimplicity along a subnormal chain proves the claim.

\textup{(2)}\enspace \emph{Going up a chain.} For $K\triangleleft H$ and a simple $K$-module $X$, the restriction of $\operatorname{Ind}_K^H X$ to $K$ is the direct sum of the conjugates of $X$, by the coset basis. Every simple $H$-constituent restricts to a subquotient of this semisimple module. Its set of simple types is invariant under conjugation by $H$. Since it is nonzero, it contains $X$.

Induction is exact, since the group algebra is free as a right module over the subgroup algebra. Apply this argument successively to every simple constituent at the preceding step, starting with the trivial $N$-module and using transitivity of induction. Thus restriction of each final simple constituent has the trivial $N$-module as a constituent. Restriction at the end contains an actual trivial $N$-submodule by part 1.
\end{proof}

\begin{lemma}\label{lem:literal-prefix-joint-image}
Suppose $\pi:H\to U$ is onto, with $H$ finite. If a nonempty family of subnormal $H_i\Le H$ all map onto $U$, then
\begin{equation}\label{eq:prefix-residual}
    \pi\Bigl(\bigcap_i H_i\Bigr)\ \Ge\ \gamma_\infty(U),
\end{equation}
where $\gamma_\infty(U)$ is the stable term of $\gamma_1=U$, $\gamma_{j+1}=[\gamma_j,U]$.
\end{lemma}

\begin{proof}
Discard repetitions. Refine a subnormal chain down to each $H_i$ so that every step $N\triangleright M$ has simple quotient. Both $N$ and $M$ still map onto $U$. Starting with $J=H$, process the chains in turn from top to bottom. At such a step $J$ is normal in $H$ and $J\Le N$. Replace it by
\begin{equation*}
                J_1=J\cap\bigcap_{x\in H}x M x^{-1}.
\end{equation*}
Thus $J_1$ is again normal in $H$ and lies in $M$. Our final subgroup lies in every $H_i$.

Write $P=\pi(J)$ and $P_1=\pi(J_1)$. Suppose $\gamma_\infty(U)\Le P$. We will prove that it is still contained in $P_1$. If $J\Le M$ there is no change. Otherwise $J$ maps onto $N/M$ by normality and simplicity. Since $J$ is normal in $H$, it maps onto every conjugate of this quotient.

\textup{(1)}\enspace \emph{Nonabelian quotient.} The group $J/J_1$ maps onto each factor in the product of the conjugate quotients, and embeds in this product. It is perfect. Indeed on dropping the last coordinate the kernel is a normal subgroup of the last simple factor, by surjectivity there. Thus it is either trivial or the entire factor, in both cases perfect. Induct on the number of factors, using that an extension of perfect groups is perfect. It follows that $P/P_1$ is perfect as well.

Each group $J\cap xMx^{-1}$ is normal in $J$ and contains $[J,xMx^{-1}]$. The latter projects onto $[P,U]$, which maps onto $P/P_1$ because it contains $[P,P]$. The iterated commutator of the groups $J\cap xMx^{-1}$ thus still maps onto $P/P_1$ by perfectness. It lies in their intersection $J_1$. Hence $P=P_1$.

\textup{(2)}\enspace \emph{Prime index.} Identify $N/M$ with the additive group of $\F_p$. There is an $H$-module embedding
\begin{equation*}
      J/J_1\ \longrightarrow\ \F_p[H/M],\qquad
      jJ_1\longmapsto\bigl((x^{-1}jx)M\bigr)_{xM\in H/M}.
\end{equation*}
Each entry is defined since $J\Le N$ and $J$ is normal in $H$. Replacing $x$ by $xm$ for $m\in M$ does not change the entry. Each coordinate is additive, the common kernel in $J$ is $J_1$, and conjugating $j$ by an element of $H$ permutes the coordinates by left multiplication.

Thus $P/P_1$ under conjugation is a subquotient of $\operatorname{Ind}_M^H 1$. By Lemma~\ref{lem:literal-prefix-clifford} every simple constituent has a nonzero $M$-fixed vector. But the action factors through $U$ and $\pi(M)=U$, so each such constituent is trivial. Commutation with $U$ therefore descends a composition series of $P/P_1$ as a module. After finitely many commutations we reach $P_1$ or a subgroup of it. Each step preserves containment of $\gamma_\infty(U)$ since $[\gamma_\infty(U),U]=\gamma_\infty(U)$. This proves the required containment and finishes the induction.
\end{proof}

Equality in \eqref{eq:prefix-residual} is possible for every $U$, already with two subgroups. Put $Q=U/\gamma_\infty(U)$ and let $q:U\to Q$ be the quotient map. Use $H=U\times Q$, project to $U$, and take
\begin{equation*}
             H_1=U\times 1,\qquad
             H_2=\{(u,q(u)):u\in U\}.
\end{equation*}
Both subgroups map onto $U$, and the image of the intersection is exactly $\ker q$. Here $H_1$ is normal and $H_2$ is subnormal. Indeed $H_2$ is the preimage under $q\times\operatorname{id}_Q$ of the diagonal in $Q\times Q$. The subgroups of pairs agreeing modulo the successive terms of the lower central series of $Q$ start at $Q\times Q$ and end at the diagonal since $Q$ is nilpotent. Each is normal in its predecessor because modulo the next term the two coordinates of a pair in the predecessor differ by a central element.

Apply the lemma at one decorated role whose movement is prescribed by $h$. We use the notation $A_i,B_i,F_i$ of Definition~\ref{def:interfaces-model-joint}. For each specified shared component we use the joint narrowing with this role. This condition should be distinguished from narrowings on the individual components alone.

\begin{corollary}\label{cor:literal-prefix-difference}
At a narrowed decorated role $i$ the group $B_i/A_i$ is nilpotent. Here all shared components other than the top are the stated paths or have subnormal kernels at top identity and have been narrowed jointly with $i$.
\end{corollary}

\begin{proof}
Work inside the true top kernel $V$. At the fixed decorated position $i$, let $x_i$ denote the local reading and put
\begin{equation*}
    H=\{v\in V:v\text{ fixes }i\text{ with its decoration},\ x_i(v)\in B_i\}.
\end{equation*}
For $b\in B_i$ take a lift in $B$. Its top and all shared paths are identity. The single narrowing at $i$ gives a true lift of this reading, still with top identity, so $x_i(H)=B_i$.

For each shared path or component $r$, let $H_r$ consist of those elements of $H$ fixing the whole indicated data at $r$, including the prescribed decorations. This is subnormal by Lemma~\ref{lem:interfaces-model-kernel-order} or by the stated kernel property. Now use the simultaneous narrowing of $i$ with $r$ on the chosen lift in $B$. This gives
\begin{equation*}
    x_i(H_r)=B_i\quad\text{for every }r,\qquad
    x_i\Bigl(\bigcap_r H_r\Bigr)=A_i.
\end{equation*}
Indeed the first lift can vary with $r$. The intersection fixes the whole shared movement and contains every element of $A_0$. Apply \eqref{eq:prefix-residual} to $x_i:H\to B_i$ to get $\gamma_\infty(B_i)\Le A_i$. When there are no additional shared components the single projection already gives $A_i=B_i$. Normality is part of Definition~\ref{def:interfaces-model-joint}. The quotient has terminating lower central series.
\end{proof}
\fi

\section{The discrepancy on a central factor}\label{sec:prefix-translation}
\ifoutline\else

We can now impose a table that is unchanged by the true shared kernel. First enlarge the table to one that is unchanged by the kernel in the envelope. To pass from the larger table to the smaller one, at each step we will use an affine operation in which that latter kernel acts only by translations.

Here and in the rest of this chapter we specify the operations used by a reduction. Their order of use is significant. A comparison at smaller height may use the entire procedure for its height. At the same height we distinguish a pure translation from the more general affine comparison.

\begin{definition}\label{def:literal-prefix-translation}
The following reduction uses a translation operation at the current height. Its input is one of the raw affine tests of Definition~\ref{def:interfaces-model-task}, with trivial linear action of the entire current $B$. Local elementary sections of true stationary images, their transported subquotients, and the indicated actual affine differences are allowed.

The operation must return the full zero answer on the actual entering system, with its literal description by the original zero tests, including any earlier true restrictions and the genuine preimages. We use the operation as a hypothesis of the next lemma. Its calls to Lemma~\ref{lem:literal-prefix-prefix} for invisible tables require only strictly shorter comparisons.
\end{definition}

\begin{lemma}\label{lem:literal-prefix-blind}
Suppose a legal table $\cL$ of the actual map system has
\begin{equation*}
    C_i\Le \cL_{ii},\qquad C_i\triangleleft F_i,
    \qquad C_i\Le B_i,\qquad B_i/C_i\ \text{nilpotent},
\end{equation*}
with these subgroups transported by the entering maps. Here $\cL_{ii}$ is the legal automorphism group and $F_i$ is the whole true fixed-position group. Assume the sections between $C_i$ and $B_i$ have the stationary whole-map presentations required for Definition~\ref{def:literal-prefix-translation}. Imposing $\cL$ reduces to that operation, the fixed-address operations and Lemma~\ref{lem:literal-prefix-prefix}. In particular this applies to a table invisible to $A_i$, taking $C_i=A_i$ under Corollary~\ref{cor:literal-prefix-difference}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Enlargement.} First enlarge each nonempty entry ending at $i'$ to $B_{i'}\cL_{ii'}$. This is a coset because of normality. It is computed by adjoining the actual $B_{i'}$ generators to the legal destination group. It is unchanged by $B$, so impose this enlarged table by Corollary~\ref{cor:literal-prefix-blind}.

\textup{(2)}\enspace \emph{Central factors.} Use a chief series under $F_i$ in $B_i/C_i$. That is, between successive terms insert no further subgroup normal in $F_i$, choosing a maximal chain of such terms. Transport a chosen series throughout the entering orbit, which is well defined by normality in $F_i$. Each grade $U_i/W_i$ is central in $B_i/W_i$. Indeed a nontrivial normal subgroup of a nilpotent group meets its center nontrivially, as seen by taking its last nontrivial successive commutator with the group. The intersection with the center is $F_i$-invariant, so minimality gives the entire grade. Being abelian and minimal as an operator group, the grade is elementary abelian for one prime $p$.

\textup{(3)}\enspace \emph{An affine test.} Suppose membership in $U\cL$ is in force, and let $x:i\to i'$ be the candidate reading. Write $x=u y$ with $u\in U_{i'}$ and $y$ legal. Use the quotient
\begin{equation*}
    M_i=(U_i/W_i)\big/\bigl((U_i\cap\cL_{ii})W_i/W_i\bigr).
\end{equation*}
The class of $u$ in $M_{i'}$ is independent of the chosen $y$ because two choices have ratio in $U_{i'}\cap\cL_{i'i'}$. The candidate transports these quotients by conjugation. Its legal part transports the denominators and its $U$-part acts trivially on the elementary grade. If $z$ follows $x$, writing $z=v w$ with $w$ legal gives
\begin{equation*}
    z x= v (w u w^{-1}) (w y).
\end{equation*}
Thus the class for $zx$ is the class for $z$ plus the conjugated class for $x$. Vanishing means exactly membership in $W\cL$, since $u$ then differs by an element of $W_{i^\prime}$ from an element of $U_{i^\prime}\cap\cL_{i^\prime i^\prime}$ and the latter is absorbed in $y$. Decompositions on generators and representatives use the intersection of the legal coset with $U_{i'}x$ by Definition~\ref{def:literal-prefix-fixed}, and linear maps use the actual section action.

The kernel of the shared action in each ensuing envelope projects into the entering $B_i$. At each grade its conjugation on $U_i/W_i$ is trivial. Apply Definition~\ref{def:literal-prefix-translation} to this actual discrepancy, using the same shared height. Keep the attained equation literally on these roles. Descend to $C\cL=\cL$. If conditions are needed on more than one transported family apply them successively on the attained restrictions, with the same original series or its transported restrictions. The two homogeneous sides are always treated even at an empty cross.
\end{proof}

An equality between two marked maps may involve several occurrences of each. We take the two actual readings together before asking for the equality. In the presence of a repeated role the two displayed maps can be functions of a single permutation.

\begin{corollary}\label{cor:literal-prefix-pairs}
Suppose a comparison requires equality of maps on two displayed marks. Each mark is read on one actual role, including its incidence names and the top, and each $A_i$ is invisible on these data. The equalities can also use prescribed changes of frame. Assume the pair test is a legal table and that its bounded role presentations have the stationary sections of Lemma~\ref{lem:literal-prefix-blind}. Then one can impose all these equalities together with the pair positions moved as prescribed by $h$.
\end{corollary}

\begin{proof}
First group all the tests for a given ordered pair of underlying bare roles. This includes repeated displays at a role. In that case all of them use the same underlying map there. Incidence names moved by the local readings are positions at that fixed pair. For each position prescribe the actual coset of maps carrying the incidence and satisfying the equality. On displayed sets of letters compute equality by a diagonal comparison of the two actual actions. For a quotient reading take the prescribed equality coset on the whole-map preimage as in Definition~\ref{def:literal-prefix-fixed}.

A preassigned change of frame replaces the diagonal by the graph of the given identification. Impose these prescriptions together by Definition~\ref{def:literal-prefix-fixed} on the simultaneous projection, keeping the full whole-map preimages. The resulting table on the pair need only be imposed at the original bare positions. In particular no new hypothesis that $B_i$ fixes each incidence name is required.

Take the joint narrowed true and envelope role projection $F_{ii'}$. In its shared-identity image $B_{ii'}$ take
\begin{equation*}
    C=B_{ii'}\cap (A_i\times A_{i'}).
\end{equation*}
It is normal in $F_{ii'}$ and invisible on the comparison. The kernel of the two quotient projections on $B_{ii'}$ is exactly $C$. Thus the quotient embeds in $B_i/A_i\times B_{i'}/A_{i'}$ and is nilpotent by Corollary~\ref{cor:literal-prefix-difference} for the two single roles. Apply Lemma~\ref{lem:literal-prefix-blind} to the pair table. No assertion is made that arbitrary elements of $A_i$ and $A_{i'}$ have one joint lift. The prefix can expose the two real paths in order. Their whole fixed pair is a bounded occurrence for the translation grades. Every shorter equality still uses the original reference ancestors and one immediate sibling.
\end{proof}

There is also a comparison of marks for which the two readings come from different copies of a system. This occurs when a child has been attached to a prefix and we have finished sharing $h$. The mark still to be shared is a function of the local map and need not be one of the path entries of $h$.

\begin{lemma}\label{lem:literal-prefix-marks}
Consider a prefix merge in which, after $h$, additional marks must be common. Suppose each is a reading $m$ at an actual role $i$ with $m(A_i)=1$ for the kernel computed \emph{before} adding the mark. Both the reference and the children read maps from the same earlier narrowed envelope. Require the whole-map presentations of Definition~\ref{def:literal-prefix-fixed} for these readings and those of Definition~\ref{def:literal-prefix-translation} for the ensuing central grades of $m(B_i)$. After sharing $h$, equality of the marks reduces to elementary translations at this height. The discrepancy is read using the displayed pair of maps at $i$ and one immediate sibling $j$. At a role with several marked entries moved among themselves, $m$ records their whole induced action.
\end{lemma}

\begin{proof}
Use the destination subscript $i$ for the next calculation. With $0$ denoting the reference, the destination values $m^j,m^0$ come from whole lifts with the same $h$ in the original envelope. Thus
\begin{equation*}
    \Delta_j=m^j(m^0)^{-1}\in m(B_i).
\end{equation*}
The group $m(B_i)$ is a quotient of $B_i/A_i$, hence nilpotent by Corollary~\ref{cor:literal-prefix-difference}. In the composition of two product maps $a,b$ all indices at $b$ are the images under $a$. Suppressing those indices, the exact identity is
\begin{equation*}
    \Delta_j(ba)=m^j(b)m^j(a)m^0(a)^{-1}m^0(b)^{-1}=\Delta_j(b)\,m^0(b)\Delta_j(a)m^0(b)^{-1}.
\end{equation*}
Choose transported chief grades of $m(B_i)$ as in Lemma~\ref{lem:literal-prefix-blind}. After the earlier congruences, projection of this identity gives an affine law on the current grade. At identity of the shared reference motion the reference map there is in $B_i$ and conjugates trivially. Thus Definition~\ref{def:literal-prefix-translation} applies with the original common motion, the stated role and one sibling. Completing the grades gives exact equality and each congruence is a test on the actual displayed pair.
\end{proof}
\fi

\section{Translations in different simple types}\label{sec:literal-affine}
\ifoutline\else

An affine test requires one displacement vector to vanish. Even when its class is determined by the shared action, that action may be too large for a coefficient comparison. We use the evaluations of \citet[Appendix~J.4]{HJSub26} on dual spaces visible at individual roles. We must prove that the evaluation of the displacement is independent of the part of a lift that a role cannot see. We must also prove that the tested functionals span the required dual even when the original module is not semisimple.

Throughout, a \emph{rational type} is an isomorphism class of simple modules over the actual prime field $\F_p$. In a semisimple module we group all copies of one rational type into its isotypic summand. This field matters because an additive image of a translation subgroup is automatically an $\F_p$-space. Taking its span over a larger field could introduce vectors with no translating lift.

We first ask which translations can be made simultaneously. On one isotypic summand we can use the kernel of the action on that summand. On the whole module we have to use the intersection of these kernels.

\begin{lemma}\label{lem:literal-affine-independent}
Let $U$ act affinely on a finite $\F_p$-space $M$, with offset $d$ and semisimple linear action $m$. Write $M=\bigoplus_\lambda M_\lambda$ for its isotypic decomposition over $\F_p$, with $m_\lambda:U\to\GL(M_\lambda)$ the restricted linear action. Put
\begin{equation*}
    L_\lambda=\ker m_\lambda,\qquad
    L_0=\bigcap_\lambda L_\lambda,\qquad
    W_\lambda=\operatorname{pr}_\lambda d(L_\lambda).
\end{equation*}
If all the $L_\lambda$ have equal index in $U$, then
\begin{equation*}
    d(L_0)=\bigoplus_\lambda W_\lambda.
\end{equation*}
\end{lemma}

\begin{proof}
Write $d_\lambda=\operatorname{pr}_\lambda d$. On $L_\lambda$ the projected offset is additive. For $u\in U$ and $b\in L_\lambda$,
\begin{equation*}
    d_\lambda(ubu^{-1})=d_\lambda(u)+m_\lambda(u)d_\lambda(b) +m_\lambda(u)m_\lambda(b)d_\lambda(u^{-1})
    =m_\lambda(u)d_\lambda(b).
\end{equation*}
This gives $U$-invariance of $W_\lambda$ and, by using $L_0$ in all summands, of $d(L_0)$. The latter is an $\F_p$-submodule, hence the direct sum of its isotype projections. Denote the $\lambda$-projection by $W_0\Le W_\lambda$ for this proof.

Indeed every simple submodule lies in just one isotypic summand. If $W_0\ne W_\lambda$, take a simple nonzero quotient $X$ of $W_\lambda/W_0$. The resulting homomorphism $f:L_\lambda\to X$ is onto, equivariant for conjugation, and zero on $L_0$. Intersect $L_\lambda$ successively with all the other $L_\mu$.
The images under $f$ are invariant. At the first drop we have a normal intersection $J$ with $f(J)=X$ and $f(J\cap L_\mu)=0$. Because $[J,L_\mu]\Le J\cap L_\mu$, equivariance shows $L_\mu$ acts trivially on $X$.

The simple quotient $X$ has type $\lambda$, and the kernel on one copy of its type equals the kernel $L_\lambda$ on the sum of all copies. We have $L_\mu\Le L_\lambda$, and equality of indices forces equality of kernels. Then $J\Le L_\mu$, contradicting the drop. This gives $W_0=W_\lambda$ for each $\lambda$.
\end{proof}

The proof only needs that no $L_\mu$ is properly contained in a different $L_\lambda$. Some condition is necessary. Let $U=\GL_2(2)$ and $M=\F_2\oplus\F_2^2$ with the trivial and natural linear actions. The natural module is simple, since $U$ permutes its three nonzero vectors transitively. Use for the offset on the first summand the parity of this permutation, with values in $\F_2$, and use zero on the second summand. This is a cocycle. On the first summand both translations occur, whereas the common linear kernel is trivial.

Now suppose the common translations have been removed. The offset itself can be nonzero on a subgroup fixing a functional. We need it to vanish \emph{after evaluation} at the functional, for the particular subgroups supplied by the paths.

\begin{lemma}\label{lem:literal-affine-evaluate}
Let $M$ be a semisimple isotypic module over $\F_p$ for an affine action of $U$. Suppose the offset vanishes on the linear kernel. For each subnormal $N\Le U$ it vanishes on $N$ after evaluation at any element of $(M^*)^N$. The same conclusion holds for several isotypes if the corresponding projected offset vanishes on each of their linear kernels.
\end{lemma}

\begin{proof}
Treat one isotype at a time. At one normal restriction the module is semisimple with conjugate types by Lemma~\ref{lem:literal-prefix-clifford}. Conjugation by the original group carries a whole isotypic summand to another such summand, and hence carries one new kernel to the other. They consequently have equal index, and their intersection is the old linear kernel inside the new group. The offset vanishes on this intersection by hypothesis. Apply Lemma~\ref{lem:literal-affine-independent} to the new group.

It gives zero projected offset on each new isotype kernel. Repeat on the individual types down the subnormal chain. At the end the offset projection on the trivial isotype of $N$ is zero on $N$. A fixed functional kills every nontrivial simple submodule, giving the assertion.
\end{proof}

For a path kernel the last lemma concerns a space of fixed functionals. The spaces at the different occurrences need not be disjoint. We only need their sum to contain every functional on the current grade.

\begin{lemma}\label{lem:literal-affine-span}
Let $U$ act on a raw linear module with summands on a transported list of occurrences $i$. In the stabilizer of $i$ take a subgroup $N_i$ trivial on its summand. Suppose the subgroups are transported by $U$ and are subnormal in $U$. On any semisimple subquotient $Z$ of the raw dual,
\begin{equation*}
    Z=\sum_i Z^{N_i}.
\end{equation*}
The assertion holds also for a restricted group and its displayed sublist whenever the same properties hold. In particular one can use the kernels of decorated paths followed by the indicated local linear map at top identity.
\end{lemma}

\begin{proof}
At $i$, the local dual is a quotient of a sum of copies of the permutation module on the cosets of $N_i$ in the position stabilizer. Send the coset of identity to each of a spanning list of vectors fixed by $N_i$. Inducing to $U$ gives the whole dual on that orbit, as a quotient of a sum of $\operatorname{Ind}_{N_i}^U 1$. Indeed representatives for the cosets of the position stabilizer identify the induced summands with the actual transported summands, one at each position of the orbit. Hence every simple constituent has a nonzero $N_i$-fixed vector for some $i$ by Lemma~\ref{lem:literal-prefix-clifford}.

Each simple summand of $Z$ contains such a vector. The indicated sum of fixed spaces is $U$-invariant because the $N_i$ are transported, so it contains that entire summand. This proves the formula. Restriction preserves the argument under the given hypotheses. For decorated kernels at top identity use Lemma~\ref{lem:interfaces-model-kernel-order}, intersecting the relevant chains on a tuple.
\end{proof}

Finally we give the operation that will be used twice, once for a grade and once for the entire affine comparison. All vector spaces in this operation are over the prime field. A map from the source to the destination has the form $v\mapsto m(a)v+d(a)$, so that
\begin{equation*}
             d(ba)=m(b)d(a)+d(b).
\end{equation*}
In particular, the image of a group of translations at the source is carried linearly to its image at the destination whenever the two groups correspond by conjugation.

\begin{lemma}\label{lem:literal-affine-correct}
Let actual maps in a group act affinely on a transported family of vector spaces, each with an origin. Let $P$ be transported normal subgroups acting by translations. Given the complete answer for sending zero into the translation image $d(P)$ at the destination, on each side and between sides, one can recover the exact zero answer on the original maps by polynomially many group and linear operations.
\end{lemma}

\begin{proof}
The additive maps $d|_P$ have elementary abelian images. Compute their kernels and lifts of vector bases on the actual permutation groups using Proposition~\ref{thm:basics-groups-operations}, for example using the homomorphism from $P$ into the additive space of translation vectors. For a nonzero translation image the prime $p$ divides $|P|$ and hence is at most the permutation degree. The additive space in coordinates acts faithfully on disjoint copies of $\F_p$ by coordinate addition. To correct a representative $a$ multiply on the left by a destination element $u\in P$ with $d(u)=-d(a)$. Then $d(ua)=0$. Do this also for each homogeneous generator on its own side.

The corrections cover the entire image modulo $P$ because the comparison before correction is saturated by $P$. Add the full kernel of $d|_P$. If a zero solution has the same image modulo $P$ as a corrected solution, their ratio is a translation in $P$ with vector zero. This proves that the generated answer is full. Corrections on projected summands separately would require a proof of the corresponding joint image equality.
\end{proof}
\fi

\section{Recovering the affine maps}\label{sec:prefix-return}
\ifoutline\else

We apply the preceding results to the displacement in the original coordinates. We specify the affine action available at each stage. At the entrance the action is on the raw sum of the local spaces. Once we pass to the quotient by the true translations the displacement there will be read through the shared map. The individual summands of the raw action will still be used to define the local readings.

\begin{definition}\label{def:literal-affine-return}
In a raw affine test assume $m(A_0)=1$ and use the following data \emph{at its entrance}. Write $M_i$ for the local spaces and put
\begin{equation*}
    M=\bigoplus_i M_i,\qquad
    D=d(A_0)^\perp\Le M^*,\qquad Z=D/E,
\end{equation*}
for a transported subspace $E\Le D$. A preceding comparison has returned exactly the maps satisfying $d\in E^\perp$ and has left the entire true $A_0$ available. Work on that group with its true reference, keeping the requirements already in force. Since $d(A_0)=D^\perp$, the new affine action on $Z^*=E^\perp/d(A_0)$ is induced by the whole $h$. Its displacement at $h(a)$ is $d(a)+d(A_0)$. In the selector construction of Lemma~\ref{lem:interfaces-products-eliminate}, $E$ is the span of the tested supported functionals $D_+$. A direction or a quotient at a later step is always an actual subquotient for the group acting at that step. In generated mode take $E=0$, so that no preceding comparison on forms is needed.

At a fixed occurrence alignment we have the whole projected group on the top, decorated path and the actual local tuple from which its linear map is read. For common linear readings the tuple is the same for all the indicated siblings, and the sibling designation at a prescribed role is carried by the higher data. The use of a stationary whole permutation to read a quotient matrix is allowed.

If individual covectors are used as indices, transport a covector $\xi$ by the dual map. The value at that index is a scalar with trivial linear action, since the target covector on $m(a)v$ has value $\xi(v)$. The decorated kernels on the shared image are subnormal at top identity. The hypotheses also apply after actual restrictions. The higher and fixed-role groups have the retained presentations of Definition~\ref{def:literal-prefix-fixed}, with fine kernel over the compact coordinate, and with the true single and paired narrowings whenever needed.

For the affine operation use the appropriate case of Definition~\ref{def:interfaces-contracts-comparison} with Definition~\ref{def:interfaces-contracts-witness}. In the general compact case require Definition~\ref{def:interfaces-contracts-support} on the actual tested restrictions of $Z$ and their indicated subquotients. In generated mode only the first affine operation, with medium compact and fine second coordinate, is used. The affine operations here are on one fixed-role projection or the true top, never on the full shared group.

For both forms of the reduction, require that the $h$ used to define $A_0,B$ be determined \emph{on the envelope} by the entire higher action and the designated paths as in Definition~\ref{def:literal-prefix-prefix}. Keep any prescribed higher reading as such in every participating comparison. In a pure translation $m(B)=1$ on the raw family. In the second form we allow $m(B)\ne1$ while $m(A_0)=1$, and the reduction can call Definition~\ref{def:literal-prefix-translation} in addition for the central discrepancy grades of Lemma~\ref{lem:literal-prefix-blind}. These latter calls are pure translations.
\end{definition}

Take one grade on the current direction, specified by a subspace $Y$ of its dual. Before testing all of $Y$ we factor out the translations belonging to its own linear kernel. In this calculation the current group has already been restricted by any earlier grades.

\begin{lemma}\label{lem:literal-affine-fiber}
On the attained affine fiber in Definition~\ref{def:literal-affine-return}, write $\Lambda$ for the attained shared image, $G$ for its top and $U=\ker(\Lambda\to G)$. Thus $U$ is the image of the current true top kernel in $\Lambda$. Let $Y$ be a transported subspace of the current dual which is semisimple for $U$, with one orbit of rational types. Write $d_Y$ for the offset projected to $Y^*$ and $L_0$ for the common linear kernel in $U$ on that space as in Lemma~\ref{lem:literal-affine-independent}. Put
\begin{equation*}
    Z_1=\bigl(d_Y(L_0)\bigr)^\perp\Le Y,\qquad
    Z_1^*=Y^*/d_Y(L_0).
\end{equation*}
The fixed evaluations on $Z_1^{N_i}$ are well defined through the actual occurrence alignment, the top, its decorated path and its local linear reading. Here $N_i$ consists of all elements of $U$ fixing the occurrence and its decorated path and acting trivially on the indicated local linear space. These data descend to the shared image since $m(A_0)=1$. The larger whole tuple used to read them can still depend on the lift. These evaluations are affine, their linear action is a subquotient of the supplied raw action on the relevant subgroup, and their simultaneous zero tests are equivalent to zero on $Z_1$.
\end{lemma}

\begin{proof}
The isotypes of $Y^*$ have conjugate kernels because the entering homogeneous group permutes them transitively. Apply Lemma~\ref{lem:literal-affine-independent} to $U$ on $Y^*$. Removing $d_Y(L_0)$ amounts to removing the separate $W_\lambda$ using one joint subgroup. A nonzero quotient of an isotypic summand is a sum of copies of the same simple module. Thus each remaining nonzero isotype still has the same linear kernel. Its offset now vanishes on that kernel. Hence Lemma~\ref{lem:literal-affine-evaluate} applies on every $N_i$. Subnormality follows from the stated data, using images and intersections when passing to the current shared group.

For clarity put $Q_i=Z_1^{N_i}$ and let $\mathrm{ev}_i:Z_1^*\to Q_i^*$ be restriction. A lift $a$ carrying $i$ to $i'$ transports $Q_i$ to $Q_{i'}$ in the dual action, since it transports the corresponding kernels. Hence there is an induced affine map $\psi_a$ given by
\begin{equation*}
    \psi_a\bigl(\mathrm{ev}_i(v)\bigr)
       =\mathrm{ev}_{i'}\bigl(m_1(a)v+d_1(a)\bigr),
\end{equation*}
where $m_1,d_1$ are the action and displacement on $Z_1^*$. Here $m_1(a)$ maps the annihilator of $Q_i$ to that of $Q_{i'}$.

If two lifts $a,b$ have the same required occurrence reading, the shared image of $ba^{-1}$ lies in $N_{i'}$. Its linear action is identity after this evaluation, and its evaluated offset is zero by Lemma~\ref{lem:literal-affine-evaluate}. Thus $\psi_b=\psi_a$. These maps compose by the affine law on the lifts. Compute a generator map by any actual lift and subsequent evaluation, keeping the original projection in order to return all maps.

The $Q_i$ are subspaces of $Z_1$ invariant under the indicated position stabilizers. They are therefore subquotients of the raw dual for these stabilizers. The quotient evaluations inherit the flags and subquotient maps by intersections and images. No exactness of modular fixed spaces is used. Since the fixed spaces span $Z_1$ by Lemma~\ref{lem:literal-affine-span}, a vector vanishes on $Z_1$ exactly when every one of these restrictions vanishes.
\end{proof}

We have obtained affine tests on groups small enough for the available operations. For a nontrivial type these are tests at specified occurrences. For a trivial type we can work on the top itself. In both cases there will be a correction on a single group of translations. We give the return procedure of \citet[Appendix~J.4]{HJSub26} in the notation of the two kernels.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:literal-affine-affine-return}
Under Definition~\ref{def:literal-affine-return} there is a reduction of exact zero on the original test to the stipulated affine operations, fixed-address operations and strictly shorter comparisons. In the second form it also uses pure translations on central discrepancies at the same height. On each run at most $\dim Z$ successive grades are needed for the entering affine fiber. This bound counts the grades of that fiber alone. All returns are on the actual groups with their complete preimages.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Quotient by the true translations.} First verify the action on $Z^*$. The true shared kernel translates by $d(A_0)$. Conjugation by a true map transports this entire subspace. In the attained group $d$ takes values in $E^\perp$. Two lifts of the same $h$ have offsets differing by a vector of $d(A_0)$ and identical linear parts. This gives the action on the true shared image. We use no action of the larger envelope on this quotient. Even in the pure selector case, where $d(B)\Le E^\perp$, some elements of $B$ can have nonzero displacement modulo $d(A_0)$.

\textup{(2)}\enspace \emph{Choosing a grade.} On a nonzero remaining fiber take one simple submodule of the dual for $U$, the kernel on the actual top in the current shared group. Take the span $Y$ of all its translates under the homogeneous group. The sum is semisimple for $U$ since each translate is simple, and its types form one orbit. Transfer it to the other side by one allowed cross-map when present. With no cross make the two choices independently. Compute the span by closure under generators. Composition series, isotypes and kernels are provided by Proposition~\ref{thm:basics-groups-operations}.

\textup{(3)}\enspace \emph{Testing the grade modulo its translations.} Compare first on $Y^*$. For the trivial $U$-type the whole of $U$ acts by translations. Remove $d_Y(U)$ there. The induced action is through the true top, so one affine operation there suffices. In the rest of this step and the next suppose the types are nontrivial. Use Lemma~\ref{lem:literal-affine-fiber}. At each role alignment take its whole projection on the retained tuple. The evaluated affine maps descend to this projection, even though a particular tuple might contain more information than the linear part.

Compute the complete maps by the stipulated affine operation, using the actual witness cover. The successful maps form a legal table, since the evaluated maps transport, compose and invert. If several sibling requirements concern one common tuple, impose their maps together by Definition~\ref{def:literal-prefix-fixed} on that tuple. Their positions move through the prescribed higher data at this role.

\textup{(4)}\enspace \emph{One common map.} In the pure case the resulting tables are unchanged by $B$ at shared identity. To check this, multiply a tuple by a local element of the destination $B$-image. Both the old and new tuple are attained by true maps, by the single narrowing at this alignment. They agree on the top, on every decorated shared path being read and on the \emph{raw linear} reading, since $m(B)=1$. Their true lifts can differ on other shared paths. Nevertheless Lemma~\ref{lem:literal-affine-fiber} shows that their evaluated affine actions agree. The argument requires no vanishing statement for the offsets of $B$.

Thus in the pure case Corollary~\ref{cor:literal-prefix-blind} applies. In the second form the identical argument gives invisibility to $A_0$. Freeze the narrowed $A_i,B_i$ at this join. Use Lemma~\ref{lem:literal-prefix-blind} with $C_i=A_i$ and the genuine central translations. A restricted shared-identity group is still inside the one frozen for its current join. In each case agreement on the higher data and paths gives agreement on $h$, also for the witnesses from the envelope. Hence the evaluations are imposed at one common $h$ and by Lemma~\ref{lem:literal-affine-fiber} they suffice.

\textup{(5)}\enspace \emph{Correction on a grade.} In either case apply Lemma~\ref{lem:literal-affine-correct} with the full preimage of $L_0$ on the current group, or with the preimage of $U$ on the trivial type. On $Y^*$ these groups act by translations with exactly the image factored out in step \textup{(3)}. This completes the affine grade, including its kernel. The point condition can stay on the true reference with its own predecessor domain and the original raw observations.

Temporary tables used in solving that condition can be discarded. If $\cW_{\mathrm{old}}$ denotes the direction before this grade, the new direction is
\begin{equation*}
    \cW_{\mathrm{new}}=\ker(\cW_{\mathrm{old}}\longrightarrow Y^*).
\end{equation*}
After the attained point condition, the offset belongs to $\cW_{\mathrm{new}}$ and the linear maps preserve it. This fiber has the same origin. Its dimension has dropped by $\dim Y>0$. Recompute the groups, submodule and surviving types for its next grade.

\textup{(6)}\enspace \emph{Correction on the raw space.} When the remaining fiber is zero we have exactly the maps preserving zero modulo $d(A_0)$. Write $r$ for the projection of the attained group to the original reference. Use Lemma~\ref{lem:literal-affine-correct} once more with $r^{-1}(A_0)$, while any earlier witnesses are still present. This group projects onto the entire original $A_0$, since the test on $E$ retained that subgroup and every subsequent grade was imposed through $h$. Its translation image is exactly $d(A_0)$, as the raw test is read on the reference. This last correction belongs to the whole original shared fiber and is separate from the isotype correction. The ultimate answer is the literal zero of the raw test. Return that condition and the actual lifted generators on the entering domains. Its intermediate affine point conditions are no longer needed.
\end{proof}

\Needspace{12\baselineskip}
\begin{remark}\label{rem:literal-affine-order}
During Proposition~\ref{prop:literal-affine-affine-return} the only new ordered conditions needed on the true reference are the completed affine grades of its remaining fiber. Their directions are subquotients of $Z^*$ on their predecessor groups, by construction. Given the predecessor, each displacement and linear part is read from the raw slot actions and the specified shared movement. A test of an intermediate grade of a fiber can be complete while the remaining fiber is still open. It contributes its ordered condition and does not supply a completed private comparison for that fiber.

A product witnessing the earlier test on $E$ is still kept with all its original conditions and its exterior. These conditions remain when omitting an ordered grade on the designated reference. A real correction in the current group is carried out before projecting its private witnesses. The final literal equations replace all temporary structures of this call only upon return to its own entering domain.
\end{remark}

In the example at the beginning of the chapter, the equality with a reference was an equation of translations. In general a letter on a path may itself be affine, and the group acting over the preceding letters may have nontrivial linear image. We next consider how to obtain the required affine comparison from such a letter.
\fi
\space%
\fi

\ifnum\LastChapter>24
\chapter{Affine equations with a moving kernel}\label{ch:packets}
\ifoutline\else
We have two tasks left at the current height. One is to require the actual maps at the given roles to belong to a legal table. The other is to send zero to zero in an affine action in which the linear part can depend on the lift of the shared map. Even the first task leads to the second. At an elementary abelian chief section of a local group, the cosets that have to be compared can be made into an affine space.

There is a useful way of treating many occurrences of a simple module together. Consider a sum of copies of a simple module for the true shared kernel $A=A_0$. If a map in $A$ acts linearly trivially on just one copy, it acts linearly trivially on all of them. Thus we may have a linear prescription at a single occurrence and a translation test on an entire sum. We need to know how to force the same prescription in all the tests that use this occurrence.

We develop the method of \citet[Appendices~J.5 and~J.6]{HJSub26}. First we assume that the ambiguity in the linear action comes only from the envelope. We then use this case to treat a nontrivial linear action of $A$. In the latter argument we will show that an affine point is fixed by considering the space of differences of points of a single orbit. Finally we identify the simultaneous inner automorphisms available for the nonabelian chief sections.
\fi

\section{A linear prescription at one occurrence}\label{sec:literal-packets}
\ifoutline\else

Use the three tasks in Definition~\ref{def:interfaces-model-task} and the groups in Definition~\ref{def:interfaces-model-system}. All comparisons are on the currently attained maps, with any indicated individual and paired narrowings. In particular $A$ and $B$ always mean kernels for the same shared map, taken in the true group and the envelope, respectively.

\begin{definition}\label{def:literal-packets-occurrences}
Write $A=A_0$ at the current entrance. We use a family of occurrences $(i,j)$, with the second designation absent when unnecessary. The parent and decorated path of $i$ are shared. The sibling designation $j$ moves by the higher action. The actual common local tuple is denoted by $x_i$, including the corresponding position, decorations and top.
Every linear action at $(i,j)$ is read from that tuple. A displacement at $(i,j)$ may use a further specified map there. Write $M_{ij}$ for the local summand and $M=\bigoplus_{i,j}M_{ij}$ for the full direction. A linear map $m_{ij}(x_i)$ goes from $M_{ij}$ to the summand at the transported occurrence.

Unless a reduction explicitly allows reducible summands, the coefficient summands are in one prime characteristic and are irreducible for the corresponding \emph{true} fixed-occurrence action. They form one transported family under the attained comparison. For an arbitrary transported list proceed as follows. At one occurrence choose a maximal proper invariant subspace for its stabilizer and use the simple quotient. Transport this choice to its orbit. The choice is independent of the transports by invariance under the stabilizer. If there is no cross, do this separately on the two sides.

After prescribing zero on the quotient, pass to its kernel on the attained fiber. Retain the condition just imposed on the original occurrences, so any later corrections must preserve it. Recompute simple quotients when an intervening strict restriction changes the group. The local linear action always uses the common tuple, also on the transported subquotients.

We work with the actual whole tuples when pinning a local action. If two source copies have the same fixed-position group $F$ and are to have equal images under a homomorphism $f$, the allowed pairs on the homogeneous side form
\begin{equation*}
    \{(u,v)\in F^2:f(u)=f(v)\}=\diag(F)\,(1\times\ker f).
\end{equation*}
Indeed $f(u)=f(v)$ holds exactly when $u^{-1}v\in\ker f$. On a fixed cross use a common occurrence transport to identify the two sides. Thus this equality uses a permutation preimage even when $f$ is a matrix action without a specified small faithful permutation realization. Further restrictions on the pair use Definition~\ref{def:literal-prefix-fixed}.
\end{definition}

We call the sum belonging to one rational type, taken over \emph{all} occurrences where it is present, a \emph{packet}. We will specify the group whose types are used. An \emph{anchor} at $i$ is a variable $v_i$ for the actual local tuple, adjoined to the higher data of the comparison. We will have two uses for an anchor.
\begin{itemize}[leftmargin=1.8em]
\item When $m(A)=1$, an anchor will prescribe a common linear reading. It will be enough to have witnesses in the envelope.
\item When $m(A)\ne 1$, we will ask if a prescribed $v_i$ extends to a true map carrying a point of a packet quotient to its target.
\end{itemize}
In the first case we use the following consequence of the nilpotent quotient in Corollary~\ref{cor:literal-prefix-difference}. The second assertion of the lemma is needed when we come back to this case after imposing a prescription.

\begin{lemma}\label{lem:literal-packets-prime}
Suppose $m(A)=1$ on an irreducible comparison. Then $m(B)$ is nilpotent of order prime to the coefficient characteristic $p$. More generally, if $U\triangleleft D$ and both are normal in an irreducible linear group $F$ over $\F_p$, with $D/U$ nilpotent, then $C_D(U)$ is nilpotent of order prime to $p$.
\end{lemma}

\begin{proof}
In the first assertion $B$ fixes all occurrences. At a single occurrence $(i,j)$ the designation $j$ is already fixed at top identity. By narrowing, the fixed-occurrence projection of the envelope is that of the true group. Hence the linear image of $B$ is normal in the full irreducible image and factors through $B_i/A_i$, using the actual current occurrence projection with its top. This quotient is nilpotent by Corollary~\ref{cor:literal-prefix-difference}. A normal nilpotent subgroup of an irreducible linear group has characteristic Sylow $p$-subgroup.

This Sylow subgroup is normal in the full group. Its orbits on the nonzero vectors have sizes powers of $p$, and the number of these vectors is prime to $p$. Hence it fixes a nonzero vector. Its fixed space is invariant under the full group and is therefore the whole space. The Sylow is trivial. The joint image of $B$ lies in the product of these nilpotent $p'$-groups, proving the claim.

For the second assertion the map of $C_D(U)$ into $D/U$ has kernel $Z(U)$, central in $C_D(U)$. A central extension of a nilpotent group is nilpotent, by one further step of the lower central series. This centralizer is normal in $F$, so the same Sylow argument applies.
\end{proof}

The reductions use the following operations. The distinction between these operations and the tasks being reduced will be important for the induction on height.

\begin{definition}\label{def:literal-packets-packet}
Assume the fixed-address and shorter operations of Definition~\ref{def:literal-prefix-prefix}, the pure operation of Definition~\ref{def:literal-prefix-translation}, and the applicable affine operations with all their hypotheses, including the witness and support data of Definition~\ref{def:literal-affine-return} on the indicated remainders. Keep both true and literal actions with narrowings on the specified real projections. On the envelope the higher action and the designated paths must determine the entire $h$ in both forms of affine return. A local anchor added to $h$ must therefore be included in the higher projection of each comparison sharing it.

On introducing a local anchor $v_i$, take all its stationary readings as higher data. Its movement is on a real projected tuple in the appropriate group, with no independent stationary permutations. When a witness comparison uses a copied reference it specifies whether the ordered point conditions belong to that reference.

For a general shared-linear input we additionally allow the local-map task on its common occurrence $i$. This additional operation is never used to implement an elementary chief condition inside that very local-map task.
\end{definition}
\fi

\section{Linear ambiguity of order prime to the characteristic}\label{sec:packets-coprime}
\ifoutline\else

For a simple example, on $M=\F_3^2$ take the affine group generated by simultaneous translation by $(1,1)$ and the map
\begin{equation*}
        (x,y)\longmapsto(1-x,-y).
\end{equation*}
The latter map inverts the translation and is an involution. The image of the linear action has order two, and both coordinates have the same nontrivial type. The translation vectors form exactly the diagonal. Thus we can cancel the offset $(1,0)$ of the involution on either coordinate separately. We cannot cancel it on the packet, which in this case is the whole space.

This is why we work with a translation image on the original sum. We will first ask for zero modulo that image by an operation on packets. The ambiguity left inside this image will be treated on a different quotient.

\begin{proposition}\label{prop:literal-packets-coprime}
Suppose on the tested raw direction $M$ that $m(A)=1$ and $N=m(B)$ is a nilpotent $p'$-group. The local summands need not now be irreducible. Put
\begin{equation*}
    P_B=d(B\cap\ker m),\qquad D=d(A)^\perp,\qquad D'=P_B^\perp.
\end{equation*}
Here $P_B$ consists of the vectors of the translations in the affine image of $B$. In particular $d(A)\Le P_B$ and $D^\prime\Le D$. Use the operations in Definition~\ref{def:literal-packets-packet} without its extra local-map task.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Anchored pure translations, prefix joins and central discrepancies give exactly the true maps satisfying $d\in P_B$, with all of $A$ available.
\item The remaining direction has dual $D/D'$, with $D$ and $D'$ computed using the \emph{original} translation spaces. The second form of Definition~\ref{def:literal-affine-return} on this dual gives the whole zero answer. If $B=A$ use the pure operation directly.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Removing the translations of the envelope.} The additive group $P_B$ is the translation image in the affine image of $B$. It is a submodule for $N$ and is transported by all the actual maps, by conjugating translations. On $M/P_B$ the affine action of $B$ factors through $N$. Every $\F_p N$-module is semisimple here. Indeed average a projection to any invariant subspace over $N$ to obtain an invariant complement. Thus $M$ and $P_B$ split by the rational $N$-types. In particular the summand at $\lambda$ in the quotient is $M_\lambda/(M_\lambda\cap P_B)$, where $M_\lambda$ is the packet in $M$.

For a type $\lambda$ occurring in one local summand its linear kernel there on that type equals its kernel on the whole $M_\lambda$. Both are kernels on sums of the same simple type. In the quotient by $P_B$ that kernel acts also with zero offset on the type. Its affine image there is a subgroup of translations and has order prime to $p$.

\emph{The anchored tests.} At a fixed alignment $i\to i'$ choose a variable $v_i$ in the whole local table with its indicated top, shared across every incidence $j$. For each displayed $(i,j,\lambda)$ require a witness $u$ in the \emph{literal envelope} over the indicated $h$, with
\begin{equation*}
    m_{ij}(u_i)=m_{ij}(v_i),\qquad
    \operatorname{pr}_{\lambda'}d(u)=0,
\end{equation*}
on the entire destination type $\lambda'$. The first equality is on the displayed occurrence and the second includes every occurrence of the type. In particular, with $M_{ij,\lambda}=M_{ij}\cap M_\lambda$, the second equality ranges over all target positions $(r,s)$ with $M_{rs,\lambda'}\ne0$. A different displayed incidence can have its own witness.

The local type move through $v_i$ is well defined. The type carried by an actual transport is determined at its displayed nonzero summand, since the decomposition by $N$ there is the restriction of the global isotypic decomposition. Also $N$ fixes its own rational type names. In particular all envelope lifts of a common $h$ induce the same move of these names.

Write $g$ for the top value of $h$. Hold $(g,v_i)$ as higher data and $(h,v_i)$ as the shared movement. Prescribe the first equality by the actual map preimages of Definition~\ref{def:literal-packets-occurrences}. At $(h,v_i)=1$ the witness belongs to $B$ and acts linearly trivially on the displayed summand. By the kernel identity it acts linearly trivially on the entire tested isotype.

The second requirement is therefore a pure translation on that packet. The reference of this child is the literal entering system with the first equality. There is no extra copy of the old ordered point tests. Its exact zero is returned on that entering system.

\emph{Sharing the readings.} For each fixed $i$ combine the completed packet witnesses over $(h,v_i)$ by Lemma~\ref{lem:literal-prefix-prefix}. At this fixed $i$ read first $j$ through $g$, then $\lambda$ through the induced map at the indicated summand. Both moves use only $(g,v_i)$. In particular, the one anchor at this stage is already a higher coordinate. Then combine all $i$ over $h$ using the one true reference. At this second merge keep all $v_i$ in the displayed exterior until the next test. For the true reference $x$ with local tuple $x_i$, the remaining condition at $i$ is the single legal pair table
\begin{equation*}
    (m_{ij}(v_i))_j=(m_{ij}(x_i))_j.
\end{equation*}
The components of each list use one tuple on that side.

At shared identity of this product envelope each reference entry belongs to its original $B$-image. Each $m_{ij}(v_i)$ entry does also, separately for the displayed position, because a packet witness there was in $B$ with that linear map. A nonzero summand has a displayed type, and zero summands impose no linear condition. Hence the joint action on the two lists is contained in a product of the individual nilpotent images.

Consequently the image of the shared kernel in the product of the two list actions is nilpotent. This argument works even if there is no single old $B$-lift of the anchor list. Let $\widehat B_i$ be the image at this pair of the kernel of $h$ in the product envelope. Take $C_i$ to be the kernel on $\widehat B_i$ of the two list actions together. It is normal in the full role group and contained in the equality table. The quotient $\widehat B_i/C_i$ embeds in the product just described, hence is nilpotent. Apply Lemma~\ref{lem:literal-prefix-blind}. All required witnesses retain their equations while this match is made.

\emph{Exactness.} If a true reference $x$ has $d(x)\in P_B$, take $v_i=x_i$ and choose one destination $b\in B\cap\ker m$ with $d(b)=-d(x)$. Then $bx$ supplies every packet witness. Conversely for any displayed type compare an accepted witness with the reference.

The destination ratio $u x^{-1}$ lies in $B$ and acts linearly trivially on the displayed occurrence by the two equalities. It acts trivially on that type of $M/P_B$, including the offset. Thus the reference has zero displacement there. This holds for every type and their sum is the whole quotient. All of $A$ survives on the reference since $A\Le B\cap\ker m$ and hence $d(A)\Le P_B$.

\textup{(2)}\enspace \emph{The original discrepancy.} The affine direction left on the whole shared movement is $P_B/d(A)$, whose dual is $D/D'$. Here $P_B$ was computed before making any packet tests. In Definition~\ref{def:literal-affine-return} we have used $E=D^\prime$, since its annihilator is exactly the preserved translation image $P_B$. Keep the complete product of packet witnesses during the return. At this stage the shared map is the original $h$. The new $v_i$ remain as variables in the product, with their matching equations, outside this $h$. An anchor of an enclosing call is still in the higher data if it was there at the entrance. The reference has its previous ordered tests and the actual shared kernel still projects onto all of $A$.

Use Proposition~\ref{prop:literal-affine-affine-return}, including the central discrepancies for the tables invisible to $A$. Correct by the full preimage of the original $A$ on the reference and return the literal zero test on the original slots. In the generated case $B=A$ makes the starting action a pure translation and no packet product is necessary.
\end{proof}
\fi

\section{Choosing a chief section}\label{sec:packets-chief}
\ifoutline\else

Consider a local-map task. We are given a legal table $\cL$ at the roles of the task. We call this table \emph{permanent} to distinguish it from the larger tables used to approximate it. We may reduce a permanent table by a necessary condition, including a condition obtained by forgetting all but part of the data of a successful map. This reduction commits us to the smaller table throughout the rest of the task. It need not have computed the subgroup satisfying the condition.

We will use an intermediate table obtained by allowing multiplication on the left at the destination by a normal subgroup of the local automorphism group. With the subgroups transported, the new table is again legal. The step that determines which sections to use is as follows.

\begin{lemma}\label{lem:literal-packets-chief}
Let $\cL$ be a permanent legal table of a local-map task. We use the local-map comparisons in which, after fixing the top and shared paths, the only free endpoints are whole stationary maps. Recall the two kinds of next-map comparisons in Definition~\ref{def:literal-prefix-prefix}. Intersect each legal entry with the current whole readings for its alignment, including the specified top. For each entry $i\to i'$ impose $A_{i'}\cL_{ii'}$ by Lemma~\ref{lem:literal-prefix-blind}. Repeat on the attained restriction until the group and entries are unchanged. At stability let
\begin{equation*}
    S_i=A_i\cap\cL_{ii}.
\end{equation*}
Here $A_i,B_i$ are the current images of the shared kernels at $i$, and $F_i$ is the full group of current readings there. For a transported orbit of unsolved roles there are $F_i$-normal subgroups $W_i<U_i\Le A_i$ with
\begin{equation*}
    U_i/W_i=N_i\text{ chief},\qquad
    U_i S_i=A_i,\qquad W_i S_i<A_i.
\end{equation*}
The condition $W\cL$ on this orbit is necessary and strictly restricts the true homogeneous maps. If $N_i$ is elementary abelian this condition is an affine test of the kind in Definition~\ref{def:literal-packets-occurrences}, with zero exactly on $W\cL$.
\end{lemma}

\begin{proof}
The enlarged table is invisible to $A_i$ by normality and can be imposed by Lemma~\ref{lem:literal-prefix-blind} using Corollary~\ref{cor:literal-prefix-difference}. Intersections and preimages are on the original actions. If the current homogeneous group falls, restart with its actual images. With the groups unchanged an entry can be restricted only to the empty set or to a coset of a smaller group, unless it too is unchanged. Thus the stabilization terminates. At a stable role the full local group satisfies $F_i=A_i\cL_{ii}$, and every current candidate between roles has a corresponding factorization. If $S_i=A_i$, then every current reading into $i$ is legal.

Otherwise choose a chief series through $A_i$ under $F_i$ and descend until supplementing $S_i$ first fails. This gives the two indicated terms. Transport the normal series through the current maps. Legal maps carry $S_i$ to the corresponding destination, and each current map has a legal part up to an element of $A_{i'}$. Consequently the two supplement conditions hold throughout the orbit.

An element in $A_i\setminus W_i S_i$ has an actual $A$-lift since $A_i$ is that image. Its map fails $W\cL$. This proves strictness for the homogeneous condition, while every legal map passes. The enlarged cosets are computed using normality and their genuine generators.

For an elementary grade write $R_i=W_i S_i/W_i$. Then
\begin{equation*}
    A_i/W_i=N_i R_i,\qquad N_i\cap R_i=1.
\end{equation*}
Indeed $N_i\cap R_i$ is invariant under legal automorphisms and under $N_i$ since the latter is abelian. Together they generate the action of $F_i$ on this section, since $F_i=U_i\cL_{ii}$ and $W_i$ acts trivially. Chief minimality and $W_i S_i<A_i$ give trivial intersection. Each left coset of $R_i$ in $A_i/W_i$ consequently has a unique representative in $N_i$. We use these representatives as the points, with the identity element as zero.

For a candidate $x:i\to i'$ we have
\begin{equation*}
    x\in A_{i'}\cL_{ii'}
      =U_{i'}S_{i'}\cL_{ii'}=U_{i'}\cL_{ii'}.
\end{equation*}
Choose a legal $y$ with $x y^{-1}\in U_{i'}$. Send the coset represented by $n$ to the coset represented by $x n y^{-1}$ on the destination, modulo $W_{i'}$. A different legal choice changes this expression by right multiplication in $R_{i'}$. The formula respects changing a representative by $R_i$ since $y$ transports the legal subgroup and $W_i$. Taking the product of legal choices for composable maps verifies composition. We have
\begin{equation*}
    x n y^{-1}=(x n x^{-1})(x y^{-1}).
\end{equation*}
This gives an affine law, with linear part conjugation by $x$ on $N_i$. Its displacement is zero precisely when $x\in W_{i'}\cL_{ii'}$. Chief minimality is irreducibility for the indicated true fixed-role action.
\end{proof}
\fi

\section{A nontrivial linear action of the true kernel}\label{sec:packets-anchor}
\ifoutline\else

Suppose the choice of a chief section has led to an affine point condition, or we have started with a shared linear reading. We return to one transitive family as in Definition~\ref{def:literal-packets-occurrences}. For $m(A)=1$ we may use Lemma~\ref{lem:literal-packets-prime} and Proposition~\ref{prop:literal-packets-coprime}. So suppose $m(A)\ne1$.

We will first remove the translations coming from $A$ on the separate packets. Each anchor will ask about a point of one resulting quotient. We display its two uses in Table~\ref{tab:packets-anchor}. In the second line, $A_{\lambda'}$ denotes the kernel on the destination packet. In both lines the zero condition on the witness will still be imposed on all occurrences of the packet.
\begin{table}[htbp]
   \centering
   \small
   \begin{tabular}{@{}llll@{}}
   \toprule
   Linear action & Types for & Witness $u$ & Local requirement \\
   \midrule
   $m(A)=1$ & $m(B)$ of order prime to $p$ & envelope & $m_{ij}(u_i)=m_{ij}(v_i)$ \\
   $m(A)\ne 1$ & $A$ & true group & $u_i v_i^{-1}\in\operatorname{pr}_{i'} A_{\lambda'}$ \\
   \bottomrule
   \end{tabular}
   \caption{Tests used with an anchor $v_i$ at a displayed occurrence.}
   \label{tab:packets-anchor}
\end{table}

\begin{lemma}\label{lem:literal-packets-anchor}
Suppose $A$ acts nontrivially on the linear part of one transitive family with irreducible local summands in Definition~\ref{def:literal-packets-occurrences}. Write $M_\lambda$ for the rational isotypes under $A$. Set
\begin{equation*}
    A_\lambda=\ker(m|_{M_\lambda}:A\to\GL(M_\lambda)),
    \qquad W_\lambda=\operatorname{pr}_\lambda d(A_\lambda),
    \qquad A_*=\bigcap_\lambda A_\lambda.
\end{equation*}
A displayed incidence $(i,j,\lambda)$ means that $M_{ij,\lambda}=M_{ij}\cap M_\lambda$ is nonzero. In this lemma use the types for $A$. The calculation in Proposition~\ref{prop:literal-packets-coprime} uses the types for its own $m(B)$. At each such incidence define a table on the local map $v_i$. Require the existence of a true map with this indicated local map, transporting the point zero of $M_\lambda/W_\lambda$ to its target zero. There is no independent prescription on the offset map at $(i,j)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item One can compute this table by a true reference $u$ with the two tests
\begin{equation*}
    u_i v_i^{-1}\in \operatorname{pr}_{i'} A_{\lambda'},
     \qquad \operatorname{pr}_{\lambda'}d(u)=0.
\end{equation*}
Here $\operatorname{pr}_{i'}$ takes the true local image and $\operatorname{pr}_{\lambda'}$ takes the coefficient projection to the destination isotype. The comparison now keeps the entire stipulated tuple $v_i$ in the higher data. The shared movement is $(h,v_i)$.
\item At this anchored zero test the true shared kernel acts linearly trivially and its envelope has nilpotent $p'$ linear image on the packet. Consequently the computation uses Proposition~\ref{prop:literal-packets-coprime}, or just the pure operation in generated mode.
\item The corrections available to $A_*$ are precisely $\bigoplus_\lambda W_\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Occurrence transport and exactness.} At each incidence the projection of $A$ is normal in the true fixed-occurrence group. By Lemma~\ref{lem:literal-prefix-clifford} restriction to $A$ is semisimple with one orbit of simple types there. They are nontrivial, since the family is transitive and the action of $A$ is nontrivial. The types over all occurrences are conjugate under the whole true action. Their labels move through $h$, since conjugation by $A$ preserves its own rational types.

At a displayed occurrence the move of the type is already determined by the actual projected tuple $v_i$. Indeed a lift inducing identity there acts as identity on the summand and sends its isotypic spaces to those of the transported types. On a nonzero isotypic space this forces equality of type. Thus each input label and its actual image can be used as a fixed-role incidence. The subgroups $A_\lambda$ are transported by conjugation. Each acts by translations on its packet, so conjugation transports the spaces $W_\lambda$ by the linear parts of the maps. The quotient affine action on $M_\lambda/W_\lambda$ is well defined along these transported packets. Each $A_\lambda$ acts trivially there by definition.

If a witness has the exact map $v_i$ and correct quotient point, a destination element of $A_{\lambda'}$ corrects its entire $\lambda'$-offset, allowing the stated ratio at $i'$. Conversely given the two tests, multiply on the left by a lift in $A_{\lambda'}$ of the inverse of that ratio. The local map becomes $v_i$ and the quotient point remains correct. This proves the equivalence.

For computation fix the source incidence, its candidate target and the source and target packet types. Use actual local projected maps with that incidence alignment. The displayed ratio condition is a subgroupoid condition by transport of $A_\lambda$. At fixed coordinates it is imposed by the diagonal and the actual subgroup on one side as in Definition~\ref{def:literal-packets-occurrences}. Intersect with the current map tables. Use one true reference $u$, including its old ordered conditions, and keep $v_i$ exterior.

A displayed incidence suffices to specify the transport of the entire packet. To see this in the envelope as well, use the original paired narrowings of $i$ with each other incident endpoint before pinning. For an envelope witness $u$, its reading $u_i$ transports the displayed space to the space specified by $v_i$, by the ratio condition. A true realization of each such pair gives the same transported type from the displayed incidence, and gives the actual local map at the other endpoint. Thus it transports the corresponding summand there. Inversion gives equality of the entire packet spaces.

The true realization of each pair also sends the sum of the other local isotypic spaces to the corresponding sum at the destination. It permutes the full decomposition, also at the displayed occurrence. Hence
\begin{equation*}
             \operatorname{pr}_{\lambda'} m(u)=m(u)\operatorname{pr}_{\lambda}.
\end{equation*}
The projected displacement satisfies the affine law in the anchored envelope. We have used no single true lift for all the pairs.

\textup{(2)}\enspace \emph{The linear image after pinning.} At $(h,v_i)=1$ a true $u$ belongs to $A$. Its local tuple $u_i$ is the projection of some member of $A_\lambda$, so $u$ is linearly trivial on $M_{ij,\lambda}$. The kernel in $A$ on this summand is exactly $A_\lambda$ because every nonzero sum of copies of the same simple $A$-type has that kernel. Hence $u\in A_\lambda$ and acts linearly trivially on the whole packet.

Let $b$ instead be in the anchored envelope kernel. Its reference component belongs to the original $B$ and its reading at $i$ agrees with one from $A_\lambda$. For each other incident position $a$ use the paired narrowing to choose a true map $t\in V$ at top identity realizing the two entire readings at $i,a$. The map $t$ preserves the displayed type and acts linearly trivially there.

Consequently for every $c\in A$ the commutator $[t,c]$ lies in $A_\lambda$. Indeed it lies in $A$ by normality in $V$, and on the displayed space the two linear actions commute. This space is faithful for $A/A_\lambda$. In particular $t$ preserves the $\lambda$-space at $a$ and centralizes the image of $A$ on it. So does the local linear action of $b$ there.

In the original fixed-occurrence inertia group at $a$, before the pin, take its linear image on the $\lambda$-space. It is irreducible. Otherwise, choosing a nonzero proper invariant subspace there and transporting it to the other isotypic spaces would give a proper nonzero invariant sum in the original irreducible summand. Let $D_a$ be the image there of the type stabilizer in the local $B$-image and $U_a$ the image of $A$.

Intersecting the two old normal images with the type stabilizer, and then mapping to the displayed space, shows that both are normal in this inertia image, and $D_a/U_a$ is nilpotent as a section of the original local $B_a/A_a$ by Corollary~\ref{cor:literal-prefix-difference}. Therefore $C_{D_a}(U_a)$ is a nilpotent $p'$-group by Lemma~\ref{lem:literal-packets-prime}. The anchored ambiguity lies in a product of these centralizers. Apply Proposition~\ref{prop:literal-packets-coprime} to the resulting real packet test. With no distinction between true and envelope kernels the first paragraph already gives the pure case.

\textup{(3)}\enspace \emph{One correcting image.} The kernels of the rational types in $A$ have equal index by conjugacy. The linear restriction is semisimple. Apply Lemma~\ref{lem:literal-affine-independent} on the current family. It gives $d(A_*)=\bigoplus_\lambda W_\lambda$, as asserted.
\end{proof}

We must now explain how much the anchored comparisons determine. The issue is that their witnesses need not be the same. For one affine point $z$, the comparisons will show that every point in $Az$ can be obtained from $z$ even while fixing the entire local map at a specified display. We can take any display we please. We give an argument with the span of this orbit, which avoids descending through successive socles of the packet dual.

\begin{lemma}\label{lem:literal-packets-unique}
In the setting of Lemma~\ref{lem:literal-packets-anchor}, assume every displayed prescribed local map of an $a\in A$ has a witness in the true top kernel $V$ fixing the packet point with that map. It suffices to prescribe the map up to a factor realized in $A_\lambda$. Then the zero point of every packet quotient $M_\lambda/W_\lambda$ is its unique $A$-fixed point.
\end{lemma}

\begin{proof}
Work with one type $\lambda$ and the point $z$ given by zero in $M_\lambda/W_\lambda$. Let $P$ be the subgroup of the stabilizer of $\lambda$ in $V$ preserving the set $Az$. We use it only in the proof. No point orbit needs to be computed. We have $A\triangleleft P$, and every element of the type stabilizer in $V$ fixing $z$ belongs to $P$ by normality of $A$.

For a displaying incidence $(i,j,\lambda)$ let $L_i\Le P$ fix the decorated address and the entire local tuple at $i$. Here $j$ is fixed at top identity. By Lemma~\ref{lem:interfaces-model-kernel-order} and restriction to $P$, the subgroup $L_i$ is subnormal in $P$. Since $A$ fixes the address, and $L_i$ is the kernel of a homomorphism on its stabilizer in $P$,
\begin{equation*}
             [A,L_i]\Le A\cap L_i\Le A_\lambda.
\end{equation*}
The last inclusion follows from faithfulness of the displayed space for $A/A_\lambda$. Thus $A$ and $L_i$ commute on the packet quotient, including the affine parts of their actions.

For $a\in A$ take the prescribed witness $t$. Its local reading preserves the displayed type, so it stabilizes $\lambda$. It fixes $z$ and thus belongs to $P$. By the permitted correction in $A_\lambda$ we may assume that it has exactly the tuple of $a$ and still fixes $z$. Then $at^{-1}\in L_i$ and $az=at^{-1}z$. The converse inclusion of orbits follows from $L_i\Le P$. Thus at \emph{every} displaying incidence we have
\begin{equation}\label{eq:packets-orbit}
                   L_i z=A z.
\end{equation}

Put $X=\Span\{a z-z:a\in A\}$. This is the direction of the affine span of $Az$, so it is invariant under the linear action of $P$. For $H\Le P$ write
\begin{equation*}
        [H,X]=\Span\{(m(h)-1)x:h\in H,\ x\in X\},
\end{equation*}
using the linear action on this quotient. Since $X$ has only nontrivial $A$-constituents, its trivial quotient $X/[A,X]$ is zero. Now for any $a\in A$ and $l\in L_i$, commutation gives
\begin{equation*}
            (m(a)-1)(lz-z)=(m(l)-1)(az-z).
\end{equation*}
Indeed the expressions are $alz-az-lz+z$ and $laz-lz-az+z$. By \eqref{eq:packets-orbit} the two lists of differences $lz-z$ and $az-z$ both span $X$. Taking spans on each side therefore gives
\begin{equation*}
                 [L_i,X]=[A,X]=X.
\end{equation*}
Thus $(X^*)^{L_i}=0$ for every $i$.

If $X\ne0$, take a simple $P$-submodule $Y$ of $X^*$. Use all the displaying summands $M_{ij,\lambda}$, a list transported by $P$. The space $Y$ is a subquotient of the dual of their sum, and $L_i$ acts trivially on its displayed summand. By Lemma~\ref{lem:literal-affine-span} the spaces $Y^{L_i}$ span $Y$, a contradiction. We conclude $X=0$, so $A$ fixes $z$. The difference of two $A$-fixed points would be an $A$-fixed vector. There is no nonzero such vector on this packet quotient.
\end{proof}

We can now distinguish two sorts of progress. A necessary condition at a role may shrink the entry in the permanent table, even though the test asking whether a candidate satisfies the whole table is still pending. Alternatively we may have solved a point condition, in which case we have the actual subgroup or coset passing it. The first possibility is important when the affine point condition was itself introduced to solve a local-map task.

\begin{proposition}\label{prop:literal-packets-active}
With the operations of Definition~\ref{def:literal-packets-packet}, an elementary critical section of a local-map task either gives strict necessary permanent table progress or is solved exactly. A general shared-linear comparison reduces to local-map tasks on the common tuple and the same lower operations. Neither reduction needs a new unqualified local-map comparison at a chief occurrence.
\end{proposition}

\begin{proof}
For one transitive family on which $m(A)=1$, use Lemma~\ref{lem:literal-packets-prime} and Proposition~\ref{prop:literal-packets-coprime}. This also applies after a restriction and a new choice of irreducible quotient. For an active family use Lemma~\ref{lem:literal-packets-anchor} for every displayed occurrence and type. Each resulting requirement is necessary for a zero solution, since its true map itself witnesses the packet point.

\textup{(1)}\enspace \emph{Necessary conditions.} At a fixed $i$ combine all these requirements on the one $v_i$ by the fixed-address operation. The positions of this comparison are the actual incidences $j,\lambda$ moved by the higher data and the fixed-role tuple, as established in Lemma~\ref{lem:literal-packets-anchor}. The result is a table at $i$, with the entire local-map preimages.

In the chief case of Lemma~\ref{lem:literal-packets-chief} intersect the necessary tables with the \emph{permanent} legal tables at these roles, on both sides and between the sides. The final legal maps must preserve zero on the chief sections, so the intersection loses none of the answers to the task. A loss of entries or a strict coset restriction calls for a restart on these smaller permanent tables.

At this step the chief computation shrinks the \emph{permanent legal entries}. The ambient group remains available for the restart. We have yet to compute the group passing the enlarged condition $W\cL$. In a shared-linear task impose the tables by the local-map task at $i$. A strict restriction gives a restart on the actual smaller candidate action. In either situation recompute the active section and irreducible quotients on the new attained system.

\textup{(2)}\enspace \emph{Stability.} Suppose no such decrease occurs. In the shared-linear case every $a\in A$ therefore has all prescribed witnesses in $V$ of Lemma~\ref{lem:literal-packets-unique}. In the chief case we have those witnesses on the legal maps. At the displaying role write $a_i=u_i y_i$ with $u_i\in U_i$ and $y_i$ legal by Lemma~\ref{lem:literal-packets-chief}. Lift $u_i$ to $c\in A$. The legal tuple $y_i$ has top identity because $a_i$ and $u_i$ do. The linear action of $u_i$ on the elementary chief grade at the display is trivial by commutativity of that grade. It follows that $c\in A_\lambda$. Apply the table at $y_i$ and use this correction to get the hypothesis of Lemma~\ref{lem:literal-packets-unique} for $a$.

\textup{(3)}\enspace \emph{Exact correction.} All packet points are thus the unique $A$-fixed points of their respective quotients. Every candidate transports these points, also between the two sides, by conjugacy of the $A$ actions. Its full offset therefore belongs to $\bigoplus_\lambda W_\lambda$. This is the actual joint translation image of $A_*$ by Lemma~\ref{lem:literal-packets-anchor}. Apply Lemma~\ref{lem:literal-affine-correct} once to that subgroup. This returns precisely the homogeneous stabilizers and the allowed cross at zero on the current direction. The same construction is done on each homogeneous side when the cross is empty.

In a chief comparison the achieved condition is $W\cL$ and is strict by Lemma~\ref{lem:literal-packets-chief}. In the general comparison pass to the remaining affine direction on the attained system. Each exact grade reduces the remaining dimension. Every restart has a strict group or table loss. The temporary anchors and packet witnesses are projected out only after their complete answers, leaving the original literal conditions on their actual domains.
\end{proof}

In particular the two uses of the packet comparison are ordered. Within a chief section the necessary tests on an active elementary section are obtained by an anchor, followed by the case of ambiguity of order prime to the characteristic and the operations of Chapter~\ref{ch:prefix}. Only after we have a local-map procedure may we use it for the general comparison with a shared linear reading. The remaining input to the local-map procedure is a nonabelian chief section.
\fi

\section{Simple factors on small sets of letters}\label{sec:literal-frames}
\ifoutline\else

Suppose now that the critical section in Lemma~\ref{lem:literal-packets-chief} is nonabelian. Its simple factors admit inner automorphisms, and the same group element may supply such automorphisms at several occurrences. For example, take a nonabelian simple group $S$ and consider the subgroup
\begin{equation*}
    \{(s,s,t,t):s,t\in S\}\Le S^4.
\end{equation*}
It surjects onto all four factors but has only two independent coordinates. The exchanges within the two pairs and the exchange of the pairs together act transitively on the four coordinates. We need to detect such identifications and to compute the isomorphisms involved. We use the construction in \citet[Appendix~J.6]{HJSub26}.

A \emph{frame} here will be a set of letters used to represent isomorphisms of simple groups. We must keep these sets small enough that a bounded tuple of letters can be compared. In particular we cannot in general enumerate all the elements of a simple group.

\begin{definition}\label{def:literal-frames-incidence}
Use a transitive family at the stable stage of Lemma~\ref{lem:literal-packets-chief}. On a homogeneous side put $A=A_0=\ker(h|_\Gamma)$. At a role $i$ write $A_i$ for its image and $S_i=A_i\cap\cL_{ii}$ for the legal part of this image. In the local quotient modulo $W_i$ write
\begin{equation*}
    \overline A_i=A_i/W_i=N_i R_i,\qquad
    N_i=U_i/W_i,\qquad R_i=W_i S_i/W_i<\overline A_i.
\end{equation*}
We consider a nonabelian chief subgroup $N_i$. As we recall below it is a direct product of isomorphic nonabelian simple groups, permuted transitively by the actual role group $F_i$. In this section a \emph{factor} means a simple direct factor of $N_i$. An \emph{incidence} $\beta$ is a role $i$ and an $A$-orbit of factors at it. The local tuple includes the position, the top and the whole endpoint maps. In these chief comparisons the only maps left free after fixing the top and the shared paths are whole stationary endpoint maps. At a next affine step the comparison instead uses a difference of shifts as in Lemma~\ref{lem:literal-prefix-prefix}.

For an incidence $\beta$ write $Q_\beta$ for its product of simple factors and use
\begin{equation*}
    \theta_\beta:A\longrightarrow\Aut(Q_\beta),\qquad
    D_\beta=\theta_\beta(A),\qquad J_\beta=\Inn(Q_\beta).
\end{equation*}
For an original incidence $\theta_\beta$ is conjugation through $A_i/W_i$. The inner group $J_\beta$ is a product of the simple inner groups. The actual maps between roles transport the incidences and induce isomorphisms of their products. This is also the convention when the list of displays is augmented by another action having the same factor names.

All the indicated isomorphisms must compose on actual transports. At each incidence $A$ must be transitive on the factors and its image must contain the full product of the inner groups. In using the simultaneous construction we require all the $D_\beta$ to have the same order.

A \emph{frame} of a factor is a retained set on which its inner group acts faithfully and the specified isomorphisms act by their genuine transports. Products use the tagged union of their frames. A permutation of these sets will be called a frame map only when it is induced by the specified factor isomorphisms.
\end{definition}

\begin{lemma}\label{lem:literal-frames-frames}
In the critical sections of Definition~\ref{def:literal-frames-incidence} the incidence actions satisfy the given hypotheses. They admit faithful frames closed under the indicated isomorphisms, any further specified isomorphisms between factors, and all their inverses. The disjoint frames, all fixed tuple powers required below and all incidence lists have retained degree. The original frame actions at fixed roles are stationary.
\end{lemma}

\begin{proof}
The first assertion uses the description of a minimal normal subgroup from Chapter~\ref{ch:width}. The group $N_i$ is minimal normal in $F_i/W_i$, hence characteristically simple. The automorphic images of a minimal nontrivial normal subgroup of $N_i$ generate $N_i$. Distinct images commute since their intersection is trivial and contains their commutator group. Since $Z(N_i)$ is characteristic and $N_i$ is nonabelian, $Z(N_i)=1$. The center of each image commutes with all the images and is therefore trivial. Hence their product is direct. Each is simple since a normal subgroup of one factor is normal in $N_i$.

The factors are permuted transitively by $F_i$, since an orbit product is normal. The actual $A_i$ contains representatives of all the inners in $N_i$ simultaneously. Its action at one incidence permutes those factors transitively by definition. The role movements and $F_i$ together are transitive on the whole factor list, so the incidences and their images $D_\beta$ are transported, in particular of equal order.

Let $m\Ge 2$ majorize the retained fixed-role degree. A factor $Q$ is a section of that action. Take a faithful representation of degree at most $m$ by Proposition~\ref{thm:basics-groups-operations}. On a nontrivial orbit take a point stabilizer $P<Q$. If $P=1$ then $|Q|\Le m$ and we can take all elements of $Q$, acted on by automorphisms. Otherwise take the conjugate subgroups of $P$ as letters. There are $[Q:N_Q(P)]\Le[Q:P]\Le m$ such letters. The inner action is faithful since $Q$ is simple and $P$ is nontrivial and proper.

For each connected list of specified isomorphisms choose this construction on one factor and transport it to the others. Close the resulting lists under the supplied isomorphisms, their inverses and the inner generators. After one connecting isomorphism has been chosen, every other identification differs by an automorphism. Thus in the subgroup case the number of letters on one factor is at most
\begin{equation*}
    [Q:P]\ |\Out(Q)|\Le 3m\log m,
\end{equation*}
by Lemma~\ref{lem:basics-classical-outer}. If a previously evaluated domain must also be kept, retain the corresponding transported lists with their tags. At most a polynomial number of such lists is used. An automorphism acting trivially on the resulting frame centralizes the faithful inner action. Since $\varphi\operatorname{Int}(q)\varphi^{-1}=\operatorname{Int}(\varphi(q))$ and $Q$ is centerless, this forces $\varphi=1$.

Generator transport, orbit traversal and equality by subgroup membership construct these frames on the actual sections. Further specified isomorphisms can be included before evaluating the next test. The number of factors in one role is bounded by its log order. The total role count and fixed-role degrees are retained, so the total size and a fixed power thereof are retained.

It remains to check the stationary actions. In the original construction the normal section $U_i/W_i$ lies at shared identity, in particular at top identity. Conjugation on it by a fixed-role tuple uses just the whole stationary actions. Indeed project the tuple to the remaining stationary alphabets, writing this projection as $\sigma$. It is injective on $A_i$, since the earlier shared readings and top are already identity there. For each $b\in U_i$ and tuple $x$ at that role,
\begin{equation*}
    \sigma(x b x^{-1})=\sigma(x)\sigma(b)\sigma(x)^{-1}.
\end{equation*}
This determines $x b x^{-1}\in U_i$ and hence its class modulo $W_i$. Thus each resulting frame action at a prescribed role is a section of a stationary action.
\end{proof}
\fi

\section{Which inner automorphisms can be chosen together?}\label{sec:packets-subdirect}
\ifoutline\else

We first recall the product argument used in the proof of Lemma~\ref{lem:basics-primitive-structure}. Here we need to recover all the identifications in that argument, even when two occurrences of a factor are in different presentations.

\begin{lemma}\label{lem:literal-frames-subdirect}
A subgroup of a finite product of nonabelian simple groups surjecting onto each coordinate is a product of full diagonals on disjoint parts of the coordinate set. Two coordinates lie in the same part exactly when their kernels on this subgroup agree. The identifications are computable by true preimages on the subgroup.
\end{lemma}

\begin{proof}
Induct on the number of coordinates. Drop the last coordinate. The kernel on the remaining product is normal in the last simple coordinate by surjectivity. If it is the whole coordinate it gives an independent factor. Otherwise it is trivial, so the product obtained by induction surjects onto the last factor.

The simple direct factors of that product have commuting normal images in the last group. Just one can be nontrivial by centerlessness and simplicity, and it maps isomorphically. This gives one more coordinate of its diagonal. On a diagonal the kernels agree, and on distinct independent factors they differ. Lift generators of one projection and evaluate at the other to compute the actual isomorphism.
\end{proof}

For an incidence $\beta$ we wish to allow precisely the inner action in $D_\beta$. In requiring inner action at every incidence simultaneously, we are intersecting subgroups of $A$. The main point is that each projection of their intersection still contains all the inners at that incidence.

Consider the example above with the two pairs of equal coordinates. Take four incidences with one factor apiece and each image inner. We shall associate one vertex to each pair. In general a vertex can itself have several factors, moved transitively by $A$.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:literal-frames-inner}
Use the incidence actions $\theta_\beta$ of Definition~\ref{def:literal-frames-incidence}. In $A$ put
\begin{equation*}
    A_*=\bigcap_\beta \theta_\beta^{-1}(J_\beta).
\end{equation*}
The following statements hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item $J_\beta$ is the unique minimal normal subgroup of $D_\beta$, with trivial centralizer there. The image of $A_*$ at each $\beta$ is $J_\beta$.
\item Partition the simple inner coordinates into the diagonals of Lemma~\ref{lem:literal-frames-subdirect} on the $A_*$-image. Call a part a \emph{strip} and an $A$-orbit on strips a \emph{vertex}. Each incidence uses exactly one vertex and each strip of that vertex exactly once. We say the incidence \emph{displays} this vertex. On the original list two incidences of one role cannot use the same vertex.
\item After identifying the strips there is a common frame at each vertex, and its actual map is read at any displaying incidence. The image of $A_*$ is the product of all independent inner groups of the vertices. This description includes algorithms to lift simultaneous corrections and to retain their full kernel.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Surjection to each inner group.} In the automorphisms of a centerless product of nonabelian simple groups the centralizer of all inners is trivial, by the conjugation formula in Lemma~\ref{lem:literal-frames-frames}. Every nontrivial normal subgroup of $D_\beta$ therefore intersects $J_\beta$ nontrivially by taking commutators. The intersection is normal in $J_\beta$. A normal subgroup of such a product contains each factor on which it projects nontrivially, by taking commutators with that factor and using simplicity and triviality of the center. Thus the intersection consists of whole factors and is invariant under their transitive permutations. It is $J_\beta$.

For each incidence $\xi$ put $L_\xi=\theta_\xi^{-1}(J_\xi)$. This is normal in $A$. For every $\beta$ we have
\begin{equation*}
                |A/L_\xi|=|D_\xi/J_\xi|<|D_\xi|=|D_\beta|.
\end{equation*}
Thus the surjection $\theta_\beta$ cannot factor through $A/L_\xi$. The image $\theta_\beta(L_\xi)$ is nontrivial and normal in $D_\beta$, and hence contains $J_\beta$.

Take the iterated commutator of all the $L_\xi$, in any order, using the subgroup itself if there is only one. This lies in their intersection $A_*$ since each is normal. Its image at $\beta$ still contains $J_\beta$ since $[J_\beta,J_\beta]=J_\beta$. As $A_*\Le L_\beta$, this proves $\theta_\beta(A_*)=J_\beta$.

\textup{(2)}\enspace \emph{Incidence of strips.} By part 1 the $A_*$-image is subdirect on the simple inner factors, so Lemma~\ref{lem:literal-frames-subdirect} applies. The system of strips is transported by the actual maps since $A_*$ is defined equivariantly and kernel equality is preserved. Within an incidence there is no repeated strip, by surjectivity to its whole product $J_\beta$. Its factors are transitive under $A$, so its set of strips is precisely an orbit.

In the original list, suppose two factors at one role from different incidences used a common strip. Choose an element of $N_i$ supported on the first factor. One may conjugate the first nontrivially and the second trivially by an actual $A$-lift of an element of $N_i$. The induced conjugation must preserve the diagonal between the two, since $A$ normalizes $A_*$. If the diagonal is the graph of $\varphi$ and the first inner change is by $s$, invariance would give $\varphi(sxs^{-1})=\varphi(x)$ for all $x$. This contradicts centerlessness. The additional assertion here is only for the original simultaneous inner action of $N_i$.

\textup{(3)}\enspace \emph{One transport per vertex.} Identify the coordinate factors in each strip by the true identifications of Lemma~\ref{lem:literal-frames-subdirect}, identifying inner groups with the simple groups themselves. Complete the frames under these identifications by Lemma~\ref{lem:literal-frames-frames}. At a vertex take the disjoint union of its strip frames.

For an actual map, the action on the independent inner elements of a strip is its conjugation on $A_*$ in those charts. Every displaying incidence therefore gives the same isomorphism of the strip and hence the same transported frame map. In particular the actions of $A$ at all these displays have a common image $D$, and the independent inners of the vertex give $J$.

The image of $A_*$ has one independent simple factor per strip by Lemma~\ref{lem:literal-frames-subdirect}. Write $J_v$ for the product of inner groups on the strips of $v$. Consider the joint map
\begin{equation*}
    A_*\ \longrightarrow\ \prod_v J_v.
\end{equation*}
It is onto by the independence of the strips. A repeated display of $v$ receives this same coordinate. Use the actual action homomorphism on the union of frames. Group operations compute the full kernel, lift a prescribed tuple and take preimages of specified subgroups of this product.
\end{proof}

We record the form of the correction we shall use on the frames. It is the analogue of Lemma~\ref{lem:literal-affine-correct}, allowing for the fact that several different corrections of the same frame map can succeed.

\begin{lemma}\label{lem:literal-frames-correction}
In a current comparison suppose a transported normal correcting group $P$ maps onto the prescribed product of independent inner changes on the adjustable vertices. Suppose each candidate can be corrected by these changes to satisfy a specified system of equations on the frames, the successful maps satisfy the map laws, and the successful subgroup inside $P$ is the preimage of a known subgroup of the product. Given the changes for a candidate and the subgroup generators, one obtains the exact answer by group operations.
\end{lemma}

\begin{proof}
Correct a cross-representative by the corresponding target changes. Correct each source and target generator in the same way on its own side. These maps cover the whole entering image modulo $P$. Adjoin the full preimage of the prescribed subgroup in $P$, including the kernel on all the tested frames. Any successful map differs from a generated lift of its image by just such an element. This proves completeness as well as soundness. The same group computations apply on the two sides of an empty cross.
\end{proof}

We now know which inner changes can be made together. In the next chapter we ask which changes are needed. Two possibilities arise according as the image of $S_i=A_i\cap\cL_{ii}$ at one incidence is proper in $D_\beta$ or equals $D_\beta$. In the second case, a restriction can still reside in a relation between two incidences, even though it cannot be detected at either one separately.
\fi
\space%
\fi

\ifnum\LastChapter>25
\chapter{Comparing maps at a nonabelian section}\label{ch:simple}
\ifoutline\else
We continue with a nonabelian chief section as in Definition~\ref{def:literal-frames-incidence}. We have one elementary operation at our disposal. At any vertex we can change a candidate frame map by an arbitrary inner automorphism, making the very same change at every display of the vertex. We can do this independently at the different vertices. But a change serving one display need not serve all the others.

In this chapter we follow the two cases of \citet[Appendix~J.6]{HJSub26}. If the legal part of the shared kernel at a display induces a proper subgroup of its frame image, we seek a restriction respected at all the displays of that vertex. We shall find one by asking which legal maps at a single occurrence have witnesses satisfying a condition at every display. In the other case the legal part has full image at each display separately. Then a restriction comes from two displays together. We encode these restrictions by a graph whose edges carry isomorphisms.

At every step we will distinguish a necessary test on the permanent tables from a restriction already imposed on the candidate group. Both kinds of progress count in the bound for solving a local-map task. The chapter concludes the reduction of the comparisons at one height to the operations of the previous chapter.
\fi

\section{When each image is proper}\label{sec:literal-proper}
\ifoutline\else

Use the chief section $N_i=U_i/W_i$ at a role $i$, and write $A_i/W_i=N_i R_i$ with $R_i=W_i S_i/W_i$ as before. Here $A$ is the true shared kernel, $A_i$ is its image at $i$ and $S_i=A_i\cap\cL_{ii}$. We first ask how large the action of $S_i$ is at a single incidence. Recall that an incidence specifies an $A$-orbit of factors at one role. It displays a vertex, which is an $A$-orbit of strips common to all its displays.

\begin{definition}\label{def:literal-proper-proper}
Use the original common frames of Lemma~\ref{lem:literal-frames-inner}. For each incidence $\beta$ at $i$ let $H_\beta$ be the image of $R_i$ in $D_\beta$. Equivalently, take the action on its frame of $S_i=A_i\cap\cL_{ii}$. Since $\overline A_i=N_i R_i$ and $N_i$ induces all inner changes on that frame, $J_\beta H_\beta=D_\beta$. At a vertex $v$ identify its groups $D,J$ using the common frame, and put
\begin{equation*}
    P_v=\langle H_\beta:\beta\text{ displays }v\rangle.
\end{equation*}
An actual tuple factors as $x_i=b y_i$ with $b\in U_{i'}$ and $y_i$ legal. The correction by $b$ acts by an inner automorphism on each relevant simple factor and fixes the incidence names. Hence the destination incidence is the one given by the legal part, and the frame map differs from that of the legal part by an inner. Legal transports carry the corresponding $H_\beta$ by conjugation. The incidence list is transitive. It follows that either all $H_\beta$ are proper in $D_\beta$ or all are full. We work first under the hypothesis that all are proper. The dichotomy is applied to one transitive family, separately on each side if the cross is empty.

Under the assumptions of Definition~\ref{def:literal-packets-packet}, use the fixed-address operations and the comparisons of Lemma~\ref{lem:literal-prefix-blind} and Corollary~\ref{cor:literal-prefix-pairs}. Use the true whole positions and the original permanent legal tables. Necessary tests on those tables are imposed on both sides and the crosses. After a strict loss restart with these smaller tables. The current group of candidates is kept until an actual group restriction is imposed.
\end{definition}

Even when all $H_\beta$ are proper, the subgroup they generate could be $D$. For example, if $D=J$ is one nonabelian simple group, the supplements of $J$ include every cyclic subgroup of $D$. For the particular subgroups obtained here we can rule out such generation after testing the local tables.

\begin{lemma}\label{lem:literal-proper-anchor}
There are necessary tests on each permanent local table using only a pinned actual role, fixed-address operations and the comparisons of Lemma~\ref{lem:literal-prefix-blind}. If they give no table loss, then $P_v<D$ at every vertex.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The coset action.} Fix a vertex $v$. Use, for the argument only, the product
\begin{equation*}
    X_v=\prod_{\beta\text{ at }v}D/H_\beta,\qquad
    b_v=(H_\beta)_\beta.
\end{equation*}
For a map $x$ and incidence $\beta$ write its local map as $x_i=b y_i$ with $b\in A_{i'}$ and $y_i$ legal. Denote by $d$ the image of $b$ in the destination group of the displayed vertex and by $\phi_y$ the frame isomorphism on the source group induced by $y_i$. Send a coset in this coordinate by
\begin{equation*}
    a H_\beta\longmapsto d\,\phi_y(a) H_{x\beta}.
\end{equation*}
The denominator is transported by the legal part. In another factorization the legal part has the form $s y_i$ with $s\in S_{i'}$. Let $\bar s\in H_{x\beta}$ be its frame image at this display. The new formula gives
\begin{equation*}
    d\bar s^{-1}\bigl(\bar s\phi_y(a)\bar s^{-1}\bigr)H_{x\beta}
         =d\,\phi_y(a)H_{x\beta}.
\end{equation*}
Thus it is well defined. For composition use the product of the two legal parts and conjugate the earlier correction by the later legal part. This is exactly the composition of the displayed maps. In particular the action of $A$ on $X_v$ is the common diagonal left $D$-action.

If $x$ stabilizes the vertex, then its action satisfies
\begin{equation*}
    x (a b)=\phi_x(a)\,(x b)
    \qquad (a\in D,\ b\in X_v),
\end{equation*}
where $\phi_x$ is the actual conjugation by its common frame transport. This follows in every coordinate from $\phi_x=\operatorname{Int}(d)\phi_y$. A stabilizer trivial on the frame commutes with the $D$-action, even if it permutes displays.

\textup{(2)}\enspace \emph{The anchor.} At each displaying incidence prescribe its source and destination. Keep the actual local tuple $x_i$ as a higher coordinate, with $(h,x_i)$ as shared motion. The tuple varies over the projected coset for that alignment. We do not enumerate its values. Ask for an actual lift carrying $b_v$ to $b_{xv}$. Every solution supplies such a lift. Although $X_v$ can be large, the test at any one coordinate of $b_v$ is a coset test on a local reading. We compute the witness table as follows. At each display $\xi$ at $r$, including the anchor, for an indicated move $\xi\mapsto\xi'$ over $r\mapsto r'$ let $H^+_{\xi'}$ be the preimage of $H_{\xi'}$ under the frame map of $A_{r'}$ at its destination. Impose the coset condition
\begin{equation*}
    x_r\in H^+_{\xi'}\cL_{rr'}(\xi\mapsto\xi').
\end{equation*}
This is a test on one displayed map and its prescribed move.

Indeed at this coordinate $x b_v=b_{xv}$ asks exactly that the correction $d$ belong to $H_{x\xi}$. These entries form a subgroupoid because legal transports carry the $H$ groups. Compute it using their preimages and the legal generators. Use the real vertex alignment and all its displays as transported positions. A role has at most one display at this vertex by Lemma~\ref{lem:literal-frames-inner}. Hence after the pin a move $r\mapsto r'$ of displaying roles already prescribes $\xi\mapsto\xi'$ on that vertex. Use the narrowed tuple at $r$ with the pin included in its top.

At identity of the new shared motion the true kernel fixes the common frame of $v$ by the anchor. Its maps are invisible in the displayed coset conditions by the diagonal action just proved. Hence Lemma~\ref{lem:literal-prefix-blind} applies after the true narrowings. The shared data here are just the augmented higher data and the earlier paths, and the projection at the anchor retains the whole tuple throughout this test. This uses a genuine vertex stabilizer, leaving the other displays movable. Project to the anchored tuple and intersect its preimages with the permanent legal tables. Several incidence requirements at one role are joined by Definition~\ref{def:literal-prefix-fixed} through the same tuple.

\textup{(3)}\enspace \emph{The stabilizer of the coset point.} Suppose there is no loss. On a homogeneous side write $N\Le V$ for the true maps at top identity fixing the vertex $v$ and its frame pointwise. For $d\in H_\beta$ take a tuple in $S_i=A_i\cap\cL_{ii}$ at that display inducing $d$. It is the local image of some $a\in A$. The anchor supplies a true $t$ at the same local tuple sending $b_v$ to itself. Its top is identity, and $a,t$ have the same frame map there. Consequently $n=a t^{-1}\in N$ fixes that decorated role with its whole map and satisfies
\begin{equation*}
    n b_v=d b_v.
\end{equation*}
Here the anchor at the given tuple prescribes its top, but it can choose the other shared data of $t$. We use $n\in V$ and do not need $n\in A$. We now have, for every $d\in H_\beta$, an element $n$ commuting with $D$ and taking $b_v$ to $d b_v$. Consequently the point stabilizer in $D$ satisfies
\begin{equation*}
              D_{b_v}=D_{n b_v}=D_{d b_v}=d D_{b_v}d^{-1}.
\end{equation*}

\textup{(4)}\enspace \emph{A regular action.} Suppose for a contradiction that $P_v=D$. The groups $H_\beta$ then generate $D$. The displayed identity proves that $D_{b_v}$ is normal in $D$. It lies in each proper supplement $H_\beta$. A nontrivial normal subgroup would contain $J$ by Lemma~\ref{lem:literal-frames-inner}, forcing $H_\beta=D$. Thus $D_{b_v}=1$.

Identify the regular orbit $D b_v$ with $D$ by $a b_v\mapsto a$. The subgroup $N_1\Le N$ preserving this orbit acts by right translations, since it commutes with the left action. In fact, whenever $n b_v=d b_v$ we have
\begin{equation*}
                n(a b_v)=a d b_v\qquad(a\in D).
\end{equation*}
Each of the elements $n$ just constructed therefore lies in $N_1$ and supplies right translation by its prescribed $d\in H_\beta$. These translations generate the whole right regular group since $P_v=D$.

Inside $N_1$ fix the decorated address and entire local map at one incidence $\beta$. This subgroup is subnormal by Lemma~\ref{lem:interfaces-model-kernel-order}. For a right translation by $d$, its image of $b_v$ has coordinate $dH_\beta$. Fixing the displayed map makes this coordinate $H_\beta$, so the right-translation image is contained in $H_\beta$. The preceding $n=a t^{-1}$ shows that every member of $H_\beta$ occurs.

Hence $H_\beta$ is subnormal in $D$, identifying the right regular group by inversion. A proper subnormal supplement of $J$ is trivial. Indeed it lies in a proper normal subgroup in a subnormal chain, and this normal subgroup still supplements $J$. If nontrivial it would contain $J$ and be all of $D$. Thus all the $H_\beta$ are trivial, contradicting $P_v=D$.
\end{proof}
\fi

\section{A condition at every display of a vertex}\label{sec:simple-partition}
\ifoutline\else

Now suppose the tables have passed the anchor test. Every solution transports $P_v$ by conjugation on the common frame, since it carries every $H_\beta$ to the corresponding subgroup. We need a condition on the frame with two features. Every solution must transport it, and some inner automorphism must fail to do so. We start with the case where $P_v$ contains a nonidentity inner.

\begin{lemma}\label{lem:literal-proper-partition}
Suppose $P=P_v<D$ and $K=P\cap J\ne1$. On the tagged frame of the vertex let $\cP$ be the partition of ordered six-tuples into $K$-orbits. Completing the frames under any diagonal identifications needed for $K$, we have
\begin{equation*}
    \Stab_J(\cP)<J.
\end{equation*}
\end{lemma}

\begin{proof}
The factor names are transitive under $P$ since $PJ=D$ and $J$ fixes them. As $K\triangleleft P$ is nontrivial, it projects nontrivially on every simple factor. Its normal closure in $J$ is therefore $J$, since a normal subgroup of this product contains each factor to which it projects nontrivially.

First the orbit partitions of $K$ and $J$ differ. If some coordinate projection is proper, use Lemma~\ref{lem:core-charts-probe} on that faithful factor frame and take tuples there. If all are full, $K<J$ is subdirect and Lemma~\ref{lem:literal-frames-subdirect} gives a nontrivial diagonal between two factors.

Include these diagonal isomorphisms and close the frame lists under all actual transports by Lemma~\ref{lem:literal-frames-frames}. On a nontrivial inner orbit, $K$ keeps corresponding letters paired, while an independent inner in $J$ can move just the second. Repeating letters gives ordered six-tuples witnessing the difference.

If $J$ preserved the partition, its permutation kernel on the parts would contain $K$ and hence all of $J$ by normal closure. It would follow that its orbits equal the $K$-orbits, contrary to the difference just shown.
\end{proof}

If a permutation of the frame is required to carry this partition to another partition, give a pair of six-tuples one of two colors according as the tuples lie in the same part or not. We will test equality of these colors on the actual frame actions. The parts have no names.

\begin{proposition}\label{prop:literal-proper-proper}
There is a strict necessary restriction of the candidate group or a strict necessary refinement of the permanent legal tables in the proper case. It uses only the fixed-address operations, the comparisons of Lemma~\ref{lem:literal-prefix-blind} and Corollary~\ref{cor:literal-prefix-pairs}, and actual inner corrections.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:literal-proper-anchor}. If there is no loss, distinguish at each vertex the cases $P=1$, $P\ne1$ with $P\cap J=1$, and $P\cap J\ne1$. Every solution transports the case, because all its displays are legal and hence carry the generating subgroups of $P$. Require this transport at each permanent legal table. It is a comparison of colors on incidence names under their true action. After a strict loss restart. Otherwise every candidate carries the case by its legal factorization, since the difference there is an inner fixing the incidence names.

\textup{(1)}\enspace \emph{A nontrivial complement.} Suppose $P\cap J=1$ and $P\ne1$. Each $H_\beta$ equals $P$, since it lies in $P$ and surjects onto $D/J$. Therefore every legal display transports the marker $P$. The inner changes preserving it are $N_J(P)=C_J(P)$. Indeed commutators of a normalizing inner with $P$ lie in $P\cap J$.

The centralizer is proper by Lemma~\ref{lem:literal-frames-inner}. Compute it by preserving the graph of every supplied generator of $P$ on the frame, by Definition~\ref{def:literal-prefix-fixed} in $J$. A legal part of any candidate gives one marker-preserving transport differing from its frame by an inner.

\textup{(2)}\enspace \emph{A nontrivial inner intersection.} Use the marker of Lemma~\ref{lem:literal-proper-partition}. A solution transports the partition, including its unnamed parts. Impose this first on the permanent legal tables, as the equivalence relation on pairs of six-tuples. Its domain is a fixed power of the retained frame. Use the actual maps at each role with incidence names, and restart on a loss. Otherwise a legal part of each candidate gives one transporting frame differing by an inner. The stabilizer among inner changes is computed on the same relation and is proper by Lemma~\ref{lem:literal-proper-partition}.

\textup{(3)}\enspace \emph{Trivial $P$.} Here $D=J$ and all $H_\beta=1$. At a display define the mark of a candidate to be the actual frame map of a legal part. A change of legal part is invisible since the difference belongs to $S_i$ with trivial frame image here. These marks compose by using products of legal parts. They are invisible to $A$ by choosing the identity legal part for a map at shared identity.

On actual generators compute a legal part by intersecting the legal table with $A_{i'} x_i$ for a map $x_i$ into role $i'$. Test equality of the marks over all pairs of displays of a vertex via Corollary~\ref{cor:literal-prefix-pairs}. This retains every valid solution. A strict candidate restriction allows a restart. At agreement there is one common prescribed map differing from the candidate map by an inner. The only inner preserving this prescription is identity.

\textup{(4)}\enspace \emph{The simultaneous correction.} In all cases correct the representative and generators to the transported markers or the common prescription, using Lemma~\ref{lem:literal-frames-correction} and the independent inner image of $A_*$ in Lemma~\ref{lem:literal-frames-inner}. At the first two kinds of vertices take any display at $i$ and use Definition~\ref{def:literal-prefix-fixed} to compute
\begin{equation*}
                  y_i\in\cL_{ii'}\cap U_{i'}x_i.
\end{equation*}
The intersection is nonempty by Lemma~\ref{lem:literal-packets-chief}. This choice makes $x_i y_i^{-1}$ inner on the displayed frame. The larger coset $A_{i'}x_i$ used in part \textup{(3)} suffices there since $D=J$. When $P=1$, compose the common prescribed frame map with the inverse of the candidate frame map to get the unique destination inner correction.

In the correcting subgroup retain the exact preimage of the product of the indicated stabilizers. The conditions are necessary for every solution and are literal on the actual displayed maps. At least one nontrivial inner change is excluded at a vertex by these proper stabilizers, so the attained restriction is strict.
\end{proof}
\fi

\section{Equations between frames}\label{sec:literal-links}
\ifoutline\else

We turn to full incidence projections. The subgroup $R_i$ is still proper in $A_i/W_i$, although at any one incidence its image is full. We will join two vertices by an edge carrying an isomorphism from the simple product at the tail to the product at the head. Every solution will have to transport the edge and the isomorphism together. We use oriented edges in both directions and allow parallel edges from different displays.

\begin{definition}\label{def:literal-links-link}
Consider the full case $H_\beta=D_\beta$ of Definition~\ref{def:literal-proper-proper}. Use the common vertices and frames of Lemma~\ref{lem:literal-frames-inner}, allowing more than one action on the same factor list. An oriented edge $e:v\to w$ has a displaying role and a specified isomorphism between the products of simple groups at $v,w$, with induced frame bijection $F_e$. Include the reverse edge with the inverse bijection. Each edge is named at a role by its incidence data. We use the term \emph{packet names} for the labels of the indicated groups of factors, including their assignments to incidences and edges at this role. The actual displayed tuples induce the movement of these names. The equation is
\begin{equation}\label{eq:simple-links}
    \theta_w(x) F_e=F_{xe}\theta_v(x),
\end{equation}
where $\theta_v(x)$ is the actual frame map from $v$ to $xv$. Both sides go from the frame at $v$ to the frame at $xw$. These equations have the identity, inverse and composition laws. For a walk $P$ write $F_P$ for the composition along its successive edges. The composition on a closed walk is an automorphism of the starting product.
\end{definition}

In the right panel of Figure~\ref{fig:simple-transport}, suppose $v$ and $w$ carry copies of a nonabelian simple group $S$, with parallel edges carrying $\id$ and $\operatorname{Int}(d)$ for $1\ne d\in S$. Consider a map $x$ fixing each of the edges. The first equation requires $\theta_v(x)=\theta_w(x)$. The second requires this common map to commute with $\operatorname{Int}(d)$, or equivalently to fix $d$ since the center is trivial. The walk along the second edge and back along the first has nonidentity composition. Yet the identity map satisfies both equations. The closed walk restricts the possible frame maps at the root.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
    site/.style={circle,draw=Ink,inner sep=1pt,minimum size=.7cm,fill=white},
    move/.style={gi arrow,draw=Ink}, datum/.style={gi arrow,line width=.9pt},
    head/.style={font=\small\bfseries}]
  \node[head] at (2,3.22) {Transport of one edge};
  \node[site] (v)  at (0,2) {$v$};
  \node[site] (w)  at (4,2) {$w$};
  \node[site] (xv) at (0,0) {$xv$};
  \node[site] (xw) at (4,0) {$xw$};
  \draw[datum] (v)--node[above,text=Accent] {$F_e$} (w);
  \draw[datum] (xv)--node[below,text=Accent] {$F_{xe}$} (xw);
  \draw[move] (v)--node[right] {$\theta_v(x)$} (xv);
  \draw[move] (w)--node[left] {$\theta_w(x)$} (xw);
  \draw[Ink!23] (5.55,-.59)--(5.55,3.44);
  \node[head] at (9.22,3.22) {Two edges on the same frames};
  \node[site] (a) at (7.17,1) {$v$};
  \node[site] (b) at (11.27,1) {$w$};
  \draw[datum] (a) to[bend left=44] node[above,text=Accent] {$F_e=\id$} (b);
  \draw[datum] (a) to[bend right=44] node[below,text=Accent] {$F_f=\operatorname{Int}(d)$} (b);
  \node at (9.22,1) {$\theta_v(x)=\theta_w(x)$};
\end{tikzpicture}

    \caption{The edge equation and an example with two fixed edge names.}
    \label{fig:simple-transport}
\end{figure}

We first show how the graph arises from the permanent tables. The subgroup $R_i\cap N_i$ decides which of two constructions to use. In one case edges come from a diagonal of that subgroup. In the other case we use the same factor list twice, with a different action on the second copy.

\begin{lemma}\label{lem:literal-links-construction}
In the full case the condition $W\cL$ of Lemma~\ref{lem:literal-packets-chief} is equivalent to a transported family of equations of Definition~\ref{def:literal-links-link}. At least one of them joins distinct vertices. Each edge separately satisfies the equation up to a destination inner change for every candidate. The edge and incidence packet names are fixed by $A$, and their moves are readable on their displaying tuples. All the required actions have retained frames and the fixed-role frame actions are stationary.
\end{lemma}

\begin{proof}
At a role use the quotient by $W_i$ as in Definition~\ref{def:literal-frames-incidence}. Put $K_i=R_i\cap N_i$. Its projection to the inner group at an incidence $\beta$ is normal under the image of $R_i$ there, which is $D_\beta$. It is therefore either $1$ or $J_\beta$ by Lemma~\ref{lem:literal-frames-inner}. This alternative is the same throughout the transitive family. Indeed legal maps carry the $R_i$ and the $N_i$, while the correction in the factorization by $U_{i'}$ is inner and does not change the incidence names.

\textup{(1)}\enspace \emph{Full projection of $K_i$.} In this case the subgroup $K_i$ is subdirect and is a product of diagonals by Lemma~\ref{lem:literal-frames-subdirect}. At a fixed incidence its projections onto the whole simple product are full, so two coordinates of that incidence never belong to a common diagonal. Between two distinct incidences, pair the factors that occur in a common diagonal. This is a partial matching and must be either empty or a full bijection. In fact $R_i$ normalizes $K_i$ and acts transitively on the factors of each of these two incidences. A nonempty partial matching is invariant under this action, hence has full domain and range.

The normalizer of $K_i$ inside $N_i$ is just $K_i$. On a diagonal block an element normalizing the diagonal must conjugate by the same inner in the identified simple groups. The centers are trivial, so the element belongs to the diagonal. This works independently on each block.

The pairwise identifications specify membership in each diagonal block, so their transport is equivalent to transport of $K_i$. In the factorization $x_i=b y_i$ with $b\in U_{i'}$ a legal $y_i$ already transports $K_i$.
Thus $x_i$ transports $K_i$ exactly when the image of $b$ modulo $W_{i'}$ lies in its destination normalizer inside $N_{i'}$, namely $K_{i'}$ itself. This is equivalent to $x_i\in W_{i'}\cL_{ii'}$ since $K_{i'}$ is the image of $U_{i'}\cap W_{i'}S_{i'}$.

Use the matching between each indicated pair as a product isomorphism and its inverse, in the common strip identifications. The resulting edges join distinct vertices by Lemma~\ref{lem:literal-frames-inner} for two incidences of one original role. There must be a match, since otherwise $K_i=N_i$ and $R_i=\overline A_i$. Legal maps transport the product isomorphisms, and the inner corrections fix the factor names. Hence every candidate satisfies each individual equation modulo inners.

\textup{(2)}\enspace \emph{Trivial projection of $K_i$.} Now $K_i=1$. In the quotient by $W_{i'}$ every candidate $x:i\to i'$ has a unique legal part in a factorization $x_i=b y_i$ with $b\in U_{i'}$. Indeed two choices of $y_i$ have ratio both legal and in $U_{i'}$. Its image lies in $R_{i'}\cap N_{i'}=1$. In particular the image $d_x$ of $b$ in $N_{i'}$ is unique.

Use two actions on the same list of simple factors. One is given by the actual candidate and the other by its legal part. In the original group coordinates they are
\begin{equation*}
    \theta^L(x)=\theta(x),\qquad
    \theta^R(x)=\theta(y_i)=\operatorname{Int}(d_x^{-1})\theta(x).
\end{equation*}
Here $\theta$ is conjugation on the chief product, so changing a lift by $W_i$ at the source or $W_{i'}$ at the destination has no effect. The right action composes because the product of two legal parts is a legal part of the product. Indeed the later legal map carries the earlier correcting group onto the later one. The two actions have the same permutation of factors and packets. They coincide precisely for $d_x=1$ by centerlessness. This is exactly $W\cL$ on the role.

Take both actions as displays. At each incidence the left action of $A$ has image $D_\beta$, and the right action there has image equal to the image of $R_i$, also $D_\beta$. At a corresponding pair, inner changes are available independently, as can be seen at this one role. In the pair of actions the image of $N_i$ gives all left inners with right identity. Every right inner is available from $S_i=A_i\cap\cL_{ii}$, whose image is full and on which the two actions agree, and its left change can then be canceled. Apply Lemma~\ref{lem:literal-frames-inner} to the doubled list.

No corresponding left and right factors can share a strip. For precision, at a corresponding pair the image of $A$ contains the whole product of the two inner groups. Its conjugation normalizes the paired $A_*$-image. A diagonal joining the two sides would fail invariance under a nontrivial inner in just one of its coordinates. Thus the two incidences use distinct vertices. This argument makes no independence assertion between different right actions at the same role.

Join each left incidence to its corresponding right incidence. The identity of their products in the original factor coordinates is the required edge isomorphism. Use its transported isomorphism after the common strip identifications. Since $d_x$ is inner the individual equation holds modulo inners. As in the first case the edge names are transported by the packets and are fixed by $A$.

\textup{(3)}\enspace \emph{Implementation.} Compute all factor maps on actual generators, using subgroup kernels and lifts for the diagonals, and actual legal factorizations from Definition~\ref{def:literal-prefix-fixed} for the right action. To compute $\theta^R(x)$ choose $y_i\in\cL_{ii'}\cap U_{i'}x_i$ as in the simultaneous correction above. In the doubled case the additional action at a prescribed role lies in the extension of the original stationary frame action modulo inners by the product of the actual inner groups.

This product is stationary, so the new action is stationary too. Complete the frames under all the edge maps using Lemma~\ref{lem:literal-frames-frames}. Counts of edges, roles and frames are bounded by fixed powers of the corresponding retained sizes.
\end{proof}
\fi

\section{Extending a map along edges}\label{sec:simple-weak}
\ifoutline\else

If a solution has already been specified at the tail of an edge, then \eqref{eq:simple-links} forces its frame map at the head, once the image of the edge is known. This suggests an extension test. Start at one vertex and try to satisfy all the equations in its component. For the test we need the tail frame map of one edge and the action on names at its role. Prescribing the entire tuple at that role could also prescribe an inner automorphism at another vertex, which we must leave free to correct.

\begin{definition}\label{def:literal-links-weak}
We use a \emph{partial anchor}. Fix an oriented source edge and a possible destination edge. In this comparison keep the top, the actual alignment of its decorated address, the induced action on its incidence and edge packet names at that role, and the actual tail frame map. Keep the whole induced map on the list of those names, so at a fixed decorated address requesting identity on them is a kernel condition.

The list of incidence and edge packet names is fixed pointwise by $A$. In the anchored comparison include the retained maps in the higher data and in the shared movement, retaining the old $h$. The anchor fixes only the specified projections of the terminal action at that role. In particular a movement among individual factors need only obey the retained frame prescriptions and packet names.

The \emph{partial anchor test} asks which such retained maps extend to a true map satisfying every equation of the indicated component. The projected answer is a table on the retained data. This projection forgets the other components of $h$, so a witness at top identity can have nonidentity shared movement. For a pair of roles, pull the entries back to the actual tuples for the indicated moves of edge names. Use Definition~\ref{def:literal-prefix-fixed} on these names to intersect with the permanent legal table. The same tuple $x_i$ must pass the entry for $e\mapsto x_i e$ for every indicated $e$. Different edges can have different extension witnesses. These entries compose and invert by composition and inversion of the component witnesses.
\end{definition}

In the two-edge example of Figure~\ref{fig:simple-transport} the map proposed at $w$ using $e$ is $\theta_v(x)$, and that proposed using $f$ is its conjugate by $\operatorname{Int}(d)$, for an $x$ fixing the edge names. The first comparison at $w$ is between these two proposals. Only afterwards need we change the actual frame map at $w$.

\begin{lemma}\label{lem:literal-links-arrival}
The test of Definition~\ref{def:literal-links-weak} reduces to fixed-address comparisons, the pair comparison of Corollary~\ref{cor:literal-prefix-pairs} and actual inner corrections. It returns exactly the projected maps with full witnesses.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Proposing the next maps.} Prescribe the actual edge alignment, retaining its full preimages. All candidate maps already carry incidence and edge names with their endpoints. Use the entering true group at this pin. Start the reached set at the tail. At each round keep all the link equations attained in earlier rounds.

The current shared kernel acts trivially on the frames at reached vertices. This holds at the start because the tail map is retained, and afterwards by the equations along the reached paths. The kernel also fixes all edge and incidence packet names since it is contained in the original $A$.

From every reached vertex $v$ take all outgoing edges. For an edge $e:v\to w$ its proposed arrival at $w$ is
\begin{equation*}
    a_e(x)=F_{xe}\theta_v(x)F_e^{-1}.
\end{equation*}
At each reached $w$ include the actual map $\theta_w(x)$ as a further arrival, with all its displays. These formulas use only frame maps at reached vertices. In particular for the displaying role of $e$, $\theta_v(x)$ is its actual tail map and the names determining $F_{xe}$ are read there. For a transport $y$ following $x$,
\begin{equation*}
    a_{xe}(y)a_e(x)=F_{yxe}\theta_{xv}(y)F_{xe}^{-1}F_{xe}\theta_v(x)F_e^{-1}=F_{yxe}\theta_v(yx)F_e^{-1}=a_e(yx).
\end{equation*}
The proposed maps and their incidence designations are therefore transported readings, invisible to the current true shared kernel.

\textup{(2)}\enspace \emph{Agreement.} Impose equality of all arrivals at a vertex by Corollary~\ref{cor:literal-prefix-pairs}. For a fixed pair of underlying roles group the designated arrivals by the actual induced name action. If a role displays several right actions, read them all through the same actual tuple at that role. The simultaneous target at which the arrivals must agree is transported because every candidate transports the graph.

At the prescribed anchor the two homogeneous sides and any cross carry their reached sets by the current alignment. The position sets at each pair are therefore transported on the actual projected table. This step asks for agreement of proposed maps. No actual map of a new vertex occurred in computing them.

\textup{(3)}\enspace \emph{Correcting at the new vertices.} When the arrivals agree at a new vertex $w$, the forced map differs from the present $\theta_w(x)$ by a destination inner by Lemma~\ref{lem:literal-links-construction}. Use the subgroup of $A_*$ giving identity inners at all previously reached vertices. It still gives all independent inners at the new vertices by Lemma~\ref{lem:literal-frames-inner}. Its generators preserve the partial anchor, since they fix the packet names, the shared movement and the initial tail frame.

They preserve the earlier links because both endpoints of every such link are reached. They also preserve all the arrival equalities just imposed, since these use only the edge names and the maps at reached vertices. Thus this is a correcting group in the current domain. It is transported since the reached sets are transported. Correct all new vertices together, using Lemma~\ref{lem:literal-frames-correction}. The successful subgroup inside the correcting group gives identity at each new vertex, with full kernel elsewhere.

\textup{(4)}\enspace \emph{Returning the table.} The attained equations imply the tested arrival equalities. Keep the actual equations on their displays, enlarge the reached set and continue. The last round includes outgoing edges between already reached vertices, so it also enforces any still untested internal equations. Every round with new vertices increases the reached set, and every imposed condition was necessary for the original component equations. After the last round the full component satisfies them. Project this complete comparison to the partial anchor with its original preimages.
\end{proof}
\fi

\section{Closed walks and strict progress}\label{sec:simple-walk}
\ifoutline\else

Suppose we have imposed all the preceding tests on the permanent tables with no loss. From the test at one edge we can now realize every inner automorphism at its tail while fixing that edge. A closed walk requires the same realization at all its edges. This is where we use the common image of subnormal subgroups.

\begin{lemma}\label{lem:literal-links-walk}
If every intersection with the permanent legal tables in Definition~\ref{def:literal-links-weak} leaves those tables unchanged, every closed-walk composition is the identity on each side.
\end{lemma}

\begin{proof}
Work on one homogeneous side and one component. Let $P$ consist of the maps in the true top kernel $V=\ker\nu$ that preserve the component and satisfy all its equations. Their shared movement may be nonidentity. For each oriented edge $e:v\to w$ take $P_e\Le P$ fixing its decorated address and the indicated packet names at its role. This subgroup is subnormal in $P$. The decorated address has a chain of successive kernels by Lemma~\ref{lem:interfaces-model-kernel-order}, and the whole induced permutation of the names is another kernel at that address. The edge and both endpoint vertices are fixed by $P_e$. Its elements can still move other edges of the component.

For any prescribed inner at the tail choose a tuple in $S_i=A_i\cap\cL_{ii}$ inducing it there. This is possible by $H_\beta=D_\beta$, and on a doubled edge the two actions agree on legal maps. The tuple has identity decorated address and packet names since it comes from the image of $A$. Unchanged permanent tables mean its retained partial anchor is achieved by a map in $P_e$, including the indicated tail inner. Thus $P_e$ induces all inners at the tail and also at the head by the equation.

Intersect these subgroups along a list of edges, each new edge having an endpoint among the preceding vertices. Inductively suppose the intersection so far covers every inner group at those vertices, in the sense of surjectivity at each vertex separately. At a common vertex $v$, both the preceding intersection and the new subgroup are subnormal in $P$ and fix $v$. Work in
\begin{equation*}
    P(v)=\{x\in P:xv=v,\ \theta_v(x)\in J_v\}.
\end{equation*}
Use the homomorphism $\theta_v:P(v)\to J_v$. Intersect each of the two subgroups with $P(v)$. The intersections are subnormal there, and both still cover $J_v$ because the restriction retains every lift of an inner.

By Lemma~\ref{lem:literal-prefix-joint-image} their intersection covers $J_v$, since this group is perfect. For each fixed edge, equation \eqref{eq:simple-links} transports an inner at one endpoint to its conjugate by the edge isomorphism at the other. Along the fixed edges this gives all inners at any specified old vertex or at the new endpoint. Induction proves that the intersection for the ordered edges of a closed walk fixes those edges and realizes every inner at its start.

Composing \eqref{eq:simple-links} around the walk now shows that the closed-walk automorphism $\phi$ commutes with every inner of the initial simple product. Thus $\operatorname{Int}(\phi(a))=\operatorname{Int}(a)$ for every element $a$ of that product. Its center is trivial, so $\phi=1$. The reasoning uses only the stated projections on the respective homogeneous side.
\end{proof}

Thus a closed walk with nonidentity composition guarantees progress of the partial anchor tests. In the absence of such a walk, one can make all the frame corrections at once. This latter possibility is the reason we have used equations for the entire condition $W\cL$.

\begin{proposition}\label{prop:literal-links-full}
In the case of full incidence projections there is a strict necessary permanent table refinement or an exact strict solution of $W\cL$. The operations have polynomially many rounds and tables on the retained frames, besides the fixed-address operations and comparisons of Definition~\ref{def:literal-proper-proper}, the shorter operations and the original group calculations.
\end{proposition}

\begin{proof}
Construct the graph by Lemma~\ref{lem:literal-links-construction}. Test closed-walk compositions on both sides using one spanning forest. At a vertex $w$ the tree path $P_w$ from its root gives an identification $F_{P_w}$. If for every oriented edge $e:v\to w$ one has $F_e F_{P_v}=F_{P_w}$, then compositions along all paths telescope and every closed walk has identity composition. A failure gives a nonidentity closed walk along $P_v$, then $e$, then the reverse of $P_w$. The chosen forest is used only for this check and for computing corrections.

If a closed walk is nonidentity apply Lemma~\ref{lem:literal-links-arrival} on the partial anchors and intersect the returned tables with the permanent legal tables. Every solution projects into them. By Lemma~\ref{lem:literal-links-walk} at least one intersection is strict. Restart there. This implication makes no rejection based solely on the closed walk.

Otherwise, for an actual candidate $x$, in every component keep its given root frame map and prescribe at $w$ the map
\begin{equation*}
    F_{xP_w}\theta_{\mathrm{root}}(x) F_{P_w}^{-1}.
\end{equation*}
Here $xP_w$ is the walk of image edges, starting at the image of the source root. This prescription is independent of the chosen path by the closed-walk condition on the two sides. In particular one can use the path $P_v$ followed by $e:v\to w$ as the path to $w$. This gives exactly the edge equation. The image of the chosen root need not be the chosen root of the target component. Transport of an inner by an isomorphism is inner. Thus the difference from $\theta_w(x)$ is a destination inner by induction along the path and the individual-edge assertion of Lemma~\ref{lem:literal-links-construction}. Correct simultaneously by $A_*$ using Lemma~\ref{lem:literal-frames-correction}.

For the homogeneous correcting group retain the preimage of the group of one arbitrary inner per component at its root and its forced transports at the other vertices. This is exactly its successful subgroup by the path formula. Its generators lift through the independent inner image of Lemma~\ref{lem:literal-frames-inner}.

The equations now give $W\cL$ exactly. The homogeneous equations exclude an independent nonidentity inner on one endpoint of an edge between distinct vertices, so the restriction is strict. The alignments are ordered pairs of oriented edges. The decorated readings, the map on the names and the tail frame map remain variable coordinates. For a component with $b$ vertices, at most $b$ rounds add a vertex or check the last internal edges, using pairs of arrivals on the actual frame data. This proves the stated count with the stipulated operations.
\end{proof}
\fi

\ifoutline\else\Needspace{13\baselineskip}\fi
\section{Completing the local comparison}\label{sec:simple-progress}
\ifoutline\else

In counting the changes of tables, we return to their original domain after each temporary computation. This is important because the temporary computations themselves can add many formal positions, for instance by taking fixed powers of small frames.

\begin{corollary}\label{cor:literal-links-progress}
Given the fixed-address operations, pure translations, shorter comparisons and the affine operations and data in Definition~\ref{def:literal-packets-packet}, the local-map comparison of Lemma~\ref{lem:literal-packets-chief} is solved on its original domain with no call to an unrestricted shared-linear task at this height. With this result the general shared-linear task is also solved at the same height. The number of successive strict transitions on a fixed domain is polynomial in its description.
\end{corollary}

\begin{proof}
Intersect the current table with actual projected maps, impose its $A$-saturation and update it on the attained group as in Lemma~\ref{lem:literal-packets-chief}. If not solved, take one critical orbit. For an elementary section use Proposition~\ref{prop:literal-packets-active} in its chief version.

For a nonabelian section use Proposition~\ref{prop:literal-proper-proper} or Proposition~\ref{prop:literal-links-full} according to its actual incidence images. In each case a strict transition is obtained, with every solution preserved. On a cross loss retain the two self-comparisons. Every tested role is kept in the list even if the group becomes intransitive. Recompute the current orbits at each restart.

Write $\Gamma_0,\Gamma_1$ for the two current homogeneous groups. Use as a decreasing integer bound
\begin{equation*}
    \lfloor\log|\Gamma_0|\rfloor+\lfloor\log|\Gamma_1|\rfloor
         +\sum_{\cL_{ij}\ne\varnothing}
                      (1+\lfloor\log|\cL_{ij}|\rfloor),
\end{equation*}
over all nonempty permanent entries on both sides and between them. A strict subgroup or nonempty coset reduction divides the previous size by at least two. An emptied entry loses at least one. A lost cross may be charged once separately. All entries live on the same retained projections, or equivalently their original preimages there.

For a permutation group on $m$ letters the logarithm of its order is at most $\log(m!)\Le m\log m$. Apply this to the actual entering groups and the groups defining the entries. The number of permanent entries is bounded by the square of the number of roles, with both sides included. Thus the initial bound is polynomial in the explicit description. Temporary tables, tests and frame identifications are not new permanent role domains. At the end every role is solved, so the full current maps are exactly the required maps. Finally Proposition~\ref{prop:literal-packets-active} with this local-map operation solves the shared-linear task, with the additional strict decreases of its remaining dimension.
\end{proof}

We have counted strict changes on fixed domains. It remains to show that the successive comparisons have admissible domains, that we can supply all the data required by the affine operations, and that keeping enough information for the return does not cost too much. We next put the operations in order, keeping track of the original positions used by each of them.
\fi
\space%
\fi

\ifnum\LastChapter>26
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{Keeping the original permutations}\label{part:history}
\chapter{Retaining all the prescribed maps}\label{ch:state}
\ifoutline\else
At a prefix we may already have found comparisons admitting a witness for each of many words. To test the next condition we may need just one occurrence, its path, and a second occurrence whose map must agree with the first. We still need the old witnesses to recover the permutations which pass that test. Can we keep those permutations without using the whole set of witness letters as the domain of the new comparison?

Here we put together the constructions of Chapters~\ref{ch:prefix}--\ref{ch:simple}, following \citet[Appendices~I.4, J and~N.4]{HJSub26}. The true group $\Gamma$ keeps every condition imposed so far. Its literal envelope $\Gamma^\circ$ has the same attained top and omits just an ordered list of affine point conditions on one designated reference. Although the two groups can be different, we shall arrange for their projections at each required single occurrence and pair of occurrences to agree.

Two estimates enter this argument. The number of active occurrences bounds the degree of the next comparison. The original bound on the kernel over the compact coordinate controls its simple sections even when the group acts on a much larger set of copies. In the last section we use both estimates to treat the generated input of Definition~\ref{def:interfaces-model-entry}, where the envelope and the true group coincide at every stage.
\fi

\section{The comparisons that are kept}\label{sec:literal-state}
\ifoutline\else

Recall that a retained degree is at most $2^{ak}$ for a fixed $a$, with a change of this constant by a fixed factor allowed. This bound is imposed on the permutation domains supplied to particular operations. A larger auxiliary domain can be used for the preimages. In this chapter we first bound the degrees of the individual operations, assuming a bound on the number of comparisons still open. We check the latter bound for the generated input here and for the literal input in Chapter~\ref{ch:kernel}.

\begin{definition}\label{def:literal-state-history}
Start from one orbit of the original action on query positions. Use the synchronized paths of Lemma~\ref{lem:interfaces-paths-paths} with the chosen entry cut. Include a terminal copy with a one-letter stationary alphabet if necessary. The terminal task is preservation of the original colors, at every occurrence of the old letter in these paths. If the same original letter occurs at several positions, all of them have the color of that letter and use its actual image. An empty query has the whole entering answer.

An earlier group always means the group with the observations and conditions present at the specified step. A \emph{history} is a finite initial part of the shared-height procedure. Throughout, at every prefix join and both forms of affine return, require $h$ to be determined on the envelope by the whole higher movement and the indicated paths. Compute kernels for exactly this $h$. The operations below are used in the order of the corresponding reductions. When a comparison has returned, a continuation takes the answer on the specified return domain, with all its required conditions. It cannot use a temporary variable eliminated by that return.
\begin{itemize}[leftmargin=1.8em]
\item Restrict the attained higher image with its full inverse, fix genuine positions and whole readings, or impose the single and paired narrowings of Definition~\ref{def:interfaces-model-joint}. Restrictions include the prescribed incidences on transported positions. At a lower projection impose only the original literal predicates, the local tests and restrictions listed here, or the projected conditions with their complete witnesses.
\item Compute a prefix product of Definition~\ref{def:literal-prefix-prefix}, including the temporary higher coordinates, literal comparisons at its children and the designated true reference at its final merge. Compare next maps on the original earlier parents, and compare additional common marks by Lemma~\ref{lem:literal-prefix-marks}.
\item Form the local, packet, anchor, frame, and shared-linear comparisons of Corollary~\ref{cor:literal-links-progress}. Keep their original role lists, temporary product domains and the stated projections. A strict restart is on the entering domains with their attained conditions.
\item Make a pure translation comparison. One can use a family of literal subset comparisons on the same raw slots, selecting a sublist by a transported top word or a decorated shared address. In each individual comparison the selector and its destination are prescribed. At this entrance $h$ consists of the whole top and the original common paths through the current height, with any further shared value determined by them.

The additional pins of this comparison are determined by this $h$, and the test is exactly zero on the selected slots. After the pure projection no additional mark remains to be joined. After these comparisons finish, join their actual witnesses over $h$ and perform the affine return of Proposition~\ref{prop:literal-affine-affine-return}.
\item Solve successive affine grades on the designated reference. Only the completed grades of Remark~\ref{rem:literal-affine-order} are needed as ordered clauses there. The two sources are the residual dual $D/D_+$ after a subset join in Lemma~\ref{lem:interfaces-products-eliminate}, and $D/D'$ of Proposition~\ref{prop:literal-packets-coprime} on its original packet. A returned raw equation is a test on its original roles.
\end{itemize}
A subgroup or projection used only in computing one of these operations, including a correcting subgroup, is not thereby a new literal input. Likewise, to examine a previously specified action we may restrict the acting group in the proof. It does not insert a new predicate into that earlier presentation. Arbitrary subgroup restrictions at higher identity are excluded from the literal history unless recognized by the allowed tests or their retained witness systems.

For the structural statements take any such calculation on which the earlier answers used are complete. The subset case assumes the actual selection is transported and its highest coordinates are as prescribed above. The termination and adequacy of a particular subset rule are separate questions.
\end{definition}

A comparison is \emph{live} while its conditions or its projections are still needed for an unfinished call. We count an occurrence as \emph{active} if its alphabet or position is to enter the next retained comparison. For instance, in computing the answer at a prefix $w$, we can have a witness for each index beginning with $w$. In comparing the next shared maps, the only new moving index in the test is one immediate continuation of $w$. The references of the comparisons below these continuations have their own witnesses. All these copies have to be counted in the auxiliary degree. Only the new moving index and the original maps being read there need to enter the current comparison.

We will use this distinction at many successive heights. A bound by a fixed power of the \emph{preceding} degree at every height would not suffice. If we squared the degree each time, a height of order $x$ would give an exponent exponential in $x$. We show that there is one fixed power of the \emph{original} size which suffices for the active lists at every height.

\begin{lemma}\label{lem:literal-state-retained}
Let $d_0\Ge2$ bound the original retained degrees, the synchronized forest, its covector alphabets and the genuine single higher-label alphabets at this entrance, with $\log d_0=O_a(k)$. Suppose there are at most $2^{O_a(k)}$ live prescribed positions and top coordinates along the calculation, as distinct from the total population of hidden copies.

Then all the following have degree or size $2^{O_a(k)}$, with a fixed exponent independent of the number of shorter heights. The first assertion alone requires no bound on the number of live prescriptions, provided the single new qualifiers use the stated original alphabets.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The active bare occurrences in a task, its immediate sibling alphabet and the current raw coefficient slot and frame lists.
\item A fixed-role projection of the top and the whole stationary maps, and the carrier of all its required linear readings. For this bound take a disjoint union of the indicated retained alphabets. A prescribed affine child is handled with the known linear part and one image.
\item The union of the actual positions and whole readings for the active role projections and for the ordered conditions on the one designated reference, provided the number of live raw families there is $2^{O_a(k)}$. This includes any one of the required single or paired projection tests.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The first comparison at a smaller height.} A prefix comparison at a strictly shorter height $a'$ takes the earlier ancestors of the original forest. It compares the next maps on the reference and on one immediate sibling. Even when that sibling is a product, it is the next map of its designated reference that is required.

If the alphabet is affine we also use one actual direction covector, from the original retained alphabet. If it is stationary the new local tuple consists of the two genuine whole maps at that parent. Thus a shorter task starts with a bounded number of original addresses, independently of the number of roles of the task calling it.

At a fixed height a shared-linear step retains the common tuple and at most one extra sibling for the offset. The local-map step acts on that tuple. A chief or a frame comparison uses the underlying terminal actions there. At a next stationary step, the only free terminal maps after fixing the shared paths are the actual stationary maps. At a next affine step we compare the shifts separately. Thus a critical group $A_i$ embeds in the product of these genuine terminal actions, since its top and shared paths are identity. So do the $B_i$ for the central ambiguity at that tuple.

The number of factors and the elementary dimensions used here are bounded by a fixed power of the original endpoint degrees, by the log orders of those products. For example, the log order for $b$ such endpoint actions is at most $b d_0\log d_0$, with $b$ bounded. In forming frames in Lemma~\ref{lem:literal-frames-frames} we can use these endpoint projections as covers. No frame degree has to be estimated from the degree of all preceding higher coordinates. Extra right frames have the very same factor lists.

The use of incidence names at the fixed tuple and the pair comparison of Corollary~\ref{cor:literal-prefix-pairs} add at most the two real roles, with lists of fixed powers of these frame sizes. The affine packet stage keeps one actual anchor, one incident position and the coefficient label. The internal coprime test uses one additional such tuple. The remaining central ambiguity grades are translation queries on these same displays. A pure translation with subset calls restricts its existing list. It does not replace it by the products of all its selectors.

This is a bounded sequence of increases at one height. In fact the only general local-map call from the active elementary routine is in the unrestricted shared-linear input. A chief task uses the permanent-table test instead. A central discrepancy calls a pure translation, whose fixed evaluation only requires the fully invisible comparison.

In a prefix join at the same height one extra moving letter is needed, including for a long ordered word with its previous prefix prescribed. For example, at a prescribed role with incidences $(j,\lambda)$, read $j$ first, then the rational type $\lambda$. Both moves are determined by the higher tuple there. Over a fixed $j$, the number of nonzero types is at most the dimension of its own summand.

Thus a new next-map comparison never takes the Cartesian product of the whole earlier list with each new list of types. All other decreases on the same domain return to the existing list. There are only a bounded number of successive enlargements before a shorter height starts again from the original parents. This proves the fixed-power bound.

\textup{(2)}\enspace \emph{Prescribed positions.} Each added stationary action at a prescribed position uses its own original alphabet or one of the frame lists just bounded. At a specified affine child the affine formula determines the missing translation from its image. Earlier linear parts are prescribed from the original top and indicated parent data by Lemma~\ref{lem:interfaces-paths-paths}.

A lifted tuple can therefore be represented at that alignment on the disjoint retained union with the top. A quotient linear action is still represented via its whole-map preimage. A disjoint sum of $2^{O_a(k)}$ alphabets of size $2^{O_a(k)}$ has that same bound. This uses no enumeration of the possible map values on one alphabet.

\textup{(3)}\enspace \emph{The active domains.} On a family of active paths keep all the individual ancestors and indicated chart children with the incidence of the actual roles. Their number per original path is bounded by the forest size. The stationary whole maps are actions on the corresponding tagged alphabets. For a moving family such as a sibling list, use the disjoint tagged copies and the prescribed action on its tags. At a current call the newly read roles are on the bounded lists of part 1.

A previous ordered direction can be carried on the original slot actions at the time the condition was added. They have the same bound on that one family. Keeping the designated reference fixes which copy these data belong to. They are not duplicated over the list of earlier completed private choices. Taking the indicated disjoint unions and the necessary fixed tuple powers proves the claim.
\end{proof}
\fi

\section{Two bounds on sections}\label{sec:state-vertical}
\ifoutline\else

We will use the two cuts of Definition~\ref{def:interfaces-model-cut}. At the original entrance the kernel over the compact coordinate is low at $\rho$ in the literal case and fine in the generated case. The actions at specified stationary positions along a path have a weaker bound in the literal case, namely the cut at $u=\alpha$. In the generated case the path cut is $u=\gamma$. A projection onto the second coordinate alone can retain part of the compact action. Consequently the estimates for that projection and for the kernel over the compact coordinate have different proofs.

\begin{lemma}\label{lem:literal-state-vertical}
At every such literal state the kernel over the original compact coordinate alone is low at $\rho$. In particular $V,T,A_0,B$ have that bound. The corresponding generated groups are fine. The same bounds hold for the actual witness covers with nilpotent added kernels, for the pre-zero proof groups with the common public observations, and on extension by a $p$-group.

The other top coordinate, including the prescribed stationary readings, and the fixed-role whole stationary actions have the \emph{path} bound at $u$ in Definition~\ref{def:interfaces-model-cut}. A separately observed linear action on a direction over a prime $r\ne p$, of dimension $d$ with $d\log r=O_a(k)$, satisfies
\begin{equation*}
    \log_p|\GL_d(r)|_p\ \log p=O_a(k).
\end{equation*}
Here $|G|_p$ is the order of a Sylow $p$-subgroup. In comparing simple sections one can use the respective bound on each factor of a joint action.
\end{lemma}

\begin{proof}
At the original input the kernel over the compact coordinate is an extension of its specified normal kernel by a subgroup of the second coordinate. The stationary and affine expansion is unique over that action by Lemma~\ref{lem:interfaces-paths-paths}. Thus Lemma~\ref{lem:interfaces-products-low} applies, including at open products with a permuted index set. A variable $v_i$ for a packet is always taken from a real fixed-role projection over the common top. A proper or partial anchor is an actual projection too.

The identity kernel of a product first fixes these projected data, and only then acts inside its fixed children. Omitting an ordered condition restores the earlier envelope, including its actual relations on terminal maps. The pre-zero replacement at fixed exterior has exactly the private kernels of Lemma~\ref{lem:interfaces-products-private}. This establishes the original cut bound throughout the construction. Extensions by $p$-groups add no nonabelian simple section.

The bound on stationary actions uses a different projection. At a prescribed position, fix the preceding stationary actions in succession. At the next stationary alphabet the image is a subgroup of the corresponding original fixed-parent action. A joint image at several such parents is handled by a subgroup of their product. The extra frame actions use Lemma~\ref{lem:literal-frames-frames} and Lemma~\ref{lem:literal-links-construction}. At each affine step with prescribed child there is no additional independent linear coordinate in the higher group.

Its linear part is determined by the preceding data, and in their kernel fixing a child kills the shift. This gives the asserted path bound on the second coordinate by successive kernels. The initial second coordinate is already below that cut. Thus all these projected groups have the form of Definition~\ref{def:literal-prefix-fixed} with the given compact coordinate. Its kernel can still be bounded at the smaller entering cut by the preceding paragraph.

For the valuation estimate put $q=r$ for odd $p$, and $q=r^2$ for $p=2$. We have $\GL_d(r)\Le\GL_d(q)$ and $\log q\Le 2\log r$. Thus it suffices to bound the $p$-part over $\F_q$. This gives $q\equiv1\pmod 4$ whenever $p=2$.

The relevant factors in the order of $\GL_d(q)$ are $q^i-1$ for $1\Le i\Le d$, since $p$ does not divide $q$. Let $e$ be the order of $q$ modulo $p$. Only multiples $et$ of $e$ contribute, with
\begin{equation*}
    v_p(q^{et}-1)=v_p(q^e-1)+v_p(t).
\end{equation*}
Indeed, if $v_p(Q-1)=h>0$, then $v_p(Q^b-1)=h$ for $p\nmid b$ by the geometric sum. Binomial expansion gives $v_p(Q^p-1)=h+1$ for odd $p$ or for $h\Ge2$. Thus the formula follows by starting at $Q=q^e$ and iterating. With $b=\lfloor d/e\rfloor$ the two contributions satisfy
\begin{equation*}
    b\,v_p(q^e-1)\log p\Le be\log q\Le d\log q,
    \qquad \sum_{t=1}^b v_p(t)\log p=\sum_{j\Ge1}\lfloor b/p^j\rfloor\log p\Le d\log p/(p-1)=O(d).
\end{equation*}
The sum of these bounds is $O(d\log r)$ as claimed. This includes the case $b=0$ in which there are no contributing factors. Finally any nonabelian simple section of a subgroup of a product is a section of an individual factor, by projecting successively and using normality of each kernel.
\end{proof}
\fi

\section{Where the linear actions are represented}\label{sec:state-coefficients}
\ifoutline\else

A local coefficient space can be a quotient of an elementary abelian section. Even when we know how its matrices are calculated from actual permutations, we have to exhibit the permutation witnesses used by the affine operation. Moreover the condition first defined on this space can lead to a condition on a smaller space for a smaller group. We keep the permutations on which the original space was constructed, using the covers of Section~\ref{sec:interfaces-cover}.

\begin{lemma}\label{lem:literal-state-coefficients}
On the real comparison domains the raw coefficient transports, including those in packets, have the following properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A shift difference uses all actual covectors. With each covector as a transported index, the linear action on the scalar value is trivial. A local elementary, central or packet coefficient has stationary action on the corresponding fixed-parent and fixed-incidence group, with its actual preceding readings.
\item At a fixed evaluation of Lemma~\ref{lem:literal-affine-fiber}, or at the true top for trivial vertical type, the required linear module has the witnesses in Definition~\ref{def:interfaces-contracts-witness}. The first action is the actual retained top or fixed-role projection, with fine kernel over the compact coordinate. The further covering kernel is fine. The same witness construction applies on the retained joint image of $T$ carrying an original raw affine family with its whole readings.
\item At top identity the decorated kernel for a raw slot, including the actual qualification, whole path and local readings, is subnormal. The same holds on a pair. All the earlier raw observations needed on the designated reference admit these same successive readings.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Linear action at a slot.} In a synchronized affine alphabet the common linear part carries a covector by the contragredient action, which cancels that linear part on evaluation by Lemma~\ref{lem:literal-prefix-prefix}. At a fixed covector the offset can be read from any corresponding actual pair of children, using the difference under the same source identification. Equivalently use the transported alternatives on that retained child alphabet. The equality of these readings is a test on the actual operands. Explicitly, if $f,f^\prime$ have the same linear part $m$, then for any source child $v$ and target covector $\xi$ the scalar $\xi(f(v)-f^\prime(v))$ is independent of $v$.

At an elementary critical grade the action is conjugation on a normal section of the actual $A_i$. At a central discrepancy it is conjugation on the stated transported elementary section of the actual $B_i$, followed by the specified subquotient. At fixed roles these normal subgroups have top and previous shared maps identity.

Projection to the remaining stationary tuple is injective there, so conjugation depends only on the actual stationary actions on these tuples. The action on a transported subspace or quotient at its stabilizer is a section of this action. For an isotypic packet first fix its real incidence and type, then take this subquotient. The resulting action is stationary by Lemma~\ref{lem:literal-state-vertical}.

For the list equality in Proposition~\ref{prop:literal-packets-coprime}, use both original stationary tuples, retaining any stationary decorations used at the anchor. Let $\pi_i$ be the projection to these tuples at the fixed role. On $\widehat B_i$ the higher action is identity, so each sibling designation is fixed and the prescribed children determine the remaining affine path maps. Here the two tuples determine both list actions. Thus $\widehat B_i\cap\ker\pi_i\Le C_i$, where $C_i$ is the kernel of the two lists on $\widehat B_i$. It follows that
\begin{equation*}
          \widehat B_i/C_i\simeq\pi_i(\widehat B_i)/\pi_i(C_i),
\end{equation*}
equivariantly under the fixed-role group. We still use the higher movement for the permutation of list entries by this group. This is all that is needed for the cover below. The separate witnesses at shared identity need not give a common old $B$-lift of the anchor list.

\textup{(2)}\enspace \emph{The actual cover.} Use the top and all current raw role positions and whole stationary alphabets required to read the linear maps. At a specified evaluation also include the tested whole-role projection. Denote by $J$ the actual joint permutation image on these retained domains. Its degree is retained by Lemma~\ref{lem:literal-state-retained}. Its kernel over the compact coordinate is fine by Lemma~\ref{lem:literal-state-vertical}. The current affine offsets stay on their original maps. We do not change them by choosing lifts for the linear action.

When a local elementary section first arises, take the actual stationary tuple group at a representative of its role orbit. Transport its charts to other occurrences by genuine maps. The indicated normal section is a section on that permutation group. Refine its preimage inside the supplied elementary interval by a chief series if needed. Apply Lemma~\ref{lem:interfaces-cover-cover} on each required chief grade. The resulting supplement has the full required matrix action and nilpotent kernel there.

In the transported copies use Lemma~\ref{lem:interfaces-cover-lifts}. Over a physical generator choose on each moved copy a lift of its actual chart matrix, adjoining the independent nilpotent kernels. At identity these kernels act on separate fixed copies. Thus the resulting joint group covers the first action and has nilpotent additional kernel. One uses the same charts and a real lift of the allowed representative for the cross.

For scalar evaluations use just the permutation of the actual qualified slots on the coefficient lines. For the remaining directions and the fixed spaces use Lemma~\ref{lem:interfaces-cover-inherit} on the indicated restrictions, duals and subquotients. In particular if a later local group has shrunk, pull its action back to this cover. The new group need not itself contain the section used at birth. A flag over an entire orbit of roles can use the direct sum of the transported flags at each stage.

This needs no new faithful permutation representation of a matrix quotient. The prime at a local chief step is at most the degree of its actual permutation cover, and the covector prime is at most the original alphabet size. The raw slot and copy counts are retained by Lemma~\ref{lem:literal-state-retained}. The extra witness alphabets have the same bound.

Thus, for the actual top or fixed-role projection $F$ used in Lemma~\ref{lem:literal-affine-fiber}, the covering maps have the form
\begin{equation*}
    \widetilde J\ \longrightarrow\ J\ \longrightarrow\ F\
                   \longrightarrow\ C_{\mathrm{actual}},
\end{equation*}
where the last image is the attained compact projection. The first kernel is nilpotent. The second lies in the kernel over compact identity, hence is fine. The composite $\widetilde J\to F$ therefore has fine kernel. The tested linear action descends to the projection by that lemma, or by the removal of vertical translations on a trivial type. This gives precisely the specified witnesses.

For the raw action at top identity, take the retained joint image of $T$ on the slot positions and the full readings used to evaluate $m,d$. Here all the readings are those of the original raw comparison. Include their qualifications and any actual children needed to read a shift. This image is fine by Lemma~\ref{lem:literal-state-vertical}. On it the same construction of $\widetilde J$ applies.

At each fixed role the local maps on a stationary alphabet are in the corresponding original action. For a required local section computed in a true projection, first use the narrowing there, so the coefficient maps on the envelope are the actual maps of that section. The witness for the linear part therefore uses the same original alphabets, with the same nilpotent additional kernel.

\textup{(3)}\enspace \emph{Order of readings.} Use the earlier parents first. At a stationary step fix the whole map. At an affine step at top identity, after fixing earlier data, a prescribed child kills the translation. A direction covector at such a prescribed parent has its transport determined by the earlier data. If a displacement reading needs an auxiliary child, take the actual child image before evaluating the slot. The action on the pair of roles of an equation uses both genuine maps. A local linear or endpoint action can then be fixed by its kernel.

Incidence and frame names at a local chief step are read on the actual tuple. When several such names are moved, the comparison of Corollary~\ref{cor:literal-prefix-pairs} imposes the full fixed-role table before doing a central translation. Only the underlying genuine positions are used as the active addresses. A packet type is fixed by the higher pin in its comparison.

In Lemma~\ref{lem:literal-packets-anchor} its transport on all the other incident slots is checked using the paired original tuple readings. In Proposition~\ref{prop:literal-packets-coprime} the packet move follows from the displayed linear map, already matched, and the rational types are fixed by its ambiguity group. A bare stabilizer of a stationary letter is never used in place of the whole-map kernel.

These are successive kernels, or their intersections on the indicated underlying roles, as in Lemma~\ref{lem:interfaces-model-kernel-order}. A previous ordered grade on its designated reference uses these very raw observations on which it was first imposed. Its entire affine condition is evaluated only on its predecessor domain.
\end{proof}
\fi

\section{The observations on the designated reference}\label{sec:state-boundary}
\ifoutline\else

Consider the two systems of maps at a given stage. The operations in the next proposition can impose conditions on one or both systems. To see why the distinction matters, suppose the direction of a new affine action is a quotient of a subspace $W$ of an old direction. A preceding point condition may be needed for the displacement to lie in $W$. Removing that point condition can leave the old action intact, but there need no longer be any displacement in the quotient.

We therefore record the original slot maps whenever we add an ordered condition. We will prove that if a permutation of the envelope at top identity fixes all these observations, it passes every ordered condition. In particular a comparison on the observations can be made with its actual preimage in the original group.

\begin{proposition}\label{prop:literal-state-boundary}
Consider a history as in Definition~\ref{def:literal-state-history}. There is a choice of the true system and its envelope on each live literal comparison with the following properties. For the effective construction on retained domains assume the live bounds of Lemma~\ref{lem:literal-state-retained} and use parts 2 and 3 of Definition~\ref{def:interfaces-contracts-comparison}. The assertions on the two systems themselves use only the completed answers in Definition~\ref{def:literal-state-history}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The true system is obtained from its envelope by the ordered affine conditions on one designated reference, in their predecessor domains. The envelope retains the attained top, the original literal predicates and the actual completed witness requirements. A required exterior projection uses the entire joint value.
\item At top identity let $\theta$ be the action homomorphism on the joint list recording the shared movement, all actual decorated slot observations of the earlier ordered conditions on this reference, and the current raw readings including $m,d$. Include required predecessors, destinations, whole endpoint and coefficient maps, alternatives and qualifiers. For a reading such as $d$ we record the permutations determining it, so the value need not itself be a homomorphism.

The single and paired observations can be narrowed so their true and envelope projections with the top are equal. For every predecessor subgroup of $T$ the tested affine data are functions of $\theta$ there. The kernel of $\theta$ in $T$ passes all the ordered conditions. Their common solution in $\theta(T)$ is $\theta(V)$.
\item For any prime $p$ one may use nested Sylow subgroups $\Pi\Le\Pi^\circ$ of $V\Le T$. On each stipulated single and paired decorated observation the $\Pi$-orbit equals the $\Pi^\circ$-orbit. All these statements concern the original observations at the time of comparison. When using the auxiliary presentation with extra origins of Lemma~\ref{lem:interfaces-products-private}, take the same original observations. Their joint image is unchanged.
\item The whole current true group acts on each earlier completed grade through the original designated projection, as long as that grade is still used. A projection to a completed comparison retains all its necessary exterior preimages. Every earlier reference retains the original compact coordinate.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Actual equations.} Initially use the supplied relations, their interpreted old operands and the unique synchronized paths of Lemma~\ref{lem:interfaces-paths-paths}. The bounded recognition and whole-map tests of Lemma~\ref{lem:interfaces-records-recognition} keep the whole old action. There are no ordered clauses. A new original orbit can use all earlier literal color requirements with their actual restrictions. We never recompute the original path expansion from them.

For a new literal test retain its exact predicates on their original positions. At top identity these restrict the earlier kernel. On the active domains that restriction is computable independently of an ordered test. For a local test with its complete table one uses the actual subgroup or coset on whole maps at a prescribed position. If positions move one uses the simultaneous position comparison in Definition~\ref{def:literal-prefix-fixed} on the induced low image of the active tuples, as in Lemma~\ref{lem:literal-prefix-narrow}.

Examples are an attained elementary congruence, a whole pair equality and an equation of Definition~\ref{def:literal-links-link}. On the affine child alphabets, translations at top identity are checked by their action on child pairs with the prescribed linear identification. A raw shift condition can equivalently be checked on its genuine covectors.

There is also a direct operation for imposing a returned \emph{raw affine zero} on $T$ without requiring complete local zero tables. Use the entire original family retained at the entrance of that raw test. Take the joint permutation image $\psi(T)$ of part 2 of Lemma~\ref{lem:literal-state-coefficients}. The full original slot readings determine both $m(t)$ and $d(t)$ for $t\in T$. Indeed the slot movement and the linear map are read on the designated tuple. The shift, local congruence or packet displacement uses its actual additional readings in that same projection. Thus the affine action descends by
\begin{equation*}
    \psi(t)\cdot v=m(t)v+d(t).
\end{equation*}
This keeps the original displacement. Use the original source and target origins of the raw equation, so the test sends the source zero to the target zero. In computing the homogeneous kernel both origins are the specified origin on that side.

The image $\psi(T)$ is fine and has the permutation witnesses just constructed. Use part 3 of Definition~\ref{def:interfaces-contracts-comparison} with compact group $1$ and second group $\psi(T)$. There is no heavy factor to test. Take the full inverse image of the zero answer in $T$. This step uses only the original raw action defined on the entering envelope. An intermediate affine quotient requiring a predecessor test is kept as an ordered clause on its own predecessor domain. No such action is extended to the group with that test omitted.

The actual union of these new alphabets is retained by Lemma~\ref{lem:literal-state-retained}. Preexisting hidden tests have already been imposed in the group being restricted. At the newly attained top take one true lift per generator and, for a cross, its attained representative. More explicitly, if $T_1\Le T$ is the tested kernel and $\Gamma_1$ the new true group on one side, the envelope there is
\begin{equation*}
    \Gamma_1^\circ=\Gamma_1T_1,\qquad
    \ker(\nu|_{\Gamma_1^\circ})=T_1.
\end{equation*}
Indeed $\Gamma_1$ normalizes $T_1$ by transport of the tests, and $\Gamma_1\cap T\Le T_1$.

We have used the true lifts to describe the envelope above the attained top. The ordered conditions still occur just once. Indeed an element passing those tests in the new envelope belonged to the old envelope, hence to the old true comparison. It satisfies the new conditions there. Conversely every new true map has retained top and belongs to the new envelope by division by a chosen true lift. A narrowing to a genuine observation projection also preserves both implications.

\emph{Completed witnesses.} In Lemma~\ref{lem:literal-prefix-prefix} every child is a completed literal comparison, retaining its conditions and its exact maps. At the last merge use the designated true reference. Omitting its ordered conditions leaves the corresponding literal product with all children and all the achieved sharing equations. Their top-identity group is obtained by forming the product of the completed child kernels with the literal reference at the common top, and imposing the attained next-map conditions in order on the indicated active domains.

When a current higher coordinate is prescribed include its actual preimage on every component carrying it. The argument for the attained top just given then applies. Thus a completed projected suffix is already a witnessed requirement in this envelope. It is not inferred from the single or pair projections of the reference.

In Proposition~\ref{prop:literal-packets-coprime} the child testing the packet has an entering literal reference with the first linear equality imposed. The same $v_i$ is kept over its incidences, and the whole list match is an actual pair predicate. In Lemma~\ref{lem:literal-packets-anchor} the computation for one local table has one true reference $u$ and the other displayed map $v_i$.

The ratio equation is literal. The completed necessary condition is retained as a table on the stipulated projection. No other active position has thereby been solved. Analogously Lemma~\ref{lem:literal-proper-anchor} and Lemma~\ref{lem:literal-links-arrival} return their local projected conditions after the entire pointed computation. These table uses carry no second copy of a previous ordered point clause.

\emph{An unfinished affine fiber.} A new affine grade is applied on the designated predecessor group as in Remark~\ref{rem:literal-affine-order}. Its completion appends an ordered condition and the true answer is restricted accordingly. Its temporary internal products are no longer needed. Retain the exact witnessed comparison on its entering $E$ while the rest of the affine fiber is open. After the last correction a raw zero comparison returns the entire original literal zero condition. Its own temporary predicates can then be dropped. This verifies the invariant through all operations of Definition~\ref{def:literal-state-history}.

\textup{(2)}\enspace \emph{The observation kernel.} For an ordered grade keep the raw family and the preceding maps as they were when the grade was imposed. Those raw transports were defined on the literal comparison there, including its original projection tests. The old linear subquotient and its offset need only be defined on the subgroup satisfying its predecessors.

In that subgroup they are computed from the old slot maps, the corresponding $h$ and the stored subquotient maps, by Proposition~\ref{prop:literal-affine-affine-return}. The same applies to an ordered grade of a coprime packet using its unpinned $D,D'$ and true reference. These are the observations used for $\theta$. Keep the entire local map on each old slot even if only a linear image in one grade is being evaluated.

At each new literal entrance impose Lemma~\ref{lem:literal-prefix-narrow} separately on the required single and pair families. They include in particular an active endpoint with each shared path and, before the active packet pin, each required pair of its endpoints with their local maps. Each test uses one joint true projection, with the same top and on every live operand of that observation. A subsequent narrowing can only decrease the envelope projection, and it still contains the true projection.

Each narrowing retains $V$. It makes the projection of the envelope equal to the true projection on that observation. This does not claim $\theta(T)=\theta(V)$ for all the observations taken together. The number of distinct active raw families underlying ordered conditions on the reference is bounded by the number of live nested comparisons. Successive grades on a given raw family reuse those slots, with their actual predecessor actions. There is no new family on every hidden copy. Thus the indicated retained-domain computation of Lemma~\ref{lem:literal-state-retained} applies whenever the live nesting bound there holds.

For clarity let $T_j$ be the subgroup of $T$ passing the first $j$ ordered tests on this reference. If $q$ tests are present, the subgroups have the form
\begin{equation*}
               T=T_0\Ge T_1\Ge\cdots\Ge T_q=V.
\end{equation*}
On $T_{j-1}$ the formula for the displacement in test $j$ uses the original observations and the subquotient maps valid after the first $j-1$ restrictions. In particular no displacement for test $j$ has to be computed on $T\setminus T_{j-1}$.

By induction on the predecessor list an element of $\ker\theta$ in $T$ gives identity readings when the next affine clause becomes defined, and hence passes that clause. More generally, among the maps passing all earlier tests, two maps with the same $\theta$ have the same tested displacement and linear action. Therefore the ordered tests are well defined on the successive subgroups of $\theta(T)$. By part 1 their common answer there is $\theta(V)$.

\textup{(3)}\enspace \emph{Nested Sylow orbits.} Choose $\Pi$ in $V$ and extend it to a Sylow subgroup $\Pi^\circ$ of $T$. For every relevant decorated single or pair, its stabilizer $J$ in $T$ is subnormal by Lemma~\ref{lem:literal-state-coefficients}. For $J\triangleleft T$, the index $[J:\Pi^\circ\cap J]=[J\Pi^\circ:\Pi^\circ]$ divides $[T:\Pi^\circ]$ and is prime to $p$. Thus $\Pi^\circ\cap J$ is Sylow in $J$. Induct down a subnormal chain for the same conclusion. The corresponding assertion holds on restriction to $V$.

If $r$ denotes the full decorated observation, this gives
\begin{equation*}
    |\Pi^\circ r|=[T:J]_p=|Tr|_p,\qquad
    |\Pi r|=[V:V\cap J]_p=|Vr|_p,
\end{equation*}
where a subscript $p$ means the $p$-part of the corresponding integer. By part 2, $Tr=Vr$. The two Sylow orbits thus have the same size, and $\Pi\Le\Pi^\circ$ gives equality of the sets. The same argument applies after a prescribed joint transport. It uses the full marking, including the maps at the already marked parents. A bare stationary-child stabilizer would not give this proof.

When Lemma~\ref{lem:interfaces-products-private} changes a proof presentation, take $\theta$ only on the original observation system. The joint image is unchanged. The resulting extra pre-zero origins are used in the proof of the field property and are never appended to $\theta$ for the old ordered test.

\textup{(4)}\enspace \emph{Earlier domains.} A live ordered clause lies on the reference used for all its successors. By part 1, each current true map projects along its designated reference into the predecessor subgroup and fixes the point of the completed clause. With that point as origin its stabilizer in the predecessor group acts linearly on the completed direction. Restriction makes the direction a module for every current true subgroup under the indicated projection. A separate literal child that omits the ordered tests need not fix that point. This does not assert an action of an earlier untested envelope on the resulting subquotient.

If a child computation has completed, use Lemma~\ref{lem:interfaces-products-independence} and Lemma~\ref{lem:interfaces-products-returned} with its complete exterior. An additional condition on that exterior preserves the original joint preimage. Removing a pin discards its temporary ordered clauses only after the problem using it has returned its exact entering conditions.

At each product, before any longer paths are identified the common higher movement already contains the original compact coordinate. Every corresponding map on the old presentations therefore has this same coordinate, even when an older extra top reading is now recovered on its own indicated exterior.
\end{proof}

Equality of the two full orbits by itself would give no such conclusion about Sylow orbits. For example, take $T=\Sym(3)$ and $V=\Alt(3)$ on three letters. For $p=2$ take $\Pi=1$ and $\Pi^\circ=\langle(1\,2)\rangle$. Then $T$ and $V$ are transitive, while the $\Pi$-orbit of $1$ is a singleton and the $\Pi^\circ$-orbit is $\{1,2\}$. The stabilizer of $1$ in $T$ is a nonnormal maximal subgroup and is not subnormal. This explains why we take the kernel on the whole map of a stationary alphabet when specifying a path.
\fi

\section{Which comparison can use which earlier answers?}\label{sec:state-order}
\ifoutline\else

We need an induction at one shared height as well as an induction on height. Table~\ref{tab:state-order} summarizes the principal calls. At a given height we can use answers already obtained at smaller heights and operations earlier in the table. The first line allows one additional kind of call, on a prescribed subset of the same list. For the literal input we will justify this continuation in Chapter~\ref{ch:kernel}. The generated input does not use it.
\begin{table}[htbp]
   \centering
   \small
   \renewcommand{\arraystretch}{1.16}
   \begin{tabularx}{.99\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
   \toprule
   Task & Operations used \\
   \midrule
   Pure translation & Subset tests when needed, fixed evaluations and tables invisible to $B$ \\
   Central discrepancy & Pure translations on the central grades \\
   Linear image of order prime to $p$ & Anchored translations, a list match and central tests for the return \\
   Elementary chief section & Tests at one anchor and necessary conditions on the permanent table \\
   Nonabelian chief section & Frame comparisons, pair tests and inner corrections \\
   Local maps & Successive chief sections and restrictions of the tables \\
   Shared linear readings & Packet tests and the local comparison on the common tuple \\
   \bottomrule
   \end{tabularx}
   \caption{Uses of the operations at one height.}
   \label{tab:state-order}
\end{table}

\begin{lemma}\label{lem:literal-state-order}
Given the stipulated fixed-address and affine operations, the shared-height calculation has the following well-founded order apart from pure subset continuations. The strict height decreases use only the two indicated next-map comparisons. A pure translation needs the shorter comparisons and any of its own prescribed literal subsets. A local-map task then needs the pure translation and lower operations. Finally the general shared-linear task can use the local-map task on the common tuple. At height zero the same order applies with no shorter comparisons.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Translations.} A table invisible to the envelope kernel uses Corollary~\ref{cor:literal-prefix-blind} and hence only shorter equalities. The pure affine return uses only such invisible evaluations, since the larger envelope kernel acts linearly trivially on its raw grade. Thus a pure translation can be made with its subset comparisons, shorter comparisons and the indicated fixed and affine operations. The extra central congruences of Lemma~\ref{lem:literal-prefix-blind} and Lemma~\ref{lem:literal-prefix-marks} use just these pure translations.

\textup{(2)}\enspace \emph{The shared map in these calls.} To verify the common movement requirement of Definition~\ref{def:literal-prefix-prefix}, start with the higher action and the original paths, including any fully prescribed higher readings. Restrictions, narrowings and passing to invariant grades preserve determination of $h$ by these data on the envelope. In a prefix product share the higher data first. A shorter query at height $a$ uses precisely these higher data and the common paths through $a$, before comparing the next maps. The reference and each participating child carry those data. On return take the common higher map and paths on the original reference. No private witness map is added to $h$.

At an ordinary local or shared-linear query this is the definition of its path movement. The actual extra $v_i$ of Lemma~\ref{lem:literal-packets-anchor} or Proposition~\ref{prop:literal-packets-coprime} is already a higher coordinate at the prescribed role.

The partial frame and incidence maps of Definition~\ref{def:literal-links-weak} are higher data at the stipulated edge, as are the fixed anchor maps of Lemma~\ref{lem:literal-proper-anchor}. Their restrictions retain those projections. For a new comparison of two pending marks in Lemma~\ref{lem:literal-prefix-marks}, its pure discrepancy uses the \emph{earlier} common motion through that height.

The pending marks whose difference is tested have not been added to that motion. Their invisibility is for the true kernel of this earlier motion. If matched, retain their equality on the attained system, without enlarging the shared projection of a subsequent prefix comparison by a free extra mark. The same applies to a difference of next maps.

A further pure subset takes just this movement with pins determined by it, so the assertion persists in its projection. This specifies our execution order. If an ordinary product needs extra marks, retain them on its separate displayed exteriors and use the discrepancy test there. No such test is added to a pure subset merge or to a fully invisible evaluation. Those merges stop upon attaining the original common motion. A private witness of the zero test is never a new extra mark.

\textup{(3)}\enspace \emph{Packet and local comparisons.} The packet comparison with linear image of order prime to $p$ first uses pure translations over the augmented higher coordinates, then the simultaneous linear-list match. The latter and the second form of affine return use the original $h$ of this packet comparison read on the reference. The old higher data and paths still give all of it, including any enclosing fixed anchor. The new list variables stay in the witnessing product. A central discrepancy again keeps the common movement used for the table. This verifies the requirement for both affine returns and their subsidiary projections.

A local anchor in the case $m(A_0)\ne1$ uses this last comparison by Lemma~\ref{lem:literal-packets-anchor}. The chief case uses the resulting tables only for intersection and strict restarts. The nonabelian tests use the table operations of Lemma~\ref{lem:literal-prefix-blind} and Corollary~\ref{cor:literal-prefix-pairs} together with actual inner corrections.

Thus Corollary~\ref{cor:literal-links-progress} applies in precisely the stated order. Repeated grades on a fixed domain and necessary table tightenings have their strict dimension, group or table decreases. Calls finished before a continuation are not an extra nested branch. The empty root query needs no call.
\end{proof}
\fi

\section{The generated kernel}\label{sec:state-medium}
\ifoutline\else

One variant can already be settled up to a single affine operation. The input group is given on generators, its compact coordinate is medium and the kernel of this projection is fine. There is no need to recognize the kernel on a larger domain from a family of relations. The specialization of \citet[Appendix~J.5 and the generated kernel proposition in Appendix~M]{HJSub26} makes this case independent of the work on the field action in the next chapters. This distinction will be needed when we supply the other affine operations, since one of them uses the generated case.

\begin{corollary}\label{cor:literal-state-medium}
Take the generated input of Definition~\ref{def:interfaces-model-entry}. Suppose the first affine operation of Definition~\ref{def:interfaces-contracts-comparison} is available, with a medium compact coordinate and fine second coordinate. Then the generated comparison returns the full answer on its given domains. It uses only that affine operation, Proposition~\ref{thm:core-mixed-occupied} at fine width and polynomial group and linear operations. Assume also that the parameters meet any further floor required by that first operation. For a retained bound $2^{ak}$, compact log-order coefficient $c$ and original explicit input length $I$ the cost is
\begin{equation*}
    2^{O_a(k^2/x)}(I+2)^{O(1)}
    \qquad\text{for } k\Ge (2+x+c)^{O_a(1)}.
\end{equation*}
All inner calls use a fixed retained exponent. Count each invocation of the first affine operation or of Proposition~\ref{thm:core-mixed-occupied} as one leaf. The logarithm of the number of nodes is then at most $\poly_a(2+x+c)k\log(2+k)$. The auxiliary log degree, including the retained inputs at the leaves, is at most $\poly_a(2+x+c)k$.
\end{corollary}

\begin{proof}
\textup{(1)}\enspace \emph{Which operations are needed.} Use the actual candidate group, including every already imposed condition and any normalization made before this call. Absorb a fine second coordinate in the kernel of projection to $C$, which is fine by extension closure. Use the given string family and the paths of Lemma~\ref{lem:interfaces-paths-paths} at $u=\gamma$, on its original transitive orbits before subsequent restrictions.

A supplied cross carries these paths to the other side. A solution on one family is imposed by its full preimage before the next family. The duplicates with common interpretations express equality of exactly the old colors. No new recognition assertion is needed.

Throughout set $\Gamma^\circ=\Gamma$, $T=V$, $B=A_0$ on the actual currently allowed maps. At a restriction use the new true kernel. Do not take a full preimage in an earlier unrestricted group for a condition that used more than the restricted projection. There are no omitted point tests, projected narrowings or stipulated subset tests. In particular the extra literal kernel computation in Proposition~\ref{prop:literal-state-boundary} is unnecessary. Even a raw affine comparison on a retained fine image at top identity would use only part 1 of Definition~\ref{def:interfaces-contracts-comparison} with compact group $1$ and that fine second group.

Correctness follows by induction on the shared height using Lemma~\ref{lem:literal-state-order}. On a pure grade use $E=0$ in Definition~\ref{def:literal-affine-return} and compare the entire quotient by $d(A_0)$. In the active case the anchored packet has linearly trivial shared kernel, so the same whole quotient comparison is available there. In Lemma~\ref{lem:literal-prefix-blind} the two local kernel images coincide, so a table invisible to the true kernel is already invisible to the envelope kernel. The remaining nonabelian equations and their corrections are unchanged.

\textup{(2)}\enspace \emph{Cost of one operation.} The top remains a subgroup of the product of the given compact coordinate and the additional fine permutation groups by Lemma~\ref{lem:literal-state-vertical}. The coefficient and permutation-cover hypotheses of the first operation hold by Lemma~\ref{lem:literal-state-coefficients}. Fine groups have mixed width $O_a(1+k/x)$ by Definition~\ref{def:basics-primitive-mixed}, since in \eqref{eq:mixed-width} we can take
\begin{equation*}
   D=\max\{6,\lceil 2^{\eta k}\rceil\},\qquad
   M=\max\{2,2^{D_{\mathrm{cut}}\gamma^2 k^2}\},\qquad R=1.
\end{equation*}
Indeed $\eta=O(x^{-3})$ and $\gamma=1/x$.

Apply Proposition~\ref{thm:core-mixed-occupied} with reciprocal accuracy $x$. The retained parameter $n_0$ there has $\log n_0=O_a(k)$, so for $k\Ge x$ the two logarithmic terms in that proposition give
\begin{equation*}
                  k^2/x+O_a\bigl(k(1+k/x)\bigr)=O_a(k^2/x).
\end{equation*}
The affine operation has the same logarithmic bound apart from the polynomial input factor by Definition~\ref{def:interfaces-contracts-sizes}. Both operations use the retained presentations, never the hidden domain as their second coordinate.

\textup{(3)}\enspace \emph{Degrees and number of calls.} We justify the size bounds used in this induction. There are $O_a(x)$ shared heights by Lemma~\ref{lem:interfaces-paths-cost}. At a given height there are only the fixed tiers of Lemma~\ref{lem:literal-state-order}. No pure subset continuation occurs. A prefix is on a bounded number of genuine paths or retained labels, with at most $O_a(1+x)$ successive letters. The number of index words, all prefixes, and their required pairs has logarithm at most $\poly_a(2+x)k$.

For each product one can store the actual disjoint copies of the earlier comparison, together with the reference and incidence. Even charging the prefix length many successive disjoint unions multiplies this logarithmic allowance by at most $O_a(1+x)$.

A product of $N$ copies of degree $m$ uses degree at most $N m$ plus the stipulated new coordinates. For example, if $b$ is the sum of the added degrees and $m^\prime$ is the new auxiliary degree, then
\begin{equation*}
              \log(2+m^\prime)\Le\log(2+m)+\log(2+N+b).
\end{equation*}
Temporary tuples in group or linear calculations add no degrees once the calculation returns. Thus the log degrees add along the polynomially many genuine nested locations, yielding the stated auxiliary bound.

At each such location the number of additional pinned coordinates of the indicated retained sizes is polynomial in $2+x$. A completed answer is recompressed on its entering domain before another permanent step. This verifies the live counts used in Lemma~\ref{lem:literal-state-retained} and prevents iteration of the retained exponent.

Strict transition counts on each fixed domain are polynomial in the explicit table and permutation sizes by Corollary~\ref{cor:literal-links-progress}, and each has one continuation. The number of immediate lower calls is bounded by a fixed polynomial in those sizes and the prefix count. For example a polynomial in the auxiliary degree has logarithm at most $\poly_a(2+x+c)k$. Allowing a further factor $\log(2+k)$ in this logarithmic bound covers the lengths of written names as well. Multiplying the branching bounds along the polynomially many nested locations gives the asserted log node bound.

One can compress the original generating lists, record the actual images on the retained domains and replace color names by the indices of their equivalence classes before this count. Recover the original programs at the end. This keeps any extra supplied length in one polynomial factor.

The term $\poly_a(2+x+c)k\log(2+k)$ in the logarithm accounts for polynomial arithmetic on the auxiliary data and the total number of calls. A fixed polynomial increase of the scale floor absorbs it. Indeed $x\poly_a(2+x+c)\Le\sqrt k$ then holds with the required polynomial and $\log(2+k)=O(\sqrt k)$. Leaf costs add their largest logarithmic bound to that overhead. This gives the asserted full comparison and cost.
\end{proof}

For the literal pure translation we still have to choose the subsets and justify the continuation on each of them. With a general compact coordinate we also owe support bounds on the tested restrictions and subquotients of both remaining duals, $D/D_+$ for the pure translation and $D/D'$ for the packet. The packet uses its original $D'=d(B\cap\ker m)^\perp$. To obtain these bounds we will look at the original observations on the designated reference, together with the predicates that recognize its envelope.
\fi
\space%
\fi

\ifnum\LastChapter>27
\chapter{The groups at a field comparison}\label{ch:entrance}
\ifoutline\else
Suppose the possible corrections to a displacement in $\F_p^2$ are all multiples of $(1,1)$. Projecting to either coordinate separately allows every correction on that coordinate. Testing both together gives the row $(1,-1)$. In a comparison with many positions we shall have to determine which sublists to test together and how much of the space of rows is detected by those tests.

We now work with the literal input. In a pure translation the shared kernel $B$ of the envelope acts by translations on the indicated coefficient space $\cM$. The row space $D^\prime=d(B)^\perp$ contains all the linear tests on the displacement that are unchanged under these translations. We shall use sublists of the coefficient slots to detect part of $D^\prime$. We call the datum choosing such a sublist a \emph{selector}. For each selector one witness must work on the whole sublist. Different selectors may use different witnesses above the same shared movement.

The choice of selectors depends on the defining characteristic and on the action of certain classical groups on the positions. We describe the procedure of \citet[Appendices~I.1, J.2, N, O.1 and~O.3]{HJSub26} and the bounds we will need for the fourth root in Theorem~\ref{thm:main}. We specify the actual groups and calculations now. The assertions about the rows detected by this procedure and the representations left on the other rows will be proved in Chapters~\ref{ch:groups}--\ref{ch:recovery}.
\fi

\section{Which classical groups move the positions?}\label{sec:literal-field}
\ifoutline\else

All groups for the next choice of selectors must be taken before imposing any of the new point conditions. A later subgroup could have smaller orbits or a different defining-characteristic part. We use the notation of Chapter~\ref{ch:state} and the heavy residual of Definition~\ref{def:interfaces-contracts-support}.

\begin{definition}\label{def:literal-field-entrance}
At an entrance to a pure translation comparison use the literal case of Definition~\ref{def:interfaces-model-entry} with $\log k\Ge c_* x^4$ for a sufficiently large constant $c_*$. Take $x$ sufficiently large for the cutoff conditions of Definition~\ref{def:interfaces-contracts-sizes}. Use the effective order comparisons of Definition~\ref{def:basics-residual-cut}. The affine comparison on the active unreplicated list $I$ has characteristic $p$, summands $\cM_y$, and actual action $(m,d)$ on $\cM=\bigoplus_{y\in I}\cM_y$. We write $\sigma$ for the whole shared reading $h$ when a matrix rank is also being specified. Take the original true group and its narrowed envelope, separately on the two homogeneous sides, with
\begin{equation*}
    G\Le C_{\mathrm{in}}\times L_{\mathrm{top}},\qquad
    \nu:\Gamma^\circ\to G,\qquad
    T=\ker\nu,\quad V=\ker(\nu|_\Gamma),\quad
    B=\ker\sigma,\quad A_0=B\cap V.
\end{equation*}
Here $C_{\mathrm{in}}$ is the original compact coordinate, and $G$ is the current attained joint top. By \emph{unreplicated} we mean that each slot is counted at its original occurrence in this comparison, before copying the family for different selectors. The positions here are the slots, each with its original qualifications. They are fixed at shared identity. At a pure translation $m(B)=1$. Set
\begin{equation*}
    D=d(A_0)^\perp,\qquad D'=d(B)^\perp.
\end{equation*}
In particular $D'\Le D$, since $A_0\Le B$. A \emph{row} is a linear functional on the full sum. For a sublist $Y\subseteq I$ use
\begin{equation*}
    D'[Y]=\{\varphi\in D':\varphi|_{\cM_y}=0
                              \text{ for every } y\notin Y\}.
\end{equation*}
By Lemma~\ref{lem:interfaces-products-eliminate}, these are exactly the dual tests from projecting a zero requirement on $Y$ through the common shared movement. A related entrance used only for the ordered return allows $m(A_0)=1$ and a nilpotent linear image $m(B)$ of order prime to $p$, taking $D'=d(B\cap\ker m)^\perp$ as in Proposition~\ref{prop:literal-packets-coprime}.

Write $C$ for the current image of $G$ on $C_{\mathrm{in}}$. Use the heavy cutoff
\begin{equation*}
    \tau=C_{\mathrm{test}}\alpha^2 k^2.
\end{equation*}
Let $R$ be the characteristic perfect defining-$p$ part of the heavy residual in $C$, $Z=O_p(R)$ and $Q=R/Z$, using Definition~\ref{def:basics-residual-cut} at $\theta=C_{\mathrm{test}}\alpha^2$. Put
\begin{equation*}
    \cR=\nu^{-1}(R\times1),\qquad
    T^+=\nu^{-1}(Z\times1),
\end{equation*}
in the envelope. Thus $B=\ker(\sigma|_{\Gamma^\circ})$ as well. Intersect with $\Gamma$ when taking these preimages on the true group. All positions, groups, designated maps and the two row spaces here are those \emph{before} merging any new selected zero conditions. The field choices below are for a pure translation.
\end{definition}

Even if $Q$ is large it need not move the positions modulo $T^+$. This test is on the original positions with their stated qualifications. We do not take classes under the smaller kernel $T$ or introduce the copies used for the selected lists.

\begin{lemma}\label{lem:literal-field-detector}
One has $R\times1\Le G$ and the actual map $\cR\to Q$ is onto with kernel $T^+$. These preimages are normal and their true versions are onto the same top groups. One can determine, equivariantly, which of the following holds.
\begin{itemize}[leftmargin=1.8em]
\item $R=1$.
\item $R\ne1$ and $Q$ moves the set $I/T^+$ of orbits.
\item $R\ne1$ and $Q$ fixes that set pointwise.
\end{itemize}
The third case is called stationary \emph{on these classes}. There can still be motion within an individual class. This use of stationary is separate from the section bound on an alphabet in Definition~\ref{def:interfaces-model-cut}. Computation of these data costs $2^{\poly_a(x)k}$ times a polynomial in the explicit input.
\end{lemma}

\begin{proof}
The actual compact coordinate has log order at most a fixed polynomial in $x$ times $k^2$. Apply Proposition~\ref{thm:basics-residual-residual} to that projection. The hypotheses there hold since the inverse cutoff and the log-order coefficient are polynomial in $x$, whereas $\log k\Ge c_*x^4$.

The inclusion of $R\times1$ follows as in Definition~\ref{def:interfaces-contracts-support}. Indeed put
\begin{equation*}
               C_0=\{c\in C:(c,1)\in G\}.
\end{equation*}
This group is normal in $C$. The second projection of $G$ maps onto $C/C_0$ by the first component of a lift modulo $C_0$. Lemma~\ref{lem:literal-state-vertical} thus shows that this quotient has no nonalternating nonabelian simple factor above the heavy cutoff. By minimality $C_0$ contains the entire heavy residual, in particular $R$. The characteristic constructions give normal preimages. Both groups have the same attained top by Proposition~\ref{prop:literal-state-boundary}, giving the two surjections.

Find $T^+$-orbits on the list and check the induced generators of $\cR$. For $g\in\cR$ its class $\bar g\in Q$ acts by
\begin{equation*}
    \bar g(T^+y)=T^+(g y).
\end{equation*}
The action of $Q$ need not be faithful. Normality makes the rule independent of the representative $y$, and the kernel $T^+$ of $\cR\to Q$ acts trivially on the class set. The construction commutes with true transports, and when no cross is available the two sides are handled separately. The group operations after the residual construction are polynomial by Proposition~\ref{thm:basics-groups-operations}.
\end{proof}
\fi

\section{Two ways to choose a sublist}\label{sec:entrance-marked}
\ifoutline\else

When $R=1$ we choose no sublists and put $D_+=0$. Otherwise our choice depends on the action in Lemma~\ref{lem:literal-field-detector}. If it moves the classes, a selector is a word in certain classical alphabets. A class will qualify if a perfect group associated to the word fixes the class. In particular there can be qualifying positions in classes fixed by all of $Q$.

\begin{definition}\label{def:literal-field-marked}
Only in the moving case, split $C$ into cosets of the subgroup that fixes each simple factor of $Q/Z(Q)$ and acts on it by inner automorphisms. Transport the comparison in a branch by its actual representative. The candidate subgroup then acts on the natural charts by the corresponding inner action. In each branch solve the complete original zero comparison before undoing its representative and merging the answers.

Take the perfect natural matrix factors mapping onto $Q$. In factor $i$ use projective points of its natural space and projective points of its dual. Use the actual matrix field, including in the unitary case. In even symplectic type include the alphabet of quadratic refinements of the alternating form. Let $e$ count the symplectic factors in even characteristic for which a refinement is required. Fix a bound $B_s$ at the present original shared height $s$. A word $F$ specifies $r_i\Ge0$ ordered point and dual-point pairs in each factor, and one refinement in each required factor, with
\begin{equation*}
    2\sum_i r_i+e\Le B_s.
\end{equation*}
Use every such choice including repetitions, with retained order, lengths and types. The coordinates of a pair can be chosen independently, with no incidence condition. In taking the empty sequences of pairs we still include the required refinements. The words are top selectors. They are carried by the actual action of the common compact coordinate in this branch. Write $Q_F$ for the full stabilizer of the word in $Q$. The selected occurrences and row sum are
\begin{equation*}
    J_F=\{y\in I:Q_F^\infty\text{ fixes }T^+y\},\qquad
    D_+=\sum_F D'[J_F].
\end{equation*}
The group $Q_F^\infty$ is the stable derived term. For a given word and its destination use the literal comparison over that prescribed move, before testing the selected zeros. In particular the top kernel $T$ is still available there.
\end{definition}

Here is the cost of obtaining the branch actions. Write $\cS=Q/Z(Q)$, a direct product of simple groups $S_i$, and let $f$ be their number. Under conjugation by $C$, the index of the preimage of $\Inn(\cS)$ is at most
\begin{equation*}
              f!\prod_i |\Out(S_i)|.
\end{equation*}
Its logarithm is at most $\poly_a(x)\log(2+k)$ by Lemma~\ref{lem:basics-classical-outer} and Proposition~\ref{thm:basics-residual-residual}. Indeed $f$ is polynomial in $x$ and $\log\mu(S_i)=O_a(k)$. An automorphism inducing identity on $\cS$ is identity on $Q$, as its discrepancy is a homomorphism from the perfect group $Q$ to its center. Thus in the subgroup for a branch the conjugations on $Q$ are inner.

We can implement the split using just the conjugacy lists in Proposition~\ref{thm:basics-residual-residual}. Project those for the factors at $p$ to $\cS$ and discard duplicates. Their elements generate $\cS$, so a permutation on them determines the whole induced automorphism. Generate the subgroup of inner permutations by the projected generators of $R$. Test membership there and traverse its cosets in the attained action of $C$, retaining actual representatives. A word in the inner generators recovers the acting element of $\cS$ and hence its chart actions. This gives the stated branches and their generators in $2^{\poly_a(x)k}$ times a polynomial in the input.

The branch restriction uses only the original compact projection. It leaves $R\times1$ in the top subgroup, since $R$ acts by inners. Its preimage contains $T$ and $T^+$ and hence also $B$, $V$ and $A_0$. The row spaces in Definition~\ref{def:literal-field-entrance} are unchanged. In particular we keep the original $Q$ and its charts in this procedure.

Suppose next that all the classes are fixed. We use an actual position as selector. The sublist at that position measures the effect of fixing some of the maps in its address.

\begin{definition}\label{def:literal-field-augmented}
For each bare active address $\xi\in I$, its pin $\xi^*$ retains that address with its indicated paths, every required stationary whole path map and the linear map at each affine step of characteristic different from $p$ before its child. The bare address supplies the actual children and its original qualifiers. In characteristic $p$ retain the child. There is no additional requirement fixing the linear matrix in that characteristic.

A marking at an address can be represented by actual transports of the indicated maps from specified source copies. Motion at the destination composes on the left. Its stabilizer fixes the bare data and is identity on those marked maps. Use
\begin{equation*}
    L_\xi^+=(T^+)_{\xi^*},\quad e_k=\lfloor c^\star_a\alpha^2 k\rfloor,
    \quad J_\xi^+=\{y\in I: |T^+y|\Ge 2^{e_k}|L_\xi^+ y|\},\quad D_+=\sum_{\xi\in I}D'[J_\xi^+].
\end{equation*}
Choose $c^\star_a>0$ to be a sufficiently small fixed rational. We compute $e_k$ exactly, using the dyadic $\alpha$ of our parameter choice. Thus the star $J_\xi^+$ consists of slots whose orbit size drops by a factor at least $2^{e_k}$ when the marked address is fixed. The calculation uses the whole $T^+$ and the original pin. A refinement used to prove a comparison of pair actions does not replace $L_\xi^+$ in this criterion.

At a child with prescribed bare move $\xi\to\xi^\prime$ retain the indicated stationary whole maps as additional higher coordinates. Use the whole old $\sigma$, including the actual source and destination of the anchor, as common movement. Each linear reading in a characteristic different from $p$ is called an \emph{opposite} linear reading. These readings are determined by the prescribed bare move and the higher coordinates. A newly selected subset is a literal call on its entering maps. It does not retain any proof-only refinement of the pin.
\end{definition}

There are two different uses of a pin here. The stabilizer $L_\xi^+$ in the numerical test fixes all the stipulated readings at their initial values. In the comparison we prescribe the bare move. The transports of the stationary maps can vary and are retained as whole maps while we test the selected sublist. Their values are shared with the prescribed reference.

For example, let $U=T^+$ and $L=L_\xi^+$. Orbit-stabilizer gives
\begin{equation*}
             \frac{|Uy|}{|Ly|}
                 =\frac{[U:L]}{[U_y:U_y\cap L]}.
\end{equation*}
Even a very large index $[U:L]$ gives no decrease at $y$ when $U_y$ realizes all the pin images. Conversely, if $U_y\Le L$, the full index is gained. Both indices in the ratio refer to the original action, although we shall also use other actions to estimate it.

\begin{lemma}\label{lem:literal-field-pins}
The subset prescriptions are equivariant in the given domains. At each child the added pin transports are determined by the stipulated $\sigma$, and the kernel at $\sigma=1$ is still $B$ in the literal entering comparison. In an augmented child, with the bare move fixed, the extra stationary maps and the original top suffice as higher coordinates. Both kinds of subset tests can be formed on actual generators without enumerating whole alphabet maps.
\end{lemma}

\begin{proof}
An inner action uses the identified element modulo the center of $Q$. Its action on the projective points and duals is independent of central scalar choices, and the even symplectic group has trivial center in the natural action. Conjugating a word stabilizer conjugates its stable derived group. The $T^+$-classes are transported because $T^+$ is normal. Thus the word and its selected slots are equivariant inside the branch. Its prescription belongs to the top, already included in $\sigma$.

An augmented pin uses actual shared paths. At fixed source and destination, read them in ancestor order. At a stationary step the actual map is the stipulated projection on its original alphabet. At a synchronized affine step the linear part is given by the top and the preceding data. With one real child image the whole shift follows. Let $a,a'$ be the displayed source and target tags and $I_0$ the old orbit of parents. In the original interpretation the higher prescription of Lemma~\ref{lem:interfaces-paths-paths} gives
\begin{equation*}
    L=(a')^{-1}\ell_{g,I_0,j}a.
\end{equation*}
A second role of the current slot follows the same rule on its designated path. An immediate sibling is moved through the higher action. Use the coefficient and incidence conditions of Lemma~\ref{lem:literal-state-coefficients}.

Consequently the opposite linear parts are functions of the retained higher coordinates and the prescribed bare move. At an actual fixed role they are homomorphisms after the preceding readings are fixed. We do not append free linear choices to the stationary domain.

The stabilizer of the indicated whole maps at a fixed $\xi$ is independent of the initial chart bijections used for the marking. A genuine transport conjugates it to the corresponding subgroup at $\xi'$. This gives equivariance of the ratio criterion. Both kinds of pin are determined by $\sigma$ and $B$ fixes them. The entering child uses the literal envelope without any new ordered conditions, at the prescribed move. On a homogeneous side let $P$ be its group and $\zeta$ the indicated pin. Then
\begin{equation*}
    \ker(\sigma|_P)=B\cap P=B,
\end{equation*}
since every element of $B$ fixes $\zeta$ with all its indicated readings. Thus $B$ is its full kernel over the old $\sigma$. This assertion is made before its own zero test.

Compute the stabilizers by orbit and kernel operations on the actual covered group. For a word take successive letter stabilizers in $\cR$. The result maps onto $Q_F$. Take commutator subgroups until the order no longer changes. Images commute with taking the derived subgroup, so the resulting group maps onto $Q_F^\infty$ and gives its action on the $T^+$-classes. The number of strict steps is bounded by the log order of the entered group. At an augmented anchor use the bare stabilizer and then the designated whole-map kernels at fixed positions, including linear kernels as in Proposition~\ref{thm:basics-groups-operations}. The two orbit sizes in the criterion are computed on the original positions. There is no loop over all affine matrices or all stationary permutations.
\end{proof}

For either kind of selector we can now compute the corresponding subspace of $D'$ by solving linear equations. Indeed $d|_B$ is additive. Take the displacements of its generators, restrict to the selected positions and compute their annihilator. Extend its rows by zero to the other positions. Taking the span over the selectors gives exactly $D_+$. In the moving case we can test whether $D_+=D'$ by comparing dimensions.
\fi

\section{Reading a condition from an earlier comparison}\label{sec:entrance-representation}
\ifoutline\else

A selector in a comparison completed long ago was chosen in the groups available then. Later we may have to measure the action of a subgroup on the resulting equations. The subgroup can move the copies carrying those equations. We specify which old actions we may still use. An exterior here is the \emph{joint} system of all readings through which a comparison participates in subsequent operations.

From now on in the literal input, all field choices in an earlier history use the rule of this chapter. In the moving case we use Definition~\ref{def:literal-field-marked} at the length allowance for that original height. In the stationary case we use Definition~\ref{def:literal-field-augmented}. A general word transported by the top could use its second coordinate. Our marked words always use only the compact coordinate.

\begin{proposition}\label{prop:literal-field-representation}
At every entered comparison with the preceding operations completed, one can keep a joint representation of the public and earlier data with the following properties. It can be used on either homogeneous side and in the original system when a later comparison uses an earlier field calculation.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Its joint public image agrees with the literal envelope. For the true group the corresponding image agrees separately. Public data here include $\nu,\sigma$, all active occurrences with their true paths and indicated local maps, all exterior maps still used, and the actual pair $(m,d)$. The joint public images still agree on restricting to top or shared identity, to the preimages of $R\times1$ or $Z\times1$, and to the indicated pin stabilizers. The private kernels can differ.
\item At an earlier completed family of marked choices one can use an entire pre-zero system with the affine displacements modulo its whole private images. An earlier completed augmented family keeps its actual literal children with their original selected zero equations. Ordered affine conditions omitted in the envelope stay on their original true reference for their separate computation.
\item Each attached copy of an earlier comparison retains the common original compact value. An older marked letter is transported through that same value in the chart of the branch where it was used. A previous additional higher motion is retained as specified readings on its actual attachment. At compact identity the old marked letters are fixed, even when their physical attachments move. All necessary earlier projections use the actual earlier preimages, including each prescribed antecedent action.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Common restrictions.} Start on the original synchronized letters. Keep the actual top and all designated readings by Proposition~\ref{prop:literal-state-boundary}. At each new product make the exterior include every observation used subsequently. In particular, before the common motion has been attained, each immediate child has its own exterior value for the as yet separate readings. Give the designated old observations on the reference to their true projection, retaining their placeholders and successively attained domains even in the presentation where the ordered point tests are omitted.

Substitution of a completed child with identical entire exterior image is valid by Lemma~\ref{lem:interfaces-products-independence}. It survives a later test on that exterior, and then another projection or product. Iterate in creation order. Include the current raw slot operands and original action, so that the projected pair $(m,d)$ is unchanged. Every inverse image or prescribed equality in the assertion is a restriction on this one joint image.

For example let $H_1,H_2$ be the envelope and a replacement, and write $\Phi_i:H_i\to U$ for the joint projection, with the same attained image $U$. For any subgroup $U_0\Le U$ and an observation $\psi$ on $U$,
\begin{equation*}
    (\psi\Phi_1)(\Phi_1^{-1}U_0)=\psi(U_0)
                     =(\psi\Phi_2)(\Phi_2^{-1}U_0).
\end{equation*}
To measure a second orbit with a pin at the first position, take $U_0$ to be the subgroup giving identity on the first decorated reading and use the second action for $\psi$. The same reasoning applies on the true system after its predecessor conditions, without equating the true and envelope joint images.

\textup{(2)}\enspace \emph{Two kinds of completion.} Use Lemma~\ref{lem:interfaces-products-suffix} at a completed prefix. At a prescribed common exterior the successful family requires its actual earlier conditions and one lift per eligible choice, each lift satisfying the whole selected zero test. The marked comparisons in Definition~\ref{def:literal-field-marked} use the same pre-zero input with their label prescribed by the exterior. They have no other private pin.

Fix the data specifying one such input and its attachment to the exterior. Lemma~\ref{lem:interfaces-products-eliminate} and Lemma~\ref{lem:interfaces-products-private} permit one arbitrary pre-zero lift with all the corresponding projected affine equations. Its private kernel is taken on all exterior data. If the attachment includes several systems tied at birth, keep the joint system. Distinct conditions before zero give distinct types. All copies in a transported family keep their actual attachment action.

The explicit comparison of a selected subset may itself have used restricted subproblems. Only its original exact selected zero test and original preimages are returned. An uncompleted comparison carries no certificate from an unfinished subset test. For an earlier augmented family the children with their actual $J_\xi^+$ and the corresponding whole tests remain. The old anchors are transported across attachments. No new star is defined by applying a later subgroup to their old slots.

Thus at a marked completion every map of the envelope already has the required earlier whole boundary, including the existence of compatible lifts. The existence follows from the retained product. It need not follow from any list of its separate single and pair projections. The ordered tests on the one true reference use Proposition~\ref{prop:literal-state-boundary} on their original observations. The extra pre-zero origins in this representation do not enter their ordered calculation.

\textup{(3)}\enspace \emph{The transported coordinates.} At each prefix the attained higher action is common before the longer motions are identified. It includes the same value in $C_{\mathrm{in}}$ on all the references. A restriction, adding a projected pin, or taking an earlier preimage leaves this common coordinate unchanged.

At an older marked comparison the controlling quotient and natural alphabet are those of the compact projection in the corresponding branch. They are read from the common compact value, including a transport of the original branch charts when needed. At identity that value gives the identity letter move. Older word choices are never fresh independent permutations on the copies.

A temporary split on outer actions is closed only after the zero equations and true preimages on the entering comparison have been returned. It therefore introduces no new outer label on a later literal problem. Within an open split the actual branch designation is still present.

Any projection used while the original problem is open retains its higher coordinates or the very observations giving them, as in Proposition~\ref{prop:literal-state-boundary}. For a later compatible computation take the preimage over these projections while all required readings are present. The system of the earlier comparison before its zeros, the selection there and its actual top are thereby available on their original domains.
\end{proof}
\fi

\section{Rank, field size and the length of a word}\label{sec:entrance-rank}
\ifoutline\else

We next estimate the sizes of the sets just introduced. The height used here comes from the original literal input. In particular its bound is $O_a(\sqrt x)$, although the generated comparison of Corollary~\ref{cor:literal-state-medium} allowed $O_a(x)$. In the numerical estimates $d$ denotes a dimension.

\begin{lemma}\label{lem:literal-field-rank}
Let $H=O_a(\sqrt x)$ bound the height of the original frozen family. In the comparison of Definition~\ref{def:literal-field-entrance} the following are estimates on one family at a time. For a union of higher alphabets or a union of several families use the live-domain conditions of Lemma~\ref{lem:literal-state-retained}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The number of active unreplicated positions is $2^{O_a(k)}$. In particular the log orbit of each such position under the entire entering group or a later permitted subgroup is $O_a(k)$. The log dimensions $\log(2+\dim\cM)$ and those of all original affine grade subquotients are $O_a(k)$.
\item A heavy factor, at its actual entrance, has natural matrix dimension $d$ and matrix field of order $q$ with
\begin{equation*}
    d\log q=O_a(k),\qquad d^2\log q>C_{\mathrm{test}}\alpha^2 k^2.
\end{equation*}
Thus $z=\log(2q)=O_a(x)$, $d=\Omega_a(k/x)$, and at any rank $h\Ge d/4$
\begin{equation*}
    w=1+\frac{k}{h\log q}=O_a(\sqrt{x/z}),\qquad
    (1+H)w=O_a(x/\sqrt z).
\end{equation*}
Every individual earlier marker alphabet, including its transported type, has log size $O_a(k)$.
\item Conditional on the preceding actual bare attachments of a copied system, a fresh active role there has at most $2^{O_a(k)}$ destinations. This bound also applies to the bounded original operands at one local test, with all their indicated maps as readings. The count is of bare destinations, even when whole maps are recorded at them. The unselected pre-zero system at a completed marked attachment uses these bounds before any of its word values is fixed.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One active family.} By Lemma~\ref{lem:interfaces-paths-cost} the frozen paths and genuine direction covectors have retained degree. The active roles, their pairs, and all displayed coefficient lists have the required bound by Lemma~\ref{lem:literal-state-retained}. A grade from a chief factor has dimension at most the log order of the actual terminal tuple group at shared identity, at most a fixed power of the endpoint degrees.

A shift evaluation has one scalar per indicated covector. Passing to subquotients and affine fibers in Proposition~\ref{prop:literal-affine-affine-return} cannot increase dimension. A direct sum over the active retained list gives the estimate. Part 1 of Lemma~\ref{lem:literal-state-retained} bounds one such list using the original family alone.

Its argument involves no count of the live prescribed positions in all the higher alphabets or the number of older families still present. Thus the one-family estimates here hold already along an initial segment of subset calls before bounding that number. Orbit size is at most the original number of available positions, regardless of the number of projections of the maps at those positions.

\textup{(2)}\enspace \emph{One factor.} Apply Lemma~\ref{lem:basics-residual-large} in the compact action to obtain the degree bound, using the actual matrix field for all types. The order of the full linear group is less than $q^{d^2}$. The two inequalities give
\begin{equation*}
    \log q=\frac{(d\log q)^2}{d^2\log q}=O_a(x),\qquad
    d=\frac{d^2\log q}{d\log q}=\Omega_a(k/x).
\end{equation*}
Multiplying the lower bound on $d^2\log q$ by $\log q$ gives $h\log q=\Omega_a(k\sqrt{z/x})$. Since $z=O_a(x)$ this gives the two bounds as stated. Each individual projective or dual alphabet has size at most $q^d$. In even symplectic type two quadratic refinements differ by a form with polar form zero. In a fixed basis $v_j$ such a difference $P$ has the form $P(\sum_j a_jv_j)=\sum_j a_j^2P(v_j)$. There are at most $q^d$ choices. The factor count is polynomial in $x$ by Proposition~\ref{thm:basics-residual-residual}. This also proves the single-letter estimates for a stored older alphabet, using its own degree bound at birth.

\textup{(3)}\enspace \emph{Actual bare data.} A position specifies a path endpoint with its ancestors and a bounded number of additional qualifiers or endpoints by Lemma~\ref{lem:literal-state-retained}. A stationary map uses its own alphabet. At a synchronized affine step needing a separate child the source and destination of one actual child suffice. Even if the intervening affine children on one path are listed, their direction log sizes sum to $O_a(k)$ by Lemma~\ref{lem:interfaces-paths-commutant}. The same estimate holds with the tag factors.

An additional opposite linear reading at a prescribed parent adds no independently moving child. A required qualifier at a stationary action is determined after fixing its actual whole map. A qualifier through the higher action is fixed at top identity. The packet occurrences and incidence names follow Lemma~\ref{lem:literal-state-coefficients}. Thus no unrestricted point stabilizer in a new auxiliary permutation group becomes a decorated role.

An original bounded clause is a bounded collection of such descriptors. For a long addressed input it is the actual tuple position with its individual links as in Definition~\ref{def:interfaces-model-entry}. New tests of a shared map compare its real displayed positions. A copy that still has a prescribed position has one destination for that position conditional on its attachment. An immediate released sibling has one retained label. An old whole-map reading is evaluated at its original address and is never indexed by its possible values.

In the marked replacement of Proposition~\ref{prop:literal-field-representation} the pre-zero comparison is independent of which of its available words supplies the slot selector. After forgetting that word the bare action still exists on all the original positions of this comparison. The stipulated incidence merely selects uses of its records. Thus the preceding bounds on the bare actions hold before fixing a word. The same estimates hold on transported data or on restricting to a subgroup, by using the original lists.
\end{proof}

\begin{lemma}\label{lem:literal-field-supply}
The initial normalized presentation bounds and tag choices admit a common allowance $E_0$ with $\log(2+E_0)=O_a(x^4)$. The same bound accommodates the following numerical populations and fixed powers and products thereof. At $z=\log(2q)$ use $M=(1+H)w$ of Lemma~\ref{lem:literal-field-rank}.
\begin{itemize}[leftmargin=1.8em]
\item Matrices on at most $O_a((1+M)^3)$ by $O_a(1+M)$ entries over the field of order $q$.
\item A population $b_\circ^{O_a(1+H)}$ with $\log(2+b_\circ)=O_a(x^2)$.
\end{itemize}
This allowance counts initial numerical data. The positions of an orbit and long ordered lists from a previous calculation have their own bounds.
\end{lemma}

\begin{proof}
Definition~\ref{def:interfaces-model-entry} and Lemma~\ref{lem:interfaces-model-low-cover} bound the initial log degree and log length coefficients and the lengths of supplied words by $O_a(2^{x^4})$. For the tag groups $M_i$ along any one path, Lemma~\ref{lem:interfaces-paths-commutant} gives $\sum_i\log|M_i|=O_a(u^{-2})$. In fixed charts their actions have the form $a\mapsto\ell a L^{-1}$, a conjugation and a translation in the tag group.

A group of order $m$ can be generated by at most $\log m$ elements by successive strict extensions. Thus its automorphism group has log order at most $(\log m)^2$. Even counting all those possibilities gives a total logarithm $O_a(u^{-2}+u^{-4})$. This is $O_a(x^2)$ on the original literal path. The separate fine calculation has $u=1/x$ and a bound $O_a(x^4)$.

The field matrix count has logarithm bounded by a constant multiple of
\begin{equation*}
              (1+M)^4 z=O_a\bigl((x/\sqrt z)^4 z\bigr)
                        =O_a(x^4/z).
\end{equation*}
Here $z\Ge 1$. The coupled estimate for $M$ and $z$ avoids losing a factor $x$ by using $M=O_a(x)$ and $z=O_a(x)$ separately. This includes a measurement over a prime field when $q=p$. The last population has logarithm $O_a(x^{5/2})$. Taking fixed products and powers, sums of at most $2^{O_a(x^4)}$ such quantities and maxima preserves the required log bound.
\end{proof}
\fi

\section{What remains to be proved about the equations}\label{sec:entrance-field-output}
\ifoutline\else

At a pure translation, Lemma~\ref{lem:interfaces-products-eliminate} gives the exact sequence
\begin{equation*}
      0\longrightarrow D'/D_+\longrightarrow D/D_+
                     \longrightarrow D/D'\longrightarrow 0.
\end{equation*}
The first term measures the tests in the envelope that the chosen subsets have missed. The term $D/D'$ measures the difference between working over the envelope and working over the true reference. We will have to control both of them for the same action of the testing group. In particular an argument giving row generation $D_+=D'$ only removes the first term.

\begin{definition}\label{def:literal-field-field-output}
The \emph{field output} consists of the following requirements on the actual histories of Definition~\ref{def:literal-state-history}, before the new zeros and for later uses of those histories. Use a fixed original height cap $H_*=O_a(\sqrt x)$ including the indicated padding. For positive integer constants $A_0^{\mathrm{len}},A_1^{\mathrm{len}}$ independent of $x,k$, use
\begin{equation*}
    Y_x=\lceil\sqrt{x^7}\rceil,\qquad
    \ell_s=A_0^{\mathrm{len}} x^4
                 + A_1^{\mathrm{len}}(H_*-s)Y_x,\qquad B_s=2^{\ell_s}.
\end{equation*}
Use both homogeneous sides and the actual transported restrictions for the cross. The assertions are required at the common floor $\log k\Ge c_*x^4$ with $c_*$ chosen after the constants. We index the length allowance $B_s$ by the original shared height. A decrease of the height by one increases its log allowance by $A_1^{\mathrm{len}}Y_x$. We require the following conclusions.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Subsets.} Use Lemma~\ref{lem:literal-field-detector}. For $R=1$ take $D_+=0$, with no subset comparison. In the moving case the split of Definition~\ref{def:literal-field-marked} preserves the stated pre-zero kernels, and its full lists of length through $B_s$ give $D_+=D'$ in every branch.

In the stationary case use the actual sets $J_\xi^+$ of Definition~\ref{def:literal-field-augmented} and the sum $D_+$ of the spaces $D'[J_\xi^+]$. The entire selected sublist of one selector uses one literal lift. It is enough to compute these subsets and their supported annihilators on the original groups. The analytic lifts used to prove the conclusions need not be enumerated.
\item \emph{Continuations.} Each subset comparison is on the original literal system with the stipulated selector and its genuine pins, retaining the old shared movement and top. The same-height chain of nonempty successive selections before the new zeros has length $O_a(\alpha^{-2})$.

The local index and prefix count has logarithm $O_a(k(1+B_s))$, with an additional outer log count $\poly_a(x)\log(2+k)$ in the moving case. Apart from the stated comparisons, the operations at one such entrance have cost at most $2^{\poly_a(2+x+B_0)k\log(2+k)}$ times a fixed polynomial in its explicit input.
\item \emph{Ordered and stationary directions.} At a pure entrance the affine return uses the dual $D/D_+$ computed with the original $D,D'$ and the original selected sum. Its submodule $D'/D_+$ is zero in the moving case. In the stationary case require the support bound $B_s$ on this submodule at this entrance and in each compatible later test of part 4 on this same quotient.

For $R=1$ no heavy defining-$p$ factor occurs in a further compact restriction at the same cut. In all cases require the ordered support bound $B_0$ for $D/D'$, also in the packet of Proposition~\ref{prop:literal-packets-coprime} using the original $D'$ of that packet. The required conclusion on the combined direction and all its tested restrictions and subquotients is Definition~\ref{def:interfaces-contracts-support} with bound $B_0$.
\item \emph{Common lifts.} In the compact projection of the subgroup under test take each heavy defining-$p$ factor in turn. Choose a block $\SL_h(q)$ over the actual matrix field with $h\Ge d/4$ axes or pairs and the required spare, and take $\SL_h(p)$ on these same axes. In the actual preserving preimage choose a lift of the field group and inside it a lift of the prime group.

Pair the linear action of the prime lift on the returned dual with its projection to $\SL_h(p)$. The kernel over $\SL_h(p)$ in that paired image must be a $p$-group. In a pure translation use one simultaneous lift of the cycle group of Definition~\ref{def:interfaces-contracts-support} on $D/D_+$, with its induced actions on $D'/D_+$ and $D/D'$ in Lemma~\ref{lem:interfaces-products-eliminate}. The coprime packet uses just its original $D/D'$. At an earlier true reference use the preimage through its own predecessors. At a completed product use the whole retained exterior. No hypothesis asserts that an arbitrary prechosen lift of a prime-only chart extends to the full field.
\end{enumerate}
All support statements concern directions at their original grades or on their actual restrictions. In particular the pure and coprime-packet occurrences of $D'$ cannot be interchanged. This contract is separate from the algorithm computing an affine answer using that support.
\end{definition}

The length convention explains one use of the fourth power. Each of $O_a(\sqrt x)$ decreases in height can add $O_a(x^{7/2})$ to $\log B_s$. With the initial allowance of Lemma~\ref{lem:literal-field-supply} this gives
\begin{equation*}
          \log B_0=O_a(x^4).
\end{equation*}
A sufficiently large $c_*$ in $\log k\Ge c_*x^4$ can therefore make any prescribed fixed power of $B_0$ smaller than $k$. The choice $x\asymp(\log k)^{1/4}$ will be possible if the remaining operations respect these bounds. We turn first to the information available from comparisons completed before the current one.
\fi
\space%
\fi

\ifnum\LastChapter>28
\chapter{The tree of earlier comparisons}\label{ch:tree}
\ifoutline\else
Suppose a comparison at height $r$ uses a word of length $b$. The calculation visits the successive prefixes of the word and may use many witnesses below each prefix. If we kept these calculations in a chain, a later use of the last witness could have depth $b$. In our application even $\log b$ can be of order $x^4$. Once all the required exterior maps at a prefix have been matched, one edge from that exterior to the witness will suffice to carry the complete word.

There is a second problem. Two old comparisons can use the same whole permutation. We must force agreement on that permutation, yet later we want each equation to use only readings found along one path in a tree. We shall display the permutation where the two comparisons separate, with a connection to this one value from each comparison.

We work with the original positions and witnesses, before taking the orbits of a Hall subgroup. We call this the \emph{physical presentation}. The construction uses the boundary and the two kinds of older comparisons of \citet[Appendices~N.1--N.6 and~O.6]{HJSub26}. We will need a bound for the depth at which each old word is used, in terms of the difference of two heights. We will also bound the orbit of each new position before requiring that any earlier word have a particular value. The results are collected in Theorem~\ref{thm:literal-physical-placement}.
\fi

\section{Which witnesses have to be kept?}\label{sec:literal-physical}
\ifoutline\else

The tree describes the data needed at one field comparison. Its paths are paths of attachments of comparisons. Within one comparison the positions can themselves have ancestor paths in the original forest of Chapter~\ref{ch:readings}. We use the address of a position to keep that second kind of path.

\begin{definition}\label{def:literal-physical-placement}
Fix the current coefficient prime $p$. Use one of the presentations of Proposition~\ref{prop:literal-field-representation} before merging the new equations. Write $\widehat\Gamma$ for its actual homogeneous acting group, using the envelope for the literal tests. The same construction applies separately to the true group. An earlier condition means the condition in its own comparison when imposed. An earlier ordered point test omitted on the designated reference will be treated separately on its own predecessor domain. It supplies no predicate for the present recognition of the envelope.

A \emph{block} records the data at one entered reference or one part of a product at which a new attachment is needed. It has a path of actual bare addresses $t$, consisting of its entry data and all preceding entry data with the incidence between them. The root has a dummy address. An incoming step may use a dummy address if no additional position is needed.

A fresh point at this block includes $t$ and its own bare data. It has projections to these earlier bare entries. For each child a designated fresh point at the parent gives the next address. Block types and complete ordered selectors are kept separately. The actual admissible address and selector combinations are retained.

A \emph{reading} gives the destination at a specified position and the required value there, as in Definition~\ref{def:interfaces-model-reading}. At a stationary alphabet this value may be its whole map. At an affine alphabet it can include a prescribed linear transport and a real designated child. A reading of a whole path can use successive observations at its ancestors.

A \emph{principal record} is a bare position for such a reading, together with the designated observation to be read there. A predicate on a bounded list of principal records uses the complete readings on that list. One equality of two whole values is one such predicate even when the alphabets are large.

Give each block its own displayed variables. A use of an earlier variable on the same path denotes that very variable. If a value is read afresh in a child, include equality with the displayed value wherever they must agree. Pass agreement between different children through the parent variables. For example, to make maps $z_j,z_k$ in two children agree on an alphabet, display $z$ at their parent and use the two tests $z_j=z$ and $z_k=z$ on the respective paths. If a joint constraint requires more information, expose that information at the parent or keep the children tied in one comparison as in Definition~\ref{def:interfaces-products-exterior}.

A completed earlier marked test has a pre-zero system as in Definition~\ref{def:interfaces-products-prezero}. Its word $F$ is a selector on that system. When a separate copy is needed for the zero condition, its attachment retains the original bare data and the word.

A \emph{component} specifies which group element supplies the readings on that part of the tree. One element on a product already has its separate coordinates on the children. The root has one such element. If the earlier test has the present characteristic, entering its copy may start a new component. Its element can differ by left multiplication by an element of the private kernel at the destination. In a different characteristic we will use the same component for the test with the origins of Lemma~\ref{lem:interfaces-hall-origins}, under the hypotheses there. An augmented child keeps its original literal equations and also stays on the same component.
\end{definition}

Recall that a completed child can have many witnesses. From that child we will keep its exterior and the original conditions on its witnesses. In particular a prefix can be open in the sense of Chapter~\ref{ch:prefix}, even though every immediate child already has its complete answer. We write $P_F(e)$ for the fiber before the zero test for $F$ at the given exterior $e$.

\begin{lemma}\label{lem:literal-physical-suffixes}
A completed prefix of a marked comparison at shared height $r$ can be represented, over its complete exterior $e$, by all the predicates on $e$, any original required pre-zero existence, and
\begin{equation*}
    \bigwedge_{F\ \mathrm{eligible}}
          \bigl(\exists\, b_F\in P_F(e)\quad d_F(b_F)=0\bigr).
\end{equation*}
Eligibility refers to full words at this prefix, and the fiber includes the indicated word move. For a prefix open only through $a<r$ the same formula applies to each completed immediate child with its own exterior $e_j$. There are analogous direct presentations of completed augmented families and ordinary prefix products. In a packet with a separate $v_i$, two successive products can be needed.
\end{lemma}

\begin{proof}
At a leaf retain the exact returned condition on its entering system, including every earlier test and a single lift for its selected slots. At an internal completed prefix every common map in the exterior has been imposed. Fix that exterior. Each child has its indicated destination and its own full fiber. The product formula of Lemma~\ref{lem:interfaces-products-independence} applies.

Substituting the formula for each child gives precisely the asserted conjunction, as in Lemma~\ref{lem:interfaces-products-suffix}. Each word ending at the prefix also keeps its test. A node without an eligible word retains any actual pre-zero existence required there. In a marked comparison the higher coordinate of a word is determined by $e$ by Lemma~\ref{lem:literal-field-pins}. It does not cut out independent choices of interior coordinates in $P_F(e)$.

In this substitution an internal reference that was only another copy of the same entering system over $e$ contributes the same pre-zero existence. It is enough to require it once over that whole $e$. Once the common movement is imposed, a restriction used only to implement it adds no predicate.

In fact the lifts over $e$ just described satisfy the higher prescriptions and all the next-map equations. Conversely a successful prefix restricts to exactly these lifts. Any genuinely different reference data or additional common variables stay in the exterior or in their own stated systems.

At an open prefix keep the reference, every separate value $e_j$ of a completed child and all equalities already imposed. In particular the next readings, still allowed to differ between the sibling and the reference, are part of these variables. Substitute the completed formulas only below those exteriors. For example, suppose that appending one letter $j$ already finishes a word. The child for $j$ has a selected zero witness over its own $e_j$.
The next-map comparison at height $a<r$ reads the child's next map from $e_j$, since $a+1\Le r$. It does not ask for a fresh reading of a private zero witness. Earlier ordered observations are on the designated reference. This remains true when narrowing the pair of next maps. An open comparison therefore has one immediate sibling level, with complete descendant indices below it. There is no need to reproduce the sequence of all the intermediate prefix tables as a chain of new references.

For an augmented comparison use the same argument on the full bare anchor addresses. Each whole surviving child is the original literal comparison with the test on its original $J_\xi^+$. No averaging or pre-zero replacement of the augmented test is made. An ordinary index is a bounded list of genuine positions and qualifiers, and its completed comparisons can likewise be kept directly at their full indices.

For Proposition~\ref{prop:literal-packets-coprime} the product over incidences at $i$ has common $(\sigma,v_i)$, whereas the product over all $i$ has common $\sigma$ with each $v_i$ still present at its own attachment. Apply the rule separately at those two products. Collapsing the first exterior to $\sigma$ would lose the common local map.
\end{proof}

For example take the three words $F_1=wb$, $F_2=wbd$, $F_3=wce$ from Figure~\ref{fig:prefix-tree}. We show just these three words and let each of $b,c,d,e$ stand for an ordered pair of a point and a dual point. In Figure~\ref{fig:tree-witnesses} the witnesses $\beta_1,\beta_2$ have to agree over $z_b$ while $\beta_3$ lies over $z_c$. At the left we have already matched the common part $z_{\Le a}$. We retain both child exteriors and the reference $z_0$ with its own continuation beyond $a$. At the right all their shared maps have been matched to the reference $z$. We can require the three witnesses directly over $z$. In this example each completed exterior has just the shared data, and each witness satisfies the zeros for its entire word.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    base/.style={minimum height=.61cm,minimum width=1.06cm,rounded corners=2pt,
                 inner sep=1.8pt,draw=Ink!56,fill=white},
    ext/.style={base,draw=Accent,fill=Accent!7},
    edge/.style={draw=Ink!68,semithick},
    tag/.style={fill=white,text=Accent,inner sep=1.5pt},
    head/.style={font=\small\bfseries,text=Ink}]
    \node[head] at (3.25,4.61) {Open at $w$};
    \node[ext] (root) at (3.25,3.66) {$z_{\Le a}$};
    \node[base] (ref) at (.25,2.13) {$z_0$};
    \draw[edge] (root) -- (ref);
    \node[ext] (eb) at (2.14,2.13) {$z_b$};
    \node[ext] (ec) at (5.46,2.13) {$z_c$};
    \draw[edge] (root) -- node[tag] {$b$} (eb) (root) -- node[tag] {$c$} (ec);
    \foreach \x/\i/\dest in {1/1/eb,3.28/2/eb,5.46/3/ec}{
       \node[base] (o\i) at (\x,.32) {$\beta_{\i}$};
       \draw[edge] (\dest) --node[tag] {$F_{\i}$} (o\i);
    }
    \draw[Ink!22] (7,-.15)--(7,4.85);
    \node[head] at (10.75,4.61) {Completed at $w$};
    \node[ext] (all) at (10.75,3.66) {$z$};
    \foreach \x/\i in {8.35/1,10.75/2,13.15/3}{
       \node[base] (f\i) at (\x,.32) {$\beta_{\i}$};
       \draw[edge] (all) -- node[tag] {$F_{\i}$} (f\i);
    }
\end{tikzpicture}

    \caption{The comparison at $w$ before and after completion. Each edge label $F_i$ denotes a full word.}
    \label{fig:tree-witnesses}
\end{figure}

After completion, Lemma~\ref{lem:interfaces-products-private} gives yet another way to keep the witnesses. When they have the same underlying system we allow one arbitrary lift of $z$ in that system, before imposing zeros. We keep all three projected equations. For each equation we can still pass to a separate lift giving its actual zeros. The next lemma specifies the freedom of doing this when the attachments themselves move.
\fi

\section{The group of private changes}\label{sec:tree-words}
\ifoutline\else

\begin{lemma}\label{lem:literal-physical-words}
For each earlier completed marked comparison that is still needed we can keep the following data on its pre-zero presentation. A type $i$ records the comparison before its zero tests, including its earlier predicates and its entire exterior, up to the prescribed transports.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The same original branch and its compact coordinate action on the marked alphabet, transported on all copies. At compact identity the selector values are fixed. At any given attachment the pre-zero system and its bare action exist before specifying the eligible full words there.
\item A transport-closed collection of independent pre-zero attachments of one type, with any coupled slots kept in one joint system. Its private group $K_i$ is the kernel fixing the entire exterior and every outside observation. It is normal in the full acting group preserving the collection. Its actions on the independent attachments at outside identity form the full product of their actual pre-zero kernels.
\item A selected displacement on this collection uses the actual eligible slots with all their earlier incidences. Its permitted translations are the \emph{joint} image of $K_i$ there. Every member of $K_i$ fixes the bare addresses and the displayed maps outside the collection, including all earlier data through which that collection was entered.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Keeping the original chart.} At birth the word is defined in a fixed branch of Definition~\ref{def:literal-field-marked}. Choose the actual transported coordinates there once. The action on the letters is through the original compact coordinate in that branch. A copy in a prefix calculation is a copy of this same system.

Until the enclosing comparison returns, its current smaller groups and its maps between copied occurrences are still maps of that comparison. Products first identify the higher coordinate, hence the compact value, before imposing any longer motion. At a true restriction or at a literal entrance the already specified chart conditions on these references remain in force.

It follows inductively that one can keep the names of all old marked letters in the initial coordinates of their own branch. In particular, transferring an attachment at compact identity does not require a new inner identification of the marked alphabet.

A temporary outer split is undone only after returning the complete original zero equations, when its internal marked product is discarded. It cannot put two differently chosen active branches of that split into the same later bare system. These facts also follow on taking the earlier joint preimages of Proposition~\ref{prop:literal-field-representation}.

By Lemma~\ref{lem:literal-physical-suffixes} the complete word at this attachment selects its slots in the unaltered pre-zero system. A word condition before zero only specifies its destination through the top. An earlier proper prefix still prescribed in the present comparison remains prescribed. At the currently exposed next letter the immediate sibling is a real bare label in the surrounding product.

All the completed suffixes below it use the same underlying pre-zero data at this indicated sibling. Thus one can take the entire unselected pre-zero domain at every attachment, prior to using a full selector. This also applies to a chain of old choices since the same construction is made before each old zero test.

\textup{(2)}\enspace \emph{Whole collections.} Keep one pre-zero lift at each actual attachment of the same earlier comparison by Lemma~\ref{lem:interfaces-products-private}. This is a lift in the comparison used just before the old zeros. For a marked choice that comparison used its literal reference. Use all its previous conditions. Take all transported copies of a given type together. Separate conditions in force before the respective zeros belong to the type.

Within a collection of this type the distinct copies have disjoint private interiors. Group together as one system any operands which had a common lift requirement when first tested. An exterior dependency on another component is kept in the exterior of both before taking this group.

Over identity of every outside coordinate the independent choices are now precisely the individual pre-zero kernels by Lemma~\ref{lem:interfaces-products-independence}. Each earlier projected equation survives all these choices since a private change translates the selected displacements by an element of the very denominator used there.

More precisely, if $a$ ranges over the independent attachments of type $i$ and $P_a(1)$ is the kernel of the full pre-zero comparison at $a$ over its exterior, restriction gives
\begin{equation*}
    K_i \ \simeq\ \prod_{a}P_a(1).
\end{equation*}
Injectivity uses identity on every outside observation. Surjectivity uses the full fibers over that identity. One can take the union of the transported attachments at a fixed occurrence of the construction in its chronological history. Conjugation transports the outside coordinates and pre-zero conditions, so preserves this kernel. For instance, a group interchanging two otherwise independent copies conjugates the kernel for just the first copy to that for the second. Only the product of these two kernels is then manifestly normal.

This formula is in the joint representation with its private choices still present. A further restriction by a condition on the outside data takes a full preimage, hence retains $K_i$. In a later measurement we first use this representation and only then intersect $K_i$ with the group under consideration. We do not infer that an arbitrary subgroup retains the full private image.

\textup{(3)}\enspace \emph{Selection.} Let $t$ range over the actual bare addresses of these attachments and let $f$ be the preceding sequence of selector values. Keep the actual relation of eligibility $(t,f,F)$, including any restrictions inherited from the earlier prefixes. The action on this relation is the bare transport of $t$ and the old compact action on the labels. There is no step replacing it by a Cartesian product. For one indicated choice, form the direct sum of the actual selected slot groups over the eligible attachments and restrict the original joint slot action to them.

An element of $K_i$ fixes the exteriors, so its action on these slots is a translation, one whole vector on each joint system. Conversely the available changes are the full image on these slots, by the product from part 2. This remains true when only some of the independent attachments have eligible occurrences. The identity on outside observations includes the earlier attachment names, their ancestors and every earlier shared reading. Thus changing by a private element at this step preserves them all.
\end{proof}

The prime for a new measurement is the current coefficient prime $p$. An affine step whose characteristic differed from the coefficient prime when we stored it may now be in characteristic $p$. We give the two estimates at that original step. We shall use them to say which whole maps can be read at a block.

\begin{lemma}\label{lem:literal-physical-old-affine}
At an original affine parent in characteristic $r$, use its primitive chart $V\rtimes C_1$ and image $V\rtimes M_0$ of the original kernel stabilizer from Lemma~\ref{lem:interfaces-paths-primitive}. The following hold at its actual stabilizer with the indicated preceding data.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At a later field of characteristic $p\ne r$ its linear image has the valuation bound of Lemma~\ref{lem:literal-state-vertical}.
\item If $r=p$, the action by conjugation on $M_0$ has log order $O_a(x^2)$ in the literal calculation. An element of $p$-power order fixing the original whole entrance top and acting trivially by this conjugation has trivial linear image. A real occupied child then determines its affine shift.
\end{enumerate}
These assertions apply in particular to an earlier linear map retained when its characteristic was different from the then current coefficient prime.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Different characteristics.} The original direction has $d\log r=O_a(k)$ by Lemma~\ref{lem:interfaces-paths-commutant}. By Lemma~\ref{lem:literal-state-vertical} the $p$-part of the order of $\GL_d(r)$ has logarithm $O(d\log r)$. This bounds the corresponding logarithm on the actual subgroup.

\textup{(2)}\enspace \emph{Coinciding characteristics.} The linear stabilizer normalizes $M_0$. By Lemma~\ref{lem:interfaces-paths-commutant}, $\log|M_0|=O_a(\alpha^{-2})=O_a(x)$. The generating-set bound in the proof of Lemma~\ref{lem:literal-field-supply} gives
\begin{equation*}
    \log|\Aut(M_0)|\Le(\log|M_0|)^2=O_a(x^2).
\end{equation*}
The small action is the homomorphism on the actual stabilizer of the original parent sending its linear part $L$ to $(u\mapsto LuL^{-1})$ on $M_0$. An element fixing the original full top belongs to the original normal kernel there, so its linear part lies in $M_0$. In the kernel of the conjugation action it lies in $Z(M_0)$. The characteristic $p$-subgroup $O_p(Z(M_0))$ is normal in $C_1$. It is trivial since $C_1$ is irreducible on its faithful characteristic-$p$ module. Indeed the fixed space of a normal $p$-subgroup is nonzero and $C_1$-invariant. Thus a $p$-element of that center is identity.

The actual shift is $v'-L v$ at one occupied child $v\mapsto v'$. In the displayed interpretation the tag equation of Lemma~\ref{lem:interfaces-paths-paths} gives the corresponding old linear part as well. This reasoning first uses the small conjugation action and then the $p$-power order and original top identity of the specified element. It gives no exclusion by order for the full same-characteristic linear image.
\end{proof}
\fi

\section{How many records does one test use?}\label{sec:tree-public}
\ifoutline\else

A whole map can contribute to many predicates. We shall bound the number of principal records used together in any one of them. We begin with the connections. If a map on a path is required by a hundred descendants it contributes a connection at each of these uses, all with the original map.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:literal-physical-public}
At every product one can display each required exterior reading at its parent, including its true destination, with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item All readings used together outside a complete child are displayed jointly. Every test is local to a block and its path. For two incomparable subtrees, any equality between their readings is imposed via displayed readings at their common ancestor.
\item All connections between an exterior variable and its possibly many readers are conditions on a bounded number of principal records at a time. They preserve the whole exterior image on all the indicated uses together, before any new projected restriction.
\item A marked step may allow a new value of the acting element differing by a left factor in the transported private kernel. This new value agrees with the old one on \emph{all} earlier displayed uses to which the step is attached. The same holds under further such steps.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Scope of the exterior.} Start at a product in Definition~\ref{def:interfaces-products-child}. Write $z$ for its common variables and all coordinates read by the exterior predicates, and $\mu_j(z)$ for the data prescribed in child $j$. In particular $\mu_j$ includes the actual move of $j$. If two children have attained the same action only on a prefix, $z$ has one entry for the attained part and a separate next entry for each child whose next action is used. A restriction using both next actions is on $z$. An internal restriction uses the child's own full comparison.

If a condition on a pair of private operands was part of the definition of the comparison, keep the system carrying that pair as one child until its entire required exterior has been exposed. A projection after their simultaneous use returns its required image. A later requirement on this joint image concerns the projected values. It cannot name a private representative of the projection. This follows from the construction of the actual domains in Proposition~\ref{prop:literal-state-boundary}, where a completed witness is used only through its stipulated exterior or the original comparison with the witness requirement. In particular no choice in the unexposed origins of Proposition~\ref{prop:literal-field-representation} supplies a new public reading.

\textup{(2)}\enspace \emph{Connections.} Retain each value of $z$ at its indicated actual position in the product. Where read internally, connect it by equality to the reading in that child, retaining the occurrence move, type, whole map and qualifiers. For a composite map use the individual connected values and their prescribed projections. For a large array of maps indexed by parents there is one connection per parent.

For each fixed child $j$, all connections to it use its one attachment variable and the same witness $y_j$. If several occurrences read one value on a path, compare each with its displayed value. To compare copies in different children, compare each with the parent value. Two distinct displayed variables stay distinct until their actual equality is imposed.

If a reader itself belongs to an earlier product, retain the corresponding value on its designated reference and use this rule recursively. A variable at an earlier block is then read through the same path prefix, or checked by an equality to this original reading. A coincidence of the underlying points of two occurrences does not impose equality on their private maps. In particular the pair of readings in an equality includes their component designations even when their underlying alphabets coincide.

Fix an exterior value $z$ satisfying its own predicates. All the connections to child $j$ prescribe its entire restriction $\partial_j$ to have the value $\mu_j(z)$. Thus by Lemma~\ref{lem:interfaces-products-independence}, if the child comparisons are $R_j$, the set of remaining choices is
\begin{equation*}
             \prod_j\{y_j\in R_j:\partial_j(y_j)=\mu_j(z)\}.
\end{equation*}
This formula includes an empty product and the possibility of an empty fiber.

This proves preservation of the joint image and gives the induction for another product, projection or exterior condition. Each connection uses a bounded list, as in Lemma~\ref{lem:interfaces-records-recognition}. A new connection to a previous one reads its displayed endpoint. It does not substitute the system of equations defining the earlier endpoint.

\textup{(3)}\enspace \emph{Prescribed agreements.} For an earlier marked product use Lemma~\ref{lem:literal-physical-words} with the whole kernel at the attachment. A left change by that kernel fixes the destinations and values of all the earlier observations outside its interior. It fixes the common data over which the zero witness is being taken. Its definition includes every coupling to earlier exterior data from parts 1 and 2. Take the target kernel when the attachment moves. By induction down the path each later such change preserves every previously required exterior agreement.
\end{proof}

\begin{lemma}\label{lem:literal-physical-scopes}
One can apply Lemma~\ref{lem:literal-physical-public} with a constant bound on the number of principal records used together in a test, independent of the height, the length of a marked word and the number of prescribed pins. The qualifications needed to read a higher map are described in Lemma~\ref{lem:literal-physical-higher}. Each principal record uses a bounded number of original descriptors besides its preceding bare attachment. At a stipulated preceding position it may use the actual value there without adding a move of the position.
\end{lemma}

\begin{proof}
We check the operations on the real comparison. A record of a whole map at an alphabet still has to be connected to each of its uses, even if only one such use determines a derived scalar.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Entry and decorations.}
Use Lemma~\ref{lem:interfaces-records-input-addresses} on the original defining tests. An already addressed long tuple has its separate ordered incidences at its actual vertex. Keep all original queries and sorts. In Lemma~\ref{lem:interfaces-paths-paths} each synchronized interpretation, its tag equation, and each equality on the old letters use the actual parents and children of the indicated charts.

A stationary map is read at its parent. An affine map uses the specified linear part there and one occupied child with its actual image. The children and ancestors identified by an endpoint are positions on that path. Use the same parent value on every incident equation. The coherence of a path observation is tested one step at a time against the indicated actual maps.

Retain the original positions also for every later return to these same domains. In particular a previous color restriction on a different orbit does not insert the computation tree for that orbit.
\item \emph{Prefix comparisons.}
Before a next-map comparison the common higher motion is already attained by Lemma~\ref{lem:literal-prefix-prefix}. Use one displayed value for it. At shared height $a$ attained so far, each next equality uses one old parent $i$ on the original forest and the corresponding parent at sibling $j$. Read the next stationary maps in full.

For an affine step read both shifts on the common linear chart, adding the indicated direction covector when testing that scalar. The sibling variables are displayed over $(i,j)$, one for each immediate sibling, separately until the equality is achieved. The action on $j$ is already supplied by the common higher data. The child retaining all the predicates for $j$ is attached to that very label.

At a prescribed path prefix use the endpoint and its ancestors. The action on siblings uses the whole stationary map at the specified parent or the affine chart and a chosen actual child. On completion the temporary choice used only for that comparison is released. For a word prefix the preceding letters are already prescribed and the next letter gives $j$. A completed suffix uses Lemma~\ref{lem:literal-physical-suffixes}. Neither its successive table variables nor a list of moves of all the preceding letters is appended to $(i,j)$.
\item \emph{Literal restrictions and ordered predecessors.}
A narrowing in Lemma~\ref{lem:literal-prefix-narrow} uses its designated reading or its simultaneous pair, including the higher action. Where needed include the qualifying path, frame, coefficient and local maps at the specified positions. A variable used in two projections has one reading. An earlier narrowing stays on that same list after another product. Earlier literal restrictions retain their original predicates.

On the designated reference use the actual ordered observations of Proposition~\ref{prop:literal-state-boundary}. A predecessor recording a large vector is carried on its original family of slots with the corresponding maps. In the envelope its affine point test is omitted. Its actual single and paired narrowings, and the attained legal tables, still apply at their displayed readings. The separate ordered calculation uses their \emph{joint} observation on that same original family. It introduces no test that recognizes a point of a quotient vector space by independent membership on its coordinates.
\item \emph{Local maps and abelian factors.}
A fixed-role table tests the actual higher value, the ordered role and its maps. The central series tests of Lemma~\ref{lem:literal-prefix-blind} use successive functions on those same readings. The simultaneous incidence comparison of Corollary~\ref{cor:literal-prefix-pairs} uses the two stipulated ends and their real maps. This includes the designated paths to their roles. By Lemma~\ref{lem:literal-affine-fiber} a fixed evaluation is determined by the occurrence alignment, the top, the decorated path and the local linear reading. A previous point on the reference has the treatment in part 3.

In Proposition~\ref{prop:literal-packets-coprime} first display one map $v_i$ at $i$ for all its incident comparisons. The projection for an isotype has one witness for its whole selected family over the prescribed shared movement and $v_i$. It is retained as that comparison, with each constituent reading on the original roles. When imposing the agreement of the list of linear actions, read the two actual whole maps at $i$ and the prescribed higher data.

The list is computed from them under the displayed transport. Its equality is on this one pair of values, regardless of the number of its entries. The two exterior levels are the ones in Lemma~\ref{lem:literal-physical-suffixes}. In the active test of Lemma~\ref{lem:literal-packets-anchor}, retain the actual $u_i,v_i$ with the condition on their relative map. Its comparison with another incidence uses the indicated genuine pair. Upon return the attained table again uses the original displayed projection. This also describes the action on the isotype names by Lemma~\ref{lem:literal-state-coefficients}.
\item \emph{Simple factors and links.}
The frame tests of Lemma~\ref{lem:literal-frames-frames} use the indicated endpoint and the action on its frames. Each additional marked endpoint uses its specified whole value. The prescribed extensions of Lemma~\ref{lem:literal-proper-anchor} have this same form. A link in Definition~\ref{def:literal-links-link} reads its two actual ends. The partial anchor at an incidence of Definition~\ref{def:literal-links-weak} reads the required packet, frames and the actual incidence.

On comparing two arrivals in Lemma~\ref{lem:literal-links-arrival}, use the common target of the required maps, or the designated pair of readings giving those maps. The final imposed relations on a component are on the original roles as in Proposition~\ref{prop:literal-links-full}. The walk computing their consequences is not another family of moving labels. No table uses the independently chosen private origins of two completed searches.
\item \emph{Completed choices.}
At a marked pre-zero system the whole word designates the selected slots of that comparison. It does not change the bare records defining those slots. If a separate reading inside a selected copy is needed, enter the copy before making this reading. The original roles are retained there with the old slot incidence.

The selected equations are checked slot by slot on these roles in a single comparison, including all the couplings in its original predicates. A completed augmented choice uses the actual anchor and its whole original test, with its original stationary readings and any extra linear readings. See Lemma~\ref{lem:literal-field-pins}. One does not recompute eligibility under the smaller group.
\end{enumerate}
Each of these steps uses a fixed list of roles, or separate applications of a fixed test on an entire family. Along a sequence of shorter queries the next active list is taken anew on the original forest, as in Lemma~\ref{lem:literal-state-retained}. Existing restrictions are kept where born. Each additional connection of Lemma~\ref{lem:literal-physical-public} uses the displayed value itself. These observations give an absolute bound for all product, recognition and consistency tests.
\end{proof}
\fi

\section{The whole projection at an earlier position}\label{sec:tree-higher}
\ifoutline\else

Some connections involve a map at a higher level of a previous comparison. There are two assertions to check. We must be able to observe the entire specified map on one reference. We must also be able to determine triviality of the map by going through its individual readings. We do the latter only on the stabilizers and elements specified in the next lemma.

\begin{lemma}\label{lem:literal-physical-higher}
At an earlier attachment an attained top map, with its prescribed destination, can be included as a whole reading there. It can be checked against all its actual projections by separate bounded tests. The same holds for a whole decorated reading at a specified endpoint. The following description applies at an actual fixed bare record including the preceding bare attachment, even when the value of an earlier marked selector is omitted.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At the stabilizer one may read the original low entrance coordinate $L$ of Definition~\ref{def:interfaces-model-entry}, whole stationary actions and their genuine local images on successively fixed positions. These readings are homomorphisms there or on the successive kernels fixing the requisite preceding data.
\item For an affine position the stipulated bare children are actual points. At the original parent one can use the linear readings of Lemma~\ref{lem:literal-physical-old-affine}, including its small conjugation action. With the original entrance top identity, a $p$-element on which those conjugation actions and the opposite-characteristic linear readings are trivial has trivial linear part on the indicated original affine alphabets. If it fixes the stipulated children, it fixes their affine readings.
\item Consequently an element fixing the common compact coordinate, the original low coordinate, the specified bare data and the successive whole observations just described has trivial higher reading there, under the hypotheses on its order and linear observations in part 2. There is no requirement to read the movement of an entire unprescribed shared forest at one low action.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The genuine stabilizers.} Keep the original compact coordinate and the low entrance coordinate from Definition~\ref{def:interfaces-model-entry}. In a product the common top precedes the next path equation. Its new data are taken at the prescribed parent or anchor, by Lemma~\ref{lem:literal-physical-scopes}. Thus one can list them by the order of their prescriptions. An index prescribed throughout the current system has one destination over the indicated attachment. An index now allowed to move is present in that attachment or in the specified additional record there.

Original ancestors are recovered by projection. The new whole-map observation at a stationary position is a homomorphism when that position is fixed, by the composition law at that occurrence. Additional readings determined by an earlier whole action are available after the latter. An extra stationary frame is read at its genuine endpoint and incidence, and the two ends of a pair have the same preceding qualifications as the two original roles.

At a prescribed prefix of an ordinary indexed product the path preceding the current letter is already specified. At a released anchor use its actual entry address. At a word prefix only the prescribed letter action through the original compact coordinate is needed for the word itself.

Even before restricting to a word, all the original prescribed positions in the corresponding pre-zero comparison are available by Lemma~\ref{lem:literal-physical-words}. A temporary auxiliary pin in solving a selected comparison disappears on its exact return. It therefore cannot become a new independent higher value specified by which full word is used.

If many stipulated coordinates contribute to an earlier top, take each on its actual domain. They need not be fixed as whole maps to define all their base positions. At fixed preceding data their images are taken in the genuine stationary or entrance actions. For a further stipulated choice determined by an earlier low action one can first take the kernel of that earlier action.

When a later place needs a child of an earlier affine position, keep the actual child and its ancestors in the joint bare address. A pin already specified over its attachment uses its unique destination. This rule requires no restriction to the kernel of the entire earlier linear part in the present characteristic.

This gives the asserted sequence, including the original stationary maps defining incidence and frame readings, by Lemma~\ref{lem:literal-state-vertical} and Lemma~\ref{lem:literal-state-coefficients}. Different occurrences of the same coordinate in the product retain the same value by Lemma~\ref{lem:literal-physical-public}.

\textup{(2)}\enspace \emph{The affine coordinates.} Use the original parent of the interpretation, given by the endpoint and preceding data. At its stabilizer conjugation on the actual original kernel's linear stabilizer is defined through the projected linear part. This remains a homomorphism even when that linear part itself could have a large same-characteristic image. Apply Lemma~\ref{lem:literal-physical-old-affine} to the indicated $p$-element.

At an opposite-characteristic parent use the specified linear reading on the actual linear action there. The remaining shift follows from the occupied child, or from the corresponding transported tagged child under the specified interpretation. If that child must be supplied separately, it is a bare part of the record of the affine reading. The affine step of a pin never requires independent shifts at other unmarked parents.

\textup{(3)}\enspace \emph{The composite value.} Take the higher coordinates in their prescription order. The original ones agree. At each step a stationary projection has the asserted agreement by part 1. An affine prescription is on its specified earlier parent with the required child, so use part 2.

Subsequent factor labels, frame actions and linear functions of the earlier readings agree by evaluation on those readings. The identical argument down a specified path recovers its whole decoration. The top map acts faithfully on the union defining the top projection. It is therefore determined by these values.

When a table uses a single value of this composite projection, connect it to its defining readings one at a time. Require the whole reading itself to have a genuine representative at the specified occurrence. All the connected readings are at the same reference or use the earlier public connections of Lemma~\ref{lem:literal-physical-public}. For the common action through a shared height, retain each of its many unprescribed path maps separately, at its own position as in Lemma~\ref{lem:literal-physical-scopes}. This avoids treating that action as a stationary observation at a fixed point.
\end{proof}
\fi

\section{The depth of an earlier word}\label{sec:tree-birth}
\ifoutline\else

We now order the attachments along a path. Higher shared heights will occur farther from the root. This order comes from taking the products that are still required in reverse order of their construction. To apply this observation, we must check which comparisons have already been removed, including those made at the same shared height as their caller.

\begin{definition}\label{def:literal-physical-birth}
Freeze the original shared height $H$, including any stationary padding. A \emph{producer} $v$ is a field calculation at the entrance where a family of tests is selected. Denote its original shared height by $s(v)$. A word in a product is \emph{nonfixed} when it is still a variable selector there, before its entire move has been prescribed.

Use the original prescription in the entered product. A word used there as a variable selector is counted even if a subgroup chosen in the measurement happens to fix it. When one enters a copy selected by this word, retain the word on the edge into that copy. The root has depth zero. The \emph{entry depth} is the depth of this child, counting also any intervening edges on which the component did not change.
\end{definition}

\begin{lemma}\label{lem:literal-physical-layers}
At a producer $v$, assign each physical edge the original shared height of the operation introducing it. On a path from the root these integers are nondecreasing in $[s(v),H]$ and each occurs at most $C_a$ times. Each earlier nonfixed marked word has an entering edge at the height of its own producer, before every reading requiring that private choice. Each edge uses only boundedly many new selectors.
\end{lemma}

\begin{proof}
Follow the execution order of Lemma~\ref{lem:literal-state-order}. Label each edge by the shared height of the operation introducing it. Keep predicates at their displayed roles, linked as in Lemma~\ref{lem:literal-physical-public}. The root suffices for the original system by Lemma~\ref{lem:interfaces-records-input-addresses}. Index words of an original addressed table have no separate pre-zero copies.

\emph{Products that remain in the system.} For one product at height $r$, first display the exterior and the reference. A path can enter the reference or one of the attached systems. In an open prefix first keep the immediate sibling and its still separate exterior. Below this exterior use the completed description of Lemma~\ref{lem:literal-physical-suffixes}. An eligible word $F$ is one choice among the descendants, even with a long prescribed prefix.

Put the edge for $F$ here, with the actual eligibility relation. A dummy bare entry is allowed. Graft the earlier pre-zero system \emph{below} this edge and retain its original predicates and every selected equation on their indicated slots. A copy for pre-zero existence alone requires no $F$. The product over an augmented choice uses the real anchored child. For an ordinary index attach the actual terminal comparison, keeping the previously prescribed prefix.

By Lemma~\ref{lem:literal-physical-words}, the common compact coordinate determines the move of the word independently of the private choice. The separate exterior readings are already displayed. Their public conditions use these variables, and each verification using the interior follows the attachment to that copy. An earlier displayed map used again inside the copy is connected along this very path. Thus an equation on the exterior does not require first traversing a path inside the copy and then returning to choose $F$.

Label all the new edges by $r$, including any needed for separate reference data. For one product we can have an edge to the reference or to the immediate sibling, an edge for an underlying pre-zero system and one for the chosen full index. The same description works for terminal words and empty indices, using a separate type when needed. All readings of the same exterior are at one block. Edges leading to different indices are in parallel. Thus the inserted part has bounded depth. In particular the chain of completed suffixes contributes only the one choice above its pre-zero system. The copied input keeps its old edge labels. Parallel children are separate subtrees, even when they have been made to agree on a large exterior. The two successive products in Proposition~\ref{prop:literal-packets-coprime}, first over $(\sigma,v_i)$ and then over $\sigma$, have distinct exteriors. Use this construction twice there.

\emph{Which products are still needed.} We check the order of insertion along every path by following any finite initial part of the procedure. At a new product use the placement just constructed outside the placement of its inputs. At an exact return use the following rules.
\begin{itemize}[leftmargin=1.8em]
\item A restriction, narrowing or restart uses the attained conditions on the original displayed roles. After a next-map comparison, keep its equality on the reference and the immediate sibling. Its own shorter procedure has returned. The next equality may now be computed with the same product, without any intermediate products from the previous equality. The same applies to a completed test of an extra common mark.
\item A necessary table obtained at an anchor, a frame or an arrival of a link uses its full projected entry at the specified tuple. The tests in Corollary~\ref{cor:literal-links-progress} use the attained restrictions on their original observations. An auxiliary comparison computing one of these entries does not survive as another product at the next restart.
\item During an affine return retain the product witnessing its preceding projection. A completed grade on the designated reference keeps its ordered condition and its actual predecessor data by Proposition~\ref{prop:literal-state-boundary}. The products used only to compute that grade can be removed. On return of the entire raw test, its exact original equation replaces the additional products of that test by Proposition~\ref{prop:literal-affine-affine-return}. This rule also applies on returning a selected literal subset.
\item While solving one selected subset at the same height, the containing producer has \emph{not yet} joined the witnesses. The subset enters on its original system with the selector prescribed. A copy made inside this computation copies the prescription too. A further such call still uses that system restricted to its surviving slots and prescriptions by Lemma~\ref{lem:literal-field-pins}.
A specified pin with one destination over its already specified attachment needs no moving edge. Retain all its tests in that block. At the enclosing join the released selector belongs to that join alone. Intervening products used inside a returned subset have disappeared.
\end{itemize}
Thus the edges met going from the present root towards older data are contributed in reverse order by still required products. This assertion includes a completed prefix still used as a child. Its interior was placed directly at the product using its completed exterior. It includes no temporary calculation of a shorter equality. In particular a sibling table already computed is not part of the computation of the next sibling. Each uses the original entering system.

A completed projection onto an entire shared forest can still need witnesses. In that case retain its product until the enclosing problem returns on its stated domain. More explicitly, for displayed variables $z$, exterior predicates $P$ and the complete child comparisons $R_j$ the retained requirement is
\begin{equation}\label{eq:tree-product}
    P(z)\ \text{ and }\
    \bigwedge_j \bigl(\exists b_j\in R_j:
                     \partial_j b_j=\mu_j(z)\bigr).
\end{equation}
This is Lemma~\ref{lem:interfaces-products-independence}, including the reference as one factor. The argument uses every coordinate of $\partial_j b_j$. An equation for a required movement on that forest is obtained by comparing its actual maps, with their connections, throughout this computation.

\emph{Counting by height.} A comparison invoked for the next maps at a prefix of height $r$ has attained height $a'<r$ by Lemma~\ref{lem:literal-prefix-prefix}. The equality it returns is on the entering roles, as just checked. At the same height the order of Lemma~\ref{lem:literal-state-order} allows only boundedly many nested kinds before the subset continuations. We spell out which tasks can remain nested.
\begin{itemize}[leftmargin=1.8em]
\item A general shared-linear task may need a local-map task. A local chief step can tighten its permanent tables or attain a restriction on the original domain. It never calls an unrestricted shared-linear problem again at this height. The tests of Lemma~\ref{lem:literal-proper-anchor} and Lemma~\ref{lem:literal-links-arrival} use the indicated pinned roles and pair comparisons.
\item An active elementary comparison uses Lemma~\ref{lem:literal-packets-anchor} with the local map in the higher projection. The ensuing prime-to-coefficient calculation can use the two products described above. Its pinned translations return exact equations before their witnesses are combined. Its linear-list match and its affine return can each use central discrepancies.
\item The central grades of Lemma~\ref{lem:literal-prefix-blind}, Corollary~\ref{cor:literal-prefix-pairs} and Lemma~\ref{lem:literal-prefix-marks} use pure translations. A pure translation can keep its selected product and use a fully invisible comparison at a fixed evaluation. Its later grades still use that same selected product by Remark~\ref{rem:literal-affine-order}. The fully invisible comparison can only call shorter next-map comparisons by Corollary~\ref{cor:literal-prefix-blind}.
\end{itemize}
Successive chief grades, propagation steps, fixed-role tests and restarts contribute their attained restrictions. In a chain of same-height subset calls only the innermost call currently joining its witnesses can have its new product present. The other calls have prescribed pins as above.

For example, during a central test from the packet calculation the two packet products can still be present. One pure comparison can add its selected product. Its successive affine grades all use this product. An invisible evaluation can add an ordinary prefix, after which the next-map tasks are strictly shorter. The linear-list and affine tests that called for central discrepancies use this count separately. Thus even on this branch the number of new layers at one height is bounded by a common constant.

It follows that the edge labels on a path, read from the root of the system at $v$, are nondecreasing and belong to $[s(v),H]$. The per-height bounds just proved give the required $C_a$. Use the same placement on all transported copies. The operation introducing an edge is independent of the values of its indices. Dummy steps, references and terminal flags have their own types. Thus all transports respect these heights and the positions of the selector entries.
\end{proof}

There can therefore be several edges of one height. For edges at which an earlier word is needed we have a further restriction. Its producing height is strictly greater than the present height. In proving this we use the fact that in a pure translation the \emph{envelope} kernel acts linearly trivially.

\begin{lemma}\label{lem:literal-physical-depth}
Consider the system at $v$ just before the new selected equations. With the root at depth zero, there is a placement satisfying the following bounds, for a constant $C_a$ independent of the lengths and of the number of products performed.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A path has length at most $C_a(1+H-s(v))$.
\item Insert the complete selector on the edge entering each copy for an earlier nonfixed word. This is before any reading that requires that private choice. If the word was produced at $c$ and the entered block has depth $d$, then
\begin{equation*}
    \Delta_c=s(c)-s(v)\Ge1,\qquad
    d\Le C_a(1+\Delta_c).
\end{equation*}
Each edge needs only a bounded number of such new selectors. For the tests of Lemma~\ref{lem:interfaces-hall-origins} a change of component can be required only at an earlier marked comparison in the present characteristic. The bound on $d$ applies also to selectors in a different characteristic.
\end{enumerate}
These statements concern every occurrence, including copies of the same old comparison on different branches. A later compatible measurement of the system at $v$ can use its same placement.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Whole path.} By Lemma~\ref{lem:literal-physical-layers} there are at most $H-s(v)+1$ different edge heights, each occurring at most $C_a$ times. This gives the first assertion even for a path ending at the root.

\textup{(2)}\enspace \emph{Strictness at a word.} Before the join of a pure translation the subset comparisons have their prescribed selectors. At the join, agreement on the top and the original paths already supplies every required additional common map by Lemma~\ref{lem:literal-state-order}. Achieving that agreement can invoke comparisons only at shorter heights. After agreement, the new shared kernel projects into the original $B$ on the reference, with $m(B)=1$ on the entering family. In particular the pure join has no following central comparison for a free extra shared map.

The affine evaluations therefore use fully invisible tables. Indeed after narrowing, any two aligned local readings differing by such a kernel image admit true lifts. These agree on the decorated shared path being read and on the raw \emph{linear} reading. Their evaluated actions agree by Lemma~\ref{lem:literal-affine-fiber} even if their motions on other paths differ. No inclusion $d(B)\subseteq d(A_0)$ is needed.

The invisible comparisons can invoke only shorter next-map comparisons. Any extra same-height central test in an enclosing problem uses the exact returned raw test, after its internal marked product has been removed. Thus another producer seeing this nonfixed word must be at a strictly smaller height.
By construction the edge for the word has label $s(c)$. The labels through that edge all lie in $[s(v),s(c)]$, proving part 2. For a different characteristic we use that same edge with unchanged component in the setting of Lemma~\ref{lem:interfaces-hall-origins}. Take $\Pi$ and $A$ as in Definition~\ref{def:interfaces-hall-data}. This Sylow subgroup $\Pi$ of the current top kernel $T$ fixes one origin on the transported family, so every genuine map in $C_\Pi(A)$ passes the displaced equations there. A subsequent occurrence of the same selector as part of a path index uses its already prescribed value.

Finally a later compatible measurement takes the indicated earlier preimage on this original system by Proposition~\ref{prop:literal-field-representation}. The group used for this purpose can include the entire old vertical kernel even if the later true subgroup has a smaller image there. The old prescriptions, completed children and active branches remain those at $v$. There is no attachment for the calculation requesting this measurement. Thus we use the same placement with the original shared heights.
\end{proof}

For example, if an older word is encountered at height $s(v)+1$, only the levels $s(v)$ and $s(v)+1$ can occur before and including its entry. Thus $2C_a$ steps suffice to reach it even if both its length and the original height bound tend to infinity. When we later allow a cost depending on this depth we shall charge it only through the entry of that word.
\fi

\section{Counting addresses before fixing the words}\label{sec:tree-conditional}
\ifoutline\else

In the previous proof the earlier word was specified before we needed the private map. We can nevertheless count the possible \emph{bare} positions inside its system before specifying the word. The key is the order of two operations. First give the pre-zero system its original positions. Then use each word to select which equations on those positions have to be imposed.

\begin{lemma}\label{lem:literal-physical-conditional}
Let $t$ be the entire bare address to a block, including its earlier bare attachments. Retain types and old selector labels separately. Let $r$ be a fresh bare reading position there, tagged by $t$, or a next attachment address. In the simultaneous action on the bare domain \emph{before} any further restriction by the selector labels,
\begin{equation*}
    \log|(\widehat\Gamma_t)r|=O_a(k).
\end{equation*}
This holds also under any compatible later acting preimage on the original observations. Each initial active output position has log orbit $O_a(k)$. A whole bare path with a fresh record has log orbit $O_a((1+H)k)$.
\end{lemma}

\begin{proof}
Use the complete comparison that is still present at this block. Work first on the unselected domains of Lemma~\ref{lem:literal-physical-words}, before copying for particular zero tests. The action at every ordinary or augmented attachment is the action on its genuine occurrences. The action on the old marked values is from the original compact coordinate. At each step keep the incidence of eligible occurrences as a predicate $\cE(t,f)$, where $f$ is the sequence of complete selector labels in use. This is the actual relation from the previously transported comparisons. Above a given parent the entering bare address and additional labels specify a unique child, since they include the copy type and any actual index distinguishing the occurrence. The destination parent and the images of those data specify the destination child. In particular an immediate letter open for comparison is a bare index at that product, and a complete earlier word at a finished choice is a separate label.

For a fresh record at fixed $t$, use the cases in Lemma~\ref{lem:literal-physical-scopes}. An original bounded operand uses one of the alphabets of Lemma~\ref{lem:interfaces-records-input-addresses}. A path endpoint carries its ancestors. Direction choices at the affine levels on that path have sum of log sizes $O_a(k)$ including their original tags by Lemma~\ref{lem:interfaces-paths-cost}. A separately used direction or covector has this bound also.

A stationary whole map contributes the position of its reading. Its possible values are not positions. An active role, a second role at a pair test, or a current frame or coefficient label uses one of the lists of Lemma~\ref{lem:literal-field-rank}. An additional immediate sibling has the same bound since its earlier path or prefix is given.

A new anchor at release is one such original decorated address. A higher map has the stipulated positions described in Lemma~\ref{lem:literal-physical-higher}. The ones already stipulated in the entering comparison have one possible destination over the fixed attachment. Agreement with its individual readings is checked on the corresponding records. There is no additional moving address listing those map values.

The same count applies to a public reading before entering the child that supplies it. At an open product it is an actual displayed next reading at $(i,j)$ or a common value of the higher movement. At the other products the additional indices are the specified original positions and their bounded qualifications in Lemma~\ref{lem:literal-physical-scopes}.

A value passed along the designated reference contributes this same actual position. Its private verifications are counted at their own attachments. Predicates internal to a child are counted upon entering it, with this child address then fixed. Every local test involves a bounded number of such positions. The product of their $2^{O_a(k)}$ bounds still has the asserted size.

In particular a complete selector $F$ might make a slot disappear. It does not change the bare action on the pre-zero system describing the slot. At $t$ the unselected positions just counted exist before taking the fiber $\{f:\cE(t,f)\}$. There is one common bare comparison on these positions, even when some of them are used at several different full words.

A new independent earlier system, with different pre-zero requirements, is kept as its own original type and actual attachment. Conjugate attachments occur in that original system with their actual transports. Thus counting destinations for its bare record at fixed $t$ did not use the condition that the acting element fix $f$. A bound just in the stabilizer of $(t,f)$ would leave a factor of $[\widehat\Gamma_t:\widehat\Gamma_{t,f}]$ when we return to the bare domain. This index can depend on the lengths of the earlier words.

For the next bare address stop the count at its own designated entry, which proves the same conditional estimate. For the initial active output there are no previous attachments and Lemma~\ref{lem:literal-field-rank} applies directly. The action on these original domains of any later compatible preimage is through the stipulated earlier projections by Proposition~\ref{prop:literal-field-representation}. The bound therefore persists there. Finally let $t_0,\ldots,t_\ell$ be the nested bare addresses from the root to the current block, taking $t_0$ fixed and $t_\ell=t$. Since each address contains its predecessors and $r$ contains $t$, we have
\begin{equation*}
    \log|\widehat\Gamma r|
       =\sum_{j=1}^{\ell}\log|(\widehat\Gamma_{t_{j-1}})t_j|
            +\log|(\widehat\Gamma_t)r|
       =O_a((1+\ell)k).
\end{equation*}
Apply Lemma~\ref{lem:literal-physical-depth}.
\end{proof}
\fi

\section{Recovering a permutation from the readings}\label{sec:tree-recognize}
\ifoutline\else

We finish the tree construction by proving a converse. Suppose we are given a proposed assignment. Each of a collection of bounded tests admits a genuine map with those readings. We want a single genuine map with the required output. The existence of such a map depends on \emph{which} tests are included. We use the original tests defining the kernel, and test all the additional conditions by which the comparison has been restricted. Joint values for each child are supplied by the assignment on that child.

One complication is useful to allow now. In a marked comparison the later argument may use other affine origins in the private translation images. Thus the equations we have checked on its private variables might carry one nonzero origin to another. The public conditions will still be the original ones.

\begin{lemma}\label{lem:literal-physical-recognize}
Consider a proposed assignment of the original readings on this tree. Use the unquotiented positions and actual groupoid maps. The following conditions suffice to recover a genuine map of the entering literal envelope, with the indicated joint public values.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item It has the prescribed higher and root shared values and satisfies all the connections of Lemma~\ref{lem:literal-physical-public}, including the actual destinations. Each local defining predicate has the readings of one genuine map of the indicated local comparison on all its operands together. Include the whole higher reading when required, in particular when transporting a defining predicate from top identity.

For the ordinary domains and attachment sets include the single and pair tests for actual incidence, distinctness and the stipulated moves. These tests also apply to whole alphabet maps and their tagged children. Include the single test for each whole top value used at an attachment together with its prescribed move. The assignments use bijections on the equally sized indicated source and target domains.
\item At every earlier marked step retain the pre-zero predicates, with the original earlier witness conditions. For each eligible word use one assignment on its joint pre-zero system. Write $F'$ for the transported word. In place of its original selected zero equations allow
\begin{equation*}
    m_F(b_F)o_F+d_F(b_F)=o_{F'},
\end{equation*}
on the original selected slots, checked by their actual joint readings. The two origins belong to the corresponding images of the full private kernels on these slots. These images are transported by the pre-zero maps with the prescribed exteriors. Here $b_F$ denotes the displayed pre-zero assignment, whose membership will be proved in the induction. Keep any required independent pre-zero existence even at an empty family.
\item At a completed augmented step use the actual earlier zero tests without change. The earlier ordered point clauses omitted on the designated reference are not required in this assertion.
\end{enumerate}
A public value in this conclusion is one retained through the projections in question. In particular this assertion preserves the prescribed output on all current raw slots together. It makes no claim that an assembled map belongs to a chosen Sylow subgroup.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Ordinary comparisons and products.} First consider an original comparison without any quantification over completed children. The proposed action on the original letters and the displayed maps gives a map on their disjoint union. Incidences and agreement with the actual tagged operands are conditions in Lemma~\ref{lem:interfaces-records-recognition}. When needed, to infer bijectivity on a finite domain from the joint readings, include each distinct pair in one test on its parent and require it to have a distinct image.

For attachment sets with prescribed labels the source and target sizes agree under the indicated transport, or this is itself required at the corresponding comparison. A whole letter map uses the same parent and actual target in all such tests. At a copied alphabet use the copy index together with its actual incidence. Distinct occurrences need not have distinct underlying letters. It is their displayed addresses, including the actual labels, to which injectivity applies.

Every retained defining predicate is now an actual condition on these readings by Lemma~\ref{lem:literal-physical-scopes}. The operational test of having a genuine representative on that bounded list implies this predicate on the proposed values. In particular a table of attained projections tests the same value as its displayed local map. At top identity this gives recognition by the original predicates of Proposition~\ref{prop:literal-state-boundary}.

At a prescribed earlier top first use the single whole reading of Lemma~\ref{lem:literal-physical-higher} to get a genuine transport $a$ with this top and attachment move in the indicated comparison. Where the top is taken with the attained true projection, its value admits a true lift by Definition~\ref{def:interfaces-model-system}. At a pre-zero comparison take the transport \emph{before} the zero. For a proposed assignment $b$ use $a^{-1}b$ on the source. The local conditions now hold at top identity, by composition of the indicated transports and the true projections defining the tests.

The local representatives may be different on different tested lists. In passing to top identity we use $a^{-1}$ on all of them, so each tested tuple there is realized by an actual kernel element. The one full proposed assignment gives one permutation to which this top-identity recognition applies. Undoing the transport gives membership at the prescribed top. This argument applies to each system with its earlier projected predicates once the latter have been recovered.

At a product, before changing the displacements, the physical conditions give exactly \eqref{eq:tree-product}. Use the displayed variables $z$ of Lemma~\ref{lem:literal-physical-public} with the entire original comparison $R_j$ at each child $j$ and its restriction map $\partial_j$.
Here $P$ contains the exterior predicates, and the analogous requirement on a reference is included among the factors. First recover the strictly earlier comparisons within each $R_j$. Use their own attachment destinations, determined by the readings on the path. The connections ensure exactly the required values of $\partial_j$. The local recognition just proved applies with these witnesses.

Conversely a tuple of these witnesses over $z$ is a real map by Lemma~\ref{lem:interfaces-products-independence}. This gives induction on products and on the substitution in Lemma~\ref{lem:literal-physical-suffixes}. The same argument applies to a projected exterior condition by retaining the entire witness for its projection. Augmented zeros are literal in this induction.

\textup{(2)}\enspace \emph{Marked pre-zero fibers.} At a marked comparison first perform this induction for its \emph{pre-zero} system. Its own earlier comparisons use the inductive assertion, and its exterior agrees with the parent by the actual connections. We obtain a genuine $b_F$ over this exterior. In doing the induction for the earlier choices we have preserved every reading of the current selected slots, since each was in the exterior of any earlier witness on which it depended. In particular a slot evaluated on it uses all the original local data needed for $m_F$ and $d_F$. The displaced equations give one joint equality because all the slots read this single $b_F$. Let $U_F$ and $U_{F'}$ be the two indicated private images. Then
\begin{equation*}
    d_F(b_F)=o_{F'}-m_F(b_F)o_F\ \in\ U_{F'}.
\end{equation*}
Use a \emph{single} element of the full target private kernel with displacement $-d_F(b_F)$ on all the indicated slots. Such an element exists by the definition of the image. Its linear part is identity there. Writing the correcting element as $k$, we obtain
\begin{equation*}
    d_F(k b_F)=d_{F'}(k)+d_F(b_F)=0.
\end{equation*}
Thus $k b_F$ gives the required witness over exactly the same exterior. This use of the full image is valid after membership of $b_F$ in the pre-zero system is known.

For several attachments of the indicated type take the full product of the independent kernels as in Lemma~\ref{lem:literal-physical-words}. Slots coupled in one child have already used one whole pre-zero map and its whole private image. None of this step takes the product of separate marginal images of coupled slots.

Thus every chosen word has its original required zero witness. Different words require separate witnesses over the same exterior, as in Lemma~\ref{lem:literal-physical-suffixes}, even if one pre-zero system was used to describe the origin choices. With no words use the retained pre-zero existence. This verifies the original projected requirement.

\textup{(3)}\enspace \emph{Augmented comparisons and the root.} In an augmented product apply the same induction to each of its actual children with the original zeros at all the selected slots. The ordinary product formula applies immediately to these witnesses. The designated reference of the envelope carries its true attained higher projection and literal tests, omitting only the ordered point clauses.

No change to a zero condition in another child supplies an omitted point test on this reference. At each return the private adjustments preserve the entire exterior, so the resulting root map still has the prescribed public values and hence the original joint output.
\end{proof}

\Needspace{25\baselineskip}
Here is the form of the preceding results we shall use. When specifying an earlier nonfixed word, we measure entry depth in the tree at the current comparison. When testing the original defining predicates, we use the actual readings, including any connections to an earlier copy.

\begin{theorem}\label{thm:literal-physical-placement}
At a literal field entrance before the new selected equations, and on its prescribed original domains in a subsequent compatible field calculation, there is a placement with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item There is a tree of depth $O_a(1+H)$ with joint bare paths, actual incidences and separately transported labels. Each fresh bare reading and next address has conditional log orbit $O_a(k)$ at the full preceding bare stabilizer. The initial raw output has log orbit $O_a(k)$ per position. An earlier nonfixed full word from $c$ at a producer $v$ has $s(c)>s(v)$ and is prescribed at depth $O_a(1+s(c)-s(v))$ by Lemma~\ref{lem:literal-physical-depth}.
\item A test uses a bounded number of principal records at one block or earlier on its path. Public reappearances on different branches go through a common displayed reading. The earlier top values and path decorations are whole observations as specified in Lemma~\ref{lem:literal-physical-higher}. The original compact coordinate is common to all components.
\item In the present characteristic a change of component at an earlier marked choice is permitted by a left change from the full private kernel at the destination. It fixes all the required earlier exterior data. This kernel is taken on a transported family. The earlier word value is fixed at compact identity. At a different characteristic the test with the origins of Lemma~\ref{lem:interfaces-hall-origins} under its hypotheses can use the original readings on this same component for the displaced equation. An earlier augmented choice is literal.
\item If the original readings have been recovered with the joint tests and the displaced equations of Lemma~\ref{lem:literal-physical-recognize}, the prescribed root output is realized on the actual envelope. At shared identity the resulting displacement is in $d(B)$ on the entire specified raw family.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Tree and bounds.} Use Proposition~\ref{prop:literal-field-representation} to keep all actual public preimages. Apply Lemma~\ref{lem:literal-physical-suffixes} and Lemma~\ref{lem:literal-physical-words} to the earlier comparison types. The bounds are Lemma~\ref{lem:literal-physical-depth} and Lemma~\ref{lem:literal-physical-conditional}.

\textup{(2)}\enspace \emph{Scopes.} The locations and agreement assertions follow from Lemma~\ref{lem:literal-physical-public}, Lemma~\ref{lem:literal-physical-scopes} and Lemma~\ref{lem:literal-physical-higher}. The compact value is shared before the longer motions at every product.

\textup{(3)}\enspace \emph{Changes of component.} For the private changes use the whole kernels in Lemma~\ref{lem:literal-physical-words}, with the origins for the appropriate characteristics from Lemma~\ref{lem:interfaces-hall-origins} when used under those hypotheses. No change of component is made at an augmented comparison.

\textup{(4)}\enspace \emph{Recovery.} Apply Lemma~\ref{lem:literal-physical-recognize}. The shared-identity kernel of the actual envelope is exactly $B$ by Definition~\ref{def:interfaces-model-system}. This proves the last assertion.
\end{proof}

The placement will be used for the proof of the field output of Definition~\ref{def:literal-field-field-output}. It gives no instruction to enumerate all assignments or to enlarge the domain of an active comparison to include every private origin. For the algorithm we need the comparisons and actual returns of Chapters~\ref{ch:prefix}--\ref{ch:entrance}. We next compute their cost, taking the field output and the coefficient comparisons as hypotheses.
\fi
\space%
\fi

\ifnum\LastChapter>29
\chapter{The extension through the relation kernel}\label{ch:kernel}
\ifoutline\else
We now combine the prefix, local and affine comparisons to solve the original string problem over a kernel defined by relations. We follow the reduction of \citet[Appendix~I.1]{HJSub26}. Two ingredients remain to be supplied. One concerns the number and effect of the subset tests. The other solves comparisons on the retained actions. We shall give the precise statement conditional on those ingredients, then prove them in the remaining parts of the paper.

In a pure translation the first step projects all the selected tests to a common movement. At that step different sublists may have different witnesses. At the very end, after the affine comparison on the remaining direction, we must make a single correction which works on every slot. The distinction between the two groups available for these steps is essential to the algorithm.

In the cost calculation of \citet[Appendices~I.1 and~O.6]{HJSub26}, the allowed logarithm of a coefficient governing the copy counts is of order $x^6$. We give the calculation with $\log B_0=O_a(x^4)$. This change only helps if the resulting shorter words still suffice for the field comparisons. That assertion is part of the first ingredient below.
\fi

\section{The two assumptions}\label{sec:literal-kernel}
\ifoutline\else

Recall that we keep one true reference through its successive affine point conditions. Its literal envelope carries the same attained top. At the root we are given the relations recognizing the kernel. The generated case of Corollary~\ref{cor:literal-state-medium} will be used separately when supplying the comparisons on retained domains.

\begin{definition}\label{def:literal-kernel-extension-oracles}
Take the literal input of Definition~\ref{def:interfaces-model-entry} at a sufficiently large $x$. Fix the constants in the height and length bounds of Definition~\ref{def:literal-field-field-output}. We use the following two inputs.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The field output of that definition on the literal histories of Definition~\ref{def:literal-state-history}, including the ordered test in the packet with nilpotent linear ambiguity of order prime to the coefficient characteristic. This includes the support assertions at the actual subgroups tested in the comparisons, with their simultaneous lifts. The algorithm uses the indicated index lists, groups, kernels and row spaces. It need not construct the tree of private choices used in proving the support assertions.
\item The prescribed-position and general affine comparisons in parts 2 and 3 of Definition~\ref{def:interfaces-contracts-comparison}, with the stated costs and fixed polynomial admission floors of Definition~\ref{def:interfaces-contracts-sizes}. These calls have an absolute retained exponent depending on the initial retained conventions, compact order coefficient polynomial in $x$, and all parameters counted in $U$ of that definition bounded by a fixed polynomial in $2+x+B_0$.
\end{enumerate}
For the physical part of the first input the presentations available are those of Theorem~\ref{thm:literal-physical-placement}. One uses the actual observations of the initial entry or of the compatible later measurement in question. These data do not themselves assert the field bounds.
\end{definition}

An affine comparison needs a bound on the second image and a stronger bound on the kernel over the first coordinate. The compact coordinate can force part of a large stationary action at a fixed position.

\begin{lemma}\label{lem:literal-kernel-admission}
Suppose the preceding operations on a history have given complete answers, with the live counts of Lemma~\ref{lem:literal-state-retained}. Assume the first input of Definition~\ref{def:literal-kernel-extension-oracles}. Then the comparisons needed for the fixed-position routines, the coefficient evaluations and the two returns to the true reference meet the group, position and module hypotheses of the second input there. The numerical size conditions will be checked in Lemma~\ref{lem:literal-kernel-complexity}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Prescribed positions.} For prescribed positions use the genuine whole-map domains of Definition~\ref{def:literal-prefix-fixed}. The prescribed higher action lies in a subgroup of the compact coordinate times a medium group by Lemma~\ref{lem:literal-state-vertical}. When decorated roles align, the whole stationary actions on fixed alphabets have the same medium bound. Indeed the path cutoff is $D_{\mathrm{cut}}\alpha^2 k^2<C_{\mathrm{test}}\alpha^2 k^2$, and the alternating bound is unchanged. Each specified linear image without a separate faithful action can be used through its given whole-map preimage.

The top-identity image on any of the retained domains for Lemma~\ref{lem:literal-prefix-narrow} is low at $\rho$, so can also be used for the position operation. A diagonal with a second copy, and the disjoint action on two compact coordinates when needed, change the log-order coefficient by only a fixed factor. The legal objects of the position test have composition and inverse on these actual map tables. Restriction to a smaller permitted coset uses its full maps.

\textup{(2)}\enspace \emph{Affine calls.} For the affine calls in Proposition~\ref{prop:literal-affine-affine-return} one uses the actual top or a whole fixed-role projection. Its kernel over the compact coordinate is low at $\rho$, hence fine since $\rho\Le\gamma$. This follows from Lemma~\ref{lem:literal-state-vertical} by retaining that coordinate in each projection. Its second action is medium by the same lemma. In particular these bounds do not use a new faithful permutation action on the set of values of an affine shift.

For the separate update of the envelope at a returned raw affine zero in Proposition~\ref{prop:literal-state-boundary}, take the retained joint image of $T$ on the original slot readings. With compact coordinate $1$ this entire fine image is the second coordinate and also the kernel over the compact coordinate. The original affine action, including the offsets relative to the specified origins, factors through it. Its witnesses are given in part 2 of Lemma~\ref{lem:literal-state-coefficients}. The support requirement is empty even on further restrictions of the trivial compact coordinate. Thus part 3 of Definition~\ref{def:interfaces-contracts-comparison} applies to this update.

\textup{(3)}\enspace \emph{Witnesses and support.} For the affine return, the permutation witnesses, the decorated kernel condition and the corresponding linear readings for a common tuple are supplied by Lemma~\ref{lem:literal-state-coefficients}. A fixed evaluation uses a genuine subquotient on its aligned grade by Lemma~\ref{lem:literal-affine-fiber}. At a trivial vertical type the action descends to the true top after removal of the vertical translations.

For a pure translation the entering residual direction has dual $D/D_+$ of Definition~\ref{def:literal-field-entrance} and Lemma~\ref{lem:interfaces-products-eliminate}. For the packet with $m(B)$ nilpotent of order prime to $p$ it has dual $D/D'$ using the packet definition of $D'$ in Proposition~\ref{prop:literal-packets-coprime}. Apply parts 3 and 4 of Definition~\ref{def:literal-field-field-output} at the restricted group on which the evaluation is made, with the common lifts of part 4.

In a current evaluation the tested grade can be smaller than the original direction. The guarantee applies also to these restrictions and subquotients. Thus the affine call has all three requirements of second-coordinate size, witness and support. The argument uses the true group after its predecessors, without extending an affine action across an omitted point clause.
\end{proof}
\fi

\section{One correction after the separate witnesses}\label{sec:kernel-selection}
\ifoutline\else

Consider just the linear algebra of a projection on four slots over $\F_p$. Write $e_j$ for the coordinate vectors, identified also with their coordinate functionals. Suppose
\begin{equation*}
       d(A_0)=\langle(1,1,1,0)\rangle,\qquad
       d(B)=d(A_0)+\langle e_4\rangle.
\end{equation*}
Choose the sublists $\{1,2\}$ and $\{3,4\}$. The first has the test $e_1-e_2$ and the second has no test. Thus
\begin{equation*}
       D_+=\langle e_1-e_2\rangle,\qquad
       D'=D_++\langle e_1-e_3\rangle,\qquad
       D=D'+\langle e_4\rangle.
\end{equation*}
The separate tests allow a displacement $(a,a,b,c)$. Comparing the first and third coordinates makes the witnesses compatible over the larger translation group. The fourth coordinate must still vanish for a correction in the true group. When these two tests have succeeded we remove $(a,a,a,0)$ all at once. We need no assumption that this illustrative choice of sublists arises in a field calculation.

\begin{lemma}\label{lem:literal-kernel-selection}
At a pure translation of height $s$, suppose that all strictly shorter comparisons and the literal selected-sublist comparisons at this entrance can be performed. Then the pure translation is solved using these comparisons and the two inputs of Definition~\ref{def:literal-kernel-extension-oracles}. The answer is the original raw zero test in the entering system. Its temporary projections are not extra conditions required at a subsequent restart.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The original spaces.} Work before the new zeros. Use the attained true maps and their narrowed envelope as in Proposition~\ref{prop:literal-state-boundary}. At this time compute $A_0,B$ and their full displacements. Since $m(B)=1$ the displacements are homomorphisms there and their images are the $\F_p$-spans of the displacements of generators. Form $D,D'$ at this entrance.

Use Lemma~\ref{lem:literal-field-detector}. If $R=1$ take no selections and put $D_+=0$. In the moving case perform the prescribed split of Definition~\ref{def:literal-field-marked}. The branches are transported by their representatives and each is a full comparison for its candidate subgroup. A split at the top leaves $A_0,B$ unchanged. Use the full word family in that branch. In the stationary case use Definition~\ref{def:literal-field-augmented} with all its actual anchor addresses and their original subsets. In either of the latter cases write $u$ for a selector and $J_u$ for its selected sublist. Compute
\begin{equation*}
    D_+=\sum_u \bigl(D'\cap\cM[J_u]^*\bigr),
\end{equation*}
where duals of the selected sums are included by zero extension. These spaces refer to the original family of positions. They can be computed by elimination using generators of the translation groups, independently of success at any selected zero.

\textup{(2)}\enspace \emph{The literal children.} For each selector alignment prescribe the indicated move on the \emph{literal} comparison. The added data are determined by $\sigma$ by Lemma~\ref{lem:literal-field-pins}. Solve the zero condition on the entire selected sublist there with that alignment. The child starts with this literal system and the stated pins. It does not inherit a second copy of the omitted ordered equations of the true reference. Its kernel at the original shared identity is $B$ and its linear action there is trivial on the selected summands. A child with empty selection uses just its original comparison and prescriptions. An impossible alignment gives an empty entry. Include the actual homogeneous entries as well.

Use the indexed comparison of Lemma~\ref{lem:literal-prefix-prefix} on the completed tables. A marked word is read through the higher action, with its prescribed order, type and lengths. An augmented index is read through its actual original paths, including the stipulated sibling and coefficient qualifications. At a prescribed path step the actual stationary map can be taken higher.

A specified affine child and the preceding data determine the corresponding shift. The remaining qualifications are the higher or actual path readings in Lemma~\ref{lem:literal-field-pins} and Lemma~\ref{lem:literal-state-coefficients}. No new independently moving local frame is used as a bare sibling. In particular any tests on moving incidence names at a fixed pair were grouped into one position comparison by Corollary~\ref{cor:literal-prefix-pairs}.

The terminal comparison for each $u$ supplies a single witness including all its coupled slots. At the final merge use the designated true reference. Share all of $\sigma$, which includes the actual higher pins of the pure comparison. The common movement is a variable throughout this projection. The work of achieving it consists of the fixed operations and strictly shorter comparisons of the prefix procedure.

\textup{(3)}\enspace \emph{Projection.} To see exactly what has been tested, let $a$ be a true reference map with shared value $\sigma(a)$. Denote by $J_{\sigma(a)u}$ the target sublist at the image of selector $u$. On the target side the kernel of the literal comparison at fixed $\sigma$ is $B$. Thus
\begin{equation*}
    \text{each }u\text{ has a zero witness over }\sigma(a)
    \Longleftrightarrow \operatorname{pr}_{J_{\sigma(a)u}} d(a)\in \operatorname{pr}_{J_{\sigma(a)u}} d(B) \quad\text{for every }u
    \Longleftrightarrow d(a)\in D_+^\perp,
\end{equation*}
by Lemma~\ref{lem:interfaces-products-eliminate}, with $D_+$ taken at the target. This includes the empty selection case. All of the true $A_0$ is still available as the shared-identity image on the reference. Each of its maps has displacement in $d(B)$ and the other witnesses can use the identity above shared identity. Use the actual witnessing product for the attained comparison. Its reference affine direction is now
\begin{equation*}
    D_+^\perp/d(A_0).
\end{equation*}
On its dual use the exact sequence of Lemma~\ref{lem:interfaces-products-eliminate}, always with the previously computed spaces. In the moving branch $D'/D_+=0$ by the field output. In every branch Lemma~\ref{lem:literal-kernel-admission} applies.

\textup{(4)}\enspace \emph{The true correction.} Apply the pure form of Proposition~\ref{prop:literal-affine-affine-return} with $E=D_+$. On the witnessing product each current shared-identity element has its reference in the earlier $B$. The linear invisibility hypothesis therefore persists. At this height the fixed evaluations use only the fully invisible tables. The final correction uses the original $A_0$ and all its true lifts.

Return in the original group, retaining precisely its entering predicates and the literal zeros on the original family. Where there was a split, finish this calculation separately in every branch, undo the identifications and merge by Proposition~\ref{thm:basics-model-answer}. Branches covered the admitted higher motions and added no permanent equations beyond these zeros. This proves the claim for both homogeneous groups and the cross.
\end{proof}
\fi

\section{Termination and simultaneous domain bounds}\label{sec:kernel-termination}
\ifoutline\else

We have one induction on height, and within it an induction on the remaining number of subset selections in a single pure calculation. A prefix table can also involve many computations in succession. We count each level of a prefix if it still has a child to be used in a product. When an operation returns a coset on the same domain, retain the coset together with the predicates and projections still needed. The search that gave the coset has ended and does not contribute another nested call.

\begin{lemma}\label{lem:literal-kernel-termination}
The literal comparison has a well-founded execution under Definition~\ref{def:literal-kernel-extension-oracles}. The number of simultaneously live strictly nested comparisons is bounded by a fixed polynomial in $2+x+B_0$. The retained powers needed in Lemma~\ref{lem:literal-kernel-admission} and Lemma~\ref{lem:literal-state-retained} are bounded independently of that polynomial. Intermediate ordered tests have the designated domains of Proposition~\ref{prop:literal-state-boundary}.
\end{lemma}

\begin{proof}
Freeze the synchronized paths on the original orbits with $u=\alpha$. There are at most $H_*=O_a(\sqrt x)$ nontrivial heights, allowing the terminal padding of Definition~\ref{def:literal-state-history}, by Lemma~\ref{lem:interfaces-paths-cost}. The field allowance $B_s$ is indexed by the original shared height even if later restrictions fix many of these paths. At a fixed height use Lemma~\ref{lem:literal-state-order}. We detail the possible recurrences.
\begin{itemize}[leftmargin=1.8em]
\item The pure operation of Lemma~\ref{lem:literal-kernel-selection} can require selected literal subsets at the same height. Enter those tests on their original literal systems before a new zero projection. Each nonempty continuation preserves the same raw characteristic and is itself pure.

Part 2 of Definition~\ref{def:literal-field-field-output} bounds the length of a chain by $O_a(x)$. Empty selections terminate immediately. Different selector alignments give separate calls, followed by the projection over their completed answers. Every new recursive comparison of paths during this projection or in a pure fixed evaluation is at strictly shorter shared height. Indeed there is no pending extra common mark in either case, by Lemma~\ref{lem:literal-state-order}.
\item The central discrepancy steps of Lemma~\ref{lem:literal-prefix-blind} and Lemma~\ref{lem:literal-prefix-marks} call pure translations. The prime-to-coefficient packet first uses pure translations in its pinned comparisons. The matches and second affine return can use the central steps. Its affine direction has the original packet dual of Lemma~\ref{lem:literal-kernel-admission}. An active elementary packet uses these operations with its local map prescribed in the anchored test. It has the required ambiguity by Lemma~\ref{lem:literal-packets-anchor}.
\item A general local-map task uses these operations and the anchored frame and link computations of Corollary~\ref{cor:literal-links-progress}. An unrestricted shared-linear task can now apply that local-map routine. A restart on the same domains retains its attained restriction, after finishing the work for the previous strict change. Its decreases use Corollary~\ref{cor:literal-links-progress}.

Successive affine grades have the strict dimension descent of Proposition~\ref{prop:literal-affine-affine-return}. Within an anchor test or a comparison of Lemma~\ref{lem:literal-prefix-blind}, a longer central series, a further orbit, a propagating set of reached vertices or more incidences give successive steps on the same lists. They produce no recursive call to a fresh copy of their enclosing task at the same height.
\end{itemize}
There are two independent reasons an outstanding call can proceed to the same kind of task. A shorter comparison decreases the shared height. A pure selected child at the same height advances one step along a bounded chain. Together with the order of the other operations this proves termination. Equivalently one can induct upwards on the shared height, at each height first using induction backwards along the bounded chains of selected calls for the pure operation. The central, packet, local and shared-linear calculations then follow in order. At zero shared height the shorter calls are absent.

For counting live locations we may charge separately every prefix level still being processed. An ordinary index contains a bounded number of original path endpoints with their qualifying labels, so has length $O_a(1+H_*)$ when the paths are read in order. A marked prefix has length $O_a(1+B_s+\poly_a(x))$ including type indicators.

There are only a bounded number of nested kinds of ancillary comparisons between the transitions just listed. Parallel comparisons use their own disjoint copies. More explicitly let $b$ bound the number of processing levels for one index, including any type and terminal letters. Then $b=\poly_a(2+x+B_0)$. Between successive strict decreases of height we can charge $O_a((1+x)(1+b))$ locations. This allows the bounded list of other operations and even a prefix computation of length $b$ at every step of one chain of selected children. We may thus bound the number of locations on one nested calculation by
\begin{equation*}
            O_a\bigl((1+H_*)(1+x)(1+b)\bigr).
\end{equation*}
This is polynomial in $2+x+B_0$. In particular serial restrictions on the same tables are implemented iteratively. Lemma~\ref{lem:literal-physical-depth} bounds depth in the tree of earlier comparisons. It gives no bound on the number of successive computations at one table.

At any one nested location the new stipulated positions, active slot family and active roles are on the original lists of Lemma~\ref{lem:literal-state-retained}, part 1. This bound on a single list works before bounding the number of live families, as in Lemma~\ref{lem:literal-field-rank}. During a selected chain the surviving list is a sublist of the original one. A prescribed word is a restriction through the top, and an augmented pin uses its actual original positions.

During a shorter comparison the new active roles use the original parents and the one immediate sibling. At a given raw affine operation the ordered grades use that same list and no more than its original dimension many successive grades. Each such dimension is $2^{O_a(k)}$ by Lemma~\ref{lem:literal-field-rank}. Additional lists or higher coordinates currently live are from the nested locations just bounded. Completed private computations do not contribute new active lists on this reference.

Consequently a disjoint union of all these actual retained presentations has degree $2^{O_a(k)}$ at the common floor. Indeed $\log(2+B_0)=O_a(x^4)$, so the polynomial count of nested locations costs $O_a(x^4)$ in the logarithm, absorbed in $O_a(k)$. This verifies the live conditions of Lemma~\ref{lem:literal-state-retained} and Proposition~\ref{prop:literal-state-boundary}.

One can apply the same count to an initial segment of a calculation, up to a proposed first excess of live locations. The single-list estimates hold there, and the subset bound applies already to these nonempty successive selections on their entering systems. The nesting count above prevents such an excess. This establishes the bounds without presupposing admission for a longer, uncontrolled sequence of calls.
\end{proof}
\fi

\section{The cost of the stored copies}\label{sec:kernel-complexity}
\ifoutline\else

The bound just obtained is for one nested calculation. All the copies at a product must also be paid for, including the products which have already been computed and are now carried in their parent. We do this on the original permutation actions by taking disjoint unions. We measure a log degree by $\log(2+m)$ for a domain of size $m$.

\begin{lemma}\label{lem:literal-kernel-complexity}
Let $I_0$ denote the original input length. Under Definition~\ref{def:literal-kernel-extension-oracles}, there is an implementation with auxiliary log degree at most $P(2+x+B_0)k$ and parameters counted in $U$ of Definition~\ref{def:interfaces-contracts-sizes} at most $P(2+x+B_0)$, for a fixed polynomial $P$. With each call to part 2 of Definition~\ref{def:literal-kernel-extension-oracles} counted as one operation after the preparation of its input, the work and number of calls are bounded by
\begin{equation*}
    (I_0+2)^{O(1)}
    2^{P(2+x+B_0)\,k\log(2+k)}.
\end{equation*}
After initial compression the explicit descriptions kept by the literal reduction have log length at most $P(2+x+B_0)k$, enlarging $P$ if needed. These include the prepared inputs and compressed answers of the calls. The workspace inside such a call is excluded. For $\log k\Ge c_* x^4$ with $c_*$ sufficiently large, the total time including the retained operations is
\begin{equation*}
    (I_0+2)^{O(1)}\,2^{O_a(k^2/x)}.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Explicit presentation.} Write $u_0=2+x+B_0$. Use Lemma~\ref{lem:interfaces-model-low-cover} once if necessary, with polynomial cost in $I_0+2$. In the initial input replace repeated colors by indices, compress the given generator lists and evaluate all specified images on a compressed list. Keep the original domain to lift the final permutations. Extra supplied color lengths, generator lengths and their input processing cost only a polynomial in $I_0+2$.

The bounds of Definition~\ref{def:interfaces-model-entry} on explicit auxiliary domains, incidences and table lengths give log size $\poly_a(u_0)k$ after this normalization, since $2^{x^4}$ fits this polynomial. This same polynomial bounds the number of successive letters in one initial index or marking word. The full table may contain exponentially many entries. A bounded input clause can use its full ordered table on its indicated operands. An addressed variable-arity entry uses its actual individual links. No new set of all tuples of that arity is formed.

On a fixed auxiliary degree $m$ store each group by a compressed list on its actual domain. For example a generating list compressed to length at most a fixed polynomial in $m$ exists by adjoining a generator only when outside the subgroup so far, since $\log |\Sym(m)|\Le m\log m$. At a projection store generators on the joint domain or the lifts of compressed generators and the old kernel.

Compute with the actual permutations and their indicated images using Proposition~\ref{thm:basics-groups-operations}. Products of previously returned words can be evaluated there before another restriction. If programs in the initial generators are required, obtain them on the original input group by constructive membership at the end. This avoids nested expansions of program lengths.

\textup{(2)}\enspace \emph{Lists and degrees.} An ordinary index or any of its prefixes uses at most $O_a(1+H_*)$ successive choices from retained alphabets. By Definition~\ref{def:literal-field-field-output} the log counts for a field comparison, including all marked or augmented prefixes, are at most
\begin{equation*}
    O_a(k(1+B_0))+\poly_a(x)\log(2+k),
\end{equation*}
with the last term allowing the outer branches. All fixed tuple powers of these lists, including the required source and target pairs, have log size $\poly_a(u_0)k$. Even when constructing one table from its immediate child tables the copies are on disjoint domains. A product of at most $N$ such pieces of degree at most $m$, with additional coordinates of degree $m_1$, has degree at most $Nm+m_1$. The factor from a new copy family therefore \emph{adds} $\log N$ to a bound for the log degree, apart from the separate new alphabets.

These statements apply to all copies with their full preimages in Lemma~\ref{lem:interfaces-products-returned}. A fixed-arity tuple enumeration on an auxiliary domain can be performed as temporary data. Its tuples need not be retained as the ambient degree at every subsequent step. New permanent position lists come from the original path and role lists, prescribed projections on retained alphabets, and the stated disjoint products.

In particular a simultaneous pair test uses a joint action induced from the two actual domains. A returned group is compressed on its entering domain before any new restart. A completed prefix item, while needed in its parent table, can retain the disjoint copies representing it, with their incidence to that item.

More explicitly let $L$ be the largest child log degree $\log(2+m)$ at a product and $m_1$ the degree of its additional coordinates. For $N\Ge1$ pieces the new log degree is bounded by
\begin{equation*}
    \log(2+Nm+m_1)\Le 1+\max\{\log N+L,\ \log(2+m_1)\}.
\end{equation*}
Apply this to the largest child at every product. The exponent on $m$ in the degree update is one. To iterate, suppose $L_*$ bounds the log degrees of the initial and additional alphabets and $N_*$ bounds the number of pieces at every product. Each of $L_*$ and $\log(2+N_*)$ is at most $\poly_a(u_0)k$ by the individual list counts. After at most $\ell$ nested products on any path the log degree is then at most
\begin{equation*}
           L_*+\ell\bigl(1+\log(2+N_*)\bigr).
\end{equation*}
Indeed this bound at $\ell+1$ follows immediately from the preceding inequality at $\ell$, using the larger child bound even for a shorter branch.

Thus a polynomial number of live locations and intervening prefix levels by Lemma~\ref{lem:literal-kernel-termination} costs at most $\poly_a(u_0)k$ in the auxiliary log degree. This bound uses addition down each path in the copy construction. For example, even charging all prefix levels of a marked product the entire list count at each level costs at most a polynomial in $u_0$ times $k$. There is no additional iterated fixed power of the hidden degree.

On one raw family, matrices and their flags use dimension $2^{O_a(k)}$ by Lemma~\ref{lem:literal-field-rank}. The primes, actual alphabets, frame lists, coefficient covers and projected maps have retained bounds by Lemma~\ref{lem:literal-state-retained} and Lemma~\ref{lem:literal-state-coefficients}. The field operations use the original spaces to compute the row sums. Retain a basis after adding a subspace.

Linear arithmetic and evaluation of the permutation and matrix homomorphisms have fixed polynomial costs in the corresponding descriptions and characteristics. Tables can be stored by one compressed coset per actual ordered pair on its indicated domain. Include in a retained call the compression of its answer on the entering domain. This takes time polynomial in its input and output lengths, which preserves its time bound. Successive affine grades use a flag and matrices on their original family. A strict group restriction is recorded by its result on the same domains.

Permanent literal predicates and their incidence can be kept once at their actual occurrence, with earlier occurrences referenced on a copy or copied along with it. A new table entry keeps the indicated image, kernel or projected condition on that domain. It need not contain nested descriptions of the computational searches producing its generators.

It follows that internal log lengths are at most $\poly_a(u_0)k$. The auxiliary coefficients in Definition~\ref{def:interfaces-contracts-sizes} are polynomial in $u_0$. The inverse cuts and the compact order coefficient are polynomial in $x$ and the support parameter is at most $B_0$. The retained constants are fixed by Lemma~\ref{lem:literal-kernel-termination}.

\textup{(3)}\enspace \emph{Branches and iterations.} Apart from shorter or nested calls, the prefix algorithm uses the actual pairs of prefixes and immediate siblings, the prescribed pin trials and successive next-map stages. Their total number for a product is bounded by a polynomial in the list population and the number of heights. At a fixed table the strict decreases in Corollary~\ref{cor:literal-links-progress} are polynomial in the degree and explicit sizes.

This count uses the original permanent domains of that task. More specifically a strict group restriction costs at least one unit of log order and a nonempty legal entry shrinks by at least a factor two at a strict restriction. Further tests in a chief series are bounded by the corresponding log order. Linear flags and successive grades have length bounded by their original dimensions. Frame closures use the fixed lists of Lemma~\ref{lem:literal-frames-frames}.

In one traversal the reached set only increases. A new traversal at a strict restriction is charged to that restriction. All loops here can use one permanent continuation with its attained restrictions. In particular when a fixed set of cases for a pinned image has to be combined, complete that particular test, take the union or the projected restriction as specified, and continue on the compressed answer.

Consequently the number of immediate nested calls and the ordinary work at one location are bounded by
\begin{equation*}
    2^{\poly_a(u_0)\,k\log(2+k)}.
\end{equation*}
This includes the local field cost of Definition~\ref{def:literal-field-field-output}. A sequence of strict changes of one table makes at most its stated polynomial number of such batches. It does not branch into independent future restarts. The two homogeneous calculations, possible transport of a cross, and the original orbits add factors with logarithms within the same bound.

Multiplying the call bounds down the polynomially many nested locations of Lemma~\ref{lem:literal-kernel-termination} gives the asserted ordinary estimate. Processing the prefix tables in order of decreasing prefix length allows one to count each pair once per table, even when its answer is used on many copies.

\textup{(4)}\enspace \emph{Admission and total time.} Take one fixed polynomial majorizing these bounds. Since
\begin{equation*}
    \log u_0=O_a(x^4),
\end{equation*}
we can choose $c_*$ after the polynomials so all the required $U^{O_a(1)}$ floors hold and
\begin{equation*}
    xP(u_0)\log(2+k)\Le k.
\end{equation*}
For instance bound all the needed fixed powers of $u_0$ by $k^{1/4}$ at this floor and use $\log(2+k)\Le k^{1/2}$ for large $k$. Each retained call therefore costs $2^{O_a(k^2/x)}$ times a polynomial in its explicit length by hypothesis. The product of the ordinary count and the maximum such time gives the stated bound after adding their logarithms. The exponent on $I_0+2$ is fixed by the initial and final processing and the compressed calculations above.
\end{proof}
\fi

\section{The literal extension theorem}\label{sec:kernel-kernel}
\ifoutline\else

The next theorem is conditional only on the two inputs stated at the beginning of this chapter. In particular, the affine subroutine used here does not ask this theorem to solve another literal comparison of the same kind. Its application of a lifting algorithm will use the generated case. We shall give that order explicitly when proving the subroutine.

\begin{theorem}\label{thm:literal-kernel-kernel}
Assume the two inputs of Definition~\ref{def:literal-kernel-extension-oracles}. For the literal input of Definition~\ref{def:interfaces-model-entry} at $\log k\Ge c_*x^4$, with $c_*$ sufficiently large after the fixed constants, one can compute the complete string answer, including the two homogeneous groups and all preimages on the entering domains, in deterministic time
\begin{equation*}
    2^{O_a(k^2/x)}(I_0+2)^{O(1)}.
\end{equation*}
Here $I_0$ is the input length. The use of higher coordinates has the original compact projection, with fixed-power retained degree conventions throughout. In particular the input does not have to supply faithful retained actions for arbitrary quotients formed during the comparison.
\end{theorem}

\begin{proof}
Use the synchronized paths of Lemma~\ref{lem:interfaces-paths-paths} on the original transitive orbits of query positions, including their transports to the other side. A comparison of terminal colors on all interpreted copies is the original string condition by the unique interpretation.

Process the original orbit families successively, retaining all previously completed raw equations. An empty family contributes no restriction. The admissible kernel at the entrance is recognized by the supplied predicates, including the indicated chart decoders and incidences as in Lemma~\ref{lem:interfaces-records-recognition}.

At every subsequent call use Proposition~\ref{prop:literal-state-boundary} on the designated system. The restrictions of its two groups give the original shared actions and genuine local roles. At a pure translation Lemma~\ref{lem:literal-kernel-selection} gives the exact return in the order of Lemma~\ref{lem:literal-kernel-termination}. The other affine return uses Proposition~\ref{prop:literal-packets-coprime} and Proposition~\ref{prop:literal-affine-affine-return}, with the original packet dual.

The anchored tests, strict restarts and nonabelian frame equations now solve the local-map and shared-linear tasks by Corollary~\ref{cor:literal-links-progress}. All the fixed-address and affine operations in this induction are admitted by Lemma~\ref{lem:literal-kernel-admission}. At each smaller height the local-map procedure compares the next stationary maps, and the pure translation procedure compares the next affine shifts by their covector evaluations. These are the two shorter comparisons required by Lemma~\ref{lem:literal-prefix-prefix}. At height zero there are no such comparisons. This proves the induction up to the full terminal tasks.

At a restriction every genuine solution is retained among the candidates, taking the union over the branches of a split. Each projection is followed by the indicated lifting operation with all its kernel choices. Retain a successful representative with the complete homogeneous group, and on a failed cross keep the two self-comparisons. By Proposition~\ref{thm:basics-model-answer} the returned maps are exactly the required ones on the entering domains. Apply Lemma~\ref{lem:literal-kernel-complexity} for the claimed bit time.
\end{proof}

We will prove the second input first. Our starting point is a compact group and a list of its large classical factors. The product of the orders of those factors could itself be $2^{\Omega(k^2)}$. We shall make comparisons on their natural alphabets and exploit the restrictions on the coefficient actions. The bound on those actions that depends on the old words will then be proved in the parts on the field comparisons.
\fi
\space%
\fi

\ifnum\LastChapter>30
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{The linear comparisons}\label{part:coefficients}
\chapter{Lists of classical factors}\label{ch:products}
\ifoutline\else
Consider a product of $s$ matrix groups, each of order at most $M$. The action we need to compare might be defined on a subgroup of the product, with the entries at some positions determined by those at others. We can afford a fixed power of $M$ in the running time. We cannot afford a power of $M$ depending on $s$.

This is the problem of intermediate orders encountered by \citet[Appendix~K.3]{HJSub26}. Our application has more structure. Apart from one extra coordinate, the positions to be listed come with natural matrix actions in the characteristic of the coefficient space. We use the comparison at named positions of \citet[Chapters~18--22]{YeChuLin}, keeping a separate bound on each group list. A central cover introduced in a change of group will still have log order bounded by a constant times the maximum \emph{original} log order.

Groups in other characteristics enter in a different way. There we can restrict the weights of a unipotent subgroup by counting their conjugates. We develop the matrix estimates for that argument in the latter part of the chapter.
\fi

\section{One bound for a list and another for the vectors}\label{sec:coefficients-products}
\ifoutline\else

A matrix group on $\F_q^a$ has a vector list of size $q^a$. Its entire group table can be much bigger. But a group using that same vector space may also have order much smaller than $q^{a^2}$. For example, $\SL_2(q)$ on the direct sum of many copies of its natural module still has order $q(q^2-1)$. We shall charge the actual order when we construct a table and the vector width when we select vectors and linear forms.

\begin{definition}\label{def:coefficients-products-labels}
For $1\Le i\Le s$ let $G_i\Le\GL_{a_i}(q_i)$ be individually listed groups with $a_i\Ge 1$ and all $q_i$ powers of one prime $p$. Let $P$ be a solvable permutation group, possibly trivial. We are given generators of a group
\begin{equation*}
    H\Le P\times\prod_{i=1}^s G_i.
\end{equation*}
The generators act on the union of the permutation domain and the regular domains of the lists. The elements of $H$ are labels. A projective action on a vector space $V$ over a finite field $F$ of characteristic $p$ is given by invertible matrices on generators. The relations hold up to nonzero field scalars. A supplied unital $F$-algebra $B\Le\End_F(V)$ commutes with those matrices.

For $v,w\in V$ seek all labels $g\in H$ with
\begin{equation*}
    \rho(g)Bv=Bw,
\end{equation*}
where $\rho(g)$ is any lift of the projective action. This is the cyclic-space problem. A correcting unit is a $c\in B^\times$ with $c\rho(g)v=w$. Changing the lift by a nonzero scalar leaves the comparison unchanged and only rescales the correcting unit.

To use the right actions of \citet[Definition~19.1]{YeChuLin}, transpose the vectors, matrices and algebra. Then $v^{\mathsf T}\rho(g)^{\mathsf T}c^{\mathsf T}=w^{\mathsf T}$ is the same correction on row vectors. Explicitly, use the right action $g\mapsto\rho(g^{-1})^{\mathsf T}$. Invert the labels of the answer to recover the required maps in our convention. A correcting unit on row vectors is transposed back, adjusting for the scalar of the chosen lift.

Write
\begin{equation*}
    \begin{gathered}
        w_i=a_i\lceil\log q_i\rceil,\qquad W=\sum_i w_i,\qquad r=\max\bigl(\{3,\lceil\log(s+2)\rceil\}\cup\{w_i:1\Le i\Le s\}\bigr),\\
        e=1+\max\bigl(\{0\}\cup\{\lceil\log |G_i|\rceil:1\Le i\Le s\}\bigr).
    \end{gathered}
\end{equation*}
Thus $r$ bounds an individual width and the log position count, $W$ is the total width, and $e$ bounds the log order of an individual group. Let $I$ majorize $16$, $p$ by value, the input lengths, the field degrees, permutation degrees and matrix dimensions. The prime dimension of $V$ means its dimension over $\F_p$.
\end{definition}

Theorem~22.9 of \citet{YeChuLin} bounds the logarithm of the cost, apart from a polynomial in the data, by $O(W+r^2)$. The term $r^2$ is too large when $r$ is of order $k$ and the groups themselves have log orders only $O(k^2/x)$. We need the following variant. The last term in its exponent pays for enumerating the accumulated small groups.

\begin{lemma}\label{lem:coefficients-products-maximum}
The cyclic-space problem has a deterministic complete answer in bit time
\begin{equation*}
    I^{O(1)}\,2^{O(e+r\sqrt W+r^{7/8}W)}.
\end{equation*}
One may request a correcting $B$-unit for a successful label.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Initial cases.} Test zero vectors directly. If $W=0$, use the solvable case of \citet[Lemma~21.7(b)]{YeChuLin}. When $r$ is absolutely bounded, enumerate the joint listed image, whose log order is at most $rW$. For each image use the solvable kernel after pulling the target back by the selected representative.
Merge by Proposition~\ref{thm:basics-model-answer}. We henceforth take $r$ sufficiently large. It satisfies $r\Le W+3$.

\textup{(2)}\enspace \emph{Recursion from the companion results.} We use \citet[Definitions~18.1, 20.1 and~20.8--20.9, Lemma~20.11 and Proposition~20.12]{YeChuLin} to remove batches of positions, and \citet[Proposition~22.6 and Lemma~22.7]{YeChuLin} when a comparison retains all its positions but the group has become more restricted. In these results an active position $i$ has two representations in characteristic $p$, each with central kernel,
\begin{equation*}
    \psi_i:G_i\longrightarrow\GL_{a_i}(q_i),
    \qquad \eta_i:G_i\longrightarrow\GL_{n_i}(Q_i).
\end{equation*}
The first representation gives the inherited width $w_i$. The second supplies the vectors and covectors used in frame tests. Initially both are the given inclusion. A passive position stays in every complementary comparison, with no further frame tests there. At entry only $P$ is passive. As in \citet[Definition~21.6]{YeChuLin}, a group is small here if every nonabelian simple section has log order at most $\lceil r^{7/4}\rceil$.

Take the constant frame parameter $t$ large enough that the contraction constant divided by $t$ in \citet[Proposition~22.6]{YeChuLin} is at most $1/2$. Start a tree at level $j=0$. There are three types of continuation.
\begin{itemize}[leftmargin=1.8em]
\item A complementary comparison drops a batch of active positions and stays in the same tree. Its answer is used to impose a condition on labels for the original positions. All the batch conditions at a node are imposed together before its residual comparison.
\item At most one residual comparison leaves a given node with unchanged module and a restricted group. For every nontrivial perfect subgroup $Y$ of this residual group acting trivially at all passive positions the second representations satisfy the movement gap
\begin{equation*}
    \sum_{i\ {\mathrm{active}}}
       \Bigl(\dim[X_i,Y]+\codim_{X_i} X_i^Y\Bigr)>4t.
\end{equation*}
Here $X_i=\F_{Q_i}^{n_i}$ with action through $\eta_i$, and $[X_i,Y]$ is the span of the differences $yu-u$ on $X_i$. Dimensions in this sum use the respective matrix fields. This is the hypothesis allowing a change of group. Each comparison from the change starts a new tree at level $j+1$.
\item At a terminal node enumerate the remaining active image and compare on the passive part. After $J=\lceil\log r\rceil$ changes go directly to enumeration.
\end{itemize}
In particular a sequence of residual comparisons cannot increase the depth of a single tree.

\textup{(3)}\enspace \emph{Bounds at one level.} At level $j$ let $W_c$ be the total current inherited width, counting all accumulated passive matrix positions. Let $n_i,Q_i$ be the dimensions and field sizes for the active second representations. The level bounds of \citet[Lemma~22.7]{YeChuLin} apply at every node. In particular,
\begin{equation}\label{eq:list-level}
    \begin{gathered}
        W_c\Le W,\qquad \sum_{i\ {\mathrm{active}}} n_i^2\log Q_i\Le 2^{-j}rW,\qquad z_c:=\sum_{i\ {\mathrm{active}}}\log|\ker\psi_i|=O(W/\sqrt r),\\
        n_i\lceil\log Q_i\rceil\Le C_1 w_i,\qquad \log|G_i|\Le C_1 n_i^2\log Q_i,\qquad \log\max_{g\in G_i}|g|\Le C_1 w_i.
    \end{gathered}
\end{equation}
The last line holds for each current active position $i$, with $w_i\Le r$ and $C_1$ absolute. The passive groups are small and each passive matrix position has log order $O(r^{7/8}w_i)$. These bounds apply to the full preimages during a change.
Indeed the old passive projection is kept on its joint domains, the active labels are inflated to the paired covers in \citet[Proposition~22.6]{YeChuLin}, and the module action is pulled back from the attained subgroup only. The hypotheses for the next step are the level bounds and, for a change, the gap obtained at the node.
We may choose a common integer frame width bound $r_0=O(r)$ which also majorizes $t,3$ and $\lceil\log(s_c+2)\rceil$ for the current number $s_c$ of matrix positions. Indeed there are at most $W$ current matrix positions, $W\Le sr$, and every second width is $O(r)$.

\textup{(4)}\enspace \emph{Controlling a single list.} Each new active group is a product over a common simple quotient $T$,
\begin{equation*}
    J_T\times_T\widetilde T.
\end{equation*}
The image $J_T$ of the chosen component on an inherited simple summand has center contained in its commuting field, of log size at most the new width. The second model $\widetilde T$ has scalar kernel of log size at most $\log Q_i$. Also $T$ is a section of a preceding active group. This gives the bound
\begin{equation*}
    \log |J_T\times_T\widetilde T|\Le\log|T|+O(r).
\end{equation*}
We claim that $e$ already bounds the log order of every new simple quotient $T$. Indeed all nonabelian simple sections at any current active position occur as sections of individual original listed groups. To prove this, restrictions and deletions need no argument. For a newly formed pair the kernel of its map to $T$ is central. A surjection from a subgroup of the pair onto a nonabelian simple group kills the intersection with this kernel. The simple section thus occurs in $T$, which was itself a section at a preceding active position. This proves the assertion by induction.

By the rule for introducing a new active position, $\log|T|>\lceil r^{7/4}\rceil$. Consequently
\begin{equation*}
      \log|J_T\times_T\widetilde T|
                     \Le \log|T|+O(r)=O(e).
\end{equation*}
This bound is uniform in the number of changes. Each new passive matrix group is an image of a subgroup at an old position, so the same estimate applies to its list.

We check the actual construction, since the stated work bound in \citet[Proposition~22.6]{YeChuLin} allows a term $2^{O(r^2)}$. In its proof the semisimple modules, large components, central kernels, individual and pair images and their lifts are computed on subgroups or sections of the supplied lists. Products of all active lists are kept by generators.
For example the semisimple image is obtained by mapping the attained projection in $G_i$ to its simultaneous action on all composition factors of the first module. Even its full list has at most $|G_i|$ entries. The normal restriction at that position can be computed by testing these entries on the moving summand against the listed image of its large subgroup.
The kernel imposing all these restrictions uses a disjoint union of local quotient actions. Testing two projections for a common simple diagonal uses at most $|G_i||G_{i'}|$ entries, including two projections from the same original position. The searches for classical models run in time polynomial in $|T|$ by \citet[Proposition~5.7 and Lemma~22.4]{YeChuLin}. It suffices to test models with $Q^{n^2}\Le |T|^{64}$.
Forming a paired cover uses two individual lists. The field characteristics in all inherited and new models are $p$. Hence before the translates are enumerated this construction costs $2^{O(e)}$ times a fixed polynomial in the current data. In particular the bound $2^{O(r^2)}$ obtained by replacing each group with the size bound for a full matrix group is unnecessary.

\textup{(5)}\enspace \emph{Comparisons at a change.} Write $H_c$ for the group of the residual comparison and $m$ for the prime dimension of its module. By \citet[Proposition~22.6]{YeChuLin} we have a normal subgroup $H_0\triangleleft H_c$, an attained passive image $P'_0$, simple groups $T$ and maps
\begin{equation*}
    H_0 \xrightarrow{\ \pi\ } P'_0\times\prod_T T
    \xleftarrow{\ \sigma\ } P'_0\times\prod_T (J_T\times_T\widetilde T),
\end{equation*}
with both arrows onto. Each index $T$ denotes one factor occurrence in the new product, including when two factors are abstractly isomorphic. The index $[H_c:H_0]$ has log $O(W/\sqrt r)$. For some normal $p$-subgroup $D_0\Le N_1=\ker\pi$ of $H_0$ one has
\begin{equation*}
    N_1/D_0\Le Z(H_0/D_0),\qquad
    \log|N_1/D_0|\Le z_c+O(W/\sqrt r)=O(W/\sqrt r).
\end{equation*}
The first arrow requires descent. For each translate of $H_0$ the hypotheses of \citet[Proposition~19.12]{YeChuLin} hold with central order $|N_1/D_0|$. Summing over the translates, the new comparisons on subgroups of the middle image have total prime dimension at most
\begin{equation*}
    [H_c:H_0]\,|N_1/D_0|^3 m
    =2^{O(W/\sqrt r)}m.
\end{equation*}
The overhead per translate is polynomial in that central order and the descriptions. In particular we do not enumerate $D_0$.

The second arrow requires only inflation. Pull a comparison on a subgroup of the middle image back to its full preimage under $\sigma$. This keeps the same prime dimension and all correlations of the labels. Project the returned answer along $\sigma$ before restoring the labels through the descent.

\textup{(6)}\enspace \emph{Cost in a tree.} Put $A_j$ equal to the sum of $1+\lceil\log |G_i|\rceil$ over the active positions at the tree entrance, and $e_j$ equal to their maximum. If there are none, perform the terminal passive comparison. Set
\begin{equation*}
    v=r_0(t+1),\qquad M_j=\max(1,2e_j,\lceil\sqrt{A_jv}\rceil).
\end{equation*}
By the second representation bound in \eqref{eq:list-level}, $A_j=O(2^{-j}rW)$, since even the contribution of the rounding at $i$ is $O(n_i^2\log Q_i)$. Part 4 gives $e_j=O(e)$. Consequently
\begin{equation*}
    M_j+te_j+v=O(e+r+2^{-j/2}r\sqrt W),\qquad v+A_jv/M_j=O(r+2^{-j/2}r\sqrt W).
\end{equation*}
Use \citet[Definition~20.8 and Proposition~20.12]{YeChuLin} for this $M_j$. Give position $i$ mass $1+\lceil\log|G_i|\rceil$. Above the enumeration cutoff one can take positions until first attaining mass $M_j/2$, since a single position adds at most $e_j\Le M_j/2$. Each batch extends this seed by at most $4t$ positions, so its mass is at most $M_j+4te_j$. The estimate for $M_j+te_j+v$ bounds the log cost outside the children and remaining comparisons, apart from a fixed polynomial in the current explicit data. At an enumeration terminal there are at most $2^{M_j}$ images. At level $J$ one can enumerate the full active image of log order $O(W)$. In either situation also enumerate the entire passive matrix image of log order $O(r^{7/8}W)$.
Use solvable comparison on the remaining kernel and merge. No tree is started inside this enumeration.

\textup{(7)}\enspace \emph{Total weight.} Give a node weight $m^2 2^{cW_c}$ with $c\Ge 2C_1$, using the current prime dimension. To check the weight hypotheses of \citet[Proposition~20.12]{YeChuLin}, take active position weights $c_i=cw_i$ and take $c_0$ to be $c$ times the total passive width, constant within a tree. The required inequalities are
\begin{equation*}
    c_0\Ge0,\qquad c_i\Ge 2\log\max_{g\in G_i}|g|.
\end{equation*}
These follow from the individual element-order bound in \eqref{eq:list-level}. They involve the order of \emph{one element}, even though the local enumeration uses the order of the whole group. In fact a batch $B_1$ deletes the factor $2^{\sum_{i\in B_1}c_i}$. Write $b(B_1)$ for the sum over these positions of the logarithms of their maximum element orders. For a single ordered pair of rows, \citet[Proposition~20.7]{YeChuLin} gives
\begin{equation*}
          \sum_h m_h^2\Le 5\cdot 2^{2b(B_1)} m^2,
\end{equation*}
where $m_h$ are the prime dimensions of the children. Since $2b(B_1)\Le\sum_{i\in B_1}c_i$, the sum of their weights is at most five times the weight at the node. 
By \citet[Definitions~18.2 and~20.1]{YeChuLin} a row marks at most $4t$ vectors or linear forms with their positions in the batch. It may also mark up to fourteen vectors at one position. Each mark takes $O(r_0)$ bits including the specification of the position. There are at most $(s_c+1)^{4t}$ ways to extend the seed by at most $4t$ positions, allowing blanks. Since $\log(s_c+2)\Le r_0$, there are $2^{O(v)}$ ordered row pairs over all batches at a node. An edge removes mass at least $M_j/2$. Thus the sum of the weights in a tree is at most its entry weight multiplied by
\begin{equation*}
              2^{O(v+A_jv/M_j)}.
\end{equation*}
At a change the sum of squared dimensions is bounded by the square of the sum. As inherited width cannot increase, the multiplier to the next level is at most $2^{O(W/\sqrt r)}$. The product of the tree and transition factors over all levels has logarithm at most
\begin{equation*}
    O\Bigl(Jr+r\sqrt W\sum_{j=0}^{J-1}2^{-j/2}+JW/\sqrt r\Bigr)
    =O(r\sqrt W+W).
\end{equation*}
We used $r\Le W+3$ and $\log(2+r)=O(\sqrt r)$. Summing over the $J+1$ levels preserves this exponent. Thus both the node count and every current prime dimension are bounded by $m_0^2 2^{O(r\sqrt W+W)}$ for initial prime dimension $m_0>0$.

Recompress generators on the disjoint current domains after every step. Store current fields by absolute bases and the algebra and matrices by their arrays, retaining lifts at the parent. The current regular domains have total size at most $W$ times the maximum list size. A local central splitting uses an extension of degree at most the square of the central order from the descent.
These bounds give a direct fixed polynomial bound on the data at each node in the sizes already charged. Local polynomials are never composed along an entire recursion chain. Hence the node count times the largest local cost gives the stated time. Restore all lifts in the changes and compute the correcting unit in the original module by \citet[Lemma~19.2]{YeChuLin}.
Running the two homogeneous tests separately gives complete stabilizers even in case of failure.
\end{proof}
\fi

\section{One unrestricted coordinate}\label{sec:products-coordinates}
\ifoutline\else

We apply this distinction to a short product. Sometimes we have to retain one arbitrary additional group in the comparison. We can enumerate its projection once. Enumerating all the other coordinates in succession could put a factor $B$ in the exponent of the time bound below.

\begin{definition}\label{def:coefficients-products-coordinates}
Fix $A$ and a parameter $B\Ge 2$. A permutation group $J$ is given with homomorphisms to the factors of
\begin{equation*}
    D\times\prod_{i=1}^s S_i.
\end{equation*}
Call the image of the joint homomorphism the label group. Here $s\Le B$, and $D$ and each $S_i$ have log order at most $Ak^2/x$. The coordinate images can be traversed with lifts at polynomial cost per element in the description and the individual order. The $S_i$ have specified surjections $\widetilde S_i\to S_i$ from matrix groups in characteristic $p$ of natural widths $a_i\lceil\log q_i\rceil$ at most $Ak$ in the notation of Definition~\ref{def:coefficients-products-labels}.
Each $\widetilde S_i$ has log order $O_A(k^2/x)$ and is listable at polynomial cost in its order and the description. The extra factor $D$ can be arbitrary. One can omit it by taking $D=1$.

A supplied action through the joint image is either an affine action over $\F_p$ or a projective linear action over a finite extension of $\F_p$. All coordinate labels, module data and action maps are specified on generators. An element acting trivially through the joint image must act trivially on the affine space or projectively as the identity in the projective problem.
\end{definition}

\begin{theorem}\label{thm:coefficients-products-product}
With these coordinates one can compare two affine points or two projective subspaces under any given coset of a subgroup of $J$. The deterministic bit cost is
\begin{equation*}
    2^{O_A(k^2/x)} I^{O(1)},
\end{equation*}
at a polynomial floor in $2+B+x$. Here $I$ bounds the explicit input and $p$ by value. The answer is complete on the actual permutation cover.
\end{theorem}

\begin{proof}
Pull the target back by the coset representative. For the given subgroup of $J$ list its image in $D$ once. In each fiber choose a lift and pull the target back by it. Let $H\Le\prod_i S_i$ be the image of the kernel of the projection to $D$. On the regular matrix domains take the full inverse image under
\begin{equation*}
    \prod_i\widetilde S_i\longrightarrow\prod_i S_i.
\end{equation*}
Use lifts for the generators and all individual kernels. This generates the full inverse image, since a word lifting a given joint image differs from any other lift by a tuple of kernel elements. Inflation of the action through $H$ preserves exactly the admissible maps over $H$. For example, equal projections at two factors remain constrained to be equal in the image even if their lifts have independent scalar kernels.

For an affine map $v\mapsto gv+d_g$, act on $(v,1)$ by the block matrix with top row $(g,d_g)$ and bottom row $(0,1)$. Equality of the two lines through these vectors is exact affine equality because the last coordinate stays one. Use the scalar algebra here.

For a subspace comparison check the ranks first. Stack a basis of a rank $a>0$ subspace in $a$ copies of the module and use the full matrix algebra on the copy index.
Each output component can be any linear combination of these basis vectors, independently of the others. Thus the cyclic space is the direct sum of $a$ copies of the subspace. The repeated projective action commutes with this algebra. The rank-zero case imposes no condition. Both reductions give cyclic-space comparisons of polynomial dimension under the actual labels.

Use Lemma~\ref{lem:coefficients-products-maximum} with $P=1$. We have $W=O_A(Bk)$ and $r=O_A(k)$ at the stated floor. Also $e=O_A(k^2/x)$ by the individual matrix order hypothesis. The additional terms are bounded by
\begin{equation*}
    r\sqrt W+r^{7/8}W=O_A(\sqrt B\,k^{3/2}+B k^{15/8}).
\end{equation*}
For instance, if $k\Ge(2+B+x)^{16}$, then $Bx\Le k^{1/8}$ and $\sqrt B\,x\Le k^{1/8}$. Both terms are therefore $O_A(k^2/x)$. The regular domains have size $2^{O_A(k^2/x)}$ up to polynomial factors. The list and individual-kernel constructions cost a polynomial in this size. Multiplication by the number of extra-coordinate fibers keeps the same bound.
Project to the labels, pull back to the starting cover including its full joint kernel, restore the representatives and merge by Proposition~\ref{thm:basics-model-answer}. The procedure on the two homogeneous inputs gives the requested groups in all cases.
\end{proof}

For example, take $s=2$ and suppose that the subgroup left after fixing $D$ maps onto the diagonal in $S\times S$. If the two covers are equal to $\pi:\widetilde S\to S$, the list comparison has labels
\begin{equation*}
        \{(a,b)\in\widetilde S^2:\pi(a)=\pi(b)\}.
\end{equation*}
The maps on the two lifted positions can differ. The equality that has to be preserved in the comparison is the one in $S$. This also explains why the last pullback must include the full kernel on the original domain.
\fi

\section{Shears and the rank of a weight}\label{sec:coefficients-unipotents}
\ifoutline\else

We develop the maximal-rank argument for the opposite-characteristic step of \citet[Appendix~L.1]{HJSub26}. For the classical group, write $\ell$ for the defining prime. For the coefficient module, write $p$ for its characteristic. Here $\ell\ne p$. This permits simultaneous diagonalization on elementary abelian $\ell$-subgroups, even if $p$ divides the order of the whole group.

A character with a large matrix rank forces many conjugate weights, and hence a large module. In the other direction, a character of \emph{maximum} occurring rank constrains the action on the remaining coordinates. For a linear group the remaining special linear group already fixes the chosen weight space. In the form cases we first identify the small nonsingular matrix controlling that weight.

\begin{definition}\label{def:coefficients-unipotents-weight}
Use a natural perfect classical group $T$ on an $n$-space over $F=\F_q$ of characteristic $\ell$. Throughout take $n$ sufficiently large for Definition~\ref{def:basics-classical-models} and at least $16$. In the form cases this leaves enough spare hyperbolic pairs for extending lists of length one or two to length three, even after reserving two further dimensions. The parameter $q$ always denotes the \emph{matrix field size}. In the Hermitian case the fixed field has size $\sqrt q$.

Let $M\ne 0$ be a linear representation in characteristic $p\ne\ell$, of dimension $m$. It may be obtained by pullback from a central quotient. Extend its coefficient field to $E$ containing a primitive $\ell$-th root of unity. Fix a nontrivial character $\chi:\F_\ell^+\to E^\times$.
Use $\Tr$ for the field trace $F\to\F_\ell$ and $\tr$ for the matrix trace.

For an elementary abelian $\ell$-subgroup $D$ of $T$, a \emph{weight space} is the simultaneous eigenspace for a character of $D$. An occurring weight has nonzero space. The operators of $D$ commute and are diagonalizable because $X^\ell-1$ has distinct roots in $E$. In particular an occurring weight on a subgroup extends to some occurring weight on the whole $D$.
If an element of $T$ normalizes $D$, it carries every weight space to the space of the transported character. Indeed, if $d$ acts on $v$ as $\lambda(d)$ and $h$ normalizes $D$, then $d$ acts on $hv$ as $\lambda(h^{-1}dh)$.
\end{definition}

\begin{lemma}\label{lem:coefficients-unipotents-linear}
For $T=\SL_n(q)$ let $r$ be the largest occurring character rank over all the groups of shears belonging to splittings $F^n=X\oplus Y$. The shear $t:X\to Y$ sends $(x,y)$ to $(x,y+tx)$. Its character with parameter $A:Y\to X$ is $\chi(\Tr\tr(At))$ and its rank is the rank of $A$. Then
\begin{equation*}
    r=O\Bigl(1+\frac{\log(2+m)}{n\log q}\Bigr).
\end{equation*}
If $r=0$ the group acts trivially. Otherwise some maximum weight occurs with $\dim X=r$. For this choice let $D=\ker A$ and take $Y=Y_0\oplus D$. Then $\dim D=n-2r$, and $\SL(D)$ extended by the identity on $X\oplus Y_0$ fixes the entire weight space. We take the trivial group in dimensions zero and one.
\end{lemma}

\begin{proof}
The trace pairing of rectangular matrices in the two directions is perfect, including after taking the field trace. This gives all characters. In a splitting attaining the maximum keep only the shears between the source and target axes of an invertible $r$-minor. On this common subgroup the character is specified by that minor. Reallocate the remaining axes to make the rectangle balanced, of sizes $u,v$ with $u+v=n$ and $|u-v|\Le1$.
In fact the shears between the selected axes, zero on all other axes, are literally the same matrices for both splittings. The restricted character extends to one occurring on the new rectangle, of rank at least $r$, hence exactly $r$.

The full general linear groups on the two sides are transitive on the rank-$r$ matrices. For an absolute $c>0$, the number of such matrices is at least
\begin{equation*}
    c\,q^{r(u-r)+r(v-r)+r^2}=c\,q^{r(n-r)}.
\end{equation*}
Indeed choose image and kernel by Gaussian coefficients, each bounded below by its leading power, and an isomorphism on the quotient. The normalized order of $\GL_r(q)$ is at least $\prod_{j\Ge1}(1-2^{-j})>0$. Passing to the two special linear groups loses at most $(q-1)^2$ in the orbit size. The two special linear groups act as block diagonal elements of $T$, so all characters in their orbit occur. Thus
\begin{equation*}
    c q^{r(n-r)}\Le (q-1)^2m.
\end{equation*}
Use $n-r\Ge n/2$ and take logarithms for the estimate.

At rank zero all elementary transvections act trivially. They generate $T$. For positive rank keep exactly $r$ axes on the source side of a nonsingular minor. Move the other source axes into the target. Extending the restricted character now has rank exactly $r$. Write
\begin{equation*}
    Y=Y_0\oplus D,\qquad D=\ker A,\qquad A|_{Y_0}:Y_0\to X\ \text{invertible}.
\end{equation*}
Split $D=Fu\oplus D_1$ for any nonzero $u$. Restrict the character to shears from $X$ into $Y_0\oplus D_1$, then enlarge the source to $X\oplus Fu$. An occurring extension now has parameter
\begin{equation*}
    \begin{pmatrix}A|_{Y_0}&0\\ \lambda&\mu\end{pmatrix}
          :Y_0\oplus D_1\longrightarrow X\oplus Fu.
\end{equation*}
Its rank is $r+\rank\mu$ by the invertibility on $Y_0$. Hence $\mu=0$ by maximality. The original weight space lies in the eigenspace of the restriction to the common subgroup. That larger eigenspace is the sum of the spaces of \emph{all} its occurring extensions to the new rectangle. Since each has $\mu=0$, every shear $Fu\to D_1$ fixes every vector of the original weight space.
Varying the splitting gives the elementary generators of $\SL(D)$. The assertion is also immediate for $\dim D<2$.
\end{proof}
\fi

\section{The unipotent group for a form}\label{sec:products-parabolic}
\ifoutline\else

For the other types we move two isotropic lists at a time, keeping their pairing. This supplies an additive group of matrices on which to measure the rank. The larger unipotent group containing it will also enter the analysis of a maximum weight.

\begin{definition}\label{def:coefficients-unipotents-parabolic}
Use the unitary, symplectic or orthogonal model. Choose dual totally isotropic lists spanning $X,X'$ of equal length, totally singular in the quadratic case. Let $W=(X\oplus X')^\perp$ and decompose the space in the order $X,W,X'$. Take $\dagger$ to mean conjugate transpose in unitary type and transpose otherwise. Write $\eps=-1$ in symplectic type and $\eps=1$ otherwise. The form matrix, using the polar form in quadratic type, is
\begin{equation*}
    J=\begin{pmatrix}0&0&I\\0&B&0\\\eps I&0&0\end{pmatrix},
    \qquad B^\dagger=\eps B.
\end{equation*}
For an orthogonal group in characteristic two retain the quadratic form $x^{\mathsf T} y+Q_W(w)$ on vectors $(x,w,y)$ as well. For $t:X'\to W$ and $u:X'\to X$ set
\begin{equation*}
    n(t,u)=
    \begin{pmatrix}I&-\eps t^\dagger B&u\\0&I&t\\0&0&I\end{pmatrix},
    \qquad
    u^\dagger+\eps u=-t^\dagger Bt.
\end{equation*}
In the orthogonal case with $\ell=2$ impose $u_{ii}=Q_W(t_i)$ for the columns $t_i$ of $t$. Denote the subgroup with $t=0$ by $Z_X$.
\end{definition}

\begin{lemma}\label{lem:coefficients-unipotents-shape}
For each $t$ there is a permitted $u$. The displayed matrices belong to $T$ and form a group with central elementary abelian subgroup $Z_X$. Their law is
\begin{equation*}
    n(t,u)n(s,v)=n(t+s,u+v-\eps t^\dagger Bs).
\end{equation*}
\end{lemma}

\begin{proof}
For odd $\ell$ take $u=-(\eps/2)t^\dagger Bt$. For even $\ell$ choose one entry from each off-diagonal pair, with the equation specifying the other. The diagonal equation in unitary type is the field trace onto the fixed field, which is surjective. In the remaining cases in characteristic two the polar matrix is alternating, so the diagonal equation is automatic and the additional quadratic values can be imposed.

Multiplying $n^\dagger Jn$ gives $J$ with extra bottom-right block $u^\dagger+\eps u+t^\dagger Bt=0$. For the orthogonal case with $\ell=2$, preservation of the polar form reduces the quadratic test to basis vectors. The last basis block gives precisely the stated diagonal equation. Direct multiplication gives the group law.
Since the matrices form a finite multiplicatively closed set of invertibles containing the identity, they form a group. Taking $t=0$ in the law gives ordinary addition of these $u$-parameters in either order. This proves both centrality and the elementary abelian assertion.

Determinants are one. We verify membership in the derived group in both orthogonal characteristics directly. Work in the abelianization of the full isometry group. In orthogonal type a central parameter $u$ is alternating. For distinct $i,j,k$, conjugate the basic pair $E_{ij}-E_{ji}$ by the isometry acting on $X$ by $I+aE_{ki}$ and on $X'$ by its inverse transpose.
On the parameters this gives $u\mapsto (I+aE_{ki})u(I+aE_{ki})^{\mathsf T}$. The difference of the two parameters is $a(E_{kj}-E_{jk})$. Thus every central pair has trivial class. For a list shorter than three, this calculation can be made on an extended list with spare hyperbolic pairs.

Modulo these central elements the group law is addition on the columns of $t$. A Levi element with $X$-matrix $A$ acts on them by $t\mapsto t A^{\mathsf T}$. Take a matrix $t$ supported on column $i$ and use $A=I+E_{ji}$ with $j\ne i$. The difference $t A^{\mathsf T}-t$ has just column $j$, equal to the original column $i$. These differences have trivial class and give every single column. If the original list has length one, choose a spare hyperbolic pair perpendicular to that column in $W$ and include it in the list.
For a nonsingular vector in odd characteristic remove its line. In every remaining nonzero case remove a nonsingular plane containing the vector, obtained by adjoining a partner. The orthogonal complement still contains a hyperbolic pair. For a zero column any spare pair works. The one-column element then has the same formula, extended by zeros. This proves membership in the derived group.
\end{proof}

\begin{definition}\label{def:coefficients-unipotents-parameters}
Write a character of $Z_X$ at $n(0,u)$ as $\chi(\lambda_A(u))$. In the table, alternating matrices have zero diagonal and the rank is over $F$.
\par\medskip\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}llXl@{}}
\toprule
Case & Parameter & $\lambda_A(u)$ & Rank\\
\midrule
Odd $\ell$ & $A^\dagger=-\eps A$ & $\Tr\tr(Au)$ & $\rank A$\\
Even $\ell$, unitary & Hermitian $A$ & $\Tr_{F_0/\F_2}\tr(Au)$ with $F_0$ the fixed field & $\rank A$\\
Even $\ell$, symplectic & $A$ modulo alternating matrices & $\Tr\tr(Au)$ & $\rank(A+A^{\mathsf T})$\\
Even $\ell$, orthogonal & $A$ modulo symmetric matrices & $\Tr\tr(Au)$ & $\rank(A+A^{\mathsf T})$\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

The \emph{rank matrix} is $A$ in the first two cases and the polar matrix $\Delta=A+A^{\mathsf T}$ in the last two. In particular, for symplectic groups in characteristic two the polar matrix alone can lose a character. For example a nonzero diagonal parameter on one axis gives a nontrivial character on that axis but zero polar rank. We always select the weight space by the entire character.
\end{definition}

\begin{lemma}\label{lem:coefficients-unipotents-rank}
The rules give all characters without repetition in the indicated parameter spaces. Let $r$ be the greatest occurring rank for any choice of the isotropic lists. In large dimension
\begin{equation*}
    r=O\Bigl(1+\frac{\log(2+m)}{n\log q}\Bigr).
\end{equation*}
If $r=0$, $T$ acts trivially. Otherwise some length-$r$ list has an occurring character with invertible rank matrix.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Character parameters.} For odd $\ell$ the full trace pairing on matrices is nondegenerate and invariant under simultaneous adjoints. The two eigenspaces of the adjoint over the prime field are orthogonal. Restriction to the $-\eps$ eigenspace is therefore nondegenerate. For Hermitian matrices in characteristic two the trace of the product lies in $F_0$.
The diagonal pairing is the field trace pairing on $F_0$ and the off-diagonal pairs use the nonsingular trace pairing $F\to F_0$. In the last two rows, testing diagonal and paired entries shows that symmetric and alternating matrices are mutual annihilators. This proves the parametrization.

\textup{(2)}\enspace \emph{Extending to a maximal list.} Extend any list to a maximal one of length $a\Ge(n-2)/2$. For the extended list spanning $\widehat X$, we have $Z_X\Le Z_{\widehat X}$ by extending $u$ by zeros in a compatible basis. Thus a character restricts by taking the corresponding principal submatrix, also for the polar. An occurring character attaining the maximum extends to an occurring weight on this larger elementary abelian group. Its rank is at least that of the original principal submatrix and hence equals $r$ by maximality.

\textup{(3)}\enspace \emph{Orbit size.} The matrices $\diag(g,1,(g^\dagger)^{-1})$ for $g\in\SL_a(q)$ act by congruence on the parameters or their polars. Indeed conjugating a central element sends $u$ to $gug^\dagger$. Thus on transporting the character we may take $A$ to $(g^\dagger)^{-1}A g^{-1}$ and in the last two rows the same rule holds for the polar. The block diagonal matrices lie in the natural group, by determinant in unitary type and by perfection inside the isometry group in orthogonal type. Under general linear congruence the radical of a rank-$r$ form can move to any codimension-$r$ subspace. On the quotient the order of the isometry group is at most
\begin{equation*}
    q^{r+(r-1)+\cdots+1}=q^{r(r+1)/2}.
\end{equation*}
Indeed after $i$ independent basis images have been specified, the prescribed pairings of the next vector with them impose $i$ independent equations, using the linear argument of the pairing. Forgetting the other constraints gives the upper bound.
With the radical fixed one obtains the general linear orbit of the induced form on the $r$-dimensional quotient by lifting changes of basis there. Thus the estimates of Lemma~\ref{lem:coefficients-unipotents-linear} give a lower bound on the number of forms in the orbit,
\begin{equation*}
    q^{r(a-r)}\,\frac{|\GL_r(q)|}{q^{r(r+1)/2}}
    \ \Ge\ c q^{r(a-r)+r(r-1)/2}.
\end{equation*}
In symplectic characteristic two this merely counts the distinct polars and is still a lower bound on the number of full characters.

Passing to the special linear group costs a factor at most $q-1$. The exponent before that loss is at least $r(a-1)/2$. Each resulting character has its own nonzero weight space. Hence
\begin{equation*}
        \frac{r(a-1)}2\,\log q
           \Le\log m+\log(q-1)-\log c.
\end{equation*}
Use $a\Ge(n-2)/2$ to conclude.

\textup{(4)}\enspace \emph{The two rank cases.} If $r=0$, in symplectic type with $\ell=2$ the representing matrices are symmetric. Thus all weights kill the alternating matrices in $Z_X$. In the other cases they kill all of $Z_X$. On a sufficiently long list the indicated subgroup contains a nonidentity unipotent. This is a noncentral element of the perfect group with simple central quotient, so its normal closure is the whole group. Indeed the normal closure surjects modulo the center, leaving an abelian perfect quotient.
For $r>0$ choose a complement of the radical of the attaining form or polar and change basis on the maximal list. Restrict the weight to the paired list of the $r$ selected directions. The rank matrix there is invertible.
\end{proof}
\fi

\section{Supported groups and their normalizers}\label{sec:coefficients-frames}
\ifoutline\else

A test vector fixed by a large subgroup $L$ can be compared at the position labeled by $L$. How many positions arise under transport, and which groups still act on the test at a fixed position? The index of $L$ controls the first count for conjugates. The second question concerns the quotient of the normalizer by $L$. This is the supported-normalizer argument in \citet[Appendix~L.1]{HJSub26}. We include the cases where a subgroup preserves a quadratic refinement of a symplectic form.

\begin{definition}\label{def:coefficients-frames-support}
Let $C$ be a natural perfect matrix group on $V$ in large dimension $n$ over $\F_q$. Use a splitting $V=W\oplus U$ with $\dim U=u$ and $\dim W$ still large. For a form require $W$ nonsingular and $U=W^\perp$. Let $L$ act identically on $U$ and as the full natural perfect group of the same type on $W$.
For a symplectic group in characteristic two also allow the derived orthogonal group of any specified quadratic refinement on $W$. Call each such $L$ a \emph{full supported group}, and $u$ its \emph{omission}. In linear type the specification includes both subspaces. In the other types it includes the actual forms.
\end{definition}

\begin{lemma}\label{lem:coefficients-frames-enumerate}
A full supported group $L$ has
\begin{equation*}
    [C:L]\Le q^{O(n(u+1))}.
\end{equation*}
Given the natural model and its generators, one can construct all such groups of omission at most $u$ in $q^{O(n(u+1))}$ times polynomial work in the input. A full supported group on a further summand of $W$ is still of this form in $C$, with the two omissions added when using the inherited type and form.
\end{lemma}

\begin{proof}
List bases of $U$ and, in linear type, functionals on $V$ restricting to the dual basis on $U$ and with common kernel $W$. In a space with a form test nonsingularity of the restricted pairing by rank and take the perpendicular complement. For symplectic groups in characteristic two list the $q^{\dim W}$ quadratic refinements with given polar form. Their differences have zero polar form and are squares of linear functionals because the field is perfect.
Here and below the number of such lists has log at most $O(n(u+1)\log q)$.

Take the pointwise stabilizer in $C$ of the displayed vectors and the indicated covectors. It preserves $W$. The index is at most $q^{2nu}$ by the numbers of possible images. For the linear, unitary and symplectic choices this stabilizer is the desired group on $W$. For a refinement also stabilize its quadratic form at an additional index at most $q^{\dim W}$.
The resulting restriction to $W$ is the full orthogonal group. In orthogonal type the restriction of the pointwise stabilizer lies between the derived and full orthogonal groups on $W$. Indeed commutators on $W$ extend by the identity to commutators on the ambient space. Taking the derived group of either restriction recovers the required group since the latter is perfect.

For completeness the abelianization of the full orthogonal group in dimension $w$ has order at most $q^{2w}\,2(q-1)$ here. Remove a nonsingular anisotropic summand of dimension at most two to obtain a split quadratic space. Its full group is the stabilizer of the ordered basis of the removed summand, of index at most $q^{2w}$.
On the split space, the exchange and scaling calculation in Lemma~\ref{lem:basics-classical-linked} gives at most one exchange and one scaling parameter modulo the derived group. Its image in the abelianization is therefore bounded by $2(q-1)$. This proves the index estimate without requiring a split form on $W$.

All these subgroups are computed on vector sets, their duals or the indicated orbit of refinements, using Proposition~\ref{thm:basics-groups-operations}. A refinement orbit can be traversed by evaluating forms on a basis, since the polar form is already specified. To generate the derived subgroup take the normal closure of the commutators of generators. In the quotient by that closure the generators commute. Nested splittings give the last assertion by adding the removed spaces and extending by the identity.
\end{proof}

\begin{lemma}\label{lem:coefficients-frames-normalizer}
Every nonabelian simple section of $N_C(L)/L$ is a section of a subgroup of $\GL_u(q)$, using the trivial group for $u=0$.
\end{lemma}

\begin{proof}
Both spaces of the specified splitting can be read off from the group alone. We claim
\begin{equation*}
    V^L=U,\qquad \sum_{l\in L}(l-I)V=W.
\end{equation*}
In linear type both assertions follow from elementary additions. In a form space the special linear group on a large isotropic half, with the matching partner action, rules out fixed components on the paired lists.
If a vector in the remaining anisotropic summand is nonzero, choose a column $t$ pairing nontrivially with it. The matrix of Lemma~\ref{lem:coefficients-unipotents-shape} moves the vector. This proves that $W$ has no nonzero fixed vector. Nonsingularity gives the same fact for covectors, using conjugate duality where necessary.
The annihilator of the moving span in the dual of $W$ is the fixed space there, so the span is all of $W$.

Conjugation transports both spaces in these formulas, so the normalizer preserves the actual splitting. Its restriction on $W$ modulo $L|_W$ is solvable, by the determinant in the linear and unitary cases and by the definition of the derived orthogonal group in orthogonal type. There is no quotient on $W$ for the full symplectic group.
For an orthogonal choice inside a symplectic group in characteristic two, a normalizer element preserves the quadratic refinement. Its pullback is another invariant refinement and the difference is the square of a fixed linear functional, necessarily zero. Again the quotient on $W$ is abelian.

The kernel of the restriction to $U$ in $N_C(L)/L$ therefore embeds in a solvable group. A simple nonabelian image of any subgroup kills its intersection with that kernel, which proves the result.
\end{proof}

\begin{lemma}\label{lem:coefficients-frames-product}
Let $T$ be a central quotient of $\prod_i C_i$ and $L$ the image of a product of full supported groups $L_i$. Assume the number of factors, the omissions and the field logarithms are at most $P$, and each $n_i\log q_i\Le Pk$. The following hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The quotient $N_T(L)/L$ has all nonabelian simple sections of log order at most $P^{O(1)}$. It is fine at a polynomial floor in $P+x$.
\item The index $[T:L]$, the number of these supports and their number of images under automorphisms of $T$ are at most $2^{P^{O(1)}k}$ for $P\Ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Quotient.} The full preimage of $L$ is $\prod_i L_i$ times the central kernel. Its derived group is precisely $\prod_i L_i$. Thus every lift of a normalizer element normalizes this product. Writing $Z$ for the central kernel and $N_i=N_{C_i}(L_i)$, we therefore have
\begin{equation*}
    N_T(L)/L\ \cong\ \bigl(\prod_i N_i\bigr)\big/\bigl(Z\prod_i L_i\bigr).
\end{equation*}
Indeed the reverse inclusion on normalizers follows by mapping the product to $T$. The displayed quotient is an image of $\prod_i (N_i/L_i)$.
Intersecting a section source successively with the coordinate kernels reduces any nonabelian simple section to one coordinate. By Lemma~\ref{lem:coefficients-frames-normalizer} its log order is at most $u_i^2\log q_i$. The degree $a$ of a simple alternating section satisfies $a\Le 2+\log|\Alt(a)|$. For $k$ above a polynomial in $P+x$ we have
\begin{equation*}
        P^3\Le D_{\mathrm{cut}}\gamma^2 k^2,\qquad
        2+P^3\Le 2^{\eta k}.
\end{equation*}
These suffice for both requirements of the fine cutoff in Definition~\ref{def:basics-model-cuts} and Table~\ref{tab:cuts}.

\textup{(2)}\enspace \emph{Lists.} Multiply the index and list bounds of Lemma~\ref{lem:coefficients-frames-enumerate}. Inner conjugacy contributes at most $[T:L]$ copies. An automorphism $\sigma$ of the perfect central quotient $T$ trivial on its product of simple quotients induces a homomorphism $t\mapsto\sigma(t)t^{-1}$ to $Z(T)$. This vanishes by perfection. Thus the action of the automorphism group on $T/Z(T)$ is faithful. Modulo inner automorphisms the possible permutations and outer actions have order at most
\begin{equation*}
    a!\prod_i|\Out(C_i/Z(C_i))|,
\end{equation*}
for $a$ factors. Each simple quotient acts faithfully on the projective points of its natural space. Hence its minimum permutation degree is at most $q_i^{n_i}$, and Lemma~\ref{lem:basics-classical-outer} bounds its outer automorphism group by $3n_i\log q_i$. The log of the displayed number is at most $P^{O(1)}\log(2+k)$. Multiplication gives the stated estimates.
\end{proof}

\Needspace{17\baselineskip}
The intersection of four vector stabilizers fixes the tensor of those vectors. If each stabilizer contains a full supported group of the ambient type omitting sufficiently few dimensions, the lemma gives one in the intersection. Extra quadratic refinements in symplectic type require a separate argument.

\begin{lemma}\label{lem:coefficients-frames-intersection}
Suppose four full supported groups in the same natural group each omit at most $u$ dimensions and have the ambient type, with no additional quadratic refinement in symplectic type. Their intersection contains a full supported group omitting at most $8u$ dimensions when the remaining dimension is large.
\end{lemma}

\begin{proof}
Write their splittings as $V=W_i\oplus U_i$ and $U_0=\sum_i U_i$. In linear type $D=\bigcap_i W_i$ has codimension at most $4u$. Choose a complement $W$ of $D\cap U_0$ in $D$. Its codimension is at most $8u$. It has a complement in $V$ containing $U_0$.
An element supported on this $W$ fixes each $U_i$ and has moving span in $W\Le W_i$. Its restriction to $W_i$ has determinant one.

In a space with a form, enlarge $U_0$ to a nonsingular subspace by at most $\dim U_0$ vectors paired with its radical. To see the enlargement directly, first split off a nonsingular complement of the radical within $U_0$. In its perpendicular choose partners dual to a basis of the radical. Pairing with the radical and then with the partners shows that their joint span is nonsingular. The orthogonal complement of the enlarged space is contained in each $W_i$. Its natural perfect group lies in each specified group by extension by identity, using commutators in orthogonal type.
\end{proof}

Here is why the intersection argument in linear type pays for both sides of a splitting. In a space with basis $e_1,\ldots,e_n$ put
\begin{equation*}
      W_1=W_2=\ker(e_1^\vee+e_2^\vee),\qquad
      U_1=Fe_1,\qquad U_2=Fe_2.
\end{equation*}
The two supported groups each act by the whole special linear group on the same hyperplane. Their intersection fixes the nonzero vector $e_1-e_2$ in that hyperplane. Thus taking that hyperplane alone would give too large a group. Dropping the additional direction gives a valid choice, spanned by $e_3,\ldots,e_n$ with complement $U_1+U_2$.

In linear type, when $n-2r$ is sufficiently large, a maximum weight space already supplies a large group fixing every vector in it. For a form, the subgroup $Z_X$ need not contain enough shear directions for the same conclusion. We next study the full matrices $n(t,u)$ on a weight space and the action on four copies of it.
\fi
\space%
\fi

\ifnum\LastChapter>31
\chapter{Weights in different characteristics}\label{ch:weights}
\ifoutline\else
Suppose a large classical group acts in a characteristic different from its defining characteristic. When the module is small enough, the rank estimate of Chapter~\ref{ch:products} gives a nonzero weight space whose weight can be specified on just a few natural coordinates. How many more coordinates must we specify for the full group on the complement to fix a vector?

For a linear group the answer was immediate once we took a weight of maximum rank. In the presence of a form the unused coordinates can still act on the weight space. We will find a basis in the fourth tensor power of a factor of the weight space. Its individual vectors are fixed after specifying a few more coordinates. We will then return to an arbitrary coefficient representation, determine which simple factors act on each of its parts and locate those factors on the original permutation sets.

We follow the argument for a single constituent in \citet[Appendix~L.1]{HJSub26}. Two observations will help us with the tensor step. A nonzero projector suffices to put the entire complementary action in a known matrix algebra. And once we have an invariant line in the fourth power, varying just the first two tensor places produces a basis.
\fi

\section{The algebra on a weight space}\label{sec:coefficients-symbols}
\ifoutline\else

Retain the notation for a space with a form from Chapter~\ref{ch:products}. In particular $\ell$ is the characteristic of the matrix field $F$, and $p\ne\ell$ is the characteristic of the coefficient space. The operators on the coefficient space are extended to a field containing the required roots of unity. In the structural argument we may work over its algebraic closure.

\begin{definition}\label{def:coefficients-symbols-space}
Use a group with a form and a positive rank $r$ as in Lemma~\ref{lem:coefficients-unipotents-rank}. Fix its length-$r$ choice with rank matrix invertible and write $B_A$ for the full weight space with parameter $A$. Let
\begin{equation*}
    D=\Hom_F(X',W),
\end{equation*}
viewed over $\F_\ell$. For each $t\in D$ choose $u_t$ satisfying the unipotent equations. Take $u_0=0$, and for odd $\ell$ use $u_t=-(\eps/2)t^\dagger Bt$. In even characteristic take $u_t=0$ whenever the columns of $t$ span a totally isotropic space, totally singular in the quadratic case.
Write $L_t$ for the operator of $n(t,u_t)$ on $B_A$, the \emph{symbol} of $t$. This is defined since $Z_X$ is central in the unipotent group. For example, using $u_t+z$ in place of $u_t$ multiplies $L_t$ by $\chi(\lambda_A(z))$, since $n(t,u_t+z)=n(0,z)n(t,u_t)$.
\end{definition}

\begin{lemma}\label{lem:coefficients-symbols-algebra}
There is an alternating nonsingular prime-field pairing $b$ on $D$ with
\begin{equation}\label{eq:weights-symbol-law}
    L_tL_s=\alpha(t,s)L_{t+s},\qquad
    L_tL_sL_t^{-1}L_s^{-1}=\chi(b(t,s))\,I.
\end{equation}
For odd $\ell$ one has $\alpha(t,s)=\chi(b(t,s)/2)$. For $\ell=2$ the multipliers are signs. Over an algebraic closure of the coefficient field,
\begin{equation*}
    B_A=H\otimes D_0,\qquad
    \Span\{L_t:t\in D\}=\End(H)\otimes 1,
    \qquad (\dim H)^2=|D|.
\end{equation*}
On a subgroup of $D$ on which the symbols multiply genuinely, meaning $\alpha(t,s)=1$ there, every character occurs on $H$ with the same positive multiplicity.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Multiplication and pairing.} By Lemma~\ref{lem:coefficients-unipotents-shape} the arguments of $\chi$ in the product and commutator are respectively
\begin{equation*}
    \lambda_A(u_t+u_s-u_{t+s}-\eps t^\dagger Bs),\qquad
    \lambda_A(\eps(s^\dagger Bt-t^\dagger Bs)).
\end{equation*}
The second defines $b(t,s)$. In the first expression, individual summands need not themselves be allowed central parameters. The whole argument is a central parameter because the two group elements compared have the same $t+s$. For odd $\ell$ the first is $b(t,s)/2$. Taking adjoints in the field trace of the matrix trace uses $B^\dagger=\eps B$ and $A^\dagger=-\eps A$, so the two cross terms have opposite traces before subtraction. Thus
\begin{equation*}
    b(t,s)=2\eps\Tr\tr(A s^\dagger Bt).
\end{equation*}
For $\ell=2$ we get
\begin{equation*}
    b(t,s)=
    \begin{cases}
    \Tr\tr(A t^\dagger Bs)&\text{unitary},\\
    \Tr\tr(\Delta t^{\mathsf T} Bs)&\text{symplectic or orthogonal}.
    \end{cases}
\end{equation*}
In unitary type the two terms of the commutator supply a trace from $F$ to its fixed field, followed by the trace to $\F_2$. For the other two types transposing one term replaces $A$ by $A^{\mathsf T}$. The formula before simplification gives alternation. Nondegeneracy follows from the invertible rank matrix, the nonsingular $B$ and nondegeneracy of the field trace pairing on matrix entries.

\textup{(2)}\enspace \emph{Simplicity.} Let $\cR$ be the span of the $L_t$ over the algebraic closure. It is an algebra by the multiplication rule. The $L_t$ are linearly independent, since conjugation by the $L_s$ assigns them distinct simultaneous characters by nondegeneracy. Any nonzero two-sided ideal is invariant under these conjugations.
In fact conjugation by $L_s$ multiplies $L_t$ by $\chi(b(s,t))$. For a nonzero element $Z=\sum_t z_t L_t$ of the ideal with $z_a\ne0$, averaging gives
\begin{equation*}
    |D|^{-1}\sum_{s\in D} \chi(-b(s,a))L_s Z L_s^{-1}=z_a L_a.
\end{equation*}
This average lies in the ideal. Here $|D|$ is invertible in characteristic $p$. The inverse of $z_a L_a$ is in $\cR$ by the multiplication rule, so $\cR$ is simple.

\textup{(3)}\enspace \emph{Matrix units.} Take a minimal nonzero invariant subspace $H$. The restriction $\cR\to\End(H)$ is injective by simplicity. We give the surjectivity argument to keep track of the field used. Every endomorphism commuting with $\cR$ on $H$ is scalar since one eigenspace is nonzero and invariant. For independent $h_1,\ldots,h_d$ of $H$ one can prescribe their images simultaneously by an element of $\cR$.
For $d=1$ this is irreducibility. Given surjectivity for the first $d-1$, look at the possible images of $h_d$ while killing the earlier vectors. They are an invariant subspace. If zero, the image of $h_d$ would be an $\cR$-linear function of the first $d-1$ images, hence their linear combination with scalar coefficients. Applying this at the identity contradicts independence.
Thus the final image can be adjusted arbitrarily. Taking a basis proves surjectivity. This is the only step here that uses the algebraic closure to supply an eigenvalue.

Consequently $(\dim H)^2=|D|$. On $B_A$ take $D_0=e_{11} B_A$ for matrix units $e_{ij}$ of $\cR$. The maps $e_{i1}$ identify this space with the summands $e_{ii}B_A$, giving the tensor product with $\cR$ acting on the first factor.

\textup{(4)}\enspace \emph{Character counts.} For an additive subgroup on which the operators multiply genuinely, let $h$ be a vector of weight $\theta$. Then $L_sh$ has weight $u\mapsto\theta(u)\chi(b(u,s))$. All characters occur as such twists since every linear functional on a subspace extends and $b$ is nonsingular. At least one character occurs, since the subgroup is elementary abelian of order prime to $p$. The twists give all the others with equal multiplicities.
\end{proof}
\fi

\section{The complementary group acts on one factor}\label{sec:weights-complement}
\ifoutline\else

The operators just constructed account for a full matrix algebra on the first factor. A group normalizing this algebra could still act on both factors. We use the maximality of the rank to exclude an action of the complementary group on the second one.

\begin{lemma}\label{lem:coefficients-symbols-complement}
Suppose $W$ has sufficiently large dimension. The natural perfect group $T'$ on $W$, acting identically on $X,X'$, preserves $B_A$ and acts there on $H$ alone in the decomposition of Lemma~\ref{lem:coefficients-symbols-algebra}. Every other group commuting with the operators of $T$ acts on $D_0$ alone.
\end{lemma}

\begin{proof}
Write $G_g$ for the operator of $g\in T'$ on $B_A$. It is defined since $T'$ centralizes $Z_X$. Direct conjugation sends $n(t,u_t)$ to $n(gt,u_t)$, so
\begin{equation*}
           G_g L_t G_g^{-1}=\sigma(g,t)L_{gt}.
\end{equation*}
For odd $\ell$ our choice of $u_t$ depends only on $t^\dagger Bt$, so $\sigma(g,t)=1$. For $\ell=2$ it is a sign. Hence $G_g$ normalizes the algebra $\cR=\End(H)\otimes1$ of Lemma~\ref{lem:coefficients-symbols-algebra}.

We need a simple observation. If $G_g$ fixes pointwise the image of some nonzero $e\in\cR$, then $G_g$ belongs to $\cR$. Indeed $G_g e=e$, and for $a,b\in\cR$ we have
\begin{equation*}
        G_g a e b=(G_g a G_g^{-1}) e b\in\cR .
\end{equation*}
Since $\cR$ is simple there is a sum $\sum_i a_i e b_i=1$. Apply the formula to its summands.

To find such an $e$, take a two-dimensional totally isotropic $Y\Le W$ with partners, totally singular in quadratic type. The matrices $n(t,0)$ for $t\in D_Y=\Hom_F(X',Y)$ are the cross entries in the enlarged central subgroup $Z_{X+Y}$. Indeed in the new order the map from $X'$ to $Y$ is $t$ and the one from the partners of $Y$ to $X$ is determined by the adjoint condition. All remaining off-identity blocks vanish. On this subgroup our choice is $u_t=0$ and the symbols multiply genuinely. Consider the projector
\begin{equation*}
           e=|D_Y|^{-1}\sum_{t\in D_Y} L_t.
\end{equation*}
By Lemma~\ref{lem:coefficients-symbols-algebra} its image $H^{D_Y}\otimes D_0$ is nonzero. Every vector in that image has the prescribed weight on $Z_X$ and is fixed by all the cross entries.

Consider the separate $Y$-block $Z_Y$ in $Z_{X+Y}$. In symplectic type when $\ell=2$ use just its subgroup of alternating matrices. In all cases the indicated subgroup must act trivially on $eB_A$. Otherwise choose a nontrivial occurring weight on it in $eB_A$ and extend to an occurring weight on $Z_{X+Y}$. The rank matrix of the extension has the form
\begin{equation*}
          \begin{pmatrix}R_X&0\\0&R_Y\end{pmatrix},
          \qquad \rank R_X=r,\qquad R_Y\ne0.
\end{equation*}
Here $R_X$ is the original rank matrix. The zero blocks follow by varying the free cross entries one at a time and applying the trace pairings of Lemma~\ref{lem:coefficients-unipotents-rank}. In the two polar cases a paired entry reads exactly an off-diagonal coefficient of the polar. For $\ell=2$ in symplectic type this is why we required nontriviality on an alternating matrix on $Y$. It guarantees $R_Y\ne0$ even though a diagonal character alone would not. We have contradicted the maximality of $r$.

The tested subgroup on $Y$ contains a nonidentity unipotent $g$ of $T'$, for example one with a nonzero off-diagonal pair. By the observation above $G_g\in\cR$. Those elements of $T'$ whose operators belong to $\cR$ form a normal subgroup, since $\cR$ is normalized by $T'$ and contains the inverses of its invertible elements. The normal closure of $g$ is all of $T'$ by perfection, simplicity modulo the center and noncentrality of $g$. Hence $T'$ acts on $H$ alone. A commuting group preserves $B_A$ and commutes with all the symbols, so by the matrix units of $\cR$ it acts on $D_0$ alone.
\end{proof}
\fi

\section{A basis from two free parameters}\label{sec:weights-four}
\ifoutline\else

Now we use the four places of \citet[Appendix~L.1]{HJSub26}. They allow us to find a line invariant under the diagonal action. To turn this line into a basis we shall apply symbols in two of the four places. These operations are used only to prove a spanning assertion.

\begin{lemma}\label{lem:coefficients-symbols-four}
Under Lemma~\ref{lem:coefficients-symbols-complement} suppose $\dim W\Ge4r+n_0$, with $n_0$ a sufficiently large absolute floor for the natural perfect groups. Then $H^{\otimes4}$ has a basis of vectors each fixed by a full supported perfect subgroup of $T'$ obtained by removing a nonsingular space of dimension at most $4r$.
\end{lemma}

\begin{proof}
For a tuple $\mathbf t\in D^4$ denote its operator on $H^{\otimes4}$ by
\begin{equation*}
            L_{\mathbf t}=L_{t_1}\otimes L_{t_2}\otimes L_{t_3}\otimes L_{t_4}.
\end{equation*}
The commutator form on $D^4$ is the orthogonal sum of four copies of $b$.

If $\ell$ is odd take $a,c\in\F_\ell$ such that $a^2+c^2=-1$. The sets of squares and of $-1$ minus squares each have size $(\ell+1)/2$, so they intersect. For $\ell=2$ take $a=1$ and $c=0$. Use the additive subgroup
\begin{equation*}
       \Lambda=\{(u,v,au-cv,cu+av):u,v\in D\}.
\end{equation*}
For odd $\ell$ the summed pairing vanishes here. The two mixed terms in each order cancel and the coefficient of each remaining pairing is $1+a^2+c^2$. Thus the symbols on $\Lambda$ multiply genuinely by the formula for $\alpha$ in Lemma~\ref{lem:coefficients-symbols-algebra}. For $\ell=2$ the entries are $(u,v,u,v)$, so the signs in the product law cancel in pairs.

The group $\Lambda$ has order $|D|^2=\dim H^{\otimes4}$. Its symbols act diagonally in a common basis over the algebraic closure. Conjugation by an arbitrary tensor symbol twists the characters by the corresponding restriction of the commutator form. All characters occur with equal multiplicities by nonsingularity, as in Lemma~\ref{lem:coefficients-symbols-algebra}. Hence every multiplicity is one.

The diagonal action of $T'$ preserves the fixed line. Indeed $g$ takes the two parameters to $gu,gv$, with the same linear rule for the last two parameters, and any conjugation signs for $\ell=2$ cancel in pairs. By perfection $T'$ fixes the line pointwise. Choose a nonzero vector $w$ on this line.

For $s,t\in D$ put
\begin{equation*}
       w_{s,t}=(L_s\otimes L_t\otimes 1\otimes 1)w .
\end{equation*}
For $\mathbf u=(u,v,au-cv,cu+av)$ the commutator identity in \eqref{eq:weights-symbol-law} gives
\begin{equation*}
       L_{\mathbf u}w_{s,t}=\chi\bigl(b(u,s)+b(v,t)\bigr)w_{s,t}.
\end{equation*}
As $u,v$ vary freely, distinct pairs $(s,t)$ give distinct characters by nonsingularity. The $|D|^2$ nonzero vectors $w_{s,t}$ therefore give a basis.

An element of $T'$ fixing the columns of $s,t$ commutes with both symbols. In fact conjugation fixes $n(s,u_s)$ and $n(t,u_t)$, including the indicated upper-right parameters, so no sign remains. Such an element fixes $w_{s,t}$. The columns span at most $2r$ dimensions. As in the proof of Lemma~\ref{lem:coefficients-frames-intersection}, enlarge their span to a nonsingular subspace by adjoining at most $2r$ partners to its radical. The full supported perfect group on the orthogonal complement fixes $w_{s,t}$.
\end{proof}

For example, at $\ell=3$ we can use $\Lambda=\{(u,v,u-v,u+v):u,v\in D\}$. The two parameters needed to obtain a basis are already present at the first two places. To see the role of the other two places, the dot product on $\F_3^2$ has no nonzero isotropic vector. The last two entries allow the commutator values in the first two to cancel.
\fi

\section{Computing a common weight space}\label{sec:weights-symbol}
\ifoutline\else

The preceding argument took place over an algebraic closure. For the algorithm we will compute the original weight spaces and lists of supporting groups. This needs only a field containing the relevant roots of unity. In particular the basis constructed in the proof of Lemma~\ref{lem:coefficients-symbols-four} need never be written down.

\begin{proposition}\label{thm:coefficients-symbols-symbol}
Let $T_0$ be a product of at most $P$ natural perfect groups in characteristics different from $p$, with parameters satisfying
\begin{equation*}
    P\Ge 2,\qquad n_i\Ge k/P,\qquad n_i\log q_i\Le Pk,\qquad
    \log q_i\Le P,\qquad \log p\Le Pk.
\end{equation*}
Let $M\ne0$ be a supplied $\F_p T_0$-module of dimension at most $2^{Pk}$. Suppose natural generators and elements of the indicated unipotent subgroups can be evaluated in the module. At a polynomial floor in $P$ one can find a field extension $E$ and a nonzero subspace $B_0\Le E\otimes M$ selected by commuting weight projections, with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item One full supported perfect group in each factor, omitting $P^{O(1)}$ dimensions there, preserves $B_0$.
\item Over the algebraic closure there is a decomposition $B_0=H_0\otimes D_0$. These supported groups act on $H_0$ alone. Operators of the group algebra over the algebraic closure preserving $B_0$ induce $\End(H_0)\otimes 1$ as a subalgebra. Every group commuting with the whole given action therefore acts on $D_0$ alone.
\item The fourth power $H_0^{\otimes4}$ is spanned by vectors fixed by further full supported perfect groups. The total omissions per factor stay $P^{O(1)}$. If an entire factor acts trivially at entry to its weight test, one may retain that factor in full.
\item The construction costs $2^{P^{O(1)} k}$ times a polynomial in the input and the costs of the given evaluations. It computes the full weight subspace and allows enumeration of the supporting frames. It does not require the tensor decomposition over the algebraic closure.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Existence of the supported groups.} Process the factors in order on the whole space left by the previous weight tests. Other factors commute with every weight projection. The estimates in Lemma~\ref{lem:coefficients-unipotents-linear} and Lemma~\ref{lem:coefficients-unipotents-rank} give a common search bound
\begin{equation*}
    r_0=\lceil 32(1+P^2)\rceil.
\end{equation*}
Indeed the general linear order factor in those estimates is at least $1/4$, by keeping $1-1/2$ and using $\prod_{j\Ge2}(1-2^{-j})\Ge 1-\sum_{j\Ge2}2^{-j}$. For $n_i\Ge8$ the exponent before passing to special linear groups is at least $r n_i/8$ in both estimates. The loss in orbit size is at most $q_i^2$. Thus
\begin{equation*}
    r n_i/8\Le Pk/\log q_i+4 ,
\end{equation*}
which suffices since $n_i\Ge k/P$.
For the linear group the loss in natural dimension is $2r$. For a form we first remove the $2r$ dimensions of $X\oplus X'$ and eventually at most $4r$ more dimensions of $W$. So it suffices to have $n_i\Ge 6r_0+n_0$ in each factor, increasing $n_0$ for all the list extensions.

In linear type the supporting group fixes the whole selected space, so its $H$ factor is one-dimensional. The same conclusion with the whole natural group holds in rank zero. In the remaining cases apply Lemma~\ref{lem:coefficients-symbols-algebra}, Lemma~\ref{lem:coefficients-symbols-complement} and Lemma~\ref{lem:coefficients-symbols-four}.
Take the floor large enough that the remaining natural summands have all the indicated spare pairs and large dimensions.

\textup{(2)}\enspace \emph{The matrix factors.} After each step the following factors act only on the multiplicity space for the preceding operators. Thus the next projection has the form $1\otimes e$ on this decomposition and the existence and rank of a weight are exactly those for the multiplicity action. The new full matrix algebra acts on another tensor factor. The earlier matrix units still act on the whole of their factors, since the new projection commutes with them and has nonzero image. At the end take their tensor product to obtain $H_0$.

\textup{(3)}\enspace \emph{Fourth powers.} If the successive first spaces are $H_i$, we have the equivariant reordering
\begin{equation*}
    H_0^{\otimes4}
      =\bigl(\bigotimes_i H_i\bigr)^{\otimes4}
      \ \cong\ \bigotimes_i H_i^{\otimes4}.
\end{equation*}
This lets us take tensor products of the individual spanning vectors. Each product is fixed by the product of its associated supported groups. This uses four tensor places in total, independently of the number of factors. The projection to $B_0$ is the product of the character projections, with the identity for trivial actions.

\textup{(4)}\enspace \emph{Field and weight search.} Adjoin an $\ell$-th root different from one for each required prime $\ell$ by taking a field factor of $E_1[X]/(X^\ell-1)$ over the current field $E_1$, starting at $\F_p$. This algebra is a product of fields since $\ell\ne p$. Its $p$-power fixed algebra is a product of copies of $\F_p$. Compute a basis of this algebra from the linear equations $z^p=z$ over $\F_p$. The basis separates the factors, since two projections agreeing on the basis would agree on the coordinate idempotents.
Successive simultaneous eigenspaces for multiplication by these basis elements on the entire quotient algebra, trying the $p$ prime values, give precisely the nonzero field summands. Use one where $X\ne1$, which exists since the polynomial has $\ell$ distinct roots over an algebraic closure. The absolute degree of the resulting field is at most the product of the required primes, at most $2^{P^2}$. These are polynomial operations in $p$ and the explicit degrees.

On a linear factor enumerate bases of spaces $X$ of dimension at most $r_0$ and left inverses specifying their complementary spaces $Y$. Try all characters $A:Y\to X$. For a group with a form enumerate isotropic or singular lists of length at most $r_0$ with their dual partners.
Compute the whole character spaces for $Z_X$ of each list using Definition~\ref{def:coefficients-unipotents-parameters}. The rank lemmas show these bounded lists attain the maximum. Use a weight with full rank matrix on a list of that rank, taking the identity projection if the maximum is zero.
For character $\theta$ on the chosen elementary abelian group and a prime-field generating set $D_1$, the test takes the full intersection
\begin{equation*}
    \bigcap_{u\in D_1}\ker\bigl(\rho(u)-\theta(u)I\bigr),
\end{equation*}
in the space left by the previous projections, with $\rho$ the supplied action extended to $E$. The projection itself can also be computed from the simultaneous eigenspaces.

In dimension $n$ and field size $q$ this uses $q^{O(nr_0+r_0^2)}$ trials. The same bound covers enumerating the extra lists of column spaces and partners of Lemma~\ref{lem:coefficients-symbols-four}. The products over the at most $P$ factors, the field work and the stated linear algebra meet the claimed cost. The enumerated subgroup lists need contain a group fixing each required spanning vector.
The spanning vectors themselves are used only in the proof.
\end{proof}
\fi

\section{Linear tests at distinct positions}\label{sec:coefficients-slots}
\ifoutline\else

For an affine equation, linear forms in the dual give a family of scalar tests. We need a short family on which the acting group permutes the tests, and a bound on the action left when one test is prescribed. We group linear forms into subspaces and retain a coset as the position of each subspace. We use the relative line construction and the retained primitive actions of \citet[Appendices~L.1 and~L.6]{HJSub26}.

Two cosets can give the same subspace. Merging them would enlarge its stabilizer and could lose the bound on its linear action. The position records which subgroup produced the bound.

\begin{definition}\label{def:coefficients-slots-slot}
Let $J$ be an acting permutation section with a cover $\pi:D\to J$. Write $V$ for the direction of an affine action on which the \emph{linear} part is an action of $J$. Thus $J$ acts on the dual by $f\mapsto f\circ\rho(a)^{-1}$ for $a\in J$, where $\rho$ denotes the linear part. Let $E$ be a finite field of characteristic $p$. Take a subgroup $D'\Le D$ and a subspace $Y$ of $E\otimes_{\F_p}V^*$ stable under $D'$. Let $J'=\pi(D')$.
The linear action on $Y$ factors through $J'$ since the linear action on $V$ factors through $J$.
A slot consists of the space $Y$ and a tag recording the coset of $J'$. For each $aJ'$ retain the slot $aY$, even if another coset gives the same subspace. Its value at $v$ is the $E$-linear form $f\mapsto f(v)$ on $aY$.

Write $gv=\rho(g)v+d(g)$ for the affine action, allowing $g$ to lie in a further cover with genuine offsets. In expressions for the slot label or the linear part use the projection of $g$ to $J$. The value on $aY$ goes to the form on $gaY$ given by
\begin{equation*}
    f\longmapsto f(gv)=(g^{-1}f)(v)+f(d(g)).
\end{equation*}
Here the first term uses only the previously stored value and the given linear part. Since the offsets obey the cocycle identity these are genuine affine actions between slots, including in prime-field coordinates. If the spaces of the slots span the whole dual after scalar extension, their values determine $v$. For different groups of slots one may use different finite extensions, provided their combined evaluations separate rational points.
\end{definition}

For example, take the coordinate permutation action on $V=\F_p^3$ with $J=\Sym(3)$ and $J'=1$. Take $Y$ to be the full dual. There are six tagged copies of the same space. Fixing a tag forces the permutation to be the identity. Fixing just the space permits every permutation and keeps its entire matrix action.

\begin{lemma}\label{lem:coefficients-slots-prepare}
Let $D$ have retained degree and let the direction have a permutation witness flag on $D$ as in Definition~\ref{def:interfaces-contracts-witness}. Let $B\triangleleft J$, with $\widehat B=\pi^{-1}(B)$ fine. Alternatively take $B=J$ and $\widehat B=D$ medium. One can refine the direction by a $J$-invariant flag and, at each grade, produce a retained set of slots separating its values. Each slot has $[D:D']\Le 2^{O_A(k)}$. The linear image of $B\cap J'$ on the tagged space has log order
\begin{equation*}
    \begin{cases}
    O_A(k^2/x)&\text{in the fine case},\\
    O_A(k^2)&\text{in the medium case}.
    \end{cases}
\end{equation*}
A subgroup of $J$ centralizing $B$ preserves each underlying slot space, possibly permuting the tags for identical spaces. The work is polynomial in the original degree, $p$ and explicit data, at the polynomial floor of the relative line bound.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Grades.} Use the dual flag or its reversal to treat one witness grade at a time. Each has dimension bounded by a retained alphabet size. For the dual $Z$ of a grade let $\cB$ be the algebra generated there by $B$ and $\mathfrak r$ its radical. Use the filtration
\begin{equation*}
    Z\ \Ge\ \mathfrak r Z\ \Ge\ \mathfrak r^2 Z\ \Ge\ \cdots\ \Ge\ 0.
\end{equation*}
Its terms are invariant under $J$ since $B$ is normal, so conjugation preserves the algebra and its radical.
For explicit construction compute a composition flag and take in the algebra the simultaneous kernel of its actions on the simple quotients. This ideal is nilpotent since it lowers the flag. It equals the radical since the radical annihilates simple modules and every nilpotent ideal is contained in the radical. Each new grade is killed by $\mathfrak r$. Thus it is semisimple for $B$ by the radical quotient structure in \citet[Lemma~5.10]{YeChuLin}.
Dualizing the resulting filtration gives the desired order of quotients on the direction. The procedure and all subquotients use Proposition~\ref{thm:basics-groups-operations} and Lemma~\ref{lem:interfaces-cover-inherit}.

\textup{(2)}\enspace \emph{An absolute type.} Work on one semisimple dual grade. For each orbit of rational simple types take the finite commuting field of one representative as an extension. This field splits that representative into the conjugate absolute types. Indeed its simple image algebra is a full matrix algebra over the commuting field, whose center splits into its distinct embeddings after this extension.
Conjugates under $J$ have the same field degree. Use each such orbit separately. There is no compositum over the whole list. Within this orbit use every $J$-orbit of absolute types, even when two of them are related by Frobenius. They can all be obtained over that field from the matrix algebra coordinates or by isotypic decomposition, using \citet[Proposition~5.13]{YeChuLin} with $p$ within the retained bound.

An absolute isotypic component is $S\otimes W$ with the simple space $S$ and its multiplicity space $W$. The group $B$ acts by $R(b)\otimes 1$. The stabilizer of the component acts by $T(a)\otimes M(a)$, with
\begin{equation*}
    T(a)R(b)T(a)^{-1}=R(aba^{-1}).
\end{equation*}
Conjugation preserves the full first matrix algebra, so an intertwiner for its simple modules gives $T(a)$ and the remaining factor commutes with that algebra. In particular the equation is exact, and the ambiguity in $T(a)$ is only a scalar, by absolute simplicity. Thus $T(ab)$ is proportional to $T(a)T(b)$ on the stabilizer and $T(b)$ is proportional to $R(b)$ for $b\in B$. These matrices are computed by linear equations. The stabilizer of a type and its translates are obtained by traversal among at most the dimension many types.

\textup{(3)}\enspace \emph{Applying the line bound.} Let $D_S$ be the preimage of the stabilizer of this absolute type. It contains $\widehat B$. Use the permutation alphabet supporting $S$, afforded by the original witness and Lemma~\ref{lem:interfaces-cover-inherit}. If $K$ is the kernel of the $D_S$-action on this alphabet, $K\cap\widehat B$ acts trivially on $S$. For $a\in K$ and $b\in\widehat B$ the commutator belongs to $K\cap\widehat B$. The conjugation equation therefore gives
\begin{equation*}
    T(a)R(b)T(a)^{-1}=R(b).
\end{equation*}
Here matrices at cover elements are evaluated at their images in $J$. By absolute simplicity $T(a)$ is scalar. These data on $D_S/K$ satisfy Definition~\ref{def:basics-linear-extension}, with the image of $\widehat B$ as the ordinary normal subgroup.

Apply Lemma~\ref{lem:basics-linear-span} to this actual alphabet image. In the fine case use its relative bound. In the medium case $\widehat B=D$ and hence $D_S=D$. The mixed width of Definition~\ref{def:basics-primitive-mixed} on the alphabet of size $t$ is $O(\log(t+2))$, since every simple section has permutation degree at most $t$ by Proposition~\ref{thm:basics-groups-operations}. Thus the log-order bound here is $O(\log^2(t+2))=O_A(k^2)$.

\textup{(4)}\enspace \emph{Choosing the slots.} Pull the resulting subgroup back to $D'$. Extend the coefficient field of this component if required by Lemma~\ref{lem:basics-linear-span}, using the resulting field throughout this orbit of tags. The degree of this extra extension is polynomial in $t$. Extend $S,W$ and the ambient dual grade by scalars. For the nonzero span $S'$ of the orbit of the resulting line in $S$ use
\begin{equation*}
    Y=S'\otimes W.
\end{equation*}
For $a\in D'$ the first matrix $T(a)$ preserves $S'$ by construction and the second preserves $W$, so $Y$ is stable. To bound the number of tags, write
\begin{equation*}
        [J:J']\Le [D:D']=[D:D_S][D_S:D'].
\end{equation*}
The first index is at most the dimension of the original grade and the second at most a fixed power of the witnessing alphabet size. The number of initial choices of a type is at most the grade dimension, counting all the absolute types. The genuine linear order bounds, including scalars, apply to $\widehat B\cap D'$. Its image in $J$ is exactly $B\cap J'$. The action on $W$ for this subgroup is the identity. The stated bounds follow.

The translates under $B$ span the chosen absolute component, since they span $S$ on the first factor by irreducibility and keep the whole $W$ on the second. All translates by $J$ therefore span the sum of the components in the orbit. Suppose a rational vector vanishes on every slot. For each absolute orbit it vanishes on the corresponding sum over the original commuting field, since this field embeds in the extension used for the slots of that orbit. Sum over the absolute orbits in the commuting field of the chosen rational type. We get vanishing on its whole extended isotypic summand, hence on the rational summand itself. This proves separation without computing a common extension. A commuting element acts on the isotypic component by $1\otimes M$ since it commutes with the full first matrix algebra. It preserves $Y$ and every translate, as its conjugates again commute with $B$. This proves the assertion about commuting groups on the underlying spaces, independently of the coset tags. All indices, dimensions and extension degrees in one grade have retained bounds.
\end{proof}
\fi

\section{Keeping the primitive actions}\label{sec:weights-companion}
\ifoutline\else

The order estimate for a slot does not yet give a short faithful permutation representation of its linear image. We have more information from the choice of the line. We know the primitive groups encountered on a particular path, with maps into them. We use the images of the slot stabilizer in these groups.

\begin{lemma}\label{lem:coefficients-slots-companion}
In the fine case of Lemma~\ref{lem:coefficients-slots-prepare} write $C_0$ for the compact order coefficient of Definition~\ref{def:interfaces-contracts-sizes} and suppose $B$ is the kernel of a specified compact projection $J\to C$. Use the trivial projection when $B=J$. For the medium case $B=J$ also use the trivial projection. At each specified slot there is an actual joint image
\begin{equation*}
    D'\longrightarrow \Gamma\Le C_*\times F_*,
\end{equation*}
on retained domains, with $F_*$ fine. The compact coordinate $C_*$ includes the old projection $C_1$ of $J'$ to $C$ and has log order at most $(C_0+O_A(1))k^2$. Its kernel over $C_1$ is fine in the relative fine case. In the whole medium case $C_*$ is medium. These maps are computed in polynomial time in the data and the retained degrees, including $p$ by value. The linear slot action factors through $\Gamma$. We call $\Gamma$ with these projections the companion of the slot.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The recorded path.} Follow the supporting alphabet in the line construction of Lemma~\ref{lem:basics-linear-span}. At an intransitive step stabilize the chosen supporting orbit. At a transitive step write $P$ for the whole primitive action on $s$ blocks and $K$ for its kernel before the further restrictions of that step. The current ordinary normal group is transitive here.
On its block kernel the chosen simple type restricts semisimply, and we pass to one isotypic component $U_0\otimes W_0$. The supporting block is fixed at this step and the recursive call follows $U_0$ on that block. Record the map to $P$, restricted to the final $D'$, including every block. This is a homomorphism because the final subgroup preserves all choices made above that step.
Passing to the supporting block divides the size of the current alphabet by $s$. Thus over the transitive steps the product of all $s$ is at most the original supporting degree, and the sum of their logs is $O_A(k)$.

\textup{(2)}\enspace \emph{Separating the two kinds of primitive actions.} Use Lemma~\ref{lem:basics-primitive-dichotomy} on the primitive action $P$ with width $O(\log(s+2))$. Run its polynomial search for the specified Cartesian action. If this fails, $\log|P|=O(\log^2(s+2))$. Record this map together with $C_1$ in $C_*$. The sum of the log orders of these primitive actions is bounded by a constant times the square of the sum of their log degrees since $s\Ge2$ at each step.

For every successful search put this action in the second list. In the notation of the lemma, writing $b$ for the number of letters at one coordinate, we have
\begin{equation*}
           \Alt(b)^j\Le P\Le\Sym(b)\wr\Sym(j),\qquad
           j\log b\Le\log s.
\end{equation*}
The inequality follows from $s=\binom{b}{r}^j$ with $1\Le r<b/2$. The transitive normal image of the ordinary group contains the socle $\Alt(b)^j$. Indeed its intersection with the socle is normal in $P$, the simple factors are permuted transitively and the centralizer of the socle in the displayed wreath product is trivial. If the intersection were trivial the two normal groups would commute. Thus $b\Le 2^{\eta k}$ by the alternating bound on $\widehat B$, inherited at each step by subgroups and images. Also $j\Le\log s=O_A(k)\Le 2^{\eta k}$ at the stated floor.

Every nonabelian simple section of $P$ is therefore a section of $\Sym(d)$ with $d=b$ or $d=j$. To see this, intersect a section source with the base kernel and then with the coordinate kernels. At each intersection its image in the simple group is either trivial or the entire group. An alternating section $\Alt(m)$ satisfies $m!/2\Le d!$, hence $m\Le d$. For each nonalternating section $T$ we obtain by Proposition~\ref{thm:basics-groups-operations} and Lemma~\ref{lem:basics-classical-minimum}
\begin{equation*}
           \log|T|\Le 128(\log d)^2
           \Le 128(\eta k)^2\Le D_{\mathrm{cut}}\gamma^2 k^2 .
\end{equation*}
This proves fineness for the entire second list and for its joint image $F_*$, by the same section argument. The algorithm uses the original permutations of the $s$ blocks. It never lists a large socle. In both lists the sum of the degrees is at most the original degree times the number of steps, so the actions are retained.

In the relative case the kernel of $C_*\to C_1$ is an image of a subgroup of $\widehat B$, so is fine. In the medium case $C_*$ itself is an image of a subgroup of the medium group $D$.

\textup{(3)}\enspace \emph{Exact linear factorization.} Use the last assertion about the path in Lemma~\ref{lem:basics-linear-span}. Let $g$ lie in the kernel of all the recorded maps, including $C_1$. Then $g\in\widehat B$. At every intransitive step the ordinary representation is obtained on the supporting orbit. At a transitive step the recorded identity on the blocks places the element in the ordinary block kernel. On the selected isotype it therefore acts exactly by
\begin{equation*}
    R_{U_0}(g)\otimes 1.
\end{equation*}
Here $g$ acts through its current block image. There is no multiplicity scalar in this identity. Continue on the chosen block. The ordinary action at a one-letter alphabet is trivial. Reading back up the path gives linear identity on $S'$, including on the scalar part of the action. In the original component the multiplicity space $W$ was already fixed by $\widehat B$. Thus the element acts trivially on the slot. Hence the genuine linear action, including scalars, factors through $\Gamma$. For the affine action we still keep the original cover and its offsets.
\end{proof}

There is one immediate use of the stronger order estimate for the whole fine group. It applies after the tag has been aligned, even if a subsequent restriction destroys the simplicity of the module.

\begin{lemma}\label{lem:coefficients-slots-whole-fine}
Suppose the full acting permutation cover is fine and a tagged slot from Lemma~\ref{lem:coefficients-slots-prepare} for the whole group has been aligned with its destination. With genuine affine offsets and any allowed subcoset of this alignment, one can compare its value in the time of Definition~\ref{def:interfaces-contracts-sizes}.
\end{lemma}

\begin{proof}
Pull the target back to the same slot. On the attained subgroup remove the translations of the linear kernel by Lemma~\ref{lem:interfaces-cover-translations}. The remaining affine problem factors through the old linear image on this tagged slot. Its order is $2^{O_A(k^2/x)}$, also on the dual and in prime coordinates. Traverse the image once by its matrices, keeping lifts.
Check every quotient value and reconstruct the full solutions by Proposition~\ref{thm:basics-model-answer} and the translation correction. No further assumption on the subgroup is needed.
\end{proof}
\fi

\section{Two cutoffs on a compact group}\label{sec:coefficients-residual}
\ifoutline\else

We transfer the support test of \citet[Appendix~L.1]{HJSub26} before discarding the original coordinates. The quotient used for the linear action still records a compact permutation image, even when that image is not faithful on the vector space.

The two cutoffs serve distinct purposes. At the fine cutoff we isolate the part of the group that has to be treated on its natural matrix models. At the higher, medium cutoff we identify the factors requiring support information about the input direction. The two compact images that enter this argument are the one supplied at entry and the one augmented with the retained primitive actions of Lemma~\ref{lem:coefficients-slots-companion}.

\begin{definition}\label{def:coefficients-residual-parts}
Use the polynomial floor of Definitions~\ref{def:basics-residual-cut} and~\ref{def:interfaces-contracts-sizes} for all current compact groups and both cuts. For a compact group $C$ use Proposition~\ref{thm:basics-residual-residual} at the fine and the medium cutoffs, taking as high precisely the nonalternating nonabelian composition factors strictly above the chosen log-order threshold. The first residual is $R$ and the second is $R^{\mathrm{h}}$. At the fine cutoff write
\begin{equation*}
    R=R_p R_o,\qquad
    P_p=O_p(R_p),\qquad T_p=R_p/P_p,\qquad
    N=\prod_{\ell\ne p} O_\ell(R_\ell),\qquad T_o=R_o/N.
\end{equation*}
Here $p$ is the coefficient prime, $R_p$ is the part in defining characteristic $p$ and $R_o$ the product of all other parts. These parts commute. Write $\pi_p:R_p\to T_p$ and $\pi_o:R_o\to T_o$ for the two quotient maps. The central product $T_p$ is generated by commuting perfect subproducts $T_{\mathrm{h}},T_{\mathrm{m}}$ above and at or below the medium cutoff, respectively.
More explicitly, the simple factors in the central products are sorted as follows.
\par\medskip\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
Group & Defining prime & Range of log orders of the simple factors\\
\midrule
$T_{\mathrm{h}}$ & $p$ & Above the medium cutoff\\
$T_{\mathrm{m}}$ & $p$ & Above the fine cutoff and at most the medium cutoff\\
$T_o$ & Different from $p$ & Above the fine cutoff\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

Trivial products are allowed. The notation permits central overlaps. The term \emph{heavy} refers to factors above the medium cutoff.
\end{definition}

\begin{lemma}\label{lem:coefficients-residual-projection}
At the retained large-rank floor the following assertions hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item In $R$, the defining-$p$ part of $R^{\mathrm{h}}$ is the terminal derived subgroup of $\pi_p^{-1}(T_{\mathrm{h}})$. Its quotient by its own $p$-core identifies with $T_{\mathrm{h}}$.
\item For a surjection $f:\widehat C\to C$ of compact groups with fine kernel, the residuals at each of the two cutoffs map onto their counterparts. Their parts for each defining characteristic map onto the corresponding parts. After dividing those parts by their respective prime cores, these maps are central quotients giving isomorphisms on the products of simple factors.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Changing the cutoff.} For each defining characteristic $a$ take the terminal derived subgroup of the preimage in $R_a$ of the product of its heavy components in $R_a/O_a(R_a)$. This subgroup covers that perfect product since taking a terminal derived group commutes with surjections. Its kernel there is an $a$-group. In particular its nonabelian composition factors are all heavy.
Any quotient of this subgroup without a heavy composition factor would be solvable and perfect, hence trivial. In particular it lies in $R^{\mathrm{h}}$, since it is normal in $C$ and its image modulo $R^{\mathrm{h}}$ has no heavy factor. Here normality follows from the invariance of the sets of components. Their product has quotient in $C$ without a heavy composition factor, by the description of $R$ and $C/R$. It equals $R^{\mathrm{h}}$ by the two containments.
To identify the defining-$p$ part, pass to the product of the heavy simple quotients. The full preimage in $R^{\mathrm{h}}$ of its defining-$p$ subproduct contains the specified perfect subgroup and has solvable quotient by it. Indeed all other commuting parts then contribute only their kernels over the simple product, extensions of groups of prime-power order by central factors.
Its terminal derived subgroup is exactly the specified subgroup. The heavy central product has center of order prime to $p$ and no nontrivial normal $p$-subgroup. Hence the kernel is the whole $p$-core of this part.

\textup{(2)}\enspace \emph{Changing the compact group.} For either cutoff the residual maps onto the residual by Lemma~\ref{lem:basics-residual-least}. A fine kernel has no high factor at either cutoff. The high simple factors above and below therefore correspond with multiplicities.
In the central product description these are genuine projections of the respective quotients by the solvable radicals. The radical above maps into the radical below. The resulting surjection between the two simple products is an isomorphism by the factor counts.

The defining prime is intrinsic at these ranks by the valuation argument of Lemma~\ref{lem:basics-residual-large}. Thus the isomorphism preserves the defining parts. The full preimages of the corresponding simple subproducts in the two residuals map onto one another. Taking terminal derived groups gives the assertion for these parts.

A normal prime core maps into the corresponding core. On dividing by the cores the induced epimorphism has kernel contained in the center, since it induces the isomorphism on simple products. This proves the assertion for every defining prime.
\end{proof}
\fi

\section{An aligned position and its two projections}\label{sec:weights-aligned}
\ifoutline\else

A choice of a tag restricts the group acting on the original data. The choice of a simple affine quotient may require another restriction. We have to preserve the old compact projection as these choices are made. Otherwise we might lose the link between a cycle acting on the simple quotient and the test performed on the entire input direction.

\begin{definition}\label{def:coefficients-residual-aligned}
Start with either affine problem of Definition~\ref{def:interfaces-contracts-comparison} under $G\Le C\times L$. Prepare a slot using $B=\ker(G\to C)$ and the genuine cover $D\to G$. In both problems the preimage of $B$ is fine since the kernel of the witness cover is fine, and so is $B$. At its representative write $D'$ for the subgroup used by Lemma~\ref{lem:coefficients-slots-companion} and $G'$ for its image in $G$.
A transport to another tag is first aligned by an actual permitted map. In the following discussion use the source subgroup of that alignment.

For an attained subgroup $H\Le G'$ take the entire preimage $\widehat H$ in $D'$. It maps to the actual companion subgroup
\begin{equation*}
    \Gamma_H\Le \widehat C\times F,\qquad F\text{ fine},
\end{equation*}
with $\widehat C$ its current compact projection. The old projection of $H$ is $C_H$. There is a specified map $\widehat C\to C_H$ with fine kernel. On the current affine direction of this slot take a simple quotient for $H$ as in Lemma~\ref{lem:interfaces-cover-successive}. Denote the simple direction by $V$ and its dual by $\cA$.
In taking $V$ we use prime coordinates for the space of values on the given slot. The groups $\widehat H$ and $\Gamma_H$ induce the specified linear actions on these spaces by the factorization in Lemma~\ref{lem:coefficients-slots-companion}. Affine offsets are retained on $\widehat H$ from $H$.
\end{definition}

\begin{lemma}\label{lem:coefficients-residual-effective}
Let $J$ be the image of $\widehat H$ on $\widehat C$ and the linear action on $V$ together. Use the parts of $\widehat C$. Then
\begin{equation*}
    \log |J|\Le(C_0+O_A(1))\,k^2.
\end{equation*}
In this estimate the subscript $A$ denotes the fixed retained degree convention. The image of $R\times1\Le\Gamma_H$ is a normal copy of $R$ in $J$, and $J/R$ is fine. The matrix coordinate of this copy need not be trivial. Each subgroup of $J$ obtained in solving this simple quotient can be stored on the original retained preimage. The affine comparison either has a transitive translation kernel over $J$ or descends exactly to $J$.
\end{lemma}

\begin{proof}
The kernel over $C_H$ acts on the original slot through a group of log order $O_A(k^2/x)$ by Lemma~\ref{lem:coefficients-slots-prepare}. Duality, field or prime-coordinate identification and subquotients give the new module without increasing the order. Now use the smaller kernel over $\widehat C$ and the compact bound of Lemma~\ref{lem:coefficients-slots-companion}.

The quotient of $\widehat C$ by the image of $\ker(\Gamma_H\to F)$ is a section of $F$. Indeed map $\Gamma_H$ to this quotient through its first projection. Therefore $R\times 1\Le\Gamma_H$. The joint map to $J$ factors through $\Gamma_H$, since both its components do. On $R\times1$ it remains injective because $\widehat C$ is retained, and conjugation on this image is precisely conjugation on $R$ by the compact coordinate.
Moreover $\Gamma_H/(R\times1)$ embeds in $(\widehat C/R)\times F$. At the fine cutoff $\widehat C/R$ is fine. In fact we need a bound on sections here, whereas the residual was defined by testing composition factors. To see the alternating condition, a simple alternating composition factor has degree at most $2+\log|\widehat C|$. At the polynomial floor this is below $2^{\eta k}$.
A nonalternating section of such a factor has log order $O((\log(2+\log|\widehat C|))^2)$ by Lemma~\ref{lem:basics-classical-minimum} on its small permutation presentation. Any section of a nonalternating permitted composition factor has at most its order. Alternating sections of such a factor are bounded in degree by the factor log order plus two, hence by $2^{\eta k}$. The section rule for extensions now gives the fine bounds. It follows that $J/R$ is fine.

Explicitly, write $\lambda$ for the linear action on $V$ and $\kappa$ for the projection to $\widehat C$. The presentation of $J$ uses
\begin{equation*}
    J=\widehat H/(\ker\kappa\cap\ker\lambda),
\end{equation*}
where both kernels are computed by Proposition~\ref{thm:basics-groups-operations}. To lift the pure residual, lift its compact generators through the projection of $\ker(\Gamma_H\to F)$ and then through $\widehat H$.
The affine assertion follows from Lemma~\ref{lem:interfaces-cover-translations} and simplicity of $V$. A nonzero image gives the whole translation group. Otherwise the joint denominator acts affinely as the identity, so all further computations can be performed on $J$ with actual preimages. In the transitive case Lemma~\ref{lem:interfaces-cover-translations} corrects every quotient label on the cover.
\end{proof}

A linear weight on the slot can be compared with the original weights only after the corresponding pure movements have been identified. In particular, having the same first coordinate on the two presentations does not imply trivial second coordinate on either of them.

\begin{lemma}\label{lem:coefficients-residual-weights}
Use the true support hypothesis on the original aligned action. On $\cA$ the action of $R_p$ factors through $T_p$. Each factor of $T_{\mathrm{h}}$ has the same support bound on a family of disjoint prime permutation cycles in its own natural coordinates. No support statement for $T_{\mathrm{m}}$ is needed.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The normal prime core.} The group $P_p$ is normal in $J$. Indeed it is characteristic in $R_p$, and conjugation on this normal copy of $R$ is through the compact action. Its fixed space in $\cA$ is nonzero since the action on the finite vector set has orbits of $p$-power sizes. The number of fixed vectors is therefore divisible by $p$, and zero is fixed. Normality makes the fixed space $J$-invariant. Simplicity forces it to be all of $\cA$.

\textup{(2)}\enspace \emph{Lifting a pure action.} Let $f:\widehat C\to C_H$ be the compact projection. Recall the maps
\begin{equation*}
    \widehat H\xrightarrow{\ \xi\ }\Gamma_H\Le\widehat C\times F,
    \qquad
    \widehat H\xrightarrow{\ \zeta\ }H\Le C_H\times L.
\end{equation*}
The first coordinates are related by $f$. The two second coordinates need not agree. We need no map from $\Gamma_H$ to $H$. Put $K=\ker(\operatorname{pr}_L\circ\zeta)$. The group $\widehat H/K$ embeds in $L$. Its quotient $\Gamma_H/\xi(K)$ is therefore medium. The pure heavy residual is already a subgroup of $\Gamma_H$, since $R^{\mathrm{h}}\Le R$. It has no nontrivial medium quotient by Lemma~\ref{lem:basics-residual-least}. Consequently
\begin{equation*}
    R^{\mathrm{h}}\times1\Le\xi(K).
\end{equation*}
In particular, for each $c\in R^{\mathrm{h}}$ the pair $(c,1)$ has a real lift acting by $(f(c),1)$ in the old coordinates. This is the lift $\widehat h\in K$ in Figure~\ref{fig:slot-lift}. This is where the medium hypothesis on $L$ is used. It would not give this conclusion for the whole fine-cutoff residual.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    box/.style={draw=Ink!56,rounded corners=2pt,inner sep=5pt,align=center,
              minimum width=4.45cm,minimum height=1.24cm},
    proj/.style={box,fill=Accent!7,draw=Accent!80,minimum width=2.15cm},
    tag/.style={font=\footnotesize,fill=white,inner sep=1.5pt,text=Ink}]
    \node[box,minimum width=2.35cm] (cover) at (0,0)
          {$\widehat H$\\[2pt] $\widehat h\in K$};
    \node[box] (gamma) at (5.52,1.35)
          {$\Gamma_H\Le\widehat C\times F$\\[2pt] $(c,1)$};
    \node[box] (old) at (5.52,-1.35)
          {$H\Le C_H\times L$\\[2pt] $(f(c),1)$};
    \node[proj] (newc) at (11.07,1.35) {$\widehat C$\\[2pt] $c$};
    \node[proj] (oldc) at (11.07,-1.35) {$C_H$\\[2pt] $f(c)$};
    \draw[gi arrow] (cover.east) --node[tag,above=2pt] {$\xi$} (gamma.west);
    \draw[gi arrow] (cover.east) --node[tag,below=2pt] {$\zeta$} (old.west);
    \draw[gi arrow] (gamma.east) --node[tag,above=2pt] {project} (newc.west);
    \draw[gi arrow] (old.east) --node[tag,above=2pt] {project} (oldc.west);
    \draw[gi arrow] (newc.south) --node[tag,right=3pt] {$f$} (oldc.north);
\end{tikzpicture}

    \caption{The same lift $\widehat h\in K$ has images $\xi(\widehat h)=(c,1)$ and $\zeta(\widehat h)=(f(c),1)$.}
    \label{fig:slot-lift}
\end{figure}

\textup{(3)}\enspace \emph{Matching the cycle groups.} Apply Lemma~\ref{lem:coefficients-residual-projection} at the medium cutoff. For the matched simple factor use the same natural chart, composed with the central quotient on the lower side. The supported field and prime special linear blocks have a spare fixed axis, or a spare fixed pair of axes. They meet the scalar kernel trivially.
In these compatible charts we can use the very same cycle matrices above and below. This is important since an abstract isomorphism between the simple quotients alone would not specify a tested subgroup of matrices. One may in any case retain just $b_*+1$ tested cycles, using at most $5(b_*+1)$ axes and their partners, leaving spare axes at the polynomial rank floor. The supported test is made on $C_H$ with its retained reference data before forgetting the projection to $H$.

In the defining part of the upper heavy residual, take a Sylow $\ell$-subgroup of the preimage of the cycle group through the $p$-core. It and its lower image are elementary families over the same matrices.
Any two such families over the same prime matrices are conjugate over the kernel. Indeed Sylow conjugacy in the inverse image of the entire family gives a conjugator. Multiplying it on the left by an element of the destination Sylow subgroup makes its image the identity. The generator over each specified matrix is then unique.

For a paired cover as in Definition~\ref{def:interfaces-contracts-support}, let $E_c$ be the cycle group in the lower central product. Write $\pi$ for the lower heavy defining-$p$ quotient by its $p$-core and $\rho$ for the old linear action. The common elements required in that definition put the supplied pairs in
\begin{equation*}
            \{(\pi(r),\rho(r,1)):r\in\pi^{-1}(E_c)\}.
\end{equation*}
This group's kernel over $E_c$ is a $p$-group. Since the cycle length $\ell\in\{3,5\}$ differs from $p$, both the supplied simultaneous lifts in the paired image and those coming from the upper family give Sylow $\ell$-subgroups here. Thus the same conjugacy argument compares the two linear actions with the whole scalar family retained.

\textup{(4)}\enspace \emph{The current module.} For the upper elementary abelian family $E_*$ use the subgroup
\begin{equation*}
    K\cap \xi^{-1}(E_*\times1)\ \Le\widehat H.
\end{equation*}
Its two images are exactly $E_*\times1$ and $f(E_*)\times1$. On the old direction the action thus factors through the lower family and on the current module through the upper one. These two elementary groups are identified by $f$ on all generators. There is no need for a splitting of this subgroup onto $E_*$.
By Lemma~\ref{lem:interfaces-cover-inherit} the new module is a subquotient of the old coefficient actions with the indicated duals and scalar changes. More explicitly, forming a slot takes a subspace of the extended dual, and taking its values dualizes this subspace over the extension. Upon restriction of scalars one may identify that dual with the prime-field dual by composing each functional with the field trace. This map is injective by the trace pairing and the prime dimensions agree. Scalar extension followed by restriction of scalars on a prime-field action gives copies of the same action. The remaining operations on the direction take invariant subquotients and the last dual. The weight bound passes to each of these operations.
Indeed the disjoint-cycle group has order prime to $p$, its weight decomposition is exact after scalar extension, and dualizing or applying a field embedding does not alter the number of nontrivial entries. This proves the bound on $\cA$ separately for each heavy component.
\end{proof}

The two parts of the argument can now be used on the same slot. On a factor in a different characteristic we can compute a maximal weight on a short list. On a heavy defining-characteristic factor we already have a support bound, on the actual directions selected by the comparison. We next use both to construct tests in a tensor power of the simple dual.
\fi
\space%
\fi

\ifnum\LastChapter>32
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{The linear comparisons}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{The two actions on a tensor factor}\label{ch:tensors}
\ifoutline\else
We return to a single aligned position. Its current direction $V$ is simple over $\F_p$, and $\cA=V^*$ is the simple dual. In this chapter we compare vectors under the linear action. We will use the result for affine transport after accounting for the offsets separately.

For $v\in V$ and a subspace $B$ of the extended dual, write $v|_B$ for the form $f\mapsto f(v)$ on $B$. The central object of the comparison is
\begin{equation*}
                   (v|_B)^{\otimes4}\big|_{Y},
                   \qquad Y\Le B^{\otimes4}.
\end{equation*}
We need two spanning assertions. The spaces $B$ must span the extended dual, and for each $B$ separately the test spaces $Y$ must span $B^{\otimes4}$. We can then recover $v$ up to small scalar choices and reconcile them.

We use the fourth tensor power construction of \citet[Appendices~L.1--L.3]{HJSub26}. The two kinds of large factors enter the construction at different places. A factor with defining prime different from $p$ helps choose $B$ by the weight calculation in Chapter~\ref{ch:weights}. For the large factors in characteristic $p$ we use the transported support hypothesis to find enough fixed vectors on the multiplicity space. We keep track of the group acting on each resulting test. In particular the factors between our two order thresholds have yet to be dealt with at a fixed test.
\fi

\section{Vectors fixed off a short list of axes}\label{sec:coefficients-heavy}
\ifoutline\else

Use the alignment of Definition~\ref{def:coefficients-residual-aligned}, the group $J$ of Lemma~\ref{lem:coefficients-residual-effective} and the notation in Definition~\ref{def:coefficients-residual-parts}. We begin by giving the sizes of the natural spaces at the two thresholds.

\begin{lemma}\label{lem:coefficients-heavy-profile}
In the current alignment all simple factors of $T_p$ and $T_o$ have natural dimensions $n_i$ and matrix field sizes $q_i$ with
\begin{equation*}
    n_i\log q_i=O_A(k),\qquad n_i\Ge c_A k/x^2,\qquad
    \log q_i=O_A(x^2).
\end{equation*}
There are $O_A((1+C_0)x^2)$ such factors. For $T_{\mathrm{h}}$ one can replace $x^2$ by $x$ in the dimension and field bounds. For $T_{\mathrm{m}}$ the order of each natural perfect matrix group has logarithm $O_A(k^2/x)$. For each fixed polynomial $P$ we may choose the polynomial floor in $U$ so all natural ranks exceed $P(U)$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:basics-residual-large} to the retained projection with log order at most $(C_0+O_A(1))k^2$, at normalized cutoffs $\Theta_A(x^{-2})$ and $\Theta_A(x^{-1})$. In fact, put $\theta=D_{\mathrm{cut}}\gamma^2$ or $C_{\mathrm{test}}\alpha^2$ for the two normalized cutoffs. A factor above this cutoff satisfies $n_i^2\log q_i>\theta k^2$. Combining this with $n_i\log q_i=O_A(k)$ gives $n_i=\Omega_A(\theta k)$ and $\log q_i=O_A(\theta^{-1})$. Dividing the compact log-order bound by the smaller cutoff gives the count.

On a medium factor the natural group has only a scalar kernel over its simple quotient.
This kernel has size at most $q_i$, while the simple quotient has log order at most $C_{\mathrm{test}}\alpha^2 k^2$. This gives the last order bound at the polynomial floor. The natural ranks are at least $(n_i-2)/2$ for these large groups, giving the final assertion since $x\Le U$.
\end{proof}

We first consider the heavy part in characteristic $p$. The following argument of \citet[Appendix~L.3]{HJSub26} turns a bound on the supports of characters into a statement about ordinary fixed vectors. At the simple quotient in hand, the fixed spaces will already span.

\begin{lemma}\label{lem:coefficients-heavy-generation}
Use the effective group $J$ on the simple dual $\cA$ and the parts of its retained compact coordinate. The images $S$ in $T_{\mathrm{h}}$ of products of full supported groups, each with the ambient type and omission at most $10 b_*$, satisfy
\begin{equation*}
    \cA=\sum_S \cA^{\pi_p^{-1}(S)}.
\end{equation*}
Here $\pi_p^{-1}(S)$ is taken in $R_p$, including $P_p$. For any four of the indicated stabilizing groups their intersection contains one with omission at most $80 b_*$ per factor.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Restriction to the heavy product.} By Lemma~\ref{lem:coefficients-residual-weights} the action descends through $P_p$ and each heavy factor has its stated support bound. The preimage of $T_{\mathrm{h}}$ is normal in $J$, since the set of its simple factors is invariant under conjugation on the compact group. The restriction of $\cA$ to this preimage is semisimple. Indeed a simple submodule for this normal subgroup exists, and its $J$-translates are simple submodules whose sum is all of $\cA$ by irreducibility.
It suffices to treat each simple $T_{\mathrm{h}}$-submodule over $\F_p$.

\textup{(2)}\enspace \emph{A character of maximum support.} On such a submodule extend scalars to split the cycle families. They commute across factors in the natural central product. The product action on the module therefore admits simultaneous weights, even when different factors use different cycle lengths. These are statements on $T_{\mathrm{h}}$ itself. Separately chosen lifts to the original group need not commute. Write $c_{ij}$ for the $j$th cycle in factor $i$ and $\chi$ for an occurring simultaneous character. Maximize
\begin{equation*}
             \sum_i |I_i|,\qquad I_i=\{j:\chi(c_{ij})\ne1\}.
\end{equation*}
The maximum is over occurring characters on this one simple submodule. In every factor at most $b_*$ entries of this weight are nontrivial.
Remove their axes and the matching partners, at most $10 b_*$ dimensions. In the linear model use the corresponding direct complement, and in the form models the orthogonal complement of the removed pairs.

On the extended submodule take
\begin{equation*}
        D=\bigcap_i\bigcap_{j\in I_i}\ker\bigl(c_{ij}-\chi(c_{ij})I\bigr).
\end{equation*}
Only the selected nontrivial eigenvalues have been imposed. In particular $D$ is nonzero. All other listed cycles act trivially on $D$. Indeed the remaining operators diagonalize there and a nontrivial eigenvalue of any one of them would increase the chosen support.

\textup{(3)}\enspace \emph{The complementary groups.} For each factor the full perfect group on its remaining summand commutes with the selected cycles and therefore preserves $D$. It contains an unused cycle because the original list in that factor has more than $b_*$ cycles. The cycle has noncentral natural image, so its normal closure in the full perfect group is the whole group by simplicity modulo the center. The kernel of the action of the complementary group on $D$ contains this normal closure, so the group fixes $D$ pointwise.

\textup{(4)}\enspace \emph{Descent and span.} A nonzero common fixed space remains nonzero over the original field by linear equations. Translate a nonzero rational fixed vector by $T_{\mathrm{h}}$. These translates span the chosen simple submodule and are fixed by the corresponding conjugate supports. Only inner conjugations of the actual natural groups have been used to obtain this span.
The final assertion is Lemma~\ref{lem:coefficients-frames-intersection} on each natural space before projection. The trivial heavy product uses the identity support and $P_p$ already acts trivially.
\end{proof}

For instance, when $b_*=0$ all tested cycles have only the eigenvalue one. They act trivially since their orders are prime to $p$. Conjugating a single one in its natural group gives triviality of that whole factor. The lemma makes the corresponding assertion after deleting the few occupied cycles when $b_*>0$.

\begin{corollary}\label{cor:coefficients-heavy-coefficients}
Suppose a projection on a scalar extension of $\cA$ commutes with $R_p$ and has image $H_0\otimes D_0$ over an algebraic closure, with $H_0\ne0$ and $R_p$ acting on $D_0$ alone. The fourth power $D_0^{\otimes4}$ is spanned by tensors fixed by preimages of full heavy supports omitting at most $80 b_*$ dimensions per heavy factor.
\end{corollary}

\begin{proof}
Let $e$ denote the specified projection. Choose a nonzero $\lambda\in H_0^*$. Consider the map
\begin{equation*}
    a\longmapsto (\lambda\otimes 1)e(a).
\end{equation*}
It is $R_p$-equivariant because $R_p$ acts on the second tensor factor alone. It is onto $D_0$ since for any $d\in D_0$ we may use $e(a)=h\otimes d$ with $\lambda(h)=1$. Apply this map to spanning vectors from Lemma~\ref{lem:coefficients-heavy-generation} after scalar extension. Each resulting coefficient is fixed by the same supporting group as its source.
The pure tensors of four coefficients span the fourth tensor power and the intersection assertion in Lemma~\ref{lem:coefficients-heavy-generation} supplies a common support.
\end{proof}
\fi

\section{A letter in a permutation representation}\label{sec:coefficients-opposite}
\ifoutline\else

We adapt the opposite-characteristic argument of \citet[Appendices~L.2 and~L.6]{HJSub26} to the effective image of a single simple quotient. To use the natural groups in $T_o=R_o/N$, we first need a nonzero space on which the relevant kernel acts trivially. Taking the fixed space of all of $N$ could give zero. Instead we take the image of a letter stabilizer on the original permutation witness. Its intersection with $N$ fixes a nonzero vector, and the index bound from the letter leaves large supported groups in $T_o$.

\begin{lemma}\label{lem:coefficients-opposite-point}
On the simple dual $\cA$ and effective group $J$ there exist a subgroup $J_a$ of index at most $2^{O_A(k)}$ and subgroups
\begin{equation*}
    H_a=J_a\cap R_o,\qquad N_a=J_a\cap N,
\end{equation*}
with $\cA^{N_a}\ne0$. They can be found in polynomial time given the effective image and residual. The group $H_a$ acts on the fixed space through $\pi_o H_a\Le T_o$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A nilpotent preimage.} Use the map $\varphi:\widehat H\to J$ of Lemma~\ref{lem:coefficients-residual-effective}. The group $N$ is nilpotent of order prime to $p$, being the product of commuting groups of distinct prime-power orders. It is normal in $J$. Take $D_0\Le\widehat H$ minimal among the subgroups mapping onto $J$. This costs polynomial time by Lemma~\ref{lem:basics-groups-minimal}. Set
\begin{equation*}
        K=\ker(\varphi|_{D_0}),\qquad W=D_0\cap\varphi^{-1}(N).
\end{equation*}
We claim that $W$ is nilpotent. Let $P$ be any Sylow subgroup of $W$. Its image is a Sylow subgroup of $N$, hence characteristic in $N$ and normal in $J$. Thus $PK$ is normal in $D_0$. For $g\in D_0$, both $P$ and $gPg^{-1}$ are Sylow in $PK\Le W$. Conjugacy within $PK$ gives
\begin{equation*}
             D_0=N_{D_0}(P)PK=N_{D_0}(P)K.
\end{equation*}
Thus $N_{D_0}(P)$ still maps onto $J$. Minimality gives $N_{D_0}(P)=D_0$. This holds for every Sylow subgroup of $W$ and proves the claim.

\textup{(2)}\enspace \emph{A nonzero image of a letter.} By Lemma~\ref{lem:interfaces-cover-inherit} the module $\cA$ comes from a specific original permutation alphabet $\Omega$ as a subquotient, since it is simple. Restrict that witness to the product $W_{p'}$ of the Sylow subgroups of $W$ away from $p$. The permutation module is completely reducible for this group by averaging projections.
Thus the quotient map from the specified submodule onto $\cA$ extends equivariantly to the whole permutation module, by taking it to be zero on a $W_{p'}$-invariant complement. Indeed, given any projection onto the submodule, the average of its conjugates by $W_{p'}$ is an equivariant projection, since each conjugate maps into the submodule and is the identity there. Some basis letter $a$ has nonzero image under the extended quotient map, fixed by $(W_{p'})_a$.

\textup{(3)}\enspace \emph{The stabilizer image.} Set $J_a=\varphi((D_0)_a)$. This denotes the \emph{image} of a stabilizer. We need no action of the quotient $J$ on $\Omega$. Its index satisfies
\begin{equation*}
       [J:J_a]=[D_0:(D_0)_a K]\Le [D_0:(D_0)_a]\Le|\Omega|.
\end{equation*}
We have
\begin{equation*}
    N_a=\varphi(W_a)=\varphi((W_{p'})_a).
\end{equation*}
The first equality follows by taking preimages. For the second, the $p$-part of a member of $W_a$ maps trivially to $N$, while its prime-to-$p$ part is a power of that member and also fixes $a$. Thus $\cA^{N_a}\ne0$. For each letter compute the image of its stabilizer and then the intersection with $N$ by Proposition~\ref{thm:basics-groups-operations}. Solve linear equations for its fixed space. This finds a suitable letter without computing the average. Both $H_a$ and $N_a$ are normal in $J_a$ and $H_a\cap\ker\pi_o=N_a$.
This proves the action assertion.
\end{proof}

In particular no action of $J$ on all letters was constructed in this argument. Different lifts in $D_0$ may permute the letters differently. The small index of $J_a$ comes solely from the action before taking the image.

\begin{lemma}\label{lem:coefficients-opposite-supported}
There is a product of full supported groups in the natural factors of $T_o$ whose image $T_{\mathrm{s}}$ lies in $\pi_o H_a$. The omissions are $U^{O_A(1)}$ per factor. One can construct it and evaluate its elements on $\cA^{N_a}$ in $2^{U^{O_A(1)}k}$ times polynomial work in the original data.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:coefficients-opposite-point} and
\begin{equation*}
    [T_o:\pi_o H_a]\Le [R_o:H_a]\Le [J:J_a]\Le 2^{O_A(k)}.
\end{equation*}
The natural product maps onto $T_o$ with central kernel by Proposition~\ref{thm:basics-residual-residual}. In more detail, the product of the prime parts maps onto $R_o$ with central kernel since they commute with one another. Factoring out their prime cores in the source and $N$ in the target leaves a central kernel, since a tuple mapping into $N$ can be multiplied by a tuple of prime-core elements to enter the old kernel.

Take one natural factor at a time, embedded as the identity on all the other factors. For each such factor pull $\pi_o H_a$ back to that factor. The index is at most the same bound. Apply Lemma~\ref{lem:basics-classical-single-frame}. In dimension $n_i$ over the field of size $q_i$ the omission is at most
\begin{equation*}
    O_A\bigl(k/(n_i\log q_i)\bigr)=U^{O_A(1)},
\end{equation*}
by Lemma~\ref{lem:coefficients-heavy-profile}. The perfect groups supported on the resulting summands are of the indicated kind, allowing the orthogonal choice in an even symplectic group. For example, $k/(n_i\log q_i)=O_A(x^2)$ and $n_i=\Omega_A(k/x^2)$, so at the stated floor the upper bound on the omission is smaller than $n_i/2$. This excludes the full-basis option with zero remaining dimension. The images of the individual supports all belong to $\pi_o H_a$, hence so does their product.

For construction use Lemma~\ref{lem:coefficients-frames-enumerate}, testing the generators of each candidate by membership in the specified image. The natural maps from Proposition~\ref{thm:basics-residual-residual} are used on their actual matrix groups.
Lift an image element through $H_a\to\pi_o H_a$ by Proposition~\ref{thm:basics-groups-operations}, and use that lift on the fixed space. Two lifts differ by $N_a$ and agree there. This uses no intersection algorithm for arbitrary subgroups. The number of trials has logarithm $U^{O_A(1)}k$ by the field, degree and count estimates of Lemma~\ref{lem:coefficients-heavy-profile}.
\end{proof}
\fi

\section{Two groups at a tensor position}\label{sec:tensors-tag}
\ifoutline\else

We have used two different ways to find a large group preserving a nonzero space. On the heavy defining factors we have a sum of fixed spaces. On the other primes we have a single fixed space from the letter stabilizer, on which a full product of large natural groups acts. We take a weight space for this latter product first, then apply the two fixed-vector arguments on the two tensor factors inside it.

\begin{definition}\label{def:coefficients-opposite-tag}
Pull the action of $T_{\mathrm{s}}$ on $\cA^{N_a}$ back to the natural product giving $T_{\mathrm{s}}$ in Lemma~\ref{lem:coefficients-opposite-supported}. Apply Proposition~\ref{thm:coefficients-symbols-symbol} to this product on that full fixed space. The result is a field $E$ and a nonzero full weight subspace $B\Le \cA_E=E\otimes_{\F_p}\cA$. Let $L_o\Le T_{\mathrm{s}}$ run over the images of the further supported groups in that proposition. Use the selected complementary space in each factor and the form inherited there, with the orthogonal form kept when it was chosen inside a symplectic factor. We may list all further supports in these complements within the given bounds.
These lie in the product of the complementary groups preserving $B$. Let $L_{\mathrm{h}}\Le T_{\mathrm{h}}$ run over the images of the products of full supports of the ambient type omitting at most $80 b_*$ dimensions in each heavy factor. Put
\begin{equation*}
    K_o=(\pi_o|_{H_a})^{-1}(L_o),\qquad
    K_{\mathrm{h}}=\pi_p^{-1}(L_{\mathrm{h}})\Le R_p,\qquad
    \widetilde M=\pi_p^{-1}(T_{\mathrm{m}})\Le R_p.
\end{equation*}
The group $K_o$ preserves $B$ through its supported action and $K_{\mathrm{h}}$ preserves $B$ by commutation with the opposite part. The groups commute. The initial tags are the actual triples $\tau=(B,K_o,K_{\mathrm{h}})$. Close these triples under $J$ by transport of subspaces and conjugation of subgroups, and under the $p$-power Frobenius on $E$ by conjugating the subspace. Use equality of subspaces and of the specified subgroups, with no extra choices of lifts or bases. For a transported tag use the same letters for its entries. Write
\begin{equation*}
    J_\tau=\Stab_J(\tau),\qquad
    Y_\tau=(B^{\otimes4})^{K_oK_{\mathrm{h}}}.
\end{equation*}
An empty product on either side uses the trivial supported image. The associated preimage still includes the specified kernel.
\end{definition}

The fourth tensor test on this tag takes four entries $f_1,\ldots,f_4$ from $B$ and uses the linear form on $B^{\otimes4}$ determined by
\begin{equation*}
        f_1\otimes f_2\otimes f_3\otimes f_4
                 \longmapsto \prod_{i=1}^4 f_i(v).
\end{equation*}
Its restriction to $Y_\tau$ is taken by linear algebra. The group at the tag may move every one of the four entries. It acts by one and the same map on all four.

\begin{lemma}\label{lem:coefficients-opposite-span}
Write $\sum_B$ for the sum over first entries in the tag set, counting a given subspace just once. The tag set has cardinality at most $2^{U^{O_A(1)}k}$ and can be constructed within that bound times a polynomial in the original input. It has the following properties.
\begin{equation}\label{eq:tensors-spans}
    \cA_E=\sum_B B,\qquad
    B^{\otimes4}=\sum_{\tau\text{ with first entry }B}Y_\tau.
\end{equation}
Each $Y_\tau$ is carried to $Y_{j\tau}$ by $j\in J$. The second identity holds separately for each $B$. We require no claim that the fourth powers of the individual subspaces span the fourth power of their sum.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Existence and the first span.} By part \textup{(2)} of the proof of Lemma~\ref{lem:coefficients-opposite-point}, $\cA$ is a subquotient of a permutation module on a retained alphabet, so its dimension is at most the alphabet size. The field and natural parameters meet Proposition~\ref{thm:coefficients-symbols-symbol} with $P=U^{O_A(1)}$ by Lemma~\ref{lem:coefficients-heavy-profile} and the bounded omissions.
In particular the extension degree is at most $2^{U^{O_A(1)}}$. The sum of the $J$-translates and Frobenius conjugates of the chosen $B$ is a nonzero $J$-submodule defined over $\F_p$. Indeed, in an original rational basis, Frobenius takes the reduced row echelon matrix of a subspace to that of its conjugate. For the invariant sum this matrix has all entries in $\F_p$. It therefore equals $\cA_E$ by simplicity.

\textup{(2)}\enspace \emph{Fixed tensors.} The group $R_p$ commutes with $R_o$. It preserves $\cA^{N_a}$ and its projection by averaging over $N_a$, whose order is prime to $p$. It also commutes with the projections selecting $B$ there. The composition is a projection commuting with $R_p$. This averaging is used only for the existence of the projection. The fixed space itself is obtained from generators.

Use the decomposition $B=H_0\otimes D_0$ of Proposition~\ref{thm:coefficients-symbols-symbol} over the algebraic closure. The groups $K_o$ act through the indicated supported groups on $H_0$ alone. As $R_p$ commutes with the entire action of the natural product on the fixed space, it acts on $D_0$ alone.
Thus $H_0^{\otimes4}$ is spanned by vectors fixed by the indicated choices of $K_o$, and $D_0^{\otimes4}$ is spanned by vectors fixed by the choices of $K_{\mathrm{h}}$ by Corollary~\ref{cor:coefficients-heavy-coefficients}. Taking their tensor products and reordering the four pairs proves the second span over the algebraic closure for the original $B$.
Fixed spaces and the rank of their sum commute with field extension by linear equations. This proves the same assertion over $E$. Transport and Frobenius give it for every $B$. The formula for $Y_\tau$ gives the stated equivariance since the subgroups in the tag are conjugated along with the first entry.

\textup{(3)}\enspace \emph{Orbit bounds.} Before closure the product of the two list sizes is $2^{U^{O_A(1)}k}$ by Lemma~\ref{lem:coefficients-frames-product}. For one initial triple restrict first to $J_a$, of index at most $2^{O_A(k)}$. Its members preserve $H_a$ and $N_a$. The subgroup acting on $T_o$ by conjugation by some element of $L_o$ has index in $J_a$ at most
\begin{equation*}
    |\Out(T_o)|\,[T_o:L_o].
\end{equation*}
To see the index bound, intersect the automorphism image first with $\Inn(T_o)$ and then with the image of $L_o$ in $\Inn(T_o)$. The latter image has index at most $[T_o:L_o]$ in $\Inn(T_o)$.

Any such member $j$ preserves both $K_o$ and $B$. Indeed the assertion for the subgroup follows from the preimage definition. For the subspace, lift the inducing element of $L_o$ to $u\in K_o$. On $\cA^{N_a}$ the element $u^{-1}j$ commutes with the action of every $h\in H_a$, since the commutator belongs to $N_a$. Hence it preserves the full selected weight space.
The element $u$ preserves it by the supporting choice itself. In this argument keeping the entire weight space matters. A map centralizing the operators defining a weight preserves the simultaneous eigenspace but could move a chosen line inside that space.

The displayed index has logarithm $U^{O_A(1)}k$ by the index and outer bounds in Lemma~\ref{lem:coefficients-frames-product}. The number of conjugates of $K_{\mathrm{h}}$ is bounded by the number of automorphic images of $L_{\mathrm{h}}$ there, since $P_p$ and the heavy subproduct are invariant. Multiply these bounds and the field degree. Traverse each resulting orbit on the actual triples.
Subgroup equality is mutual membership of generators in the supplied section by Proposition~\ref{thm:basics-groups-operations}. All powers of vector spaces used in a triple have fixed arity. This proves the construction bound.
\end{proof}

As an illustration of the two spans, take two lines $B_1=Ee_1$ and $B_2=Ee_2$ in $E^2$. Their fourth powers together have dimension two, whereas $(E^2)^{\otimes4}$ has dimension sixteen. For the tests above we will recover the form on each individual $B$ after allowing a scalar there. It is only at this point that spanning the original dual becomes useful.
\fi

\section{Comparing the values on the list}\label{sec:coefficients-sweeps}
\ifoutline\else

The occupied-label argument of \citet[Appendix~A.5]{HJSub26} lets us compare lists without enumerating an entire space of possible values. A large orbit pays for prescribing one target, through the index of the resulting stabilizer. Once all occupied labels have small orbits, we compare strings on the union of those orbits. The polynomial floor in the compact string theorem lets us use the permutation image on this union as the compact group.

\begin{lemma}\label{lem:coefficients-sweeps-lists}
Consider a specified action of a permutation cover on labels. Let $b,c$ be nonnegative bounds, rounded up if needed. Suppose the action factors through an image of log order at most $c k^2$ and each list has at most $2^{bk}$ occupied labels with positive multiplicities. Assume $b,c\Le U^{O_A(1)}$. Labels have length at most $2^{U^{O_A(1)}k}$ times a fixed polynomial in the input, and images and equality have polynomial cost in these bounds.
For each pair of listed labels and each inherited subcoset suppose complete single-label transport is available with the cost in Definition~\ref{def:interfaces-contracts-sizes}.

Then one can compare the two lists at the same cost and a polynomial floor in $U$. This is valid through a bounded absolute number of nested applications. All kernels are retained.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:basics-groups-occupied} with $D=\lceil(1+b)(1+c)x\rceil$. Along a branch each prescription at an orbit of size $>2^{Dk}$ reduces the log order of the acting image by more than $Dk$. There are at most $2^{bk}$ candidate destinations at a step. The branching contribution to the logarithm is therefore bounded by
\begin{equation*}
    (ck^2/(Dk))\,bk=bc k^2/D\Le k^2/x.
\end{equation*}
In the remaining case take the union of the orbits of the occupied source labels. Its size is at most $2^{(b+D)k}$. If any target label is outside the union the comparison fails. Otherwise compute the permutations induced on this whole set. The current subgroup maps into the bounded-order image, and the kernel fixes every label including its tag. Thus the induced group has log order at most $ck^2$.

The induced group acts faithfully on the union. Use Proposition~\ref{thm:core-retained-ordinary} for the two strings of multiplicities, including zeros. We keep the scale $k$. The four parameters in Definition~\ref{def:core-retained-budget} can be taken to be
\begin{equation*}
        A'=B'=b+D,\qquad C'=\max(1,c),
        \qquad s=\lceil x\rceil .
\end{equation*}
All are polynomially bounded in $U$. The floor for this application is therefore allowed, and $k^2/s\Le k^2/x$. Lift the answer by Proposition~\ref{thm:basics-groups-operations}. The cost of the lists, traversals and generator operations adds $U^{O_A(1)}k$ to the log cost, absorbed by a polynomial floor.
The displayed orbit cutoff only applies to a traversed auxiliary list. It changes no width or original witness degree.

In a bounded nesting choose cutoffs in order from the outside. A bounded composition of fixed polynomials is polynomial and the number of log charges on a path is bounded. The use of Lemma~\ref{lem:basics-groups-occupied} includes merging the branches and the two homogeneous computations.
\end{proof}

\begin{corollary}\label{cor:coefficients-sweeps-tagged}
Under the same size and order assumptions, suppose a transported set of tags is explicit, with one value at each tag. The values are carried by specified bijections between value spaces, satisfying the composition law. For simultaneous comparison it suffices to have complete transport for any prescribed pair of values after aligning their tags, under every subsequent restriction to a subcoset.
\end{corollary}

\begin{proof}
Use Lemma~\ref{lem:coefficients-sweeps-lists} on the pairs consisting of the tag and the value. A single tag alignment is an orbit and stabilizer computation on the explicit set by Proposition~\ref{thm:basics-groups-operations}. Pull the target value back by a successful representative. The resulting test is the stipulated one. The tag in every label forces equality at the required position.
\end{proof}

For the list of tensor tests the tag is the triple $\tau$ and the value is the restriction of the fourth tensor of a form to $Y_\tau$. For each pair of aligned triples we need the value comparison under any subgroup of the stabilizer left from earlier comparisons. We next give that comparison.
\fi

\section{A kernel acting by scalars}\label{sec:coefficients-centralizer}
\ifoutline\else

In the projective step of \citet[Appendix~L.5]{HJSub26} a medium defining group acts together with a fine group. Once the conjugation action is inner, the two commuting pieces can overlap in the center. On a suitable slot a change of decomposition affects the centralizer matrix only by a scalar. We therefore keep its projective class as the one extra coordinate of Theorem~\ref{thm:coefficients-products-product}.

The affine equation still has to be solved for actual vectors and actual offsets. We start with the correction needed after discarding that scalar.

\begin{lemma}\label{lem:coefficients-centralizer-scalar}
On an actual group $J$ use the coordinate data and all their size and presentation hypotheses from Definition~\ref{def:coefficients-products-coordinates}, including the matrix covers, width bounds and traversal with lifts. Replace the condition on the action through the joint image by the scalar condition below. If this group is given as a section, use its permutation cover and pull all maps back to the cover. Write $\nu$ for their joint map. On an $E$-vector space $V$ over a finite field of characteristic $p$ let $J$ act by
\begin{equation*}
    v\longmapsto \rho(j)v+d(j),
\end{equation*}
with $E$-linear invertible $\rho(j)$. Suppose the linear image of $K=\ker\nu$ consists of scalars. The offsets need not vanish on $K$. The complete affine transport has the cost of Theorem~\ref{thm:coefficients-products-product}.
\end{lemma}

\begin{proof}
Work throughout in the group left after aligning by a representative of the allowed coset. Write $J$ for this subgroup from now on. Restrict the coordinate maps to this group, so their joint kernel $K$ is now the original kernel intersected with this group.

To compute $K$, put each coordinate image on its own regular domain and take the kernel on their disjoint union. The sum of the sizes is at most $(B+1)2^{Ak^2/x}$. Compute $K_0=K\cap\ker\rho$ by Proposition~\ref{thm:basics-groups-operations}. Remove $U_0=d(K_0)$ by Lemma~\ref{lem:interfaces-cover-translations}. If the quotient space vanishes all quotient labels are allowed. If $\rho(K)=1$, the quotient affine action descends through $\nu$ in prime coordinates. Use Theorem~\ref{thm:coefficients-products-product} there.

In the remaining case take
\begin{equation*}
    F=\Span_{\F_p}\{a\in E^\times:a\,1_V\in\rho(K)\}.
\end{equation*}
This is closed under products and contains $1$. A nonzero member acts injectively by multiplication and thus surjectively on this finite ring. Hence $F$ is a field, computable by closure under multiplication by the scalar generators. Indeed $U_0$ is stable under every scalar in $\rho(K)$ by conjugation of translations, and hence under their prime span $F$. Thus $V/U_0$ is an $F$-space on which the induced linear parts are $F$-linear, even when $U_0$ is not an $E$-subspace.

On that quotient $K$ acts through $K/K_0$, an abelian group since it embeds in $E^\times$ by its original linear part. Choose $j_0\in K$ of scalar $a\ne1$. Its unique fixed point is
\begin{equation*}
    o=(1-a)^{-1}\overline{d(j_0)}.
\end{equation*}
By commutativity $K$ fixes $o$, and normality of $K$ in $J$ makes this unique common fixed point fixed by $J$. Shift the origin to $o$. Compare zeros directly. Otherwise compare the two $F$-lines of the vectors by Theorem~\ref{thm:coefficients-products-product}. The projective action on these lines factors through $\nu$. Pull the answer back to the actual group.
All the required matrix operations over $F$ use an $\F_p$-basis, including the choice of a quotient basis over $F$.

After one alignment write the pulled-back target as $\lambda v$ with $v$ the shifted source vector. The stabilizer of $Fv$ in the actual group acts on that line by a genuine subgroup of $F^\times$. Impose $v\mapsto\lambda v$ by Lemma~\ref{lem:basics-groups-affine} on that solvable image. This use of the one-dimensional linear action requires no enumeration of $F^\times$. Imposing the scalar on the projective labels alone could lose valid adjustments in $K$.

Finally use the correction in $K_0$ from Lemma~\ref{lem:interfaces-cover-translations}. Restore the original representative and perform the homogeneous calculations separately if the cross fails.
\end{proof}

Here is a case where it matters which scalar field is used. For $p$ odd let $V=E=\F_{p^2}$ and take all maps
\begin{equation*}
                  v\longmapsto \pm v+b,\qquad b\in\F_p.
\end{equation*}
Let the label map be trivial. Then $K=J$ and $K_0$ is the translation subgroup. Its displacement space $U_0=\F_p$ is not an $E$-subspace. The span of the two scalars is $F=\F_p$, and the quotient is a line over $F$. For a nonzero vector there the projective test allows the whole group. The subsequent linear test on the line decides the sign, after which the translations recover the original point.
\fi

\section{Inner actions on a perfect central product}\label{sec:tensors-section}
\ifoutline\else

We now give the setting in which the extra coordinate can be made small. In the following definition $J$ denotes the group at one comparison. It will be a subgroup of the preceding effective group in our application.

\begin{definition}\label{def:coefficients-centralizer-section}
Let $J$ be a permutation section of log order at most $U^{O_A(1)}k^2$ with a retained permutation cover $D\to J$. Its supplied linear action on a direction $V$ factors through a specified quotient $Q$ of $J$. The direction has a witness flag on $D$ with retained alphabets. Here the kernel of $D\to J$ need not be fine. We are given a genuine affine action on a subgroup of $J$ with this linear part. We allow every choice of offsets satisfying the affine action law.

Suppose $Q$ has a specified perfect normal subgroup $M$ such that
\begin{equation*}
    M/Z(M)=\prod_{i=1}^t S_i,\qquad Q/M\text{ is fine}.
\end{equation*}
The $S_i$ are nonabelian simple and have the matrix covers and order bounds of Definition~\ref{def:coefficients-products-coordinates}, in characteristic $p$ and with $t\Le U^{O_A(1)}$. The maps and the preimages of $M$, its center and its simple coordinates are given on the cover. On each simple factor the cover in the matrix description is supplied as in Definition~\ref{def:coefficients-products-coordinates}. The case $M=1$ is allowed.
\end{definition}

\begin{lemma}\label{lem:coefficients-centralizer-inner}
With the given section, one may pass to the normal subgroup $Q_0$ acting on $M$ by inner automorphisms. The log number of cases is at most $U^{O_A(1)}\log(2+k)$. Write $Z=C_Q(M)$. Then
\begin{equation*}
    Q_0=M Z,\qquad Z\text{ is fine}.
\end{equation*}
The homomorphisms $\iota_i:Q_0\to S_i$ giving conjugation on the respective factors have joint kernel $Z$. They can be computed on generators, as can a decomposition $q=m z$ for each required $q\in Q_0$.
\end{lemma}

\begin{proof}
An automorphism of $M$ inducing the identity on $M/Z(M)$ differs from the identity by a homomorphism into $Z(M)$. It is the identity by perfection. Thus the automorphism action embeds in that on the product of simple groups. Its outer part has order at most
\begin{equation*}
    t!\prod_i|\Out(S_i)|.
\end{equation*}
By Lemma~\ref{lem:basics-classical-outer} each outer order is at most $3\log\mu(S_i)\Le 3\log|S_i|=O_A(k^2/x)$. With $t\Le U^{O_A(1)}$ the log of the displayed product satisfies the stated bound. Identify $Z$ as the kernel on $M$ by Lemma~\ref{lem:basics-groups-kernels}. The preimage of the inner automorphisms is $MZ$ since every inner automorphism is afforded by an element of $M$. The kernel of $Z\to Q/M$ is the abelian group $Z(M)$, so $Z$ is fine by the section rule for extensions.

For actual computation form $Q_0$ using the two generating lists and take preimages on $D$. Express an element of $Q_0$ in these lists by Proposition~\ref{thm:basics-groups-operations}, including the denominator in the presentation. The two groups commute in $Q$, so evaluating the $M$-letters gives $m$, and the $Z$-letters give $z$.
Two decompositions differ on these factors by inverse elements of $M\cap Z=Z(M)$. The images of $m$ on the simple coordinates give the required homomorphisms. These homomorphisms together kill precisely the elements with $m\in Z(M)$, hence precisely $Z$.

For a subgroup on which the offsets are supplied, take the kernel of its action modulo $Q_0$, then traverse the image with lifts in that subgroup.
\end{proof}

The element $z$ in such a decomposition can be ambiguous even for a very small center. For example, in the quotient
\begin{equation*}
         (M\times Z)/\langle(c,c^{-1})\rangle,
\end{equation*}
where $c$ is a common central element, $(m,z)$ and $(mc,c^{-1}z)$ give the same action. We pass to a subspace on which every such $c$ acts by a scalar. This will account for all the ambiguity.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:coefficients-centralizer-geometry}
Work with $Q_0=MZ$ from Lemma~\ref{lem:coefficients-centralizer-inner}. Take slots for its fine normal subgroup $Z$ by Lemma~\ref{lem:coefficients-slots-prepare} on a supplement over $Q_0$ with nilpotent kernel. The preimage of $Z$ is then fine by the section rule. For an aligned tag let $Q'\Le Q_0$ be its stabilizer and $Y$ its slot in the extended dual. For $q=mz\in Q'$ put
\begin{equation*}
    \nu(q)=\bigl((\iota_i(q))_{i=1}^t,\;[z|_Y]\bigr).
\end{equation*}
This defines a homomorphism to the listed factors and a projective group of order $2^{O_A(k^2/x)}$. Its kernel acts linearly by scalars on $Y$ and its dual.
\end{lemma}

\begin{proof}
Since $M$ centralizes $Z$, Lemma~\ref{lem:coefficients-slots-prepare} shows that $m$ preserves $Y$, whether or not it preserves the tag. Recall that $Y$ has the form $S'\otimes W$ inside the corresponding absolute $Z$-isotype $S\otimes W$, and $Z$ acts on the first factor alone.
Since $q$ also preserves $Y$, so does $z=m^{-1}q$.

If $mz=m'z'$ then $z'z^{-1}=m'^{-1}m\in M\cap Z=Z(M)$. This element lies in $Z$ and commutes with $Z$. Its action on the absolute simple $S$ is scalar, so the $Z$-action on $S\otimes W$ is by that same scalar for this element. Thus $[z|_Y]$ is independent of the choice in Lemma~\ref{lem:coefficients-centralizer-inner}. Since $M,Z$ commute it is multiplicative. A member in the joint kernel of the $\iota_i$ belongs to $Z$ itself, so if the last coordinate is trivial too it acts by a scalar.

A factor $z$ of $q=mz$ need not preserve the tag. Use $Z_Y$, the setwise stabilizer of $Y$ in $Z$. Indeed
\begin{equation*}
    [Z_Y:Z\cap Q']\Le [Q_0:Q']\Le 2^{O_A(k)}.
\end{equation*}
By Lemma~\ref{lem:coefficients-slots-prepare} the image of $Z\cap Q'$ on $Y$ has log order $O_A(k^2/x)$. Multiplying by the index bounds the whole image of $Z_Y$, hence also the projective coordinate. A generator of this last coordinate is computed using the decomposition above and a matrix on the extended slot.
It may be represented by conjugation on $\End(Y)$, whose kernel on $\GL(Y)$ consists exactly of scalars. This also allows kernel computation by Proposition~\ref{thm:basics-groups-operations}.
\end{proof}

\begin{proposition}\label{thm:coefficients-centralizer-terminal}
Under the section assumptions there is complete affine point transport in any allowed subcoset at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Choosing the slots.} Apply Lemma~\ref{lem:coefficients-centralizer-inner}. For each resulting case twist the target by its actual representative. On the preimage in $D$ of $Q_0$ take a supplement over $Q_0$ by Lemma~\ref{lem:basics-groups-supplement}. Write $D_1$ for this supplement. Its preimage of $Z$ is fine. Restrict the witness flag to $D_1$, which is still a permutation group on the original domain.
This operation prepares the \emph{linear} slots only. The affine comparison still takes place in the original allowed subcoset of $J$.

Apply Lemma~\ref{lem:coefficients-slots-prepare} with acting section $Q_0$ and normal subgroup $Z$. Use its invariant grades in the order of Lemma~\ref{lem:interfaces-cover-successive}. At a grade impose the evaluation on every slot, with offsets from the attained affine action at that grade. These labels are pairs consisting of the actual quotient tag and its evaluation.
The tag is transported through $Q_0$, and the affine value through the current subgroup of $J$. For this second action use the evaluation formula of Definition~\ref{def:coefficients-slots-slot} with the displacement in the current fiber. Hence the action on the whole list factors through a group of log order at most $\log|J|$, also for values used during orbit traversal.

\textup{(2)}\enspace \emph{Comparing a pair.} Use Corollary~\ref{cor:coefficients-sweeps-tagged}. For a prescribed pair the current subgroup after alignment maps into $Q'$. The maps of Lemma~\ref{lem:coefficients-centralizer-geometry} pulled back to this subgroup give the coordinate test on the slot. The evaluation lies in the dual over the field of the slot. The linear action there is inverse transpose, so the coordinate kernel is still scalar. The displacement is a form over the same field, obtained by evaluation at the displacement of the grade. Even when the original direction was described over $\F_p$, this test uses that whole slot field for the linear maps.
Apply Lemma~\ref{lem:coefficients-centralizer-scalar}, including the actual affine corrections. The listed simple matrix covers can be used on their full regular domains at this leaf. The final projective image can be enumerated by its conjugation matrices with lifts in the same order bound. The order constant here is fixed by the retained degree convention, so one fixed increase of $A$ in the product theorem suffices. No enumeration of the product of the simple factors is required.

\textup{(3)}\enspace \emph{Reassembly.} The slots separate the rational values, so these comparisons give the complete grade maps. Recompress on the initial domains between grades. The number of grades is bounded by the original dimension. The number of outer cases has the log bound from Lemma~\ref{lem:coefficients-centralizer-inner}. They are merged by Proposition~\ref{thm:basics-model-answer}.
This adds polynomial overhead in the stated explicit sizes and a term $U^{O_A(1)}\log(2+k)$ in the exponent. The single occupied comparison encloses completed product calls, each with the same $O_A(k^2/x)$ log charge. This proves the bound.
\end{proof}

In the special case $M=1$ the only label coordinate in the second comparison is the small projective group coming from the slot stabilizer. At the other extreme, when $Q=M$ the centralizer is $Z(M)$ and its projective action is trivial. The same scalar test treats both cases.
\fi

\section{Returning from fourth powers}\label{sec:coefficients-tensors}
\ifoutline\else

The fourth-power test of \citet[Appendix~L.2]{HJSub26} is used only on genuine linear values. For a vector $v$ in a simple direction $V$, view $v$ as an evaluation form on its dual $\cA$. There are two spans in Lemma~\ref{lem:coefficients-opposite-span}. First we compare the restrictions of the fourth tensor power of an evaluation to the fixed spaces $Y_\tau$. This determines the fourth powers on each selected weight space $B$. Then one string comparison resolves the remaining scalar choices on \emph{all} the $B$ at once. Their sum spans the dual and recovers $v$.

Return to $J$ acting on the simple direction $V$, and fix a tag $\tau=(B,K_o,K_{\mathrm{h}})$ of Definition~\ref{def:coefficients-opposite-tag}. The two supported subgroups were chosen to ensure spanning. Their normalizers will control the quotient acting on the fixed tensors. We use here the small normalizer argument of \citet[Appendix~L.1]{HJSub26} in the form of Lemma~\ref{lem:coefficients-frames-product}.

\begin{lemma}\label{lem:coefficients-tensors-quotient}
Write $Q=J_\tau/(K_o K_{\mathrm{h}})$. Then $\widetilde M\Le J_\tau$ and its image $M$ in $Q$ is perfect. The quotient of $M$ by its center is the product of simple groups occurring in the central product $T_{\mathrm{m}}$. The quotient $Q/M$ is fine. On the dual of $Y_\tau$ in prime coordinates the centralizer comparison is applicable with acting group $J_\tau$, quotient $Q$ and subgroup $M$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Stabilizing the tag.} Take first an initial tag $\tau=(B,K_o,K_{\mathrm{h}})$ as in Definition~\ref{def:coefficients-opposite-tag}. Its two subgroups $K_o,K_{\mathrm{h}}$ commute. Each preserves $B$, normalizes the other and is therefore contained in $J_\tau$. Both are normal in $J_\tau$ by the literal subgroup entries of the tag. The group $\widetilde M$ is normal in $J$, since the selected medium part in defining characteristic $p$ is invariant.
It commutes with $R_o$, preserves the selected weight space and normalizes $K_{\mathrm{h}}$ since $T_{\mathrm{m}}$ centralizes $T_{\mathrm{h}}$. This gives $\widetilde M\Le J_\tau$. Transport gives these assertions on every tag, including Frobenius conjugates since the initial group matrices are over the prime field.

\textup{(2)}\enspace \emph{The medium subgroup.} The intersection of $\widetilde M$ with $K_o K_{\mathrm{h}}$ contains $P_p$. Any element there is $u v$ with $u\in K_o$ and $v\in K_{\mathrm{h}}$. Then $u\in R_o\cap R_p$, central in $R_p$.
Hence $\pi_p(u)$ commutes with $T_{\mathrm{m}}$. Also $\pi_p(v)\in T_{\mathrm{h}}$, which commutes with $T_{\mathrm{m}}$. Thus $\pi_p(u v)$ belongs to $Z(T_{\mathrm{m}})$. We obtain the natural epimorphism
\begin{equation*}
    T_{\mathrm{m}}\cong\widetilde M/P_p
    \longrightarrow \widetilde M/(\widetilde M\cap K_o K_{\mathrm{h}})\cong M.
\end{equation*}
Its kernel is therefore central. In particular $M$ is perfect and has the same product of simple quotients.
Indeed if $t\in T_{\mathrm{m}}$ has central image in $M$, all its commutators in $T_{\mathrm{m}}$ lie in the central kernel. Therefore $tZ(T_{\mathrm{m}})$ is central in a product of nonabelian simple groups, hence trivial.

\textup{(3)}\enspace \emph{The remaining quotient.} The image of $J_\tau$ modulo $J_\tau\cap R$ is fine by Lemma~\ref{lem:coefficients-residual-effective}. Since $R_o$ and $R_p$ commute, factoring an element of $J_\tau\cap R$ into its two parts gives
\begin{equation*}
    J_\tau\cap R
    \ \Le\ N_{R_o}(K_o)\,N_{R_p}(K_{\mathrm{h}}).
\end{equation*}
Indeed for $r_o r_p\in J_\tau\cap R$, the element $r_p$ centralizes $K_o$ while $r_o r_p$ normalizes it. So $r_o$ normalizes $K_o$. The other normalization follows in the same way. The product $K_o K_{\mathrm{h}}\widetilde M$ lies in $J_\tau\cap R$ and is normal even in the displayed product of normalizers.
The quotient of the right hand side by $K_o K_{\mathrm{h}}\widetilde M$ is an image of the product
\begin{equation*}
    \bigl(N_{R_o}(K_o)/K_o\bigr)
        \times\bigl(N_{R_p}(K_{\mathrm{h}})/(K_{\mathrm{h}}\widetilde M)\bigr).
\end{equation*}
For the first group use $\pi_o$ and the fact that $\pi_o(K_o)=L_o$ to map into $N_{T_o}(L_o)/L_o$. The kernel of this last map is an image of $N\cap N_{R_o}(K_o)$ since a normalizer element projecting into $L_o$ can be corrected by a lift in $K_o$. This kernel is nilpotent. The second group is an image of $N_{T_{\mathrm{h}}}(L_{\mathrm{h}})/L_{\mathrm{h}}$. Indeed first divide by $P_p$ and then write each element of $T_p$ as a product in $T_{\mathrm{h}}T_{\mathrm{m}}$, whose second part commutes with $L_{\mathrm{h}}$. In formulas,
\begin{equation*}
 N_{T_p}(L_{\mathrm{h}})
       =N_{T_{\mathrm{h}}}(L_{\mathrm{h}})T_{\mathrm{m}},
 \qquad
 \pi_p(K_{\mathrm{h}}\widetilde M)=L_{\mathrm{h}}T_{\mathrm{m}}.
\end{equation*}
There is no requirement that the two subproducts of $T_p$ be disjoint.

For initial tags both natural normalizer quotients are fine by Lemma~\ref{lem:coefficients-frames-product} with the polynomial omissions in Definition~\ref{def:coefficients-opposite-tag}. For the other tags their quotients are isomorphic to those already considered. The section rule for extensions, subgroups and quotients proves that $Q/M$ is fine.

\textup{(4)}\enspace \emph{Actions and maps.} The linear action of $J_\tau$ on $Y_\tau$ factors through $Q$ by the fixed-space definition. The same is true for the dual and for restriction of scalars. In prime coordinates the $E$-dual is identified with the prime dual by composing forms with the field trace, since the trace pairing is nondegenerate. Its permutation witness flag is obtained from the flag on the actual preimage of $J_\tau$ by Lemma~\ref{lem:interfaces-cover-inherit}, using four copies of the original witness alphabet in a Cartesian product.
More explicitly, extend the fourth tensor of $\cA$ by $E$ and take the $J_\tau$-invariant subspace $Y_\tau$ there. Upon restriction of scalars a basis of $E$ gives copies of the rational tensor module. Refine the flag on these copies, intersect with $Y_\tau$, then use the dual flag. In particular the alphabet for one grade is a product of four original alphabets, independent of the degree of $E$. The cover here is the actual preimage of $J_\tau$ in $\widehat H$. Its kernel is unrestricted in Definition~\ref{def:coefficients-centralizer-section}.

The log bound on $J_\tau$ follows from Lemma~\ref{lem:coefficients-residual-effective}, and the natural widths, orders and count for the simple product follow from Lemma~\ref{lem:coefficients-heavy-profile}. The maps on $M$ are induced by those of $T_{\mathrm{m}}$ on the simple factors.
Extend the maps from $\widetilde M$ to $\widetilde M K_o K_{\mathrm{h}}$ by sending each generator of $K_o K_{\mathrm{h}}$ to the identity in every simple factor. Both subgroups are normal in the group they generate, and their intersection maps trivially in each factor. Thus the extensions respect products and give the required maps on $M$. Pull back the joint kernel for the center. These constructions are the normalized operations of Proposition~\ref{thm:basics-groups-operations}. This checks all the hypotheses of the centralizer comparison.
\end{proof}

\begin{lemma}\label{lem:coefficients-tensors-readout}
For $v\in V$ write $f_v:\cA_E\to E$ for its scalar-extended evaluation form. Put
\begin{equation*}
    m_\tau(v)=f_v^{\otimes4}|_{Y_\tau}.
\end{equation*}
Suppose the complete simultaneous transport of these values for $v,w$ is given in a subcoset of $J$. At the cost in Definition~\ref{def:interfaces-contracts-sizes} one can recover the complete linear transport of $v,w$ there.
\end{lemma}

\begin{proof}
The condition in every tensor tag is necessary for a linear transporter. If it succeeds pull back $w$ by the returned representative and work in the stabilizer $J_1$ of the list of tensor values at $v$ inside the allowed subgroup. Write $w'$ for the pulled-back vector. By Lemma~\ref{lem:coefficients-opposite-span},
\begin{equation*}
    (f_v|_B)^{\otimes4}=(f_{w'}|_B)^{\otimes4},
\end{equation*}
for every first entry $B$ of a tag. Indeed the two fourth powers are equal on each $Y_\tau$ with that first entry. The set of fourth-power tests is $J_1$-invariant with these prescribed values.

At a given $B$ use the set of linear forms with this fourth tensor power. If $f_v|_B=0$ the set consists of zero only, by evaluation at four copies of a vector. Otherwise choose $z\in B$ with $f_v(z)\ne0$. For a root form $f$, evaluation at $(z,z,z,z)$ gives $\lambda^4=1$ for $\lambda=f(z)/f_v(z)$. Evaluating at $(z,z,z,y)$ now gives
\begin{equation*}
    f(z)^3 f(y)=f_v(z)^3 f_v(y),\qquad
    f(y)=\lambda^{-3} f_v(y)=\lambda f_v(y).
\end{equation*}
Conversely each such multiple is a root.
Thus at most four forms can occur at this subspace. In characteristic two only one can occur, since $X^4-1=(X-1)^4$.

We can use the bound without finding any fourth roots in $E$. Let $\cB$ be the set of distinct first entries of the tags. Begin with the following two sets of pairs.
\begin{equation*}
           \cX=\{(B,f_v|_B):B\in\cB\},\qquad
           \cX'=\{(B,f_{w'}|_B):B\in\cB\}.
\end{equation*}
Traverse their union under the action of $J_1$ given by
\begin{equation*}
          j(B,f)=(jB,f\circ j^{-1}).
\end{equation*}
For $j\in J_1$ the fourth tensor of a form in the list at $B$ is carried to the prescribed fourth tensor at $jB$, by the second equality in \eqref{eq:tensors-spans} and the definition of $J_1$. This holds at every step of the traversal. Write the resulting invariant set as follows.
\begin{equation*}
                  \Omega_1=J_1(\cX\cup\cX').
\end{equation*}
We have $|\Omega_1|\Le 4|\cB|$. We compare the indicator strings of $\cX$ and $\cX'$ on $\Omega_1$.

A color transporter sends the required forms to one another on every $B$.
By the first equality in \eqref{eq:tensors-spans} it sends $v$ to $w'$. The converse follows by evaluation. No independent scalar acts on the entries.

The set $\Omega_1$ has size at most $2^{U^{O_A(1)}k}$, and the permutation image on it has log order at most $\log|J|$ from Lemma~\ref{lem:coefficients-residual-effective}. Apply Proposition~\ref{thm:core-retained-ordinary} to this image on its faithful action with $s=\lceil x\rceil$ and both degree coefficients bounded by a polynomial in $U$, as in Lemma~\ref{lem:coefficients-sweeps-lists}.
Pull back the answer and restore the representative. The homogeneous computations start from their respective tensor groups, also in case of failure of the cross.
\end{proof}

Even a single pair can require all four values in this traversal. For example, consider a line $B$ over $\F_5$ and let multiplication by $2$ act on $B$. The induced action fixes the fourth power of every form, while the orbit of each nonzero form consists of all four nonzero forms. The initial root can be the same on both sides.

\begin{proposition}\label{thm:coefficients-tensors-linear}
Keep the simple direction $V$ for the effective group $J$ fixed. Given vectors $v,w$ one can find their complete linear transporter in \emph{any} allowed subcoset of $J$, with actual preimages, at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{proposition}

\begin{proof}
Construct the tag set for the full $J$ and $\cA$ by Lemma~\ref{lem:coefficients-opposite-span}. Use Corollary~\ref{cor:coefficients-sweeps-tagged} to compare the values $m_\tau$ from Lemma~\ref{lem:coefficients-tensors-readout}. The action from the space of forms at $\tau$ to that at $j\tau$ is composition with the inverse of $j^{\otimes4}:Y_\tau\to Y_{j\tau}$. Thus
\begin{equation*}
               m_{j\tau}(jv)=m_\tau(v)\circ(j^{\otimes4})^{-1}.
\end{equation*}
This action is defined on every form at every tag and factors through $J$.
At an aligned entry the permitted maps form a subcoset of the corresponding $J_\tau$ after choosing a representative. Use Proposition~\ref{thm:coefficients-centralizer-terminal} there with zero offsets. Its hypotheses are checked in Lemma~\ref{lem:coefficients-tensors-quotient}.

Finish by Lemma~\ref{lem:coefficients-tensors-readout}. At each search node preparing the lists and traversing the tags costs $2^{U^{O_A(1)}k}I^{O(1)}$. Branching and the compact string comparisons in Lemma~\ref{lem:coefficients-sweeps-lists} contribute $O_A(k^2/x)$ to the log cost at each level of the bounded nesting. All permitted subcosets use the same ambient irreducible direction and original tag system. Simplicity for a further subgroup is never required.
\end{proof}

This proves a linear comparison even inside a small part of the initial group. We need this freedom because the next chapter will make many linear comparisons after fixing the image of a group element under conjugation. The vectors in those comparisons will be differences between two points of an affine space.
\fi
\space%
\fi

\ifnum\LastChapter>33
\chapter{Affine transport on the retained positions}\label{ch:affine}
\ifoutline\else
In Chapter~\ref{ch:weights} we replaced a vector by its evaluations on a family of subspaces of the extended dual. We now want to compare such vectors under an affine action. We will solve the problem at one prescribed pair of slots, for the actual translations from the current comparison. The result is a table of allowed maps for the positions of the slots.

When the second projection is fine, Chapter~\ref{ch:core} already gives the required comparison of a whole table. This will let us impose a string condition under a medium group, by means of the generated case of Chapter~\ref{ch:state}. In turn, medium strings will be useful in solving the position problem for a medium second projection. At the end of the chapter we prepare the elementary abelian case of this last calculation.

Thus our first goal is narrower than the comparison of arbitrary position tables. We must prove that all their individual entries can be computed before we use any comparison of the whole table.
\fi

\section{Comparing affine points by their displacements}\label{sec:coefficients-ascent}
\ifoutline\else

To pass from the linear comparisons to affine transport we use the residual displacements of \citet[Appendix~L.5]{HJSub26}. Applying the fourth-power tests directly to affine points would require transporting terms involving the offsets. Displacements between points transform by the linear part.

There are two successive restrictions to distinguish. When we pass to the next affine fiber we select a new simple linear quotient for the actual subgroup left by the completed answer. Within a comparison on this one quotient we may restrict the allowed coset many times while keeping its ambient simple direction and its tags.

Fix the alignment of Definition~\ref{def:coefficients-residual-aligned}. On the effective image $J$ the group $R$ from Lemma~\ref{lem:coefficients-residual-effective} will play two roles. Its quotient is fine, and it has a short list of generators closed under conjugation by $J$. For a simple direction either this group fixes every vector linearly or its generators detect the difference between any two distinct points.

\begin{lemma}\label{lem:coefficients-ascent-simple}
Let $H$ be the full current allowed subgroup in the alignment. Take the simple quotient $V$ for this subgroup, with any induced affine offsets. Its affine point comparison is available with full preimages at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Reduction to the fixed space.} Use Lemma~\ref{lem:coefficients-residual-effective}. If the translation kernel is transitive, Lemma~\ref{lem:interfaces-cover-translations} completes the calculation by a zero-dimensional quotient. Otherwise use the descended affine action of $J$ on $V$, writing its linear part as $\rho$. The linear action of its normal subgroup $R$ has invariant space $V^R$ stable under $\rho(J)$. By simplicity this is $V$ or zero.

\textup{(2)}\enspace \emph{All fixed.} If $V^R=V$, the linear action factors through $Q=J/R$, which is fine. Every element of $R$ acts on the affine space by a translation, and $R$ is perfect by Proposition~\ref{thm:basics-residual-residual}. Thus the homomorphism to the translation group is trivial. In particular Proposition~\ref{thm:coefficients-centralizer-terminal} applies with $M=1$, the retained cover $\widehat H$ and the inherited linear witness. This branch can use the given affine offsets as they stand.

\textup{(3)}\enspace \emph{Zero fixed space.} On the companion compact projection $\widehat C$ take the conjugacy lists generating $R$ from Proposition~\ref{thm:basics-residual-residual}. Denote their union by $\cS$. Take the image of $R\times1\Le\Gamma_H$ in $J$, and use each member of the union as a tag via this normal copy of $R$. This is $J$-invariant because conjugation on that copy is exactly through $\widehat C$. We have
\begin{equation*}
    |\cS|\Le 2^{U^{O_A(1)} k}.
\end{equation*}
For $v\in V$ define the label at $s\in\cS$ by $\partial_s(v)=s v-v$, using the genuine affine action. For any $j\in J$,
\begin{equation*}
    \partial_{j s j^{-1}}(j v)=\rho(j)\,\partial_s(v),\qquad
    \partial_s(v)-\partial_s(w)=(\rho(s)-1)(v-w).
\end{equation*}
For the first identity expand
\begin{equation*}
      j(sv)-jv
           =\bigl(\rho(j)(sv)+d(j)\bigr)-\bigl(\rho(j)v+d(j)\bigr),
\end{equation*}
where $d(j)$ is the attained offset. It cancels for every $s$. The second identity follows by subtracting the two displacements, so the offset of $s$ cancels. Consequently the comparison is linear on each displacement and is exact. In fact if $j$ transports all displacements then $\partial_t(jv)=\partial_t(w)$ for every $t\in\cS$. Thus $jv-w\in V^R=0$ since $\cS$ generates $R$. The converse is the first identity.

Apply Corollary~\ref{cor:coefficients-sweeps-tagged} on the full effective image of bounded log order. The action on pairs is
\begin{equation*}
                 (s,z)\longmapsto(jsj^{-1},\rho(j)z).
\end{equation*}
First align the conjugacy tags. The comparisons of the second entries use Proposition~\ref{thm:coefficients-tensors-linear} with the \emph{same} ambient group $J$ and the restricted subcosets aligning the tags. This uses simplicity of $V$ for $J$ only. The log charge of each list calculation is $O_A(k^2/x)$ and the nesting is bounded.

\textup{(4)}\enspace \emph{Restoring the groups.} In all cases lift the full solution groups through the maps of Lemma~\ref{lem:coefficients-residual-effective} and project to $H$ by Proposition~\ref{thm:basics-groups-operations}. The projected sets are exact since every actual affine action came from $H$, and every member of $H$ had a genuine lift. The same argument applies to the two self-comparisons.
\end{proof}

For example, take the affine involution $s:v\mapsto -v+b$ over an odd prime field. Its displacement is $b-2v$. Changing the origin changes the displayed offset $b$, yet for corresponding points the displacement is unchanged. In this example one displacement determines the point. In the preceding proof it is the whole family of displacements that does so when $V^R=0$.
\fi

\section{Aligning the slots and assembling their maps}\label{sec:affine-aligned}
\ifoutline\else

The group left by a tag alignment need not preserve the slot used as the representative of its orbit. To avoid imposing an extra condition on the current affine fiber we move the permutation cover to the source tag. All offsets and support tests can then be used at the attained subgroup itself.

\begin{lemma}\label{lem:coefficients-ascent-aligned}
Use a slot from Lemma~\ref{lem:coefficients-slots-prepare} for $B=\ker(G\to C)$. In either affine task of Definition~\ref{def:interfaces-contracts-comparison} the complete transport of a value at this slot to a value at another specified slot is computable in any allowed subcoset, at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Identifying the slots.} Use the explicit action on tags to find the permitted tag maps. On success use a permitted representative to pull the target back, including its translation from Definition~\ref{def:coefficients-slots-slot}. If the source tag is $tG'$ and its space is $tY$, the remaining subgroup lies in $tG't^{-1}$. Here $Y,D',G'$ refer to the orbit representative as in Definition~\ref{def:coefficients-residual-aligned}.

Fix any lift $\hat t\in D$ of $t$. Use
\begin{equation*}
               D'_t=\hat tD'\hat t^{-1},\qquad
               G'_t=tG't^{-1}.
\end{equation*}
Take the maps of Lemma~\ref{lem:coefficients-slots-companion} on $D'_t$ by applying the original maps to $\hat t^{-1}d\hat t$ for $d\in D'_t$. To read the old compact projection compose its former readout with conjugation by the image of $t$ in $C$. All kernels and order bounds are preserved. Use the following map on forms.
\begin{equation*}
    \theta_t:(tY)^*\longrightarrow Y^*,\qquad
    (\theta_t v)(f)=v(tf).
\end{equation*}
It intertwines the linear actions. Indeed, for $h\in G'_t$, writing $\rho_t$ and $\rho_0$ for the actions on the two spaces of forms, we have
\begin{equation*}
 \bigl(\theta_t\rho_t(h)v\bigr)(f)
                 =v(h^{-1}tf)
                 =\bigl(\rho_0(t^{-1}ht)\theta_t v\bigr)(f).
\end{equation*}
Use the transported companion for the linear factorization and keep the offsets of the actual source slot. The element $t$ need not preserve the current affine fiber or belong to the current subcoset.

\textup{(2)}\enspace \emph{Current simple quotients.} Pass to prime coordinates and apply the simple option of Lemma~\ref{lem:interfaces-cover-successive}. At every quotient use the attained subgroup $H$ and its full preimage in $D'_t$. By Lemma~\ref{lem:interfaces-cover-inherit} the linear module at that step is a subquotient of the original module with the indicated duals and scalar changes. In particular, if that module came from a quotient of row spaces, we can use the support bound on that quotient or its dual for this subgroup. The new offsets do not enter the linear support test.
If the original compact projection is medium then so is every companion compact projection, since its kernel over the original projection is fine. In this case there are no heavy factors. Otherwise the support input is used on this actual $H$, by Lemma~\ref{lem:coefficients-residual-weights}.
Thus Lemma~\ref{lem:coefficients-ascent-simple} is applicable with all the offsets on this new affine fiber.

\textup{(3)}\enspace \emph{Lifting the answers.} After each completed simple comparison restrict the real subgroup, restoring the representative as in Lemma~\ref{lem:interfaces-cover-successive}. The current compact image and the simple module may change. The same $D'_t$ covers the full sequence of subgroups by taking preimages. Keep the original witnesses and the same slot. At the end restore the permitted representative of the initial tag alignment. There are at most the initial prime dimension many such steps on either homogeneous side and on the cross.
The number of calls therefore multiplies the cost by at most a polynomial in the explicit dimensions. Each subgroup is recompressed on the starting domain. Kernels and matrices are obtained from those domains and the original maps, and all coordinates of current subspaces can be kept as bases in the original slot. This avoids any increase in the polynomial exponent with the number of quotients.
\end{proof}

\begin{proposition}\label{thm:coefficients-ascent-positions}
Each affine operation of Definition~\ref{def:interfaces-contracts-comparison} reduces to prescribed-position operations using the same bounds on the two coordinates as in that affine operation. This takes polynomially many position calls on retained domains of fixed power and additional work within Definition~\ref{def:interfaces-contracts-sizes}.
\end{proposition}

\begin{proof}
Twist the allowed coset to its subgroup and use this initial group $G$ with its actual projections. The subgroup $B=\ker(G\to C)$ is fine by the second-coordinate bound in the first task and by hypothesis in the third task. Its preimage on the supplied witness cover is fine by the section rule for extensions. Apply Lemma~\ref{lem:coefficients-slots-prepare}.
Use the resulting grades as a fixed flag in Lemma~\ref{lem:interfaces-cover-successive}. The group which remains at a grade can be a proper subgroup of $G$.

At this grade the position set consists of the retained tags. Its values are the source and target evaluations as linear forms at those tags. The affine offsets act by the genuine formula of Definition~\ref{def:coefficients-slots-slot} with the offsets induced by the previous fiber. Compute every pair table entry by Lemma~\ref{lem:coefficients-ascent-aligned} in this attained group.
Use both sets of values, including entries between values on the same side. All pair maps come from the acting group and are the full transporters, so the identity, inverse and composition laws hold. For example, for a source value $v_i$ at slot $i$ and a target value $w_j$ at slot $j$, the entry at the attained group $H$ is
\begin{equation*}
        \{h\in H:hi=j,\ h v_i=w_j\}.
\end{equation*}
Here $h v_i$ includes the displacement at $j$. The entry is empty for positions in different orbits. Even when $i,j$ refer to the same subspace, the tag condition $hi=j$ is required.

The prescribed-position test requires \emph{one} element of the attained group to satisfy the appropriate table entry at every tag. This enforces precisely the entire grade equation, because the evaluations separate rational points even when the chart fields of different components differ. The position set for one grade is bounded by $2^{O_A(k)}$. The number of grades and pairs is polynomial in the original description and the retained degree.
Recompress after each grade on the original domains and pull back all answers, as in Proposition~\ref{thm:basics-model-answer}. Table entries place no further copies of the group on the retained domains. Their generators can be stored on the same initial domains throughout. Failures of a cross constraint do not suppress either initial homogeneous run.
This proves the reduction and its cost.
\end{proof}
\fi

\section{A fine second projection}\label{sec:coefficients-fine}
\ifoutline\else

The first affine operation of \citet[Appendix~L.5]{HJSub26} has a fine second coordinate. Its prescribed-position calls therefore fit the mixed width estimate already available for that coordinate. This lets us solve it before we have a string comparison for arbitrary medium groups.

\begin{corollary}\label{cor:coefficients-fine-fine}
The first operation of Definition~\ref{def:interfaces-contracts-comparison} is available at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{thm:coefficients-ascent-positions}. Every second projection in its prescribed-position calls is fine, so it satisfies the alternating bound. For the width in \eqref{eq:mixed-width} take
\begin{equation*}
      D=\max(6,\lceil 2^{\eta k}\rceil),\qquad
      M=\max(2,\lceil 2^{D_{\mathrm{cut}}k^2/x^2}\rceil),
             \qquad R=1.
\end{equation*}
Indeed each alternating composition factor embeds in $\Sym(D)$, and each other nonabelian composition factor has order at most $M$. Hence
\begin{equation*}
    h=O(1+\eta k+\sqrt{D_{\mathrm{cut}}}\,k/x)=O(k/x),
\end{equation*}
at the polynomial floor. Apply Proposition~\ref{thm:core-mixed-occupied} to the complete tables with reciprocal accuracy $s=\lceil x\rceil$. Their retained degree parameter $n_0$ has $\log n_0=O_A(k)$, so the log cost outside the input polynomial is
\begin{equation*}
    k^2/s+O(h\log n_0)=O_A(k^2/x).
\end{equation*}
The polynomial number of calls and the retained domain factors preserve the bound. At a pair equation the companion compact projection has a fine kernel over the attained compact image. It is therefore medium, so no heavy support hypothesis enters.
\end{proof}
\fi

\section{String comparison under a medium group}\label{sec:coefficients-generated}
\ifoutline\else

We follow the order of \citet[Appendix~M]{HJSub26} in passing from the first affine problem to medium strings. First we solve the case of a specified fine kernel over a medium compact image. Then we reduce ordinary medium strings to these inputs. Both steps allow arbitrary supplied actions on retained domains. There will be no use of a support bound from a row problem.

\begin{proposition}\label{thm:coefficients-generated-generated}
On a faithful retained permutation domain let $K\triangleleft E$ be fine and given by generators. Suppose $E/K$ has a specified faithful retained medium compact action with order coefficient $c$ bounded by a fixed polynomial in $x$. On any supplied retained action of $E$ one can compare strings in any allowed subcoset at the cost in Definition~\ref{def:interfaces-contracts-sizes} with a polynomial scale floor in $2+x+c$.
\end{proposition}

\begin{proof}
Undo the coset representative and keep the true remaining group $E'$ with kernel $E'\cap K$ on the indicated compact projection. This intersection is found by Proposition~\ref{thm:basics-groups-operations}. The image of $E'$ in $E/K$ has the stated bounds on the same faithful domain. Its kernel is fine by heredity of the section conditions. This gives exactly the generated input of Definition~\ref{def:interfaces-model-entry} with trivial second coordinate. In particular, no recognition of $K$ as the group preserving a list of predicates is needed.

Use Corollary~\ref{cor:literal-state-medium}. At every generated reference the comparison uses the current permitted group itself as its envelope. In the notation of Definition~\ref{def:interfaces-model-system} this gives $\Gamma^\circ=\Gamma$, $B=A_0$ and $T=V$, with $B$ taken on the entire shared map. Here $T,V$ are the envelope and actual kernels over the top, while $B,A_0$ are their respective kernels on the shared movement. Thus there is no discrepancy of two translation images to be supplied from earlier references. The equality $B=A_0$ still allows a nontrivial linear action.
The quotient by the actual translations of $A_0$ in the cited comparison is used only at a grade on which its linear action is trivial. The other grades are compared by the stated group and incidence calculations there. In particular an earlier normalization is preserved by using the actual attained kernel on every restart.

The remaining hypothesis about affine transport in Corollary~\ref{cor:literal-state-medium} is supplied by Corollary~\ref{cor:coefficients-fine-fine}. In each such call the first projection is a subgroup of the given medium compact group. The additional actions at fixed positions give a fine second projection on retained alphabets.
The prescribed tables in this generated computation use Proposition~\ref{thm:core-mixed-occupied} with that fine second projection, so the width term on each retained test is $O_A(k^2/x)$ as in Corollary~\ref{cor:coefficients-fine-fine}. Thus the generated comparison has its required operations, with no use of ordinary medium strings or of general compact-by-medium positions.

The retained degrees and the count and auxiliary sizes of the generated calls are those of Corollary~\ref{cor:literal-state-medium}. To see how the floor suffices, let $P$ be the fixed polynomial bounding the coefficient of $k\log(2+k)$ in the log overhead. For $k$ sufficiently large,
\begin{equation*}
      P(2+x+c)k\log(2+k)
            \Le 2P(2+x+c)k^{3/2}
            \Le k^2/x,
\end{equation*}
provided $\sqrt{k}\Ge 2xP(2+x+c)$. The fixed costs of the completed calls add over the traversal, whose log size is included in that overhead.
The answer remains on $E'$ with the full real preimages. Restore the original representative by Proposition~\ref{thm:basics-model-answer}, including independent self-comparisons.
\end{proof}

\begin{proposition}\label{thm:coefficients-generated-strings}
A medium group given on a faithful retained domain admits full string comparison on every specified retained action. For two such groups one can intersect their cosets on a common retained domain with all preimages. Both have the cost in Definition~\ref{def:interfaces-contracts-sizes} with a polynomial scale floor in $2+x$.
\end{proposition}

\begin{proof}
For string transport start Theorem~\ref{thm:core-stars-driver} in generated mode with $u=\gamma=1/x$, reciprocal accuracy $s=x$ and both $E$ and $K$ equal to the given medium group. After undoing an allowed representative one can use its subgroup in the same way. The initial top is trivial, as required in Definition~\ref{def:core-stars-terminals}, and the alternating bound holds because the group is medium. Each promoted compact action is an image of an actual subgroup of the starting group and therefore stays medium.
In every terminal the kernel is fine and the quotient is supplied on a faithful retained domain with log order $O_A(x^4 k^2)$. Hence Proposition~\ref{thm:coefficients-generated-generated} supplies exactly this terminal, including under its allowed cosets.

There are at most $2^{O_A(x^4 k)}$ such calls on inputs of polynomial retained size apart from the original data. In the logarithm the extra $O_A(x^4 k)$ is $O_A(k^2/x)$ for $k\Ge x^5$. The scale floor of each terminal is still polynomial in $2+x$ since $c=O_A(x^4)$. The traversal itself has the same bound by Theorem~\ref{thm:core-stars-driver}.

For an intersection of two cosets on a common retained domain $\Omega$, take independent copies on $\Omega_1,\Omega_2$ and compare the diagonal string on $\Omega_1\times\Omega_2$ to itself. This is the indicator of
\begin{equation*}
                \{(i,i):i\in\Omega\}.
\end{equation*}
The direct product of the two groups is medium by the condition on sections. Transport the diagonal to itself under the product coset. Indeed $(g_1,g_2)$ sends $(i,i)$ to $(g_1i,g_2i)$, which lies on the diagonal for every $i$ exactly when $g_1=g_2$. Projecting the successful pairs gives the required intersection.
Lift all kernels as in Proposition~\ref{thm:basics-model-answer}. The square of a retained degree still has the required size.
\end{proof}
\fi

\section{The children of an elementary prefix}\label{sec:coefficients-marginal}
\ifoutline\else

In the affine marginal step of \citet[Appendix~M]{HJSub26}, several rows can carry labels with the same prefix. A refinement of the prefix through an elementary abelian chief layer assigns each such row a child vector. We want to expose just the values taken by these vectors at each slot. The \emph{marginal} at a prefix and a slot is the multiset of those values, counted over the rows there.

Each prefix has its own permutation witness copy for the linear maps of its child coordinates. The affine offsets continue to come from the original prefix changes. This distinction lets a single marginal be compared before we impose the assignments to individual rows.

\begin{definition}\label{def:coefficients-marginal-level}
Let $L$ be a medium permutation group on a faithful retained set, and let $U_0\Le L$ be a subgroup defining coset labels $aU_0$. Here we take the denominator of the initial coset refinement to be trivial. At a level of Definition~\ref{def:basics-implicit-refinement} write $W$ for the current group between $L$ and $U_0$, and $D/E$ for the indicated $W$-chief factor. Assume $S=D/E$ is elementary abelian of characteristic $p$.
Thus $W=D U_0$ and $E U_0<W$. The subgroup $(U_0\cap D)E/E$ is proper and is invariant under $U_0$ and $D$. It is therefore normal in $W/E$ and zero by minimal normality of $S$. We can take the refining subgroup in $S$ to be zero. The next group in the chain is $E U_0$. In particular
\begin{equation*}
           D\cap E U_0=E(D\cap U_0)=E.
\end{equation*}
Thus $D$ acts transitively on the left cosets of $E U_0$ in $W$ and their set identifies with $D/E$.

Use a retained set of occupied prefixes $\beta=a_\beta W$ with chosen representatives. An attained subgroup $L_0\Le L$ permutes this set. For $g\in L_0$ set
\begin{equation*}
    w_\beta(g)=a_{g\beta}^{-1}g a_\beta\in W.
\end{equation*}
The child coset $a_\beta h E U_0$ with $h\in D$ has vector $v=hE\in S$. Write $r$ for the conjugation action of $W$ on $S$. Decompose $w_\beta(g)=d u$ with $d\in D$ and $u\in U_0$. Since
\begin{equation*}
    g a_\beta h E U_0
    =a_{g\beta}d(uhu^{-1}) E U_0,
\end{equation*}
the transition on child vectors in additive notation is
\begin{equation*}
    v\longmapsto r(w_\beta(g))v+\bar d.
\end{equation*}
The element $\bar d=dE$ is independent of the decomposition because $(U_0\cap D)E/E=0$. The linear part is correct since $D$ acts trivially on $S$. These maps compose as the actual transitions on the cosets.
\end{definition}

Take $L=\Sym(3)$, $D=\Alt(3)$, $E=1$ and $U_0=\Stab_L(1)$. We may take $W=L$ and $a_\beta=1$. With $c=(1\,2\,3)$ and $u=(2\,3)$ the three children correspond to $c^iU_0$ for $i\in\F_3$. The move $c^j u$ has transition $i\mapsto j-i$. All three choices of $j$ give the same linear part. The coset move determines the offset.

\begin{lemma}\label{lem:coefficients-marginal-copies}
There is a medium permutation cover $\widetilde L_0\to L_0$ on a retained domain. It acts on a retained set of tags consisting of a prefix and a slot for $S$. Its affine value maps are compatible with all the child transitions. The values of a child at all slots determine its vector.
After aligning one tag, the linear action there factors through a supplied joint image with a medium compact coordinate and a fine coordinate. Its linear image has log order $O_A(k^2)$ and it has the original permutation witness on the preimage.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:interfaces-cover-cover} on the actual permutation group $W$ and chief factor $S$. This gives $X_0\Le W$ with $r(X_0)=r(W)$ and a nilpotent kernel $N_0$ on $S$. In particular $S$ is simple for $X_0$ and has an explicit witness on the same alphabet. A prime divisor of $|W|$ is at most the faithful degree, so $p$ is within the retained bound.

At every prefix put an identified copy of this alphabet. Take a generator $g$ of $L_0$ on its original action, and use between $\beta$ and $g\beta$ any $x_\beta\in X_0$ with matrix $r(w_\beta(g))$. Include also the independent groups $N_0$ at the copies. In fact, writing $I$ for the set of prefixes, take as our cover all tuples
\begin{equation*}
        \tilde g=(g,(x_\beta)_{\beta\in I}),\qquad
        g\in L_0,\quad x_\beta\in X_0,\quad
        r(x_\beta)=r(w_\beta(g)).
\end{equation*}
Denote the component of this lift by $x_\beta(\tilde g)$. For two tuples define their product over $gh$ by
\begin{equation*}
             x_\beta(\tilde g\tilde h)=x_{h\beta}(\tilde g)x_\beta(\tilde h).
\end{equation*}
It satisfies the condition because
\begin{equation*}
        w_{h\beta}(g)w_\beta(h)
           =a_{gh\beta}^{-1}g a_{h\beta}a_{h\beta}^{-1}h a_\beta
           =w_\beta(gh).
\end{equation*}
For a fixed $g$ any two lifts differ by an element of the product of the $N_0$.
As in Lemma~\ref{lem:interfaces-cover-lifts}, all compatible lifts are therefore obtained. The kernel over the original projection is the product of the $N_0$ and the resulting permutation cover is medium. The disjoint copies and original projection have total retained degree.

Apply Lemma~\ref{lem:coefficients-slots-prepare} once with whole group $X_0$ in the medium case, using the identity covering map. No further grades occur since $S$ is simple. Put its slots at each prefix. A lifted element $\tilde g$ moves the slots by its component $x_\beta(\tilde g)$, with linear part agreeing exactly with $r(w_\beta(g))$. Evaluate the actual displacement $\bar d$ on the destination slot. In particular two lifts of the same move may send a tag to distinct tags for the same subspace. They still give the same vector transition because the offset is computed from $w_\beta(g)$.
By the formula in Definition~\ref{def:coefficients-slots-slot} this defines the genuine affine value maps, and separation follows from the spanning slots.

On the stabilizer of a tag at $\beta$ in $\widetilde L_0$ the map $\tilde g\mapsto x_\beta(\tilde g)$ is a homomorphism to the stabilizer of the indicated slot in $X_0$. Apply Lemma~\ref{lem:coefficients-slots-companion} to that component, conjugating by the slot representative for a translate. The component takes values in the stabilizer of the slot tag, since the covering map on $X_0$ was the identity. This gives the factorization on the actual stabilizer. Its log order bound on the linear image follows directly from the medium case of Lemma~\ref{lem:coefficients-slots-prepare}.
Restrict the original permutation witness of $S$ to the component at the fixed prefix. The value is a quotient of scalar-extended $S$ by the annihilator of the slot. Hence its flag is available by Lemma~\ref{lem:interfaces-cover-inherit}, with prime coordinates for extension-field entries.
\end{proof}
\fi

\section{Comparing the marginal at one slot}\label{sec:affine-point}
\ifoutline\else

Fix the destination of a tag. For one prescribed value we can remove the translations of the kernel and apply the first affine operation. For a multiset we will first prescribe the image of one of its occupied values. The remaining comparison on differences will have a bounded linear image.

\begin{lemma}\label{lem:coefficients-marginal-point}
In any subcoset of the cover taking a tag to a prescribed tag, complete transport of one value is available at the cost in Definition~\ref{def:interfaces-contracts-sizes}. This includes allowed subgroups with additional retained coordinates acting through the cover on these tags and maps.
\end{lemma}

\begin{proof}
Align the tags and pull back by the attained representative, with the displacement at the destination slot included. Project to the attained cover subgroup, retaining all preimages for extra coordinates. By Lemma~\ref{lem:coefficients-marginal-copies} its linear action factors through $\nu$ onto a subgroup of $C_*\times F_*$ with $C_*$ medium compact and $F_*$ fine.
Write $D_1$ for the attained subgroup of the cover. In $D_1$ remove the translations of $\ker\nu$ by Lemma~\ref{lem:interfaces-cover-translations}. The quotient affine action is now an action of the joint image. For its linear witness take a supplement to $\ker\nu$ in the current covering group by Lemma~\ref{lem:basics-groups-supplement}. The supplement still covers this joint image and has nilpotent kernel.
Restriction to this supplement and passage to the quotient direction preserve the original witness by Lemma~\ref{lem:interfaces-cover-inherit}.

Both projections of the joint image satisfy the first part of Definition~\ref{def:interfaces-contracts-comparison}. The kernel of the supplement over that image is fine. Use Corollary~\ref{cor:coefficients-fine-fine} on the joint image and this flag. Restore all affine solutions by the translation correction in the original subgroup. All lifts, including any additional coordinates and the tag alignment, are restored by Proposition~\ref{thm:basics-groups-operations}. The same procedure allows zero offsets, as needed for differences.
\end{proof}

\Needspace{26\baselineskip}
\begin{lemma}\label{lem:coefficients-marginal-list}
At a prescribed pair of tags compare two retained lists of affine values with positive multiplicities under the cover. This calculation gives complete answers with the cost in Definition~\ref{def:interfaces-contracts-sizes}. The number of occupied values controls the list length, independently of the length of a single value.
\end{lemma}

\begin{proof}
First align the tags, retaining the source tag stabilizer. Combine equal values by adding multiplicities. Empty lists require only the emptiness and tag checks. Otherwise choose a source value and try each occupied target value of the same multiplicity. Use Lemma~\ref{lem:coefficients-marginal-point} to impose its image. After a success pull the target list back by the representative and subtract the aligned value from each list.
The attained group fixes that value, say $v_0$. Its action on the two new lists is linear since for every element $g$ in it,
\begin{equation*}
    g(v_0+v)-v_0=r_g v,
\end{equation*}
with $r_g$ its actual linear part. Subtraction by $v_0$ is a bijection, preserving all multiplicities. Thus only the comparison of the chosen value requires control of the translations of the full cover. Every solution occurs in a trial since it sends the chosen value to an occupied value of the same multiplicity.

By Lemma~\ref{lem:coefficients-marginal-copies} the linear image has log order $O_A(k^2)$. Apply Lemma~\ref{lem:coefficients-sweeps-lists} on this image with the full cover retained. It uses Lemma~\ref{lem:coefficients-marginal-point} with zero offsets for each required single difference. The enlarged orbit unions in a compact calculation of that lemma are discarded on projection.
The current action on occupied values and the compressed answer use only the original cover. Restore the representatives and merge the successes, including both homogeneous computations, by Proposition~\ref{thm:basics-model-answer}. The number of initial choices is at most the retained list length. This gives the stated bound.
\end{proof}

These tests forget which row supplied which value. For example, on two coordinate slots consider the following two pairs of rows.
\begin{equation*}
          \{(0,0),(1,1)\}\qquad\text{and}\qquad
          \{(0,1),(1,0)\}.
\end{equation*}
The two pairs have identical marginals. If both slot maps are identities, no permutation of the rows matches the two pairs. In Chapter~\ref{ch:medium} we keep the occupied values as column labels and place a relation between rows and columns. It is this relation that restores the row assignment.
\fi
\space%
\fi

\ifnum\LastChapter>34
\chapter{Intermediate orders and the cost of transport}\label{ch:medium}
\ifoutline\else
We have reached the simultaneous comparison of positions in Definition~\ref{def:interfaces-contracts-comparison}. The permitted maps are in a group $G\Le C\times L$. The compact group $C$ and the medium group $L$ each have their own string comparison algorithm. We cannot in general use these algorithms independently. The two resulting permutations have to come from a single permitted map.

Here is the simplest instance of the problem. A function $f$ assigns a color to each address. Suppose the addresses move by the second coordinate and the colors by the first. Even if both functions to be compared are bijections, we have to bring two different permutations of the same set into agreement. We will do this by restricting the compact action on the used colors until its image is medium. After that we can compare a diagonal with a graph.

This comparison also solves the case of relations. It will allow us to recover the row assignments at the end of Chapter~\ref{ch:affine}. The final step will handle positions whose motion involves both coordinates, and return to the affine problem that led to these comparisons.
\fi

\section{Functions and relations on two sets}\label{sec:coefficients-medium}
\ifoutline\else

We use the palette comparison of \citet[Appendix~M]{HJSub26}. We first align the equality relations of the functions. A single comparison on ordered $18$-tuples will then both align the sets of used colors and restrict the action on them. We can use this arity by Lemma~\ref{lem:basics-residual-transfer}.

Recall the three operations of Definition~\ref{def:core-mixed-operations}. The first is Proposition~\ref{thm:coefficients-generated-strings}. We give the third before taking up the second.

\begin{lemma}\label{lem:coefficients-medium-diagonal}
On a faithful retained permutation domain with a supplied invisible normal subgroup and medium quotient, one can impose a retained positioned map table under any allowed maps at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{lemma}

\begin{proof}
Here invisibility means that the subgroup fixes all addresses and is contained in every occurrence stabilizer. Being medium is a condition on simple sections. The section rule for extensions therefore gives closure under products and extensions, and the class contains all nilpotent groups. Use Lemma~\ref{lem:basics-implicit-diagonal} with the ordinary string algorithm of Proposition~\ref{thm:coefficients-generated-strings}.
Every faithful domain and every string position set there is a fixed power of retained sizes. The supplement over the invisible denominator $N$ is in the same class. Pull the answer back inside the original allowance. For an allowance $\tau J$ the kernel to include on the source side is $J\cap N$. The number of calls is polynomial in these sizes.
\end{proof}

\begin{lemma}\label{lem:coefficients-medium-palette}
Let $G\Le C\times L$ with $C$ compact and $L$ medium. Suppose a retained address set $I_0$ is acted on through the second projection and a retained palette $Z_0$ through the first, both on the supplied group. The exact transport of maps $I_0\to Z_0$ in any allowed subcoset has the cost in Definition~\ref{def:interfaces-contracts-sizes}. This also holds for binary relations in $I_0\times Z_0$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Naming the parts.} Pull the target back by the initial representative. If $I_0$ is empty all allowed maps work. Otherwise use Proposition~\ref{thm:coefficients-generated-strings} on the second projection to align the two equality relations on ordered pairs of addresses. This is necessary since a permutation of the palette preserves equality of colors. Lift the entire answer, and on success pull back the target again.

Let $f,f'$ now denote the two functions. Their fibers give the same partition of $I_0$. The group $G_1$ left on the source preserves this partition. Put
\begin{equation*}
      Z=f(I_0),\qquad Z'=f'(I_0),\qquad
      t:Z\longrightarrow Z',\quad t(f(i))=f'(i).
\end{equation*}
The map $t$ is a well-defined bijection, even if the two subsets of $Z_0$ differ. Name each part by its value under $f$. For $g\in G_1$ write $p(g)\in\Sym(Z)$ for the induced permutation of parts and $c(g)\in\Sym(Z_0)$ for the palette permutation. Thus
\begin{equation*}
           f(gi)=p(g)f(i),\qquad f'(gi)=t\,p(g)f(i).
\end{equation*}
Since $f$ maps onto $Z$, the remaining condition $c(g)f(i)=f'(gi)$ for all $i$ is exactly
\begin{equation}\label{eq:medium-palette}
                  c(g)|_Z=t\,p(g),
\end{equation}
as maps $Z\to Z_0$. The group $P=p(G_1)$ is medium because the action on addresses factors through the second coordinate.

\textup{(2)}\enspace \emph{Restricting the palette action.} On $Z_0^{18}$ color each tuple in $Z^{18}$ by its orbit under $P$ and give all other tuples one new blank color. On the target color a tuple of $(Z')^{18}$ by the source color of its entrywise inverse image under $t$, and leave all others blank. We allow repetitions. In particular, the color of a constant tuple distinguishes a used color from an unused one.

Use Proposition~\ref{thm:core-retained-ordinary} with $s=\lceil x\rceil$ to compare these colorings in the actual compact projection of $G_1$. The action on tuples is known through this projection. The test is necessary by \eqref{eq:medium-palette}. On success lift the whole answer to a coset $bG_2$ in $G_1$. In particular
\begin{equation*}
             c(b)Z=Z',\qquad c(G_2)Z=Z.
\end{equation*}
Every member of $c(G_2)|_Z$ fixes every $P$-orbit on $Z^{18}$ setwise. Form the group
\begin{equation*}
             P_1=\langle P,c(G_2)|_Z\rangle\Le\Sym(Z).
\end{equation*}
It has precisely the same $18$-tuple orbits as $P$.

We claim $P_1$ is medium. Every nonalternating nonabelian simple section violating the medium cutoff has order greater than $\mu_*!$ at the polynomial floor, since that log-order cutoff is $\Theta_A(k^2/x)$. An alternating section violating the degree bound has degree greater than $2^{\eta k}$, with $\eta\asymp x^{-3}$, and its order therefore also exceeds $\mu_*!$ at this floor. Either violation would give a simple section with least index greater than $\mu_*$, by the faithful coset action at the least index. Lemma~\ref{lem:basics-residual-transfer} would give the same section in $P$, a contradiction.

We can now use a medium group on two copies of $Z$. For $a\in G_2$ write $c_Z(a)=c(a)|_Z$. Substituting $g=ba$ into \eqref{eq:medium-palette} gives
\begin{equation*}
       c_Z(a)=t' p(a),\qquad
       t'=(c(b)|_Z)^{-1} t\,p(b)\in\Sym(Z).
\end{equation*}
The image of $G_2$ by $(p,c_Z)$ is a subgroup of $P_1\times P_1$, hence medium. Use its action on $Z\times Z$ to transport the diagonal to the graph of $t'$ by Proposition~\ref{thm:coefficients-generated-strings}. Indeed the pairs $(p(a)z,c_Z(a)z)$ for $z\in Z$ lie on the graph exactly under the displayed condition. The joint image ensures that both permutations come from the same $a$. Lift the full answer. The kernel of the action on the used colors may still contain factors above the medium cutoff.

\textup{(3)}\enspace \emph{Relations.} View a relation as a map sending each address to its subset of the palette. Align the multiset of these subsets, including empty values, in the actual compact group by Lemma~\ref{lem:coefficients-sweeps-lists}. A test of one prescribed subset image is an ordinary compact string test.
After lifting and translating, the distinct occupied subsets are a common explicit palette, permuted through the attained compact coordinate. Their number is at most the number of addresses. Use the map case on this supplied action. Equality of subsets at the required addresses is equivalent to equality of the relation. Only occupied subsets enter the new palette, even though the set of all subsets can be too large to list.

\textup{(4)}\enspace \emph{Restoration and cost.} Every alignment and final comparison uses Proposition~\ref{thm:basics-groups-operations} to retain the whole preimage. Restore all witnesses and run the homogeneous problems also in case of a failed cross by Proposition~\ref{thm:basics-model-answer}. The tuple and relation domains have fixed retained powers.
The expanded unions in an occupied compact computation only occur inside that computation. This proves the cost.
\end{proof}

\Needspace{7\baselineskip}
For instance, take four addresses and the two functions with value lists
\begin{equation*}
                (u,u,v,v),\qquad (v,v,w,w).
\end{equation*}
The parts are already the same, and $t$ takes $u$ to $v$ and $v$ to $w$. Interchanging the two parts would require a palette permutation sending $u$ to $w$ and fixing $v$. Even if both this permutation and the interchange of the parts occur separately in the two projections, we still need them to occur together.

To see a failure at the graph test, keep the first list and change the second to $(v,v,u,u)$. Allow just the group of order two generated by the simultaneous interchange of the two parts and of $u,v$. The equality test succeeds, and so does the tuple test since $t$ itself lies in $P$. But $c(g)|_Z=p(g)$ for every allowed $g$, and $t$ is nontrivial. The joint action preserves the diagonal and cannot take it to the graph of $t$.

\begin{corollary}\label{cor:coefficients-medium-addresses}
If $C$ is compact and $L$ medium, one can intersect mixed cosets and can impose any retained table of prescribed maps at second-coordinate addresses at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{corollary}

\begin{proof}
The three operations of Definition~\ref{def:core-mixed-operations} for the medium class are Proposition~\ref{thm:coefficients-generated-strings}, Lemma~\ref{lem:coefficients-medium-palette} and Lemma~\ref{lem:coefficients-medium-diagonal}. Use Lemma~\ref{lem:core-mixed-diagonal} and Lemma~\ref{lem:core-mixed-addresses} with these operations.
The compact occupied calculations in those reductions use the same retained faithful coordinate with reciprocal accuracy $x$. Only polynomially many calls on fixed retained powers occur. Every projected test takes the full inverse image.
\end{proof}
\fi

\section{Assigning a coset to each row}\label{sec:coefficients-rows}
\ifoutline\else

In this section each row moves by the compact coordinate and its label by the medium coordinate. A label is a coset, potentially one of too many to enumerate. We use the refinement by prefixes and symbols in \citet[Appendix~M]{HJSub26} to assign these cosets to their actual rows.

At a given level we first compare the multisets of values at each ordinary tag. This gives us the occupied values as an explicit set of columns. We then impose a relation with the given rows, resolving the ambiguity illustrated at the end of Chapter~\ref{ch:affine}. For symbols that are already subsets of retained domains, we can pass directly to the relation.

\begin{definition}\label{def:coefficients-rows-assignment}
Use $G\Le C\times L$ with $C$ compact on retained rows and $L$ medium with a given faithful retained domain. The row action may factor through an image of the first projection. For each type $i$ take a subgroup $U_i\Le L$. A row carries a type $i$ and one left coset $aU_i$ in $L$. A move $(c,\ell)$ sends the row by $c$ and the assigned coset to $\ell a U_i$ with the same type.

For a fixed type use the chain of Definition~\ref{def:basics-implicit-refinement} from $L$ down to $U_i$. A row labeled $aU_i$ has prefix $aW$ at chain group $W$ and child $aW'$ when $W'$ is the next group. Write $W$ for the current chain group and $\beta=a_\beta W$ for an occupied prefix, meaning one assigned to some row. At a step the previous assignments are aligned and the target pulled back.
Thus an actual subgroup $G_1$ of the original group preserves all these assignments. Its label projection $L_0$ permutes the explicit occupied prefixes. The child above each row is still given by the original coset at that row, projected to the next chain group. Representatives of elements of a chain group are stored by the original permutations.
\end{definition}

\begin{lemma}\label{lem:coefficients-rows-refine}
At each occupied prefix take a retained set of tags. Suppose each child gives one symbol at each such tag and the list of these symbols identifies the child. Symbols and tags are transported by a retained medium permutation cover $\psi:D_0\to L_0$. Their action is compatible with the child transitions for every lift. It preserves the distinction between ordinary tags and subset tags. Full comparison of the assigned children under $G_1$ has the cost in Definition~\ref{def:interfaces-contracts-sizes} if the following operations are available at that cost.
\begin{itemize}[leftmargin=1.8em]
\item Tags move by an explicit action. For an occupied child we can compute its tagged symbols, including the subset encodings. At a fixed tag we can test equality of values. We can compute the image of a given symbol under a supplied move. For ordinary symbols at two prescribed tags we can compare the multisets of values taken by their respective rows, including multiplicities, in the actual cover. Each such pair equation includes the tag motion.
\item At a subset tag, each symbol has a uniquely specified encoding as a subset of a retained set. The encoding is injective and equivariant for the explicit transported action, including moves between tags.
\end{itemize}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Testing the marginals.} Compute the pair table of all ordinary marginals under $D_0$, including both homogeneous sides. A marginal is the multiset at its tag from the rows of that prefix. Equal symbols from different rows contribute their total multiplicity. The table is a positioned map table because a genuine action transports tags and values, and the maps imposed are complete.
Enforce it by Lemma~\ref{lem:coefficients-medium-diagonal}. These are necessary conditions under the projection to $D_0$ alone. They contain no condition on individual row images.

\textup{(2)}\enspace \emph{Keeping the joint cover.} Use the actual joint cover
\begin{equation*}
    \widetilde G_1=\{(g,d)\in G_1\times D_0:
                               \pi_L(g)=\psi(d)\}.
\end{equation*}
Compute this group by lifting the generators of $G_1$ and adjoining the full kernel of $\psi$. Its projection $\rho$ onto $D_0$ is surjective since $L_0=\pi_L(G_1)$. Write a nonempty marginal answer as $d_*M$ and choose $r$ over $d_*$. The full preimage is $r\rho^{-1}(M)$, retaining the entire row kernel. Replace the target $Y$ by $r^{-1}Y$, including the inverse move on its rows, and continue in $\rho^{-1}(M)$.
For $g\in G_1$ every compatible lift to $D_0$ gives the same child transition, so a correct row assignment loses none of its lifts. The remaining subgroup projected to $D_0$ now permutes the explicit pairs of ordinary tags and occupied values. Their count is bounded by the number of tags times the number of rows. For each generator, transport the value of any row giving such a pair and locate the resulting tagged value in the occupied list. The result is independent of the chosen row since the symbol action depends only on the tag, symbol and move. If there are only subset tags, skip this marginal comparison and keep the original joint cover.

\textup{(3)}\enspace \emph{Row incidences.} Use as columns the prefix markers, these tagged values and the tagged subset domains. Their joint action factors through the actual remaining medium projection. For a row with prefix $\beta$ use the following incidences.
\begin{itemize}[leftmargin=1.8em]
\item Mark its prefix $\beta$.
\item For each ordinary tag there, mark the pair consisting of the tag and the row's value.
\item For each subset tag there, mark precisely the tagged members of the subset.
\end{itemize}
All positions for other prefixes are blank.
Test this relation by Lemma~\ref{lem:coefficients-medium-palette}, taking columns as medium addresses and rows as the compact palette. The covering group has the faithful description
\begin{equation*}
            (g,d)\longmapsto(\pi_C(g),d)\in C\times D_0,
\end{equation*}
since $\pi_L(g)=\psi(d)$. Thus we use the actual joint subgroup remaining after the marginal comparison, including any kernel on the explicit columns. We need the medium property for $D_0$ only.

\textup{(4)}\enspace \emph{Exactness.} A successful relation map preserves the entire symbol list of each row at its actual destination. The marker identifies the prefix even in case every subset there is empty. Hence it gives the required child assignment by the hypothesis that the symbols identify the child. Conversely a map giving the required assignment works for every compatible lift, by equivariance. Project the completed answer to $G_1$.
The necessary marginals and the final relation together therefore give the exact set. All preimages and restorations use Proposition~\ref{thm:basics-groups-operations} and Proposition~\ref{thm:basics-model-answer}. The counts of pairs and of final relation entries are polynomial in retained degrees.
\end{proof}

\begin{lemma}\label{lem:coefficients-rows-nonabelian}
A nonabelian chief step admits the symbols and operations of Lemma~\ref{lem:coefficients-rows-refine} with $D_0=L_0$. The cost has the bound in Definition~\ref{def:interfaces-contracts-sizes}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Projections and strips.} For the construction use Lemma~\ref{lem:basics-implicit-nonabelian}. We give its cost at the two actual section bounds here, since using the mixed width of the entire medium group would lose the required saving. Write $S=D/E$ for the chief factor of $W$, with simple factors $T_j$.
As in that lemma a strip is a set of coordinates linked by one diagonal subgroup, allowing isomorphisms between factors. Use the proper projection subgroups and the diagonals across the full-projection strips of $(U_i\cap D)E/E$ from that lemma. The refining subgroup keeps the strips. On proper coordinates it uses the individual projections, enlarged by the six-tuple closure only in the large alternating case. This is invariant under $U_i$ and still proper. For a representative $y$ in the product the two types of symbols are a coset of the chosen projection at one coordinate and a value
\begin{equation*}
             y_b\varphi_{ab}(y_a)^{-1}.
\end{equation*}
Use the latter on each ordered pair $a,b$ in the same strip, where $\varphi_{ab}$ is the identifying isomorphism. In the large alternating case we use the graph encodings of these symbols.

\textup{(2)}\enspace \emph{Large alternating coordinates.} If $T_j$ is alternating of degree $q\Ge24$, its degree satisfies $q\Le 2^{\eta k}$. The enlarged subgroup for a proper projection is computed by stabilizing its orbit colors on ordered six-tuples under $T_j$. Take the triple of mixed parameters $(q,2,1)$ in Definition~\ref{def:basics-primitive-mixed}. The width of this alternating group is $O(\log q)$.
By Theorem~\ref{thm:basics-mixed-strings} the cost apart from polynomial input factors has logarithm $O((\log q)^2)=O_A(k^2/x)$ on this tuple power. The bound follows since $\log q\Le\eta k$ with $\eta\asymp x^{-3}$. In Lemma~\ref{lem:basics-implicit-nonabelian} the graph at a proper coordinate is a subset of the product of the six-tuples with their orbit names, of size at most $q^{12}$. A strip link uses a graph on two letter sets of size $q$ each.
The actions on both graph domains are explicit. This gives the second kind of symbol in Lemma~\ref{lem:coefficients-rows-refine}.

\textup{(3)}\enspace \emph{Remaining coordinates.} All other $T_j$ have log order $O_A(k^2/x)$ by the medium cutoff and the fixed alternating exceptions. The ordinary symbols are one coset in a single factor for a proper coordinate, or a single element for an ordered pair in a strip.
Their actual stabilizer action at a tag has at most $|\Aut(T_j)|\,|T_j|^2$ possible permutations by the transition formulas in Lemma~\ref{lem:basics-implicit-nonabelian}. This has logarithm $O_A(k^2/x)$ by Lemma~\ref{lem:basics-classical-outer}. The symbol alphabet itself has size at most $|T_j|$.

For a pair of tags first align them on the explicit retained tag set. In the stabilizer of one tag traverse the image on that single symbol alphabet with actual lifts and test each of its permutations on the two marginal multisets. Take the preimage of the resulting coset by Proposition~\ref{thm:basics-groups-operations}.
The same computation on the two sides gives their full groups. Project back to the original label domain before proceeding to a different tag. The full local alphabet is used only for this one tag alignment. Even if it has size $2^{O_A(k^2/x)}$, the row relation needs at most one occupied value per row at that tag.

All projections, charts and transitions are computed at the given chief layer with the original label permutations. The number of factors, ordered pairs and prefix tags is polynomial in retained sizes. Therefore the individual costs add within the claimed bound.
\end{proof}

\begin{proposition}\label{thm:coefficients-rows-rows}
The assignment problem has complete transport under any supplied subcoset at the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{proposition}

\begin{proof}
Translate the target back by the initial representative. Align the types by Proposition~\ref{thm:core-retained-ordinary} on the actual compact projection and lift. Impose the exact assignment successively on the invariant row sets of each type. For a given type start at $W=L$, where all its prefixes agree.
Each step of Definition~\ref{def:basics-implicit-refinement} replaces $W$ by a proper subgroup still containing $U_i$. Use Lemma~\ref{lem:coefficients-rows-nonabelian} and Lemma~\ref{lem:coefficients-rows-refine} for its nonabelian levels.

At an elementary level take the subgroup in Definition~\ref{def:coefficients-marginal-level} and the retained medium cover and slots from Lemma~\ref{lem:coefficients-marginal-copies}. Each child is identified by its full list of slot values. The marginal of a prefix and slot contains exactly the evaluated values of its occupied rows with their actual multiplicities.
All pair equations on these lists are available by Lemma~\ref{lem:coefficients-marginal-list}. Therefore Lemma~\ref{lem:coefficients-rows-refine} applies here as well. The cover is made on the actual label projection $L_0$. The joint cover in that lemma can still contain an unrestricted compact row action. It is used only to impose the relation and to recover the answer with all its original preimages.

After each success pull back the target by the actual representative, so the current prefix assignments at all rows are common. A success at the final group $U_i$ is exactly the required coset assignment. Recompress and restore the full solutions on the original two coordinates after every level. The temporary copies at different levels never enter one another.
There are at most $\log|L|$ steps per type and at most the number of rows many used types. Both counts are polynomial in retained degrees, since $\log|L|$ is bounded by the log factorial of its faithful degree. The calls thus add with only the stated overhead, including the independent self-comparisons.
\end{proof}
\fi

\section{Positions moved by both projections}\label{sec:coefficients-positions}
\ifoutline\else

We complete the simultaneous position test of \citet[Appendix~M]{HJSub26}. The order of the reductions depends on what determines the motion of a position.
\begin{itemize}[leftmargin=1.8em]
\item If it is the medium coordinate, the comparison is already available by Corollary~\ref{cor:coefficients-medium-addresses}.
\item If it is the compact coordinate, assign the second-coordinate prefixes to their required rows by Proposition~\ref{thm:coefficients-rows-rows}. The remaining fibers are addressed by those prefixes.
\item For a general action, partition into orbits of the kernel of the medium coordinate. These orbits are themselves medium addresses. Inside one orbit stabilizer we can enlarge the compact coordinate to include the action on that orbit.
\end{itemize}

\begin{lemma}\label{lem:coefficients-positions-compact}
In the second operation of Definition~\ref{def:interfaces-contracts-comparison}, suppose the motion of positions factors through the compact projection. The operation has the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Encoding the position.} Use the ambient group $G_0\Le C\times L$ of the given pair maps. In each connected class choose one reference occurrence with automorphism group $K$. Choose a map $t_y=(z_y,\ell_y)$ from the reference to each occurrence $y$. Record the mark $t_y K$ with its class. These are left cosets, in the action convention of Chapter~\ref{ch:actions}. The pair maps from $y$ to $z$ are exactly $t_z K t_y^{-1}$ by composition, inverse and completeness.
A mark determines its position because $K$ fixes the reference position. Explicitly, if $g t_y K=t_z K$, then $g\in t_z K t_y^{-1}$ and the actual position of $y$ must map to the position of $z$. Conversely every allowed pair map satisfies this equality. In particular, within a class two occurrences at different positions always have distinct marks. Thus a comparison of the full marks as a list still respects the positions.

\textup{(2)}\enspace \emph{Assigning the prefix.} The initial allowed representative can be undone on the marks and their positions. Take one row for each position. If necessary adjoin the action on positions to the compact coordinate on a disjoint set. Its order is unchanged since this action factors through that coordinate. On each row impose the class and the assigned prefix
\begin{equation*}
    \ell_y E,\qquad E=\pi_L K ,
\end{equation*}
using Proposition~\ref{thm:coefficients-rows-rows} with a type for each class. This is necessary since every true map sends the mark by left multiplication. After success and transport back by the resulting representative, the occupied prefixes of each class are common on both sides. In fact the prefix at every position is now common to the two objects. The current group acts on this explicit set through its second projection. This is a retained set since there was one mark per row.

\textup{(3)}\enspace \emph{Comparing each fiber.} For each class take the fiber over each such prefix, with its original marks including their implied positions. Compute the complete pair tables for these fibers by Lemma~\ref{lem:core-mixed-fiber}. In that lemma the original $K$ is used even when later maps are restricted. For example, if $\ell_y=t_\beta e$ for the chosen prefix representative $t_\beta$ and $(b,e)\in K$, then the residual compact coset of this mark is
\begin{equation*}
    z_y b^{-1} U,\qquad U=\{u:(u,1)\in K\}.
\end{equation*}
Indeed multiplying $(z_y,\ell_y)$ on the right by $(b,e)^{-1}$ gives $(z_y b^{-1},t_\beta)$. Different lifts of $e$ give the same coset since $b(b')^{-1}\in U$ for two lifts $(b,e),(b',e)$. The original $K$ therefore continues to describe the mark exactly, while the attained group determines which mark transports are allowed.
All compact images for these local comparisons have at most twice the entering log-order coefficient and retained degree. Enforce the pair equations by Corollary~\ref{cor:coefficients-medium-addresses} on the second-coordinate prefixes. One can take their disjoint union with class names retained, or process classes successively in the attained coset.

\textup{(4)}\enspace \emph{Combining the equations.} The resulting list comparison is exactly the requirement on all rows by the position encoded in each mark. Restoring the representatives gives all allowed transports. The count of prefixes and of pair comparisons is polynomial in retained sizes, and the calculations have bounded nesting. Both self-comparisons use their respective lists and groups.
\end{proof}

For a general position action one could adjoin the whole position set to the first projection. There would then be no bound of the required kind on the order of this larger image. We adjoin one orbit at a time, using a transitive subgroup that commutes with the kernel of the first projection.

\begin{proposition}\label{thm:coefficients-positions-positions}
The second operation of Definition~\ref{def:interfaces-contracts-comparison} has the cost in Definition~\ref{def:interfaces-contracts-sizes}. No bound on the kernel of the compact projection is required beyond that from the medium second coordinate.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Orbits as addresses.} Use the ambient $G_0$ for the pair tables with the given allowed subcoset. Put $H=\ker(\pi_L|_{G_0})$. The $H$-orbits of the retained position set are explicit second-coordinate addresses because $H$ is normal and fixes this orbit set pointwise. At each orbit the object is the entire list of its prescribed position objects, with each required to move by the actual position map.

For two such orbits $\Delta,\Delta'$ align them if possible by an actual $G_0$-move $a$ using Proposition~\ref{thm:basics-groups-operations}. Pull back the second object to $\Delta$ and take the actual stabilizer $G_\Delta$.
If the object on side $i$ is transported to the chosen chart by $a_i^{-1}$, transform its pair coset $T_{ji}$ to $a_j^{-1}T_{ji}a_i$, for $a_i,a_j\in\{1,a\}$ as appropriate. Intersect with $G_\Delta$ using the mixed coset operation in Corollary~\ref{cor:coefficients-medium-addresses}. Indeed for occurrences $i,j$ in these two systems a map $h$ in the chart is allowed exactly when $a_j h a_i^{-1}\in T_{ji}$. The middle chart maps cancel under composition, and the inverse condition follows by interchanging $i$ and $j$. Thus we get complete tables in the new group.

\textup{(2)}\enspace \emph{The compact group on one orbit.} The new compact coordinate is the attained image
\begin{equation*}
    C_\Delta=\{(\pi_C(g),g|_\Delta):g\in G_\Delta\}.
\end{equation*}
Indeed $H\Le G_\Delta$ is transitive on $\Delta$, and $\ker(\pi_C|_{G_\Delta})$ commutes with it, since the two groups lie in separate factors of the direct product. A permutation $b$ commuting with a transitive action is determined by the image of one point $i$, since $b(hi)=h(bi)$ for every $h\in H$. Hence the image of $\ker(\pi_C|_{G_\Delta})$ on $\Delta$ has order at most $|\Delta|$. Consequently
\begin{equation*}
    \log|C_\Delta|\Le \log|C|+\log|\Delta|.
\end{equation*}
The disjoint union of the original compact domain and $\Delta$ is a faithful retained action for this image. Together with the second coordinate this still represents $G_\Delta$ injectively since one can read both original projections. On $\Delta$ the position action now factors through $C_\Delta$.

\textup{(3)}\enspace \emph{The final tables.} Use Lemma~\ref{lem:coefficients-positions-compact} with this coordinate. Restore the initial orbit alignment by multiplying on the left by $a$ for a map from $\Delta$ to $\Delta'$. This gives the complete coset taking one whole orbit object to another. The cosets for pairs on both sides and across them form a positioned table on the original orbit set. Composition and inverse follow by composing and inverting the maps on the individual occurrences.
Impose it with the original allowed subcoset by Corollary~\ref{cor:coefficients-medium-addresses}. Empty initial or cross cosets are handled with the separate homogeneous calculations as in Proposition~\ref{thm:basics-model-answer}. All extra compact domains are used inside a single orbit pair and add at most a fixed amount to its order coefficient.
There are polynomially many pairs on retained sets. This proves the assertion.
\end{proof}

The order estimate for $C_\Delta$ can be sharp already for a cyclic group $A$. On $\Delta=A$ let $A\times A$ act by $(a,b)z=azb^{-1}$. The first factor is transitive, and the second commutes with it and acts regularly. Reading the permutation of $\Delta$ with the first projection determines $b$, multiplying the image order by $|\Delta|$.
\fi

\section{The general affine comparison}\label{sec:coefficients-singleton}
\ifoutline\else

We can now solve the general affine problem of \citet[Appendices~L.5 and~M]{HJSub26}. The pair calculations take place on actual affine restrictions and use the heavy support hypothesis there. The resulting table comparison takes place on the original permutation coordinates.

\begin{proposition}\label{thm:coefficients-singleton-singleton}
Under the stated witness, fine-kernel and heavy support hypotheses the third operation of Definition~\ref{def:interfaces-contracts-comparison} has the cost in Definition~\ref{def:interfaces-contracts-sizes}.
\end{proposition}

\begin{proof}
Use the affine reduction of Proposition~\ref{thm:coefficients-ascent-positions}. The fine kernel supplies the relative line bound used there. The support bound on the heavy factors supplies the fixed-space tests in each pair comparison. The resulting tables have genuine complete pair sets at their actual positions. Their second projections are subgroups of the original medium group. The compact projections act on the original faithful domains.
Thus the prescribed-position algorithm of Proposition~\ref{thm:coefficients-positions-positions} enforces every table in the required allowed group and returns full preimages. Any inner affine comparisons used by the table algorithm have only a medium compact coordinate and a fine second coordinate. This closes the reduction without another call to the present proposition.
The polynomial factors in counts and domain lengths preserve the bound.
\end{proof}
\fi

\section{Uniform bounds for the three comparisons}\label{sec:coefficients-cost}
\ifoutline\else

We gather the scale requirements for the three operations of \citet[Appendices~L and~M]{HJSub26}. The distinction between an auxiliary list and an individual matrix group is important. We can absorb $U^{O_A(1)}k\log(2+k)$ at a polynomial floor in $U$. A contribution of order $k^2/x$ must already have a coefficient independent of $U$. In particular, a product with many medium factors cannot be charged by the sum of their log orders.

\begin{theorem}\label{thm:coefficients-cost-cost}
For fixed retained degree coefficient $A$ there are constants $d_A,c_A$ and an absolute input exponent $d$ such that the three operations in Definition~\ref{def:interfaces-contracts-comparison} take deterministic bit time
\begin{equation*}
              2^{c_A k^2/x}(I+2)^d
    \qquad\text{for}\qquad k\Ge U^{d_A}.
\end{equation*}
The hypotheses on the actual projections, witnesses and support in the indicated operations are retained. In particular the estimate for the third operation uses the support bound as a supplied property on the required restrictions. It does not include a procedure to prove such a bound for an arbitrary coefficient system.
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Order of use.} The affine reduction of Proposition~\ref{thm:coefficients-ascent-positions} constructs pair tables and asks for their simultaneous comparison. The supplied algorithm for those tables depends on the second coordinate. Table~\ref{tab:medium-order} gives the order of use. The first and last lines use the same reduction, with two different algorithms for the simultaneous step.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Comparison & Earlier algorithms used\\
\midrule
First affine comparison, Corollary~\ref{cor:coefficients-fine-fine}
 & Tests at a prescribed pair and the fine case of the position comparison\\
Fine kernel over a medium compact image, Proposition~\ref{thm:coefficients-generated-generated}
 & First affine comparison and position tests at fine width\\
Medium strings, Proposition~\ref{thm:coefficients-generated-strings}
 & Reduction in Chapter~\ref{ch:links}, with Proposition~\ref{thm:coefficients-generated-generated} at the terminals\\
Prescribed positions, Proposition~\ref{thm:coefficients-positions-positions}
 & Medium strings, first affine comparison and the compact algorithms\\
General affine comparison, Proposition~\ref{thm:coefficients-singleton-singleton}
 & Tests at a prescribed pair and the general comparison of prescribed positions\\
\bottomrule
\end{tabularx}
\caption{The order of the comparisons and their inputs.}
\label{tab:medium-order}
\end{table}

Only the last line of Table~\ref{tab:medium-order} needs the support hypothesis. If the affine module is obtained from a returned row quotient, the caller must supply support for the current restricted group, as in Definition~\ref{def:interfaces-contracts-support}. The algorithm does not invoke that caller to solve another row problem.

\textup{(2)}\enspace \emph{Original domains.} Every occurrence of a fine width bound uses a retained degree $2^{O_A(k)}$. Its width contribution in the log cost is
\begin{equation*}
    O_A((1+\eta k+k/x)k)=O_A(k^2/x).
\end{equation*}
The compact order coefficient in Lemma~\ref{lem:coefficients-slots-companion} is $C_0+O_A(1)$. On each genuine affine quotient the fine cutoff is $\Theta_A(k^2/x^2)$ in log order.
In particular by Lemma~\ref{lem:coefficients-heavy-profile} the number $t$ of active medium defining factors is $O_A((1+C_0)x^2)$, their widths are $O_A(k)$ each, and their individual log orders, including the centers of the natural groups, are $O_A(k^2/x)$. The defining factors above the medium cutoff are treated by the separate support argument.
We do not list these defining factors above the medium cutoff.

\textup{(3)}\enspace \emph{Local matrix comparison.} In Theorem~\ref{thm:coefficients-products-product} the one additional projective coordinate costs $2^{O_A(k^2/x)}$ by enumeration. On the joint listed image the remaining log cost beyond input powers is bounded by
\begin{equation*}
    O_A\bigl(k^2/x+\sqrt{t+1}\,k^{3/2}+(t+1)k^{15/8}\bigr).
\end{equation*}
Indeed the ratios of the two additional terms to $k^2/x$ are
\begin{equation*}
    x\sqrt{t+1}/\sqrt k,\qquad x(t+1)/k^{1/8}.
\end{equation*}
These are bounded at a polynomial floor in $U$ since $t=O_A((1+C_0)x^2)$ and $C_0,x\Le U$. For example the second ratio is at most one when $k\Ge(x(t+1))^8$, a bound that suffices also for the first ratio. This uses the maximum order and total width separately. The regular domains used for individual lists only occur inside this comparison.

\textup{(4)}\enspace \emph{Auxiliary sets.} By Lemma~\ref{lem:coefficients-opposite-span}, the log counts of the supports, tensor tags and their actual translates, as well as the field representation lengths measured logarithmically, are $U^{O_A(1)}k$ at most. Tensor arity is four. Every linear algebra construction outside the local matrix comparison has a fixed polynomial bound in its explicit sizes.
In Lemma~\ref{lem:coefficients-sweeps-lists} with log list size $bk$ and log-order bound $c k^2$ use $D=\lceil(1+b)(1+c)x\rceil$. The additional exponent from its branching is at most $k^2/x$. An explicitly traversed invariant union has log size at most $(b+D)k$.
Only the permutation image on this union, with its own faithful action, enters Proposition~\ref{thm:core-retained-ordinary}. Its floor is a polynomial in all the numerical coefficients, including the reciprocal accuracy chosen there. The number of nested applications is bounded, so all these coefficients remain polynomial in $U$. For example, within a simple affine comparison, one can encounter first a list of displacements, then one of tensor evaluations and then one of slots for a centralizer. This does not recurse on a new affine direction of the original problem. The number of calls to the comparison of any one such list may be large. It is the number of levels of nesting which is bounded. Within one list comparison all branches together have the stated log charge from the index drops.

\textup{(5)}\enspace \emph{Combining the bit costs.} Position tests and their prescribed pairs use fixed powers of the retained degrees. A larger alphabet for a single local symbol or a transitory matrix domain is projected out before the next test at that degree.
In the generated extension and string calculations the compact coefficients at the generated terminals are polynomial in $x$ and the ordinary traversal contributes at most $U^{O_A(1)}k\log(2+k)$ to the log cost apart from an absolute input polynomial. Each completed call keeps only its compressed answer on the original domains.
Serial restrictions use those same domains and dimensions, so neither a trial count nor a polynomial in the new presentation is iterated along a chain of completed answers.

The remaining overhead, including the number of positions, grades and traversal nodes, is thus an input polynomial times $2^{U^{O_A(1)}k\log(2+k)}$. Increasing the polynomial floor absorbs the last exponent into $O_A(k^2/x)$, using $\log(2+k)=O(\sqrt k)$. All factors with a quadratic charge occur at bounded nesting or as leaves summed over these node counts.
The input exponents are absolute since the tensor and tuple arities are absolute, the algebraic operations have absolute polynomial bounds, and the repeated calculations use the recompressed initial domains. This proves the assertion.
\end{proof}

With these algorithms in hand, we can return to the restrictions from Chapter~\ref{ch:kernel}. There the equations at a given field comparison may change with the earlier choices of maps. We need to determine which of these choices together admit a solution. The next part begins with the groups that describe a restriction of one such choice. Its first task is to measure the cost of specifying vectors and covectors in the natural special linear action.
\fi
\space%
\fi

\ifnum\LastChapter>35
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{Restrictions of a special linear action}\label{part:chart}
\chapter{Signed subspaces and small modules}\label{ch:frames}
\ifoutline\else
Suppose a group $G$ acts on several lists. At an entry with stabilizer $D$, we can read the effect of $g$ from the coset $gD$. At two entries with stabilizers $D_1,D_2$ we can use any subgroup $Z\Le D_1\cap D_2$ to make both readings at once, by
\begin{equation*}
                     gZ\longmapsto (gD_1,gD_2).
\end{equation*}
The choice of $Z$ matters. A small $Z$ can leave far too many cosets to compare. Also, when we lift the two readings from a quotient of $G$, the lifts must agree on whatever they have in common.

We study this problem for a group mapping onto $\SL(V)$ with kernel a $p$-group, where $V$ is a vector space over a finite field of characteristic $p$. We call the matrix group the scalar group, following \citet[Appendix~P]{HJSub26}. The word scalar here refers to the projection to the whole linear action, including the elementary additions.

We first describe the scalar subgroups that occur and their restrictions in a cover. Then we study the modules needed to pass through the kernel. Two results will be particularly useful. We can recognize the relevant modules by restricting to a supported group on just four axes. On a minimal cover of the full special linear group, even the action on an extension of such modules factors through the scalar group. Both assertions will use a splitting argument for modules over the prime field.
\fi

\section{Vectors, covectors and the middle space}\label{sec:chart-frames}
\ifoutline\else

Given two pointwise conditions on a matrix, one can keep their common conditions or impose both lists. In the first direction we will need a statement about generation. This is the calculation with pointwise stabilizers in \citet[Appendix~P.3]{HJSub26}. In the second direction we will need to know how much of the natural action remains after imposing both lists.

Take $F=\F_q$, $q=p^f$, and $V$ finite-dimensional over $F$. The action on $V^\vee$ is contragredient. Products act right to left. Write $[a,b]=aba^{-1}b^{-1}$ and $[A,B]$ for the group these commutators generate.

\begin{definition}\label{def:chart-frames-frame}
A signed mark is a pair $(U,L)$ with $U\Le V$ and $L\Le V^\vee$. Write $\ker L=\bigcap_{\lambda\in L}\ker\lambda$ and use the same convention with the signs interchanged. Its ordinary size is $\dim U+\dim L$. Its pointwise stabilizer is
\begin{equation*}
    T(U,L)=\{g\in\SL(V):gu=u,\ \lambda g=\lambda
                      \text{ for all }u\in U,\ \lambda\in L\}.
\end{equation*}
A full paired frame $X=(X^+,X^-)$ has a perfect pairing between the two spaces. Its rank is $\dim X^+$. Inclusion of frames or marks means inclusion in each sign. The support complementary to $X$ has spaces $\ker X^-$ and $\ker X^+$. These are paired perfectly. The supported group $S_X=T(X^+,X^-)$ acts as the full special linear group on $\ker X^-$ and fixes $X^+$ pointwise. Its support dimension is $\dim\ker X^-$. We project onto the two complementary spaces along the respective frame spaces. A completion of a mark is a full paired frame containing it.
\end{definition}

For instance, a nonzero $v$ and nonzero $\lambda$ with $\lambda(v)=0$ give a mark $(Fv,F\lambda)$ of ordinary size two. A paired frame containing it needs a mate for each entry. If instead $\lambda(v)\ne0$, the same two lines already form a paired frame of rank one. In the first example a suitable pair of additional entries is $w,\mu$ with
\begin{equation*}
                 \lambda(w)=\mu(v)=1,\qquad \mu(w)=0.
\end{equation*}
Thus ordinary size two can correspond to minimum paired rank either one or two.

\begin{lemma}\label{lem:chart-frames-completion}
A mark of dimensions $r,s$ and pairing rank $c$ has a completion of rank $r+s-c$, and this is minimal. Every full frame containing it contains such a completion. If a full frame $B$ is already fixed, these conclusions apply inside its complement to the two projected spaces. If $B\Le C$ are full frames, projecting off $B$ and then off the part of $C$ in its complement gives projection off $C$.
\end{lemma}

\begin{proof}
Split off a nonsingular pairing of rank $c$ within the mark. Work in its paired complement, with the two remaining spaces $U_0,L_0$ annihilating each other. Choose dual mates to a basis of $U_0$. These form a dual subspace disjoint from $L_0$. Hence on the common kernel of the chosen mates the forms of a basis of $L_0$ remain independent.
Choose their primal mates in that kernel. The three paired parts together have the asserted rank. All choices work in any given larger full frame. Minimality follows since the kernel of restriction to $U$ inside $L$ has dimension $s-c$ and must pair with at least that many new axes.

For a full frame containing $B$, each sign splits as its part in $B$ and its projection to the paired complement. This proves the relative assertion. In each sign the decomposition into the space of $B$, the relative part of $C$, and the complement of $C$ is direct. The two successive projections delete the first and second summands, respectively.
\end{proof}

In the next lemma the middle space is intrinsic as a quotient, though we will frequently choose a copy of it in $V$. With a choice of splitting as in Figure~\ref{fig:paired-frame}, the group on this copy fixes both the mark and all the additional mates.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
  block/.style={minimum height=.85cm,inner sep=1.5pt,draw=Ink!62},
  marked/.style={block,fill=Accent!12,draw=Accent,thick},
  mate/.style={block,dashed,fill=white},
  free/.style={block,fill=Ink!4,draw=Ink!32},
  labeltop/.style={font=\small,text=Ink!84}]
  \node[labeltop] at (1.7,2.65) {Paired};
  \node[labeltop] at (4.65,2.65) {Vectors};
  \node[labeltop] at (8.55,2.65) {Middle};
  \node[labeltop] at (12.12,2.65) {Forms};
  \node[anchor=east] at (.30,1.78) {$V$};
  \node[anchor=east] at (.30,0) {$V^\vee$};
  \foreach \x in {1.7,4.65,8.55,12.12}{
    \draw[Ink!45] (\x,.43) -- (\x,1.35);
  }
  \node[marked,minimum width=2.12cm] at (1.7,1.78) {$B$};
  \node[marked,minimum width=2.12cm] at (1.7,0) {$B^\vee$};
  \node[marked,minimum width=3.16cm] at (4.65,1.78) {$X$};
  \node[mate,minimum width=3.16cm] at (4.65,0) {$X^\vee$};
  \node[free,minimum width=4.03cm] at (8.55,1.78) {$W$};
  \node[free,minimum width=4.03cm] at (8.55,0) {$W^\vee$};
  \node[mate,minimum width=2.50cm] at (12.12,1.78) {$Z$};
  \node[marked,minimum width=2.50cm] at (12.12,0) {$Z^\vee$};
  \foreach \x/\a in {1.7/c,4.65/{r-c},8.55/n,12.12/{s-c}}{
    \node[fill=white,inner xsep=2.2pt,text=Ink] at (\x,.89) {$\a$};
  }
\end{tikzpicture}

    \caption{The solid boxes outside the middle give $U=B\oplus X$ and $L=B^\vee\oplus Z^\vee$. The dashed spaces supply the missing mates. The paired dimensions use $r=\dim U$ and $s=\dim L$.}
    \label{fig:paired-frame}
\end{figure}

\begin{lemma}\label{lem:chart-frames-structure}
Let $r=\dim U$, $s=\dim L$ and $n=\dim V-r-s+c\Ge3$, where $c$ is the pairing rank. There is a decomposition $V=B\oplus X\oplus W\oplus Z$ with
\begin{equation*}
    U=B\oplus X,\qquad L=B^\vee\oplus Z^\vee,\qquad
    X=U\cap\ker L,\qquad \dim W=n,
\end{equation*}
using the dual summands of this decomposition. The spaces $B,X,W,Z$ have dimensions $c,r-c,n,s-c$, respectively. The group $T(U,L)$ fixes $B$ pointwise and acts on the sum of the other three summands by
\begin{equation*}
    \begin{pmatrix}1&u&z\\0&g&v\\0&0&1\end{pmatrix},
    \qquad g\in\SL(W),\quad
    u\in\Hom_F(W,X),\quad
    v\in\Hom_F(Z,W),\quad z\in\Hom_F(Z,X).
\end{equation*}
All entries are independent. We call $\SL(W)$ a full middle group. Its natural module $W$ represents $\ker L/X$. The kernel of the projection to $\SL(\ker L/X)$ is a $p$-group. The group $T(U,L)$ is generated by roots $1+w\lambda$ with
\begin{equation*}
    w\in\ker L,\qquad \lambda(U)=0,\qquad \lambda(w)=0.
\end{equation*}
Its pointwise fixed spaces in the two signs are exactly $U,L$.
\end{lemma}

\begin{proof}
Use the choices in Lemma~\ref{lem:chart-frames-completion} with the original paired part $B$, the fixed residual vectors $X$ and the mates $Z$ of the residual covectors. The remaining paired complement supplies $W$. Fixing the prescribed columns and rows gives the matrix form. Its strictly upper block subgroup has order a power of $p$. The allowed roots include all middle elementary matrices as well as elementary additions in each rectangular block. They generate the displayed matrices by elimination. Conversely each stated root fixes both signs of the mark and has determinant $1+\lambda(w)=1$.

If $v_0\notin U$, choose a form killing $U$ and nonzero at $v_0$, and a nonzero vector in $\ker L$ killed by that form. The corresponding root moves $v_0$. Swapping signs gives the dual assertion.
\end{proof}

Imposing both sets of pointwise conditions amounts to adding their spaces in each sign. In the other direction we claim that intersecting the spaces gives exactly the group generated by the two stabilizers. We need room for one auxiliary vector and its mate.

\begin{lemma}\label{lem:chart-frames-join}
For two marks $(U_i,L_i)$ suppose that
\begin{equation*}
    \dim(U_1+U_2)+\dim(L_1+L_2)+3\Le\dim V.
\end{equation*}
Then
\begin{equation*}
    \langle T(U_1,L_1),T(U_2,L_2)\rangle
          = T(U_1\cap U_2,L_1\cap L_2).
\end{equation*}
The conclusion also holds whenever one full paired frame of complementary rank at least three contains both $U_1+U_2$ on the positive side and $L_1+L_2$ on the negative side.
\end{lemma}

\begin{proof}
In the dimension range displayed above, Lemma~\ref{lem:chart-frames-completion} supplies just such a full frame by completing the pair of sums. Use its complementary primal space $W$, of dimension at least three, in both cases. It misses $U_1+U_2$ and lies in $\ker(L_1+L_2)$.

The forward inclusion is immediate. Take an allowed root $1+w\lambda$ on the right. The space $W\cap\ker\lambda$ has dimension at least two, while $W\cap(U_1+U_2+Fw)$ has dimension at most one. Choose $e$ in the first space outside the second. Choose $\epsilon$ vanishing on $U_1+U_2+Fw$ with $\epsilon(e)=1$.

Write $w=w_1+w_2$ with $w_i\in\ker L_i$ and $\lambda=\lambda_1+\lambda_2$ with $\lambda_i(U_i)=0$. Project each $w_i$ off $e$ using $\epsilon$, and each $\lambda_i$ off $\epsilon$ using $e$. More explicitly replace the two components of each sign by
\begin{equation*}
       w_i-\epsilon(w_i)e,\qquad
       \lambda_i-\lambda_i(e)\epsilon.
\end{equation*}
These replacements keep $w_i$ in $\ker L_i$ and $\lambda_i$ in the annihilator of $U_i$. The sums are unchanged since $\epsilon(w)=\lambda(e)=0$.
The groups on the left generate $1+w\epsilon$ and $1+e\lambda$ by multiplying the two corresponding elementary additions. Their commutator is $1+w\lambda$, since $(w\epsilon)(e\lambda)=w\lambda$ and $(e\lambda)(w\epsilon)=0$. The reverse inclusion follows from Lemma~\ref{lem:chart-frames-structure}.
\end{proof}

\begin{corollary}\label{cor:chart-frames-minimal-mark}
Consider a subgroup $R\Le\SL(V)$ and prescribed columns on each sign. Suppose some mark $(U,L)$ of ordinary size at most $d$ contains the columns and satisfies $T(U,L)\Le R$, with $2d+3\Le\dim V$. There is a largest such stabilizer among these candidates. Its two fixed spaces are unique, transform by conjugation, and can only grow when the group $R$ shrinks or further columns are prescribed, provided a candidate remains.
\end{corollary}

\begin{proof}
Iterate Lemma~\ref{lem:chart-frames-join} on the finite set of eligible stabilizers. Each successive intersection of marks has size at most $d$ and contains the prescribed columns. The fixed spaces follow from Lemma~\ref{lem:chart-frames-structure}. The eligible sets give the asserted monotonicity.
\end{proof}
\fi

\section{Restriction in a cover}\label{sec:frames-cover}
\ifoutline\else

Fixing the pointwise conditions in the scalar leaves a choice of lifts through the kernel. There is a natural largest perfect subgroup among the permitted lifts when the conditions define a perfect scalar subgroup. It behaves well under successive restrictions.

\begin{definition}\label{def:chart-frames-cover}
For a finite group $G$ let $G^{[0]}=G$, $G^{[i+1]}=[G^{[i]},G^{[i]}]$, and $G^\infty$ be the eventual value. It is called the perfect terminal. A finite $p$-cover of a scalar group $T$ is a surjection $\pi:G\to T$ with $p$-group kernel $P$. For a subgroup $D\Le G$ put $P_D=D\cap P$. Whenever $T_0\Le\pi(D)$ is perfect, put
\begin{equation*}
    D[T_0]=(D\cap\pi^{-1}T_0)^\infty.
\end{equation*}
For a full paired frame $X$ the notation $D[X]$ stands for $D[S_X]$ when defined. First take the full preimage in $D$, including every lift in $D$ of each member of $T_0$. Then take its perfect terminal. We say that a subgroup covers $T_0$ when its image contains $T_0$. Intersecting it with $\pi^{-1}T_0$ gives a $p$-cover with image exactly $T_0$.
\end{definition}

\begin{lemma}\label{lem:chart-frames-restriction}
In a finite group the terminal is characteristic and contains every perfect subgroup. Surjections map terminals onto terminals. In a finite $p$-cover, $D[T_0]$ maps onto $T_0$, is normalized by $P_D$ and satisfies
\begin{equation*}
    [P_D,D[T_0]]\Le P_{D[T_0]},\qquad
    D[T_0][T_1]=D[T_1]\quad(T_1\Le T_0\text{ perfect}).
\end{equation*}
If $Y$ is a set acted on by $G$ and $T_0\Le\pi(G_y)$ is perfect, then
\begin{equation*}
    (G[T_0]\cap G_y)^\infty=G_y[T_0].
\end{equation*}
If $E\Le G$ and $B$ is a perfect subgroup of $N_G(E)$ with $\pi(B)\Le\pi(E)$, then $B\Le E$.
\end{lemma}

\begin{proof}
Each derived group is characteristic and contains every perfect subgroup by induction. A surjection carries each derived group onto its counterpart, giving the same assertion at stabilization. Thus the terminal in $D\cap\pi^{-1}T_0$ surjects onto $T_0$. The commutator inclusion uses normality of the kernel and the characteristic property in the preimage. The perfect subgroups of $D\cap\pi^{-1}T_1$ are all contained in $D[T_0]$, and those of $G_y\cap\pi^{-1}T_0$ are all contained in $G[T_0]$. Taking the largest of these groups gives the two equalities. Finally
\begin{equation*}
    N_G(E)\cap\pi^{-1}\pi(E)=E(N_G(E)\cap P),
\end{equation*}
since one can remove an element of $E$ with the same projection. The quotient by $E$ is a $p$-group. Its perfect subgroups are trivial.
\end{proof}

\begin{lemma}\label{lem:chart-frames-normal-generation}
Suppose the middle dimension of $T=T(U,L)$ is at least three. It is perfect and normally generated by any supported special linear group of dimension at least two contained in a full middle. In particular the complement of a full frame containing the mark works if its dimension is at least two. If a perfect $p$-cover $D$ of $T$ has a subgroup whose image normally generates $T$, that subgroup normally generates $D$. The same conclusion holds with any perfect scalar group in place of $T$ in the last assertion.
\end{lemma}

\begin{proof}
Inside the full middle, conjugates of a supported elementary addition generate all the elementary matrices by basis change, with a spare determinant axis. They also exhibit perfection by the three-index commutator relation. Commuting them with the two adjacent rectangular blocks in Lemma~\ref{lem:chart-frames-structure} gives those blocks, and commuting the blocks with each other gives the central rectangle. For instance, with $i$ an axis of $X$, $a,b$ distinct axes of $W$ and $j$ an axis of $Z$, we have
\begin{equation*}
    {}[1+tE_{ia},1+E_{ab}]=1+tE_{ib},\qquad [1+E_{ba},1+tE_{aj}]=1+tE_{bj},\qquad {}[1+tE_{ia},1+E_{aj}]=1+tE_{ij}.
\end{equation*}
Each formula uses only the indicated axes, so it applies whenever the corresponding rectangle is present. All generators thus lie both in the normal closure and in the derived group. One can complete the given mark inside a prescribed full frame by Lemma~\ref{lem:chart-frames-completion}, so its large outside space is contained in a full middle.

The quotient of $D$ by the normal closure of the subgroup is both perfect and an image of the $p$-kernel. It is trivial.
\end{proof}

A sufficiently short invariant list thus consists of fixed entries. The first-row estimate applies to every perfect $p$-cover as below, even when the kernel acts on the list.

\begin{lemma}\label{lem:chart-frames-small-permutation}
Let $D$ be a perfect $p$-cover of a group $T$ normally generated by one supported $S=\SL_m(q)$ with $m\Ge3$. Every action of $D$ on fewer than $q^{m-1}$ letters is trivial.
\end{lemma}

\begin{proof}
A proper subgroup of $S$ has index at least $q^{m-1}$. Consider the first-row group
\begin{equation*}
          R=\{1+e_1\lambda:\lambda(e_1)=0\}.
\end{equation*}
This group acts nontrivially on the cosets of any proper subgroup, since its conjugates generate $S$. On complexifying, a nontrivial additive character occurs, as this row group is abelian. The complementary $\SL_{m-1}(q)$ permutes all $q^{m-1}-1$ nontrivial characters transitively by the trace pairing, so each occurs. The constants supply a further dimension for the trivial character.

Take a subgroup of the preimage of $S$ minimal by inclusion among those mapping onto $S$. Every proper subgroup of it has image proper in $S$. A nontrivial orbit would have length at least the index in $S$ of the image of a letter stabilizer, hence at least $q^{m-1}$. Thus this minimal subgroup fixes each letter. It normally generates $D$ by Lemma~\ref{lem:chart-frames-normal-generation}.
\end{proof}
\fi

\section{Highest weights and elementary matrices}\label{sec:chart-literature}
\ifoutline\else

We give the two classical inputs in the forms we use. The first deals with the actual matrix group $\SL_n(q)$, including its center. Besides the list of simple modules we will use an explicit matrix coefficient. It allows the contributions of vectors and covectors to be tested together in Chapter~\ref{ch:arrays}. The second input is a presentation. We include the short argument from the presentation to the assertion about central extensions.

Let $n\Ge3$. A twist $M^{[s]}$ with index $s$ means precomposition by entrywise $p^s$-th power. A rational representation of the algebraic special linear group here is one whose matrix entries are regular functions on that group. Its weights refer to the action of the full diagonal torus over the algebraically closed field. For instance the character of a weight $\lambda$ sends $\diag(t_1,\ldots,t_n)$ to $\prod_i t_i^{\lambda_i}$. The relation $\prod_i t_i=1$ allows simultaneous translation of all exponents. We keep these integer weights even when two of their characters agree on the finite diagonal group.

\begin{proposition}\label{prop:chart-literature-Steinberg-weights}
Over an algebraically closed field $K$ of characteristic $p$, the simple modules of $S=\SL_n(q)$ are indexed without repetitions by tuples $\lambda$ of weakly decreasing integers modulo simultaneous translation, with
\begin{equation*}
    0\Le \lambda_i-\lambda_{i+1}<q\qquad(1\Le i<n).
\end{equation*}
Write $L(\mu)$ for the rational simple module of the algebraic special linear group with highest weight $\mu$. The simple indexed by $\lambda$ is the restriction of $L(\lambda)$. If $\lambda^{(s)}$ is specified by taking the $s$-th base-$p$ digit of each successive difference of $\lambda$, the tensor formula reads
\begin{equation*}
    L(\lambda)\cong\bigotimes_{s=0}^{f-1} L(\lambda^{(s)})^{[s]}.
\end{equation*}
The rational highest weight space is a line fixed pointwise by the upper unitriangular group. For a nonzero vector $v$ on that line let $\varphi$ be the functional equal to one at $v$ and zero on all other rational weight spaces. For each lower unitriangular $u_-$ we have $\varphi(u_-w)=\varphi(w)$ for every $w$. Both statements hold for the corresponding finite subgroups.

There is a choice of exterior powers for each $1\Le h\Le n$. For $a_i=\lambda_i-\lambda_{i+1}$ write $a_i=\sum_s a_{is}p^s$. Use $a_{is}$ copies at twist $s$ of $\bigwedge^i K^n$ for $i<h$ and of $\bigwedge^{n-i}((K^n)^\vee)$ for $i\Ge h$. Then $L(\lambda)$ is a subquotient of their tensor product. For the highest coefficient one has
\begin{equation}\label{eq:signed-highest-coefficient}
    \varphi(gv)=\prod_{i<h}\Delta_i(g)^{a_i}
           \prod_{h\Le i<n}\nabla_{n-i}(g^{-\mathsf T})^{a_i}.
\end{equation}
Here $\Delta_i$ and $\nabla_i$ are the leading and trailing principal minors of order $i$. This formula holds on the algebraic group and on its finite subgroup.

Every permutation of any rational weight is again a weight. If $\lambda^{(s)}_i-\lambda^{(s)}_{i+1}>0$, write $\alpha_i=e_i-e_{i+1}$. Then $\lambda^{(s)}-\alpha_i$ is a weight of $L(\lambda^{(s)})$, so $\lambda-p^s\alpha_i$ is a weight of $L(\lambda)$.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{The two classification results.} Apply \citet[Theorems~6.1 and~7.4]{Steinberg63} to the simply connected group in type A for the tensor formula and the finite simple list. Characters of the diagonal torus are exponent tuples modulo the all-ones vector. The simple coroot pairings are exactly their successive differences. The finite theorem there is for the group denoted $\Gamma_q$. By the identification following Corollary~7.6 there, this is $\SL_n(q)$ in our case. The rational theorem uses an infinite perfect field. Apply both over a common algebraically closed universal coefficient field containing the field under consideration. They give the displayed range with $f$ digits.

\textup{(2)}\enspace \emph{An exterior power realization.} To realize the simples over $K$, take the indicated tensor of twisted exterior powers. Let $v$ be the tensor of initial primal wedges and final dual wedges, in increasing order in each factor. At the $i$-th cut the weight before twisting is one of
\begin{equation*}
   (1,\ldots,1,0,\ldots,0),\qquad (0,\ldots,0,-1,\ldots,-1),
\end{equation*}
with the first segment of length $i$. They differ by a constant tuple. Either choice adds $p^s$ to the $i$-th successive difference at twist $s$ and contributes zero to the others. Thus $v$ has weight $\lambda$ up to translation. It is fixed by the upper unitriangular group. Every other basis monomial has weight obtained from $\lambda$ by subtracting a nonzero sum of positive roots. Indeed a change of an initial primal wedge moves at least one index to the right, and a change of a final dual wedge moves at least one index to the left with negative sign. Thus $v$ spans the weight space of $\lambda$. The coefficient at $v$ is preserved by lower unitriangular matrices.

Take the $K$-span $Y$ of the $\SL_n(K)$-orbit of $v$, and the subspace $Z$ of $y\in Y$ such that every translate has zero coefficient at $v$. More explicitly, with $\psi$ the coordinate of this tensor monomial in the product basis,
\begin{equation*}
  Y=\Span_K\{gv:g\in\SL_n(K)\},\qquad
  Z=\{y\in Y:\psi(gy)=0\ \text{for all }g\in\SL_n(K)\}.
\end{equation*}
Both are invariant and $v\notin Z$.

\textup{(3)}\enspace \emph{Passage between fields.} These spaces commute with extension of $K$.

Indeed one can test both spans and linear equations on the products of lower unitriangular, diagonal of determinant one, and upper unitriangular matrices. These products form a dense open set by elimination, since they include every matrix with nonzero leading minors. The special linear group is irreducible, for example as the image of the irreducible general linear group under scaling the first row by the inverse determinant.
On determinant-one matrices the entries of the inverse are signed minors. Thus each entry of the action matrix on these products is a Laurent polynomial in the parameters with coefficients in the prime field. Since $K$ is infinite, vanishing of a linear functional on all translates of $v$ amounts to vanishing on every coefficient vector. The corresponding equations defining $Z$ are obtained in the same way.

Every proper submodule of $Y$ is contained in $Z$. Otherwise it contains a translate with nonzero highest coefficient, hence contains $v$ by projection to the torus weight space, and so equals $Y$. The projection is available by linear combinations of diagonal elements because distinct Laurent monomials are independent functions on the torus. Thus $Y/Z$ is simple with highest weight $\lambda$, and by the highest weight classification over the universal field it realizes the required module there.

The rational tensor isomorphism descends as well. Intertwining is a system of linear equations obtained by testing the same polynomial coefficients. A nonzero solution therefore exists over the smaller algebraically closed field. Its source is simple and the dimensions agree, so it is an isomorphism. The finite simple list descends because the radical of the finite group algebra stays nilpotent under extension and the split semisimple quotient stays a product of matrix algebras.

\textup{(4)}\enspace \emph{The highest coefficient.} The vector and its coefficient descend to $Y/Z$, since the coefficient vanishes on $Z$. In the initial $i$-fold wedge the coefficient is the determinant of the leading $i$ rows and columns of $g$. In the final dual wedge it is the trailing principal minor of order $n-i$ in $g^{-\mathsf T}$. Multiplication of the coefficients in the twisted factors gives the displayed formula. This proves both triangular assertions as well.

\textup{(5)}\enspace \emph{Other weights.} Monomial matrices of determinant one implement all permutations, since we may correct a determinant by a diagonal factor. Suppose a digit module has positive $i$-th successive difference $d$. At $g=(1+uE_{i,i+1})(1+tE_{i+1,i})$ formula~\eqref{eq:signed-highest-coefficient} with $h=n$ gives $(1+ut)^d$. The coefficient of $t$ is nonzero since $d<p$. Thus the coefficient of $t$ in $(1+tE_{i+1,i})v$ is nonzero. Conjugating the lower addition by $\diag(z_1,\ldots,z_n)$ scales $t$ by $z_{i+1}/z_i$. The coefficient has weight the original weight minus the indicated simple root.
\end{proof}

For example let $q=4$, $n=5$ and $\lambda=(2,1,0,0,-3)$. Taking $h=3$ in \eqref{eq:signed-highest-coefficient} gives
\begin{equation*}
                        \varphi(gv)=g_{11}\Delta_2(g)\bigl((g^{-\mathsf T})_{55}\bigr)^3.
\end{equation*}
The last factor uses one ordinary covector and one covector with the square twist. In this example the two primal exterior factors take three copies of the natural space in total and the two dual factors take two copies. The choice of $h$ can change this count. It leaves the coefficient on the special linear group unchanged.

\begin{proposition}\label{prop:chart-literature-elementary}
With $[a,b]=aba^{-1}b^{-1}$, the matrices $x_{ij}(t)=1+tE_{ij}$, for $i\ne j$ and $t\in\F_q$, present $\SL_n(q)$ subject to
\begin{equation*}
    x_{ij}(t)x_{ij}(u)=x_{ij}(t+u),\quad {}[x_{ij}(t),x_{jk}(u)]=x_{ik}(tu)\ (i,j,k\text{ distinct}),
    \quad {}[x_{ij}(t),x_{kl}(u)]=1\ (j\ne k,\ i\ne l).
\end{equation*}
For $n\Ge 5$ every central extension of this group has a unique splitting, even for an infinite central kernel.
\end{proposition}

\begin{proof}
The presentation is the finite field example following Theorem~9 at the end of Section~6 of \citet{Steinberg68}. For the splitting see also Corollary~2 in Section~7 there. The right side of the three-index commutator relation commutes with both input roots by the last relation. Thus the convention using $a^{-1}b^{-1}ab$ would give the same presentation. Here is a deduction of the splitting in the range used. Let lifts in a central extension be chosen arbitrarily at first. Lifts of roots from the last displayed relation commute. In fact, write the first root as a commutator through a fifth axis avoiding $i,j,k,l$. Conjugating the two factors by a lift of the other root only multiplies each by a central element. Their commutator is unchanged and gives the first root up to a central factor.

Write $K_m(t,u)$ for the commutator of lifts of $x_{im}(t)$ and $x_{mj}(u)$ through $m\notin\{i,j\}$, keeping the endpoints $i,j$ implicit. It is independent of the lifts by centrality. For distinct $i,a,b,j$, use lifts $A,B,C$ of $x_{ia}(t),x_{ab}(u),x_{bj}(v)$ respectively. We have $[A,C]=[[A,B],[B,C]]=[[B,C],C]=1$, by the preceding commutation rule. Computing $[AB,C]$ first directly and then using $AB=[A,B]BA$ gives, with $X=[A,B]$ and $Y=[B,C]$,
\begin{equation*}
    [A,Y]Y=[AB,C]=XYCX^{-1}C^{-1}=[X,C]Y.
\end{equation*}
Thus
\begin{equation*}
    [[A,B],C]=[A,[B,C]].
\end{equation*}
In other words
\begin{equation*}
                 K_b(tu,v)=K_a(t,uv).
\end{equation*}
Taking $u=v=1$ shows that $K_a(t,1)$ is independent of $a$. Use it as the new lift of $x_{ij}(t)$. Taking just $v=1$ then gives the middle relation for these lifts. Each commutator through $a$ commutes with both input root groups by the first paragraph. Thus $K_a(t,1)$ is additive in $t$, since a product of lifts can be used to lift a sum of parameters. This gives the first relation. The presentation gives a splitting. Two splittings differ by a homomorphism into the central kernel, necessarily zero since the middle relation proves perfection.
\end{proof}
\fi

\section{The two moving modules}\label{sec:chart-thin}
\ifoutline\else

We now take $V=F^n$, $S=\SL(V)$ and $n\Ge15$ through the end of this chapter. Put $k=\F_p$ and $E=\overline k$. Here $k$ denotes a field, independently of the numerical scale in the algorithm. A prime module will mean a finite-dimensional module over $k$. We use prime-linear and prime-bilinear for the linearity conditions over $k$.

We will need the small module result of \citet[Appendix~N.8]{HJSub26}. The motivating example is a module for a cover of $S$. The kernel over $S$ acts trivially on every simple factor. It could still act on the module through entries above the diagonal. We will show that on a minimal cover this cannot happen if only three particular simple modules occur. To do so we prove a statement about cocycles on \emph{all quotients} of certain spaces of linear maps. We will also use the resulting splittings in the study of pointwise stabilizers of \citet[Appendix~P.1]{HJSub26}.

\begin{definition}\label{def:chart-thin-thin}
Write $V^+$ for the additive natural module, viewed over $k$, and $V^-$ for the additive $F$-dual with contragredient action. A moving simple of sign $+$ or $-$ means one of these two. A static group or module has trivial action. A thin elementary module is a direct sum of a static space and copies of moving simples of either sign. A thin abelian coefficient is a finite abelian $p$-group with a direct decomposition of the same kind, allowing the static summand to have arbitrary exponent. When a group acts through $S$ we use the same terms for the inflated action.

For a supported group $S'$ as in Definition~\ref{def:chart-frames-frame} with at least three complementary axes, use these definitions on the paired complement over the same field. In this range the two signs remain distinct. Each moving simple then restricts to one moving simple of the same sign and a static part. The two moving multiplicities count the copies of the two signs. Their sum is the moving count.
\end{definition}

For example, on restricting $V^+$ to the complement of a paired frame of rank $b$ with at least three complementary axes, the fixed summand has prime dimension $fb$. There is still just one moving summand. The dimension of the fixed summand will often be immaterial to us.

A finite abelian group in a discussion of bilinear maps below is written additively. A map on two prime modules into such a group that is additive in both variables lands in the subgroup killed by $p$. This gives the meaning of prime-bilinearity also for this target.

\begin{lemma}\label{lem:chart-thin-signed-maps}
The two moving simples are irreducible, nonisomorphic and have endomorphism field $F$. The prime algebra generated by $S$ on either one is $\Mat_n(F)$. On the direct sum of the two it is the direct product of these matrix algebras. These linear assertions hold already for $n\Ge3$. In the standing range $n\Ge15$ the following assertions hold for any prime-bilinear equivariant map on a pair of moving simples.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item With moving simple target the map vanishes.
\item With static target the map vanishes on equal signs. On opposite signs it has the form $(v,\lambda)\mapsto\psi(\lambda(v))$ after ordering the signs, with $\psi$ additive.
\end{enumerate}
\end{lemma}

\begin{proof}
Transitivity on nonzero vectors gives simplicity on both signs. The difference from the identity of a root addition has image one $F$-axis. An endomorphism of $V^+$ preserves each such axis. Its restrictions satisfy $\phi_i(a t)=a\phi_j(t)$ for all distinct $i,j$ and all $a,t\in F$, hence they are one field multiplication.
An intertwiner from $V^+$ to $V^-$ has to carry the $i$-axis into every dual $j$-axis with $j\ne i$, so it is zero. Interchange signs for the reverse assertions. Root differences give all $aE_{ij}$, $i\ne j$ in the generated algebra, and their products give the remaining matrix units with field multiples.

On both signs together a root difference gives $(a E_{ij},-a E_{ji})$. Products through a third index give $(a E_{i\ell},0)$ or $(0,a E_{\ell i})$ according to the order. These elements generate the product algebra. Three axes suffice so far. The bilinear assertions also use fixed spaces of pointwise stabilizers.

\textup{(1)}\enspace \emph{Moving targets.} For two natural inputs and a moving target, the stabilizer of an independent pair fixes just their span in the natural and fixes zero in the dual by Lemma~\ref{lem:chart-frames-structure}. All independent ordered pairs are conjugate, by extending bases with a spare determinant axis. Thus in a natural target the output is $av+bw$ with constants independent of the pair. Add two independent first inputs using a third independent second input to obtain $b=0$, and interchange variables for $a=0$. For dependent inputs $v,w$ with $w\ne0$, choose $z$ outside the span of $w$. Subtract the result on $(z,w)$ from the one on $(v+z,w)$. This gives vanishing also on $(v,w)$. The dual argument covers two dual inputs.

For nonzero opposite inputs, the same stabilizer argument gives natural output $c_t v$ with $t=\lambda(v)$. Indeed ordered pairs with the same $t$ are conjugate. For $t\ne0$ complete $v$ by a basis of $\ker\lambda$, and for $t=0$ complete it there before adding a last mate. A spare axis adjusts the determinant. For fixed $\lambda\ne0$ choose independent vectors taking arbitrary values $t,t'$ under $\lambda$. For these vectors $v,v'$ additivity gives
\begin{equation*}
                  c_{t+t'}(v+v')=c_t v+c_{t'}v'.
\end{equation*}
Independence gives $c_t=c_{t+t'}=c_{t'}$. Additivity in $\lambda$ on a pair with nonzero sum now gives zero. Duality handles the dual output.

\textup{(2)}\enspace \emph{Static targets.} For a static target the image lies in its exponent-$p$ subgroup. Test by linear functionals on this subgroup. The field trace identifies the two moving simples as prime duals. The computation of intertwiners shows that the only scalar-valued maps have opposite signs and are $\Tr_{F/k}(a\lambda(v))$ for $a\in F$. Combining coordinates proves the result.
\end{proof}

\begin{lemma}\label{lem:chart-thin-fixed-terms}
In a thin abelian coefficient each invariant subgroup splits into its static and moving parts. It has additive generators each of which is fixed by the whole scalar or by the complement of a single paired axis. The same choice works for all images of a generator under equivariant maps.
\end{lemma}

\begin{proof}
Project to the sum of the moving simples. The subgroup image is semisimple with no static constituents. Its scalar differences span it, since the quotient by the differences would be static. Lift each such difference to a difference inside the subgroup. The static coordinates cancel, proving the direct decomposition.

For each simple moving summand in the subgroup, Lemma~\ref{lem:chart-thin-signed-maps} gives its embedding by fixed field multiples of a single signed vector across the like-signed coordinates. Choose an additive basis in the source and complete each basis vector to a paired axis by Lemma~\ref{lem:chart-frames-completion}. The supported complement fixes that generator. Static generators require no axis. Equivariance preserves each fixing assertion.
\end{proof}
\fi

\section{Cocycles and the characters of three blocks}\label{sec:frames-cocycle}
\ifoutline\else

Our aim is to split a module with factors of the three kinds just described. In a short exact sequence the failure of a chosen section to intertwine the action is recorded by a function on the group. We recall the equations for this function.

\begin{definition}\label{def:chart-thin-cocycle}
For an additive module $M$ of a group $A$, a cocycle is a function $c:A\to M$ with
$c(ab)=c(a)+a c(b)$. A coboundary has form $c(a)=m-am$. Write $H^1(A,M)$ for cocycles modulo coboundaries. Its vanishing says that all actions $a:x\mapsto ax+c(a)$ with this linear part have a fixed point.
\end{definition}

\begin{lemma}\label{lem:chart-thin-cocycle-rules}
Vanishing of $H^1$ passes from the submodule and quotient to the whole module. For finite groups and vector space coefficients, cocycles and coboundaries commute with scalar extension. If $H^1(A,\Hom_k(B,D))=0$, then every $kA$-module extension of $B$ by $D$ splits. On a finite subgroup of order invertible on $M$ a cocycle can always be made zero by subtracting a coboundary on $A$.
\end{lemma}

\begin{proof}
Kill the projected cocycle by lifting a primitive of that coboundary. The resulting cocycle lies in the submodule, where one can kill it again. Formation of the kernels and images of the finite cochain matrices commutes with field extension. For an extension $0\to D\to M\to B\to0$ choose a linear section $s:B\to M$ of the projection. For $a\in A$ put
\begin{equation*}
               c(a)=a s a^{-1}-s.
\end{equation*}
This difference lands in $D$ and defines a cocycle with values in $\Hom_k(B,D)$ under the action $a\cdot u=a u a^{-1}$. If $c(a)=u-a\cdot u$, then $s+u$ is an invariant section. Finally average the orbit of zero for the affine action of the subgroup to obtain a fixed point.
\end{proof}

We choose three blocks. Two are needed for an individual rectangular shear, and using a third lets us multiply matrices by taking commutators. On each block we use a cyclic group of order prime to $p$. On a single axis the multiplicative group can even be trivial. On these larger blocks the cyclic groups will distinguish all the signed powers that occur.

\begin{definition}\label{def:chart-thin-blocks}
Decompose $V$ into three coordinate blocks $W_i$ of dimensions $d_i\Ge5$. On $W_i$ use the norm-one multiplication group $T_i$ of $\F_{q^{d_i}}$ over $F$, by any $F$-linear identification with the extension field. These multiplications have determinant one because the determinant of multiplication is the field norm. Put $T_*=\prod_iT_i$. Write
\begin{equation*}
    X_{ij}=\Hom_F(W_j,W_i),\qquad i\ne j,
\end{equation*}
also for the shear group with elements $1+x$, $x\in X_{ij}$. View each $X_{ij}$ as a prime module for $T_*$ by conjugation. On extending coefficients from $k$ to $E$, a weight of this torus is described by its exponents on the three cyclic factors. The digit $s$, with $0\Le s<f$, designates the embedding $a\mapsto a^{p^s}$ of $F$ in $E$. A twist at digit $s$ applies this embedding to the entries of the action matrices.
\end{definition}

\begin{lemma}\label{lem:chart-thin-weights}
For characters of $T_*$ over $E$ take exponents modulo the orders of the respective factors. Positive and negative describe the sign in the given representation of an exponent.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item In the $s$-th twist of the natural over $E$, $0\Le s<f$, the $i$-block has exponents $p^{s+rf}$, $0\Le r<d_i$, on $T_i$ alone. The dual has their negatives. These signed exponents over all digits are distinct and nonzero on each block.
\item Each weight of $X_{ij}$ has a positive $i$-exponent and negative $j$-exponent with the same digit. All combinations with this condition occur once.
\item For two shears $X_{ij},X_{ab}$ with $(a,b)\ne(j,i)$, the weights of their prime tensor product are nontrivial on at least two factors. This includes equal shears.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Weights on one block.} The torus order on a block of size $d$ is $N=(p^{fd}-1)/(p^f-1)$. We have
\begin{equation*}
        p^{fd/2}+1=q^{d/2}+1< 1+q^{d-1}\Le N,
\end{equation*}
since $d\Ge5$. Thus the order of $p$ modulo $N$ is $fd$, since a proper divisor would be at most $fd/2$. No power of $p$ is $-1$ modulo $N$, since then there would be an element of order two in this cyclic subgroup, attained at exponent $fd/2$. The torus order is prime to $p$, so its weight spaces give a direct decomposition over $E$.

The embeddings of $\F_{q^d}$ over $F$ are the $q^r$-powers. They give the eigenvalues of multiplication. Applying the embedding at digit $s$ gives $p^{s+rf}$, and contragredience negates this exponent. Distinct pairs $(s,r)$ give distinct residues by the order calculation, even after allowing both signs.

\textup{(2)}\enspace \emph{Weights on a shear.} Similarly $F\otimes_k E$ is the product over the $p^s$-embeddings, and the extension of $X_{ij}$ splits as the corresponding single-digit matrix spaces. Each matrix unit in weight bases gives one row exponent minus one column exponent. They determine their row, column and common digit uniquely by the first calculation.

\textup{(3)}\enspace \emph{Weights on two shears.} In two shears with just one common block the remaining two endpoints already suffice. The additive exponents there come from one shear each and are nonzero. For equal ordered pairs neither sum of two like signs can vanish, by the signed separation.
\end{proof}

In particular, a single signed twist has no character in common with a shear. An ordered pair of signed twists can have the character of a shear in their tensor product only when their signs are opposite and the digits agree. This includes a copy of the action by conjugation on matrices. We handle it first.
\fi

\section{Quotients of spaces of linear maps}\label{sec:frames-adjoint}
\ifoutline\else

For a shear group $X$ write $I$ for the augmentation ideal in $E[X]$, spanned by the differences $[x]-[0]$ when $x$ denotes the additive parameter. On a module $M$ we have
\begin{equation*}
              IM=\Span_E\{(1+x)m-m:x\in X,\ m\in M\}.
\end{equation*}
Here $1+x$ acts by the given action of the shear. The subspaces $I^jM$ are stable under $T_*$ because $T_*$ normalizes $X$. If a cocycle vanishes on $T_*$, its restriction to $X$ commutes with this torus. Once its values on $X$ lie in $I^jM$, its reduction modulo $I^{j+1}M$ is additive. Indeed the action of $X$ on the intervening quotient is trivial. Thus the reduction defines an equivariant map
\begin{equation*}
                   X\otimes_k E\longrightarrow I^jM/I^{j+1}M.
\end{equation*}
If no character of $X\otimes_k E$ occurs on the right, the values on $X$ lie in the next power. We shall use this observation both when all the characters are excluded and when just one matrix block can remain.

\begin{lemma}\label{lem:chart-thin-adjoint}
For $A=\End_E(E^n)$ under conjugation, $H^1(S,A/Y)=0$ for every invariant $E$-subspace $Y$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The restriction to one shear.} First take $Y=0$. By Lemma~\ref{lem:chart-thin-cocycle-rules} choose a cocycle $c$ vanishing on $T_*$. For $X=X_{ij}$, conjugating a shear by $t\in T_*$ now gives
\begin{equation*}
    c(t(1+x)t^{-1})=t\cdot c(1+x).
\end{equation*}
Let $A_{ij}$ denote the $(i,j)$ block over $E$. The key identity is $I^2 A=A_{ij}$. To see it, use $xy=yx=0$ for $x,y\in X$ and write $\delta_x M=(1+x)M(1-x)-M$. Then
\begin{equation*}
      \delta_x M=xM-Mx-xMx,\qquad
      \delta_x\delta_y M=-xMy-yMx\in A_{ij}.
\end{equation*}

To get the reverse inclusion, for a matrix unit in position $(a,b)$ of the block use $x=E_{a,b'}$, $y=E_{a',b}$, $M=E_{b',a'}$ with $a'\ne a$ and $b'\ne b$. The resulting difference is $-E_{a,b}$ even in characteristic two, since the second term vanishes. The action of $X$ on this block is trivial.

By Lemma~\ref{lem:chart-thin-weights} the only weights of $A$ shared with $X$ lie in that block. Each such weight occurs there just once. Modulo $IA$ the restriction of $c$ to $X$ is additive as $X$ acts trivially on the quotient. It is therefore zero there by the weight exclusion. Repeat in $IA/I^2A$. Thus the values lie in the $(i,j)$ block itself and are additive. The distinct weights show that the extension of this prime-linear map to $E$ uses only the digit zero summand of $X\otimes_k E$, and is diagonal in the matrix units of torus eigenbases. Denote that $E$-linear map by $F_{ij}$. In this statement the matrix units refer to torus eigenbases, whereas the original $F$-matrices may have entries in $E$ in these bases. The digit zero projection of $x\otimes1$ gives exactly the original map extended to $E$. Thus $c(1+x)=F_{ij}(x)$ for $x\in X_{ij}$.

\textup{(2)}\enspace \emph{Three blocks.} Over $E[\eps]/(\eps^2)$ consider the map
\begin{equation*}
                    g\longmapsto(1+\eps c(g))g.
\end{equation*}
The cocycle identity makes this a homomorphism. On a shear it gives $1+x+\eps F_{ij}(x)$. The ordinary three-block commutator formula implies
\begin{equation*}
    F_{i\ell}(xy)=F_{ij}(x)y+xF_{j\ell}(y)
    \qquad(i,j,\ell\text{ distinct}).
\end{equation*}
This identity is bilinear, so it remains valid for all $E$-matrices of those shapes. On matrix units in the eigenbases it says that the multipliers satisfy $c_{ac}=c_{ab}+c_{bc}$ whenever the three indices are in distinct blocks. Indeed take the product of the $(a,b)$ and $(b,c)$ units. Reversing the first pair gives $c_{bc}=c_{ba}+c_{ac}$ and hence $c_{ab}=-c_{ba}$.

\textup{(3)}\enspace \emph{Recovering a coboundary.} Fix $a_0$ in the first block. Set $r_a=c_{a a_0}$ outside that block. Then $c_{ab}=r_a-r_b$ for pairs in the other two blocks. For $a$ in the first block set $r_a=c_{at}+r_t$ with $t$ outside. The expression is independent of $t$ by the three-block rule, comparing two indices of the same block through an index in the remaining block. This proves the difference formula for every cross-block pair.

For $D=\diag(r_a)$ in these bases, the coboundary $D-gDg^{-1}$ takes the value $Dx-xD$ at $g=1+x$. This agrees with $c$ on all shears. They generate $S$ by Proposition~\ref{prop:chart-literature-elementary}, using an outside axis to obtain each within-block root as a commutator. This proves the full-module assertion.

\textup{(4)}\enspace \emph{The possible quotients.} If an element of $Y$ has a nonzero off-block part, the torus isolates a nonzero matrix in one ordered off-block space. The support and signs of the character distinguish that space by Lemma~\ref{lem:chart-thin-weights}. Acting independently by the two block groups on rows and columns gives the whole space, since their $E$-linear spans contain the full matrix algebras by elementary differences and products.

If $Y$ has a nonscalar block-diagonal element $\diag(M_i)$, a conjugation difference gives a nonzero off-block element $xM_j-M_i x$ for some $x\in X_{ij}$. Otherwise intertwining all matrix units forces every $M_i$ to be the same scalar. From one off-block space, determinant-one monomial conjugations give all off-diagonal units. For example the difference on $E_{ab}$ from conjugation by $1+E_{ba}$ is $E_{bb}-E_{aa}-E_{ba}$. We already have $E_{ba}$, so we also have all diagonal differences. Thus a nonscalar submodule contains the full trace-zero space.

It remains to consider the quotient by scalars and the quotient by the trace-zero space, besides the full and zero modules. The quotient by the trace-zero space is static and $S$ perfect. This list holds also if $p$ divides $n$, when the scalar matrices lie inside the trace-zero space. For scalars, pull a cocycle $\bar c$ back to the subgroup of $A\rtimes S$ consisting of $(a,g)$ with $a$ projecting to $\bar c(g)$. It is a central extension of $S$ by the scalars, hence splits by Proposition~\ref{prop:chart-literature-elementary}. Its section gives a cocycle in $A$ lifting $\bar c$. Vanishing for $A$ finishes the proof.
\end{proof}

\begin{lemma}\label{lem:chart-thin-hom-quotient}
Let $B,D$ be thin elementary $S$-modules and $Y$ a submodule of $M=\Hom_k(B,D)$. Then
\begin{equation*}
    H^1(S,M/Y)=0.
\end{equation*}
\end{lemma}

\begin{proof}
Extend scalars to $E$. The single-sign modules split into all $f$ twists by the decomposition of $F\otimes_k E$ in Lemma~\ref{lem:chart-thin-weights}. Using $\Hom(B,D)\cong B^\vee\otimes D$ over the coefficient field, the Hom space becomes a sum of static lines, single signed twists and tensors of two signed twists. The sign in the first tensor factor accounts for this dualization. For example, the $k$-linear endomorphisms of $V^+$ give all ordered pairs of digits, including distinct ones, since the maps are allowed to be merely prime-linear. Write these summands as $M_1,\ldots,M_l$. Filter the quotient by the images of the partial sums. Thus the $i$-th factor is isomorphic to
\begin{equation*}
              M_i\big/\bigl(M_i\cap(Y_E+M_1+\cdots+M_{i-1})\bigr),
\end{equation*}
where $Y_E=Y\otimes_k E$. Each successive quotient is an image of one listed module, so Lemma~\ref{lem:chart-thin-cocycle-rules} reduces the claim to all quotients of individual summands.

Opposite signs with equal digit give an adjoint module, up to switching factors and precomposing the group action by a field automorphism. Precomposition preserves $H^1$ by change of variables, so Lemma~\ref{lem:chart-thin-adjoint} treats these terms. For every remaining summand the characters of any $X_{ij}$ are absent by Lemma~\ref{lem:chart-thin-weights}. Indeed to involve two blocks and match a shear they must have opposite signs and the same digit. Absence passes to all subquotients by the torus decomposition.

Normalize the cocycle to vanish on $T_*$ by Lemma~\ref{lem:chart-thin-cocycle-rules}. On any $X_{ij}$ the cocycle is then torus-equivariant. Modulo the augmentation ideal of $E[X_{ij}]$ on its value module it is additive, hence zero by absence of the weights. If the values lie in one augmentation power, apply this argument modulo the next power. These powers reach zero since the group algebra of a finite elementary abelian group is generated by commuting differences from a prime basis and each difference has $p$-th power zero. All shears therefore have zero value. They generate $S$ as in Lemma~\ref{lem:chart-thin-adjoint}.
\end{proof}

When all we want is a splitting over $S$ itself, we can set $Y=0$. The full strength of Lemma~\ref{lem:chart-thin-hom-quotient} will enter at the end of the chapter.

\begin{lemma}\label{lem:chart-thin-thin-split}
A prime $S$-module $M$ with composition factors among the static line and the two moving simples is thin elementary. Every invariant submodule of $M$ has an invariant complement, and $H^1(S,M)=0$.
\end{lemma}

\begin{proof}
Induct on a composition series. At each step use Lemma~\ref{lem:chart-thin-cocycle-rules} with Lemma~\ref{lem:chart-thin-hom-quotient} and zero quotient kernel for the Hom between the new simple and the previous sum. This gives a direct sum. Semisimplicity gives the complement assertion. Use the Hom lemma with source the static line for the last assertion.
\end{proof}
\fi

\section{Recognizing the moving factors}\label{sec:frames-small-simple}
\ifoutline\else

There are two ways to see that the list of possible simple factors is short. We can bound their dimensions, or we can test a module on a much smaller special linear group. The same weight calculation will serve both purposes. For the restriction step of \citet[Appendix~P.3]{HJSub26} the second test uses two interchanges and needs room for only four axes in the support.

\begin{lemma}\label{lem:chart-thin-small-simple}
For an absolutely simple $ES$-module take the rational realization of Proposition~\ref{prop:chart-literature-Steinberg-weights}. Unless the module is a static line or a single signed twist, this realization has a weight $\mu$ with
\begin{equation*}
            \mu_i\ne\mu_j,\qquad \mu_a\ne\mu_b
                 \qquad(i,j,a,b\text{ all distinct}).
\end{equation*} Every absolutely simple $ES$-module of dimension less than $\binom n2$ is a static line or a single signed twist. Every simple $kS$-module of dimension less than $\binom n2$ is static or a moving simple.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Finding two pairs.} A nonconstant tuple without two disjoint unequal pairs has all but one entry equal. Indeed, after deleting any unequal pair, the remaining entries must agree. If both deleted entries differed from the common value, they could each be paired with a separate remaining entry.

Suppose the highest weight itself has no such pairs. A constant tuple gives a static line. Otherwise, up to translation it has $a$ at the first coordinate and zero elsewhere, or $-a$ at the last coordinate and zero elsewhere, with $1\Le a<q$. If $a=p^s$, the module is a single signed twist by its highest weight. In every other case, choose a nonzero digit of $a$ at a place $s$ with $p^s<a$. Write $i=1$ or $i=n-1$ for the index of the nonzero successive difference. By \eqref{eq:signed-highest-coefficient} with $h=n$, the highest coefficient at $(1+uE_{i,i+1})(1+tE_{i+1,i})$ is
\begin{equation*}
    (1+ut)^a=\prod_j(1+u^{p^j}t^{p^j})^{a_j},
\end{equation*}
where $a_j$ are the digits of $a$. Its coefficient of $t^{p^s}$ is $a_s u^{p^s}\ne0$ as a polynomial. Indeed the factors with $j<s$ together have degree at most $p^s-1$ in $t$. The same power in $(1+tE_{i+1,i})v$ on a highest vector has nonzero vector coefficient. By diagonal conjugation the weight of this coefficient comes from transferring $p^s$ from entry $i$ to entry $i+1$. The two affected entries become $a-p^s,p^s$ in the first case and $-p^s,-a+p^s$ in the second. This gives two nonzero entries of like sign and at least two zeros, as required.

\textup{(2)}\enspace \emph{The size test.} A tuple with two disjoint unequal pairs has largest multiplicity at most $n-2$. Its orbit has size at least $\binom n2$, since the product of multiplicity factorials is at most $(n-2)!\,2!$ by moving entries to the largest part while possible. Distinct permutations remain distinct modulo simultaneous translation, and the corresponding rational weight spaces are independent. This proves the dimension claim.

\textup{(3)}\enspace \emph{The prime field.} For a prime simple module in the indicated dimension range choose an absolute simple quotient after extension to $E$. Each possibility on the list embeds in the extension of the static prime line or one of the two moving simples, by the field decomposition in Lemma~\ref{lem:chart-thin-weights}. Thus there is a nonzero Hom to the corresponding prime module after extending scalars. The Hom equations are linear over $k$, so such a map exists before extension. Simplicity on both sides by Lemma~\ref{lem:chart-thin-signed-maps} makes it an isomorphism. This argument works in any dimension as soon as one absolute simple quotient belongs to the list.
\end{proof}

\begin{lemma}\label{lem:chart-thin-promotion}
Let $S'\Le S$ be a supported special linear group of dimension at least four, with $n\Ge15$. If a prime $S$-module is thin elementary on $S'$, it is thin elementary on $S$ with the same moving multiplicities.
\end{lemma}

\begin{proof}
Use coordinates adapted to the support. On four of its axes let $r$ and $t$ be the determinant-one signed interchanges of the first pair and the second pair, respectively, with plane matrix
\begin{equation*}
              \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\end{equation*}
Here the order of the interchanges need not be prime to $p$. On every thin elementary module for $S'$,
\begin{equation*}
    (r-1)(t-1)=0,
\end{equation*}
since the image of $t-1$ is fixed by $r$ on each summand. The identity passes to every absolute simple constituent for $S$ after scalar extension.

In the rational realization of such a constituent, permute any two disjoint unequal pairs of a weight into the four chosen positions. This is possible by Proposition~\ref{prop:chart-literature-Steinberg-weights}. For a nonzero vector $v$ of the resulting weight, $v,rv,tv,rtv$ have four distinct rational weights. Each vector is nonzero and the weights are distinct even modulo simultaneous translation, since the permutations preserve the sum of the integer entries. Thus
\begin{equation*}
                  rtv-rv-tv+v\ne0,
\end{equation*}
even in characteristic two. We use the finite group matrices $r,t$ only to move between rational weight spaces of the simple. The finite diagonal group need not separate those weights.

Thus Lemma~\ref{lem:chart-thin-small-simple} leaves only single signed twists and static lines. Its prime descent argument applies to each prime simple factor, and Lemma~\ref{lem:chart-thin-thin-split} gives thinness on $S$. Restriction preserves the two moving multiplicities by Definition~\ref{def:chart-thin-thin} and the linear calculation in Lemma~\ref{lem:chart-thin-signed-maps}, valid on at least three axes.
\end{proof}

Here an identity for the action on the module passed to its simple constituents. When we later need to pass a vanishing identity from constituents to extensions, we will use plane rotations of order prime to $p$. In particular, in characteristic two the rotation used there has order three.

For a minimal cover, a split quotient above $S$ with a nonzero kernel is impossible. A first failure of the next assertion gives just such a quotient.

\begin{lemma}\label{lem:chart-thin-minimal-kernel}
Let $H\to S$ be a finite $p$-cover with kernel $U$, minimal in the sense that no proper subgroup maps onto $S$. Then $U$ acts trivially on every $kH$-module of dimension less than $\binom n2$. More generally this holds whenever its simple factors are inflated static lines or moving simples. Such a module is thin elementary as an $S$-module.
\end{lemma}

\begin{proof}
A normal $p$-group acts trivially on every prime simple module. Its fixed space is nonzero by counting vector orbits modulo $p$, and is invariant by normality. Thus all simple factors descend to $S$, and Lemma~\ref{lem:chart-thin-small-simple} gives the stated list in the dimension range.

If $U$ acts nontrivially, take the first step of a composition series where this occurs. The previous submodule $D$ descends to $S$ and is thin elementary by Lemma~\ref{lem:chart-thin-thin-split}, and the quotient $B$ is a simple on the list. For a linear section the defect $c(h)=h s h^{-1}-s$ is a cocycle in $M=\Hom_k(B,D)$ as in Lemma~\ref{lem:chart-thin-cocycle-rules}. On $U$ it is additive with nonzero image $Y$, since the diagonal actions of $U$ are trivial. For $h\in H$, $u\in U$, the cocycle identity gives
\begin{equation*}
                      c(huh^{-1})=h\cdot c(u),
\end{equation*}
since $huh^{-1}$ acts trivially on $M$. Thus $Y$ is $S$-stable.

Modulo $Y$ the cocycle descends to $S$. By Lemma~\ref{lem:chart-thin-hom-quotient} subtract a coboundary using a lift of a primitive so that the new cocycle has values in $Y$. This does not change its restriction to $U$. Write $c'$ for the new cocycle and $\pi$ for the projection. We obtain the homomorphism
\begin{equation*}
              H\longrightarrow Y\rtimes S,\qquad h\longmapsto(c'(h),\pi(h)).
\end{equation*}
It is onto since its image projects onto $S$ and contains all of $Y$ over the identity. The preimage of the complement $\{0\}\rtimes S$ is a proper subgroup still mapping onto $S$, a contradiction. Apply Lemma~\ref{lem:chart-thin-thin-split} once more to finish.
\end{proof}
\fi
\space%
\fi

\ifnum\LastChapter>36
\chapter{Lifting a pointwise stabilizer}\label{ch:extensions}
\ifoutline\else
Consider a surjection $\pi:G\to T$ with a $p$-group kernel $P$ and a point $y$ in a $G$-set. Suppose each scalar $g\in T$ has a lift fixing $y$. Thus $G=PG_y$. If $B\Le G$ still projects onto $T$, how much of $T$ is covered by $B_y$?

For example, take $G=V\rtimes\SL(V)$ on its affine space and let $B$ fix the origin. For $y\ne0$ the group $B_y$ now has to fix a vector. A translation that could move the point back has been lost. We shall keep track of this change one elementary abelian section at a time. For a single such section the group on its labels acts by affine maps. We shall count separately the translations still available and the displacements which have to be removed by imposing pointwise conditions on the scalar.

The same affine actions occur when we compare two lifts of a pointwise stabilizer through a group extension. We first prove the splitting results that give these coordinates. We then return to the question about a point. At the end of the chapter we pass from the full special linear group to its pointwise stabilizers in the description of displacements. This last step will allow us to count one additional signed dimension for each moving factor used to make a displacement vanish.
\fi

\section{Splitting over the special linear group}\label{sec:chart-extensions}
\ifoutline\else

In the construction of \citet[Appendix~P]{HJSub26}, one needs group extensions both over a special linear group and over a pointwise stabilizer. For the first splitting with natural coefficients we give a proof using the elementary presentation. We lift the rectangular shears of the previous chapter and then recover every root inside a block by a commutator.

Write $F=\F_q$, $q=p^f$, $k=\F_p$, $V=F^n$ and $S=\SL(V)$. For the calculations over $S$ assume $n\Ge15$. We use $[a,b]=aba^{-1}b^{-1}$.

In Chapter~\ref{ch:frames} we split modules with specified factors and studied the action of a minimal cover on them. Here we need to split certain \emph{groups} over $S$. The distinction arises already for a single natural module $V^+$. A cocycle describes a complement inside $V^+\rtimes S$. Given only an extension of $S$ by $V^+$, we first have to show that such a complement exists.

\begin{definition}\label{def:chart-extensions-splitting}
For an abelian $A$-module $M$, we use $H^2(A,M)=0$ to mean that every group extension of $A$ by $M$ inducing the given action splits. For a choice of lifts $s(a)$ write the factor set additively in $M$, so that
\begin{equation*}
                     s(a)s(b)=c(a,b)s(ab).
\end{equation*}
A splitting exists exactly when there is a function $u:A\to M$ with
\begin{equation*}
                     c(a,b)=u(a)+a u(b)-u(ab).
\end{equation*}
Indeed all possible sections of the underlying sets are of the form $a\mapsto(-u(a))s(a)$, and this equation says that the section is a homomorphism.
\end{definition}

For the three spaces $W_i$ recall the shear groups $X_{ij}=\Hom_F(W_j,W_i)$ and the product $T_*$ of the norm-one tori. Identify $x\in X_{ij}$ with the group element $1+x$. We use only configurations of shears that can be made upper triangular by ordering the blocks.

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:chart-extensions-triangular}
Take the three blocks and torus $T_*$ of Definition~\ref{def:chart-thin-blocks}. Suppose a group extension of $S$ by the additive natural module is given. There is a subgroup of the extension mapping isomorphically onto $T_*$. Fix one and use its conjugation action. Each group $N$ in the following list has a unique $T_*$-equivariant homomorphic section into the extension.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item One shear group $X_{ij}$.
\item Two distinct commuting shear groups together, with the same first or the same second index.
\item The group generated by $X_{ij}$ and $X_{j\ell}$ on three distinct blocks, including $X_{i\ell}$.
\end{enumerate}
Thus the sections on individual shears respect all products and commutators in these groups.
\end{lemma}

\begin{proof}
By associativity the factor set on the torus satisfies
\begin{equation*}
                c(a,b)+c(ab,t)=a c(b,t)+c(a,bt).
\end{equation*}
Average over $t\in T_*$, using the order prime to $p$. The result is the formula in Definition~\ref{def:chart-extensions-splitting} with $u(a)$ the mean of $c(a,t)$.

For each listed $N$, order the blocks making $N$ upper unitriangular. There is a flag by initial blocks on the natural module stabilized by $N$ and $T_*$. The successive quotients are single additive blocks $D$ with trivial $N$-action. It suffices to treat one central extension of $N$ by such $D$ with a compatible $T_*$-action. Indeed lift the section successively through the flag starting from the quotient by the whole natural module. More precisely write the flag as $0=M_0<M_1<M_2<M_3=V$. If a section modulo $M_j$ has been found, take the preimage of its image modulo $M_{j-1}$. These quotients are taken inside the preimage of $N$, where the two subspaces are normal. The new group is a central extension by $D=M_j/M_{j-1}$ and is stable under $T_*$. A unique equivariant section at each stage gives existence and uniqueness for the entire flag.

\textup{(1)}\enspace \emph{A single shear.} Over one shear $X$ the commutator of lifts is independent of choices and bilinear over $k$ into $D$. It vanishes by Lemma~\ref{lem:chart-thin-weights}. Indeed $X\otimes_k X$ has characters involving at least two blocks, and $D$ has characters on just one. We can test linear maps after scalar extension since their equations are linear. In the resulting abelian preimage the $p$-power gives an additive equivariant map from $X$ to $D$, independent of the lift since $pD=0$. This map is also zero by the weights. Thus the preimage is elementary. Average a linear section over the torus to make it equivariant. Two such sections differ by a $T_*$-equivariant linear map $X\to D$, which vanishes by Lemma~\ref{lem:chart-thin-weights}.

\textup{(2)}\enspace \emph{Two commuting shears.} For two commuting shears $X,Y$ the commutator of these sections is again central and bilinear into $D$, hence zero by Lemma~\ref{lem:chart-thin-weights}. Multiplying the two commuting sections gives a homomorphic section on their direct product. It is unique since the two restrictions are forced.

\textup{(3)}\enspace \emph{Three blocks with a commutator.} Write $X=X_{ij}$, $Y=X_{j\ell}$ and $Z=X_{i\ell}$. The preceding argument first proves that the section of $Z$ commutes with both other sections. Hence the lifted commutators of $X$ with $Y$ are central in their joint preimage. Denoting the sections by $s$, put
\begin{equation*}
    \beta(x,y)=[s_X(x),s_Y(y)]s_Z(xy)^{-1}.
\end{equation*}
The projected commutator has parameter $xy$, so $\beta$ lands in $D$. Centrality of the lifted commutators makes the bracket term multiplicative in each variable, and the section of $Z$ is additive. Thus $\beta$ is a bilinear equivariant map and is zero by the same weights. We can now collect any word into the order $X,Y,Z$. Its three coordinates are determined downstairs by the three matrix blocks, subtracting $xy$ in the last block. Hence the section is a homomorphism, unique by restriction to its generating shears. The uniqueness in each of the three cases is preserved when we lift through the full flag, so all sections agree on the individual shear groups.
\end{proof}

\begin{lemma}\label{lem:chart-extensions-scalar-extensions}
For all static abelian coefficients, and for the additive natural and dual modules, $H^2(S,M)=0$. The same holds for finite direct sums of these coefficients.
\end{lemma}

\begin{proof}
Static coefficients follow from Proposition~\ref{prop:chart-literature-elementary}. For direct sums one solves the factor set coordinatewise, and the dual follows from the natural by twisting by inverse transpose. We prove the natural case using Lemma~\ref{lem:chart-extensions-triangular}.

\textup{(1)}\enspace \emph{Roots between blocks.} The indices in the rest of this proof refer to individual axes. First lift every cross-block root $x_{ij}(t)=1+tE_{ij}$ via its unique shear section. Denote the lifted roots by $y_{ij}(t)$. They satisfy additivity and the composable-root formula whenever all three endpoints lie in distinct blocks. They commute whenever $j\ne k$ and $i\ne l$ for the roots $ij,kl$, provided the two block directions are not opposite. Indeed the shears are in one of the listed groups, and zero matrix products give the asserted commutations.

For instance $x_{ij}(t)$ and $x_{kl}(u)$ may have the axes $j,k$ in the same block with $j\ne k$. If the three blocks occur, the product of their two rectangular parameters is zero and the commutator in the third group of Lemma~\ref{lem:chart-extensions-triangular} is trivial.

For opposite block directions and the same two inequalities, express $y_{ij}(t)$ through an axis $m$ in the third block as $[y_{im}(t),y_{mj}(1)]$. Both factors commute with $y_{kl}(u)$ by the preceding cases. This proves every required commutation between cross-block roots.

\textup{(2)}\enspace \emph{Roots within a block.} For distinct $i,j$ in the same block, define
\begin{equation*}
    y_{ij}(t)=[y_{im}(t),y_{mj}(1)],
\end{equation*}
using any axis $m$ in a different block. We check the full assertion that the commutator with parameters $t,u$ equals this lift with parameter $tu$, independently of the outside axis. Use $a,b$ in the two different outside blocks and put $A=y_{ia}(s)$, $B=y_{ab}(t)$, $C=y_{bj}(u)$. Then $[A,B]=y_{ib}(st)$ and $[B,C]=y_{aj}(tu)$. The commutations just proved give
\begin{equation}\label{eq:three-root-commutations}
    [A,C]=[[A,B],[B,C]]=[[B,C],C]=1.
\end{equation}
The calculation of $[AB,C]$ in Proposition~\ref{prop:chart-literature-elementary} gives $[[A,B],C]=[A,[B,C]]$. In both resulting commutators the two roots now have opposite block directions. We obtain
\begin{equation*}
    [y_{ib}(st),y_{bj}(u)]=[y_{ia}(s),y_{aj}(tu)].
\end{equation*}
Taking $t=u=1$ first shows independence of the outside axis, comparing two choices in one outside block via the other. Taking $u=1$ gives the full assertion, including zero parameters.

\textup{(3)}\enspace \emph{Commutation and additivity.} For an internal root $ij$ and a cross-block root $kl$ with $j\ne k$, $i\ne l$, choose the auxiliary axis in the commutator for $ij$ outside both endpoints $k,l$. Both factors commute with the given root. Indeed for $im$ we need $m\ne k$ and $i\ne l$, and for $mj$ we need $j\ne k$ and $m\ne l$. Now write one of two internal roots as such a commutator and use the result just obtained on its two factors. In particular $y_{ij}(t)$ commutes with the two factors defining it. Additivity for internal roots follows by expanding the defining commutator using additivity in the first cross-block factor.

\textup{(4)}\enspace \emph{Composing roots.} It remains to verify
\begin{equation*}
              [y_{ij}(t),y_{jk}(u)]=y_{ik}(tu),
\end{equation*}
for distinct $i,j,k$ with one or both roots internal. If $i,j$ are in the same block and $k$ outside, take
\begin{equation*}
    A=y_{im}(t),\qquad B=y_{mj}(1),\qquad C=y_{jk}(u),
\end{equation*}
with $m$ in the third block. Then $[A,B]=y_{ij}(t)$ and $[B,C]=y_{mk}(u)$. The three commutations in \eqref{eq:three-root-commutations} hold by the general commutation rule, giving $[y_{ij}(t),y_{jk}(u)]=y_{ik}(tu)$. If $j,k$ are in the same block and $i$ outside, use $A=y_{ij}(t)$, $B=y_{jm}(u)$, $C=y_{mk}(1)$ with $m$ in the third block. Now $[B,C]=y_{jk}(u)$, $[A,B]=y_{im}(tu)$, and the same identity gives the formula. Finally if all three lie in one block, use the first choice with $m$ outside. Now $[B,C]=y_{mk}(u)$ by the case just proved, and $[A,[B,C]]=y_{ik}(tu)$ by the definition with arbitrary parameters.

This proves all relations of Proposition~\ref{prop:chart-literature-elementary}. The lifted roots give the required section.
\end{proof}
\fi

\section{Splitting over a pointwise stabilizer}\label{sec:extensions-no-lift}
\ifoutline\else

In the middle block of Lemma~\ref{lem:chart-frames-structure} we can now split all the extensions we need. In one of the adjacent rectangles a different problem arises. Even after the lifts of its elements have been shown to commute, they could have order $p^2$. We first rule out the action that such lifts would give. The argument for the pointwise stabilizer follows \citet[Appendix~P.1]{HJSub26}.

\begin{lemma}\label{lem:chart-extensions-no-lift}
Neither moving simple of $S$ lifts to an action on a finite free $\Z/p^2\Z$-module with that reduction modulo $p$.
\end{lemma}

\begin{proof}
Restrict to a prime $\SL_4(k)$ on four axes. On restriction the natural prime module is a sum of $f$ copies of the four-dimensional prime natural and $f(n-4)$ static lines, by choosing a $k$-basis of $F$. Lift a basis respecting this decomposition. Since each off-diagonal block is divisible by $p$, each diagonal block in a product is the product of the corresponding diagonal blocks modulo $p^2$. Each diagonal block therefore gives a homomorphism, with invertible values by reduction. In particular a free lift would give a lift of the four-dimensional prime natural. Dualizing by inverse transpose reduces the dual case to the same one.

In that lift write the image of $1+E_{ij}$ as $1+N+pA$ where $N=E_{ij}$ and $A$ is read modulo $p$. The determinant is one since $\SL_4(k)$ is perfect. For any commuting root $1+M$, with lift $1+M+pB$, the matrix equation is
\begin{equation*}
    NB-BN+AM-MA=0\pmod p.
\end{equation*}
Denote the two remaining indices by $r,s$. Use $M=E_{ir}$ and take the $(j,r)$ entry to obtain $A_{ji}=0$. Next use $M=E_{rs}$ and the $(r,s)$ entry to obtain $A_{rr}=A_{ss}$.

The image has $p$-th power one. In the expansion only terms with at most one $pA$ can contribute. Expand that power modulo $p^2$, subtract one and divide by $p$ to get
\begin{equation*}
    N+\sum_{a=0}^{p-1}(1+aN)A(1+(p-1-a)N)=0\pmod p.
\end{equation*}
Here $NAN=A_{ji}N=0$. For odd $p$ the sums of $1$, $a$ and $p-1-a$ over these $p$ indices all vanish modulo $p$. This would force $N=0$. For $p=2$ the $(i,j)$ entry gives $A_{ii}+A_{jj}=1$. But determinant one gives $\tr((1-N)A)=0$ by expanding the determinant to first order. Since $A_{ji}=0$ and $A_{rr}=A_{ss}$, this contradicts the preceding equation.
\end{proof}

Here is the use of the preceding obstruction. The middle group may act on the kernel as one moving simple. A nonzero $p$-power map from one of the adjacent rectangles onto this kernel would manufacture exactly the forbidden free module.

\begin{proposition}\label{thm:chart-extensions-ordinary-extensions}
Let $T=T(U,L)$ be a pointwise stabilizer with middle dimension at least $15$. Each extension of $T$ by a static elementary $p$-group or by a moving simple of its middle group inflated along the middle projection splits. It follows that every perfect central $p$-cover of $T$ is an isomorphism.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{The three rectangles.} Use Lemma~\ref{lem:chart-frames-structure}, discarding the already paired part. In the order $X,W,Z$ write the radical blocks as
\begin{equation*}
    A=\Hom_F(W,X),\qquad B=\Hom_F(Z,W),
    \qquad C=\Hom_F(Z,X).
\end{equation*}
The commutator from $A,B$ is $(a,b)\mapsto ab\in C$. The middle group $S_W=\SL(W)$ acts on the adjacent families as sums of moving simples of opposite signs, and fixes $C$. Write $D$ for the extension kernel. Write $R$ for the group given by the three rectangles with identity middle matrix. We call it the radical. Since $R$ acts trivially on $D$, the subgroup $D$ is central in the preimage of $R$. Split over $S_W$ by Lemma~\ref{lem:chart-extensions-scalar-extensions} and use this lifted group throughout.

\textup{(2)}\enspace \emph{The adjacent rectangles.} The commutator over $A$ is an equivariant prime-bilinear map to $D$, so vanishes by Lemma~\ref{lem:chart-thin-signed-maps}. In the abelian preimage the $p$-power is a well-defined equivariant additive map $A\to D$. For static $D$ it vanishes by simplicity. For moving $D$ a nonzero restriction to a simple summand would be an isomorphism to $D$. The preimage of that summand would then be free over $\Z/p^2\Z$, of rank $\dim_kD$. Indeed lifts of a basis have independent $p$-multiples giving a basis of $D$, and generate the preimage. Conjugation by the chosen copy of $S_W$ preserves this preimage, with reduction modulo $p$ the chosen simple summand. This contradicts Lemma~\ref{lem:chart-extensions-no-lift}.

The same holds over $B$. Thus the two preimages are elementary and have equivariant additive sections by Lemma~\ref{lem:chart-thin-thin-split}.

\textup{(3)}\enspace \emph{The central rectangle.} Every lift of an element of $C$ is central in the radical preimage. It suffices to check a single matrix entry of $C$ against a single signed vector in an adjacent root coordinate. For a given covector in $A$ take a nonzero vector of $W$ annihilated by it.
Use this vector in the appropriate column of $B$, and use a covector giving the specified field value on that vector in the appropriate row of $A$. Both roots commute with the given one downstairs and their commutator has precisely the specified entry. Against a vector in $B$ first choose a nonzero covector killing it, then choose its mate with prescribed value.

In either case the two lifts commute with the test lift modulo $D$, so their commutator commutes with the test lift exactly. Any other lift of that entry differs by $D$. The preimage of $R$ is generated by $D$ and the adjacent sections, since $C$ itself is generated by the individual products. This proves the claimed centrality, including the case $C=0$.

\textup{(4)}\enspace \emph{A section realizing the commutators.} Denote the sections on $A,B$ by $s_A,s_B$. Since the commutators land in the central preimage of $C$, we have a prime-bilinear map into its subgroup killed by $p$, given by
\begin{equation*}
           \gamma(a,b)=[s_A(a),s_B(b)].
\end{equation*}
Its values have order dividing $p$ and together with $D$ generate this central preimage. Thus the preimage is elementary and thin by Lemma~\ref{lem:chart-thin-thin-split}. The commutator lands in its static part by Lemma~\ref{lem:chart-thin-signed-maps}.

For each row $i$ of $A$ and column $j$ of $B$ place $\lambda\in W^\vee$ in that row and $v\in W$ in that column, with all other entries zero. The commutator on these inputs therefore has the form $\psi_{ij}(\lambda(v))$ for an additive $\psi_{ij}$ with values in that static part. Its projection is the single entry $\lambda(v)E_{ij}$. In additive notation for this preimage put
\begin{equation*}
        s_C(c)=\sum_{i,j}\psi_{ij}(c_{ij}).
\end{equation*}
This is an equivariant additive section at $c\in C$. By bilinearity we have $\gamma(a,b)=s_C(ab)$ for every pair $a,b$ of rectangular matrices.

Collect words into the order $A,B,C$. The moves required are addition within a rectangle, commutation with $C$, and the interchange of two adjacent roots using the displayed commutator formula. The sections preserve all three moves. Uniqueness of the ordered matrix form gives a homomorphic radical section. Equivariance extends it over $S_W$. Finally any nontrivial central $p$-kernel would remain nontrivial modulo its subgroup of $p$-multiples. The resulting perfect group cannot be a direct product with a nontrivial elementary abelian group, proving the last assertion.
\end{proof}

Following \citet[Appendix~W.2]{HJSub26}, we record a consequence for abelian coefficients, which can have a static part of exponent greater than $p$. It is useful when only a restriction of the cover is known to act through its scalar.

\begin{lemma}\label{lem:chart-extensions-coefficient-promotion}
Suppose $D$ is a perfect $p$-cover of $S$, $n\Ge15$, with kernel $N$. Let $D$ act by automorphisms on a finite abelian $p$-group $R$. Let $S_0$ be a supported special linear group of dimension at least four.
Suppose the restricted action of $D[S_0]$ on $R$ factors through $S_0$ and is thin abelian there. Then the action of $D$ on $R$ factors through $S$ and is thin abelian. If the given action is static, the whole action is static.
\end{lemma}

\begin{proof}
The terminal $D_0=D[S_0]$ normally generates $D$ by Lemma~\ref{lem:chart-frames-normal-generation}. In particular the last assertion follows. By Lemma~\ref{lem:chart-frames-restriction}, $[D_0,N]\Le D_0\cap N$ acts trivially on $R$. Thus in the paired image of $D$ on $S$ and $R$, the image of $N$ centralizes the image of $D_0$ and all its conjugates. Indeed $N$ is normal, and the image of $D$ is generated by the conjugates of the image of $D_0$. Put
\begin{equation*}
         \bar D=\im\bigl(D\to S\times\Aut(R)\bigr).
\end{equation*}
The central extension $\bar D\to S$ splits by Lemma~\ref{lem:chart-extensions-scalar-extensions}. Perfection makes its kernel trivial.

The group $pR$ is fixed by $D_0$ since the moving summands have exponent $p$. It is fixed by all conjugates of $D_0$, hence by $D$. Therefore the subgroup $M=[D,R]$ of scalar differences is elementary. On $S_0$ the subgroup $M$ lies in the elements of $R$ killed by $p$. By the assumed decomposition of $R$ these elements form a direct sum of static lines and moving simples, so the submodule $M$ is thin there by semisimplicity.
The linear assertions in Lemma~\ref{lem:chart-thin-signed-maps} apply even on this smaller support. Now apply Lemma~\ref{lem:chart-thin-promotion} to get thinness on $S$. Moreover $M=[D,M]$. Indeed modulo $[D,M]$ every difference function $g\mapsto gr-r$ is a homomorphism into a static group, hence zero by perfection. This rules out a static summand of $M$ since $[D,M]$ has zero projection on any such summand.

For each $r\in R$ the differences form a cocycle into $M$, hence a coboundary by Lemma~\ref{lem:chart-thin-thin-split}. Thus every coset of $M$ has a fixed representative. Since $M$ has no nonzero fixed vector, the fixed subgroup provides a direct complement, proving the claim.
\end{proof}
\fi

\section{The movement of a point under the kernel}\label{sec:chart-orbits}
\ifoutline\else

Let $G$ act on a set containing $y$, and let $P$ be the kernel of a scalar projection. The number of points in $Py$ is $[P:P_y]$. To use the scalar action on the orbit it would be convenient to have a quotient group $P/P_y$. But $P_y$ need not be normal. Following \citet[Appendix~W.2]{HJSub26}, we use a series from $P$ to $P_y$ with elementary abelian factors. We compare these series also for subintervals of the subgroup lattice of $P$.

We use the conventions of Definition~\ref{def:chart-frames-cover}. All supports refer to the same underlying field $F=\F_q$, where $q=p^f$ and $k=\F_p$. The dimension of a support is the number of its $F$-axes. Logarithms without a subscript are binary.

\begin{definition}\label{def:chart-orbits-grades}
Let $\pi:G\to T$ be a finite $p$-cover with kernel $P$. Use a decreasing central elementary series $P_i$ from $P_0=P$ to $P_t=1$, invariant under $G$, so $[P,P_i]P_i^p\Le P_{i+1}$. A characteristic choice is $P_{i+1}=[P,P_i]P_i^p$. For $C\Le H\Le P$ put
\begin{equation*}
    H_i=H\cap P_i,\qquad
    B_i=H_i C,\qquad
    V_i(H,C)=B_i/B_{i+1}.
\end{equation*}
These are the relative grades on the interval from $H$ to $C$. For a $G$-set point $y$ put $P_y=P\cap G_y$, and take $(H,C)=(P,P_y)$ for its orbit grades. For a perfect subgroup $D$ one also uses $(P,P_D)$ with $P_D=P\cap D$.

Suppose $A\Le G$ normalizes both endpoints and covers a specified supported scalar $S$ of dimension at least $15$, with $\pi(A)=S$. When all these grades are thin on $S$, the two moving multiplicities are the total numbers of simple summands of each sign, and their sum is the moving count. We use $m_S(H,C)$ for this sum and $m_{G,S}(y)=m_S(P,P_y)$ when the action is supplied by $G_y\cap\pi^{-1}S$. Fixing a different lift of each scalar within the normalizer does not affect this action.
\end{definition}

In this use of a series the entire denominator $C$ appears in every term. Its intersection with $P_i$ suffices when computing the $i$-th quotient. This realizes the grade as a subquotient of $P_i/P_{i+1}$. Since $[P,P_i]\Le P_{i+1}$, the scalar action on it is independent of the lifts in the normalizer.

\begin{lemma}\label{lem:chart-orbits-grade-action}
The characteristic series in Definition~\ref{def:chart-orbits-grades} terminates. Each $B_{i+1}$ is normal in $B_i$. The grade is elementary with action of $A$ through $S$. The dimensions satisfy
\begin{equation*}
    \sum_i\dim_k V_i(H,C)=\log_p[H:C].
\end{equation*}
In particular for a point orbit this is $\log_p|Py|$. If $\log_p[H:C]<\binom{a}{2}$ where $a$ is the $F$-dimension of the support of $S$, all grades are thin and
\begin{equation*}
    m_S(H,C)\Le\frac{\log[H:C]}{a\log q}.
\end{equation*}
The count bound also holds whenever thinness is otherwise known.
\end{lemma}

\begin{proof}
A finite $p$-group has a central series with cyclic order-$p$ factors by taking a central subgroup of order $p$ recursively in the quotient. The stated characteristic recursion descends at least as fast as this series, since each successive factor of the central series is killed by commutation with $P$ and by $p$-th powers. Each $H_i$ is normal in $H$ and $[H,H_i]H_i^p\Le H_{i+1}$. Modulo $H_{i+1}$ the subgroup $H_i$ is central elementary, proving the normality and the assertion on the grade. Indeed the map on $H_i$ induced by inclusion gives the description
\begin{equation*}
    V_i(H,C)\cong H_i/\bigl(H_{i+1}(H_i\cap C)\bigr).
\end{equation*}
Conjugation preserves these subquotients for each normalizer in the definition. Two choices of a scalar lift differ by an element of $P$ normalizing $H$ and $C$, trivial on the grade by $[P,P_i]\Le P_{i+1}$. Summing dimensions telescopes the indices. Under the dimension bound use Lemma~\ref{lem:chart-thin-small-simple} on each simple factor and Lemma~\ref{lem:chart-thin-thin-split} on its grade. A moving simple costs exactly $fa$ prime dimensions.
\end{proof}

We compare multiplicities using the elementary form of the Schreier refinement argument. This will permit us to insert a subgroup between two others before estimating the movement.

\begin{lemma}\label{lem:chart-orbits-refinement}
For two decreasing subnormal series between common endpoints, invariant under a group $A$ and with elementary factors, the totals of all simple $kA$-multiplicities agree. In particular the total simple multiplicities of the relative grades can be computed in any such series. One may concatenate invariant series through an intermediate subgroup. If $A$ surjects onto a supported scalar of dimension at least $15$ and the actions on both series factor through this projection on every grade, thinness of the grades of one series implies thinness of the other with the same two moving multiplicities.
\end{lemma}

\begin{proof}
Write the series as $B_i,D_j$. Refine the $i$-th step through $B_{i+1}(B_i\cap D_j)$, and the $j$-th step through $D_{j+1}(D_j\cap B_i)$. The $i$-th refined series lies over $B_{i+1}$ in the elementary quotient $B_i/B_{i+1}$, and the same holds with $B,D$ interchanged. Each of the two factors at the pair $i,j$ is the quotient of $B_i\cap D_j$ by
\begin{equation*}
    (B_{i+1}\cap D_j)(B_i\cap D_{j+1}).
\end{equation*}
Both subgroups in the product are normal in the intersection. For the first identification map $B_i\cap D_j$ onto the refined factor. An element in the kernel is a product from $B_{i+1}$ and $B_i\cap D_{j+1}$, hence its first factor lies in $D_j$ as well. The other identification follows by interchanging series. These maps are equivariant because the series are invariant. Total multiplicities now agree by the composition series theorem for modules. The last conclusion uses Lemma~\ref{lem:chart-thin-thin-split}. No normality of the bottom endpoint in the top endpoint is needed.
\end{proof}

\begin{lemma}\label{lem:chart-orbits-inheritance}
In Definition~\ref{def:chart-orbits-grades} suppose the interval is thin for $A$ over $S$. In parts (1) and (2) take $A'\Le A$ over a supported subgroup $S'$ of $S$ of dimension at least $15$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For an $A'$-invariant subgroup $H'\Le H$, the interval $(H',H'\cap C)$ with grades from the ambient $P_i$ inherits thin grades and each moving multiplicity is at most the old one. Enlarging the lower endpoint inside $H'$ by an $A'$-invariant subgroup can only decrease these multiplicities.
\item The assertion applies to an actual subgroup $J\Le G$ with $H'=J\cap P$ in a point comparison, over any such scalar already covered by $J_y$. It also applies after a scalar-preserving surjection, provided the kernels, points and actions compared are those under that surjection.
\item For the \emph{same} interval, suppose the new scalar is obtained using another choice of support, possibly much smaller, of dimension $a'\Ge15$. Assume that a subgroup of $N_G(H)\cap N_G(C)$ maps onto the new scalar. It suffices that the old and new supports have a common supported subgroup of dimension at least four. Then the interval is thin on the new support with unchanged moving multiplicities.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Relative series.} Intersect $B_i$ with $H'$. Its steps embed in the old grades and are $A'$-invariant. On restriction each old moving simple contributes exactly one signed moving simple by Definition~\ref{def:chart-thin-thin}. Compare this intersection series with $(H'\cap P_i)(H'\cap C)$ by Lemma~\ref{lem:chart-orbits-refinement}. The scalar factorization for the latter series is Lemma~\ref{lem:chart-orbits-grade-action}. For a larger lower endpoint $C'$, the maps of relative grades to those for $C'$ are surjective since every class is represented in $H'\cap P_i$.

For a characteristic central elementary series formed inside $H'$ itself, refinement still compares the simple multiplicities. To deduce thinness there one also needs scalar factorization of the $A'$-action on its grades. This holds in particular when $A'\cap P\Le H'$, by centrality of the internal grades in their respective quotients.

For example let $G=S\times P$ with $P$ the upper unitriangular $3$-by-$3$ group over $k$, and use $A'=A=G$, $H=P$, $C=1$. Put $x_{ij}=1+E_{ij}$. The ambient central grades are static, as are their restrictions to $H'=\langle x_{12},x_{13}\rangle$.
Yet $H'$ is elementary abelian and its single internal grade admits nontrivial conjugation by $x_{23}$ since $[x_{12},x_{23}]=x_{13}$. Here the action on that grade does not factor through $S$.

\textup{(2)}\enspace \emph{Points and quotients.} In the point case use $A=G_y\cap\pi^{-1}S$ and the supported part of $J_y$ for $A'$. Then $H'\cap P_y=J\cap P_y$. Under a surjection preserving scalar, the kernel of the scalar maps onto the kernel downstairs. Pull an invariant series downstairs back between its full preimage endpoints. The factors are unchanged. More explicitly, for a surjection $\rho:P\to\bar P$ of kernels and a downstairs stabilizer $\bar C$, the preimage series has endpoints $P,\rho^{-1}\bar C$. Its factors as modules are the pullbacks of the downstairs factors, since $\ker\rho$ lies in every term. If a point is mapped equivariantly to another point, the inverse image of the latter stabilizer contains the old one, giving the preceding quotient comparison. In particular a kernel acting trivially on the retained point action creates no extra grade when one just changes to the image group.

\textup{(3)}\enspace \emph{Two supports.} Use the same initial central series for both actions. On the common support each grade has the same action by Lemma~\ref{lem:chart-orbits-grade-action}. The independence of lifts uses only $[P,P_i]\Le P_{i+1}$, so it applies also when the common support has fewer than $15$ axes. The old restriction is thin there with the same counts by the linear part of Lemma~\ref{lem:chart-thin-signed-maps}. Use Lemma~\ref{lem:chart-thin-promotion} on the new scalar and equality of multiplicities under restriction. In applications a full frame for the old marks can be projected to the new support and completed there by Lemma~\ref{lem:chart-frames-completion} to exhibit such a common subgroup.
\end{proof}

\begin{lemma}\label{lem:chart-orbits-joint}
Take points $y_1,\ldots,y_b$ in actual actions of one cover, with common point stabilizer covering $S$. Put $C_0=P$ and $C_i=P\cap\bigcap_{j\Le i}G_{y_j}$. The grades from $P$ to $C_b$ have the total simple multiplicities of the concatenated intervals from $C_{i-1}$ to $C_i$. The following bounds hold when $S$ has dimension $a\Ge15$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item If the individual orbit grades are thin on $S$, the joint grades are thin and the moving count is at most the sum for the individual points.
\item One may instead bound a step by $\log[C_{i-1}:C_i]/(a\log q)$ whenever $\log_p[C_{i-1}:C_i]<\binom a2$. A bound already obtained for the same interval persists on a supported subgroup of the earlier scalar, with the action restricted accordingly.
\item Passing from the joint point to any of its equivariant images preserves thinness and cannot increase the count on $S$. This includes forgetting some coordinates.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $A=(\bigcap_j G_{y_j})\cap\pi^{-1}S$. It maps onto $S$ and normalizes every $C_i$. Both the joint series and the concatenated series have actions through $S$ on their relative grades by Lemma~\ref{lem:chart-orbits-grade-action}. Apply Lemma~\ref{lem:chart-orbits-refinement} to obtain equality of the total simple multiplicities. When all constituents are static or signed moving simples, Lemma~\ref{lem:chart-thin-thin-split} gives thinness on each grade.

\textup{(1)}\enspace \emph{Individual points.} We have $C_i=C_{i-1}\cap P_{y_i}$. By Lemma~\ref{lem:chart-orbits-inheritance}, the grades for this step inherit thinness and each moving multiplicity is bounded by the corresponding one from $P$ to $P_{y_i}$. Sum these bounds and use the equality of totals.

\textup{(2)}\enspace \emph{An individual index.} The index $[C_{i-1}:C_i]$ is the length of the orbit of $y_i$ under $C_{i-1}$. Under the prime-dimension bound, Lemma~\ref{lem:chart-orbits-grade-action} applies directly to this interval. To keep an earlier bound under restriction, use part (1) of Lemma~\ref{lem:chart-orbits-inheritance}. For a change of support on the same interval we may instead apply part (3) of that lemma if the common support has at least four axes.

\textup{(3)}\enspace \emph{Equivariant images.} The stabilizer in $P$ of the new point contains $C_b$. This enlarges the lower endpoint with the same acting group $A$, so the quotient assertion of Lemma~\ref{lem:chart-orbits-inheritance} gives the claim.
\end{proof}

The supports in part (2) require some care. Take $V=U\oplus W$ over $\F_p$ with dimensions $16,15$, respectively, and let $G=V\rtimes\SL(V)$. In $G$ consider the identity coset of
\begin{equation*}
              U\rtimes\bigl(\SL(U)\times\SL(W)\bigr).
\end{equation*}
Its single orbit grade $V/U$ is static on the larger support $U$ and moving on $W$. Transferring the index estimate from $U$ by comparing dimensions alone would bound this last multiplicity by $15/16$.

\begin{lemma}\label{lem:chart-orbits-ordered}
If $G_y$ covers $S=\SL_a(q)$, $a\Ge15$, and preserves a set of fewer than $q^{a-1}$ objects attached to $y$, its perfect terminal over $S$ fixes each object. Adding an ordering of the set to the point preserves coverage and adds no moving multiplicity when the old grades are thin there.
\end{lemma}

\begin{proof}
Put $D=G_y[S]$. It fixes all the objects by Lemma~\ref{lem:chart-frames-small-permutation}. The kernel $C$ on the ordered objects inside $P_y$ contains $[D,P_y]$, since the latter commutators act trivially on the set. Thus the grades of $(P_y,C)$ are static for $D$. Concatenate with the old orbit and apply Lemma~\ref{lem:chart-orbits-refinement}.
\end{proof}

There is a reason to keep the word \emph{moving} in these estimates. Even for a fixed scalar, ordering the objects may enlarge the point orbit and therefore increase its total prime dimension. Only static factors can account for that increase.
\fi

\section{Successive affine actions}\label{sec:extensions-prefix}
\ifoutline\else

We now read the special series of a point orbit geometrically. The $P_i$-orbit of $y$ is partitioned into $P_{i+1}$-orbits. These smaller blocks form an affine space, with the block containing $y$ as the origin. We will need the same description for actions given only by representatives on pairs, as in \citet[Appendix~W.3]{HJSub26}. We allow a general sequence of affine actions for this purpose.

\begin{definition}\label{def:chart-orbits-prefix}
Let $\pi:A\to S$ be a surjection of finite groups to a scalar $S$ of dimension $a\Ge15$, and let $A$ act at a point $y$. An affine prefix for $y$ consists of a chain
\begin{equation*}
    A=A_0\Ge A_1\Ge\cdots\Ge A_t=A_y,
\end{equation*}
and affine actions of $A_i$ on elementary $S$-modules $V_i$, with linear part the indicated scalar and with stabilizer of zero exactly $A_{i+1}$. A thin prefix has thin modules $V_i$. Its moving count is the sum of theirs, including any part of the module on which the affine action never attains the corresponding translations. No coverage by the later $A_i$ is assumed.
\end{definition}

\begin{lemma}\label{lem:chart-orbits-actual}
Let $G$ be a $p$-cover and assume $G_y$ covers $S$. Take $A=\pi^{-1}S$ in $G$ with the entire kernel $P$. Then $A$ has an affine prefix on the actual orbit grades of $y$. In this prefix $A_i=P_i A_y$ is the stabilizer of the block $P_i y$ and the kernel translations attain the full grade.
\end{lemma}

\begin{proof}
We have $A=P A_y$ by coverage. The partitions into $P_i$-orbits are invariant since $P_i$ is normal in $G$. Within $P_i y$, the $P_{i+1}$-blocks form a set with regular translation action by
\begin{equation*}
    V_i=P_i/\bigl(P_{i+1}(P_i\cap P_y)\bigr).
\end{equation*}
Indeed $P_i$ acts transitively on these blocks. An element $u\in P_i$ maps the block of $y$ onto itself exactly when $uy=vy$ for some $v\in P_{i+1}$, that is, when $v^{-1}u\in P_i\cap P_y$ for some such $v$. Thus the stabilizer is the displayed denominator, normal by centrality modulo $P_{i+1}$. Take the block of $y$ as zero. Then $A_y$ acts by the scalar action on the grade, and $P_i$ supplies the translations. Every element preserving the block $P_i y$ differs from an element of $P_i$ by a right factor in $A_y$, so this describes the entire prefix stabilizer. The next stabilizer is exactly the zero stabilizer.
\end{proof}

For $J\Le G$ we restrict the affine actions to $J\cap A_i$, starting at $J\cap\pi^{-1}S$. In the next lemma we allow even the element representing a permutation to depend on which two points we look at. For the first assertion we can keep one of the two points fixed as a reference throughout.

\begin{lemma}\label{lem:chart-orbits-virtual}
Let $G$ be the old $p$-cover with kernel $P$, and $Y$ a retained subset of one of its sets. Suppose a finite group $A$ acts on $Y$ with scalar projection onto $S$. We denote both scalar maps by $\pi$, without assuming any map $A\to G$. Fix $y\in Y$ with $G_y$ covering $S$.

Suppose for every $g\in A$ and $z\in Y$ an element of $G$ with the same scalar as $g$ realizes both images $gy,gz$, including the case $z=y$. Then $A$ has an affine prefix at $y$ on the old orbit grades.

Independently, if on every ordered pair in $Y$ the action of each scalar-identity element is realized by some element of $P$, the permutation image of $\ker(\pi|_A)$ on $Y$ is a $p$-group. This needs no point coverage. If the kernel left after fixing all points embeds in a product of $p$-groups, the scalar kernel itself is a $p$-group.
\end{lemma}

\begin{proof}
Let $A_i$ consist of the elements sending $y$ into $P_i y$. The pair condition and normality of $P_i$ show that any such element sends $Y\cap P_i y$ into itself. It is a permutation there by finiteness, so $A_i$ is a subgroup. By the old point coverage $A_0=A$. At the last step $A_t=A_y$.

Write $\xi(z)$ for the old block label in $V_i$ on $P_i y$ as in Lemma~\ref{lem:chart-orbits-actual}. For $g\in A_i$ choose $u\in P_i$ sending $y$ to $gy$ and $h\in G_y$ with the scalar of $g$.
If $b\in G$ represents the required action on $(y,z)$ for $z\in Y\cap P_i y$, then $v=h^{-1}u^{-1}b$ has identity scalar and fixes $y$. Thus $b=u h v$ with $v\in P_y$. On the old grade the factor $v$ acts trivially. Therefore
\begin{equation*}
    \xi(gz)=\xi(gy)+\pi(g)\xi(z).
\end{equation*}
In particular, with $z=g'y$ and $g'\in A_i$ we get
\begin{equation*}
                 \xi(gg'y)=\xi(gy)+\pi(g)\xi(g'y).
\end{equation*}
Thus $v\mapsto \xi(gy)+\pi(g)v$ defines an action on the entire $V_i$, even if the labels supplied by $Y$ fill only a small part of it. Its zero stabilizer is $A_{i+1}$. The representatives for distinct pairs need not agree on any other point.

For the second assertion apply the same construction to any subgroup of the scalar kernel, at each point of $Y$, taking $h=1$. Every element here agrees with a member of $P$ at the given point, so its image belongs to the original $P$-orbit without any hypothesis on scalar coverage. The point index is a power of $p$ since every prefix step is the image of a translation homomorphism into an elementary group. Stabilize the points successively to obtain a $p$-power permutation order. The last statement follows by the kernel and image orders.
\end{proof}

\fi

\section{Marking a point inside a prescribed subgroup}\label{sec:extensions-mark}
\ifoutline\else
Return to the question at the beginning of the chapter. At each stage we use the translations attained by the kernel. We choose vectors and covectors only for a displacement in the quotient by those translations. This gives a bound on the sum of the paired rank used and the movement of the orbit that remains.

\begin{lemma}\label{lem:chart-orbits-affine-prefix}
Take a thin affine prefix of moving count $u$ at $y$ over $S$ of dimension $a\Ge15$. Fix any $B\Le A$ covering $S$ and write $K=\ker(\pi|_A)$. The first two conclusions have independent hypotheses.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item If $a-u\Ge15$, there is a full paired frame of rank at most $u$ within this support such that $B_y$ covers its complementary scalar.
\item If $K$ is a $p$-group, the actual orbit grades for $B$ are thin on any supported scalar of dimension at least $15$ already covered by $B_y$. Their moving multiplicities there are at most those of the prefix. A step with zero translation image of $K\cap B\cap A_i$ contributes nothing to this bound. This conclusion does not require $a-u\Ge15$.
\item When both hypotheses hold, the frame $X$ in part~\textup{(1)} can be chosen with
\begin{equation*}
    \rank X + m_{B,S_X}(y)\Le u.
\end{equation*}
Here $S_X$ acts on the remaining axes of the initial support.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Obtaining a covered support.} Start with $B_0=B$ and the empty frame. Let $S_i$ be the scalar on the current complement and take $B_i=B\cap A_i\cap\pi^{-1}S_i$. Inductively $B_i$ maps onto $S_i$. Its kernel $H_i=K\cap B\cap A_i$ acts by translations on $V_i$, with image $U_i$. This is a prime submodule for the current scalar by conjugation. On $V_i/U_i$ the action is affine through that scalar. Indeed two elements of $B_i$ representing the same scalar give the same action on this quotient. The quotient is thin by Definition~\ref{def:chart-thin-thin} and semisimplicity. By Lemma~\ref{lem:chart-thin-thin-split} and Definition~\ref{def:chart-thin-cocycle} there is a fixed origin.

Write the desired block, the image of zero in the old coordinates, as a displacement from that origin. In each moving simple this gives a single vector or covector. Mark these signed entries and use Lemma~\ref{lem:chart-frames-completion} within the current complement. If $u_i$ is the moving count of $V_i$ and $z_i$ that of $U_i$ on $S_i$, the paired rank increases by at most $u_i-z_i$.

The complementary scalar fixes the desired block modulo $U_i$. For any element of this scalar, lift it into $B_i$. Its displacement of zero lies in $U_i$, so a member of the actual kernel of $B_i$ cancels that displacement. Writing $S_{i+1}$ for the new complementary scalar, we have therefore proved
\begin{equation*}
      \pi(B\cap A_{i+1}\cap\pi^{-1}S_{i+1})= S_{i+1}.
\end{equation*}
The dimension stays at least $a-u\Ge15$, as required for the next fixed origin. Iteration ends in $B_y$, with the asserted total charge.

\textup{(2)}\enspace \emph{Counting on a given support.} Fix a supported scalar $S'$ of dimension at least $15$ already covered by $B_y$. Put $H_i=K\cap B\cap A_i$. Translation gives injections
\begin{equation*}
    H_i/H_{i+1}\hookrightarrow V_i,\qquad hH_{i+1}\longmapsto h\cdot 0.
\end{equation*}
Indeed an element of $H_i$ has trivial linear part and fixes zero precisely when it belongs to $H_{i+1}$. The maps are equivariant for $B_y\cap\pi^{-1}S'$ with action through $S'$, since $B_y$ fixes all the zero labels.

Compare the series $H_i$ with the orbit series in the cover $B\to S$ by Lemma~\ref{lem:chart-orbits-refinement}. Both go from $K\cap B$ to $K\cap B_y$. The action of the same group on the intrinsic orbit grades factors through $S'$ by Lemma~\ref{lem:chart-orbits-grade-action}. Restricting each moving simple to $S'$ retains one moving copy of that sign by Definition~\ref{def:chart-thin-thin}. This proves the bounds, omitting all steps with zero translation image.

\textup{(3)}\enspace \emph{The joint bound.} Use $S'=S_X$ from part~\textup{(1)}. The images of the injections in part~\textup{(2)} are precisely $U_i$, since restricting the scalar at the successive stages never removed an element of $H_i$. Each image still has moving count $z_i$ on $S_X$, which is supported on a subspace of each successive complement. Refinement identifies the total of these counts with the one for the actual orbit. Thus the actual moving count is $\sum_i z_i$, whereas the paired rank is at most $\sum_i(u_i-z_i)$.
\end{proof}

For example take $A=V\rtimes\SL(V)$ on $V$ with $\dim_F V\Ge16$ and $y\ne0$, with the one-step prefix having origin at $y$. Its moving count is one. For $B=A$ the full kernel translates and we take no marked axes. For $B=\SL(V)$ we take one paired axis with positive vector $y$, and no translations remain. In either case the sum in part~\textup{(3)} is one.

\begin{lemma}\label{lem:chart-orbits-point-mark}
Suppose $G_y$ covers $S$ and the orbit grades there are thin of count $u$ with the dimension of $S$ in field axes at least $u+15$. Given any subgroup $B\Le G$ covering $S$, its point stabilizer covers the complement of a further full frame of rank at most $u$ in that support. The resulting grades obey Lemma~\ref{lem:chart-orbits-inheritance}. The same statement applies after projecting earlier signed marks onto a new supported space and completing them, provided the resulting scalar is covered by $G_y$ and its grades are thin there. Test the dimension condition with the count on this remaining support after completion.
\end{lemma}

\begin{proof}
First take the full scalar preimage in $G$ over $S$, retaining all of $P$. Use Lemma~\ref{lem:chart-orbits-actual} and Lemma~\ref{lem:chart-orbits-affine-prefix} on $B\cap\pi^{-1}S$. Any needed projection of earlier columns is the one of Lemma~\ref{lem:chart-frames-completion}. If the two projected dimensions are $r,s$ and the pairing has rank $c$, a minimal completion costs $r+s-c\Le r+s$ paired axes. This charge precedes the further allowance $u$. The completed frame ensures that the later scalar fixes the original columns.
\end{proof}

When several positions occur in an equation, the subgroup used to reduce the movement must be the same for all the positions. Restricting to a minimal cover before choosing any point achieves this. The argument uses the version of Lemma~\ref{lem:chart-thin-minimal-kernel} without a dimension bound on the module.

\begin{lemma}\label{lem:chart-orbits-strict-drop}
Suppose $\pi:G\to S$ is a finite $p$-cover of a supported scalar of dimension at least $15$. Consider any family of points $y$ each with $G_y$ covering $S$ and thin orbit grades there. Fix $B\Le G$ covering $S$ and choose \emph{one} inclusion-minimal subgroup $M\Le B$ mapping onto $S$. For every such $y$ with moving count $u$ the following conclusions hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item If $u=0$, $M$ fixes $y$. In this case any perfect subgroup of $G$ fixes $y$.
\item If $u>0$, in the orbit prefix of Lemma~\ref{lem:chart-orbits-actual} the kernel $P_M=M\cap P$ has zero translation image at the first moving step. On any supported scalar of dimension at least $15$ already covered by $M_y$, the orbit grades of $M$ are thin of count at most $u-1$. If the dimension of $S$ in axes is at least $u+15$, such a point support is obtained by at most $u$ additional paired axes.
\end{enumerate}
When working inside a larger initial group, one may take $G$ here to be its full preimage of the chosen scalar. The subgroup $B$ and the minimal choice are then made inside that preimage.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Static steps.} The group $M$ is perfect since its derived group still maps onto the perfect group $S$. In the actual prefix at $y$ all steps before the first moving one are static. A perfect subgroup stabilizing the current block has a homomorphism to the translation space of that static step, hence fixes the next block. If every step is static, iteration proves that each perfect subgroup of $G$ fixes $y$. This includes $M$.

\textup{(2)}\enspace \emph{The first moving step.} If a moving step occurs, $M$ lies in the stabilizer of the prefix just before the first such step.

On this grade $V_i$, write the affine action as $v\mapsto\pi(g)v+c(g)$. Adding one coordinate gives an $M$-module with action
\begin{equation*}
    (v,t)\longmapsto(\pi(g)v+t c(g),t).
\end{equation*}
Its simple factors are those of the grade and a static line. By Lemma~\ref{lem:chart-thin-minimal-kernel} the subgroup $P_M$ acts trivially. In particular each element of $P_M$ fixes $(0,1)$, so its translation on the grade is zero. This does not require $M$ itself to fix zero here.

Apply part~\textup{(2)} of Lemma~\ref{lem:chart-orbits-affine-prefix} with subgroup $M$ in the actual prefix of $G$. At the first moving step $M$ still stabilizes the previous block, so the kernel subgroup tested there is all of $P_M$. Its zero translation image removes that step. The omitted step contained at least one moving copy, giving the bound $u-1$ on every indicated support.

With the dimension margin of $u+15$, part~\textup{(1)} of Lemma~\ref{lem:chart-orbits-affine-prefix} gives such a support. Throughout the proof $M$ was chosen before $y$, so the same $M$ works for the whole family.
\end{proof}
\fi

\section{The radical on a moving simple}\label{sec:chart-radical}
\ifoutline\else

In the next displacement calculation a scalar fixing previously prescribed columns replaces $S$. Such a scalar can have a large normal $p$-subgroup. We begin with its linear action.

Let $T=T(U,L)$ and let $S=\SL(W)$ be a full middle with $\dim_F W\Ge15$. As before $F=\F_q$ with $q=p^f$ and $k=\F_p$. In a prime $T$-module thin on $S$, consider the $T$-span of a single moving simple. The unipotent radical can move this simple into the fixed space of $S$. Once there, the resulting vectors admit no further movement. We prove this fact of \citet[Appendix~P.3]{HJSub26} by using the first two powers of the augmentation ideal.

\begin{definition}\label{def:chart-radical-radical}
Use the decomposition $X,W,Z$ of Lemma~\ref{lem:chart-frames-structure} after removing the paired part. Let $R_u$ be the kernel of $T\to S$. It is generated by the rows in $\Hom_F(W,X)$ and columns in $\Hom_F(Z,W)$, which we call signed roots $r(v)$ for $v\in W^-$ or $v\in W^+$ respectively. Here we take one row or one column at a time, relative to bases of $X,Z$. We regard the choice of row or column as part of the symbol $r$. Their commutators span $\Hom_F(Z,X)$. Roots of the same sign commute, and opposite roots commute for zero evaluation.

For an elementary $kT$-module $A$ write $[T,A]$ for the additive span of $ta-a$, $t\in T$, $a\in A$. If $A$ is thin on $S$, its moving part is the sum $M(A)$ of all moving simple $S$-submodules. A static evaluation on such a simple and an opposite root is the value of a fixed additive function of the field pairing in an $S$-static space.
\end{definition}

The following elementary observation will let us stop the calculation when two consecutive augmentation powers give the same subgroup.

\begin{lemma}\label{lem:chart-radical-nilpotent}
For a finite $p$-group $H$, the augmentation ideal $I=\ker(k[H]\to k)$ is nilpotent. It is generated by the differences $h-1$ for any generating set of $H$.
\end{lemma}

\begin{proof}
The difference of a product is in the ideal of its two differences, and $h^{-1}-1=-h^{-1}(h-1)$. For nontrivial $H$ choose a central element $z$ of order $p$. The quotient by the ideal $(z-1)$ is the group algebra of $H/\langle z\rangle$, by identifying the elements in each coset. By induction some power $I^a$ is contained in $(z-1)$. Then $I^{ap}=0$ since $z-1$ is central with $p$-th power zero. The trivial group starts the induction.
\end{proof}

\begin{lemma}\label{lem:chart-radical-cyclic}
Suppose a $kT$-module $A$ is thin on $S$. For a moving simple $S$-submodule $M$ put $C=k[T]M$. If $I$ denotes the augmentation ideal of $k[R_u]$, then
\begin{equation*}
    I^2 C=0,\qquad C=M\oplus IC,
\end{equation*}
and $IC$ is fixed pointwise by $T$. On $M$ each difference $r(v)-1$ is zero for roots of the same sign, and is a static evaluation for the opposite sign.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The first difference.} Since $R_u$ is normal and $S$ preserves $M$, we have $C=k[R_u]M$. The quotient $C/IC$ is nonzero by Lemma~\ref{lem:chart-radical-nilpotent}, so the surjection from $M$ is an isomorphism by simplicity. Each family of signed roots gives a prime-bilinear $S$-map
\begin{equation*}
    (v,m)\longmapsto(r(v)-1)m\bmod I^2 C,
\end{equation*}
into $IC/I^2C$. Additivity in $v$ follows from the root addition formula modulo two differences. These maps together span the quotient, by generation of $R_u$. Since the quotient is thin, Lemma~\ref{lem:chart-thin-signed-maps} says it is static, and each map is zero on like signs and an evaluation on opposite signs.

\textup{(2)}\enspace \emph{The second difference.} Fix any new signed root $s(w)$. We prove its difference kills $IC$ modulo $I^3 C$. For a spanning value in $IC/I^2C$, say the evaluation for $r(v)$ of sign opposite to $M$ at $m$, choose $v',m'$ having the same field pairing in those same copies. We can arrange that
\begin{equation*}
    [s(w),r(v')]=1,\qquad (s(w)-1)m'\in I^2C.
\end{equation*}
If $s$ has the sign of $r$, choose $m'$ nonzero annihilating $w$ and choose $v'$ for the required pairing. If $s$ has the sign of $M$, choose $v'$ nonzero annihilating $w$ and then choose $m'$. The two assertions follow from the commutations in Definition~\ref{def:chart-radical-radical} and the description of the first quotient. This uses only a spare dimension and also works at zero pairing.

We can now evaluate the product of two differences modulo $I^3C$ by
\begin{equation*}
    (s(w)-1)(r(v)-1)m\equiv (s(w)-1)(r(v')-1)m'=(r(v')-1)(s(w)-1)m'\equiv0.
\end{equation*}
The first substitution changes the inner result only in $I^2 C$, and the equality uses the chosen commutation. For a first difference with like signs the result already belongs to $I^2 C$ before taking the second difference. Since the root differences generate the first augmentation quotient, $I^2 C=I^3 C$. Nilpotence gives $I^2 C=0$. Now $IC$ is fixed by the radical and by $S$, and all conclusions follow.
\end{proof}

For an example take the $T$-module $\ker L=X\oplus W$. Its moving submodule $W$ for $S$ is natural. A row addition sends $w$ to $w+x\lambda(w)$ for the corresponding basis vector $x$ of $X$. The extra summand is fixed by all of $T$. In this example the evaluations fill $X$, and omitting them would give a subspace that need not be a $T$-module.

\begin{lemma}\label{lem:chart-radical-generated}
Suppose $A$ is thin on $S$. Then
\begin{equation*}
    [T,A]=k[T]M(A),\qquad [T,[T,A]]=[T,A].
\end{equation*}
The assignment $B\mapsto M(B)$ identifies the inclusion-ordered set of $T$-submodules $B\Le A$ with $[T,B]=B$ with the inclusion-ordered set of moving $S$-submodules of $M(A)$. The inverse is $N\mapsto k[T]N$. The set of moving submodules is the product of the two subspace lattices of the multiplicity spaces over $F$.

When $[T,A]=A$, the static part $A^S$ is fixed by $T$. On the decomposition $A=M(A)\oplus A^S$ the radical acts by operators $1+f$, where $f\in\End_k(A)$, $f(A)\subseteq A^S$ and $f(A^S)=0$. The maps $f$ form an $S$-invariant prime subspace. Their values span $A^S$.
\end{lemma}

\begin{proof}
Each moving simple is generated by its $S$-differences, and the span of the $T$-translates is therefore in $[T,A]$. In the quotient by this span $S$ acts trivially, so $T$ does too by Lemma~\ref{lem:chart-frames-normal-generation}. This proves the first formula and its iteration. By Lemma~\ref{lem:chart-radical-cyclic} the span of a sum of moving simples adds just static evaluations, so it has the given sum as its exact moving part. Apply the first formula inside $B$ to see that the two assignments are inverse.

By Lemma~\ref{lem:chart-thin-signed-maps} a simple embeds across the copies of its sign by a column of field multiples. For example, for $e$ natural copies one can identify the whole sum with $W\otimes_F F^e$, viewed additively. A nonzero column $c\in F^e$ gives the embedding $w\mapsto w\otimes c$ with image $W\otimes_F Fc$. Two columns give the same image exactly when they span the same line. More generally any sum of these simples is the tensor product of the signed natural space with the span of those columns over $F$. This last claim follows directly by applying all matrix units to isolate one geometric entry at a time, again using Lemma~\ref{lem:chart-thin-signed-maps}. Thus the two multiplicity subspaces are independent.

For $[T,A]=A$ the sum of the static evaluation spaces in Lemma~\ref{lem:chart-radical-cyclic} is exactly $A^S$ and is fixed pointwise. Each radical element acts as asserted since each generating root does. Two such differences multiply to zero as endomorphisms. Hence the additive sum of any two is realized by the product of their group elements, and conjugation by $S$ gives invariance.
\end{proof}
\fi

\section{Displacements at a pointwise stabilizer}\label{sec:chart-sections}
\ifoutline\else

To compare two ways of releasing some prescribed vectors and covectors, we use the setting of \citet[Appendix~P.6]{HJSub26}. It involves a scalar $T'=T(U',L')$ and two subgroups $T_i=T(U_i,L_i)$ for $i=1,2$, with
\begin{equation*}
    U'=U_1\cap U_2,\qquad L'=L_1\cap L_2.
\end{equation*}
Use Definition~\ref{def:chart-frames-frame} on an $F$-space $V$, $F=\F_q$, $q=p^f$, $k=\F_p$. Write $X'=U'\cap\ker L'$ and $W'=\ker L'/X'$. The latter is the middle natural module of $T'$, trivial on the radical of $T'$. For $T_i$ write $X_i,W_i$ similarly.

\begin{definition}\label{def:chart-sections-common}
Fix a full frame containing both marks with complementary space $W_*$ of dimension at least $15$, and put $S_*=\SL(W_*)$. Choose the full middle groups $S_i$ and $S'$ through minimal completions inside that frame using Lemma~\ref{lem:chart-frames-completion}. The space $W_*$ sits as a paired summand in each of the realized middle spaces. We also use its image in each middle quotient, identified with $W_*$.

The entire setup may be dualized, exchanging the two signed spaces and using the contragredient action. In particular the middle quotient in the dual convention is the dual of the original one, by the perfect pairing of $\ker L'/(U'\cap\ker L')$ with $\ker U'/(L'\cap\ker U')$.
\end{definition}

On a full special linear group a cocycle with values in the natural space has a primitive in that space. For the pointwise stabilizer its parameter may have to be chosen in the larger ambient space. For example a vector outside $\ker L'$ still has all its displacements under $T'$ inside $\ker L'$. We use the sign $ga-a$ in the next formula. For a coboundary $m-gm$ with $m\in W'$ we may take $a\in\ker L'$ lifting $-m$.

\begin{lemma}\label{lem:chart-sections-displacement}
For $T_0=T(U_0,L_0)\Le T'$ with $U'\Le U_0$, $L'\Le L_0$ and an available common supported group as in Definition~\ref{def:chart-sections-common}, every cocycle $T_0\to W'$ has the form
\begin{equation*}
    \delta_a(g)=(ga-a)\bmod X'\qquad (a\in V).
\end{equation*}
The kernel of $a\mapsto\delta_a$ is $U_0$. With target the dual of $W'$ the corresponding parameters are in $V^\vee$ and the kernel is $L_0$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The kernel.} The displayed difference is in $\ker L'$ and satisfies the cocycle law. If $a\notin U_0$, choose $\lambda$ killing $U_0$ with $\lambda(a)=1$. Take $w$ in the common support with $w\ne0$ and $\lambda(w)=0$. Then $1+w\lambda\in T_0$ and the displacement is $w\bmod X'\ne0$. This proves the kernel assertion.

\textup{(2)}\enspace \emph{The full middle.} For surjectivity choose a full middle $S_0$ of $T_0$ with realized space $W_0$. On $S_0$ the target is the natural $W_0$ and a static complement. Indeed $\ker L'$ contains $W_0$, and $X'\subseteq U_0$ is in the static part of the ambient space relative to $S_0$.

By Lemma~\ref{lem:chart-thin-thin-split} the restriction to $S_0$ is $g\mapsto m-gm$ for some $m\in W'$. Lift $-m$ to $a\in\ker L'$ so that subtracting $\delta_a$ leaves a cocycle $c$ zero on $S_0$.

\textup{(3)}\enspace \emph{The adjacent roots.} Since $c$ vanishes on $S_0$, we have
\begin{equation*}
           c(hgh^{-1})=h c(g)\qquad(h\in S_0,\ g\in T_0).
\end{equation*}
The residual value on a signed root family of Definition~\ref{def:chart-radical-radical} is equivariant under $S_0$. On a positive column with nonzero parameter $v\in W_0$, it therefore has form $b v+z$, with $b\in F$ and $z$ in the static complement independent of $v$. This follows from transitivity on nonzero vectors and the fixed space of their stabilizer in Lemma~\ref{lem:chart-frames-structure}. On a negative row with nonzero covector parameter, the value is constant in the static space by the same fixed-space description.

For a positive column its action changes any vector of $W'$ by an element of $W_0$. Compare the cocycle on two independent parameters and their sum. In the static projection the equation gives $z=z+z$, hence $z=0$. For a negative row the action fixes the static complement pointwise, since that complement is represented by vectors with zero $W_0$ coordinate. The same comparison kills its constant. Consequently the only remaining values are the coefficients $b$ on individual positive columns.

For each positive column the remaining coefficient $b$ is independent of its nonzero parameter. Choose the vector supported on the corresponding last block of Lemma~\ref{lem:chart-frames-structure} whose coordinate in each such column equals that $b$. Its $\delta$ is zero on $S_0$ and the negative rows and has just the prescribed positive values. These root families and $S_0$ generate $T_0$, proving the formula. Dualization gives the last assertion.
\end{proof}

We draw a consequence for a general affine action of $T$. Suppose a module $Q$ is thin on a full middle. Its fixed subspace for the middle need not be fixed by all of $T$. We shall first pass to $[T,Q]$. The corresponding fixed part there \emph{is} fixed by $T$, which will remove the last displacement. This gives a direct way of choosing the added columns in Chapter~\ref{ch:chains}.

\begin{lemma}\label{lem:chart-sections-affine-mark}
Let $T=T(U,L)$ have a full middle $S$ of dimension at least $15$. Suppose an elementary $T$-module $Q$ is thin on $S$, with moving multiplicities $d_+,d_-$ and total $d$. Assume
\begin{equation*}
    \dim_F V\Ge \dim U+\dim L+d+3.
\end{equation*}
For every cocycle $c:T\to Q$ there are at most $d_+$ additional vectors and $d_-$ additional covectors whose pointwise stabilizer in $T$ lies in the zero set of $c$.
\end{lemma}

\begin{proof}
Put $M=[T,Q]$ and $Z=M^S$. The image of $c$ modulo $M$ is a homomorphism into an abelian group and vanishes by perfection of $T$ from Lemma~\ref{lem:chart-frames-normal-generation}. By Lemma~\ref{lem:chart-radical-generated}, $M$ contains every moving summand, $[T,M]=M$, and $M^S$ is fixed by $T$. The radical acts trivially on $M/M^S$. Thus $M/Z$ is a sum of $d_+$ middle naturals and $d_-$ middle duals, inflated to $T$.

Project $c$ to each summand. Apply Lemma~\ref{lem:chart-sections-displacement} with the two marks equal, using the full middle as common support. Write $X=U\cap\ker L$ and $X^-=L\cap\ker U$. In these two kinds of coordinates the projection of $c(g)$ is given by
\begin{equation*}
       (ga_i-a_i)\bmod X,\qquad (g\lambda_j-\lambda_j)\bmod X^-.
\end{equation*}
The parameters are one vector $a_i\in V$ for each natural and one $\lambda_j\in V^\vee$ for each dual. The action on the second list is contragredient. On their common pointwise stabilizer inside $T$, the cocycle therefore takes values in $M^S$. This stabilizer is
\begin{equation*}
           T\bigl(U+\Span_F\{a_i\}, L+\Span_F\{\lambda_j\}\bigr).
\end{equation*}
It has at least three middle axes by the dimension hypothesis, even if no new vector pairs with a new covector. It too is perfect, so the remaining homomorphism to $M^S$ is zero.
\end{proof}

For our second use of displacements we return to the two given groups $T_1,T_2$. They can act on different submodules of one ambient module. We show how a single moving label in their intersection extends equivariantly to the larger scalar generated by both groups. We impose thinness only on the two submodules.

\begin{lemma}\label{lem:chart-sections-extend}
Let $A$ be a $kT'$-module, and $A_i\Le A$ a $T_i$-invariant submodule thin on $S_i$ with at most one moving simple. Suppose there is a nonzero $kS_*$-module homomorphism
\begin{equation*}
    b:W_*\longrightarrow A_1\cap A_2.
\end{equation*}
Then $b$ extends to an additive $T'$-equivariant map $a:\ker L'\to A$ carrying $\ker L_i$ into $A_i$ for both $i$. If $A^{T'}=0$, the extension factors through an injection $W'\to A$. The assertion also holds in the dual convention.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A common input vector.} For each $i$, the image of $b$ lies in the unique moving simple for $S_i$, necessarily of natural sign by Lemma~\ref{lem:chart-thin-signed-maps} and supported restriction. Identify that simple with $W_i$ so that on $W_*$ the map is the given inclusion. This is possible since the intertwiners on $W_*$ are field scalars and the rest of the restriction is static.

For $0\ne v\in W_*$ the element $b(v)$ is fixed by the stabilizer $(T_i)_v$. Indeed its middle stabilizer fixes it under the identification just made. The positive columns fix the whole moving simple by Lemma~\ref{lem:chart-radical-cyclic}, and each negative row killing $v$ fixes this vector by the evaluation formula there. The central rectangle acts trivially on this span because two radical differences act as zero. These are all conditions for fixing $v$ by the matrix decomposition of Lemma~\ref{lem:chart-frames-structure}.

\textup{(2)}\enspace \emph{The orbit of this vector.} The two groups $(T_i)_v$ generate $(T')_v$ by Lemma~\ref{lem:chart-frames-join} applied after adjoining $v$ on the primal side. We have $(U_1+Fv)\cap(U_2+Fv)=U'+Fv$ since $v$ is outside $U_1+U_2$. The common containing frame can be enlarged by one paired axis for this use of the join lemma. On the orbit of $v$ put
\begin{equation*}
    a(gv)=g b(v)\qquad (g\in T').
\end{equation*}
The stabilizer calculation makes this map well defined and equivariant. It agrees with $b$ on $W_*\setminus\{0\}$. The orbit is $\ker L'\setminus X'$ by the middle block and the free rectangle from that block into $X'$.

\textup{(3)}\enspace \emph{Additivity.} Use a splitting $\ker L'=X'\oplus W'$ with the chosen full middle containing $W_*$. Any two vectors in the orbit with independent middle projections are a common translate of an independent pair in $W_*$. Extend bases with one determinant axis and prescribe the two images in $X'$ by the free rectangle. Consequently $a$ is additive on these pairs, since $b$ is.

First restrict to $W'$. With $a(0)=0$ this is additive also on dependent pairs. For a nonzero dependent pair $w,w'$ take $t$ independent of their line and compare $a(w+(w'+t))$ with $a((w+w')+t)$. The equality includes the cancellation case $w+w'=0$. Next for $x\in X'$ put
\begin{equation*}
    d_x(w)=a(x+w)-a(w)\qquad (0\ne w\in W').
\end{equation*}
For independent $w,t$, additivity on the orbit gives $d_x(w)=d_x(w+t)=d_x(t)$. Using a spare vector makes this independent of every nonzero choice. Write the common value $d_x$. Applying additivity to $x+w$ and $x'+t$ for independent $w,t$ gives $d_{x+x'}=d_x+d_{x'}$. Setting $a(x)=d_x$ now extends the map additively to the whole space. Since the orbit additively spans, the extension is still equivariant.

\textup{(4)}\enspace \emph{The two restrictions.} The $T_i$-orbit of $v$ is $\ker L_i\setminus X_i$ by the same matrix calculation. Its span is $\ker L_i$, so the images there lie in $A_i$. Finally $X'$ is pointwise fixed, hence killed when $A^{T'}=0$. The induced map on $W'$ is nonzero and injective by simplicity. Apply Definition~\ref{def:chart-sections-common} with the signs exchanged for the dual version.
\end{proof}

The map on $\ker L'$ in this construction is determined by a single vector in the common support, since its orbit spans. The statement will be useful even when the ambient module is large. In particular we will use a dual of a quotient of a kernel in the comparison of two immediate overgroups. We turn next to the structure of these kernels and the order on the perfect subgroups.
\fi
\space%
\fi

\ifnum\LastChapter>37
\chapter{Perfect subgroups and immediate overgroups}\label{ch:nodes}
\ifoutline\else
A coset $gD$ specifies $gy$ whenever $D\Le G_y$. If $D\Le E$, the same coset specifies $gE$. Thus the order on the subgroups we use to describe points determines which other cosets can be read from one coset. We study that order in a finite $p$-cover of the field group.

Here is an example with no pointwise conditions on the scalar. Let $V$ be a space of dimension at least $15$ over $F=\F_q$. Write $S=\SL(V)$, and let $G=(V\oplus V)\rtimes S$ with the diagonal action on the two copies of $V$. Between $D=S$ and $G$ the immediate overgroups of $D$ are
\begin{equation*}
           \{(av,bv):v\in V\}\rtimes S,\qquad [a:b]\in\mathbb P^1(F).
\end{equation*}
Indeed a subgroup containing $S$ is determined by a submodule of the translation group. Each submodule is generated by its $S$-differences since all its simple factors are moving. The submodules are parametrized by the subspaces of $F^2$ by Lemma~\ref{lem:chart-radical-generated}. In particular there are $q+1$ choices of immediate overgroup. Each pair of distinct choices generates $G$.

We shall see this same geometry in a cover with arbitrary $p$-group kernel. In a thin interval with unchanged scalar, the perfect subgroups between the bottom and the join of its atoms form a product of two subspace lattices, one for each sign. The main issue is that two additional translation groups can generate many more elements through powers and commutators. We shall prove that all the extra grades are static. The case in which the scalar changes will require the affine quotient in the next chapter.
\fi

\section{The rank of a perfect subgroup}\label{sec:chart-nodes}
\ifoutline\else

We use the family of \citet[Appendices~P.3 and P.9]{HJSub26}. Fix $F=\F_q$ with $q=p^f$, put $k=\F_p$, and let $n=\dim_F V$. As in Definition~\ref{def:chart-frames-cover}, take a finite $p$-cover
\begin{equation*}
                  1\longrightarrow P\longrightarrow G
               \xrightarrow{\ \pi\ }\SL(V)\longrightarrow 1.
\end{equation*}
For $D\Le G$ put $P_D=D\cap P$. Use the characteristic series $P_0=P,\ldots,P_t=1$ of Definition~\ref{def:chart-orbits-grades}.

The rank of a subgroup will have two parts. The first counts the pointwise conditions on the scalar, and the second counts moving copies in the kernel grades for the cosets of this subgroup. Keeping all eligible subgroups, including the ones for which no point has yet been specified, will allow us to take joins.

\begin{definition}\label{def:chart-nodes-node}
Consider a perfect subgroup $D\Le G$ with scalar image $T_D=T(U(D),L(D))$ in the sense of Definition~\ref{def:chart-frames-frame}. Its ordinary size is $s(D)=\dim U(D)+\dim L(D)$. Here $U(D)\Le V$ and $L(D)\Le V^\vee$ are the two fixed spaces of its scalar. We also write $\mathfrak m(D)=(U(D),L(D))$. Its relative grades are those from $P$ to $P_D$ in Definition~\ref{def:chart-orbits-grades}, using conjugation by $D$. The kernel $P_D$ acts trivially on each grade. When testing thinness we first use a full middle of $T_D$ as in Lemma~\ref{lem:chart-frames-structure}.

Fix a positive integer $R$ with $n\Ge100(R+1)+100$. All ordinary sizes in the definition of the family are at most $R$. In particular a frame of rank at most $4R$ leaves a complementary support of dimension at least $30$.
\end{definition}

\begin{lemma}\label{lem:chart-nodes-support}
For $s(D)\Le R$, thinness and the two total moving multiplicities of the grades are independent of the full middle used. If a paired frame $X$ contains $\mathfrak m(D)$ and the dimension of its complement is at least $15$, thinness on a full middle implies thinness on $S_X$ with the same multiplicities. Conversely, for the same range of dimensions, thinness on $S_X$ suffices.
\end{lemma}

\begin{proof}
The completion choices in Lemma~\ref{lem:chart-frames-completion} realize full middles on complements of minimal completions. Two such completions of rank at most $R$ have a common extension of rank at most $4R$, by completing the sum in both signs. Thus Lemma~\ref{lem:chart-orbits-inheritance} applies on their common support. For a given $X$ take a minimal completion inside it. Restriction gives the forward assertion. For the converse use Lemma~\ref{lem:chart-thin-promotion} on that middle, since the supported group has at least four axes.
\end{proof}

\begin{definition}\label{def:chart-nodes-rank}
When the indicated grades are thin write $u(D)$ for their moving count and set
\begin{equation*}
    r(D)=s(D)+u(D).
\end{equation*}
A \emph{node} is such a subgroup with $r(D)\Le R$. The formal family $\cD$ consists of all nodes, ordered by inclusion. A \emph{strict ancestor} of $D$ is any $E\in\cD$ with $D<E$. A \emph{parent} is a strict ancestor with no intermediate node. A family is upward closed if it contains all strict ancestors of each member.
\end{definition}

For the example at the beginning of the chapter, take $R\Ge2$ and the indicated dimension bound. The three levels have ranks $2,1,0$ in order of increasing subgroup size. To prove that rank always drops strictly we first deal with an interval where the first part $s$ of the rank is constant.

\begin{lemma}\label{lem:chart-nodes-static-interval}
Let $D\Le E$ be perfect subgroups over the same scalar $T=T(U,L)$ with middle dimension at least $15$. If all the grades from $P_E$ to $P_D$ are static on a full middle, then $D=E$. This assertion has no rank cap and applies in any finite $p$-cover with this scalar.
\end{lemma}

\begin{proof}
Write $H=P_E$, $C=P_D$ and $H_i=H\cap P_i$. The action of $D$ on each relative grade factors through the scalar by Lemma~\ref{lem:chart-orbits-grade-action}. Since the middle normally generates the pointwise scalar by Lemma~\ref{lem:chart-frames-normal-generation}, the action of $D$ is trivial. Thus
\begin{equation*}
    [H_i,D]\Le H_{i+1}C.
\end{equation*}
We have $E=HD=H_0D$ since $D$ already covers the scalar. Suppose $E=H_iD$. Then $H_{i+1}D$ is normal in $E$ since $H_{i+1}$ is normal and $H_i$ conjugates $D$ into $H_{i+1}D$. The quotient is a $p$-group as it is an image of $H_i$, hence trivial by perfection. Thus $E=H_{i+1}D$ at every step, ending with $E=D$.
\end{proof}

\begin{lemma}\label{lem:chart-nodes-rank-drop}
Let $D$ be a node and let $E\Ge D$ be perfect with pointwise scalar $T_E$ whose mark has ordinary size at most $R$. Then $E$ is a node, $\mathfrak m(E)\subseteq\mathfrak m(D)$, and on any full middle $S$ of $T_D$ we have
\begin{equation*}
    u(D)-u(E)=m_S(P_E,P_D).
\end{equation*}
A strict inclusion strictly lowers $r$. The family is stable under conjugation. The group generated by two nodes is a node, with mark given by intersection in each sign.
\end{lemma}

\begin{proof}
The fixed spaces give mark containment by Lemma~\ref{lem:chart-frames-structure}. The two subintervals cut by $P_E$ in the old relative chain are thin on $S$ and have total multiplicities adding to the old ones. Indeed use Lemma~\ref{lem:chart-orbits-inheritance} on lower and upper endpoints and Lemma~\ref{lem:chart-orbits-refinement} on the concatenation. The chosen $S$ is the complement of a short frame containing $\mathfrak m(E)$, so Lemma~\ref{lem:chart-nodes-support} gives thinness and the formula for $E$. For distinct marks the ordinary size drops. For equal marks Lemma~\ref{lem:chart-nodes-static-interval} shows that a proper inclusion must lose a moving copy.

Conjugation transports the fixed spaces and the characteristic series, preserving all the tests. The generated group of two perfect groups is perfect because its commutator subgroup contains each generator group. Its scalar is the pointwise stabilizer of the intersection by Lemma~\ref{lem:chart-frames-join}. The intersection mark has ordinary size at most $R$, so the first assertion makes this group a node. We write it as $D_1\vee D_2$ when the original subgroups are $D_1,D_2$.
\end{proof}
\fi

\section{Subgroups attached to points}\label{sec:nodes-canonical-restriction}
\ifoutline\else

For $T_0\Le\pi(E)$ perfect, recall that $E[T_0]$ is the perfect terminal of the entire preimage in $E$ of $T_0$. In particular $E[T_0]$ contains every perfect subgroup of $E$ whose image lies in $T_0$. When we prescribe some new fixed columns, taking this terminal preserves the second part of the rank.

\begin{lemma}\label{lem:chart-nodes-canonical-restriction}
Let $E$ be a node and $(U,L)$ a mark of ordinary size at most $R$ containing $\mathfrak m(E)$. For $T_0=T(U,L)$ the group $D=E[T_0]$ has thin grades with $u(D)=u(E)$. It is a node if $\dim U+\dim L+u(E)\Le R$.
Every node $B\Le E$ with scalar $T_0$ lies in $D$, with equality exactly when $u(B)=u(E)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chart-frames-restriction} we have $[P_E,D]\Le P_D$. Thus the grades from $P_E$ to $P_D$ are static on the middle of $T_0$. The old grades from $P$ to $P_E$ restrict to this middle with unchanged counts by Lemma~\ref{lem:chart-nodes-support}. Concatenation by Lemma~\ref{lem:chart-orbits-refinement} proves the first part. Any such $B$ is perfect in the preimage, hence is in its terminal. Since $u(E)\Le u(B)$ by Lemma~\ref{lem:chart-nodes-rank-drop}, this terminal lies in the rank cap too. Apply Lemma~\ref{lem:chart-nodes-rank-drop} at the same mark for the equality assertion.
\end{proof}

\begin{lemma}\label{lem:chart-nodes-record-terminal}
Let $y$ be a point of a $G$-set. Suppose $T=T(U,L)\Le\pi(G_y)$ for a mark of ordinary size $s\Le R$. Suppose the orbit grades of $y$ are thin of moving count $m$ on a full middle of $T$ or on $S_X$ for a completion $X$ leaving at least $15$ axes. Then $D_y=G_y[T]$ has thin relative grades of count $m$, and is a node for $s+m\Le R$. We have
\begin{equation*}
    P_{D_y}\Le P_y\Le N_P(D_y).
\end{equation*}
In particular the orbit of $D_y$ under $P$ by conjugation is an image of the point orbit, and on the same middle its orbit grades are thin of count at most $m$.

If the mark is the minimal one of Corollary~\ref{cor:chart-frames-minimal-mark} with prescribed columns transported as part of the data, the assignment $y\mapsto D_y$ is equivariant for the full action on those data.
\end{lemma}

\begin{proof}
If needed, choose a minimal completion inside $X$ and promote the orbit grades on that full middle by Lemma~\ref{lem:chart-thin-promotion}. The kernel $P_y$ normalizes the entire scalar preimage in $G_y$, hence its terminal by Lemma~\ref{lem:chart-frames-restriction}. Also $[D_y,P_y]\Le P_{D_y}$. Consequently the interval from $P_y$ to $P_{D_y}$ adds only static grades by Lemma~\ref{lem:chart-orbits-grade-action}. Concatenate by Lemma~\ref{lem:chart-orbits-refinement} and use Lemma~\ref{lem:chart-nodes-support}.

For $a\in P$ the normalizer inclusion gives the well-defined orbit map $ay\mapsto a D_y a^{-1}$. The stabilizer of $D_y$ in $P$ contains $P_y$, so the count follows from Lemma~\ref{lem:chart-orbits-inheritance}. The same scalar acts through lifts in $G_y$ over $T$ since this whole preimage normalizes its terminal. For the last assertion the transported mark and full preimage are intrinsic by Corollary~\ref{cor:chart-frames-minimal-mark}, and taking terminals commutes with conjugation.
\end{proof}

Apply Lemma~\ref{lem:chart-nodes-record-terminal} to a fixed point and take the empty mark. We get the largest node $G^\infty$ with rank zero. At the other end of the order we will often need to put several short descriptions into one coset. The next lemma does this with a full paired frame. In Chapter~\ref{ch:chains} we shall remove the factor two in the hypothesis by keeping a general signed mark.

\begin{lemma}\label{lem:chart-nodes-common-terminal}
Let $D_1,\ldots,D_b$ be nodes with $2\sum_i r(D_i)\Le R$. There exists a node $Z$ contained in every $D_i$. More precisely there is a full paired frame $X$ containing all their marks such that
\begin{equation*}
    \rank X+u(Z)\Le\sum_i r(D_i),\qquad
    Z=\Bigl(\bigcap_i D_i\Bigr)[S_X],\qquad
    u(Z)\Le\sum_i u(D_i).
\end{equation*}
In particular the coset $gZ$ specifies $gD_i$ and $gE$ for every $i$ and every ancestor $E$ of $D_i$.
\end{lemma}

\begin{proof}
For the empty list take $X$ empty and $Z=G^\infty$ by Lemma~\ref{lem:chart-nodes-record-terminal} at a fixed point. Suppose now the list is nonempty. Use the actual $G$-sets of left cosets $G/D_i$ and their identity cosets $y_i$. These have exact stabilizers $D_i$ and orbit grades from $P$ to $P_{D_i}$. Complete the sum of the marks to a frame of rank at most $\sum_i s(D_i)$ by Lemma~\ref{lem:chart-frames-completion}. Its complementary scalar is covered by each $G_{y_i}$ and the counts there equal $u(D_i)$ by Lemma~\ref{lem:chart-nodes-support}.

Write $X_0$ for this frame and $A=\pi^{-1}S_{X_0}$. Take the affine prefixes of Lemma~\ref{lem:chart-orbits-actual} in $A$ for the individual points. Concatenate them, restricting the actions in the $i$-th prefix to the subgroups fixing the earlier points. This is a prefix at the tuple $y=(y_1,\ldots,y_b)$ with count $\sum_i u(D_i)$, since Definition~\ref{def:chart-orbits-prefix} requires no coverage for intermediate groups.

Apply part (3) of Lemma~\ref{lem:chart-orbits-affine-prefix} with $B=A$. The kernel is $P$, and the required dimension follows from
\begin{equation*}
          n-\rank X_0-\sum_i u(D_i)\Ge n-\sum_i r(D_i)\Ge15.
\end{equation*} We get an extension $X$ of $X_0$ with $S_X$ covered by $A_y$ and
\begin{equation*}
    \rank X-\rank X_0+m_{A,S_X}(y)
        \Le \sum_i u(D_i).
\end{equation*}
Here $A_y=A\cap\bigcap_i D_i$. Passing to the preimage of $S_X$ in the joint stabilizer gives the same group in $A$ as in $G$. Also $A$ and $G$ have the same kernel $P$, so their orbit grades on this support agree. Use Lemma~\ref{lem:chart-nodes-record-terminal} with the full mark of $X$, of ordinary size $2\rank X$. Thus $u(Z)=m_{A,S_X}(y)$, giving both bounds and
\begin{equation*}
    r(Z)=2\rank X+u(Z)\Le2\sum_i r(D_i)\Le R.
\end{equation*}
Each containment follows from the joint point stabilizer. Restriction of left cosets is well-defined under subgroup inclusion.
\end{proof}
\fi

\section{One step with a fixed scalar}\label{sec:chart-parents}
\ifoutline\else

We now study an interval with fixed scalar image, following \citet[Appendix~P.4]{HJSub26}. We use only the grades within the interval. In particular the ambient group can be any finite $p$-cover whose scalar contains the common group $T=T(U,L)$ of the interval. We require a full middle $S=\SL(W)$ of $T$ with $\dim_F W\Ge15$. For a finite $p$-group $H$ put $\Phi(H)=H^p[H,H]$.

\begin{definition}\label{def:chart-parents-interval}
Suppose $D\Le B$ are perfect subgroups with the same pointwise scalar $T$ and with the grades from $P_B$ to $P_D$ thin under the action of the middle $S$ induced by $D\cap\pi^{-1}(S)$. Consider all perfect intermediates. The relative moving count of an intermediate $E$ above $D$ is the count from $P_E$ to $P_D$ on $S$. All comparisons here use actual kernel intersections. An \emph{atom} above $D$ is a perfect $E$ in the interval with $D<E$ and with no perfect subgroup strictly between $D$ and $E$. We put
\begin{equation*}
    C=P_D,\qquad A=P_E,\qquad Q_E=A/(C\Phi(A)).
\end{equation*}
We call $Q_E$ the relative Frattini quotient. Its denominator is normal in $A$ since it contains $\Phi(A)$. It gives an elementary quotient even when $C$ itself is not normal in $A$.
\end{definition}

\begin{lemma}\label{lem:chart-lie-frattini}
Let $H$ be a finite $p$-group. A subgroup $A\Le H$ with $A\Phi(H)=H$ equals $H$. In particular every proper subgroup has proper image in $H/\Phi(H)$.
\end{lemma}

\begin{proof}
A proper subgroup lies inside a maximal proper subgroup $B$. Its normalizer is larger than $B$, as follows by taking the first term of the upper central series of $H$ outside $B$. Indeed that series reaches $H$ by existence of a nontrivial center in every nontrivial $p$-group quotient, and commutators of that first term with $B$ belong to $B$. Thus $B$ is normal by maximality, and $H/B$ has order $p$, forcing $\Phi(H)\Le B$.
\end{proof}

For each perfect $E>D$ in the interval the relative Frattini quotient gives a split image of $E$ in which the image of $D$ is proper. The map may depend on the choice of $E$.

\begin{lemma}\label{lem:chart-parents-quotient}
For each perfect $E$ in the interval there is an epimorphism
\begin{equation*}
    \eta_E:E\longrightarrow Q_E\rtimes T,\qquad
    ad\longmapsto (a\bmod C\Phi(A),\pi(d)),\quad a\in A,\ d\in D.
\end{equation*}
Here $Q_E$ is thin on $S$, $[T,Q_E]=Q_E$, and $Q_E\ne0$ for $D<E$. Its two moving multiplicities are bounded by the relative ones of $E$ above $D$.
\end{lemma}

\begin{proof}
We have $E=AD$ since $D$ covers $T$. The subgroup $C\Phi(A)$ is the preimage of a subspace of the elementary abelianization $A/\Phi(A)$, hence normal in $A$, and it is normalized by $D$. The action of $D$ on the quotient kills $C$, giving the scalar action. Any two choices of the decomposition of $ad$ differ by an element of $C$, so the map is well-defined and the conjugation action gives its multiplication formula. It is onto.

The quotient $Q_E/[T,Q_E]$ is an abelian quotient of the perfect group $E$, hence zero. For strict inclusion $A>C$, so Lemma~\ref{lem:chart-lie-frattini} gives nonvanishing.

By Lemma~\ref{lem:chart-orbits-inheritance} the grades from $A$ to $C$ are thin on $S$. Insert the intermediate $C\Phi(A)$ in a series from $A$ to $C$ and use Lemma~\ref{lem:chart-orbits-refinement} with the elementary factor $Q_E$. This bounds its moving multiplicities and gives thinness by Lemma~\ref{lem:chart-thin-thin-split}.
\end{proof}

\begin{lemma}\label{lem:chart-parents-atom}
For an atom $E$ above $D$ the following hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The middle moving part of $Q_E$ is one moving simple, and every proper $T$-submodule of $Q_E$ is fixed pointwise by $T$.
\item The quotient $Q_E/Q_E^S$ is a moving simple for the middle with trivial action of the unipotent radical of $T$. The affine action through this quotient has the origin as the unique point fixed by $D$. The full origin stabilizer in $E$ is $N_E(D)$, with terminal $D$.
\item The entire relative moving count between $E$ and $D$ is exactly one. Thus the quotient of part (2) accounts for the entire moving part of the interval.
\item $\Phi(P_E)$ normalizes $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The moving part.} Take a proper $T$-submodule $Y<Q_E$. If $[T,Y]\ne0$, the terminal in $E$ of the preimage of $Y\rtimes T$ contains $D$ properly. Indeed $[T,Y]\rtimes T$ is perfect by Lemma~\ref{lem:chart-radical-generated} and perfection of $T$, and the terminal maps onto a group containing it by Lemma~\ref{lem:chart-frames-restriction}. Its image contains a nonzero translation, whereas $\eta_E(D)=T$. It is also contained in a proper preimage. This contradicts the atom condition. Thus $Y$ is static. Since $Q_E$ is nonzero and generated by its differences by Lemma~\ref{lem:chart-parents-quotient}, the submodule correspondence of Lemma~\ref{lem:chart-radical-generated} forces its moving part to be one simple. In particular this simple remains nonzero modulo the static summand.

\textup{(2)}\enspace \emph{The affine action.} By Lemma~\ref{lem:chart-radical-generated} the radical acts trivially on $Q_E/Q_E^S$, which is the indicated moving simple. With $\bar a$ denoting the image of $a\in A$ in this space, the affine action is
\begin{equation*}
             (ad)x=\bar a+\pi(d)x,\qquad d\in D.
\end{equation*}
The image of $D$ has unique fixed point zero since the moving simple has no nonzero invariant vector. The origin stabilizer contains $D$ and is proper, so its terminal is $D$. It normalizes that terminal. Conversely every normalizer of $D$ fixes its unique fixed point. This identifies the origin stabilizer with $N_E(D)$.

\textup{(3)}\enspace \emph{The relative count.} Put $K=A\cap N_E(D)$. By part (2) this is the kernel of the translation map from $A$ onto $Q_E/Q_E^S$. Thus $A/K$ is elementary with one moving copy. Here $D$ normalizes $K$, and $K$ normalizes $D$. Thus the grades from $K$ to $C$ are static because $[K,D]\Le K\cap D=C$. Insert $K$ and apply Lemma~\ref{lem:chart-orbits-refinement}.

\textup{(4)}\enspace \emph{Normalization by the Frattini subgroup.} Since $A/K$ is elementary, $\Phi(P_E)\Le K\Le N_E(D)$.
\end{proof}
\fi

\section{The two degrees of a commutator}\label{sec:chart-lie}
\ifoutline\else

Let $E_i$ be atoms above $D$ and put $H=\langle P_{E_i}:i\rangle$. By Lemma~\ref{lem:chart-parents-atom} each $\Phi(P_{E_i})$ normalizes $D$. What happens to the commutators between different $P_{E_i}$? We shall show that every moving simple between the join and $D$ already occurs in $H/(P_D\Phi(H))$.

We follow the use of two gradings in \citet[Appendix~P.4]{HJSub26}. The first, the physical degree, comes from the augmentation ideal of the group algebra of a finite $p$-group $H$. We give an elementary dimension argument for generation in degree one. The second grading will depend on a subgroup $C\Le H$. It counts the use of generators outside the graded subalgebra coming from $C$.

\begin{definition}\label{def:chart-lie-algebra}
Let $I$ be the augmentation ideal of $k[H]$, spanned over $k=\F_p$ by the differences $h-1$. Set
\begin{equation*}
    H_j=\{h\in H:h-1\in I^j\},\qquad j\Ge1.
\end{equation*}
The graded algebra $\operatorname{gr} k[H]$ has components $I^j/I^{j+1}$ including $j=0$ with $I^0=k[H]$. For $A\Le H$ let $L_j(A)$ be the set of leading differences $a-1\bmod I^{j+1}$ for $a\in A\cap H_j$. Put $L(A)=\bigoplus_{j\Ge1} L_j(A)$ and $L=L(H)$.
The subscript $j$ in this notation is the \emph{physical degree}. All subgroups use this same filtration of $H$. On a subspace of the graded algebra we use the Lie bracket $[x,y]=xy-yx$ and power $x^{[p]}=x^p$ whenever closed under them. A Lie subalgebra closed under these powers is called restricted.
\end{definition}

\begin{lemma}\label{lem:chart-lie-identities}
In an associative $k$-algebra write $\operatorname{ad} x(y)=[x,y]$. Then
\begin{equation*}
    [x^p,y]=(\operatorname{ad} x)^p(y).
\end{equation*}
The mixed terms in $(x+t y)^p$ of degrees $1\Le i\Le p-1$ in $t$ are linear combinations of iterated brackets with $i$ occurrences of $y$ and $p-i$ occurrences of $x$. In particular closure of a linear Lie subspace under powers on a spanning set suffices for closure under all powers.
\end{lemma}

\begin{proof}
Left and right multiplications by $x$ commute, which gives the first formula by the binomial expansion. Differentiate $(x+t y)^p$ in the central variable $t$. With $z=x+t y$ this gives
\begin{equation*}
    \sum_{r=0}^{p-1} z^r y z^{p-1-r}
          =(\operatorname{ad} z)^{p-1}(y),
\end{equation*}
because $(-1)^r\binom{p-1}r=1$ in $k$. The coefficient at $t^{i-1}$ on the right, divided by $i$, is the required bracket expression.
\end{proof}

\begin{lemma}\label{lem:chart-lie-generation}
The groups $H_j$ form a characteristic central elementary series of $H$, starting at $H_1=H$. We have $H_2=\Phi(H)$. For every $A\Le H$, $L(A)$ is a restricted Lie subalgebra, and
\begin{equation*}
    L_j(A)\cong(A\cap H_j)/(A\cap H_{j+1}),\qquad
    \dim_k L(A)=\log_p |A|.
\end{equation*}
The algebra $L$ is generated by $L_1(H)$ under brackets, linear combinations and restricted powers.
\end{lemma}

\begin{proof}
The ideal $I$ is nilpotent by Lemma~\ref{lem:chart-radical-nilpotent}. On $H_j$ the difference map is additive modulo $I^{j+1}$, because products of two differences lie in $I^{2j}$. The inverse formula $h^{-1}-1=-h^{-1}(h-1)$ and the product formula also show $H_j$ is a subgroup. The definitions are characteristic. For $a\in H_i,b\in H_j$ we have
\begin{equation*}
    aba^{-1}b^{-1}-1
    =\bigl((a-1)(b-1)-(b-1)(a-1)\bigr)a^{-1}b^{-1}.
\end{equation*}
Its class modulo $I^{i+j+1}$ is the Lie bracket of the indicated differences. Also $a^p-1=(a-1)^p$. Thus the successive quotients are central and have exponent dividing $p$. Applied to elements of $A$, the two identities give closure of $L(A)$ under brackets and powers, using Lemma~\ref{lem:chart-lie-identities} to pass to sums. The dimension formula now follows by telescoping.

The map $h\mapsto h-1\bmod I^2$ kills $\Phi(H)$. Any element outside $\Phi(H)$ has a nonzero value under some homomorphism $\lambda:H\to k^+$. The map $h\mapsto1+\eps\lambda(h)$ defines an algebra map to $k[\eps]/(\eps^2)$ which kills $I^2$ and does not kill the given difference. This proves the formula for $H_2$.

Let $L'$ be the restricted Lie subalgebra of $L$ generated by $L_1(H)$. The whole graded group algebra is generated as an associative algebra with unit by its degree one part, since each $I^j$ is spanned by products of $j$ differences and the differences span $I/I^2=L_1(H)$. Choose an ordered basis $e_1,\ldots,e_t$ of $L'$. The products
\begin{equation*}
    e_1^{a_1}\cdots e_t^{a_t},\qquad 0\Le a_i<p,
\end{equation*}
span the graded group algebra. To see this, interchange out-of-order adjacent letters by subtracting or adding their bracket, a linear combination of single letters. This decreases the inversion count at the same length and replaces the extra terms by words of smaller length. In a sorted word, $p$ consecutive identical letters can be replaced by a linear combination of single letters since the space is restricted. Induction on length and then inversions proves spanning.

The graded group algebra has dimension $|H|$ by the finite ideal filtration. Hence $|H|\Le p^t$. But $t\Le\dim_k L=\log_p|H|$. Consequently $t=\dim_k L$, proving $L'=L$.
\end{proof}

\begin{definition}\label{def:chart-lie-relative}
Fix $C\Le H$ and put $\cC=L(C)$. Filter $L$ increasingly by the span $F_d L$ of bracket and restricted-power expressions from the physical degree one generators of weight one and the letters of $\cC$ of weight zero. Brackets add weights and powers multiply the weight by $p$. A letter of $L_1(C)$ is available already at weight zero. The bound in $F_d L$ is weight at most $d$. Set $F_{-1}L=0$ and write
\begin{equation*}
    G_d=F_d L/F_{d-1}L,\qquad G_*=\bigoplus_{d\Ge0}G_d.
\end{equation*}
Call $d$ the \emph{relative weight} of the component $G_d$. Each $G_d$ retains an independent physical grading. When $C\Le A\Le H$, use the intersections with $F_d L$ on $L(A)$ and write $G_*(A)$ for the resulting subspace of $G_*$.
\end{definition}

For example, let $H$ be the group of upper unitriangular $3$ by $3$ matrices over $k$. Write $x=1+E_{12}$, $y=1+E_{23}$, $z=1+E_{13}=[x,y]$ and take $C=\langle x\rangle$. Then $C$ is not normal. We have $H_2=\Phi(H)=\langle z\rangle$, since $H/\langle z\rangle$ is elementary. In the matrix representation the image of $I$ is strictly upper triangular, so $I^3$ has zero image. Hence $z\notin H_3$.

Let $X,Y,Z$ be the three leading differences. They form a basis of $L$ with $[X,Y]=Z$. Their pairs of degrees are
\begin{equation*}
\begin{array}{c|ccc}
                   & X & Y & Z\\ \hline
\text{physical degree}   & 1 & 1 & 2\\
\text{relative weight}   & 0 & 1 & 1
\end{array}\,.
\end{equation*}
Only $X$ lies in $L(C)$ among these basis elements. Bracketing with $X$ costs no relative weight. Thus already the component of weight one can be larger than the relative Frattini quotient.

\begin{lemma}\label{lem:chart-lie-relative}
The filtration exhausts $L$, with $G_0=\cC$. It induces brackets and restricted powers on the associated grading and on every $G_*(A)$. These operations satisfy Lemma~\ref{lem:chart-lie-identities}. The physical degree one part of $G_1$ is
\begin{equation*}
    Q=H/(C\Phi(H)).
\end{equation*}
All of $G_1$ is spanned by $Q$ and its iterated brackets with $\cC$. The positive part $\bigoplus_{d>0}G_d$ is generated as a restricted Lie algebra by $G_1$.

If a group acts on $H$ by automorphisms preserving $C$ and $A$, the positive components of $G_*(A)$ have the total simple multiplicities of the grades from $A$ to $C$ for that action. Their physical degree one part is the image of $A$ in $Q$.
\end{lemma}

\begin{proof}
Each $F_dL$ is graded in physical degree. Indeed the bracket and the power of homogeneous inputs have the indicated physical degrees, and we can separate the physical components of any letter of $\cC$. The mixed terms of a power preserve the weight bound by Lemma~\ref{lem:chart-lie-identities}. Exhaustion follows from Lemma~\ref{lem:chart-lie-generation}, and the words of weight zero give precisely $\cC$. By Lemma~\ref{lem:chart-lie-identities}, $[F_d L,F_e L]\Le F_{d+e}L$ and a $p$-power from $F_d L$ lies in $F_{pd}L$. Since the filtration is increasing, multiplication by $t$ preserves the polynomial subspace
\begin{equation*}
    \cR=\bigoplus_{d\Ge0} t^d F_d L\quad\subseteq\quad
                 (\operatorname{gr} k[H])[t].
\end{equation*}
It is closed under brackets and powers, again by the mixed terms of Lemma~\ref{lem:chart-lie-identities}. Its subspace $t\cR$ is a Lie ideal closed under powers. Brackets and powers therefore descend to $\cR/t\cR$, since each mixed bracket with an input in the ideal belongs to the ideal. In degree $d$ the quotient is $t^d F_dL/t^d F_{d-1}L$. Thus we have exactly $G_*$, with the identities inherited from the polynomial algebra. The intersection filtration gives the subalgebra $\cR_A=\cR\cap L(A)[t]$. As $\cR_A\cap t\cR=t\cR_A$, this gives the required injection of $G_*(A)$ respecting the same operations.

The physical degree one part of $G_1$ is $L_1(H)/L_1(C)=Q$ by Lemma~\ref{lem:chart-lie-generation}. Weight one words contain just one positive input. Along the path from this letter to the last operation each operation is a bracket with a weight zero word, since a power on this path would give weight at least $p$. Thus the image is an iterated adjoint applied to a member of $Q$. To prove the assertion on positive generation, let $B$ be the restricted algebra generated by $G_1$. Bracket by $\cC$ preserves $G_1$ and acts by derivations, hence preserves brackets in $B$. It also preserves the generated space under taking powers, since
\begin{equation*}
    [c,x^{[p]}]=(\operatorname{ad}x)^{p-1}[c,x].
\end{equation*}
Thus $G_0+B$ contains every graded image of a defining word, proving positive generation.

The zero part of $G_*(A)$ is $L(C)$, so its positive grades refine $L(A)/L(C)$ in the sense of composition multiplicities. For each physical degree $j$ we have
\begin{equation*}
     L_j(A)/L_j(C)
       \cong\frac{A\cap H_j}{(A\cap H_{j+1})(C\cap H_j)}
       \cong\frac{(A\cap H_j) C}{(A\cap H_{j+1}) C},
\end{equation*}
by Lemma~\ref{lem:chart-lie-generation} and the map given by inclusion. This is the relative grade formed with $H_j$. Compare series by Lemma~\ref{lem:chart-orbits-refinement}. In degree one the physical image is $L_1(A)/L_1(C)$, which is precisely the image of $A$ in $Q$.
\end{proof}
\fi

\section{Centrality in positive weights}\label{sec:nodes-evaluations}
\ifoutline\else

We now return to the action of $T$. In $T(U,L)$ the letter $L$ will again stand for a space of covectors. We continue to use $G_*$ for the Lie algebra with relative weights.

In weight two the bracket of opposite signs can produce a static vector by evaluation. Bracketing a static vector with a moving one could in turn produce a moving vector. We show that this second bracket vanishes. The triangular example shows that weight one can include higher physical degrees. We must also handle the static vectors in those degrees.

\begin{lemma}\label{lem:chart-lie-evaluations}
Let $T=T(U,L)$ have full middle $S=\SL(W)$ of dimension at least $15$. Suppose $T$ acts on $G_*$ preserving both gradings and their operations as in Definition~\ref{def:chart-lie-relative}. Make the following assumptions.
\begin{itemize}[leftmargin=1.8em]
\item All positive components are thin on $S$.
\item In $G_1$, the physical degree one part $Q$ satisfies $[T,Q]=Q$, and each higher physical degree is static on $S$.
\item The moving part $M$ of $Q$ is spanned by simple $S$-submodules $M_i$ on each of which the restricted power into $G_p$ vanishes.
\end{itemize}
Then $G_d$ is static on $T$ for every $d\Ge2$. All moving multiplicities in positive weights already occur in $Q$.
\end{lemma}

\begin{proof}
Here $[T,Q]$ denotes the span of action differences as in Definition~\ref{def:chart-radical-radical}. Brackets within $G_*$ are Lie brackets. We first identify a spanning set of the static part of $G_1$.

Write $G_1=M\oplus Z$ with $Z=G_1^S$. Its higher physical degrees are fixed by $T$ by Lemma~\ref{lem:chart-frames-normal-generation}. On $Q$, use Lemma~\ref{lem:chart-radical-generated}. Thus $Z$ is fixed pointwise by $T$ and the radical acts by $1+f$ with $f(G_1)\subseteq Z$ and $f(Z)=0$. The values of these maps span $Z\cap Q$. The maps are an $S$-stable prime subspace of $\Hom_k(M,Z)$, and each $1+f$ comes from an actual automorphism of the whole graded Lie algebra.

\emph{Operators from $\cC$.} Let $\cA$ be the image of $\operatorname{ad}\cC$ on $G_1$. Every $D\in\cA$ maps into $Z$ since it raises physical degree. Put $\cE=\{e\in\cA:eZ=0\}$. We claim
\begin{equation}\label{eq:relative-lie-static-span}
    Z=\sum_{e\in\cE}e(M)+\sum_f f(M).
\end{equation}
For $s\in S$, the difference $D-sDs^{-1}$ belongs to $\cE$ because $S$ fixes $Z$ pointwise. On $M$ this difference is $D(1-s^{-1})$. Since $[S,M]=M$, the right hand side contains $D(M)$.

It also contains $Z\cap Q$ and is stable under all $D\in\cA$. In fact
\begin{equation*}
    De=[D,e]\in\cE,\qquad Df=D-(1+f)D(1-f)\in\cE.
\end{equation*}
Indeed $eD=fD=0$ since $D$ takes values in $Z$, and $De$ and $Df$ vanish on $Z$. The adjoints form a Lie algebra. The conjugate in the second identity is the restriction of an adjoint because the element of $T$ inducing $1+f$ preserves $\cC$. The claim follows from generation of $G_1$ by $Q$ and its iterated adjoints in Lemma~\ref{lem:chart-lie-relative}. Both operator spaces are $S$-stable inside $\Hom_k(M,Z)$, the first induced by derivations and the second by automorphisms of the form $1+f$ on $G_1$.

\emph{Brackets with $Z$.} The bracket of two vectors from moving simple summands in $G_1$ has target $G_2$, thin by assumption. By Lemma~\ref{lem:chart-thin-signed-maps} it has only static values, vanishes on like signs and on opposite signs depends additively on their evaluation. We show $[Z,M]=0$.

Fix a decomposition of $M$ into simple summands. By \eqref{eq:relative-lie-static-span} it suffices to take $z=e(m')$ or $f(m')$ with $m'$ in one summand, and to test against $m$ in any one summand. Write $b$ for the chosen operator of either type. We can write
\begin{equation*}
    z=b'(m''),\qquad b'(m)=0,\qquad [m'',m]=0,
\end{equation*}
with $b'$ of the same type and $m''$ in the summand of $m'$. To see this, identify each summand with $W$ or $W^\vee$ by an $S$-isomorphism. For $s\in S$ we have $sbs^{-1}=bs^{-1}$ since $S$ fixes $Z$ pointwise. Thus each operator space is closed under precomposition by the image of $k[S]$ on $M$. On like-signed summands choose the geometric vector of $m''$ independent of that of $m$ when $m\ne0$. Use a field matrix sending it to the vector of $m'$ and killing that of $m$. For opposite signs choose $m''$ nonzero orthogonal to $m$ and a matrix sending $m''$ to $m'$ on that sign, zero on the other sign. Both prescriptions are available by the product algebra in Lemma~\ref{lem:chart-thin-signed-maps}. Taking $a$ to be this matrix operator, put $b'=b\circ a$. In particular $b'$ is realized by a single adjoint or a single radical difference, since precomposition gives a member of the corresponding operator space. For $m=0$ there is nothing to prove.

Apply the corresponding derivation or automorphism to $[m'',m]=0$. For a derivation the result is
\begin{equation*}
                    [z,m]+[m'',0]=0.
\end{equation*}
For an automorphism we get $[m''+z,m]=0$, again giving $[z,m]=0$. This proves $[Z,M]=0$. Apply the same two operations to $[m',t]=0$ with $t\in Z$ to obtain $[Z,Z]=0$, since the adjoint kills $t$ and the radical element fixes $t$.

\emph{Further brackets and powers.} For two opposite moving summands their bracket commutes with a third moving vector. Indeed for any given value of the pairing choose representatives with the same pairing which both bracket to zero with the third vector. The representative of sign opposite to the third can be chosen nonzero annihilating it, and the other then realizes the required pairing. Explicitly, if $x$ and $y$ are the new representatives and $v$ belongs to a third simple summand or to either of the given ones, then
\begin{equation*}
              [[x,y],v]=[x,[y,v]]-[y,[x,v]]=0.
\end{equation*}
Bilinearity handles a general third vector. A bracket of two moving elements also commutes with $Z$, again by Jacobi. It is therefore central in the positive algebra by Lemma~\ref{lem:chart-lie-relative} and the power identity there. The same holds for $Z$ itself.

The positive algebra is now spanned by $M$, the central spaces $Z$ and $[M,M]$, and the iterated restricted powers of the latter spaces. Indeed this span is closed under brackets. Powers of central elements stay central. On a generating vector of each $M_i$ the power vanishes by assumption, and the power of a sum adds only iterated brackets by Lemma~\ref{lem:chart-lie-identities}. For $p>2$ these brackets have length at least three and vanish. For $p=2$ the mixed term $[x,y]$ is central. All these additional spaces are pointwise fixed by $S$, so each $G_d$ with $d\Ge2$ is static on $S$. Normal generation by $S$ gives the conclusion for $T$.
\end{proof}
\fi

\section{The interval generated by the atoms}\label{sec:nodes-equal-interval}
\ifoutline\else

We can now apply the two gradings. In the triangular example take $A=\langle x,z\rangle$. The quotient $A/(C\Phi(A))$ is generated by the nonzero class of $z$, yet its image in $H/(C\Phi(H))$ is zero. For a join of atoms we must prove that the images are nonzero and distinct. We shall first use only the nonzero images. After computing all moving multiplicities, we shall recover the full interval from the quotient.

\begin{lemma}\label{lem:chart-parents-equal-interval}
In the interval of Definition~\ref{def:chart-parents-interval} take any nonempty finite family $E_i$ of atoms above $D$. Put
\begin{equation*}
    J=\langle E_i:i\rangle,\qquad H=P_J,\qquad
    N=C\Phi(H),\qquad Q=H/N.
\end{equation*}
Then the two moving multiplicities of $Q$ are the relative ones of $J$ above $D$. Consider the epimorphism $\eta_J:J\to Q\rtimes T$ of Lemma~\ref{lem:chart-parents-quotient}. Its kernel $N$ normalizes every perfect intermediate between $D$ and $J$.

The perfect intermediates correspond bijectively, preserving inclusions in both directions, to $T$-submodules $Y\Le Q$ with $[T,Y]=Y$. The map is $E\mapsto \eta_J(P_E)$ and the inverse takes the terminal of the preimage of $Y\rtimes T$. Relative moving multiplicities are those of $Y$. Equivalently the interval is the product of the two subspace lattices on the moving multiplicity spaces over $F$. Distinct atoms are distinct signed lines and the join of two distinct atoms has moving count two.

In particular for $T=S$ the image is a single split affine quotient with no static directions. The conclusions require no bound on the number of atoms or on the multiplicities.
\end{lemma}

\begin{proof}
\emph{The two gradings.} Put $A_i=P_{E_i}$ and $H'=\langle A_i:i\rangle$. Since $D$ normalizes each $A_i$ and $E_i=A_iD$, we have $J=H'D$. Hence $H=H'C=H'$ as every $A_i$ contains $C$. Use Definition~\ref{def:chart-lie-algebra} on $H$ and Definition~\ref{def:chart-lie-relative} with $C=P_D$. Conjugation by $D$ on the physical grading factors through $T$ since $C\Le H$ acts trivially on each central physical grade. All operations and both gradings are preserved. The positive components of $G_*$ are thin on $S$ by Lemma~\ref{lem:chart-lie-relative}, Lemma~\ref{lem:chart-orbits-inheritance} and Lemma~\ref{lem:chart-thin-thin-split}. For $G_*(A_i)$ the total moving count in positive weights is one by Lemma~\ref{lem:chart-parents-atom}.

\emph{The contributions from the atoms.} The physical degree one part of $G_1$ is $Q$, generated by $T$-differences by Lemma~\ref{lem:chart-parents-quotient}. Inclusion induces the maps
\begin{equation*}
    Q_{E_i}=A_i/(C\Phi(A_i))\longrightarrow H/(C\Phi(H))=Q.
\end{equation*}
Their images span $Q$, since $H$ is generated by the $A_i$. At this point we do not require that these images be nonzero or distinct. Each nonzero image has one moving simple $M_i$, as the kernel of the corresponding map is a proper $T$-submodule and hence static by Lemma~\ref{lem:chart-parents-atom}. By Lemma~\ref{lem:chart-lie-relative} this image is the physical degree one part of $G_1(A_i)$. It already accounts for the full moving count in the positive weights of $G_*(A_i)$. Consequently every higher physical degree of $G_1(A_i)$ and every weight at least two in that subalgebra is static on $S$ for such an $i$.

By Lemma~\ref{lem:chart-lie-relative} the higher physical parts of $G_1$ are spanned by iterated adjoints of $\cC=L(C)$ on these nonzero images. Each such string lies in the corresponding subalgebra $G_*(A_i)$, so these parts are static. Furthermore $[M_i,M_i]=0$, since the target in that subalgebra is static and like signs have no static pairing by Lemma~\ref{lem:chart-thin-signed-maps}.

The restricted power on $M_i$ is additive by Lemma~\ref{lem:chart-lie-identities} and equivariant into the static weight $p$ of that subalgebra. Thus it is zero. The $M_i$ span the moving part of $Q$ by semisimplicity. These are exactly the hypotheses of Lemma~\ref{lem:chart-lie-evaluations}. It follows that $Q$ has all relative moving multiplicities of $H$ above $C$.

\emph{Recovering the intermediates.} Insert $N$ between $H$ and $C$. By Lemma~\ref{lem:chart-orbits-refinement} the grades from $N$ to $C$ are static on $S$. Every perfect intermediate $E$ has image $Y\rtimes T$ with $[T,Y]=Y$ since it contains $D$ and is perfect.

Indeed $\eta_J(E)$ contains the second factor $T$ and its intersection with the first is $\eta_J(P_E)=Y$. The quotient $Y/[T,Y]$ is then an abelian image of $E$. Consider the chain
\begin{equation*}
                        P_E\Ge P_E\cap N\Ge C.
\end{equation*}
Its first factor is $Y$, and the remaining grades are static by Lemma~\ref{lem:chart-orbits-inheritance}. Thus the relative multiplicities are those of $Y$.

Conversely, for such a $Y$ the group $Y\rtimes T$ is perfect. Its full preimage has a terminal with exactly this image by Lemma~\ref{lem:chart-frames-restriction}, containing every perfect intermediate with that image. Two nested intermediates of the same image have equal counts, so the grades between them are static by Lemma~\ref{lem:chart-orbits-refinement}. Here one may restrict the action to the lifts in $D$, since they are also lifts in the smaller of the two intermediates. Hence the two are equal by Lemma~\ref{lem:chart-nodes-static-interval}. Both maps preserve containment since taking a terminal preserves containment.
This proves the claimed correspondence and shows that $N$, lying in every full preimage, normalizes every such terminal. Each atom now has nonzero image, and distinct atoms have distinct images. By Lemma~\ref{lem:chart-radical-generated} the images correspond to lines in one or the other multiplicity space. Two distinct lines span dimension two in total, giving the count for their join. If $T=S$, $[S,Q]=Q$ rules out a static summand, as asserted.
\end{proof}

The restriction to perfect subgroups matters even when $T=S$. Over $F=k$ take $P$ on triples in $V\oplus V^\vee\oplus k$ with product
\begin{equation*}
          (v,\lambda,z)(w,\mu,t)
            =(v+w,\lambda+\mu,z+t+\lambda(w)).
\end{equation*}
Bilinearity gives associativity. The usual actions on the first two coordinates preserve evaluation, so $S=\SL(V)$ acts by automorphisms fixing the last coordinate. In $P\rtimes S$ the two groups obtained by adjoining to $S$ just $V$ or just $V^\vee$ are perfect atoms for $\dim V\Ge15$. Indeed each new translation module is simple and generated by its differences. Their commutators include every element of the last coordinate group, so their join is the entire group. Its grades over $S$ have one moving copy of each sign and a static line. The central line gives one more immediate overgroup of $S$ if we allow arbitrary subgroups. That overgroup has an abelian quotient of order $p$.
\fi

\section{The decrease in rank at one step}\label{sec:nodes-immediate}
\ifoutline\else

Return to the formal family $\cD$ of Definition~\ref{def:chart-nodes-rank}. The rank drops at each strict inclusion. The calculation for atoms now gives the exact amount by which it drops at an immediate inclusion.

\begin{lemma}\label{lem:chart-parents-immediate}
In the formal family each parent $E>D$ has $r(E)=r(D)-1$. Exactly one case occurs.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item An \emph{ordinary release} replaces one signed space of the mark by a hyperplane and leaves the other unchanged. Here $D=E[T_D]$, $u(E)=u(D)$, and $P_E$ normalizes $D$.
\item The scalar is unchanged. Then $E$ is an atom above $D$ in the sense of Definition~\ref{def:chart-parents-interval}, with $u(E)=u(D)-1$ and $\Phi(P_E)$ normalizing $D$.
\end{enumerate}
Conversely a strict inclusion with rank difference one is a parent edge.
\end{lemma}

\begin{proof}
The marks differ precisely when the scalars differ, by the fixed-space description in Lemma~\ref{lem:chart-frames-structure}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Ordinary release.}
When the marks differ, Lemma~\ref{lem:chart-nodes-canonical-restriction} inserts $E[T_D]$ between $D$ and $E$. Its scalar is strictly smaller than $T_E$. Thus $E[T_D]=D$ by immediacy. The same lemma gives $u(D)=u(E)$. If the ordinary size gap exceeded one, take a strictly intermediate mark $(U,L)$. Then $E[T(U,L)]$ would be a proper intermediate node, since it contains $D$ and has rank $\dim U+\dim L+u(E)<r(D)$. Thus the ordinary size decreases by exactly one, and so does the rank. The kernel normalization follows from Lemma~\ref{lem:chart-frames-restriction}.
\item \emph{Unchanged scalar.}
Every perfect intermediate is eligible by Lemma~\ref{lem:chart-nodes-rank-drop}, so $E$ is an atom above $D$. By Lemma~\ref{lem:chart-parents-atom} its relative count is one and $\Phi(P_E)$ normalizes $D$. The difference formula in Lemma~\ref{lem:chart-nodes-rank-drop} gives $u(D)-u(E)=1$, the entire rank difference in this case.
\end{enumerate}
Conversely, ranks are integral and strictly decrease at strict inclusions by Lemma~\ref{lem:chart-nodes-rank-drop}. A rank difference of one leaves no room for an intermediate node.
\end{proof}

We will have to impose several coset conditions simultaneously. The following consequence of the two normalizer statements bounds the length of a subnormal series independently of the number of conditions. This is the use of subnormality in \citet[Appendices~P.8 and P.9]{HJSub26}.

\begin{lemma}\label{lem:chart-parents-defect}
For every node $D$ the subgroup $P_D$ is subnormal in $P$ by a chain of length at most $2R+1$. Taking any intersection of such subgroups retains this bound. More generally, if a group $A$ has homomorphisms $\lambda_j:A\to P$, then any intersection of preimages $\lambda_j^{-1}(P_{D_j})$ is subnormal in $A$ with the same bound.
\end{lemma}

\begin{proof}
At an ordinary edge, $P_D\trianglelefteq P_E$ by Lemma~\ref{lem:chart-parents-immediate}. At a fixed-scalar edge,
\begin{equation*}
    P_D\trianglelefteq P_D\Phi(P_E)\trianglelefteq P_E.
\end{equation*}
The first normality uses Lemma~\ref{lem:chart-parents-immediate} and the second uses the elementary Frattini quotient. The top node $G^\infty$ belongs to the family by Lemma~\ref{lem:chart-nodes-record-terminal} at a fixed point with empty mark. It contains all nodes and its kernel is normal in $P$. A chain of successive parents up to this node has at most $R$ edges by Lemma~\ref{lem:chart-nodes-rank-drop}. For the intersection statement, pull chains back along the homomorphisms, repeat endpoints to pad to the common length, and intersect level by level. Normality at each step is preserved.
\end{proof}

When the scalar is unchanged, Lemma~\ref{lem:chart-parents-equal-interval} determines all the parents in the interval generated by them. In particular the $q+1$ parents in our first example attain the largest possible number in such an interval of length two. We next prove the same upper bound allowing both kinds of parents. We start by showing that any two distinct parents generate a subgroup exactly two ranks above the node.
\fi
\space%
\fi

\ifnum\LastChapter>38
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{Restrictions of a special linear action}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Common normalizers and tuples of maps}\label{ch:boundary}
\ifoutline\else
Let $E_1$ and $E_2$ be two distinct parents of a node $D$. How far above $D$ can their join be? Each parent decreases the rank by one, but generating a group can add many new kernel elements. We shall prove that the join decreases the rank by exactly two. This is the assertion about pairs in Lemma~\ref{lem:chart-boundaries-exchange}.

Consider first a release of a vector and a release of a covector. In their join both pointwise conditions disappear. We have to show that no moving factor of the kernel disappears as well. Now consider two distinct ordinary parents with the same retained mark. In their join the ordinary size decreases by one and the moving count decreases by one.

We use this result to describe all parents simultaneously. There is one normal subgroup of their join which normalizes each parent, with a commutator bound for every subfamily. We then explain what is determined by maps at all the parents of a node, first in one group and then in a tree of groups. At the end of the chapter we lift a prescribed root value down this tree. We keep the estimate in the lower central series along a whole path before converting to the derived series.
\fi

\section{Intervals in a cover}\label{sec:chart-boundaries}
\ifoutline\else

Call the set of parents of $D$ its \emph{boundary}. We follow the calculation of \citet[Appendices~P.5--P.7]{HJSub26}. For two parents with unchanged scalar the interval theorem, Lemma~\ref{lem:chart-parents-equal-interval}, already gives the result. To include the ordinary releases we sometimes have to change the ambient cover. We state the hypotheses within an interval. No thinness is needed above its upper endpoint.

For inclusions in this chapter we use the usual order terminology. A group covers another in an interval if the inclusion is strict and there is no element of the interval strictly between them. As before, covering a \emph{scalar} means that the projection contains it.

\begin{definition}\label{def:chart-boundaries-local}
Let $F=\F_q$, $q=p^f$, $k=\F_p$, and $n=\dim_F V$. Use a perfect finite $p$-cover $B\to T_B$ of a pointwise scalar in $\SL(V)$, with kernel $P_B$.

Fix a perfect $D\Le B$ over another pointwise scalar $T_D\Le T_B$. Assume the marks are nested, with the mark of $B$ inside that of $D$, and the grades from $P_B$ to $P_D$ are thin on a full middle of $T_D$. For an integer $r\Ge1$ suppose
\begin{equation*}
    s(D)+m(P_B,P_D)\Le r,\qquad n\Ge 30(r+1)+60,
\end{equation*}
where $s$ denotes ordinary mark size and $m$ is the moving count on this middle. Consider the perfect intermediates with pointwise scalar and mark between the two indicated marks. Use the local rank
\begin{equation*}
    r_B(E)=s(E)+m(P_B,P_E),
\end{equation*}
computed at a full middle of $T_E$. The group used for its kernel series is now $P_B$. Call a cover in this interval a parent edge. Write $E\vee F_0=\langle E,F_0\rangle$ for joins. We use $F_0$ as a group variable and $F$ for the field.
\end{definition}

\begin{lemma}\label{lem:chart-boundaries-local}
The local ranks are defined. Joins, strict rank loss, canonical restriction and the two kinds of parent edge obey the rules of Lemma~\ref{lem:chart-nodes-rank-drop}, Lemma~\ref{lem:chart-nodes-canonical-restriction} and Lemma~\ref{lem:chart-parents-immediate}. All perfect intermediates over a common scalar are present when their scalar mark is in the interval. For nested endpoints over possibly different scalars the moving difference is the count between their kernel intersections on the complement of any common frame of rank at most $4r+20$ containing both marks. In particular if both endpoints are restricted canonically to such a support, their kernel difference has that same count.

Any interval between nodes of the formal family with nested endpoints satisfies these local hypotheses by taking the top node as $B$ and $r=R$ from Definition~\ref{def:chart-nodes-rank}. Parent relations there agree.
\end{lemma}

\begin{proof}
In an inclusion $X\Le Y$ under consideration the image $T_X$ is contained in $T_Y$. Its two fixed spaces contain the corresponding spaces for $T_Y$. All the marks have size at most $r$. Any two minimal completions of the same mark have a common extension of rank at most $4r$, with complementary dimension at least $n/2$. Thus Lemma~\ref{lem:chart-orbits-inheritance} and Lemma~\ref{lem:chart-thin-promotion} compare the full middles exactly as in Lemma~\ref{lem:chart-nodes-support}. Under enlargement, cut the interval of kernel grades at the enlarged kernel. Use lifts in the smaller perfect group on a middle of its scalar. Both parts are thin and their counts add by Lemma~\ref{lem:chart-orbits-refinement}. The grades on top promote to the larger middle since the old completion has rank at most $r$. At the same scalar Lemma~\ref{lem:chart-nodes-static-interval} gives strict drop for a proper enlargement.

For canonical restriction to a mark between the endpoints, the terminal contains the lower endpoint when its scalar lies in the proposed scalar. Its kernel interval to the old kernel is static by Lemma~\ref{lem:chart-frames-restriction}. This proves the rank rule and gives the ordinary edge classification by inserting intermediate marks. Joins remain in the interval by Lemma~\ref{lem:chart-frames-join}. At an unchanged scalar use Lemma~\ref{lem:chart-parents-atom}. All arguments apply to any subinterval with the induced count using its top group.

For a common support smaller than the endpoints' middles, first restrict the old counts on a minimal completion contained in the given frame. This retains multiplicities by Definition~\ref{def:chart-thin-thin}. The two extra kernel intervals of the restrictions are static by Lemma~\ref{lem:chart-frames-restriction}. For a common support $S_*$ and $X\Le Y$, compare
\begin{equation*}
    P_Y\Ge P_X\Ge P_{X[S_*]},\qquad P_Y\Ge P_{Y[S_*]}\Ge P_{X[S_*]}.
\end{equation*}
Use the same lifts in $X[S_*]$. The steps from $P_X$ to $P_{X[S_*]}$ and from $P_Y$ to $P_{Y[S_*]}$ are static. This proves equality. We use common frames of rank at most $4r+20$, so the support has dimension at least $15$.

In the formal family use Lemma~\ref{lem:chart-nodes-rank-drop} between the two endpoints to verify the hypothesis on the relative count and to include all intervening perfect groups with indicated scalar. The larger reserve of that family implies the local dimension bound. In passing to the series inside $P_B$ the action on each factor still goes through the indicated scalar since the kernel of the acting group lies in $P_B$. Thus Lemma~\ref{lem:chart-orbits-refinement} applies to this change of series as well.
\end{proof}

One useful product is exact. In a perfect cover, if two pointwise stabilizers generate the scalar group, the kernels of the two canonical restrictions multiply to the entire kernel. The use of the canonical restrictions here is essential. Later we shall have to consider two smaller subgroups which together generate the cover.

\begin{lemma}\label{lem:chart-boundaries-product}
Let $J$ be a perfect cover in the local interval and let $D_i=J[T_i]$ for two pointwise subgroups $T_i$ generating $\pi J$. Suppose their middle dimensions and that of $\pi J$ are at least $15$. Then
\begin{equation*}
    J=\langle D_1,D_2\rangle,\qquad P_J=P_{D_1}P_{D_2}.
\end{equation*}
In particular for an ordinary edge $D<F_0$, if a scalar in $T_{F_0}$ moves the released vector outside the old primal mark while fixing the retained mark, and $g$ is a lift in $F_0$, then $P_{F_0}=P_D(gP_Dg^{-1})$. The same holds in the dual convention.
\end{lemma}

\begin{proof}
The kernel $H=P_J$ normalizes both $D_i$ by Lemma~\ref{lem:chart-frames-restriction}. Their generated group covers the scalar, so is normal in $J$ with a $p$-group quotient. Perfection gives the first assertion. Put $C_i=P_{D_i}$, normal in $H$. Then $[H,D_i]\Le C_i$, so each $D_i$ normalizes $C_1 C_2$ and acts trivially on $H/(C_1 C_2)$. Indeed for $h\in H$ conjugation by $D_i$ changes $h$ only by an element of $C_i$, which lies in $C_1C_2$. This proves normality of $C_1C_2$ in $J$. We thus obtain the perfect central $p$-cover
\begin{equation*}
                J/(C_1 C_2)\longrightarrow \pi J.
\end{equation*}
By Proposition~\ref{thm:chart-extensions-ordinary-extensions} its kernel is trivial, proving the product formula.

For the ordinary edge use $D=F_0[T_D]$ and its conjugate $gDg^{-1}=F_0[\pi(g)T_D\pi(g)^{-1}]$. Their marks intersect in exactly the retained mark. Apply Lemma~\ref{lem:chart-frames-join}.
\end{proof}
\fi

\section{One ordinary release and one moving copy}\label{sec:boundary-nested-middle}
\ifoutline\else

We start with a mixed pair, in which $E$ has unchanged scalar and $F_0$ releases one ordinary dimension. We compare their restrictions on a large common support, leaving room outside it for an auxiliary perfect group. Its set of possible images of one atom will be too small for it to act nontrivially.

\begin{lemma}\label{lem:chart-boundaries-nested-middle}
For an ordinary edge $D<F_0$ one can choose full middles on $W$ and $W'$ with $W\subseteq W'$ of codimension at most one, as paired summands with the analogous dual inclusion. Set $a=r+16$. We may choose $W'=W_g\oplus U_0$ with $\dim U_0=a$, $W_g\Le W$ a common supported summand. In $T_{F_0}$ a pointwise stabilizer $T_{\mathrm{loc}}$ supported on the paired complement of $W_g$ has middle $\SL(U_0)$. It commutes with $S_g=\SL(W_g)$ and contains a shear moving the released vector outside the old mark, or the corresponding dual shear.
\end{lemma}

\begin{proof}
Choose a minimal paired completion of the old mark. Inside it choose a minimal one of the retained mark by Lemma~\ref{lem:chart-frames-completion}. Their ranks differ by at most one, since the ordinary size drops by one and the pairing rank drops by zero or one. Their complementary spaces give the asserted full middles $W\subseteq W'$ in both signs.

Take $U_0$ to include the possible exceptional axis of $W'$ and otherwise enough common middle axes for size $a$. There are at least $15$ axes left in $W_g$ by Definition~\ref{def:chart-boundaries-local}. The paired complement of $W_g$ is the sum of the new minimal completion and the paired block for $U_0$. Thus the pointwise stabilizer of the retained mark on that complement, extended by the identity on $W_g$, has middle $\SL(U_0)$ by Lemma~\ref{lem:chart-frames-structure}. The two groups commute since their supports are disjoint.

In the primal convention write the old space as $U'\oplus Fv$ with $U'$ retained. Take $w\in U_0\cap W$ nonzero and choose a form supported off $W_g$, killing $U'$ and $w$, with value one on $v$. This is possible since $v$ lies outside $U'+W$. Then $1+w\lambda_0$ for that form $\lambda_0$ is the required shear. The dual construction is identical after exchanging signs.
\end{proof}

\begin{lemma}\label{lem:chart-boundaries-mixed}
Suppose $D<E,F_0$ are two parent edges in Definition~\ref{def:chart-boundaries-local}, with $T_E=T_D$ and $F_0$ an ordinary release. Then $J=E\vee F_0$ has one ordinary and one moving drop above $D$, and covers both parents.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:chart-boundaries-nested-middle}. Take the canonical restrictions
\begin{equation*}
    D_g=D[S_g]=F_0[S_g],\quad E_g=E[S_g],\quad
    F_{\mathrm{loc}}=F_0[T_{\mathrm{loc}}].
\end{equation*}
The equality follows from $D=F_0[T_D]$ and nested restriction in Lemma~\ref{lem:chart-frames-restriction}. Here the common frame off $W_g$ has rank at most $r+a\Le4r+20$. By Lemma~\ref{lem:chart-boundaries-local} the kernel difference between $D_g$ and $E_g$ is one moving copy, so this is an atom over $S_g$. Indeed a strict fixed-scalar inclusion must lose a moving copy by Lemma~\ref{lem:chart-nodes-static-interval}. All grades above $D_g$ inside $J[S_g]$ are thin on $S_g$ with total moving count at most $r$, by the same comparison and restriction.

\emph{The local group fixes this atom.} The group $F_{\mathrm{loc}}$ normalizes $D_g$ and $J[S_g]$. In each case it preserves the preimage of $S_g$ in the respective group $F_0$ or $J$ since its scalar commutes with $S_g$, and therefore normalizes its perfect terminal. It preserves the family of all atoms over $D_g$ in this fixed-scalar interval.

By Lemma~\ref{lem:chart-parents-equal-interval} applied to their join, the atoms give distinct signed lines in multiplicity spaces of total dimension at most $r$. If $N$ is the number of atoms, counting lines in the full direct sum gives
\begin{equation*}
                 N\Le\frac{q^r-1}{q-1}<q^{a-1}.
\end{equation*}
The local middle $\SL(U_0)$ normally generates $T_{\mathrm{loc}}$ by Lemma~\ref{lem:chart-frames-normal-generation}. Hence Lemma~\ref{lem:chart-frames-small-permutation} makes the action of $F_{\mathrm{loc}}$ on the atoms trivial, since it is a perfect $p$-cover of $T_{\mathrm{loc}}$. In particular this group normalizes $E_g$.

\emph{The actual kernel is generated locally.} Write $H=P_J$, $A=P_E$, $B_0=P_{F_0}$ and $C=P_D$. Since $J=\langle A,F_0\rangle$, $H$ is generated by $B_0$ and all $F_0$-conjugates of $A$. Indeed the subgroup generated by these conjugates of $A$ is normalized by $F_0$, and an element of $F_0$ used in a product of scalar identity must itself have scalar identity once all the other factors are in the kernel. We claim that just the $F_{\mathrm{loc}}$-conjugates suffice together with $B_0$. By Lemma~\ref{lem:chart-lie-frattini} it suffices to check the spanning assertion on
\begin{equation*}
    Q=H/(B_0\Phi(H)).
\end{equation*}
This is a $T_{F_0}$-module thin on $\SL(W')$ by Lemma~\ref{lem:chart-parents-quotient} and Lemma~\ref{lem:chart-boundaries-local}. It is generated by the scalar translates of the image of $A$. That image as a $T_D$-module is a quotient of $A/(C\Phi(A))$, by the action of $D\Le F_0$. If nonzero it is generated by a single moving simple on $W$, by Lemma~\ref{lem:chart-parents-atom} and Lemma~\ref{lem:chart-radical-generated}. If the image is zero, so is $Q$, and the generation claim already follows.

In the restriction of $Q$ to $\SL(W)$ this simple sits inside a single moving copy on $W'$ with fixed field multiplicity column. Indeed each $W'$ copy restricts to one copy on $W$ plus static coordinates, and the intertwining statement is Lemma~\ref{lem:chart-thin-signed-maps}. The group $\SL(U_0)$ recovers all missing axes of this copy, since at most one axis was missing and $U_0\cap W$ has positive dimension. For example, in the natural case identify the natural summands with $W'\otimes_F F^e$. The simple on $W$ is $W\otimes_F Fc$ for some column $c\ne0$. Its $\SL(U_0)$-span contains $U_0\otimes_F Fc$ since this group is transitive on the nonzero vectors of $U_0$. Now $W+U_0=W'$. The same reasoning uses the dual subspaces in the dual case.

By Lemma~\ref{lem:chart-radical-cyclic} the full scalar span of this copy adds only static root evaluations. Each value is obtained already with an opposite root supported on the $U_0$ axes and the corresponding vector in the recovered copy, by realizing any prescribed field pairing. These roots are in $T_{\mathrm{loc}}$. Thus the $T_{\mathrm{loc}}$-span of the image of $A$ contains the full $T_{F_0}$-span of the original moving simple. The latter contains the image of $A$, since the $T_D$-span already does. Consequently the local span is all of $Q$, proving the claim.

\emph{The join.} The group $A$ normalizes $E_g$, as the latter is a canonical restriction inside $E$. All its local conjugates do too, by the first part. The shear of Lemma~\ref{lem:chart-boundaries-nested-middle} lifts in $F_{\mathrm{loc}}$. By Lemma~\ref{lem:chart-boundaries-product}, $B_0$ is the product of $C\Le A$ and its conjugate by that lift.

Hence the whole $H$ normalizes $E_g$. The preimage of $S_g$ in $J$ is $H E_g$ with terminal $E_g$, since the quotient by $E_g$ is a $p$-group. The common-support computation of Lemma~\ref{lem:chart-boundaries-local} now gives moving drop one. The scalar drop is the single release since $\pi J=T_{F_0}$. The total drop two proves both covering assertions.
\end{proof}
\fi

\section{The affine quotient for two ordinary releases}\label{sec:boundary-obstruction}
\ifoutline\else

Consider two ordinary parents $E_1,E_2$ of $D$ and their join $J$. Suppose that, in addition to the change in the scalar group, the rank calculation from $D$ to $J$ loses a moving copy. We shall exhibit a single affine quotient witnessing this loss. This is the obstruction in \citet[Appendix~P.6]{HJSub26}. We construct its translation map on the entire kernel of $J$ before using the common moving label of Lemma~\ref{lem:chart-sections-extend}.

Write $\mathfrak m(E_i)=(U_i,L_i)$ and $\mathfrak m(J)=(U',L')$. Recall that a displacement in the natural sign is
\begin{equation*}
     \delta_a(t)=ta-a\bmod (U'\cap\ker L'),\qquad a\in V.
\end{equation*}
For $t\in T'=T(U',L')$ this is a vector in the middle quotient $W'$. On a smaller pointwise stabilizer the parameter is determined modulo the fixed primal subspace there.

\begin{lemma}\label{lem:chart-boundaries-obstruction}
Suppose two distinct ordinary parents $E_1,E_2$ of $D$ generate $J$ in the local interval. Write $T_i=\pi E_i$, $T'=\pi J$, $H=P_J$ and use the notation for the two marks in Definition~\ref{def:chart-sections-common}. The two released marks may coincide. Assume there is a positive moving drop between $D$ and $J$. Then, up to exchanging the signs, there is an epimorphism
\begin{equation*}
    J\longrightarrow W'\rtimes T',\qquad
    W'=\ker L'/(U'\cap\ker L'),
\end{equation*}
over $T'$ with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Its restriction $h':H\to W'$ is onto.
\item Each $E_i$ maps to the graph of $\delta_{a_i}|_{T_i}$ for some $a_i\in V$, with $\delta$ as in Lemma~\ref{lem:chart-sections-displacement}.
\item We have $a_1-a_2\in U(D)$, the primal space in the mark of $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The last step with unchanged scalar.} The canonical restriction $J[T_D]$ is strictly above $D$ by Lemma~\ref{lem:chart-boundaries-local}. Take a saturated fixed-scalar chain
\begin{equation*}
    D=D_0<D_1<\cdots<D_b=J[T_D].
\end{equation*}
For each $i$ propagate the ordinary parent along this chain by taking $E_i\vee D_j$. By Lemma~\ref{lem:chart-boundaries-mixed} each resulting group is an ordinary parent above $D_j$ and each step in $j$ changes just one moving copy at the unchanged scalar $T_i$. At the end $E_i\vee D_b$ is contained in $J[T_i]$ by perfection. Both have zero moving drop to $J$ since they contain $D_b$ and the restriction from $J$ to $D_b$ has zero moving drop. Thus $E_i\vee D_b=J[T_i]$ by strict rank loss at unchanged scalar. Put
\begin{equation*}
    D^-=D_{b-1},\qquad E_i^-=E_i\vee D^-,\qquad B_i=P_{J[T_i]}.
\end{equation*}
The three vertical steps in Figure~\ref{fig:last-step} are therefore atom inclusions at unchanged scalar. The two $E_i^-$ still generate $J$ because they contain the original generators $E_i$. We have $H=B_1 B_2$ by Lemma~\ref{lem:chart-boundaries-product}, and each $B_i$ is normal in $H$.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    grp/.style={draw=Ink!52,rounded corners=2pt,minimum width=2.3cm,minimum height=.76cm},
    marked/.style={grp,draw=Accent!85,fill=Accent!7},
    tag/.style={font=\footnotesize,text=Ink,inner sep=2pt}]
    \node[marked] (d) at (0,0) {$D^-$};
    \node[marked] (top) at (0,2.05) {$J[T_D]$};
    \node[grp] (a) at (-4.95,0) {$E_1^-$};
    \node[grp] (b) at (4.95,0) {$E_2^-$};
    \node[grp] (ta) at (-4.95,2.05) {$J[T_1]$};
    \node[grp] (tb) at (4.95,2.05) {$J[T_2]$};
    \draw[gi arrow] (d) -- node[tag,below] {release 1} (a);
    \draw[gi arrow] (d) -- node[tag,below] {release 2} (b);
    \draw[gi arrow] (top) -- node[tag,above] {release 1} (ta);
    \draw[gi arrow] (top) -- node[tag,above] {release 2} (tb);
    \draw[gi arrow] (d) -- node[tag,right=2pt] {$T_D$} (top);
    \draw[gi arrow] (a) -- node[tag,right=2pt] {$T_1$} (ta);
    \draw[gi arrow] (b) -- node[tag,right=2pt] {$T_2$} (tb);
\end{tikzpicture}

    \caption{The last step in the two chains. The arrows are inclusions. Each vertical arrow keeps the indicated scalar and loses one moving copy. Each horizontal arrow releases one marked dimension. When $T_1=T_2$ the two outside groups in the top row both equal $J$.}
    \label{fig:last-step}
\end{figure}

\textup{(1)}\enspace \emph{A quotient of the kernel.} Choose $S_*$ off a minimal paired completion of the mark of $D$, with full middles as in Definition~\ref{def:chart-sections-common}. Put $P_*=P_{J[S_*]}$, normal in $H$ and contained in both $B_i$ by nested restriction. Use $+$ and $-$ as superscripts for the natural module and its dual. By Lemma~\ref{lem:chart-parents-atom} the edge from $E_i^-$ to $J[T_i]$ has a split image with translation space one signed middle simple $W_i^{\epsilon_i}$, where the radical acts trivially. It maps $E_i^-$ to the origin stabilizer. On $B_i$ the translation homomorphism is equivariant for the scalar $T_i$, since conjugation there induces the linear part in the split image. Project its values to the signed supported summand to get
\begin{equation*}
    b_i:B_i\to W_*^{\epsilon_i},
\end{equation*}
equivariant under $S_*$.

These maps are onto on $P_*$. Indeed the terminal of the preimage of $S_*$ maps onto the terminal in $W_i^{\epsilon_i}\rtimes S_*$. The latter is exactly $W_*^{\epsilon_i}\rtimes S_*$, since restriction splits the module into that moving summand and static coordinates. Nested restriction gives $J[S_*]$ for the source terminal, and taking scalar identity yields the assertion. Both maps kill the kernel of $D^-[S_*]$.

By Lemma~\ref{lem:chart-boundaries-local} the inclusion $D^-[S_*]<J[S_*]$ is an atom of relative moving count one at the same scalar. Both restrictions on $P_*$ factor through the elementary quotient by $\Phi(P_*)P_{D^-[S_*]}$. This quotient is one moving simple by Lemma~\ref{lem:chart-parents-atom} since the scalar is exactly $S_*$ and the quotient is generated by its differences under that group. Thus the signs agree, say $\epsilon$, and one map can be multiplied by a nonzero field scalar to make their restrictions identical by Lemma~\ref{lem:chart-thin-signed-maps}. Throughout these comparisons the $S_*$-action can be taken using the same lifts inside $D^-[S_*]$.

\emph{One map on the kernel.} Write $b_*$ for the common restriction to $P_*$. It is invariant under conjugation by $B_i$ because it extends to the homomorphism $b_i$ and $P_*$ is normal in $H$. Hence $b_*$ is invariant under $H=B_1 B_2$.

Choose $s\in S_*$ with $s-1$ invertible on $W_*^\epsilon$, for instance multiplication by a nonidentity element of norm one in the degree $\dim W_*$ field extension of $F$, using the dual action for the other sign. Its determinant is one, and the norm kernel has order $(q^{\dim W_*}-1)/(q-1)$. Take a lift $z\in D^-[S_*]$. Since $[z,H]\Le P_*$ by Lemma~\ref{lem:chart-frames-restriction}, we may set
\begin{equation*}
    h:H\longrightarrow W_*^\epsilon,\qquad h(x)=(s-1)^{-1}b_*([z,x]).
\end{equation*}
The identity $[z,xy]=[z,x]x[z,y]x^{-1}$ and invariance give additivity. For $x\in B_i$ we have
\begin{equation*}
              b_*([z,x])=b_i([z,x])
                   =b_i(zxz^{-1})-b_i(x)=(s-1)b_i(x).
\end{equation*}
Thus $h$ extends both maps and is uniquely determined by them, independently of $s$ and $z$. In particular it is equivariant under the common lifts of $S_*$ since the two invariant domains generate $H$, and kills both $P_{E_i^-}$.

\emph{Extending the dual map.} Set $A=(H/\Phi(H))^\vee_k$ with the contragredient action induced by conjugation, which factors through $T'$. Its subspace $A_i$ annihilating $P_{E_i^-}$ is $T_i$-invariant, using lifts in $E_i^-$. It is thin on the full middle $S_i$ with at most one moving constituent. Indeed its dual is $H/(\Phi(H)P_{E_i^-})$, an elementary factor of the interval from $H$ to $P_{E_i^-}$. The upper part to $B_i$ is static by canonical restriction, and the remaining part is the one atom above $E_i^-$. Apply Lemma~\ref{lem:chart-orbits-refinement}, Lemma~\ref{lem:chart-thin-thin-split} and prime duality.

The dual of $h$ gives a nonzero $kS_*$-module homomorphism from the signed prime dual of $W_*^\epsilon$ into $A_1\cap A_2$. Use trace to identify it with the opposite field sign. Also $A^{T'}=0$. Otherwise an invariant nonzero character of $H$ would give a nontrivial perfect central $p$-cover of $T'$ by factoring $J$ by its kernel, contrary to Proposition~\ref{thm:chart-extensions-ordinary-extensions}.

Apply Lemma~\ref{lem:chart-sections-extend} with the sign of this dual input. We obtain a $T'$-equivariant embedding of the corresponding signed middle into $A$. Dualizing gives a $T'$-equivariant epimorphism $h':H\to (W')^\epsilon$. The image of $P_{E_i^-}$ is fixed pointwise by $T_i$.
To see this, use the convention in which the dual input is primal. Under the embedding, the image of $\ker L_i$ lies in $A_i$, so all elements of $P_{E_i^-}$ annihilate it. For $t\in T_i$ and $z\in\ker L'$ the difference $tz-z$ lies in $\ker L_i$, proving invariance of those functionals on the middle quotient. The same argument applies after exchanging signs.

\textup{(2)}\enspace \emph{A split extension and the two sections.} Equivariance makes $\ker h'$ normal in $J$. In $J/\ker h'$ the image of $E_i^-$ is a perfect central $p$-cover of $T_i$, so its kernel is trivial by Proposition~\ref{thm:chart-extensions-ordinary-extensions}. The same image is already obtained from $E_i$, which covers that scalar. The whole quotient is an extension of $T'$ by one moving simple inflated from its middle. It splits by the same proposition.

Take the convention in which the translation target is primal, so the split group is $W'\rtimes T'$. The images of the $E_i$ are graphs of cocycles. By Lemma~\ref{lem:chart-sections-displacement} they have the form
\begin{equation*}
    \{(\delta_{a_i}(t),t):t\in T_i\},\qquad a_i\in V.
\end{equation*}

\textup{(3)}\enspace \emph{Agreement on the common scalar.} The two graphs contain the image of the same $D$ over $T_D$. Hence $\delta_{a_1-a_2}(t)=0$ for every $t\in T_D$. The kernel formula in Lemma~\ref{lem:chart-sections-displacement} now gives $a_1-a_2\in U(D)$.
\end{proof}
\fi

\section{When two releases have the same mark}\label{sec:boundary-distinct}
\ifoutline\else

The distinction between different marks and different subgroups is important here. In the affine quotient just constructed the two sections agree on $T_D$. If the released marks differ, this is enough to continue the sections to a single section over $T'$. If they agree, we shall use the difference of their displacement parameters to distinguish two marks in one larger space.

\begin{lemma}\label{lem:chart-boundaries-distinct}
If the two ordinary parents have different released marks, their join has two ordinary drops and no moving drop above $D$, hence covers each parent. The local dimension bound of Definition~\ref{def:chart-boundaries-local} suffices.
\end{lemma}

\begin{proof}
The mark of the scalar join is the componentwise intersection of the marks by Lemma~\ref{lem:chart-frames-join}. The ordinary size of the mark drops by two, since the two distinct equations either come from different signs or from distinct hyperplanes in the same space. In either sign the sum of the two corresponding mark spaces is the old space of that sign.

Suppose there were a positive moving drop and use Lemma~\ref{lem:chart-boundaries-obstruction} with its convention for the target sign. Then $a_1-a_2\in U(D)=U_1+U_2$. Write $a_1-a_2=u_1-u_2$ with $u_i\in U_i$. Put $a=a_1-u_1=a_2-u_2$. The two graphs lie in the single graph of $\delta_a$ on $T'$ by Lemma~\ref{lem:chart-sections-displacement}. They cannot generate the affine image with its nonzero translation group, contradicting generation of $J$. The rank assertion and the two covering assertions follow by Lemma~\ref{lem:chart-boundaries-local}.
\end{proof}

\begin{lemma}\label{lem:chart-boundaries-ordinary-pair}
Suppose the hypotheses of Definition~\ref{def:chart-boundaries-local} hold with the stronger bound $n\Ge30(r+4)+60$, as in the formal family. The join of any two distinct ordinary parents of $D$ covers both. If their released marks coincide the drop above $D$ is one ordinary and one moving. Different marks give two ordinary drops.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chart-boundaries-distinct} it remains to treat coincident marks. Write $E_1,E_2$ for the parents, $J$ for their join, $T'=T(U',L')$ for their common scalar and $H=P_J$. The two parents are incomparable. Hence each is strictly below $J$ at the same scalar, giving a positive moving drop by Lemma~\ref{lem:chart-boundaries-local}. Apply Lemma~\ref{lem:chart-boundaries-obstruction}, exchanging signs so its target is primal. The two graphs cannot coincide because together they generate the full affine quotient. With $v=a_1-a_2$ we have
\begin{equation*}
    v\in U(D)\setminus U',\qquad U(D)=U'+Fv,\qquad L(D)=L'.
\end{equation*}
Indeed the difference is in $U(D)$ and cannot be in $U'$ by Lemma~\ref{lem:chart-sections-displacement}. Hence the actual single release was in this sign.

\emph{An extra axis.} Put $V''=V\oplus Fe$ with last covector $e^\vee$. Extend forms from $V$ by zero at $e$. In $\SL(V'')$ put
\begin{equation*}
    T''=T(U',L'+Fe^\vee).
\end{equation*}
Its elements act by $g\in T'$ on $V$ and send $e$ to $e+t$ with $t\in\ker L'$. Set $X'=U'\cap\ker L'$ and define
\begin{equation*}
    T''\to W'\rtimes T',\qquad (t,g)\longmapsto (t\bmod X',g).
\end{equation*}
The map is onto with central kernel $X'$, since $T'$ fixes $X'$ pointwise. The stabilizers $T_i''$ of $e-a_i$ in $T''$ are given by $t=ga_i-a_i$ and map isomorphically to the two graphs. The stabilizer $T_0''$ of both vectors projects to exactly $T_D$, since it requires $gv=v$ as vectors in $V$.
The two vectors are independent modulo $U'$ because $v\notin U'$. Thus $T_i''$ give two distinct ordinary releases from $T_0''$ and generate $T''$ by Lemma~\ref{lem:chart-frames-join}.

\emph{The pullback retaining the old kernels.} Write $\chi$ for the epimorphism from $J$ in Lemma~\ref{lem:chart-boundaries-obstruction} and $\xi$ for the epimorphism just constructed from $T''$. Use the subgroup
\begin{equation*}
               \{(x,t)\in J\times T'':\chi(x)=\xi(t)\}.
\end{equation*} Inside this group embed each $E_i$ via its first coordinate and the unique lift of its graph to $T_i''$. The embeddings agree on $D$ since $\pi D$ fixes $v$ exactly. Denote the three copies by $\widetilde E_i,\widetilde D$ and their generated group by $\widetilde J$. Each image of a parent is perfect, so $\widetilde J$ is perfect. It projects onto both $J$ and $T''$, since its generators project onto $E_1,E_2$ on one side and onto $T_1'',T_2''$ on the other.

Its kernel over $T''$ identifies via the first projection with a subgroup $\widetilde H\Le\ker h'\Le H$. Under this identification the kernels of $\widetilde E_i,\widetilde D$ are exactly the original $P_{E_i},P_D$. Each element of $\ker h'$ lifts in $\widetilde J$ to a pair with second entry in the central subgroup $X'$. Thus $\widetilde H$ is normal in $J$ and
\begin{equation*}
    [J,\ker h']\Le\widetilde H.
\end{equation*}
Indeed for $x\in J$ and $y\in\ker h'$ choose lifts $(x,t_x),(y,t_y)$ in $\widetilde J$. Since $t_y\in X'$ is central, their commutator is $([x,y],1)$. The new scalar kernel is a $p$-group, and the interval from $\ker h'$ to $\widetilde H$ contributes only static grades.

\emph{Applying the distinct-release case.} At the bottom the new mark is
\begin{equation*}
          \bigl(U(D)+F(e-a_1),L(D)+Fe^\vee\bigr),
\end{equation*}
of ordinary size $s(D)+2$. The subgroup of $T_0''$ corresponding to a full middle of $T_D$ is a full middle of $T_0''$ up to the choice of paired coordinates.
Indeed change the last axis from $e$ to $e-a_1$. The last covector is still $e^\vee$. Extending forms in $L'$ to kill $e-a_1$ instead of $e$ changes them only by multiples of $e^\vee$, leaving the enlarged covector space unchanged. Thus $T_0''$ fixes the new axis and its dual and acts on $V$ through exactly $T_D$.

Hence the relative grades from $\widetilde H$ to $P_D$ are thin with counts bounded by the old ones. Intersect the old chain with $\widetilde H$ and compare by Lemma~\ref{lem:chart-orbits-inheritance} and Lemma~\ref{lem:chart-orbits-refinement}, using the same lifts in the copy of $D$. The new sum of ordinary size and relative movement is at most $r+2$. Since $n+1\Ge30((r+2)+1)+60$, the new interval satisfies Definition~\ref{def:chart-boundaries-local}. Each $\widetilde E_i$ is still an ordinary parent, since in that copy the full scalar restriction to $T_0''$ corresponds to the original one to $T_D$ and has terminal $\widetilde D$.

The two parents generate $\widetilde J$ by construction. By Lemma~\ref{lem:chart-boundaries-distinct} there is zero moving difference between $\widetilde H$ and $P_D$. In $H$ the part from $\ker h'$ to $\widetilde H$ is static as proved above, and the part from $H$ to $\ker h'$ contributes exactly one moving simple after restriction. Use Lemma~\ref{lem:chart-orbits-refinement} to add the counts. Thus the original join drops one ordinary and one moving unit, proving the claim.
\end{proof}
\fi

\section{A common normalizer for the boundary}\label{sec:boundary-exchange}
\ifoutline\else

From now on we use the original cover $G$ with kernel $P$ and rank bound $R$ of Definition~\ref{def:chart-nodes-rank}. We have finished the analysis of pairs. We extend it first to a chain, and then to the whole boundary.

\begin{lemma}\label{lem:chart-boundaries-exchange}
In the formal family any two distinct parents of the same node have a join covering both. For any one parent $E>D$ and any ancestor $X\Ge D$, the join $E\vee X$ is $X$ or covers $X$. In particular adjoining $b$ parents above $D$ can drop rank by at most $b$.
\end{lemma}

\begin{proof}
For two fixed-scalar edges use Lemma~\ref{lem:chart-parents-equal-interval} on their join. For the other cases use Lemma~\ref{lem:chart-boundaries-mixed} or Lemma~\ref{lem:chart-boundaries-ordinary-pair} with the join as top group, as allowed by Lemma~\ref{lem:chart-boundaries-local}. This proves the pair assertion with drop two. For the second assertion take a saturated chain $D=X_0<\cdots<X_m=X$. Suppose $E\vee X_i$ equals $X_i$ or covers it. If $E\vee X_i\Le X_{i+1}$, then $E\vee X_{i+1}=X_{i+1}$. Otherwise $E\vee X_i$ and $X_{i+1}$ are distinct parents of $X_i$. Their join $E\vee X_{i+1}$ covers $X_{i+1}$ by the first assertion. This gives the claim by induction, and Lemma~\ref{lem:chart-parents-immediate} gives the rank bound.
\end{proof}

The next proposition is the form in which we shall use this exchange property. We can choose the normal subgroup $K_0$ before the subfamily $I$. This will allow us to work in a single group when there are many products of normal subgroups to be compared.

\begin{proposition}\label{thm:chart-boundaries-boundary-chart}
Let $E_i$ be any nonempty family of parents of $D$ in the formal family, $J$ their join, $H=P_J$ and $T'=\pi J$. There is a perfect intermediate $D\Le J_0\Le J$ over $T'$ with only ordinary rank drop above $D$. Set
\begin{equation*}
    B_0=P_{J_0},\qquad K_0=B_0\Phi(H).
\end{equation*}
There is an epimorphism $J\to(H/K_0)\rtimes T'$ with kernel $K_0$ and with zero translation on $J_0$. The subgroup $K_0$ is normal in $J$, contains $P_D$ and normalizes every perfect intermediate $D\Le X\Le J$ with pointwise scalar. All moving multiplicities between $H$ and $P_D$ are realized on $H/K_0$ on a common supported middle, and
\begin{equation*}
    P_X\trianglelefteq K_0P_X\trianglelefteq H.
\end{equation*}
For any $A\Le P$ normalized by $J$ and any nonempty subfamily on $I$ with join $J_I=\langle E_i:i\in I\rangle$, we have
\begin{equation}\label{eq:boundary-commutators}
    (A\cap J_I)^{[2]}
    \ \Le\ [A\cap K_0,J_I]\
    \Le\ \prod_{i\in I}(A\cap K_0\cap E_i).
\end{equation}
Here $(A\cap J_I)^{[2]}$ denotes the second derived subgroup of $A\cap J_I$. The same $K_0$ is used for all subfamilies.
\end{proposition}

\begin{proof}
For each sign write one nonzero functional defining each hyperplane obtained by an ordinary release of that sign. From the given family choose parents whose functionals give a basis of the span in each dual space. Their join $J_0$, or $D$ for an empty choice, has scalar $T'$ by Lemma~\ref{lem:chart-frames-join}. The number selected equals the drop in ordinary size. Thus by Lemma~\ref{lem:chart-boundaries-exchange} there is no moving drop between $D$ and $J_0$. In particular $J_0[T_D]=D$ by Lemma~\ref{lem:chart-nodes-canonical-restriction}.

For every original parent $E_i$, Lemma~\ref{lem:chart-boundaries-exchange} shows that $J_0\vee E_i$ equals $J_0$ or is a parent above $J_0$. All have scalar $T'$, and they generate $J$. Apply Lemma~\ref{lem:chart-parents-equal-interval} with bottom $J_0$ to the strict ones. This gives the epimorphism, kernel and full moving multiplicities between $H$ and $B_0$.

When there are no strict ones, take the scalar map $J=J_0\to T'$ with $K_0=H$. In both cases the grades from $K_0$ to $B_0$ are static on the middle of $T'$ by Lemma~\ref{lem:chart-orbits-refinement}. Those from $B_0$ to $P_D$ are static on the middle of $T_D$ by the first paragraph.

All grades from $K_0$ to $P_D$ are static on a full middle of $T_D$, by Lemma~\ref{lem:chart-boundaries-local} for the change of support and Lemma~\ref{lem:chart-orbits-refinement}. Thus $(K_0D)^\infty=D$ by Lemma~\ref{lem:chart-orbits-inheritance} and Lemma~\ref{lem:chart-nodes-static-interval}. Indeed this terminal contains $D$, and its kernel, lying in $K_0$, contributes only static grades above $P_D$. In particular $K_0$ normalizes $D$.

For any indicated intermediate $X$, a middle of $T_D$ contains a supported group normally generating $\pi X$, by Lemma~\ref{lem:chart-frames-completion} and Lemma~\ref{lem:chart-frames-normal-generation}. Hence $X$ is generated by the $X$-conjugates of $D$. The subgroup $K_0$ normalizes every such conjugate. Indeed for $x\in X$ we have $x^{-1}K_0x=K_0\Le N_J(D)$. Thus $K_0$ normalizes $X$ and $P_X$. The second normality follows since $H/K_0$ is abelian.

Finally $A\cap J_I\Le H$ has abelian image modulo $K_0$, so its first derived subgroup lies in $A\cap K_0$. Thus the commutator of two elements of the first derived subgroup lies in $[A\cap K_0,J_I]$. Put $N=A\cap K_0$. It is normalized by $J$, and $N$ normalizes every $E_i$. Hence $N\cap E_i$ is normal in $N$ and $[N,E_i]\Le N\cap E_i$.

Their product is normal in $N$. Each $E_i$ with $i\in I$ acts trivially on $N$ modulo its own factor, so preserves the product and acts trivially modulo the product. The same is true of the generated group $J_I$, proving the second inclusion in~\eqref{eq:boundary-commutators}.
\end{proof}
\fi

\section{The number of parents in an interval}\label{sec:boundary-lines}
\ifoutline\else

We return to the counting question of \citet[Appendix~Q, (N0)]{HJSub26}. The preceding analysis of pairs gives a short route to a sharp bound. In an interval of length two any two distinct parents of the bottom node already generate the top. Consequently one affine quotient constructed for a single pair can distinguish all the other parents with the same mark.

\begin{lemma}\label{lem:chart-boundaries-line}
Let $D\Le B$ be nodes with $r(D)-r(B)=2$. At most $q+1$ parents of $D$ lie in $[D,B]$.
\end{lemma}

\begin{proof}
We may assume there are at least two parents in the interval. Any two of them generate $B$ by Lemma~\ref{lem:chart-boundaries-exchange} and strict rank loss in Lemma~\ref{lem:chart-nodes-rank-drop}. Set
\begin{equation*}
           \Delta s=s(D)-s(B),\qquad \Delta u=u(D)-u(B).
\end{equation*}
Both are nonnegative and $\Delta s+\Delta u=2$. Use the two types of parent in Lemma~\ref{lem:chart-parents-immediate}.

\textup{(1)}\enspace \emph{No ordinary drop.} If $\Delta s=0$, all the parents have unchanged scalar. By Lemma~\ref{lem:chart-parents-equal-interval} they give lines in one or the other of two multiplicity spaces of total dimension two. The number is either $2$ or $q+1$.

\textup{(2)}\enspace \emph{Two ordinary drops.} If $\Delta s=2$, then $\Delta u=0$, so all parents are ordinary. They have distinct retained marks by Lemma~\ref{lem:chart-boundaries-ordinary-pair}. Each mark is given by a hyperplane in $U(D)$ containing $U(B)$ or by a hyperplane in $L(D)$ containing $L(B)$. The dimensions of the two quotients sum to two. There are at most $q+1$ choices.

\textup{(3)}\enspace \emph{One ordinary drop.} If $\Delta s=1$, at most one parent has unchanged scalar, since two such parents could not generate $B$. All ordinary parents have scalar $T'=\pi B$ by containment of the marks. We need only consider the case where there are at least two ordinary parents. Fix two of them. Since the moving drop is one, we have the epimorphism of Lemma~\ref{lem:chart-boundaries-obstruction},
\begin{equation*}
        \chi:B\longrightarrow W'\rtimes T'.
\end{equation*}
Take its target sign as primal. The chosen parents map to graphs, so $\chi(P_D)=1$.

Now consider \emph{any} ordinary parent $E$ in the interval, keeping $\chi$ fixed. By Lemma~\ref{lem:chart-parents-immediate}, $E[T_D]=D$. Thus $[P_E,D]\Le P_D$ by Lemma~\ref{lem:chart-frames-restriction}. It follows that $\chi(P_E)$ is a translation subgroup fixed pointwise by $T_D$, since an affine element acts on translations by its linear part. This subgroup is $T'$-invariant since $E$ covers $T'$.

On a full middle of $T'$ the module $W'$ is the natural module. Thus $\chi(P_E)$ is zero or all of $W'$, even as a prime field subspace. But $T_D$ acts nontrivially on $W'$. Indeed the two scalars have a common supported special linear group acting on part of $W'$. Hence $\chi(P_E)=1$.

Consequently $\chi(E)$ is the graph of a cocycle on $T'$. By Lemma~\ref{lem:chart-sections-displacement} the cocycle is $\delta_a$ with $a$ determined modulo $U(B)$. All the graphs agree on $T_D$ since they contain $\chi(D)$. Applying the kernel statement of the same lemma on $T_D$ shows that their parameters differ by elements of $U(D)$. There are at most $|U(D)/U(B)|\Le q$ choices. Two distinct ordinary parents cannot give the same graph, since they generate $B$ and $\chi$ is onto. This bounds their number by $q$, leaving room for one parent with unchanged scalar.
\end{proof}

\begin{lemma}\label{lem:chart-boundaries-parent-count}
For $D\Le B$ of rank difference $d=r(D)-r(B)$ the number of parents of $D$ in $B$ is at most
\begin{equation*}
                    [d]_q=\frac{q^d-1}{q-1}.
\end{equation*}
\end{lemma}

\begin{proof}
Induct on $d$. The assertion for $d=0$ is immediate. Otherwise fix one parent $E$ in the interval. Each other parent $E'$ gives a parent $E\vee E'$ of $E$ by Lemma~\ref{lem:chart-boundaries-exchange}. For each such image $X$, the interval $[D,X]$ has length two. It already contains $E$, so there are at most $q$ choices of $E'$ by Lemma~\ref{lem:chart-boundaries-line}. The remaining rank difference at $E$ is $d-1$ by Lemma~\ref{lem:chart-parents-immediate}. Induction gives at most $1+q[d-1]_q=[d]_q$ parents of $D$ in all.
\end{proof}

Equality occurs for $G=B=\SL(V)$ with trivial kernel and $D=T(U,0)$ for $\dim U=d\Le R$. The parents correspond to the hyperplanes of $U$. In Chapter~\ref{ch:chains} we will see that this example attains the largest possible number of elements at each height of the interval.
\fi

\section{What the ancestor maps determine}\label{sec:chart-maps}
\ifoutline\else

We now attach maps to the nodes. Following \citet[Appendix~P.8]{HJSub26}, we use a normal subgroup $C\triangleleft G$ contained in $P$. We call maps represented by elements of $C$ \emph{homogeneous}. A \emph{name} is a node used as a label. For a map leaving the name $D$, a representative $c\in C$ specifies a coset $cD$ and hence a destination name $cDc^{-1}$. Any representative in $N_C(D)\setminus D$ fixes the name but changes the coset.

For example, let $G=(V\oplus k)\rtimes\SL(V)$ over the prime field $k$ with trivial action on the last coordinate. Let $D=\SL(V)$ and $C=V\oplus k$. Take $R\Ge1$ and $n$ in the range of Definition~\ref{def:chart-nodes-node} with $n=\dim_k V$. Then $D$ has rank one. In the coset of the translation $(v,z)$ we can read both $v$ and $z$. In the destination subgroup we can read only $v$, since the subgroup consists of
\begin{equation*}
           \bigl((v-tv,0),t\bigr),\qquad t\in\SL(V),
\end{equation*}
and $V^{\SL(V)}=0$.

\begin{definition}\label{def:chart-maps-whole-map}
For $D\in\cD$, a \emph{whole map} represented by $c\in C$ is the left coset $c(C\cap D)$ with source $D$ and destination $cDc^{-1}$. It may equivalently be recorded by the class $cD$ in $G/D$.
A reading at $D$ is a function of $c$ invariant under right multiplication by $C\cap D$. For example if $D$ fixes a point $y$, all representatives give the same image of $y$. Restricting the map to an ancestor $E\Ge D$ gives the class $c(C\cap E)$ there.

For a transport by $g\in G$ with specified scalar we likewise use $gD$ together with $\pi g$. Representatives of this class with the same scalar differ on the right by $P_D=P\cap D$. For a map $gD$ ending at $D'=g D g^{-1}$ and a map $hD'$ there, the composite is $hgD$. This convention also applies to homogeneous maps.
\end{definition}

\begin{lemma}\label{lem:chart-maps-composition}
Destinations, inverses, composites and restrictions are well-defined. Composite maps restrict to the composites of their restrictions at the corresponding transported ancestors.
\end{lemma}

\begin{proof}
A second representative of $gD$ is $gd$ with $d\in D$, and $d\in P_D$ if the scalar is specified. It gives the same destination and the same left coset at each $E\Ge D$. The inverse class is $g^{-1}D'$, unaffected since $d^{-1}g^{-1}=g^{-1}(gd^{-1}g^{-1})$. For the composite, every change $hd'$ in the second factor gives $hd' gD=hgD$. The same identities hold at the transported ancestors $gEg^{-1}$. In the homogeneous case intersect the ambiguities with $C$, which is normal in $G$.
\end{proof}

Suppose we have already specified a whole map at each strict ancestor of $D$ through a given upper node $B$. What choices can remain for the destination of $D$? We can answer this question before restricting the homogeneous maps to $C$, by first allowing the full $p$-kernel $P$.

\begin{definition}\label{def:chart-maps-movement}
Fix an upper node $B\in\cD$ and work among nodes $D\Le B$. At a fixed source and target for $B$, two representatives in $C$ giving the same cosets at all $D<E\Le B$ differ on the right by an element normalizing $B$ and belonging to every such $E$. Allow all differences in $P$ with these properties. Set
\begin{equation*}
    J_D=N_G(B)\cap\bigcap_{D<E\Le B} E,\quad Q_D=P\cap J_D,\quad U_D=Q_D\cap N_G(D),
    \quad O_D=\{xDx^{-1}:x\in Q_D\}.
\end{equation*}
The dependence on $B$ is understood. For $D<B$ the normalizer condition is redundant since $B$ occurs in the intersection. For $D=B$ there are no conditions from strict ancestors, $J_D=N_G(B)$, and the orbit is a singleton. We call $O_D$ the \emph{movement orbit} in this interval. Write $V_D=Q_D/U_D$ when the quotient is defined. These groups will also bound smaller actions on parts of the orbit.
\end{definition}

\begin{lemma}\label{lem:chart-maps-orbit}
For a fixed $B$ the sets $O_D$ partition the nodes below or equal to $B$. Within an orbit the rank, both fixed spaces and the entire list of strict ancestors through $B$ are constant. We have
\begin{equation*}
    P_D\Le U_D\triangleleft Q_D,\qquad
    \Phi(Q_D)\Le U_D.
\end{equation*}
The action of $Q_D$ on $O_D$ induces a regular action by the elementary abelian group $V_D$. In particular $P_D$ fixes every member. The group $D$ acts linearly on $V_D$ through $T_D$.

We have $V_D\ne0$ exactly when $D<B$ has just one parent in the interval and this parent has unchanged scalar. In this case $V_D$ is a single moving simple for the full middle of $T_D$ with trivial action of the radical of $T_D$. In particular $|O_D|\Le q^n$. All data, including the upper node, transport by conjugation in $G$.
\end{lemma}

\begin{proof}
Every $x\in Q_D$ normalizes $B$ and belongs to each strict ancestor inside the interval, so it conjugates each such ancestor to itself. Conjugation is a bijection of the formal family by Lemma~\ref{lem:chart-nodes-rank-drop}, giving exactly the same ancestor list at $xDx^{-1}$. It preserves rank and fixed spaces since $x\in P$. Thus $Q_{xDx^{-1}}=Q_D$, and the orbits partition the nodes. Also $D\Le J_D$ and $D$ normalizes $Q_D$, whence $P_D\Le U_D$.

At $D=B$ the assertion holds by definition. Otherwise every strict ancestor through $B$ contains a parent in this interval. If one such parent $E$ is ordinary, $Q_D\Le P_E$ normalizes $D$ by Lemma~\ref{lem:chart-parents-immediate}. If two distinct parents $E_1,E_2$ both have unchanged scalar, then
\begin{equation*}
    (E_1\cap E_2)^\infty=D.
\end{equation*}
Indeed the intersection contains $D$ and is proper in $E_1$. Thus its terminal equals $D$ by the atom condition of Lemma~\ref{lem:chart-parents-immediate}. Again $Q_D$ normalizes $D$ since it lies in the intersection.

In the remaining case there is just one parent $E$ in the interval. Every strict ancestor through $B$ contains $E$, so $J_D=E$ and $Q_D=P_E$. By Lemma~\ref{lem:chart-parents-atom} the translation homomorphism maps $P_E$ onto a single moving simple and has kernel $P_E\cap N_E(D)=U_D$. It is equivariant for $D$ with the indicated scalar action. This gives the claimed alternative and size bound. In every case $U_D$ is normal with elementary quotient. The quotient acts regularly on the orbit, since $U_D$ is the point stabilizer. In particular $P_D\Le U_D$ fixes the entire orbit. Conjugation in $G$ transports the whole definition since $P$ is normal.
\end{proof}

In the example with $V\oplus k$ the top node is $B=V\rtimes\SL(V)$. This is the unique parent of $D$. We have $Q_D=V$ and $U_D=0$. The translations in $V$ give all the different destination names, while the additional coordinate in $k$ is already determined at $B$ by the whole map there.

\begin{lemma}\label{lem:chart-maps-induced-map}
A whole map $gD$ with specified scalar induces a bijection of $O_D$ onto $O_{g D g^{-1}}$ with upper node $gBg^{-1}$. This bijection is independent of the representative with that scalar. Two homogeneous representatives with the same target for $B$ and agreeing on all strict ancestor maps through $B$ differ on the right by an element of $C\cap J_D\Le Q_D$, and give the same destination orbit. They have the same destination name exactly when this element belongs to $U_D$.

Consequently if whole maps are prescribed separately on the orbit, and for each pair $D,D'$ on it there is a common representative with the prescribed scalar and those two whole maps, any representative at $D$ with that scalar gives all prescribed destination names on $O_D$.
\end{lemma}

\begin{proof}
The bijection is conjugation. By Lemma~\ref{lem:chart-maps-orbit} the ambiguity $P_D$ fixes the entire orbit. The right difference of representatives with equal restrictions lies in every strict ancestor by Definition~\ref{def:chart-maps-whole-map}, hence in the indicated intersection. Its action on the orbit is translation by its image in $V_D$, and the kernel is $U_D$. For the last assertion compare any chosen representative with the pair representative at $D$. They differ there by $P_D$, so agree on the name of $D'$.
\end{proof}

In the applications the maps may be chosen locally. One group element operating on the names can have different representatives in the cover at different names. We state the consistency required of these choices.

\begin{definition}\label{def:chart-maps-local-action}
Let $\cH$ act on node names with scalar homomorphism $\sigma:\cH\to\SL(V)$. For each indicated name $Y$ and each $b\in\cH$, take a whole class $g_{b,Y}Y$ with $\pi(g_{b,Y})=\sigma(b)$ giving the indicated destination. We require the class of a product to be the composite in Lemma~\ref{lem:chart-maps-composition}. Thus
\begin{equation*}
       g_{ab,Y}Y=g_{a,bY}g_{b,Y}Y.
\end{equation*}
We require restriction along each indicated inclusion $Y\Le Z$ to give the assigned class $g_{b,Z} Z$. At a movement orbit require a common representative of that scalar for the maps at $D$ and each other member, one pair at a time. We call classes satisfying these requirements \emph{local transport classes}. The pair condition holds in particular for the action by a single homomorphism $\cH\to G$ over the scalar.
\end{definition}

\begin{lemma}\label{lem:chart-maps-coefficient}
Suppose $\cH$ is perfect with local transport classes, $\sigma(\cH)\Le T_D$, and $\cH$ fixes the name of $Y\Ge D$. Then every representative of the class at $Y$ lies in $Y$.

If $\cH$ preserves $O_D$ and fixes every strict ancestor name up to the given upper node, its action on that orbit is affine with linear part the action of $\sigma(b)$ on $V_D$ from Lemma~\ref{lem:chart-maps-orbit}. In particular on a supported scalar of a full frame containing the mark of $D$, of complementary dimension at least $15$, the difference module is thin with at most one moving copy.

For the hypothesis on the strict ancestors it suffices that $\cH$ preserve their set of size less than $q^{a-1}-1$, provided it is a perfect $p$-cover of a scalar normally generated by a supported $\SL_a(q)$ with $a\Ge3$. Once the individual fixations hold they persist under restrictions inside this group.
\end{lemma}

\begin{proof}
When the name $Y$ is fixed the class at $Y$ belongs to
\begin{equation*}
    (N_G(Y)\cap\pi^{-1}(\pi Y))/Y,
\end{equation*}
because $T_D\Le\pi Y$. By composition at this same name the classes form a homomorphism to that quotient. The quotient is an image of $N_G(Y)\cap P$, as one sees by dividing by an element of $Y$ above the same scalar. Perfection therefore forces the trivial class.

At $D=B$ the orbit is a singleton, so assume $D<B$. Now let $g$ represent the whole map of $b$ at $D$. By restriction and the first assertion $g\in J_D$. Choose $d\in D$ with $\pi d=\sigma(b)$ and write $g=x d$ with $x\in Q_D$. The action of this element on all the orbit names is obtained from $g$ by Lemma~\ref{lem:chart-maps-induced-map}.
With origin $D$ the point represented by $tU_D\in V_D$ is $tDt^{-1}$. Its image under $g$ is represented by
\begin{equation*}
                 (xU_D)+(dtd^{-1}U_D).
\end{equation*}
Thus the linear action of $d$ is followed by translation by $xU_D$. The linear part depends only on the prescribed scalar by Lemma~\ref{lem:chart-maps-orbit}. Each moving simple keeps its sign and multiplicity on the supported complement by Definition~\ref{def:chart-thin-thin} and Lemma~\ref{lem:chart-frames-completion}.

Finally Lemma~\ref{lem:chart-frames-small-permutation} gives the individual fixations from the size hypothesis. Subgroups inherit those fixations directly.
\end{proof}
\fi

\section{Maps in several components}\label{sec:chart-tuples}
\ifoutline\else

There are now two orders. Subgroup inclusion compares the information in two cosets in the same component. A rooted tree compares different components, with one test on each edge. In the construction of \citet[Appendix~P.9]{HJSub26}, a single tuple uses just one element per component for all its readings. It will be important to pass a whole edge test at once, including all the coordinates it compares.

We retain $G,P,C,\pi,\cD$ and $R$. Here $K_0$ is a new root condition, unrelated to Proposition~\ref{thm:chart-boundaries-boundary-chart}.

\begin{definition}\label{def:chart-tuples-tree}
Take a finite rooted tree of components with root $0$, height $j$ in edges, and edges $e:u\to v$ directed away from the root. Take subgroups $K_0\Le C$ and $L_e\Le C$, each normal in $G$. The root output is a homomorphism $d:K_0\to M$ to a finite abelian $p$-group, possibly a direct sum indexed by output positions. For each edge take an affine action of $C$ on a finite abelian $p$-group $M_e$ with linear part $m_e$ and displacement $d_e$. It must satisfy
\begin{equation*}
    d_e(ab)=d_e(a)+m_e(a)d_e(b),\qquad m_e(L_e)=1,\qquad d_e(C)\subseteq d_e(L_e).
\end{equation*}
The child value must agree with its parent modulo $L_e$ and fix zero in this affine action. The inclusion $d_e(C)\subseteq d_e(L_e)$ means that any displacement of zero can be cancelled by left multiplication from $L_e$. All coordinates of one edge test, including any permutation in its linear part, belong to this one action. The subgroup $L_e$ is attached to the whole transported family. Different selections of tested coordinates in the same family may give different displacements.

The \emph{passing tuples} form the set
\begin{equation*}
    \cT=\{(g_v)_v\in C^{\{\text{components}\}}:
       g_0\in K_0,\quad
       g_vg_u^{-1}\in L_e,\quad d_e(g_v)=0
              \text{ for every }e:u\to v\}.
\end{equation*}
They do not permute the components. The output is $d(g_0)$. A \emph{key} $(v,D)$, with $v$ a component and $D$ a node, has whole map $g_v(C\cap D)$ with the indicated component. We will also take subtrees with a root group $A\Le C$ normal in $G$ and the inherited edge tests.
\end{definition}

For trivial $m_e$, $d_e:C\to M_e$ is a homomorphism and $d_e(C)\subseteq d_e(L_e)$ is equivalent to $C=(\ker d_e)L_e$. Choose one passing value $h\in L_e g_u$. All passing choices form the coset $(L_e\cap\ker d_e)h$. For nontrivial $m_e$ the same coset formula holds with $\ker d_e$ the stabilizer of zero.

\begin{definition}\label{def:chart-tuples-transports}
A group $\cJ$ of \emph{operating transports} acting on the rooted tree has maps $a_v\in G$ for $a\in\cJ$ at each source component. We require
\begin{equation*}
    (ab)_v=a_{bv} b_v,\qquad
    \pi(a_v)=\sigma(a),\qquad
    a_v a_u^{-1}\in L_{ae}=L_e
    \quad(e:u\to v),
\end{equation*}
with the same scalar homomorphism $\sigma$ in every component. The transported tests must satisfy
\begin{equation*}
    d_{ae}(a_v g a_v^{-1})=0
          \quad\Longleftrightarrow\quad d_e(g)=0\qquad(g\in C).
\end{equation*}
The root action transports $d$ through a given action on the output, so that $d(a_0 g a_0^{-1})=a\cdot d(g)$ for $g\in K_0$. When scalar and kernel bounds are used we assume $\cJ$ is a finite $p$-cover of the indicated supported scalar. By the first formula each component map is a homomorphism on the stabilizer of its component.
\end{definition}

\begin{lemma}\label{lem:chart-tuples-tuple-group}
The passing tuples form a group $\cT$ whose root projection is onto $K_0$, and likewise on a subtree with its specified root group. On the original tree, operating transports normalize the group by
\begin{equation*}
    (a\cdot g)_{av}=a_v g_v a_v^{-1}.
\end{equation*}
If the operating group is a $p$-cover, so is the semidirect product $\cT\rtimes\cJ$ under the common scalar map.
\end{lemma}

\begin{proof}
The zero set of $d_e$ is a point stabilizer, hence a subgroup. The ratio condition equates two coordinates modulo a normal subgroup, also a group condition. The restriction of $d_e$ to $L_e$ is a homomorphism. For each parent value $g\in C$ choose $\ell\in L_e$ with $d_e(\ell)=-d_e(g)$. Then $d_e(\ell g)=0$ since the linear part of $\ell$ is trivial. Repeat down the tree, proving surjectivity. The chosen child value can serve as the parent value for each outgoing edge. This produces one tuple passing all tests simultaneously.

The formula for operating transports is a group action by the composition rule in Definition~\ref{def:chart-tuples-transports}. It preserves the root and zero tests by the hypotheses. Since $a_v,a_u$ agree modulo $L_e$, conjugating the adjacent values preserves agreement modulo that subgroup. Thus $\cT$ is normalized. It is a $p$-group as a subgroup of a product of copies of $C$. The scalar kernel of the semidirect product is therefore a $p$-group as well.
\end{proof}
\fi

\section{The predecessor in the parent component}\label{sec:boundary-pointer}
\ifoutline\else

The next construction follows \citet[Appendix~Q.2, (P1)]{HJSub26}. Take a node $D$ in a child $v$. The two edge representatives agree modulo $L_e$, so their images of $D$ are conjugate by an element of $L_e$. We seek a node above $D$ with the same image name under both.

\begin{definition}\label{def:chart-tuples-pointer}
Write $u\preceq v$ for component ancestry, allowing equality. For an incoming edge $e:u\to v$ put
\begin{equation*}
    F_e(D)=\langle\ell D\ell^{-1}:\ell\in L_e\rangle.
\end{equation*}
This is the smallest subgroup containing $D$ which is normalized by $L_e$. The key $(u,F_e(D))$ is called the pointer of $(v,D)$. Write $F_{uv}$ for the composite in order up the path from $v$ to $u$, including the identity when $u=v$.
\end{definition}

\begin{lemma}\label{lem:chart-tuples-predecessor}
The following properties hold in the formal family.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The subgroup $F_e(D)$ is a node with the same scalar as $D$ and satisfies $D\Le F_e(D)\Le L_e D$. The map $F_e$ is monotone under inclusion. If $L_e$ normalizes $D$, then it normalizes every ancestor.
\item For $D\Le B$ and $u\preceq v$,
\begin{equation*}
    F_{uv}(B)=B\vee F_{uv}(D),\qquad r(F_{uv}(D))-r(F_{uv}(B))\Le r(D)-r(B).
\end{equation*}
\item Pointers transport under passing tuples and operating transports.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The subgroup.} Each conjugate $\ell D\ell^{-1}$ is a node, and their join $F_e(D)$ is a node by Lemma~\ref{lem:chart-nodes-rank-drop}. The join is normalized by $L_e$ by construction and lies between $D$ and $L_e D$ since $L_e$ is normal in $G$. It keeps the scalar because $L_e\Le P$. Monotonicity follows from the generating sets.

For $D\Le E$ the conjugates of $D$ by $E$ generate $E$. Indeed take a minimal paired completion of the mark of $D$. It contains the mark of $E$, so its complementary scalar lies in $T_D$ and normally generates $T_E$ by Lemma~\ref{lem:chart-frames-normal-generation}. The same lemma applies to the perfect cover $E$. If $L_e$ normalizes $D$, its normality in $G$ implies that it normalizes every such conjugate and hence their join.

\textup{(2)}\enspace \emph{Relative rank.} In the case of one edge, $L_e$ normalizes $F_e(D)$ and hence $B\vee F_e(D)$ by part (1), applied with $F_e(D)$ as the lower node. Since $B\vee F_e(D)$ contains $B$, this gives $F_e(B)\Le B\vee F_e(D)$. Monotonicity gives the reverse inclusion. If two successive operations $F,H$ have this property, then
\begin{equation*}
    HF(B)=F(B)\vee HF(D)=B\vee HF(D),
\end{equation*}
where $HF$ denotes composition. Apply the property for $H$ to $F(D)\Le F(B)$ and use $HF(D)\Ge F(D)$. This proves the path formula. Take a parent chain from $D$ to $B$ and join each node with $F_{uv}(D)$. Each step stays put or remains a parent step by Lemma~\ref{lem:chart-boundaries-exchange}. Now count the unit drops by Lemma~\ref{lem:chart-parents-immediate}.

\textup{(3)}\enspace \emph{Transport.} For an edge $e:u\to v$ let $g_u,g_v$ be the component representatives of either action and $e'$ the transported edge. By Definition~\ref{def:chart-tuples-tree} and Definition~\ref{def:chart-tuples-transports} we have $L_{e'}=L_e$ and $g_vg_u^{-1}\in L_e$. Thus
\begin{equation*}
    F_{e'}(g_v D g_v^{-1})
      = g_v F_e(D) g_v^{-1}
      = g_u F_e(D) g_u^{-1}.
\end{equation*}
Normality of $L_e$ gives the first equality, and its normalization of the transported pointer gives the second.
\end{proof}

The pointer specifies a node at the preceding component. To restrict the difference between tuples we require the same actual map at this key. We give the group of allowed differences following \citet[Appendix~Q.3]{HJSub26}. It may exceed the set of differences of tuples passing all tests.

\begin{definition}\label{def:chart-tuples-loop}
At a key $(v,D)$ let $J$ be an intersection of nodes containing $D$, allowing the empty intersection $G$. Take $U=K_0$ if $v=0$ and $U=L_e$ at an incoming edge otherwise. Set
\begin{equation*}
    B_D(U;J)=U\cap J\cap N_G(D),\qquad
    W_D(U;J)=B_D(U;J)/(U\cap D).
\end{equation*}
The denominator is normal in the numerator because each element of the numerator normalizes both $U$ and $D$. The natural map to $(C\cap N_G(D))/(C\cap D)$ is injective. We take the derived series of $W_D(U;J)$ with the convention of Definition~\ref{def:chart-frames-cover}. The intersection $J$ will express requirements from several occurrences of maps in one component. It is separate from the group $J_D$ of Definition~\ref{def:chart-maps-movement}.
\end{definition}

\begin{lemma}\label{lem:chart-tuples-loop-difference}
Suppose two passing tuples $g,h$ agree in whole maps at $(v,E)$ for each $E$ in the defining list of $J$, and at the incoming pointer of $(v,D)$ if present. If the destination name at $(v,D)$ is also the same, the relative whole map represented by $h_v^{-1}g_v$ gives a well-defined element of $W_D(U;J)$.

Each prescription need only have one passing tuple realizing its whole maps jointly at $(v,D)$, at the indicated $(v,E)$ and at the incoming pointer if present. The prescribed maps determine the class.
\end{lemma}

\begin{proof}
Write $x=h^{-1}g$. The hypotheses give $x_v\in C\cap J\cap N_G(D)$. At the root $x_v\in K_0$ suffices. At a child with edge $e:u\to v$, equality of the \emph{whole} pointer maps gives $x_u\in F_e(D)\Le L_eD$ by Lemma~\ref{lem:chart-tuples-predecessor}. As $x_v x_u^{-1}\in L_e$, write $x_v=\ell d_0$ with $\ell\in L_e$ and $d_0\in C\cap D$. As $D\Le J$, removing $d_0$ leaves $\ell\in B_D(L_e;J)$.

In either case the class of $x_v$ comes from $W_D(U;J)$. It is independent of the representatives of $g_v,h_v$ by Lemma~\ref{lem:chart-maps-composition} and normality of $C\cap D$ in $C\cap N_G(D)$. Injectivity in Definition~\ref{def:chart-tuples-loop} gives the asserted independence in the smaller group.
\end{proof}

\begin{lemma}\label{lem:chart-tuples-loop-action}
Under a transport at a key, carrying $U,J$ to the corresponding subgroups at its destination by conjugation, the whole class induces an isomorphism on $W_D(U;J)$ and all its derived quotients. For a perfect group with local transport classes fixing the name $D$ at the component and with scalar in $T_D$, this action is trivial whenever defined on the fixed group. In particular it is trivial on all its abelian derived sections.
\end{lemma}

\begin{proof}
Conjugation carries the intersection, normalizer and denominator to the corresponding groups. Changing the representative by right multiplication in $D$ leaves the induced map unchanged. Indeed $D$ normalizes $J$ by containment. If $d_0\in D$ and $b\in B_D(U;J)$, then $[d_0,b]$ belongs to $D$ since $b$ normalizes $D$, and to $U$ by normality in $G$. This proves independence and compatibility with composition. By Lemma~\ref{lem:chart-maps-coefficient} representatives for the perfect group belong to $D$, so the same calculation proves triviality.
\end{proof}
\fi

\section{A simultaneous lift down a subtree}\label{sec:boundary-subtree}
\ifoutline\else

We are going to change the value at a single key while leaving some earlier values unchanged. To do so, we need a tuple in a subtree which is the identity at several specified names throughout that subtree. Merely imposing the same conditions at its root would leave the other coordinates uncontrolled.

\begin{definition}\label{def:chart-tuples-subtree}
Fix a component $v$. Retain its entire subtree with $v$ as root and height $j_v$. Use the edge tests inside it and the root subgroup $A=U^{[1]}$, where $U$ is as in Definition~\ref{def:chart-tuples-loop} at $v$. Since $U$ is normal in $G$, so is $A$. Write $\cT_v$ for the resulting group of passing tuples. For any subgroup $E\Le G$ put
\begin{equation*}
    K_E=\{g\in\cT_v:g_w\in E\ \text{at every retained component }w\}.
\end{equation*}
In particular $K_J$ imposes identity whole maps at the defining list of $J$ simultaneously in every retained component. The condition at $v$ alone would only require the root coordinate to lie in $J$. We continue to use $K_0$ for the original root condition in Definition~\ref{def:chart-tuples-tree}.
\end{definition}

\begin{lemma}\label{lem:chart-tuples-extend-identity}
Each tuple in $\cT_v$ extends by identities to $\cT$ with its \emph{entire} initial output zero.
\end{lemma}

\begin{proof}
At the original root this follows because $d$ is a homomorphism, hence kills $K_0^{[1]}$. At a proper subtree the only boundary edge entering it has parent value one. The new root value lies in $L_e^{[1]}$, which satisfies the ratio and lies in the kernel of $d_e$ since $d_e|_{L_e}$ is additive. All other outside tests are at the identity and the original root is unchanged.
\end{proof}

Here is the root projection estimate. For a subnormal subgroup of defect $a$ one can use an affine filtration of length $a+1$ to lift a sufficiently deep derived subgroup across one edge. Repeating this with a linear allowance $a+1$ per edge costs $j_v(a+1)$ derived steps. The argument of \citet[Appendix~P.9]{HJSub26} uses a logarithmic allowance per edge.

We continue the filtration past the subnormal chain by the lower central series of the subgroup itself. This makes the loss additive in the lower central index. We then take a logarithm only once for the entire subtree. We write $\operatorname{pr}_v$ for projection to the coordinate at $v$, the root of this subtree.

\begin{lemma}\label{lem:chart-tuples-root-lift}
For $D,J$ as in Definition~\ref{def:chart-tuples-loop} let $V_0=C\cap J$ and $a=2R+1$. Use $\gamma_1(X)=X$ and $\gamma_{i+1}(X)=[X,\gamma_i(X)]$. Set $\rho_v=\lceil\log(1+j_v a)\rceil$ with the logarithm to base two. Then
\begin{equation*}
    \operatorname{pr}_v K_J
      \ \supseteq\ A\cap\gamma_{1+j_v a}(V_0)
      \ \supseteq\ (A\cap J)^{[\rho_v]}.
\end{equation*}
Consequently, for every integer $b\Ge0$,
\begin{equation*}
    \operatorname{pr}_v\bigl(K_J^{[b]}\bigr)
       \ \supseteq\ (A\cap J)^{[\rho_v+b]}
       \ \supseteq\ B_D(U;J)^{[1+\rho_v+b]}.
\end{equation*}
\end{lemma}

\begin{proof}
\emph{The filtration.} Since $C\Le P$, intersecting the subnormal chain of Lemma~\ref{lem:chart-parents-defect} with $C$ gives a chain
\begin{equation*}
    C=N_0\trianglerighteq N_1\trianglerighteq\cdots
                   \trianglerighteq N_a=V_0,
\end{equation*}
of successive normal inclusions, using repetitions if necessary. In the empty intersection case take the constant chain $N_i=C$ for $0\Le i\Le a$. Continue it by $N_{a+i}=\gamma_{i+1}(V_0)$ for $i\Ge0$. For $i<a$ we have $V_0\Le N_{i+1}\triangleleft N_i$. Thus $[V_0,N_i]\Le N_{i+1}$ for all $i\Ge0$.

\emph{One edge.} Fix an edge $e$ in the subtree. Put $Z_i=d_e(L_e\cap N_i)$, an additive subgroup since $L_e$ acts by translations. For $g\in V_0$ and $x\in L_e\cap N_i$, conjugating a translation gives
\begin{equation*}
    (m_e(g)-1)d_e(x)=d_e([g,x])\in Z_{i+1}.
\end{equation*}
Here $[g,x]\in L_e\cap N_{i+1}$. Also $d_e(V_0)\subseteq Z_0$ by Definition~\ref{def:chart-tuples-tree}. Linearize the action on $Z_0\oplus\Z$ by
\begin{equation*}
    g(z,t)=(m_e(g)z+t d_e(g),t).
\end{equation*}
This is a group action by the cocycle identity. Use the filtration
\begin{equation*}
       F_0=Z_0\oplus\Z,\qquad
       F_i=Z_{i-1}\oplus0\quad(i\Ge1).
\end{equation*}
For $g\in V_0$ we have $(g-1)F_0\Le F_1$ by the two inclusions above. On $F_i$ for $i\Ge1$ the same operator is $m_e(g)-1$ on the first coordinate and zero on the second, so again $(g-1)F_i\Le F_{i+1}$. Hence for $g\in\gamma_m(V_0)$ we have $(g-1)F_i\Le F_{i+m}$ for every $i\Ge0$. Indeed for operators $x,y$ preserving the filtration in both directions,
\begin{equation*}
    [x,y]-1=\bigl((x-1)(y-1)-(y-1)(x-1)\bigr)x^{-1}y^{-1}.
\end{equation*}
Thus if $x-1$ and $y-1$ increase the filtration index by at least $h$ and $l$, respectively, the increase for $[x,y]-1$ is at least $h+l$. A fixed lower bound is preserved by products and inverses, by $xy-1=(x-1)y+(y-1)$ and $x^{-1}-1=-(x-1)x^{-1}$. Apply $g-1$ to $(0,1)$ to get $d_e(g)\in Z_{m-1}$.

Thus if $m>a$, choose $\ell\in L_e\cap N_{m-1}=L_e\cap\gamma_{m-a}(V_0)$ with $d_e(\ell)=-d_e(g)$. The child value $\ell g$ lies in $\gamma_{m-a}(V_0)$ since $g$ already lies there. It passes the entire edge since its ratio to the parent is $\ell\in L_e$ and
\begin{equation*}
                 d_e(\ell g)=d_e(\ell)+d_e(g)=0.
\end{equation*}

\emph{All levels.} Starting from the prescribed root in $A\cap\gamma_{1+j_v a}(V_0)$, choose children by this rule down to relative depth $s$ with values in $\gamma_{1+(j_v-s)a}(V_0)$. All children of the same parent use its same attained value. At depth $j_v$ the lower central index is still one. Thus all coordinates are in $V_0=C\cap J$. This proves the first inclusion, also when $j_v=0$.

\emph{Derived groups.} For $X$ put $D_i=X^{[i]}$. Then $[D_i,\gamma_t(X)]\Le\gamma_{t+2^i}(X)$ for $t\Ge1$, initially by definition.

For the step put $h=2^i$, take $x,y\in D_i$ and $z\in\gamma_t(X)$. Write $xzx^{-1}=uz$ and $yzy^{-1}=vz$, with $u,v\in D_i\cap\gamma_{t+h}(X)$ by normality and induction. Modulo $\gamma_{t+2h}(X)$, the elements $u,v$ commute with $D_i$, hence also with each other. It follows in this quotient that
\begin{equation*}
            xy z(xy)^{-1}=vu z=uv z=yx z(yx)^{-1}.
\end{equation*}
Since $yx$ permutes the image of $\gamma_t(X)$ by conjugation, this shows that $[x,y]$ centralizes that image. The commutators generate $D_{i+1}$, proving the step.

Now $D_i\Le\gamma_{2^i}(X)$ by induction, since $[D_i,D_i]\Le[D_i,\gamma_{2^i}(X)]$ whenever the inclusion holds for $i$.

Apply this with $X=A\cap J\Le V_0$. Since $2^{\rho_v}\Ge1+j_v a$, the $\rho_v$-th derived subgroup of $X$ is contained in $A\cap\gamma_{1+j_v a}(V_0)$. Projection commutes with taking derived subgroups. This gives the first of the remaining inclusions. For the last one use $B_D(U;J)^{[1]}\Le U^{[1]}\cap J=A\cap J$.
\end{proof}

For comparison, at any edge we could have taken $N=V_0^{[l]}$ as the subgroup to be preserved. Appending $N$ to the initial subnormal chain gives defect at most $a+1$. The one-edge argument with this longer chain lifts $N^{[h]}$ into $N$ for $2^h\Ge a+2$. Thus either $h=a+1$ or $h=\lceil\log(a+2)\rceil$ suffices at each edge. Repeating the estimate requires an allowance $j_v h$ at the root. Lemma~\ref{lem:chart-tuples-root-lift} instead gives the allowance $\lceil\log(1+j_v a)\rceil$.

We have obtained a lift with simultaneous restrictions through the subtree. Next we need a way of imposing different values at different parents which still agree on their common ancestors. We solve the corresponding congruences in a free group mapping onto the group of passing tuples.
\fi
\space%
\fi

\ifnum\LastChapter>39
\chapter{Simultaneous congruences in a free group}\label{ch:congruences}
\ifoutline\else
Suppose that each parent $E_i$ of $D$ has been given a word $w_i$ in a free group. We want one word at $D$ equal to each $w_i$ modulo a corresponding subgroup $M_i$. A join of two parents can tell us something about the difference $w_i^{-1}w_j$. How much information of this kind suffices?

Consider three equations in the additive group $\F_2^2$,
\begin{equation*}
       x=0,\qquad y=0,\qquad x+y=1.
\end{equation*}
Each gives a coset of a normal subgroup. Every pair of cosets meets, whereas the triple has empty intersection. The same happens for the preimages in a free group on two generators. Thus even if we work in a free group, ordinary pairwise compatibility would leave a gap in the argument.

We follow \citet[Appendices~P.2, P.9 and~P.10]{HJSub26}. The idea is to place the pair differences deep in the lower central series of certain products of normal subgroups. A bound on the height of a poset then suffices to pass from pairs to one word. We prove this last step using arrays indexed by the labels of the parents. The homotopy theory needed for the arrays reduces to elementary lifting arguments and a connectivity theorem of \citet[Theorem~7.2]{Curtis71}.

There are three estimates to keep separate. The first one is in a finite group of tuples. We filter it by requiring successively more levels to be trivial. The second one passes to a group mapping onto the tuple group. Here we use all the small lists spanning a given join at once. Finally we solve the simultaneous congruences in a free group and descend the order of the nodes. In the final application we use the images of these words. The algorithm will never have to enumerate the words or construct the arrays.
\fi

\section{Commutators of normal subgroups}\label{sec:chart-brackets}
\ifoutline\else

Use $[x,y]=xyx^{-1}y^{-1}$ and the subgroups generated by such commutators. The following identities hold for arbitrary groups, including the free groups to be used later. We recall the lower central notation and record how a bracket depends on the number of entries.

\begin{definition}\label{def:chart-brackets-series}
Set $\gamma_1(X)=X$, $\gamma_{i+1}(X)=[\gamma_i(X),X]$. Write $[N,{}_{b}X]$ for the result after $b$ successive brackets on the right with $X$, starting at $N$. The lower central terms are characteristic. Use $X^{[0]}=X$, $X^{[i+1]}=[X^{[i]},X^{[i]}]$ as in Definition~\ref{def:chart-frames-cover} also for infinite groups.
\end{definition}

\begin{lemma}\label{lem:chart-brackets-normals}
For finite lists of normal subgroups $A_i,B_j$ of a common group,
\begin{equation*}
    \bigl[\prod_i A_i,\prod_j B_j\bigr]=\prod_{i,j}[A_i,B_j].
\end{equation*}
For normal subgroups $A,B,C$ of a common group,
\begin{equation*}
    [[A,B],C]\Le [[A,C],B]\,[[B,C],A].
\end{equation*}
Consequently for $i,j\Ge1$,
\begin{equation*}
    [\gamma_i(X),\gamma_j(X)]\Le\gamma_{i+j}(X).
\end{equation*}
\end{lemma}

\begin{proof}
All the displayed products of normal factors are subgroups independent of the order. In the first formula the reverse inclusion follows by monotonicity. Modulo the product on the right all generating factors on opposite sides commute, giving the other inclusion.

For three groups take the quotient by the right side. For $a\in A$, $b\in B$, $c\in C$ write $cac^{-1}=u a$, $cbc^{-1}=v b$. Then $u\in A$ centralizes $B$ and $v\in B$ centralizes $A$. In particular they commute with one another and with $[a,b]\in A\cap B$. Therefore $[ua,vb]=uv[a,b]\,(uv)^{-1}=[a,b]$. This proves the second inclusion.

Induct on $i$ simultaneously for all $j$ in the lower central bound. The case $i=1$ is the definition. For $i>1$ use the three-group inequality on $\gamma_{i-1}(X),X,\gamma_j(X)$ and the induction bound with $j$ and $j+1$. Indeed the two factors on the right are then contained respectively in
\begin{equation*}
    [\gamma_{i+j-1}(X),X],\qquad
    [\gamma_{j+1}(X),\gamma_{i-1}(X)].
\end{equation*}
This proves the lower central bound. In particular $X^{[i]}\Le\gamma_{2^i}(X)$ by induction on $i$.
\end{proof}

Any bracketing of $N$ copies of $X$ gives a subgroup of $\gamma_N(X)$, since the counts of entries add at the last bracket. For example, $[[X,X],[X,X]]\Le\gamma_4(X)$.
\fi

\section{Factoring a tuple by its first nontrivial level}\label{sec:chart-finite}
\ifoutline\else

We pass from the group factorization of Proposition~\ref{thm:chart-boundaries-boundary-chart} to the finite tuple estimate of \citet[Appendix~P.9]{HJSub26}. Factoring each coordinate separately could violate the edge equations. Each factor must be a passing tuple using one specified subgroup at \emph{every} component.

Filter by the first level where values may differ from the identity. Each vertex test there is a normal subgroup condition. Factor each value sufficiently deep in the individual groups and extend each factor down the tree independently. The error is trivial through this level and we never need to factor the edge ratios.

First consider a single coordinate. If $N$ is normal in $Q=Q_1 Q_2$ with both $Q_i$ normal in $Q$, we may have $N\ne(N\cap Q_1)(N\cap Q_2)$. Take a diagonal in the product of two isomorphic nontrivial abelian groups. Bracketing $N$ with $Q$ remedies this particular failure and further brackets give control of the factors in their own lower central series.

\begin{lemma}\label{lem:chart-finite-colour}
Suppose $Q=Q_1\cdots Q_a$ with $a\Ge1$ and each $Q_i$ normal in $Q$. For $N\triangleleft Q$ and $v\Ge1$ put
\begin{equation*}
    b(v)=a(v-1)+1,\qquad
    N_v=\prod_{i=1}^a\bigl(N\cap\gamma_v(Q_i)\bigr).
\end{equation*}
Then $[N,{}_{b(v)}Q]\Le N_v$.
\end{lemma}

\begin{proof}
Each $\gamma_t(Q_i)$ is characteristic in $Q_i$ and therefore normal in $Q$. Expand the repeated bracket of $N$ with $Q$ using Lemma~\ref{lem:chart-brackets-normals} at each step. In each resulting left-nested bracket at least one index $i$ occurs at least $v$ times. For instance when $a=2$ and $v=3$ there are five positions for the two indices, so one of them occurs at least three times. At the first occurrence of the repeated index the bracket enters $Q_i$. At subsequent occurrences it advances by one lower central step there, and the intervening brackets preserve the current step by normality. It stays in $N$ throughout. The product of all terms is therefore inside $N_v$.
\end{proof}

\begin{lemma}\label{lem:chart-finite-edge}
Use an edge $e$ of Definition~\ref{def:chart-tuples-tree}. Let $H\Le C$ have subnormal defect at most $d$ in $C$, meaning there is a chain of at most $d$ successive normal inclusions. For $v\Ge1$ and $g\in\gamma_{d+v}(H)$ there is $\ell\in L_e\cap\gamma_v(H)$ such that $d_e(\ell g)=0$.
\end{lemma}

\begin{proof}
The one-edge filtration in Lemma~\ref{lem:chart-tuples-root-lift} needs only subnormality. Replace $V_0,a$ by $H,d$ and set $m=d+v$. With $C=N_0\trianglerighteq\cdots\trianglerighteq N_d=H$ and $N_{d+i}=\gamma_{1+i}(H)$ we obtain
\begin{equation*}
    d_e(g)\in d_e(L_e\cap N_{m-1})=d_e(L_e\cap\gamma_v(H)).
\end{equation*}
Choose a preimage $\ell$ of $-d_e(g)$ there. It acts by translation and the corrected value $\ell g$ still lies in $\gamma_v(H)$.
\end{proof}

For the factorization alone it suffices that the root subgroup $A$ be normal in $C$. In the application we take the derived subgroup specified in Definition~\ref{def:chart-tuples-subtree}. At every other vertex retain both the coset condition and the full displacement test from Definition~\ref{def:chart-tuples-tree}.

\begin{definition}\label{def:chart-finite-restriction}
Let $\cT^A$ denote the passing group of a tree of height $j$ as in Definition~\ref{def:chart-tuples-tree}, with the same edge tests and root condition $A\trianglelefteq C$. For any subgroup $H\Le C$ denote by $T(H)$ its subgroup of tuples with every coordinate in $H$.
\end{definition}

Here is the analogous difficulty for tuples. Take a tree with a root and one child and use
\begin{equation*}
      A=C=L_e=\F_p^2,\qquad d_e(x,y)=x+y.
\end{equation*}
Let $Q_1,Q_2$ be the two coordinate subgroups of $C$. The child of a passing tuple may take the value $(1,-1)$, but the child of every tuple in either $T(Q_1)$ or $T(Q_2)$ is zero. Thus even though $Q_1Q_2=C$, we need not have $T(Q_1)T(Q_2)=T(C)$.

The way to use Lemma~\ref{lem:chart-finite-colour} is to apply it at a vertex whose parent value has already been made trivial. At such a vertex the two conditions together amount to membership in one normal subgroup. We keep enough lower central depth in each new factor to extend it to all the remaining levels.

\begin{lemma}\label{lem:chart-finite-prefix}
Suppose $Q=Q_1\cdots Q_a\Le C$ with $a\Ge1$, each $Q_i\triangleleft Q$, and each $Q_i$ is subnormal in $C$ of defect at most $d$. Put $T=T(Q)$ and
\begin{equation*}
    Y=\prod_{i=1}^a T(Q_i),\qquad
    F_s=\{g\in T:g_w=1\text{ for every }w\text{ at depth less than }s\}.
\end{equation*}
Then, for $0\Le s\Le j$,
\begin{equation}\label{eq:congruences-level}
    [F_s,{}_{b(v_s)}T]\Le YF_{s+1},
    \qquad v_s=1+(j-s)d,\qquad b(v)=a(v-1)+1.
\end{equation}
In particular
\begin{equation*}
    \gamma_{h_j}(T)\ \Le\ Y,\qquad
    h_j=1+\sum_{s=0}^j b(v_s).
\end{equation*}
\end{lemma}

\begin{proof}
Each $F_s$ is normal in $T$ as the kernel of restriction to the levels of depth less than $s$. Each $T(Q_i)$ is normal in $T$ by coordinatewise conjugation, so $Y$ is a normal subgroup as well. At a vertex $w$ of depth $s$ the projection of $F_s$ lies in
\begin{equation*}
    N_w=\begin{cases}
    A\cap Q & \text{at the root},\\
    L_e\cap Q\cap\ker d_e & \text{at an incoming edge }e.
    \end{cases}
\end{equation*}
In the second case the parent value is one. These groups are normal in $Q$ since $A,L_e$ are normal in $C$ and $d_e(x\ell x^{-1})=m_e(x)d_e(\ell)$ for $x\in C$, $\ell\in L_e$. There may be further restrictions from the levels below $w$.

For $g\in[F_s,{}_{b(v_s)}T]$ apply Lemma~\ref{lem:chart-finite-colour} to each projection. Indeed projection to $w$ takes this bracket into $[N_w,{}_{b(v_s)}Q]$, so we can write
\begin{equation*}
    g_w=g_{w,1}\cdots g_{w,a},\qquad
    g_{w,i}\in N_w\cap\gamma_{v_s}(Q_i).
\end{equation*}
For a fixed $i$ use all these values at depth $s$, with identity at every smaller depth. The tests through level $s$ hold by the definition of $N_w$. At depth $r\Ge s$ each value in $\gamma_{v_r}(Q_i)$ can be extended over every outgoing edge with child in $\gamma_{v_{r+1}}(Q_i)$ by Lemma~\ref{lem:chart-finite-edge}, since $v_r=d+v_{r+1}$ for $r<j$. No two vertices at level $s$ have a common descendant. Thus we obtain one full passing tuple in $T(Q_i)$ for each $i$, even if the tree has leaves at several levels.

Multiplying the tuples in order gives a member of $Y$ agreeing with $g$ through depth $s$. Their difference belongs to $F_{s+1}$. This proves~\eqref{eq:congruences-level} using only full tuples. In $T/Y$ the image of $F_s$ is taken into the image of $F_{s+1}$ by $b(v_s)$ successive brackets with $T/Y$. Since $F_0=T$ and $F_{j+1}=1$, the conclusion follows.
\end{proof}

For height two the three successive costs in brackets are $2ad+1$, $ad+1$ and $1$. The first factors can be continued across two more edges, the second across one, and the third are already at the leaves. The resulting bound is $\gamma_{3ad+4}(T)\Le Y$. In particular no factorization chosen at the first level has to realize a prescribed product two levels farther down.

We now return to the parents of $D$. It is essential that the subgroups $B_i$ in the following proposition be chosen once for all subsets of parents. In particular two different ways of expressing the same join must use the same group for any parent they have in common.

\begin{proposition}\label{thm:chart-finite-finite-supply}
Use the passing tree of Definition~\ref{def:chart-finite-restriction}, including the choice in Definition~\ref{def:chart-tuples-subtree} as a special case. For every $E\Le G$ write $K_E=T(C\cap E)$. Fix a node $D$ with nonempty full parent list $(E_i)_{i\in I}$. There is one subgroup $S_D^0\Le\cT^A$ and, for all $i\in I$, subgroups $B_i\triangleleft S_D^0$ with $B_i\Le K_{E_i}$ such that the following holds. For every nonempty $I_0\subseteq I$ of size at most $m=R+1$, put $J_{I_0}=\bigvee_{i\in I_0}E_i$. Then
\begin{equation}\label{eq:congruences-finite}
    \gamma_\eta\bigl((K_{J_{I_0}})^{[2]}\bigr)
          \ \Le\ \prod_{i\in I_0} B_i,\qquad
    \eta= j+2 + m(2R+1)j(j+1)/2.
\end{equation}
In particular the same integer works for every boundary and every smaller height, and is polynomial in $R+j+1$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{thm:chart-boundaries-boundary-chart} to the join $J$ of the entire parent list. Denote its normal subgroup by $K^\circ$ to distinguish it from tuple restrictions. Put
\begin{equation*}
    N=C\cap K^\circ,\qquad Q_i=N\cap E_i,\qquad
    S_D^0=T(N),\qquad B_i=T(Q_i).
\end{equation*}
The groups $Q_i$ are normal in $N$ since $K^\circ$ normalizes each $E_i$. Thus $B_i$ is normal in $S_D^0$ by coordinatewise conjugation and satisfies the required containment. Also
\begin{equation*}
    Q_i\triangleleft N\triangleleft C\cap P_J,
\end{equation*}
and $C\cap P_J$ has defect at most $2r(J)+1$ in $C$ by the proof of Lemma~\ref{lem:chart-parents-defect}. A saturated chain from $J$ to $G^\infty$ has $r(J)$ parent edges, each costing at most two normal steps, plus one normal step to $C$ after intersection. Since $D<J$ we have $r(J)\Le R-1$ by Lemma~\ref{lem:chart-nodes-rank-drop}. Thus $Q_i$ has defect at most $d=2R+1$ in $C$.

For the indicated sublist put $Q=\prod_{i\in I_0}Q_i$. Each factor is normal in $Q$. Every coordinate of the second derived subgroup of $K_{J_{I_0}}$ lies in $(C\cap J_{I_0})^{[2]}$, which is contained in $Q$ by~\eqref{eq:boundary-commutators} with $A=C$ there. This substitution is allowed since $C$ is normal in $G$. The entire subgroup therefore lies in $T(Q)$, with all its original tuple tests. Apply Lemma~\ref{lem:chart-finite-prefix} with $a=|I_0|$ and the preceding $d$. We have
\begin{equation*}
 h_j=1+\sum_{s=0}^j\bigl(a(j-s)d+1\bigr)
     =j+2+ad\,j(j+1)/2\Le\eta.
\end{equation*}
The lower central series is decreasing, so this uniform choice proves the proposition.
\end{proof}
\fi

\section{The order of the joins}\label{sec:chart-gauge}
\ifoutline\else

The estimate of Proposition~\ref{thm:chart-finite-finite-supply} controls each small subfamily of parents separately. To extend words down the node order we need a simultaneous bound for all parents used at this node. The bound will depend on the rank difference up to a node containing those parents. We prove the commutator estimate of \citet[Appendix~P.2]{HJSub26} in a group mapping onto the \emph{entire} passing tuple group.

The families below are organized by which parents they span. At one rank step we use all families spanning a prescribed nonempty set of labels. In particular we can treat the join of a pair directly. To control the cost of repeating these steps we count leaves in bracket trees of a fixed height. All logarithms are binary.

\begin{definition}\label{def:chart-gauge-flat}
Fix a node $D$ and a nonempty list of distinct parents $(E_i)_{i\in I}$. Require a node $B$ containing them with $r(D)-r(B)\Le t$, for some positive integer $t$. The list need not exhaust the parents below $B$. For nonempty $A\subseteq I$ put $J_A=\bigvee_{i\in A}E_i$ and
\begin{equation*}
    \operatorname{cl}(A)=\{i\in I:E_i\Le J_A\},\qquad
    \operatorname{cl}(\varnothing)=\varnothing.
\end{equation*}
A flat is a closed set. The height of the nonempty flats is the largest number of strict inclusions in a chain of such flats. A sublist spans a label $i$ if $i$ lies in its closure. The following statements also use $M=|I|$ and $m=R+1$.
\end{definition}

\begin{lemma}\label{lem:chart-gauge-flat}
The operation $\operatorname{cl}$ is extensive, monotone and idempotent. Singletons are flats. Every nonempty set has a subset of at most $m$ elements with the same closure, and the height is at most $t-1$. Furthermore $M<q^t$.
\end{lemma}

\begin{proof}
Joining all parents contained in $J_A$ leaves that join unchanged, giving idempotence. Extensivity and monotonicity are immediate. Distinct parents cannot contain one another.

For a nonempty set take one parent and then include another whenever the join strictly increases. Each step, including the first one from $D$, decreases rank by at least one by Lemma~\ref{lem:chart-nodes-rank-drop}. Thus even $R$ parents suffice to give the same join. Strict inclusion of nonempty flats implies strict enlargement of the join. Every such join lies in $(D,B]$, proving the height bound. Finally by Lemma~\ref{lem:chart-boundaries-parent-count},
\begin{equation*}
            M\Le[t]_q=\frac{q^t-1}{q-1}<q^t.
\end{equation*}
This proves all the assertions.
\end{proof}

For example let $G=\SL(V)$, without any kernel, and take $D$ with a two-dimensional primal mark and zero dual mark. Set $B=G$ and take all the parents. They correspond to the $q+1$ lines in the mark of $D$. Two distinct lines have zero intersection, so any two labels span every label. The nonempty flats are the singletons and $I$ itself. Their height is one, independently of $q$.

We will use both estimates of Lemma~\ref{lem:chart-gauge-flat}. The number of parents bounds the number of successive brackets in one group calculation. The height bounds the dimension of the simplices which we need to fill.
\fi

\section{The height and the number of leaves of a bracket}\label{sec:congruences-tree}
\ifoutline\else

We seek a sequence of subgroups between $X$ and a derived subgroup $X^{[b]}$ for which an estimate like Proposition~\ref{thm:chart-finite-finite-supply} can be iterated. A lower central bound counts entries in a bracket. A derived bound concerns the number of levels at which both branches have enough entries. We keep track of both quantities.

The trees in this section describe brackets only. We denote one by $\mathsf T$, reserving $T(H)$ for the passing tuples of Definition~\ref{def:chart-finite-restriction}.

\begin{definition}\label{def:chart-gauge-tree}
A finite full binary tree has one leaf or two full binary subtrees at its root. Its height counts edges on the longest root-to-leaf path. For any group $X$ assign $X$ at each leaf, and at each other vertex the commutator subgroup of the two child groups. Denote the group at the root by $\mathsf T(X)$ for the tree $\mathsf T$. For positive integers $b,N$ let
\begin{equation*}
    D_N^b(X)=
    \bigl\langle\mathsf T(X):
     \mathsf T\text{ has height at most }b\text{ and at least }N\text{ leaves}
    \bigr\rangle.
\end{equation*}
This is the trivial group if there is no such tree. The full binary tree with every leaf at depth $b$ gives $X^{[b]}$ and has $2^b$ leaves. The left-nested bracket for $\gamma_N(X)$ has $N$ leaves and height $N-1$. We will need the operation $W_\eta(X)=\gamma_\eta(X^{[2]})$ appearing in Proposition~\ref{thm:chart-finite-finite-supply}.
\end{definition}

Pruning has a group-theoretic meaning. Deleting a leaf and contracting its parent to its surviving child gives a tree with a possibly larger group. For instance if one keeps the first and last entries of $[[X,X],[X,X]]$ the new group is $[X,X]$. We shall also keep several disjoint subtrees of a large tree. We prune to their union of leaves and contract each retained subtree to a single leaf to obtain the \emph{upper tree}. The original groups of the retained subtrees can then be substituted at these new leaves.

\begin{lemma}\label{lem:chart-gauge-commutator-tree}
The operations $D_N^b$ are characteristic, monotone for subgroup inclusions, decreasing in $N$, and commute with epimorphisms. The following estimates hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A tree on $X$ with height at most $b$ and at least $(b+2)u s$ leaves contains at least $s$ disjoint rooted subtrees with at least $u$ leaves each, for $u,s\Ge1$. Its group is contained in the group on the compressed upper tree of these $s$ subtrees with their bracket groups substituted at the leaves.
\item Put $u_0=\eta(b+2)^2$. Then $D_{u_0}^b(X)\Le W_\eta(X)$.
\item If $A_1,\ldots,A_a$ are normal in a common group with $a\Ge1$, then
\begin{equation*}
    D_{aN}^b(A_1\cdots A_a)\ \Le\ \prod_{i=1}^a D_N^b(A_i).
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
The formal properties follow by induction on trees and taking generated groups. Discarding a branch and suppressing its unary vertex gives a containing bracket group, because the group on the surviving branch is characteristic in $X$ and $[H,X]\Le H$ for $H\triangleleft X$. With both branches retained use monotonicity. Thus pruning to any nonempty subset of leaves enlarges the bounding group.

\textup{(1)}\enspace \emph{Packing subtrees.} By a rooted subtree here we mean a vertex with all its descendants. Take the inclusion-minimal rooted subtrees of weight at least $u$, where weight counts leaves. They are disjoint and each has fewer than $2u$ leaves. For $u=1$ they are the individual leaves. If there are $t>0$ such subtrees, every remaining leaf lies in a branch off the union of their paths to the root. There are at most $tb$ such branches, since each path has at most $b$ steps. Each branch has weight less than $u$ since otherwise it would contain a further minimal subtree. The total is at most $t(b+2)u$. This proves the first count, and the containing group is obtained by pruning to all leaves of the selected subtrees and then compressing them.

\textup{(2)}\enspace \emph{Forcing two derived steps in each subtree.} A tree of height at most $b$ with at least $b+2$ leaves has a vertex with both children nonleaves. Otherwise all nonleaves form a single path, giving at most $b+1$ leaves. At such a vertex the group is contained in $X^{[2]}$, and it stays there up to the root by normality. Pack $\eta$ of these subtrees using the first count with $u=b+2$. Their compressed upper tree gives a group in $\gamma_\eta(X^{[2]})$ by Lemma~\ref{lem:chart-brackets-normals}. This proves the second assertion. All pruning here took place inside $X$ before any substitution in another group.

\textup{(3)}\enspace \emph{Expansion over normal factors.} Expand the tree on the product using Lemma~\ref{lem:chart-brackets-normals} at every fork. Each mixed bracket has leaves labeled by the $A_i$. Some label occurs at least $N$ times. Keep just that label. Its bracket groups are normal in the common group, so the same pruning argument bounds the mixed bracket by the pruned group on that one factor. The product of the resulting $D_N^b(A_i)$ is a subgroup by normality, giving the inclusion.
\end{proof}
\fi

\section{One estimate per rank}\label{sec:congruences-stage}
\ifoutline\else

At each rank we have to pass through a product of at most $m$ normal subgroups and apply the lower central operation $\gamma_\ell$ twice. For the product, first obtain a subtree giving $W_\eta$ at each leaf of the upper tree. We want to retain at least $N_s$ leaves with one common label after the expansion over the product. This explains the factor $m u_0$ below. We also pay $b+2$ for packing the subtrees. Each use of $\gamma_\ell$ costs a further factor of $(b+2)\ell$.

Fix the same height $b$ for all the trees. At the end we need the threshold $N_\tau$ to be at most $2^b$. This is why $b$ occurs in the estimates both inside and outside a logarithm.

\begin{definition}\label{def:chart-gauge-stage}
Take integers $m\Ge2$, $\eta,\tau\Ge1$ and a power of two $\ell\Ge2$. Let
\begin{equation}\label{eq:congruences-stage}
    \begin{gathered}
        A_*=1+\lceil\log(\ell m\eta)\rceil+\lceil\log(\tau+2)\rceil,\quad b=64\tau A_*,\quad u_0=\eta(b+2)^2,\\
        N_0=1,\quad N'_s=(b+2)m u_0 N_s,\quad N_{s+1}=((b+2)\ell)^2 N'_s.
    \end{gathered}
\end{equation}
For $0\Le s\Le\tau$ put $\Psi_s(X)=D_{N_s}^b(X)$, and for $0\Le s<\tau$ put $Y_s(X)=D_{N'_s}^b(X)$. The intermediate threshold $N'_s$ is for factoring a product of at most $m$ normal subgroups. The threshold $N_{s+1}$ allows two successive applications of $\gamma_\ell$.
\end{definition}

\begin{lemma}\label{lem:chart-gauge-stage}
The $\Psi_s(X)$ decrease in $s$ from $\Psi_0(X)=X$, and $X^{[b]}\Le\Psi_\tau(X)$. For $0\Le s<\tau$ we have
\begin{equation*}
    \Psi_{s+1}(X)\Le\gamma_\ell\bigl(\gamma_\ell(Y_s(X))\bigr).
\end{equation*}
At the same stage suppose $W_\eta(X)\Le A_1\cdots A_a$ for $1\Le a\Le m$, where the $A_i$ are normal subgroups of one group. In a common ambient group, $X$ need not normalize the group containing the $A_i$. Then
\begin{equation*}
    Y_s(X)\Le \prod_{i=1}^a \Psi_s(A_i).
\end{equation*}
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:chart-gauge-commutator-tree}. For any $N\Ge1$ we have
\begin{equation*}
    D_{(b+2)\ell N}^b(X)\Le\gamma_\ell(D_N^b(X)).
\end{equation*}
Indeed pack $\ell$ subtrees of threshold $N$. Substituting their groups into the upper tree gives the inclusion by Lemma~\ref{lem:chart-brackets-normals}. Apply the inclusion twice, first with $N=(b+2)\ell N'_s$ and then with $N=N'_s$.

For the product estimate pack $mN_s$ subtrees of threshold $u_0$. Each group lies in $W_\eta(X)$, thus in the given product. Substitute that product in the upper tree after pruning in $X$. Once we have made this substitution we have discarded all unselected branches. This order of operations is important because we have imposed no normalization condition on $X$ relative to the product. The upper tree still has height at most $b$ and has at least $aN_s$ leaves, so the third part of Lemma~\ref{lem:chart-gauge-commutator-tree} gives the desired product.

The thresholds increase, and $N_0=1$ allows a single leaf. We have
\begin{equation*}
    N_\tau=\bigl(\ell^2 m\eta (b+2)^5\bigr)^\tau,\qquad
    \log(b+2)\Le 7+\log\tau+\log A_*\Le7+2A_*.
\end{equation*}
Since $\log(\ell^2m\eta)\Le2A_*$, it follows that $\log N_\tau\Le\tau(12A_*+35)\Le b$. The tree with all leaves at depth $b$ in Definition~\ref{def:chart-gauge-tree} has $2^b$ leaves and bracket group $X^{[b]}$, proving the remaining claim.
\end{proof}
\fi

\section{Normal subgroups attached to closed sets}\label{sec:congruences-sectors}
\ifoutline\else

The subgroups that occur in the finite estimate are indexed by parent labels. We want to index the next estimate by the join of the parents used. If several different sets of labels give the same join, we need to use their product estimates simultaneously. We now give a construction with this property.

\begin{definition}\label{def:chart-gauge-sectors}
Given a group $S$ with normal subgroups $M_i$ for $i\in I$, define for each proper flat $F$ including the empty flat
\begin{equation*}
    R_F=\bigcap_{i\notin F}M_i,\qquad
    V_i=\prod_{F:\,i\notin F}R_F,\qquad
    L_C=\prod_{F:\,C\not\subseteq F}R_F,
\end{equation*}
for nonempty flats $C$. These products are of normal subgroups in $S$. In particular $V_i\Le M_i$ and for nonempty $J\subseteq I$,
\begin{equation*}
    L_{\operatorname{cl}(J)}=\prod_{i\in J}V_i.
\end{equation*}
Indeed $J\subseteq F$ is equivalent to $\operatorname{cl}(J)\subseteq F$ for a flat $F$. We will use the individual normal subgroups $R_F$ as well as the displayed product identity.
\end{definition}

For the example with the lines of a plane take $q=2$. Choose $S=\F_2^2$ and let $M_1,M_2,M_3$ be its three lines. For any two distinct labels the product of the corresponding subgroups is $S$. Nevertheless $L_I$ is trivial. Indeed each proper flat misses at least two labels, and the intersection of their two lines is zero. Thus even containment in the product for \emph{every} set spanning $I$ need not imply containment in $L_I$. The next lemma gives such an implication after taking enough commutators.

\begin{lemma}\label{lem:chart-gauge-all-spans}
Fix $\varnothing\ne H\subseteq I$. Let $Y\Le S$ satisfy $Y\Le\prod_{i\in A}M_i$ whenever $|A|\Le m$ and $H\subseteq\operatorname{cl}(A)$. Then
\begin{equation*}
    \gamma_{M+1}(Y)\Le L_{\operatorname{cl}(H)}=\prod_{i\in H}V_i.
\end{equation*}
\end{lemma}

\begin{proof}
Replace $Y$ by its normal closure in $S$. This preserves all assumed inclusions, since each product on the right is normal, and can only enlarge the lower central subgroup to be bounded. Put $Z_U=\bigcap_{i\in U}M_i$, with $Z_\varnothing=S$. Begin with the bound $Y\Le Z_\varnothing$. When bounding a further commutator with $Y$, treat each current normal factor $Z_U$ separately using Lemma~\ref{lem:chart-brackets-normals}.

If $H\not\subseteq\operatorname{cl}(I\setminus U)$, the flat $F=\operatorname{cl}(I\setminus U)$ omits some member of $H$ and contains $I\setminus U$. Thus $Z_U\Le R_F\Le L_{\operatorname{cl}(H)}$, which remains a bound after any further brackets. Otherwise choose $A\subseteq I\setminus U$ of size at most $m$ with $H\subseteq\operatorname{cl}(A)$ by Lemma~\ref{lem:chart-gauge-flat}. Then
\begin{equation*}
    [Z_U,Y]\Le \prod_{i\in A}[Z_U,M_i]\Le\prod_{i\in A}Z_{U\cup\{i\}}.
\end{equation*}
Each unfinished factor therefore increases $|U|$ at every step. After $M$ brackets even $U=I$ belongs to the finished case since the empty set is closed. More explicitly, after $k$ brackets we have
\begin{equation*}
    \gamma_{k+1}(Y)
     \Le L_{\operatorname{cl}(H)}
      \prod_{\substack{|U|=k\\ H\subseteq\operatorname{cl}(I\setminus U)}} Z_U.
\end{equation*}
At $k=M$ the product is empty, proving the assertion.
\end{proof}

We can now specialize the parameters uniformly over all the nodes. The integer $\ell$ has two uses. It must exceed the number of labels for Lemma~\ref{lem:chart-gauge-all-spans}. Its logarithm must also exceed the height of the nonempty flats for the filling argument below. Both conditions follow from the same choice.

\begin{definition}\label{def:chart-gauge-parameters}
For the whole formal rank cap $R$, tree height bound $j$, and parameter $t$ of Definition~\ref{def:chart-gauge-flat}, take
\begin{equation*}
    m=R+1,\quad \tau=R,\quad \eta=j+2 + m(2R+1)j(j+1)/2,\quad \ell=2^{\lceil t\log q\rceil}.
\end{equation*}
Use these same numbers in Definition~\ref{def:chart-gauge-stage} at every node. By Lemma~\ref{lem:chart-gauge-flat}, $\ell\Ge q^t\Ge M+1$ and $\log\ell\Ge t\Ge h+1$ for the height $h$ of the nonempty flats of any list satisfying Definition~\ref{def:chart-gauge-flat} with this $t$. The resulting integer $b$ satisfies
\begin{equation}\label{eq:congruences-height}
    b=O\bigl((R+1)\bigl((t+1)\log(2q)+\log(2+R+j)\bigr)\bigr).
\end{equation}
Indeed $\log\ell\Le t\log q+1$, while $\eta$ is bounded by a fixed polynomial in $R+j+1$. Substitute in Definition~\ref{def:chart-gauge-stage}.
\end{definition}

In the next proposition $\theta$ can be any surjection. Freeness is needed only for the subsequent step. We work in the preimages because a lifting of elements separately would give no control over the differences of the lifted elements.

\begin{proposition}\label{thm:chart-gauge-gauge}
Take any surjection $\theta:\cF\to\cT^A$ onto the passing group of Definition~\ref{def:chart-finite-restriction}. For any subgroup in the latter group use a tilde for its full preimage under this same map. Take a list as in Definition~\ref{def:chart-gauge-flat} with Definition~\ref{def:chart-gauge-parameters}. Use $S_D^0,B_i,K_E$ of Proposition~\ref{thm:chart-finite-finite-supply} from the full list at $D$, retaining just the indicated $B_i$. Thus the subscript $i$ is a label of a chosen parent. For $0\Le s<\tau$ take
\begin{equation*}
    S=\widetilde S_D^0,\qquad M_i=\Psi_s(\widetilde B_i),
\end{equation*}
and form the normal subgroups of Definition~\ref{def:chart-gauge-sectors} inside $S$. Then $M_i\triangleleft S$ and $M_i\Le\Psi_s(\widetilde K_{E_i})$. For every $\varnothing\ne H\subseteq I$,
\begin{equation*}
    \Psi_{s+1}(\widetilde K_{J_H})
          \Le\gamma_\ell(L_{\operatorname{cl}(H)})
          =\gamma_\ell\bigl(\prod_{i\in H}V_i\bigr).
\end{equation*}
\end{proposition}

\begin{proof}
The finite bound holds for every nonempty sublist of at most $m$ chosen parents, since it held for every such sublist of the full boundary. Its join in the chart is unchanged. We use closures, flats and products indexed only by the chosen parents. Normality follows from normality of the original $B_i$ in $S_D^0$, full preimages and the characteristic operations of Lemma~\ref{lem:chart-gauge-commutator-tree}. Monotonicity gives the containment in $\Psi_s(\widetilde K_{E_i})$.

For every nonempty $A_0\subseteq I$ of size at most $m$, the finite bound~\eqref{eq:congruences-finite} gives
\begin{equation*}
    W_\eta(\widetilde K_{J_{A_0}})\Le\prod_{i\in A_0}\widetilde B_i.
\end{equation*}
Indeed its image is in the finite product by Proposition~\ref{thm:chart-finite-finite-supply}, and the kernel of $\theta$ belongs to each displayed factor. This uses only the image of the lower central and derived operations, without identifying them with full preimages.

Fix $H$ as in the assertion. For every such $A_0$ spanning all of $H$ we have $J_H\Le J_{A_0}$. By Lemma~\ref{lem:chart-gauge-stage},
\begin{equation*}
    Y=Y_s(\widetilde K_{J_H})\Le Y_s(\widetilde K_{J_{A_0}})
             \Le\prod_{i\in A_0} M_i.
\end{equation*}
There is at least one such $A_0$ by Lemma~\ref{lem:chart-gauge-flat}, so $Y\Le S$. All these inclusions hold for the same $Y$. Apply Lemma~\ref{lem:chart-gauge-all-spans} and $\ell\Ge M+1$ to obtain $\gamma_\ell(Y)\Le L_{\operatorname{cl}(H)}$. The two lower central operations in Lemma~\ref{lem:chart-gauge-stage} now give
\begin{equation*}
    \Psi_{s+1}(\widetilde K_{J_H})
    \Le\gamma_\ell(\gamma_\ell(Y))
    \Le\gamma_\ell(L_{\operatorname{cl}(H)}).
\end{equation*}
The equality in the statement follows from the product identity of Definition~\ref{def:chart-gauge-sectors}.
\end{proof}

In particular, for two distinct parents we have
\begin{equation}\label{eq:congruences-pair}
    \Psi_{s+1}(\widetilde K_{E_i\vee E_j})\Le\gamma_\ell(V_i V_j).
\end{equation}
In \citet[Appendix~P.2]{HJSub26} one first uses the sets spanning a single label, then factors through the two labels of the pair in a second stage. Here we took $H=\{i,j\}$ in a statement for an arbitrary set. This saves one product factorization per rank. The two lower central operations contribute the factor $((b+2)\ell)^2$ in the formula for $N_{s+1}$ in~\eqref{eq:congruences-stage}. The important dependence on $t$ comes from using only the parents in the prescribed interval.
\fi

\section{Why use a free group?}\label{sec:chart-simplicial}
\ifoutline\else

Suppose the differences of the representatives are in the right side of~\eqref{eq:congruences-pair}. Even with this extra information, one cannot conclude the existence of a common representative from these conditions in an arbitrary finite group. We give the example of \citet[Appendix~P.2]{HJSub26}.

Let $I=\{1,2,3\}$ with every set closed. This order occurs, for example, for three chosen parents obtained by deleting the three coordinate vectors in turn from a primal mark of dimension three, with trivial dual mark and trivial kernel. Each join retains exactly the other coordinate vectors. The height of the nonempty flats is two.

Fix $r\Ge2$ as large as desired and take three copies $A_i$ of the upper unitriangular group of dimension $r+1$ over $\F_p$. In copy $i$ write $z_i$ for the element with a single extra one at position $(1,r+1)$. This element is central, has order $p$ and lies in $\gamma_r(A_i)$. For the last assertion successively bracket the elementary additions on the first superdiagonal. The matrix identity for $a<b<c$ is
\begin{equation*}
       [1+e_{ab},1+e_{bc}]=1+e_{ac}.
\end{equation*}
Put
\begin{equation*}
       S=(A_1\times A_2\times A_3)/\langle(z_1,z_2,z_3)\rangle.
\end{equation*}
Write $M_i$ for the image of the $i$-th factor and $\bar z_i$ for the image of its corner element. Any two factors still embed as a direct product since the subgroup divided out meets their product trivially. Also $V_i=M_i$ since the complement of each singleton is closed.

Take $s_1=s_2=1$ and $s_3=\bar z_1$. The differences satisfy
\begin{equation*}
        s_i^{-1}s_j\in\gamma_r(V_i V_j)
                   \qquad (i,j\in I).
\end{equation*}
Indeed $\bar z_1$ lies in $\gamma_r(V_1)$ and equals $(\bar z_2\bar z_3)^{-1}$. Yet a common element of the three cosets $s_i M_i$ would belong to $M_1\cap M_2=1$, and $\bar z_1\notin M_3$.

We shall prove the conclusion for a free $S$. We need to fill compatible families of words and read a common representative from each family. We introduce notation for both constructions.
\fi

\section{Filling a simplex}\label{sec:congruences-simplex}
\ifoutline\else

For the rest of the chapter $[n]$ in a simplicial construction has $n+1$ elements. In particular the first vertex is indexed by zero.

\begin{definition}\label{def:chart-simplicial-simplex}
Write $[n]=\{0,\ldots,n\}$ with its usual order. A simplicial set $X$ consists of sets $X_n$ for $n\Ge0$ and pullbacks $\lambda^*:X_n\to X_m$ for nondecreasing maps $\lambda:[m]\to[n]$, respecting identities and contravariant composition. A simplicial group has groups $X_n$ and homomorphic pullbacks. A map between such objects commutes with all pullbacks. A map of simplicial groups must also be a homomorphism in every degree. An epimorphism of simplicial groups here is onto in each degree.

The faces $d_i$ are pullbacks by injections omitting $i$, and degeneracies $s_i$ by surjections repeating $i$. We regard $X_n$ as the $n$-simplices. The nerve of a poset has as its $n$-simplices weakly increasing chains $z_0\Le\cdots\Le z_n$, with pullback selecting and possibly repeating entries. Strict chains are the nondegenerate simplices. A homotopy of maps from a poset nerve is a map from the nerve of the product with the ordered set $[1]$ restricting to the given maps at the endpoints.

For a simplicial group call $x\in X_n$ a cycle if all its faces are the identity, with no condition for $n=0$. It bounds if there is $w\in X_{n+1}$ with $d_0 w=x$ and $d_i w=1$ for all $i>0$. Call $X$ connected if all degree-zero cycles bound.
\end{definition}

For example the vertices of an edge $x$ in their order are $d_1 x,d_0 x$. A vertex $g$ in a simplicial group bounds precisely when there is an edge from the identity to $g$. The two vertices of $s_0g$ are both $g$.

A boundary of an $n$-simplex is a list of $n+1$ simplices of dimension $n-1$ agreeing on the intersections of the faces. Leave one face unspecified to obtain a \emph{horn}. For instance two edges of a triangle with matching common vertex form a horn. In a simplicial group there is always an edge completing the triangle in such a way that the full triangle can be filled. We need the relative version, with the image of the triangle, or more generally the simplex, already prescribed.

\begin{lemma}\label{lem:chart-simplicial-horn}
Let $p:X\to Y$ be an epimorphism of simplicial groups, $n\Ge1$ and $y\in Y_n$. Suppose faces $x_i\in X_{n-1}$ for all $0\Le i\Le n$ except one index $r$ have been specified over $d_i y$, with compatibility
\begin{equation*}
    d_i x_j=d_{j-1}x_i\qquad(i<j,\ i,j\ne r),
\end{equation*}
whenever these further faces exist. There is $w\in X_n$ above $y$ with $d_i w=x_i$ for all specified indices. Also if every cycle of degree $n-1$ in $X$ bounds, every full compatible boundary in $X$ has a filler in $X_n$.
\end{lemma}

\begin{proof}
Choose a lift $w$ of $y$. At a step with target index $i$ let $e_i=x_i(d_i w)^{-1}$, an element of the simplicial kernel in degree $n-1$. For $i=0,\ldots,r-1$ in this order replace $w$ by $(s_i e_i)w$. This corrects its $i$-th face, since $d_i s_i$ is the identity. For $j<i$ already fixed, compatibility says $d_j e_i=1$, so $d_j s_i e_i=s_{i-1}d_j e_i=1$.

Next take $i=n,n-1,\ldots,r+1$ and replace $w$ by $(s_{i-1}e_i)w$. The $i$-th face is corrected. For a previously fixed $j>i$ the error has $d_{j-1}e_i=1$, and for $j<r$ it has $d_j e_i=1$. The corresponding faces of $s_{i-1}e_i$ are therefore trivial by the order maps defining them. Explicitly, for $j>i$ we use $d_j s_{i-1}=s_{i-1}d_{j-1}$, and for $j<r$ we use $d_j s_{i-1}=s_{i-2}d_j$ since $r<i$. All changes have stayed above $y$.

For a full boundary take $Y$ trivial and first fill with $r=0$. The discrepancy $e_0=x_0(d_0w)^{-1}$ is a cycle. Indeed for $0\Le j<n$ and $n\Ge2$ we have
\begin{equation*}
      d_j d_0w=d_0d_{j+1}w=d_0 x_{j+1}=d_j x_0.
\end{equation*}
For $n=1$ there is no condition on $e_0$. Left multiplication by a simplex bounding this cycle corrects the remaining face without changing any other.
\end{proof}

In order to fill a full boundary we need a condition on cycles. Here is the input that will give it. The condition on the bases concerns the degeneracies. A face may send a basis element to the identity or to a word involving other basis elements.

\begin{proposition}\label{prop:chart-simplicial-Curtis}
Suppose $X$ is a connected simplicial group, each $X_n$ free with a basis carried into the chosen basis in the next degree by all degeneracies. For an integer $\ell\Ge2$ form the simplicial group with groups $\gamma_\ell(X_n)$. In it every cycle of degree at most $\lfloor\log_2\ell\rfloor-1$ bounds.
\end{proposition}

\begin{proof}
By \citet[Definition~4.1]{Curtis71} the chosen bases make $X$ a free simplicial group. For any simplicial group $Z$ its Moore complex has
\begin{equation*}
       (NZ)_n=\bigcap_{i=1}^n\ker(d_i:Z_n\to Z_{n-1}),\qquad
       \partial_n=d_0\quad(n\Ge1),
\end{equation*}
with $(NZ)_0=Z_0$. By \citet[Definition~3.6 and Theorem~3.7]{Curtis71} the homotopy groups are computed by this complex. In degree zero this means quotienting $Z_0$ by $d_0(NZ)_1$. Thus our condition on degree-zero cycles is connectedness and the higher cycles and boundaries are precisely those of Definition~\ref{def:chart-simplicial-simplex}. Apply \citet[Theorem~7.2]{Curtis71} to the connected free simplicial group $X$ with $n=0$ and $r=\ell$ in his notation. Computing the resulting homotopy groups by the Moore complex with $Z=\gamma_\ell X$ gives at least the range stated here.
\end{proof}

Several subgroups of a single free group will furnish the bases in this proposition. For completeness we give the usual coset graph proof of the Nielsen--Schreier theorem. The graph can be infinite.

\begin{lemma}\label{lem:chart-simplicial-free-subgroup}
Each subgroup of a free group is free.
\end{lemma}

\begin{proof}
For a subgroup $H$ of the free group on a basis $B$, form the graph of cosets $Hg$ with a directed edge labeled $b$ from $Hg$ to $Hgb$ for each $b\in B$. Allow traversal in reverse with label $b^{-1}$. Based at $H$, closed walks modulo insertion and deletion of immediate backtracks give exactly $H$. Indeed words determine unique labeled walks and free reduction is precisely backtrack cancellation.

Choose a spanning tree of this connected graph, for instance by choosing at each other vertex a parent one step nearer the base. Each oriented edge outside the tree gives a loop by entry and return along the tree. Choose the original orientation for each edge, with reverse representing the inverse.
These loops generate, by inserting tree paths back to and from the base between successive edges of any walk. Tree walks that close reduce to the empty walk. Reading just the non-tree edges in order gives the inverse homomorphism to the free group on those edges, since removing a backtrack preserves the reduced reading.
\end{proof}
\fi

\section{Arrays with one congruence on each axis}\label{sec:congruences-grid}
\ifoutline\else

We seek one representative for simultaneous congruences in a group $S$. We use arrays of different dimensions, with one coordinate per label. Inclusion of intervals of label sets determines their compatibility.

\begin{definition}\label{def:chart-simplicial-grid}
Let $S$ be a group with normal subgroups $M_i$ indexed by a finite set $I$. For $K\subseteq I$ let $C(K)_n$ be the group of arrays
\begin{equation*}
    x:[n]^K\longrightarrow S,
\end{equation*}
such that changing only the $i$-coordinate of the input leaves the value unchanged modulo $M_i$. Use pointwise multiplication. The rule for axis $i$ is equality in the quotient group $S/M_i$, so it is preserved by products and inverses. Precompose all coordinates by the same order map to obtain a simplicial group $C(K)$. For $K\subseteq L$ use the inclusions $C(K)\hookrightarrow C(L)$ making the entries independent of the new axes. In particular the degree zero groups are all $S$. A $1$-simplex of $C(\{i\})$ is a pair of elements of $S$ agreeing modulo $M_i$.

Let $\cP(I)$ be the poset of intervals $[A,B]$ with $\varnothing\ne A\subseteq B\subseteq I$, ordered by inclusion of intervals. Thus
\begin{equation*}
    [A,B]\Le[A',B']\quad\Longleftrightarrow\quad
    A'\subseteq A\subseteq B\subseteq B'.
\end{equation*}
For a chain $z=([A_0,B_0],\ldots,[A_n,B_n])$ call $B_n$ its \emph{support}. A supported assignment gives each such $z$ a simplex $x(z)\in C(B_n)_n$ such that every pullback by $\lambda:[m]\to[n]$ agrees with $x(\lambda^*z)$ after including the latter from $C(B_{\lambda(m)})$ into $C(B_n)$. We use the same definition for other diagrams indexed by the upper endpoints $B$, with the indicated inclusion homomorphisms. A supported homotopy uses the product poset with $[1]$ and the support of the projected chain.
\end{definition}

For example take $I=\{i,j\}$. An edge with support $\{i,j\}$ carries a square
\begin{equation*}
       \begin{matrix}
          x(0,0)&x(0,1)\\
          x(1,0)&x(1,1).
       \end{matrix}
\end{equation*}
The end vertices give the diagonal entries. Moving down a column preserves the value modulo $M_i$ and moving across a row preserves it modulo $M_j$. Hence $x(1,0)$ agrees with the first vertex modulo $M_i$ and the last vertex modulo $M_j$. For many labels we will use the higher arrays to make choices of this kind compatible.

A supported assignment is determined on strict chains. A chain with repetitions is the pullback of its strict chain by the unique nondecreasing surjection giving these repetitions. If the face rules hold on all strict chains, the rule for every order map follows by factoring the composite order map through its image. This also applies to the product poset used for homotopies.

We will change a supported assignment after quotienting out one congruence, then lift the changes to the original group. This requires lifting a homotopy while prescribing one of its ends. Figure~\ref{fig:prism} shows the first nontrivial instance of the construction.
\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    side/.style={draw=Ink!80,line width=.65pt},
    next/.style={draw=Accent,dashed,line width=1pt},
    done/.style={draw=Accent,line width=1pt}]
    \foreach \i in {0,1} {
        \begin{scope}[shift={(\i*7.05,0)}]
            \coordinate (a) at (0,0);
            \coordinate (b) at (4.4,0);
            \coordinate (c) at (4.4,1.8);
            \coordinate (d) at (0,1.8);
            \ifnum\i=0
                \fill[Accent!9] (a)--(b)--(c)--cycle;
                \draw[next] (a)--(c);
                \node at (3,.53) {$T_1$};
            \else
                \fill[Accent!9] (a)--(c)--(d)--cycle;
                \draw[done] (a)--(c);
                \draw[next] (d)--(c);
                \node at (1.4,1.28) {$T_0$};
            \fi
            \draw[side] (d)--(a)--(b)--(c);
            \foreach \pt in {a,b,c,d} {\fill[Ink] (\pt) circle (1.35pt);}
            \node[below=2pt] at (a) {$(z_0,0)$};
            \node[below=2pt] at (b) {$(z_1,0)$};
            \node[above=2pt] at (d) {$(z_0,1)$};
            \node[above=2pt] at (c) {$(z_1,1)$};
        \end{scope}
    }
    \draw[gi arrow] (5.1,.9)--(6.35,.9);
\end{tikzpicture}

    \caption{Lifting a homotopy over $z_0<z_1$ from time zero. In each step the solid edges of the shaded triangle already have lifts. Filling it gives the dashed edge. The diagonal obtained on the left supplies the second edge needed on the right.}
    \label{fig:prism}
\end{figure}

\begin{lemma}\label{lem:chart-simplicial-prism}
For each nonempty $K\subseteq I$ let $p_K:X(K)\to Y(K)$ be an epimorphism of simplicial groups, compatible with inclusion maps along $K\subseteq L$. Given a supported homotopy with values in the $Y(K)$ and a supported lift of one endpoint to the $X(K)$, one can lift the full homotopy, keeping that endpoint.
\end{lemma}

\begin{proof}
Work successively on the strict chains $z_0<\cdots<z_n$ in $\cP(I)$, in increasing dimension. Write $K$ for the upper endpoint of the final interval. All side faces of the product of this chain with $[1]$ already have lifts from proper subchains, included in $X(K)$ if necessary. The prescribed endpoint also has a lift. For $n=0$ there are no side faces and we need only lift one edge. These match on their intersections by induction.

Suppose the prescribed endpoint has time zero. The maximal chains in this product are
\begin{equation*}
    T_r=\bigl((z_0,0),\ldots,(z_r,0),(z_r,1),\ldots,(z_n,1)\bigr),
    \qquad 0\Le r\Le n.
\end{equation*}
Fill them for $r=n,n-1,\ldots,0$. All faces except the two omitting one of the occurrences of $z_r$ are side faces. The face omitting $(z_r,1)$ is the time-zero end if $r=n$, and otherwise the common face with $T_{r+1}$. Only the face omitting $(z_r,0)$ remains free. This face still projects onto the whole base chain, so its support is $K$. Use Lemma~\ref{lem:chart-simplicial-horn} above the specified simplex in $Y(K)$.

These choices are consistent. Any strict chain of the product projecting onto the full base chain either repeats the index of the time change, giving a $T_r$, or has one occurrence per index, giving the common face of adjacent maximal chains or an end. All other intersections lie over proper subchains. When the prescribed endpoint has time one, reverse the order of filling and the two omitted-face roles. Degenerate chains are determined by repeating entries of strict chains. Their face rules follow from the order maps and the compatibility on strict faces. This completes the simultaneous lift.
\end{proof}
\fi

\section{Reading a common element}\label{sec:congruences-grid-choice}
\ifoutline\else

Fix a label $i$. To satisfy its congruence we first deform the arrays on the remaining labels until every entry has the same value modulo $M_i$. Throughout this deformation the vertex at each remaining label $j$ stays in its original coset modulo $M_j$. We are then left with the same problem in the group $M_i$.

\begin{lemma}\label{lem:chart-simplicial-grid-choice}
For a supported assignment on $\cP(I)$ let $x_i\in S$ be its value at the vertex $[\{i\},\{i\}]$. Then there exists $s\in S$ with $x_i^{-1}s\in M_i$ for every $i$.
\end{lemma}

\begin{proof}
Use induction on $|I|$. The empty and singleton cases are immediate. Choose $i\in I$, put $J=I\setminus\{i\}$, and write $K+i=K\cup\{i\}$ for $K\subseteq J$. Let $\overline C(K)$ be the image of $C(K)$ after taking each value modulo $M_i$. We take the actual image in each degree. For $K\subseteq L\subseteq J$ the resulting inclusion again just makes the arrays independent of the extra axes. This gives compatible simplicial epimorphisms
\begin{equation*}
    p_K:C(K)\longrightarrow \overline C(K).
\end{equation*}
There is also a natural map $C(K+i)\to\overline C(K)$, because the values modulo $M_i$ are independent of the $i$-coordinate. Their array is in the indicated image by specializing the $i$-coordinate to zero before reduction. Independence modulo $M_i$ shows that this map commutes with all simplicial pullbacks, including those that move the index zero.

Consider five order maps $\cP(J)\to\cP(I)$. On $[A,B]$ they form the chain of comparisons
\begin{equation*}
    [A,B]\ \Le\ [A,B+i]\ \Ge\ [A+i,B+i]\ \Le\
    [\{i\},B+i]\ \Ge\ [\{i\},\{i\}].
\end{equation*}
Each adjacent inequality gives an order map on the product with $[1]$, by using the smaller value at zero and the larger at one. Along each such map a chain of support $K$ goes to one supported in $K+i$. Evaluate the original assignment, include into $C(K+i)$ and use the preceding reduction map. This gives a sequence of supported homotopies in $\overline C(K)$ from the reduction of the restricted assignment on $J$ to the constant assignment with value $x_i M_i$. Here the reduced constant array at the singleton $i$ is the final constant assignment on every chain by degeneracy. Either direction of homotopy is allowed.

Starting at the original restricted assignment, lift these homotopies in succession by Lemma~\ref{lem:chart-simplicial-prism} along the $p_K$. The endpoint is a supported assignment $y$ in the original groups $C(K)$ whose entries all belong to the coset $x_i M_i$. At each singleton $j\in J$ the endpoints in every lifted homotopy are the endpoints of a $1$-simplex of $C(\{j\})$. They therefore agree modulo $M_j$. In particular $y_j$ agrees with $x_j$ modulo $M_j$.

Left multiply all arrays in $y$ by the constant $x_i^{-1}$. They give a supported assignment in the group $M_i$ with subgroups $M_i\cap M_j$ for $j\in J$, since differences along axis $j$ remain in $M_j$. By induction obtain $u\in M_i$ with $(x_i^{-1}y_j)^{-1}u\in M_i\cap M_j$ for all $j\in J$. Then $s=x_i u$ has every required coset.
\end{proof}
\fi

\section{Words on decreasing chains of flats}\label{sec:chart-free}
\ifoutline\else

We now work in a free group $S$. The data are a normal subgroup $M_i$ and a representative $x_i$ for each parent label. We assume the condition on all pair differences suggested by~\eqref{eq:congruences-pair}. The construction of \citet[Appendix~P.10]{HJSub26} first produces words on strict chains of flats. Their dimension is bounded by the height of that order, even when the number of parents is large. Repetitions of flats in a chain are handled by degeneracies.

We take the chains in decreasing order. Thus the first flat contains all the others. An interval chain in Definition~\ref{def:chart-simplicial-grid} gives exactly such a chain by taking the closures of its lower endpoints. The upper endpoints will tell us how to evaluate the word on an array. This lets us use Lemma~\ref{lem:chart-simplicial-grid-choice} directly.

We recall that a free product of groups can be described by reduced words. A letter is a nonidentity element of a factor. Two successive letters of the same factor are multiplied inside that factor, dropping the result if it is the identity. Reduced words have consecutive letters from distinct factors. In our use all factors are free. We can thus take the free group on the disjoint union of their bases and group consecutive letters from the same basis into one factor. Homomorphisms from the separate factors to a group determine one homomorphism out of the free product.

\begin{definition}\label{def:chart-free-diagram}
Use a nonempty label set $I$ with its closure from Definition~\ref{def:chart-gauge-flat}. Let $S$ be a free group with normal subgroups $M_i$. Use $R_F,V_i,L_C$ from Definition~\ref{def:chart-gauge-sectors}. For each nonempty flat $C$ call a proper flat $F$ active at $C$ if $C\not\subseteq F$.

In degree $n$ form the free product $G(C)_n$ of the following groups.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A constant factor $L_C$.
\item A copy $R_F[a]$ of each active $R_F$ for each nonconstant nondecreasing map $a:[n]\to[1]$.
\end{enumerate}
An index $a$ in the second part has the form
\begin{equation*}
      0,\ldots,0,1,\ldots,1,
\end{equation*}
with both values present. We call such a map a threshold and also allow the two constant maps when discussing restrictions.

Write $G^S(C)_n$ for the same construction with $S$ as the constant factor. Precomposing by $\lambda:[m]\to[n]$ sends a letter from $R_F[a]$ to the copy with index $a\lambda$ when this map is nonconstant. When $a\lambda$ is constant zero, send the letter to its element of the constant factor, and for constant one send it to the identity. Constant factors are preserved. Use these rules on the factors to define homomorphisms on the free products.

For example, at degree one the only nonconstant threshold is the identity $[1]\to[1]$. A letter from $R_F$ in this copy gives an edge whose two endpoints are that element of $L_C$ and the identity. Using a free product permits us to choose images for the distinct copies independently, subject only to the relations inside each copy.
\end{definition}

\begin{lemma}\label{lem:chart-free-diagram}
The word groups are simplicial groups, with inclusions $G(C)\Le G^S(C)$ and inclusions along increasing flats. Suppose $h$ bounds the height of the nonempty flats, $\log_2\ell\Ge h+1$, and $x_i\in S$ satisfy
\begin{equation*}
    x_i^{-1}x_j\in\gamma_\ell(V_i V_j)\qquad(i,j\in I).
\end{equation*}
For each weakly decreasing chain $C_0\supseteq\cdots\supseteq C_n$ of nonempty flats one can choose a word
\begin{equation*}
    w(C_0,\ldots,C_n)\in x_i\gamma_\ell(G(C_0)_n)\ \subseteq\ G^S(C_0)_n
                            \qquad(i\in C_0),
\end{equation*}
compatibly with every order map, using the inclusion of groups when the first flat shrinks under pullback. At a singleton vertex the choice is $w(\{i\})=x_i$.
\end{lemma}

\begin{proof}
The precomposition rules respect composition since an already constant threshold remains constant. Along increasing flats the active sets grow and the constant factors include, so the homomorphisms commute with inclusions. The inclusions are injective by the reduced word form in free products.

Each $G(C)$ is connected as in Definition~\ref{def:chart-simplicial-simplex}. Its degree-zero group $L_C$ is generated by the active $R_F$, and for a generator $g\in R_F$ the edge in the copy with threshold $[1]\to[1]$ equal to the identity has endpoints $g,1$. If $x$ denotes this edge, then $d_0 x=1$ and $d_1 x=g$. Viewing $g$ in the constant factor of $G(C)_1$, we find that $w=gx^{-1}$ has $d_0w=g$ and $d_1 w=1$.

Taking products gives edges from the identity to every vertex. All factors are free by Lemma~\ref{lem:chart-simplicial-free-subgroup}. Choose bases in $L_C$ and in each $R_F$, using the latter basis in all its nonconstant copies. These form free bases in every degree, preserved under degeneracies since precomposition by a surjection leaves a nonconstant threshold nonconstant. Bases on different flats need not be compatible.

By Proposition~\ref{prop:chart-simplicial-Curtis}, all cycles through degree $h$ in $\gamma_\ell G(C)$ bound. Here and below this notation means applying the lower central operation in each degree. Thus every compatible boundary of an $n$-simplex for $1\Le n\Le h$ in this simplicial group can be filled by Lemma~\ref{lem:chart-simplicial-horn}. The same is true of any left translate by a constant element of $S$ in $G^S(C)$. Indeed that translation commutes with all faces and degeneracies, so we can translate a boundary back, fill it and translate the filler.

For $i,j\in C$, $V_i V_j\Le L_C$ by Definition~\ref{def:chart-gauge-sectors}. The assumed differences therefore make the simplicial subset $x_i\gamma_\ell G(C)$ independent of $i\in C$. For $C'\subseteq C$, choose $i\in C'$ to see the inclusion
\begin{equation*}
       x_i\gamma_\ell G(C')\subseteq x_i\gamma_\ell G(C).
\end{equation*}
At a vertex $C$ choose $x_i$ for any $i\in C$. On each strict chain in increasing order of dimension all the boundary faces are prescribed and lie in the indicated subset for the first flat. In particular, on omitting $C_0$ include from the group for $C_1$ into the group for $C_0$.

They agree on shared faces by induction and functoriality of inclusions, so fill them in that translate. The dimensions never exceed $h$. On weak chains repeat entries by degeneracy. Any order map factors as a surjection followed by an injection, giving all claimed compatibilities.
\end{proof}
\fi

\section{From words to arrays}\label{sec:congruences-arrays}
\ifoutline\else

For an increasing chain of intervals $[A_j,B_j]$, the set $A_0$ lies in every $B_j$. We will use this inclusion even when a pullback deletes the first interval. It ensures that a threshold collapsing to a constant gives the required endpoint on every entry of the array.

\begin{lemma}\label{lem:chart-free-arrays}
The words of Lemma~\ref{lem:chart-free-diagram} give a supported assignment as in Definition~\ref{def:chart-simplicial-grid} with singleton values $x_i$.
\end{lemma}

\begin{proof}
For a chain $z$ of intervals the inclusions have the form
\begin{equation*}
    \varnothing\ne A_n\subseteq\cdots\subseteq A_0
             \subseteq B_0\subseteq\cdots\subseteq B_n.
\end{equation*}
Use the word on the decreasing sequence of lower sets after closure,
\begin{equation*}
    w_z=w(\operatorname{cl} A_0,\ldots,\operatorname{cl} A_n)
          \in G^S(\operatorname{cl} A_0)_n.
\end{equation*}
The lower sets determine the word. In evaluating a threshold letter the upper endpoints tell us at which indices each axis is present.

We define a homomorphism from $G^S(\operatorname{cl} A_0)_n$ to $C(B_n)_n$ of Definition~\ref{def:chart-simplicial-grid}. Send $S$ to constant arrays. For $g\in R_F[a]$ and $u=(u_k)_{k\in B_n}\in[n]^{B_n}$ use the entry $g$ if
\begin{equation}\label{eq:congruences-eval}
    \text{for every } k\in B_n\setminus F,\qquad
             k\in B_{u_k}\ \Longrightarrow\ a(u_k)=0,
\end{equation}
and the identity otherwise. The condition is independent of the letter within the factor, so the assignment on that factor is a homomorphism. Varying the $k$-coordinate changes the entry only if $k\notin F$, in which case $R_F\Le M_k$. Hence the array belongs to $C(B_n)_n$. This defines a homomorphism on the entire free product, and we evaluate $w_z$ by it.

For an active $F$, some $k\in A_0$ lies outside $F$, since $F$ is closed and $\operatorname{cl} A_0\not\subseteq F$. This axis belongs already to $B_0$. Consequently the same rule for a constant-zero threshold gives the constant array $g$, and for constant one gives the identity array. It respects the endpoint conventions of Definition~\ref{def:chart-free-diagram}.

For $\lambda:[m]\to[n]$, pulling $w_z$ back along $\lambda$ gives the word for $\lambda^*z$ by Lemma~\ref{lem:chart-free-diagram}, included from the group with first flat $\operatorname{cl} A_{\lambda(0)}$ to the one for $\operatorname{cl} A_0$. To compare the arrays, evaluate this pulled-back word with upper endpoints $B_{\lambda(0)},\ldots,B_{\lambda(m)}$. The evaluation works even on the larger group, since $A_0\subseteq B_{\lambda(0)}$ still provides a permanently present axis outside each old active $F$.

On one threshold and one retained axis the test becomes
\begin{equation*}
    k\in B_{\lambda(u_k)}
    \quad\Longrightarrow\quad
    (a\lambda)(u_k)=a(\lambda(u_k))=0.
\end{equation*}
This is exactly the old array precomposed by $\lambda$ on that axis. The axes outside $B_{\lambda(m)}$ cannot affect the value since no such axis lies in any $B_{\lambda(u_k)}$, and collapsed thresholds were covered by the constant cases. Thus the two homomorphisms agree on all factors, proving the supported compatibility. A singleton vertex has only the constant word $x_i$ by Lemma~\ref{lem:chart-free-diagram}, as required.
\end{proof}

For example take four labels $i,j,k,l$ with every set closed. Put
\begin{equation*}
    A_0=\{i,k,l\},\quad A_1=\{i,k\},\quad A_2=\{i\},\quad B_0=\{i,k,l\},\quad B_1=\{i,k,l\},\quad B_2=\{i,j,k,l\}.
\end{equation*}
For $F=\{k,l\}$ the relevant axes are $i,j$. On the threshold $a=(0,1,1)$ the test for $i$ requires $u_i=0$. The test for $j$ only excludes $u_j=2$, since $j$ first occurs at index two. Thus~\eqref{eq:congruences-eval} gives the following array for a letter $g$, with row $u_i$ and column $u_j$,
\begin{equation*}
         \begin{pmatrix}
            g&g&1\\
            1&1&1\\
            1&1&1
         \end{pmatrix}.
\end{equation*}
Omitting the last interval restricts this matrix to the top left square. Its columns are identical, so we can drop the $j$-axis as required.

\begin{lemma}\label{lem:chart-free-free-filling}
Let $S$ be free with the normal subgroups and flats of Definition~\ref{def:chart-free-diagram}. Suppose $\log_2\ell\Ge h+1$ where $h$ is the height of the nonempty flats. For $x_i$ in any group containing $S$ assume
\begin{equation*}
    x_i^{-1}x_j\in\gamma_\ell(V_i V_j)\qquad(i,j\in I).
\end{equation*}
There exists $s$ in that ambient group with $x_i^{-1}s\in M_i$ for all $i$. If all $x_i\in S$ one may take $s\in S$.
\end{lemma}

\begin{proof}
Multiply all $x_i$ on the left by the inverse of one of them. The resulting elements belong to $S$ and the pair differences are unchanged. Use Lemma~\ref{lem:chart-free-diagram} and Lemma~\ref{lem:chart-free-arrays} to give a supported array assignment with those singleton values. Apply Lemma~\ref{lem:chart-simplicial-grid-choice} in $S$, then undo the left translation.
\end{proof}
\fi

\section{One word for each node}\label{sec:congruences-edges}
\ifoutline\else

We apply the preceding lemma repeatedly with one free group and one epimorphism onto the entire tuple group. Every group is the image of a free group, for instance the free group on its underlying set. For every subgroup of the image we take the entire preimage under the same epimorphism.

The collection of allowed parents may vary from one node to another. The important condition on two allowed parents is that the descent has already imposed both congruences coming from their join. Lemma~\ref{lem:chart-boundaries-exchange} ensures that the two corresponding inclusions are themselves parent edges.

\begin{definition}\label{def:chart-free-edges}
On any subset of the chart nodes select some parent edges $D\to E$ with both ends in this subset. Every selected edge goes to an actual parent in the full chart. Use one integer $t\Ge1$. Require both conditions below.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For each $D$ its allowed parents lie below one node $B$ with $r(D)-r(B)\Le t$ and $B\Ge D$. This $B$ may depend on $D$.
\item If $E,F$ are distinct allowed parents of $D$, their join is in the subset and the two edges from $E,F$ to their join are allowed.
\end{enumerate}
A prescription on a subset of the selected nodes is upward closed for these edges if it includes the upper end of every allowed edge whose lower end it includes.
\end{definition}

\begin{lemma}\label{lem:chart-free-descent}
Take the group $\cT_v$ and the subgroups $K_E$ of Definition~\ref{def:chart-tuples-subtree}. Let $\theta:\cF\to\cT_v$ be a surjection from a free group. Denote full preimages in $\cF$ by tildes. Use Definition~\ref{def:chart-gauge-parameters} and Definition~\ref{def:chart-gauge-stage} with a height bound $j\Ge j_v$ and define
\begin{equation*}
    s_D=\tau-r(D)=R-r(D)\qquad (D\in\cD).
\end{equation*}
Use any system of Definition~\ref{def:chart-free-edges}, with the same $t$ in the stage parameters. On an upward closed part prescribe words satisfying
\begin{equation*}
    w_E^{-1}w_D\in\Psi_{s_D}(\widetilde K_E)
         \quad\text{for every allowed edge }D\to E\text{ in that part}.
\end{equation*}
One can assign a word $w_D\in\cF$ to every remaining node in the system, retaining all initial words, so that this formula holds whenever an allowed path runs from $D$ to $E$.
\end{lemma}

\begin{proof}
Process unfilled nodes in increasing rank by Lemma~\ref{lem:chart-nodes-rank-drop}. Only the edge assertion needs to be maintained. Upward closure ensures that all edges from previously filled lower ends already satisfy it. At a node $D$ with no allowed parents take the identity. For a single allowed parent copy its word.

In the remaining case put $s=s_D$. We have $1\Le r(D)\Le R$ and $0\Le s<\tau$. By Lemma~\ref{lem:chart-parents-immediate} every allowed parent $E_i$ has stage
\begin{equation*}
    s_{E_i}=\tau-(r(D)-1)=s+1.
\end{equation*}
For two distinct allowed parents their actual join $J=E_i\vee E_j$ has a stored word. The two allowed edges to this join give
\begin{equation*}
    w_J^{-1}w_{E_i},\ w_J^{-1}w_{E_j}
          \ \in\ \Psi_{s+1}(\widetilde K_J),
\end{equation*}
so the same subgroup contains
\begin{equation*}
       (w_J^{-1}w_{E_i})^{-1}(w_J^{-1}w_{E_j})=w_{E_i}^{-1}w_{E_j}.
\end{equation*}
It matters here that the word $w_J$ was chosen once, since the two occurrences must cancel in the free group.

Use Proposition~\ref{thm:chart-finite-finite-supply} for the full boundary of $D$ with the root group $A$ of the subtree. Apply Proposition~\ref{thm:chart-gauge-gauge} on just the allowed parents with this same epimorphism $\theta$. At this node put
\begin{equation*}
    S=\widetilde S_D^0,\qquad M_i=\Psi_s(\widetilde B_i)\triangleleft S.
\end{equation*}
By~\eqref{eq:congruences-pair}, the pair differences belong to the corresponding $\gamma_\ell(V_i V_j)$ inside $S$. The parent words themselves may lie outside $S$. They all lie in a common left coset of $S$ in $\cF$, which is enough for Lemma~\ref{lem:chart-free-free-filling}. Indeed $S$ is free by Lemma~\ref{lem:chart-simplicial-free-subgroup}, and the height bound in Definition~\ref{def:chart-gauge-parameters} applies. We obtain one word $w_D$ with
\begin{equation*}
    w_{E_i}^{-1}w_D\in M_i\Le\Psi_s(\widetilde K_{E_i}),
\end{equation*}
for every allowed parent simultaneously. This closes the induction.

On a path from $D$ to $E$ all stages used are at least $s_D$. Every intermediate node is contained in $E$. Monotonicity in the subgroup and the decreasing stage property of Lemma~\ref{lem:chart-gauge-stage} put every edge difference in $\Psi_{s_D}(\widetilde K_E)$. Along $D=D_0\to\cdots\to D_l=E$ take the product in reverse order,
\begin{equation*}
   w_E^{-1}w_D=(w_{D_l}^{-1}w_{D_{l-1}})\cdots(w_{D_1}^{-1}w_{D_0}).
\end{equation*}
This gives the path assertion, with the empty product understood for a path of length zero.
\end{proof}

The proof is an existence argument. At each use the parent differences satisfy the required hypotheses in the free group. We can now take the images under $\theta$ and obtain actual passing tuples. The next chapter chooses the allowed edges so that one such tuple realizes several prescribed maps without changing those already fixed. The size of the interval containing the parents at each step will control the parameter $t$ in~\eqref{eq:congruences-height}.
\fi
\space%
\fi

\ifnum\LastChapter>40
\chapter{Relative rank and correction along two chains}\label{ch:chains}
\ifoutline\else
The estimate~\eqref{eq:congruences-height} separates the total rank $R$ from the local parameter $t$. There are $R$ possible rank steps, but at any one step we pay for the number of parents used there. For a nonempty list in an interval of length at most $t$, the logarithm of the number of parents used is at most $t\log q$. We must retain enough edges for a correction while keeping the intervals short.

Consider the following situation. A table assigns a word to each subgroup under consideration. Two entries have to agree on their common readings. A test can require a single tuple realizing the readings of several entries at once. One way to satisfy the test is to use a word at a common descendant of these subgroups. We need that descendant to be within the rank bound, and to be connected to all the entries by edges on which we have imposed agreement.

We first give an estimate for the \emph{additional} rank of such a descendant under a given upper node. The coefficient of the estimate is one. The same argument will bound the change of rank when a single point is observed in Chapter~\ref{ch:schedule}. In the second half of this chapter we select the edges needed for two increasing chains of nodes. We then show how to retain the old readings when the upper node changes, even along several branches of a tree.
\fi

\section{The cost of adding columns}\label{sec:chart-intervals}
\ifoutline\else

The rank of a node has two parts. One counts scalar columns, the other counts moving factors of the kernel. In a refinement of a point, a moving factor can pay for a new column or for movement in the kernel. To obtain an estimate with leading constant one we have to separate these two uses.

Write $T(a)$ for the pointwise scalar of a signed mark $a$ in $V$ as in Definition~\ref{def:chart-frames-frame}, and $s(a)$ for its ordinary size. The field is $F=\F_q$ of characteristic $p$, and $n=\dim_F V$. We use the usual dimension bound $n\Ge100(R+1)+100$. The rank cap $R\Ge1$ and the order by inclusion are as in Definition~\ref{def:chart-nodes-rank}.

When a group preserves the two larger spaces setwise, we can bound their increase in dimension by a subgroup index. This estimate concerns only the scalar action. We will later apply it before restricting the scalar to a smaller space.

\begin{lemma}\label{lem:chart-intervals-index}
For signed marks $a\subseteq a'$ of ordinary size at most $2R$, let $H\Le T(a)$ preserve the two spaces of $a'$ setwise. For the minimum paired rank $r'$ of a completion of $a'$ we have
\begin{equation*}
    (n-r')\bigl(s(a')-s(a)\bigr)\Le\log_q[T(a):H].
\end{equation*}
\end{lemma}

\begin{proof}
Write $a=(U,L)$ and $a'=(U',L')$. By Lemma~\ref{lem:chart-frames-completion} use a minimal paired completion of $a'$, giving $V=B\oplus W$ with $U'\Le B$, $L'\Le B^\vee$ and $\dim W=n-r'$. Consider products
\begin{equation*}
    \begin{pmatrix}1&Y\\0&1\end{pmatrix}
    \begin{pmatrix}1&0\\X&1\end{pmatrix},
\end{equation*}
with $X:B\to W$ killing $U$ and $Y:W\to B$ annihilated by $L$. Both factors belong to $T(a)$. Choose $X$ once for each map $U'/U\to W$ and $Y$ once for each map $L'/L\to W^\vee$ given by $\lambda\mapsto\lambda Y$, possible by extension of linear maps. For the second choice, extend a map defined on $L'$ to $B^\vee$ and take its transpose. Since it kills $L$, the image of $Y$ lies in $\ker L$.

The right factor fixes $L'$ pointwise, and the inverse of the left factor has upper right block $-Y$. Thus the image of $L'$ under the dual action is the graph of $\lambda\mapsto-\lambda Y$, so determines the chosen $Y$. Undo the left factor. The image of $U'$ now records the graph of $X|_{U'}$ and determines the chosen $X$. Thus all $q^{(n-r')(s(a')-s(a))}$ resulting pairs are distinct. Each left coset of $H$ gives only one pair since $H$ preserves both original spaces of the larger mark.
\end{proof}
\fi

\section{A sequence of affine observations}\label{sec:chains-chain}
\ifoutline\else

We now account for what is lost inside the kernel. Suppose we observe several points one at a time. After the preceding points have been fixed, the subgroup at hand may no longer cover the original pointwise scalar. A further observation can reduce the scalar once again. To describe this process it is convenient to begin with arbitrary affine actions on successive elementary abelian sections.

\begin{definition}\label{def:chart-intervals-chain}
Use a finite $p$-cover $G\to\SL(V)$ with kernel $P$ and scalar projection $\pi$. For $Y\Le G$ write $P_Y=P\cap Y$. Start with $J\Le G$ with $\pi J=T(a_0)$, $s(a_0)\Le2R$. Take a chain
\begin{equation*}
    J=J_0\Ge J_1\Ge\cdots\Ge J_b,
\end{equation*}
in which $J_i$ acts affinely on an elementary module $Q_i$ with stabilizer of the origin equal to $J_{i+1}$, for $0\Le i<b$. The linear part must be the restriction via $\pi$ of a linear $T(a_0)$-action on $Q_i$. In particular the kernel of $\pi$ in $J_i$ acts by translations. Require $Q_i$ thin on a full middle of $T(a_0)$, with moving count $m_i\Le R$. We assume either
\begin{equation*}
    s(a_0)+\sum_{i<b}m_i\Le 2R,
\end{equation*}
or that there is a mark of size at most $2R$ containing $a_0$ whose pointwise scalar is contained in $\pi J_b$.

For $J_i$ use the least mark $a_i$ of size at most $2R$ containing $a_0$ with pointwise scalar in $\pi J_i$. Whenever a candidate exists the least one is given by Corollary~\ref{cor:chart-frames-minimal-mark}. The initial mark remains $a_0$ and the marks increase by inclusion. The proof below establishes existence through the chain also under the numerical hypothesis alone.
\end{definition}

There are two groups in the next observation. The larger group supplies the elementary abelian sections. We follow their affine actions on a subgroup, which may have fewer translations available. The groups may coincide. When they differ, the moving counts will be obtained by studying the larger group.

\begin{lemma}\label{lem:chart-intervals-observations}
Let $\widehat G$ be a finite $p$-cover of $T(a_0)$ with kernel $\widehat P$, containing $J$ with the same projection on $J$. For each of a list of points $y$ in $\widehat G$-sets assume that $\widehat G_y$ covers $T(a_0)$. Use the orbit grades of each point with the characteristic series of $\widehat P$.

There is a chain from $J$ to its joint point stabilizer with affine actions and linear parts as in Definition~\ref{def:chart-intervals-chain}, using these very orbit grades as modules, one point after another. The assertion about actions is independent of the thinness and final mark conditions.
\end{lemma}

\begin{proof}
At a point $y$ use its partial observations $\widehat P_i y$ in the order of the central series $\widehat P_i$ of Definition~\ref{def:chart-orbits-grades}. The first is fixed by all of $\widehat G$ by scalar coverage, and the last is the point. Retain all preceding observations. Over $\widehat P_i y$ take $\widehat P_{i+1}y$ as origin. The set of finer observations is a torsor for
\begin{equation*}
    Q_i=\widehat P_i/
          \bigl(\widehat P_{i+1}(\widehat P_i\cap\widehat G_y)\bigr),
\end{equation*}
by transitivity and centrality. More explicitly, the stabilizer in $\widehat P_i$ of the finer observation is the denominator. It contains $\widehat P_{i+1}$ and is normal in $\widehat P_i$ since the corresponding quotient by $\widehat P_{i+1}$ is abelian. Thus the quotient acts freely and transitively on these finer observations. An element preserving the old observation is $u h$ with $u\in\widehat P_i$ and $h\in\widehat G_y$. In additive coordinates the action is $z\mapsto\bar u+h z$. Conjugation by $h$ induces its linear part, which depends only on the scalar by centrality. This gives the stated action of the current subgroup. These are the orbit grades by Lemma~\ref{lem:chart-orbits-grade-action}.
\end{proof}
\fi

\section{Separating the two uses of a moving factor}\label{sec:chains-balance}
\ifoutline\else

Recall the affine example in Section~\ref{sec:intro-rank}. For the action of $V\rtimes\SL(V)$ on $V$ take two distinct points $a,b$. Before observing the first point, the kernel supplies the entire translation space. After fixing $a$, the kernel of the scalar action in the stabilizer is trivial. The displacement of the second point by a lift of $g\in\SL(V)$ is now
\begin{equation*}
             g(b-a)-(b-a).
\end{equation*}
Thus fixing the second point imposes one additional column. The two observations have cost one translation module and one column.

At step $i$ let $L_i$ consist of the translations supplied by the kernel $P_{J_i}$. We will apply Lemma~\ref{lem:chart-sections-affine-mark} to the displacement on $Q_i/L_i$. The moving counts of $L_i$ and $Q_i/L_i$ add to $m_i$.

It matters which group supplies the translations. Take the identity cover, $\lambda\in V^\vee$ and $\lambda(v)=1$. The group $T(0,F\lambda)$ acts on $\ker\lambda$ by $x\mapsto gx+gv-v$. The shears $1+u\lambda$ for $u\in\ker\lambda$ give every translation. Here the kernel of the cover is trivial. Fixing the origin costs a scalar column, namely $v$.

\begin{lemma}\label{lem:chart-intervals-balance}
For a chain as in Definition~\ref{def:chart-intervals-chain}, every least mark exists. Put $Z=J_b[T(a_b)]$ and use any full middle $S$ of $T(a_b)$. The relative grades from $P_J$ to $P_Z$ are thin on $S$ using the lifts in $Z$, and
\begin{equation*}
    s(a_b)-s(a_0)+m_S(P_J,P_Z)\Le \sum_{i<b}m_i.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Translations in one step.} Suppose $a_i$ has been obtained. Write $T_i=T(a_i)$. On any full middle of $T_i$, the module $Q_i$ is still thin with moving count $m_i$. Indeed a minimal completion of $a_0$ can be taken inside the completion defining that middle by Lemma~\ref{lem:chart-frames-completion}. To change the full middle of $T(a_0)$, complete the sum of the two minimal frames in both signs, losing at most $8R$ axes overall. Restrict first to that common support and apply Lemma~\ref{lem:chart-thin-promotion} on the second middle. Restrict each moving simple from that larger middle by Definition~\ref{def:chart-thin-thin}.

Let $L_i$ be the image of $P_{J_i}$ acting by translations on $Q_i$. Normality makes it a $T_i$-submodule. Write $z_i$ for its moving count on the full middle. The quotient $Q_i/L_i$ is thin there with count $m_i-z_i$. Indeed the moving simple multiplicities add in a submodule and its quotient. The action of $J_i\cap\pi^{-1}T_i$ on this quotient factors through $T_i$ since all kernel translations have been removed. If two elements of this group lift the same scalar, their quotient belongs to $P_{J_i}$, so on $Q_i/L_i$ their affine actions agree. The new displacement is therefore an actual cocycle
\begin{equation*}
            T_i\longrightarrow Q_i/L_i.
\end{equation*}

\textup{(2)}\enspace \emph{Paying for scalar motion.} Apply Lemma~\ref{lem:chart-sections-affine-mark} to the displacement of zero in this quotient. We have $s(a_i)+m_i+3\Le3R+3\Le n$. Adding at most $m_i-z_i$ signed columns to $a_i$ gives a mark $a^*$ with
\begin{equation*}
    T(a^*)\Le\pi J_{i+1}.
\end{equation*}
Indeed each such scalar has a lift in $J_i$ moving zero into $L_i$. Multiplication on the left by a member of $P_{J_i}$ cancels that displacement and fixes the scalar.

Under the numerical hypothesis in Definition~\ref{def:chart-intervals-chain}, induction gives $s(a^*)\Le s(a_0)+\sum_{j\Le i}m_j\Le2R$. In this case $a^*$ is a candidate. Under the alternative hypothesis a candidate at every step is supplied by the final mark. Here $s(a^*)\Le s(a_i)+m_i\Le3R$. Even if $s(a^*)>2R$, intersect $a^*$ with that candidate in both signs. The intersection is eligible by Lemma~\ref{lem:chart-frames-join}, since the sum of sizes is at most $5R$.

Thus $a_{i+1}$ exists and in both cases $a_{i+1}\subseteq a^*$. We obtain
\begin{equation*}
    s(a_{i+1})-s(a_i)\Le m_i-z_i.
\end{equation*}

\textup{(3)}\enspace \emph{Paying for the kernel.} The translation map gives an isomorphism
\begin{equation*}
    P_{J_i}/P_{J_{i+1}}\longrightarrow L_i.
\end{equation*}
Indeed the kernel on $P_{J_i}$ is exactly the subgroup that fixes the origin at this step. The isomorphism is equivariant for $Z$ since $Z\Le J_b\Le J_{i+1}$ fixes this origin and conjugates translations by its linear part. On $S$ the action on $L_i$ is through the scalar with moving count $z_i$, by the same completion and restriction argument as in part 1. The interval from $P_{J_b}$ to $P_Z$ is static since $[P_{J_b},Z]\Le P_Z$ by Lemma~\ref{lem:chart-frames-restriction}. All these series are invariant under the preimage of $S$ in $Z$, and the actions on their grades and on the ambient relative grades factor through $S$. By Lemma~\ref{lem:chart-orbits-refinement} we obtain thinness and
\begin{equation*}
    m_S(P_J,P_Z)=\sum_{i<b}z_i.
\end{equation*}
Adding the inequalities of part 2 gives the result.
\end{proof}
\fi

\section{A greatest common descendant}\label{sec:chains-meet}
\ifoutline\else

A node below all the $D_i$ lies in their intersection. We seek a perfect subgroup of this intersection with a pointwise scalar image. The intersection can have a nontrivial abelian quotient, even within the cap, as we will see in Appendix~\ref{app:ranks}. We will take the terminal over a suitable pointwise scalar in the joint stabilizer. In the example of two points this amounts to adjoining the condition that $b-a$ be fixed.

We use $\bigwedge_iD_i$ only when there is a greatest common descendant in the formal family. This qualification is necessary because of the cap. With trivial kernel and $R=1$, the pointwise stabilizers of two different lines in $V$ have no common descendant in the family. Such a descendant would already need a primal mark of dimension at least two.

\begin{lemma}\label{lem:chart-intervals-meet}
For nodes $D_i\Le B$ in a finite nonempty list, suppose that
\begin{equation*}
    r(B)+\sum_i\bigl(r(D_i)-r(B)\bigr)\Le R,
\end{equation*}
or that a common descendant exists. There is a greatest common descendant $Z=\bigwedge_i D_i$ and
\begin{equation*}
    r(Z)-r(B)\Le\sum_i\bigl(r(D_i)-r(B)\bigr).
\end{equation*}
For the empty list inside the interval below $B$ take $Z=B$.
\end{lemma}

\begin{proof}
Write $a_D=\mathfrak m(D)$ and $P_D=P\cap D$ as in Definition~\ref{def:chart-nodes-node}. Put $a_0=\sum_i a_{D_i}$, separately on each sign. Since every summand contains $a_B$,
\begin{equation*}
    s(a_0)-s(B)\Le\sum_i\bigl(s(D_i)-s(B)\bigr).
\end{equation*}
Use the identity coset points $y_i$ of the $B$-sets $B/D_i$. On a full middle of $T_{D_i}$ the interval from $P_B$ to $P_{D_i}$ is thin with count $u(D_i)-u(B)$ by Lemma~\ref{lem:chart-nodes-rank-drop}. We can use the characteristic central series of $P_B$ here. Indeed compare it with the series induced from $P$ by Lemma~\ref{lem:chart-orbits-refinement}. The acting lifts are in $D_i$, so their kernel lies in $P_B$ and the action on the internal grades factors through the scalar. For a paired frame containing $a_{D_i}$ with at least $15$ complementary axes, we can complete $a_{D_i}$ minimally inside the frame and then restrict. This preserves the counts.

\textup{(1)}\enspace \emph{The chain at the joint stabilizer.} If there is a common descendant, its mark contains $a_0$, so $s(a_0)\Le R$. Under the rank inequality instead we have
\begin{equation*}
    s(a_0)+\sum_i(u(D_i)-u(B))
    \Le s(B)+\sum_i(r(D_i)-r(B))\Le R.
\end{equation*}
In either case take
\begin{equation*}
    J=\widehat G=B\cap\pi^{-1}T(a_0).
\end{equation*}
The scalar is covered since $T(a_0)\Le T_B$, and $P_J=P_B$. Use Lemma~\ref{lem:chart-intervals-observations} at all $y_i$. Every stabilizer in $\widehat G$ of an individual point covers $T(a_0)$. Indeed $T(a_0)\Le T_{D_i}$, so the scalar has lifts in $D_i\cap\widehat G$. The joint point stabilizer in $\widehat G$ is the intersection of all $D_i$, since the scalar image of the intersection is contained in $T(a_0)$. On a full middle of this scalar the modules for $y_i$ have total moving count $u(D_i)-u(B)$ by the interval calculation above. Thus each count is at most $R$. The mark of a given common descendant supplies a candidate at the final step. Under the rank inequality the sum just bounded gives the numerical hypothesis in Definition~\ref{def:chart-intervals-chain}.

\textup{(2)}\enspace \emph{The terminal at the least final mark.} Write $J_b$ for this joint point stabilizer. For the terminal $Z=J_b[T(a_b)]$ at the least final mark $a_b$, Lemma~\ref{lem:chart-intervals-balance} gives
\begin{equation*}
    s(a_b)-s(a_0)+m_S(P_B,P_Z)
                 \Le\sum_i (u(D_i)-u(B)).
\end{equation*}
Here $S$ is a full middle of $T(a_b)$. We have $s(a_b)\Le R$, either by the displayed bound combined with part~1 or by comparison with the mark of a given common descendant. The grades from $P$ to $P_B$ remain thin on $S$ with count $u(B)$ by Lemma~\ref{lem:chart-nodes-support}. Concatenation by Lemma~\ref{lem:chart-orbits-refinement} now gives thinness for $Z$, with $u(Z)=u(B)+m_S(P_B,P_Z)$. Together with the estimate for $s(a_0)$ this gives
\begin{equation*}
    r(Z)-r(B)=s(a_0)-s(B)+s(a_b)-s(a_0)+m_S(P_B,P_Z)\Le\sum_i\bigl(s(D_i)-s(B)\bigr)+\sum_i\bigl(u(D_i)-u(B)\bigr).
\end{equation*}
This is the required rank inequality.

\textup{(3)}\enspace \emph{Eligibility and maximality.} The terminal lies in every $D_i$. Any node below all the $D_i$ has mark containing $a_0$ and a scalar covered by the final joint stabilizer. Hence its mark contains $a_b$ and perfection puts it in $Z$ by Lemma~\ref{lem:chart-frames-restriction}.

Under the rank cap on the sum, part 2 gives $r(Z)\Le R$. Under the other hypothesis, apply the preceding containment to the known common descendant. Thus $s(a_b)\Le R$ and $Z$ is a node by Lemma~\ref{lem:chart-nodes-rank-drop}.
\end{proof}

We can now complete the example of two points. Suppose $R\Ge2$, let $0\ne v\in V$ and put
\begin{equation*}
       B=V\rtimes\SL(V),\qquad T=T(Fv,0),\qquad D=0\rtimes T.
\end{equation*}
Write $H_a$ for the stabilizer of $a\in V$. It is the graph of $g\mapsto a-ga$ and has rank one. We have $D=H_0\cap H_v$ of rank two, so the intersection itself gives the meet. How many parents of $D$ are there? The $q$ groups $H_{cv}$, $c\in F$, are distinct and contain $D$. The remaining parent is $V\rtimes T$. This group is perfect. Indeed $T$ is perfect and $[T,V]=V$, since differences on a middle generate a complement to $Fv$ and the shears into $Fv$ supply the missing line. Thus this last group gives a rank-one node with the same scalar as $D$. These are all the parents by Lemma~\ref{lem:chart-boundaries-line}. In particular its bound is sharp even when both kinds of parent occur.
\fi

\section{Modularity and the size of an interval}\label{sec:chains-modular}
\ifoutline\else

Recall that $r$ increases on going down. The bound for a meet and the bound from exchange give opposite inequalities for the sum of the ranks of a meet and a join. Both inequalities will be useful. The first assertion below applies even in the absence of a meet.

\begin{corollary}\label{cor:chart-intervals-modular}
For $X\Le Y$ and any $C$,
\begin{equation*}
    r(Y)-r(Y\vee C)\Le r(X)-r(X\vee C).
\end{equation*}
If $D,E$ have any common descendant, then
\begin{equation*}
    r(D\wedge E)+r(D\vee E)=r(D)+r(E).
\end{equation*}
In particular the node intervals are modular lattices.
\end{corollary}

\begin{proof}
Take a parent chain from $X$ to $Y$ and join it with $C$. Each original step has rank difference one by Lemma~\ref{lem:chart-parents-immediate}. It becomes equality or a single parent step by Lemma~\ref{lem:chart-boundaries-exchange}, applied to the join of the lower endpoint with $C$. Thus $r(X\vee C)-r(Y\vee C)\Le r(X)-r(Y)$, as required.

Take $X=D\wedge E$, $Y=D$, $C=E$ for one direction of the equality. For the other use Lemma~\ref{lem:chart-intervals-meet} under $B=D\vee E$. In an interval all meets exist by its lower endpoint and the same lemma. If $A\Le C$ in that interval and $B$ is also in it, then
\begin{equation*}
    A\vee(B\wedge C)\Le(A\vee B)\wedge C.
\end{equation*}
Apply the rank equality twice on each side. Since $A\wedge(B\wedge C)=A\wedge B$ and $(A\vee B)\vee C=B\vee C$, the ranks agree. By Lemma~\ref{lem:chart-nodes-rank-drop} the two nodes are equal.
\end{proof}

In Chapter~\ref{ch:congruences} we needed only the first level of an interval. Later we will follow all the ancestors of a node, in many components and at different addresses. The first level estimate by itself would bound their number by counting all chains. Modularity allows us to count the elements at each height directly.

\begin{lemma}\label{lem:chart-intervals-ancestor-bound}
In an interval $[D,B]$ of length $d=r(D)-r(B)$ the number of nodes $X$ at height $k=r(D)-r(X)$ is at most the number $G_q(d,k)$ of $k$-subspaces of $F^d$. Equality at every height is possible. Write $h_*$ for the maximum number of strict ancestors of one node, with zero allowed. Then
\begin{equation*}
    1+h_*\Le 16q^{\lfloor R^2/4\rfloor}.
\end{equation*}
\end{lemma}

\begin{proof}
Use height in the interval, increasing from zero to $d$. It satisfies the valuation identity by Corollary~\ref{cor:chart-intervals-modular}. Call elements at heights $1$ and $d-1$ atoms and coatoms respectively.

\textup{(1)}\enspace \emph{Coatoms missing an atom.} For $d\Ge1$ fix an atom $E$. At most $q^{d-1}$ coatoms fail to contain $E$. This is immediate for $d=1$. For $d\Ge2$ take $Z\Ge E$ of height two. For a coatom $Y$ missing $E$ we have $Z\vee Y=B$.
Thus $Z\wedge Y$ has height $2+(d-1)-d=1$. It is an atom different from $E$, with at most $q$ choices by Lemma~\ref{lem:chart-boundaries-line}. Above each choice $Z\wedge Y$, in the interval ending at $B$, the element $Y$ is a coatom missing its atom $Z$. Induction gives at most $q^{d-2}$ choices per case.

\textup{(2)}\enspace \emph{Counting a level.} Use induction on $d$ with the endpoints clear. Fix an atom $E$. Among nodes at height $0<k<d$, those containing $E$ number at most $G_q(d-1,k-1)$ by induction in $[E,B]$. Every other node $X$ gives a join $X\vee E$ of height $k+1$, by Corollary~\ref{cor:chart-intervals-modular}. There are at most $G_q(d-1,k)$ possible joins. For a given join, $X$ is a coatom missing $E$ below it, giving at most $q^k$ choices. The same decomposition for subspaces at a fixed line gives
\begin{equation*}
    G_q(d,k)=G_q(d-1,k-1)+q^k G_q(d-1,k).
\end{equation*}
Indeed complements of the fixed line in a given $(k+1)$-space are graphs of maps from one complement to the line. This proves the bound. With trivial kernel and $D=T(U,0)$, $\dim U=d\Le R$, the interval up to $\SL(V)$ consists exactly of the $T(U',0)$ for $U'\Le U$, since over a trivial kernel each node equals its scalar. In this order $U'$ has codimension $k$ in $U$ exactly at height $k$. Taking annihilators in $U^\vee$ gives equality at every height.

\textup{(3)}\enspace \emph{Summing.} Counting ordered independent lists and dividing by the number of ordered bases gives
\begin{equation*}
    G_q(d,k)=q^{k(d-k)}
          \prod_{i=1}^{k}\frac{1-q^{-(d-k+i)}}{1-q^{-i}}
          \Le4 q^{k(d-k)}.
\end{equation*}
Indeed the product of denominator factors after the first is at least $1-\sum_{i\Ge2}2^{-i}=1/2$. For $k=\lfloor d/2\rfloor-a$, $a\Ge0$, the loss from $\lfloor d^2/4\rfloor$ in the exponent is $a^2$ or $a(a+1)$ according as $d$ is even or odd. Each is at least $a$. By symmetry,
\begin{equation*}
   \sum_{k=0}^d G_q(d,k)
   \Le 8q^{\lfloor d^2/4\rfloor}\sum_{a\Ge0}q^{-a}
   \Le 16q^{\lfloor d^2/4\rfloor}.
\end{equation*}
Finally take $B=G^\infty$ of rank zero by Lemma~\ref{lem:chart-nodes-record-terminal}.
\end{proof}
\fi

\section{The tests on two trees}\label{sec:chart-correction}
\ifoutline\else

We give a version of the simultaneous correction of \citet[Appendices~P.9 and~Q.3]{HJSub26}. There are two rooted trees. A vertex of the \emph{component tree} labels a coordinate of a tuple. Its edges impose the equations in Definition~\ref{def:chart-tuples-tree}. A vertex of the \emph{block tree} tells us which maps we may have to read. A test uses maps along one path of blocks. There is no reason why the components of those maps should lie on one path of the component tree.

Here is the situation that will arise in Chapter~\ref{ch:differences}. We want to change the map at one position in an ordered list. Some positions have already been read. We place all their readings at the root of the block tree. Two chains of subgroups account for the upper nodes of these readings. One chain follows the earlier addresses. The other follows the pointers in the component tree. After this block, the upper node can change with each new address. We need a way of keeping the previous maps while passing to each of the new blocks.

\begin{definition}\label{def:chart-correction-allowance}
Assume $n\Ge100(R+1)+100$. Use a finite $p$-cover over $\SL_n(q)$ with its formal chart of cap $R$. Fix the component tree and its passing group $\cT$ as in Definition~\ref{def:chart-tuples-tree}, with height at most $j$. Take positive integers $w_0,t$ with $2w_0\Le t$. The following data specify the maps to be assigned.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A second finite rooted tree has blocks $\delta$, root $\beta$, and one node $B_\delta$ per block. Require $r(B_\delta)+w_0\Le R$. For each child $\eta$ of $\delta$ require
\begin{equation*}
    B_\eta\Le B_\delta,\qquad
    r(B_\eta)-r(B_\delta)\Le w_0.
\end{equation*}
\item At the root take two increasing chains of nodes starting at $B_\beta$. Call the joins of one node from each chain \emph{centers}. Refine each chain so that consecutive nodes are related by a parent edge, retaining all the old members. This may add centers. Only joins of pairs, one from each refined chain, are used.
\item At each block there are occurrences, each labeled by a component $u$ and a node $E$. Distinct occurrences may have the same label. For every occurrence at $\delta$ require some node $C_0$ such that
\begin{equation*}
    B_\delta\Le C_0,\qquad E\Le C_0,\qquad
    r(E)-r(C_0)\Le w_0.
\end{equation*}
At $\delta=\beta$ require that $C_0$ be a center. At later blocks it can be arbitrary. The reading is a whole map at $E$ in component $u$.
\end{enumerate}
A test at $\eta$ may use any occurrences on the path from $\beta$ through $\eta$ for which there is a node $Z$ below all their nodes with
\begin{equation*}
    Z\Le B_\eta,\qquad r(Z)-r(B_\eta)\Le t.
\end{equation*}
One passing tuple must represent all the readings of the test. The tuple can depend on the test. The assignment to each occurrence is made once for the entire tree. In an application the root can carry readings already made along a path leading to the correction.
\end{definition}

The rank difference allowed for a test will be $t$. The length bound in the descent lemma is a second parameter. For the common first member $B_\beta$ we allow a rank drop of $t$. For any other member of either chain we allow a drop of $w_0+1$. Thus it suffices to enlarge $t$ by at most two for the descent.

\begin{definition}\label{def:chart-correction-cutoff}
Put $t_+=\max\{t,2(w_0+1)\}$. Use $m,\tau,\eta,\ell,b$ from Definition~\ref{def:chart-gauge-parameters} and Definition~\ref{def:chart-gauge-stage} with parameters $R,j,t_+,q$, so that $\ell=2^{\lceil t_+\log q\rceil}$. The numerical parameter $\eta$ there is unrelated to a block. Put
\begin{equation}\label{eq:chains-cutoff}
    \rho=\lceil\log(1+j(2R+1))\rceil,\quad c_q=1+\rho+b=O\bigl((R+1)\bigl((t+1)\log(2q)+\log(2+R+j)\bigr)\bigr).
\end{equation}
The bound follows from~\eqref{eq:congruences-height} with $t_+$ in place of $t$. The first derived step ensures zero output or passage of an incoming edge by Lemma~\ref{lem:chart-tuples-extend-identity}. We allow $\rho$ derived steps for the entire component tree by Lemma~\ref{lem:chart-tuples-root-lift} and $b$ for descent. The latter bound uses the absolute cap in the number of stages and the local difference $t_+\Le t+2$ for the size and height of each parent list.
\end{definition}
\fi

\section{Reaching the root readings}\label{sec:chains-centers}
\ifoutline\else

For a node $X$ we will choose a single upper node $H_X$ and allow every first step from $X$ towards $H_X$. If $X\Le Y$ implies $H_X\Le H_Y$, the two edges required at the join of two allowed parents will be present. We use this observation with an upper node defined by the members of the two chains individually. In particular we do not have to examine the set of all pairs of members.

\begin{lemma}\label{lem:chart-correction-centers}
Put $\delta_X(A)=r(X)-r(X\vee A)$. Define $H_X$ as the join of $X$ with the following nodes.
\begin{itemize}[leftmargin=1.8em]
\item Include $B_\beta$ if $\delta_X(B_\beta)\Le t$.
\item Include each member $A$ of either refined chain with $\delta_X(A)\Le w_0+1$.
\end{itemize}
Allow all parent edges from $X$ to nodes below or equal to $H_X$. Use $t_+$ of Definition~\ref{def:chart-correction-cutoff} as the length bound in Definition~\ref{def:chart-free-edges}.

Write
\begin{equation*}
    I(B)=\{X\Le B:r(X)-r(B)\Le t\}.
\end{equation*}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The allowed edges on the whole chart satisfy Definition~\ref{def:chart-free-edges}. They include all internal parent edges of $I(B_\beta)$. For any $B$, the internal parent edges of $I(B)$ form a system satisfying those same two conditions on $I(B)$.
\item For every root occurrence at $E$, each $Z\in I(B_\beta)$ with $Z\Le E$ has an allowed path to $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The upper node.} By Corollary~\ref{cor:chart-intervals-modular}, $\delta_X(A)$ is nonincreasing in $X$. Consequently every term included at $X$ by either rule is included at $Y\Ge X$ as well. This gives $H_X\Le H_Y$. If no chain member is included by the second rule, the first gives a drop of at most $t$. Otherwise the two largest included chain members, one from each chain, suffice since both chains start at $B_\beta$. Indeed if one member qualifies, $B_\beta$ qualifies in both chains. Writing $A,A'$ for the two maxima gives
\begin{equation*}
      r(X)-r(H_X)=\delta_X(A)+\delta_{X\vee A}(A')
             \Le \delta_X(A)+\delta_X(A')\Le 2(w_0+1).
\end{equation*}
In either case $r(X)-r(H_X)\Le t_+$.

For distinct allowed parents $Y,Y'$ of $X$ we have $Y\vee Y'\Le H_X\Le H_Y,H_{Y'}$. Both required edges are parent edges by Lemma~\ref{lem:chart-boundaries-exchange} and both are allowed. On $I(B_\beta)$ the first rule includes all internal parent edges. In any $I(B)$ the constant upper node $B$ gives the same two properties since the join of two internal parents stays in $I(B)$ and $t\Le t_+$.

\textup{(2)}\enspace \emph{A path to each reading.} Write $C_0=A_1\vee A_2$ for a center of the occurrence with $A_i$ in chain $i$. Suppose $Z\Le X<E$. We show $E\wedge H_X>X$, which gives an allowed parent below or equal to $E$. The meet exists by Lemma~\ref{lem:chart-intervals-meet} since $X$ lies below both nodes.

Suppose to the contrary that $E\wedge H_X=X$. For any $A\Le C_0$ with $A\Le H_X$ we then have $E\wedge(X\vee A)=X$. By Corollary~\ref{cor:chart-intervals-modular},
\begin{equation*}
    \delta_X(A)=r(E)-r(E\vee A)\Le r(E)-r(C_0)\Le w_0.
\end{equation*}
Start at $B_\beta$, which lies in $H_X$ by the first rule since $Z\in I(B_\beta)$ and $Z\Le X$. Indeed $\delta_X(B_\beta)\Le\delta_Z(B_\beta)=r(Z)-r(B_\beta)\Le t$. Going up either chain as far as $A_i$, each next member raises $\delta_X$ by at most one by Lemma~\ref{lem:chart-boundaries-exchange}. Hence it too lies in $H_X$ by the second rule. This gives $E\Le C_0\Le H_X$, a contradiction. Thus there is a step whenever $Z\Le X<E$. Each step lowers rank by one, so we reach $E$ after $r(Z)-r(E)$ steps.
\end{proof}

The two terms in $t_+$ come from separate requirements of this lemma. Each can be attained. To see this, use the interval of Lemma~\ref{lem:chart-intervals-ancestor-bound} with trivial kernel, identified with the subspace lattice of $U^\vee$. We take $R$ large enough for the nodes used below and for the margin $w_0$ at the root.

If $\dim U=t$ and $B_\beta$ is the top, all edges from the bottom to the lines are internal to $I(B_\beta)$. Their upper endpoints generate the top. A common upper node therefore requires a drop of $t$.

Next take the bottom as $B_\beta$ and put
\begin{equation*}
               U^\vee=P\oplus Q,\qquad \dim P=\dim Q=w_0+1.
\end{equation*}
Use a complete flag in each summand as one of the two chains. Both $P$ and $Q$ are centers, by pairing the last member of one chain with the first member of the other. In each summand take the lines of a basis as the nodes of root occurrences. Each has codimension $w_0$ in its center. From $Z=B_\beta$ the only path to a given line consists of its one parent edge. These edges together require the whole space as an upper bound, a drop of $2(w_0+1)$. Figure~\ref{fig:two-flags} illustrates the case $w_0=1$.
\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
     up/.style={draw=Ink!48,line width=.6pt},
     branch/.style={draw=Accent,line width=.95pt},
     point/.style={draw=Ink!58,fill=white,minimum width=1.05cm,minimum height=.51cm,inner sep=1pt,rounded corners=2pt},
     key/.style={point,draw=Accent!85,fill=Accent!7}]
    \node[key] (bottom) at (0,0) {$0$};
    \node[point] (l1) at (-4,1.36) {$L_1$};
    \node[point] (l2) at (-1.44,1.36) {$L_2$};
    \node[point] (m1) at (1.44,1.36) {$M_1$};
    \node[point] (m2) at (4,1.36) {$M_2$};
    \node[key] (p) at (-2.72,2.55) {$P$};
    \node[key] (q) at (2.72,2.55) {$Q$};
    \node[key,minimum width=1.8cm] (all) at (0,3.73) {$P\oplus Q$};
    \foreach \v in {l1,l2,m1,m2} {\draw[gi arrow] (bottom) -- (\v);}
    \draw[up] (l1)--(p)--(l2);
    \draw[up] (m1)--(q)--(m2);
    \draw[up,dashed] (p)--(all)--(q);
\end{tikzpicture}

    \caption{Four required parent edges at the bottom. The lines $L_1,L_2$ span $P$, and $M_1,M_2$ span $Q$. The dashed inclusions up to the common upper bound have length two.}
    \label{fig:two-flags}
\end{figure}

The same proof works for $h\Ge1$ chains starting at $B_\beta$ and centers formed from one member of each chain. Use $\max\{t,h(w_0+1)\}$ as the length bound. The join of the qualifying maxima has drop at most $h(w_0+1)$ by successive applications of Corollary~\ref{cor:chart-intervals-modular}. If $E\wedge H_X=X$, the argument up each chain still puts its designated member in $H_X$. Taking $h$ independent summands in the example gives the corresponding lower bound for this path requirement.
\fi

\section{Keeping earlier readings}\label{sec:chains-inheritance}
\ifoutline\else

In the first block we will have a table of words on the whole chart. In later blocks we will only have a table on $I(B_\delta)$. A subgroup $E$ at which a map has been read need no longer be in this set. Its meet with $B_\delta$ will be there. On passing to a child we keep the old words on the intersection of the two sets, which suffices for all previous readings.

\begin{lemma}\label{lem:chart-correction-inheritance}
Fix a component $v$ with its subtree group $\cT_v$ and a single surjection $\theta:\cF\to\cT_v$ with $\cF$ free. For a word $w$ write $g(w)\in\cT$ for the extension by identities of $\theta(w)$. Denote full preimages by tildes as in Lemma~\ref{lem:chart-free-descent}, and use~\eqref{eq:chains-cutoff} throughout.

Suppose that for each allowed edge $X\to Y$ of Lemma~\ref{lem:chart-correction-centers} the words $w_X$ on the original chart satisfy
\begin{equation*}
    w_Y^{-1}w_X\in\Psi_{\tau-r(X)}(\widetilde K_Y).
\end{equation*}
Use the map of $g(w_E)$ at each root occurrence labeled by $(u,E)$, in its component $u$.

These root readings extend to an assignment passing every test of Definition~\ref{def:chart-correction-allowance}. The tuple for each test can have its entire initial output zero and be the identity outside the subtree of $v$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Inheritance at one child.} At block $\delta$ we keep words $w_X^\delta$ on $I(B_\delta)$ with the indicated congruences on all internal parent edges. Start with the given table restricted to $I(B_\beta)$ by Lemma~\ref{lem:chart-correction-centers}. As in Lemma~\ref{lem:chart-free-descent} the congruences hold along every upward path of internal edges. In particular if $X\Le Y$ in this region, then for every component $u$,
\begin{equation*}
    g(w_Y^\delta)_u^{-1}g(w_X^\delta)_u\in C\cap Y.
\end{equation*}
Here $C$ is the normal subgroup used for whole maps. This follows by projecting $\widetilde K_Y$ and applying Lemma~\ref{lem:chart-tuples-extend-identity}.

At a child $\eta$ retain the parent's table on
\begin{equation*}
    I(B_\eta)\cap I(B_\delta).
\end{equation*}
This intersection is upward closed in $I(B_\eta)$ since $B_\eta\Le B_\delta$. Indeed for $X$ in the intersection and $X\Le Y\Le B_\eta$ we have $r(Y)-r(B_\delta)\Le r(X)-r(B_\delta)\Le t$. Every internal edge there already satisfies the congruence. By Lemma~\ref{lem:chart-correction-centers} and Lemma~\ref{lem:chart-free-descent}, extend the words to all of $I(B_\eta)$, using the same free group, stages and bound $t_+$. Copying words on the intersection leaves their absolute ranks and hence their stages unchanged. Perform this construction separately for each child. A node outside the intersection can have different words in two branches, since a test visits only one branch.

\textup{(2)}\enspace \emph{A reading through any later block.} For an occurrence at $\gamma$ with label $(u,E)$ and a descendant block $\eta$, allowing $\eta=\gamma$, use
\begin{equation*}
    E_\eta=E\wedge B_\eta.
\end{equation*}
The upper node $C_0$ at $\gamma$ contains $B_\eta\Le B_\gamma$ and $E$. The existence and rank bound in Lemma~\ref{lem:chart-intervals-meet} apply since
\begin{equation*}
    r(B_\eta)+r(E)-r(C_0)\Le r(B_\eta)+w_0\Le R.
\end{equation*}
Thus $r(E_\eta)-r(B_\eta)\Le w_0$. We have $E_\eta\in I(B_\eta)$ since $w_0\Le t$. For $\gamma\ne\beta$ assign the map of $g(w^\gamma_{E_\gamma})$ \emph{at $E$} in component $u$. For $\gamma=\beta$ this rule gives the prescribed map too. Indeed there is an allowed path from $E_\beta$ to $E$ by Lemma~\ref{lem:chart-correction-centers}, so multiplication of edge differences gives agreement at $E$.

On passing from a block $\delta$ at or below $\gamma$ to its child $\eta$ we have
\begin{equation*}
    E_\eta\Le E_\delta,\qquad
    r(E_\eta)-r(B_\delta)\Le 2w_0\Le t.
\end{equation*}
The first inclusion follows because $E_\eta$ is below both $E$ and $B_\delta$. The second bound adds the change of the upper node to the distance from $E_\eta$ to $B_\eta$. Hence $E_\eta$ lies in the intersection, so its word is inherited. In the parent table the path from $E_\eta$ to $E_\delta$ gives agreement at $E_\delta$, and therefore at $E$ by Lemma~\ref{lem:chart-maps-composition}. It follows by induction that $g(w^\eta_{E_\eta})$ reads the originally assigned map at $E$.

\textup{(3)}\enspace \emph{One tuple per test.} At endpoint $\eta$ choose the node $Z\in I(B_\eta)$ of the test. For every occurrence in it we have $Z\Le E_\eta$ since $Z\Le E$ and $Z\Le B_\eta$. By the internal congruences and part 2, the single tuple $g(w_Z^\eta)$ gives all the requested whole maps. By Lemma~\ref{lem:chart-tuples-extend-identity} it has the required zero output and is the identity outside the subtree. The same argument applies to an empty test.
\end{proof}
\fi

\section{Changing one map}\label{sec:chains-correction}
\ifoutline\else

We now change a single map by a loop in the group $W_\Delta(U;J)$ of Definition~\ref{def:chart-tuples-loop}. We must preserve some earlier maps. We call the corresponding occurrences protected. In the component subtree where we make the change, we prescribe the identity word at every node containing a protected one.

\begin{theorem}\label{thm:chart-correction-correction}
Use the trees of Definition~\ref{def:chart-correction-allowance} and the cutoff $c_q$ in~\eqref{eq:chains-cutoff}. At the root of the block tree fix an occurrence labeled by $(v,\Delta)$. Use $U$ and an intersection $J$ at this key as in Definition~\ref{def:chart-tuples-loop}. Specify any collection of protected root occurrences. Let $\cY$ be the upward closure in the full chart of their nodes from components in the subtree rooted at $v$. Suppose
\begin{equation*}
    E\Ge\Delta,\quad E\in\cY
                \quad\Longrightarrow\quad J\Le E.
\end{equation*}
For every $w\in W_\Delta(U;J)^{[c_q]}$ there is an assignment of whole maps to all occurrences with these properties.
\begin{itemize}[leftmargin=1.8em]
\item At the selected occurrence it fixes the name and represents $w$.
\item It is the identity at the protected occurrences and in all components outside the subtree at $v$.
\item For each test of Definition~\ref{def:chart-correction-allowance}, some passing tuple represents all its assigned maps and has entire initial output zero.
\end{itemize}
The assignment may depend on the protected collection and on $w$. The same cutoff works for all of them.
\end{theorem}

\begin{proof}
If $w=1$ use identity maps. Otherwise $\Delta\notin\cY$, since $J\Le\Delta$ would give $U\cap J\cap N_G(\Delta)=U\cap\Delta$ and hence a trivial quotient. Use $\cT_v$ of Definition~\ref{def:chart-tuples-subtree} with root subgroup $U^{[1]}$. Lift $w$ to $b_0\in B_\Delta(U;J)^{[c_q]}$ by surjectivity on derived groups. Since $c_q=1+\rho+b$ and $\rho_v\Le\rho$, by Lemma~\ref{lem:chart-tuples-root-lift},
\begin{equation*}
    b_0\in \operatorname{pr}_v\bigl((K_J)^{[b]}\bigr).
\end{equation*}
Choose a free epimorphism $\theta:\cF\to\cT_v$. As $\widetilde K_J$ maps onto $K_J$, take $f\in(\widetilde K_J)^{[b]}$ mapping to $b_0$ at $v$.

Prescribe the word $1$ on $\cY$ and $f$ on $\{D:D\Ge\Delta\}\setminus\cY$. The union is upward closed. The value at $\Delta$ is $f$. We verify the congruences even for every comparable pair in this union. For two comparable prescribed nodes $D<E$ with different words the lower one has word $f$ and the upper one lies in the intersection $\cY\cap\{E:E\Ge\Delta\}$. Thus $J\Le E$, so $K_J\Le K_E$ and the same inclusion holds for their full preimages. The required congruence follows from
\begin{equation*}
    f\in(\widetilde K_E)^{[b]}
         \Le\Psi_\tau(\widetilde K_E)
         \Le\Psi_{\tau-r(D)}(\widetilde K_E),
\end{equation*}
by Lemma~\ref{lem:chart-gauge-stage}. Equal words need no check. Apply Lemma~\ref{lem:chart-free-descent} on the edges of Lemma~\ref{lem:chart-correction-centers}. The word at $\Delta$ is still $f$, and every protected root occurrence in the component subtree has word $1$. Reading the extended tuples gives the first two conclusions at the root by Lemma~\ref{lem:chart-tuples-extend-identity}. Apply Lemma~\ref{lem:chart-correction-inheritance} for all later blocks and all tests. Each later individual reading is from a tuple extended by identities as well, so the entries outside the component subtree are still identities.
\end{proof}

The depth of the block tree does not enter~\eqref{eq:chains-cutoff}. Passing to a child retains the same stages. In the next part we study the linear conditions imposed by comparing maps up to a single abelian quotient. Which relations among them already follow from those on small sets of positions?
\fi
\space%
\fi

\ifnum\LastChapter>41
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{Linear relations on subspaces}\label{part:relations}
\chapter{Placements of paired frames}\label{ch:moments}
\ifoutline\else
Choose a vector $v$ and a linear form $\lambda$ on the same vector space, with $\lambda(v)=1$. Consider formal linear combinations of these choices, identifying two combinations if they give the same value on every polynomial test of degree at most $D$. For sufficiently large ambient dimension we want to express each combination as a sum of others, each supported on a proper subspace with a chosen complement. We must do so compatibly for many subspaces at once. The chosen complements determine how we include the linear forms.

Place $s$ vectors in the columns of $A$ and $s$ forms in the rows of $B$. We call the pair a placement if $BA=I_s$. To record compatibility as the supporting spaces vary we use chains of paired frames. To move the data into proper subspaces we use linear combinations of placements. Chapter~\ref{ch:placements} combines the two operations.

We begin with the chains. The main point is an integral homology calculation for any selected set of ranks. In the second half we turn to the linear combinations. We follow the partial injection argument of \citet[Appendix~U.4]{HJSub26}. The difficulty is that a partial injection need not give a placement on the whole source. We reserve extra axes and restore the pairing on each individual term. Two signed sums then remove the extra entries from every moment that we have to preserve.
\fi

\section{Chains with coefficients at the first vertex}\label{sec:flags-interval}
\ifoutline\else

Enlarging a paired frame narrows the group still allowed to act. Later a flag of frames will carry additional choices, for instance a choice of subgroup above each frame. Following \citet[Appendix~T.1]{HJSub26} we compare the two kinds of flags by a complex with two augmentations. Fix either flag and vary the other. All orders are finite. Chains have integer coefficients unless a coefficient system is specified.

\begin{definition}\label{def:flags-interval-chains}
A covariant system $M$ on a poset $P$ assigns an abelian group $M(x)$ to each $x$ and homomorphisms $M(x\Le y)$ to comparable pairs, with the identities for equalities and
\begin{equation*}
       M(y\Le z) M(x\Le y)=M(x\Le z)\qquad(x\Le y\Le z).
\end{equation*}
The normalized chain group in degree $r\Ge 0$ is
\begin{equation*}
    C_r(P,M)=
    \bigoplus_{x_0<\cdots<x_r} M(x_0).
\end{equation*}
Write the boundary as the sum of the signed faces. Face $i$ deletes $x_i$ with sign $(-1)^i$. Face zero applies the incidence from $x_0$ to $x_1$ when $r>0$, and all other faces leave the entry unchanged. When maps $M(x)\to B$ commute with incidences, we may place $B$ in degree $-1$ and use those maps for the augmentation.
For constant $M=B$ we use the identity augmentation. We write $C_r(P)$ for the case $M=\Z$.

For example, with $m\in M(x)$ the two endpoints of an oriented edge enter in different summands,
\begin{equation*}
    \partial(m,x<y)=(M(x\Le y)m,y)-(m,x).
\end{equation*}
Thus a boundary of edges identifies the class of a local entry with the class of its transport to any larger vertex.

We write $H_i=\ker\partial_i/\im\partial_{i+1}$ for the homology. Exactness through $j$ means vanishing of homology in each degree through $j$, including $-1$ in an augmented complex. An order is acyclic through $j$ if its augmented integral chains are exact through $j$.
Acyclicity through $-1$ means nonemptiness. Degrees below $-1$ impose no condition. We use the same conventions for abstract simplicial complexes, with the empty simplex in degree $-1$.
Repeating a vertex of an ordered flag gives zero in normalized chains.
\end{definition}

Composing two deletions in the two possible orders gives the same incidence with opposite signs. This includes deleting the first two vertices by the composition rule. Thus $\partial^2=0$. In a complex with an augmentation the map out of degree zero also kills the boundaries of edges.

Two maps of complexes $f,g$ are chain homotopic if there are maps $H$ increasing degree by one with $g-f=\partial H+H\partial$. They induce the same maps on homology since they differ by a boundary on every cycle.

For a compatible order map we apply the map to each vertex, using zero when two images coincide. More precisely, for systems $M$ on $P$ and $N$ on $Q$, an order map $f:P\to Q$ requires homomorphisms $M(x)\to N(f(x))$ commuting with incidences. We use this homomorphism at the first vertex. In a repeated image flag all faces still have repetitions, except possibly the two deleting a member of a single repeated pair. Those two faces cancel since the incidence at an equality is the identity.

\begin{lemma}\label{lem:flags-interval-prism}
Suppose two order maps $f,g:P\to Q$ satisfy $f(x)\Le g(x)$ at each $x$. For integral chains the induced maps are chain homotopic by a homotopy preserving the augmentations.
For covariant coefficients the formula holds if the entry at $x$ is mapped naturally to the coefficient at $f(x)$ and then by incidence to that at $g(x)$. For augmented chains assume a common map on the augmentation groups compatible with these coefficients. In particular a terminal object $t$ gives exactness with the augmentation to $M(t)$.
An initial or a terminal object gives acyclicity in all degrees for constant coefficients.
\end{lemma}

\begin{proof}
On a flag $x_0<\cdots<x_r$, use the signed sum
\begin{equation*}
    \sum_{i=0}^r(-1)^i
    (f(x_0),\ldots,f(x_i),g(x_i),\ldots,g(x_r)).
\end{equation*}
Take the coefficient at the displayed first vertex and set the homotopy to zero in degree $-1$. In the boundary, faces away from the repeated index cancel against the terms from the boundary of the input.
Deleting $f(x_i)$ at the change of maps has sign $+1$ and deleting $g(x_i)$ has sign $-1$. The only such faces which do not cancel with the adjacent changes are the first and last. They give $g-f$. For a face deleting the first vertex, naturality and composition of incidence give these same cancellations.
The formula descends past repeated vertices because their two exceptional faces cancel. For a terminal object use $f$ equal to the identity and $g$ constant at $t$.
The latter map factors through the exact augmented one-point complex. With constant coefficients a constant map at an initial object is comparable in the other direction.
\end{proof}
\fi

\section{Two augmentations}\label{sec:moments-comparison}
\ifoutline\else

Consider a family of chains indexed by two flags. We can forget the first flag by an augmentation in the first direction. If the choices of the forgotten flag form an acyclic order in a suitable range, this operation induces an isomorphism on homology. Doing this in two directions compares the two individual complexes. Here is the precise degree range. The flags need not come from orders for the first lemma.

We recall how we use the homology sequence of a pair of complexes. For a subcomplex $A$ of $B$, the relative chains are $B/A$. In the sequence
\begin{equation*}
 H_i(A)\longrightarrow H_i(B)\longrightarrow H_i(B/A)
       \longrightarrow H_{i-1}(A)\longrightarrow H_{i-1}(B),
\end{equation*}
the connecting map lifts a relative cycle to $b\in B_i$ and takes the class of $\partial b$ in $A$. Another lift changes this boundary by a boundary in $A$, and adding a relative boundary leaves the class unchanged. A relative cycle comes from a cycle precisely when one can subtract an element of $A_i$ from $b$ to make its boundary zero. The kernel at $H_{i-1}(A)$ consists of the classes of boundaries of lifts of relative cycles, and a cycle in $B$ vanishing in relative homology differs from one in $A$ by a boundary in $B$. This proves exactness.

\begin{lemma}\label{lem:flags-interval-comparison}
Let $D_{h,k}$, $h,k\Ge 0$, have commuting horizontal and vertical boundaries $\partial_h,\partial_k$, each squaring to zero. Use total degree $h+k$ and total boundary $\partial_h+(-1)^h\partial_k$. Suppose the horizontal rows augment to a complex $U_k$ by maps $D_{0,k}\to U_k$ commuting with the vertical differential. Fix $j\Ge-1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item If every augmented row at $k$ is exact in degrees $-1\Le h\Le j-k$, the total augmentation induces an isomorphism on ordinary homology through $j$. It also induces a surjection in degree $j+1$.
\item Suppose also that the vertical columns augment to a complex $W_h$ by maps commuting with the horizontal differential and that each augmented column at $h$ is exact in degrees $-1\Le k\Le j-h$. Then $U$ and $W$ have isomorphic homology through $j$. If both augment further to one group and the maps there agree on $D_{0,0}$, their augmented homologies agree through $j$ as well, including degree $-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One augmentation.} Put $U_k$ at $h=-1$, where the vertical boundary in the total complex has the minus sign. In a cycle of total degree $n\Le j$, take the greatest $k$ with a nonzero component.
Its horizontal boundary is zero, including by convention at $h=-1$. Since $h=n-k$, row exactness supplies a primitive at $(h+1,k)$. In the last possible row $k=j+1$ only surjectivity at $h=-1$ is needed. Subtracting its total boundary removes the component and introduces terms only with smaller $k$.
Repetition fills the cycle. The enlarged total complex thus has zero homology through $j$. Its subcomplex in column $-1$ is $U$ shifted down by one, and the quotient is the original total complex.
Write $T$ for the original total complex and $T^+$ for the enlarged one. The homology sequence contains
\begin{equation*}
 H_n(T^+)\longrightarrow H_n(T)\longrightarrow H_n(U)
      \longrightarrow H_{n-1}(T^+).
\end{equation*}
The middle map is the connecting map. It is the total augmentation since the new part of the boundary of a lift comes exactly from $D_{0,n}\to U_n$. The outer groups vanish for $n\Le j$, and the last one still vanishes at $n=j+1$.

\textup{(2)}\enspace \emph{Comparison.} Multiplication of bidegree $(h,k)$ by $(-1)^{hk}$ exchanges the two total sign conventions. Apply the first part in both directions. At degree zero the two maps commute with the further augmentations.
Their images in the common target agree by surjectivity even when $j=-1$. For $j\Ge 0$ the ordinary degree-zero isomorphisms identify the kernels of these further maps too.
\end{proof}

To compare two orders we require a single inequality between the last ordinary vertex and the image of the first vertex of the other flag. We use the direction of the coefficient maps to set the inequality. It lets us send the coefficient at the first ordinary vertex through every vertex of the ordinary flag to the image of the other first vertex.

\begin{corollary}\label{cor:flags-interval-mixed-flags}
Let $X:\cD\to P$ be order preserving, $\mathcal{O}\subseteq P$ an induced suborder and $Q$ a covariant system on $P$. Assume the following exactness conditions for $j\Ge -1$.
\begin{itemize}[leftmargin=1.8em]
\item At each $x\in\cD$, the $Q$-chains on $\{W\in\mathcal{O}:W\Le X(x)\}$ augmented to $Q(X(x))$ are exact through $j$.
\item For each $W'\Le W$ in $\mathcal{O}$, the chains on $\{x\in\cD:W\Le X(x)\}$ with constant coefficient $Q(W')$ are exact through $j$ with the identity augmentation.
\end{itemize}
Then the $Q$-chains on $\mathcal{O}$ and the $Q\circ X$-chains on $\cD$ have isomorphic homology through $j$, including the augmented version for any common augmentation of $Q$ on $P$.
\end{corollary}

\begin{proof}
Call the flags in $\mathcal{O}$ ordinary and those in $\cD$ decorated. Couple them using the double complex
\begin{equation*}
    D_{h,k}=
    \bigoplus_{\substack{W_0<\cdots<W_h,\ x_0<\cdots<x_k\\ W_h\Le X(x_0)}} Q(W_0).
\end{equation*}
The two face operations commute and preserve the inequality. Deleting $W_0$ acts by incidence on the entry, and deleting $x_0$ leaves the entry unchanged.
For a fixed decorated flag the first augmentation is incidence to $Q(X(x_0))$. For a fixed ordinary flag the vertical column is the complex on $\{x:W_h\Le X(x)\}$ with constant coefficient $Q(W_0)$ and the identity augmentation. Apply the second hypothesis with $W'=W_0$ and $W=W_h$.
Their complexes satisfy Lemma~\ref{lem:flags-interval-comparison}, with the same further augmentation by functoriality.
\end{proof}

Both endpoints in the second hypothesis matter even for one edge. Let $\mathcal O=P=\{a<b\}$ with $Q(a)=\Z$ and $Q(b)=0$. Take $\cD$ to have the two edges $c<d_1$ and $c<d_2$. Send $c$ to $a$ and both $d_i$ to $b$. The lower orders have terminal objects. The upper order at $a$ has an initial object. Testing the upper order at $b$ with $Q(b)$ alone would impose no condition. Yet the ordinary and decorated edge boundaries are respectively
\begin{equation*}
     \Z\longrightarrow\Z,\quad m\longmapsto -m,\qquad
     \Z^2\longrightarrow\Z,\quad(m,n)\longmapsto -m-n.
\end{equation*}
There are no $2$-chains, so the two first homology groups differ. The required test at $b$ with $Q(a)$ detects exactly the two disconnected vertices $d_1,d_2$.
\fi

\section{Flags of complementary summands}\label{sec:moments-integral-tools}
\ifoutline\else

A paired frame is the same as a subspace with a specified complement. First we will allow the subspace to range over the nonzero subspaces of a fixed $A$. We resolve the choices of complement one vector at a time, using a product of simplices. Later we will also need the link of a flag. Its chain complex involves a join. We record both calculations over $\Z$ so that we can use the results with torsion coefficients.

\begin{lemma}\label{lem:flags-interval-integral-tools}
For augmented finite free integral complexes, exactness through $r$ at the bottom passes to tensoring with any constant abelian group. If simplicial complexes are acyclic through $r,s$ respectively, their join is acyclic through $r+s+2$.
Here $r$ or $s$ may be $-2$. A product of nonempty simplices, using the usual tensor product of their nonnegative chain complexes with the product augmentation, is acyclic in all degrees.
\end{lemma}

\begin{proof}
Each boundary image is free as a subgroup of a finite free abelian group. When the complex is exact at the bottom term, split the surjection onto that term. Remove this two-term identity summand.
Repeat at every exact degree through $r$. Only a chain complex starting in degree $r+1$ and contractible summands remain. The splittings survive tensoring. With vertices of the first factor ordered first, the augmented chains of a join are the tensor of the two augmented complexes shifted up one degree, using the number of vertices in the first factor for the sign of the second boundary. Explicitly, for a simplex $\sigma$ of dimension $i$ and a simplex $\tau$ of the second factor we have
\begin{equation*}
 \partial(\sigma*\tau)=(\partial\sigma)*\tau+
                         (-1)^{i+1}\sigma*(\partial\tau).
\end{equation*}
The summands with a contractible factor are still contractible, by using its contraction on that factor with the tensor sign.
The residual complex starts in degree $(r+1)+(s+1)+1$. This argument treats the complex consisting of the empty face as the unit for joins. For simplices use the same splitting for the augmented chains, which are contractible by coning to a vertex.
In the nonnegative tensor product each factor leaves one copy of $\Z$ in degree zero and contractible summands. Its surviving copy maps isomorphically under the product augmentation. The empty product is a point.
\end{proof}

\begin{definition}\label{def:flags-interval-splittings}
Let $V$ be finite dimensional over the finite field $E$. For $A\Le V$ let
\begin{equation*}
    \cS(V,A)=\{(U,K): 0<U\Le A,\ U\oplus K=V\},
\end{equation*}
ordered by increasing $U$ and decreasing $K$. The rank is $\dim_E U$. A full paired frame $(U,L)$ (see Definition~\ref{def:chart-frames-frame}) with first space $0<U\Le A$ corresponds to the splitting with $K=L^\perp$. Indeed the evaluation pairing is perfect exactly when $U$ is complementary to $L^\perp$, and the inverse takes $L=K^\perp$.
Taking annihilators reverses the order in the second entry. In the proper splitting order both summands are nonzero.
\end{definition}

When $0<A=V$ the pair $(A,0)$ is a terminal object. For $0<A<V$ there are many possible second summands even at rank $\dim A$. To make the two augmentations work, we need a dimension estimate on the extra conditions imposed by several choices at once. Two choices of a single complement vector differ by just one vector of $A$.

\begin{lemma}\label{lem:flags-interval-relative-splitting}
For $a=\dim_E A\Ge 1$ the order $\cS(V,A)$ is integrally acyclic through $a-2$.
\end{lemma}

\begin{proof}
Induct on $a$. At $a=1$ any complement gives a vertex. Write $V=A\oplus B$ and fix a basis $\cB$ of $B$. A splitting with first space $A$ is specified by a graph over $B$, equivalently a choice of $w_b\in A$ for each $b\in\cB$ giving a basis $(b+w_b)$ of the complement.
Form the product of full simplices on the choices for the individual basis vectors. A cell is a family of nonempty subsets $W_b\subseteq A$ of these choices. Its dimension is
\begin{equation*}
    h=\sum_{b\in\cB} (|W_b|-1).
\end{equation*}
Pair it with a flag of splittings if $b+w$ lies in the last, hence smallest, second summand for every $b$ and every $w\in W_b$. Use the free abelian group on such pairs of a cell and a flag in bidegree $(h,k)$ for flags of dimension $k$, with the product boundary on cells and the usual flag boundary. Both boundaries preserve the condition. Augment the rows to the flag complex and the columns to the product complex, by dropping a vertex of the first or second kind respectively at degree zero.
At a fixed flag the compatible cells are a product of full simplices. Each factor is nonempty since $K+A=V$ for that last splitting. The rows augment exactly by Lemma~\ref{lem:flags-interval-integral-tools}.

For a cell choose $w_b^0\in W_b$ and put
\begin{equation*}
    B_0=\langle b+w_b^0:b\in\cB\rangle,\qquad
    M=\langle w-w_b^0:b\in\cB,\ w\in W_b\rangle\Le A.
\end{equation*}
A compatible splitting is exactly $A=U\oplus D$ with $0<U$, $M\Le D$ and $K=B_0\oplus D$. Indeed $B_0$ is a complement to $A$. Hence $B_0\Le K$ forces the decomposition with $D=K\cap A$. The remaining choices of complement vectors are then exactly the condition $M\Le D$. Conversely, these two inclusions in $K$ give compatibility. For $h=0$ the pair $(A,B_0)$ is terminal. For $h>0$ we have $1\Le\dim M\Le h$. Annihilators in $A^*$ give the map
\begin{equation*}
    (U,K)\longmapsto(D^\perp,U^\perp).
\end{equation*}
It is an order isomorphism from the compatible splittings to $\cS(A^*,M^\perp)$. Indeed $M\Le D$ becomes $D^\perp\Le M^\perp$, and $D^\perp$ is nonzero since $U\ne0$. Taking annihilators again recovers both summands. For $1\Le h\Le a-1$ the dimension $a-\dim M$ is positive and strictly below $a$. Induction gives acyclicity through $a-\dim M-2\Ge a-2-h$.
These are exactly the column ranges in Lemma~\ref{lem:flags-interval-comparison} with $j=a-2$. The two remaining augmentations send vertices to one, so agree on each pair of vertices. The global product of simplices is acyclic, giving the same conclusion in that range for the splittings.
\end{proof}
\fi

\section{Selecting the ranks in a flag}\label{sec:moments-building}
\ifoutline\else

To pass to the proper splittings we first compare with the usual order of subspaces. In a two-dimensional space, for example, the nonzero proper subspaces give just the $|E|+1$ lines. For splittings each line comes with a choice of one of the $|E|$ other lines. Both orders are nonempty, as required in this dimension.

\begin{lemma}\label{lem:flags-interval-building}
The proper splitting order in dimension $n$ is acyclic through $n-3$.
\end{lemma}

\begin{proof}
The statement is vacuous for $n\Le1$. First consider the order of nonzero proper ordinary subspaces. On the set of lines form the simplicial complex of nonempty sets spanning a proper subspace, with the empty face included.
For every flag of proper nonzero spaces the compatible sets of lines in its smallest space form a nonempty simplex. For every nonempty face the compatible flags above its span form a cone.
In the complex of compatible pairs use ordinary simplicial chains on the sets of lines in one direction and flag chains in the other. Deleting a line or a space preserves the condition. Augment by forgetting the single line at $(0,k)$ and by forgetting the single subspace at $(h,0)$. At $(0,0)$ both further augmentations send each compatible pair to one. Thus Lemma~\ref{lem:flags-interval-comparison} identifies the augmented homologies. All sets of at most $n-1$ lines span a proper subspace.
Through dimension $n-2$ the simplicial chains thus agree with those of the whole simplex, proving acyclicity through $n-3$.

Map the proper splitting order to the ordinary order by forgetting $K$. In the disjoint union keep both orders and put $(U,K)\Le A$ precisely for $U\Le A$, with no reverse comparisons.
Sending each splitting to $U$ and fixing the ordinary vertices retracts the union onto the ordinary order. The retraction followed by inclusion is above the identity, so Lemma~\ref{lem:flags-interval-prism} gives the same homology.

Start with the splitting order and add the ordinary vertices in descending dimension. At the addition of $A$ of dimension $a$, the lower order already present is $\cS(V,A)$, and the upper order is the ordinary proper nonzero subspace order of $V/A$.
The link of $A$ consists of the flags which can be enlarged by inserting $A$, with $A$ itself omitted. It is the join of the two orders just described, using the simplicial complexes of their flags. By Lemma~\ref{lem:flags-interval-relative-splitting}, the ordinary calculation and Lemma~\ref{lem:flags-interval-integral-tools} it is acyclic through
\begin{equation*}
    (a-2)+(n-a-3)+2=n-3.
\end{equation*}
When $a=n-1$ the upper link consists of the empty face and the same bound holds. Relative chains at each addition are the augmented link chains shifted up by one, as one sees by putting $A$ first with the orientation sign. In the relative group the face deleting $A$ is zero, and the other faces give minus the link boundary.
Their homology vanishes through $n-2$. Thus all additions preserve augmented homology through $n-3$, proving the result.
\end{proof}

We can now delete ranks, even nonconsecutive ones. We will use that each gap in a flag is a smaller instance of the very same splitting problem.

\begin{lemma}\label{lem:flags-interval-paired-interval}
In the full paired frame order choose any $s$ distinct nonempty proper ranks. Their induced order is integrally acyclic through $s-2$. The assertion holds in any interval between full paired frames with relative ranks. Including either endpoint gives a cone.
\end{lemma}

\begin{proof}
If $s=0$ there is nothing to prove. For comparable splittings $(U,K)\Le(U',K')$, the variable summand is $G=U'\cap K$. One has $U'=U\oplus G$ and $K=G\oplus K'$. Each intermediate splitting is uniquely a splitting of $G$ with the forced $U,K'$ added to its respective parts.
In particular on a flag of $r$ proper vertices the link is the join of the proper splitting orders of the $r+1$ successive gaps, counting the zero and ambient endpoints.
A one-dimensional gap gives the empty face. If the dimensions are $n_i$ with sum $n$, the link is acyclic through
\begin{equation*}
    \sum_i(n_i-3)+2r=n-r-3,
\end{equation*}
by Lemma~\ref{lem:flags-interval-building} and Lemma~\ref{lem:flags-interval-integral-tools}. This is one below the dimension of the link. Every flag extends to one meeting all ranks by choosing bases in the gaps.

Delete one rank. The removed vertices are incomparable, so relative chains for restoring this rank are the direct sum of the augmented chains of their links shifted up one degree.
If the old dimension is $d$, these relative homologies vanish below $d$, and the long exact sequence gives acyclicity below $d-1$ for the remaining complex. For a retained flag $\sigma$ the corresponding operation in its link also deletes an incomparable set of vertices. The link there of a deleted vertex $x$ is the old link of $\sigma\cup\{x\}$. Each maximal flag in the old link uses exactly one vertex of the missing rank, and every retained flag extends over that rank. Thus this link calculation applies in the same way.
Thus the dimension drops by one and acyclicity below dimension persists for every link, including that of the empty face. Iterate to $s$ ranks. Their dimension is $s-1$.
The gap formula gives the relative version. An included endpoint cones off the whole order.
\end{proof}
\fi

\section{Moving a chain to larger frames}\label{sec:moments-shift}
\ifoutline\else

Assign to each flag a set of possible larger frames. There may be no consistent choice of a single frame for each flag. An integral chain suffices. The following form of the carrier argument of \citet[Appendix~T.3]{HJSub26} keeps the same integral choices when we change the coefficient system.

\begin{lemma}\label{lem:flags-interval-shift}
Suppose $P$ and $Q$ are suborders of one order with a covariant coefficient system. To every nonempty flag $\sigma$ of $P$ of dimension at most $j$ assign a suborder $U(\sigma)$ of $Q$ whose elements are above or equal to the first vertex of $\sigma$.
Assume that for every nonempty face $\tau$ of $\sigma$ one has $U(\tau)\subseteq U(\sigma)$ and that $U(\sigma)$ is acyclic through $\dim\sigma-1$.

There is a chain map through degree $j$ with values on each flag in its assigned carrier, given by an integral combination of flags with entries transported by incidence from the input's first vertex.
It preserves any common augmentation. In a larger suborder containing the old flags and their carriers it agrees with inclusion up to chain homotopy through degree $j$ whenever that suborder contains their cones from the first vertices.
\end{lemma}

\begin{proof}
Choose an integral zero-chain of augmentation one in each vertex carrier. At the induction step the image already assigned to the oriented boundary of $\sigma$ is a cycle of degree $\dim\sigma-1$ in $U(\sigma)$, augmented when this degree is zero. Exactness through this degree provides a filling there. This gives a chain map $t$ on integral chains.

For $\sigma$ beginning at $x$ write $t(\sigma)=\sum_\nu a_\nu \nu$ and let $y_\nu$ be the first vertex of $\nu$. Define
\begin{equation*}
    t_M(m,\sigma)=\sum_\nu a_\nu \bigl(M(x\Le y_\nu)m,\nu\bigr).
\end{equation*}
All incident routes from $x$ to any resulting first vertex agree, including one through the first vertex of an input face. Thus the integral identity gives the chain identity with coefficients. Any common augmentation is preserved by the degree-zero choice.

For the homotopy $H$ start with $H=0$ on the augmentation. Construct $H(\sigma)$ by coning the integral chain
\begin{equation*}
    \sigma-t(\sigma)-H(\partial\sigma),
\end{equation*}
at $x$, declaring repetitions zero. Indeed this is a cycle by induction, of augmentation zero in degree zero, and all its vertices are above or equal to $x$. The construction stays in the indicated larger suborder, since earlier homotopies use only faces of the input and their cones.
Transport coefficients as before. For the cone operation the identity $\partial(x*c)=c-x*(\partial c)$ holds on augmented chains, also when a flag starts with $x$ and its cone is declared zero. Both constructions use the same integral chains for all coefficient systems and commute with natural transformations.
\end{proof}
\fi

\section{Integral weights on partial matchings}\label{sec:flags-matching}
\ifoutline\else

We turn to the linear combinations. We will use partial matchings twice. Here the graph must have bounded degrees and one set of integer weights must work for all the abelian groups involved. In the second use we will need many combinations whose sum acts like the identity on polynomial tests. There the graph may be complete and we can work over the prime field.

The first use is in the proof about stabilizers in Chapter~\ref{ch:normalizers}. There we wish to move $t$ blocks into $t/2$ other blocks. An actual matching can cover at most half the inputs. Consider assigning weight one to each of the two possible one-edge matchings from two inputs to a single output, and weight $-1$ to the empty matching. The mass is one and the total weight of matchings missing any given input is zero. We need the latter equation even after multiplying by low-degree monomials in the edge indicators.

We use the graph and the reduction of the leading matching from \citet[Appendix~U.1, (N3)]{HJSub26}. We combine two local relations at a time, which works at every integer modulus. Passing back to the integers gives the same weights for all exponents.

\begin{definition}\label{def:flags-matching-law}
Let $R$ be a commutative ring with identity. On a finite bipartite graph let $\cM$ be its partial matchings, including the empty matching. For an edge $e=(i,j)$ write $x_{ij}$ for the indicator that $e$ is in a given matching.
The degree of a polynomial function means an upper bound for the degree of some representing polynomial in these indicators. For module coefficients a polynomial is a finite sum of indicator monomials multiplied by elements of the module.

A signed law consists of weights $w_M\in R$ with $\sum_{M\in\cM}w_M=1$. For a function $f$ on $\cM$ let
\begin{equation*}
    \mathbb E f=\sum_{M\in\cM}w_M f(M),
\end{equation*}
using the same weights for functions taking values in any $R$-module. This notation denotes a linear combination. It requires no positivity.
\end{definition}

\begin{lemma}\label{lem:flags-matching-neighbors}
For a nonnegative even integer $t$ there is a simple bipartite graph on $t$ inputs and $t/2$ outputs with degrees at most $8$ and $16$ respectively, such that any $s$ inputs with $1\Le s\Le10^{-4}t$ have at least $2s$ output neighbors each adjacent to exactly one of these inputs.
\end{lemma}

\begin{proof}
If the range for $s$ is empty use a graph with no edges. Otherwise choose eight independent uniform bijections of the inputs to two slots per output. For a fixed set of $s$ inputs and $5s$ outputs, the probability that all their edges end in that output set is at most $(10s/t)^{8s}$.
Indeed each bijection samples $s$ slots without replacement, and after each successful choice the next conditional probability cannot increase. A union bound with $\binom ab\Le (ea/b)^b$ gives
\begin{equation*}
    \binom ts\binom{t/2}{5s}(10s/t)^{8s}
       \ \Le\ \bigl(e^6\,10^3(s/t)^2\bigr)^s.
\end{equation*}
The sum over $s$ in the stated range is below one, since $e^6\,10^{-5}<1/100$. Thus there is a choice with more than $5s$ distinct neighbors for each such input set. Remove parallel edges. If $r$ of its neighbors are unique then the number of edges leaving this set is at least $2(5s+1)-r$ and at most $8s$. Hence $r\Ge2s$.
\end{proof}

Let us call the inputs rows. For any set of at most $10^{-4}t$ rows the graph has a matching covering them, by repeatedly matching a row to a private neighbor. In the range of the next lemma these sets include all singletons and pairs. One cannot select the matchings compatibly under restriction even on those two sizes. Indeed, the selections on singletons would have to use distinct outputs for all rows. We will use the many choices of a private neighbor to shorten a relation among indicator monomials.

\begin{lemma}\label{lem:flags-matching-signed}
For $D\Ge1$ a graph of Lemma~\ref{lem:flags-matching-neighbors} with $10D\Le10^{-4}t$ admits a signed law over $\Z$ with
\begin{equation*}
    \mathbb E\Bigl[\Bigl(1-\sum_{j\sim i}x_{ij}\Bigr) f\Bigr]=0,
\end{equation*}
for every input $i$ and every polynomial function $f$ of degree at most $D-1$, including functions with coefficients in any abelian group. The factor in parentheses indicates that $i$ is unmatched.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Leading matching.} First work over $R=\Z/m\Z$ for any integer $m>1$. Products $x_M=\prod_{e\in M}x_e$ for partial matchings $M$ form a basis of all functions $\cM\to R$. Indeed $x_M(L)=1$ if $M\subseteq L$ and $0$ otherwise. Thus the evaluation matrix is triangular by inclusion, with diagonal ones, whether or not $m$ is prime.
Repetitions in monomials can be deleted, and monomials on incompatible edges vanish. Thus functions of degree at most $D$ are spanned by $x_M$ with $|M|\Le D$. Order this basis by degree and then by an arbitrary fixed total order in each degree.
A nonzero function has a greatest matching with nonzero coefficient.

Call a function in this degree range a local relation on $I$ when $I$ has at most $10D$ inputs and the function vanishes on every matching covering $I$. Such a matching exists.
Choose one row of $I$ with a neighbor unique to that row among $I$, remove that row, and repeat on the remaining rows. On reinsertion, its chosen neighbor could not have been used by any remaining row.
Thus a constant local relation vanishes. We must rule out a nonzero constant even as a linear combination of local relations on different row sets.

\textup{(2)}\enspace \emph{Reducing the row set.} Let $M$ be the leading matching of a local relation on $I$. If $2|I|>9D$, there exists an output $j$ unused by $M$ that is adjacent to exactly one row $i$ of $I$, with $i$ also unused by $M$.
In fact at most $8D$ unique neighbors come from used inputs, and at most $D$ are used outputs. Force the edge $(i,j)$ by replacing its indicator by one and every other incident indicator at these endpoints by zero.
In other words, evaluate the function at the matching obtained by deleting all competing edges and inserting $(i,j)$.

The resulting function is a relation on $I\setminus\{i\}$, since no covered row of that smaller set is lost. It retains the leading matching and coefficient.
The leading monomial uses neither endpoint, and every changed monomial disappears or drops in degree. The difference from the original function is a relation on the old $I$ with strictly smaller leading matching, or zero.
Iterating, each relation can be written as one with the same leading term on at most $9D/2$ rows plus relations with smaller leading terms.

\textup{(3)}\enspace \emph{Combining two relations.} Suppose a sum of relations equals a nonzero constant. Minimize the greatest leading matching, then the number of summands with this leading matching. The matching has positive size by step 1. It occurs as leading matching at least twice since its coefficient in the sum is zero.
Apply step 2 to two of these summands. The smaller terms introduced by the reduction do not affect either of the two quantities minimized. Add their two reduced relations. Their sum is one local relation on the union of at most $9D$ rows. This leaves at most one copy of the greatest leading matching in place of two, a contradiction. The two leading coefficients need not cancel in this operation. The number of terms at the greatest matching has decreased even when their sum is nonzero.

\textup{(4)}\enspace \emph{Integral weights.} In the free abelian group of integer functions on $\cM$ take the quotient $H$ by the subgroup generated by
\begin{equation*}
    \Bigl(1-\sum_{j\sim i}x_{ij}\Bigr)x_M,\qquad |M|\Le D-1,
\end{equation*}
for every input $i$. All generators reduce to local relations at every modulus. Thus the class $e$ of the constant one has order exactly $m$ in $H/mH$ for every $m>1$, by step 3. Indeed if $ae\in mH$, then after reduction modulo $m$ the constant $a$ is a sum of local relations, so $m$ divides $a$.

Write $H$ as a direct sum of a free abelian group $\Z^r$ and a finite abelian group of exponent $b$, taking $b=1$ for trivial torsion. If the free coordinates of $e$ were all divisible by a prime $p$, then $be$ would belong to $pbH$, contradicting the order for $m=pb$. Hence their greatest common divisor is one.
An integral linear combination of the free coordinates sends $e$ to one. Applied to the point indicators this gives integer weights annihilating all displayed generators. Every monomial is zero or some $x_M$ of no greater degree. Multiplying the scalar identities by any abelian group coefficients proves the assertion.
\end{proof}

Only existence is required. We will use the equation of the lemma to remove a term of a polynomial in the edge indicators. Neither the graph of Lemma~\ref{lem:flags-matching-neighbors} nor the weights have to be constructed by the graph isomorphism algorithm.
\fi

\section{Repairing the pairing on extra axes}\label{sec:flags-gram}
\ifoutline\else

We now come to the second use of partial matchings. We will need the same combination of placements to work for every polynomial of bounded degree on a pair of matrices. Consider a weighted list of pairs $(A,B)$ with pairing errors $Z=I-BA$. We can test an entry of $Z$ against a polynomial of degree at most $D-2$ in $A,B$ and still have degree at most $D$. The argument of \citet[Appendix~U.3]{HJSub26} uses the ideal of the Gram entries in a truncated polynomial algebra to study this system of equations.

For the lists we use, there is more information available. Their errors are linear in the matching indicators up to a constant. This allows us to count an entry of $Z$ itself as a variable of degree one. In exchange for using extra target coordinates we can then give an explicit placement for every term of the list and remove the extra coordinates by summation. We prove only the statement needed for these lists.

\begin{definition}\label{def:flags-gram-functions}
Fix $k=\F_p$ and $E=\F_{p^f}$. A polynomial function of degree at most $D$ in a tuple of $E$-entries is a $k$-valued polynomial in their $k$-coordinates of total degree at most $D$, regarded as a function on all tuples. We call the coordinates over $k$ the prime coordinates. For example $x\mapsto x^{p^a}$ has degree at most one for any nonnegative integer $a$ since this map is $k$-linear.
Write $\cP_D$ for this vector space, zero when $D<0$. For a vector target the definition holds coordinatewise. Linear changes of $k$-coordinates preserve the filtration.

An $s$-frame placement into a paired space of rank $n$ is a pair of matrices $A\in E^{n\times s}$ and $B\in E^{s\times n}$ with $BA=I_s$. Its primal basis is given by the columns of $A$, and its dual basis by the rows of $B$. Allow $s=0$.
\end{definition}

The first step is to obtain the low-degree moments of the zero map using only injective maps. It suffices to find a sufficiently large linear space in which every nonzero matrix is injective.

\begin{lemma}\label{lem:flags-gram-spare}
Let $D,s\Ge0$ and put
\begin{equation}\label{eq:moment-height}
    h_D=\Bigl\lfloor\frac{D}{f(p-1)}\Bigr\rfloor+1.
\end{equation}
If $r\Ge\max\{s,h_D\}$, the functional on $\cP_D$ given by evaluation at the zero matrix in $E^{r\times s}$ is one signed combination of evaluations at matrices of column rank $s$.
\end{lemma}

\begin{proof}
Identify the target with the extension of $E$ of degree $r$ and fix an $E$-linear inclusion $S_1$ of the source. After a choice of basis the target is the field $\F_{p^{fr}}$. For $z$ in this field put $S_z=zS_1$ by multiplication in this extension. For $z\ne0$ this matrix has column rank $s$. Its entries depend linearly over $k$ on the $fr$ prime coordinates of $z$.

For $P\in\cP_D$ the sum of $P(S_z)$ over all $z$ vanishes in $k$. In each monomial at least one prime coordinate has exponent below $p-1$ since $D<fr(p-1)$. The sum in that coordinate is zero by the power sums in $\F_p$, including exponent zero. Thus $P(0)=-\sum_{z\ne0}P(S_z)$.
\end{proof}

For the new rows in $A$ we will use a full column rank matrix $S$ as in the lemma. We can choose the corresponding columns of $B$ to restore the pairing. We first sum at fixed $S$ and only then vary $S$. This order of summation is important. It permits an arbitrary choice of a left inverse of $S$.

\begin{corollary}\label{cor:flags-gram-placements}
Fix $s,n,D\Ge0$. Take a finite weighted list over $k$ of pairs $A\in E^{n\times s}$, $B\in E^{s\times n}$, allowing any total weight. Write $\Lambda$ for summation with these weights. With $Z=I_s-BA$ suppose
\begin{equation*}
    \Lambda\bigl(z\,P(A,B,Z)\bigr)=0,
\end{equation*}
for each prime coordinate $z$ of $Z$ and every $P\in\cP_{D-1}$ in the \emph{three} matrices, counting the entries of $Z$ as separate variables. Append $r\Ge\max\{s,h_D\}$ zero rows to $A$ and the same number of zero columns to $B$. On all tests of degree at most $D$ in the prime coordinates of these enlarged pairs, $\Lambda$ now agrees with one linear combination of evaluations at placements into rank $n+r$.
\end{corollary}

\begin{proof}
Take any full column rank $S\in E^{r\times s}$ and a left inverse $R_S$. For each pair use
\begin{equation*}
    A'=\begin{pmatrix}A\\ S\end{pmatrix},\qquad
    B'=\begin{pmatrix}B& ZR_S\end{pmatrix}.
\end{equation*}
Then $B'A'=BA+Z=I_s$. For a test $F\in\cP_D$ we have
\begin{equation*}
    \Lambda F(A',B')=
    \Lambda F\Biggl(\begin{pmatrix}A\\S\end{pmatrix},\begin{pmatrix}B&0\end{pmatrix}\Biggr).
\end{equation*}
Indeed $R_S$ is fixed throughout this weighted sum, so the prime coordinates of $ZR_S$ are linear combinations of the prime coordinates of $Z$. Each omitted term contains a prime coordinate of $Z$ times a polynomial of degree at most $D-1$ in the three matrices. The right side is a polynomial of degree at most $D$ in the prime coordinates of $S$. In particular no entry of the chosen left inverse $R_S$ appears in this polynomial. Apply Lemma~\ref{lem:flags-gram-spare} to give its value at $S=0$. Explicitly, using the matrices from the preceding proof and writing $A_z',B_z'$ for the corrected pairs at $S_z$, we have
\begin{equation*}
   \Lambda F\Biggl(\begin{pmatrix}A\\0\end{pmatrix},
                        \begin{pmatrix}B&0\end{pmatrix}\Biggr)
        =-\sum_{z\in\F_{p^{fr}}^\times}\Lambda F(A_z',B_z').
\end{equation*}
All pairs on the right are placements. The coefficients are independent of $F$.
\end{proof}

For example take $E=\F_2$ and the three partial matchings from two inputs to one output, with the weights given at the start of Section~\ref{sec:flags-matching}. In this field all three weights are one. Put
\begin{equation*}
              A\in\{(0,0),(1,0),(0,1)\},\qquad B=A^{\mathsf T}.
\end{equation*}
No pair is a placement, since there is only one output. But the sum of the three errors is zero. For $D=1$ this is the whole condition of Corollary~\ref{cor:flags-gram-placements}. We can use $r=2$ and the three choices
\begin{equation*}
           S=I_2,\quad
           \begin{pmatrix}0&1\\1&1\end{pmatrix},\quad
           \begin{pmatrix}1&1\\1&0\end{pmatrix}.
\end{equation*}
All are invertible and their sum is zero. For each $S$ the extra columns $ZS^{-1}$ sum to zero over the matchings. The extra rows sum to zero over the three choices of $S$. Thus these nine placements into rank three have the desired moments through degree one, including the constant.
\fi

\section{Arrays of partial injections}\label{sec:flags-injections}
\ifoutline\else

We want to write the identity on one block of axes as a sum of operators, each omitting some output axes. First consider a single indicator monomial of degree at most $D$. It uses at most $D$ input axes. We need compatible choices of images with weights on every subset of this size. If we can arrange this on $2D$ output axes, we can reserve the other axes for the preceding construction.

We give the argument of \citet[Appendix~U.4]{HJSub26} for moving a law into smaller alphabets. We will also need to write the resulting laws as weighted lists of actual partial matchings.

\begin{definition}\label{def:flags-injections-array}
For a set of slots $I$ and a finite alphabet $B$, an array over a field $k$ is a vector in the free space on injections $I\to B$. Deletion of a subset of slots is the linear map induced by restriction. For example, the coefficient of an injection on the remaining slots is the sum of the old coefficients over its extensions.
The empty-slot value is called the mass. A cycle on $I$ has every one-slot deletion zero, with no condition if $I$ is empty. An order-$D$ law on finite input and output sets $A$ and $B$ assigns an array to each subset $I\subseteq A$ of size at most $D$, agreeing under all deletions. The weights are elements of $k$, with no normalization of the mass. For $B=A$ the identity law assigns to $I$ the single inclusion $I\hookrightarrow A$ with coefficient one.
\end{definition}

If a single-slot array has mass zero, it is a linear combination of differences of two letters. The first assertion generalizes this bound to arrays with all one-slot deletions zero. The second assertion concerns lifting data given on the one-slot deletions.

\begin{lemma}\label{lem:flags-injections-deletions}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A cycle on $j$ slots is a sum of cycles each using at most $2j$ output letters.
\item For $j\Ge1$ and $|B|\Ge2j-1$, prescribe an array on each one-slot deletion. If the prescriptions agree on every two-slot deletion, they admit a simultaneous lift to $j$ slots.
\item If $D\Ge0$, $x\Ge2D$ and $|A|=x+1$, the law of the identity on $A$ is a sum of order-$D$ laws each with output in a subset $B_i\subset A$ of size $2D$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Splitting cycles.} Induct first on $j$, then on $|B|$. The empty-slot case uses no letters, and there is nothing to prove if $|B|\Le2j$. Otherwise distinguish $b\in B$.
For one specified slot retain only injections sending that slot to $b$ and then drop the slot. The slice is a cycle on the other slots in $B\setminus\{b\}$, since each required deletion can first be done on the original array.
For each summand of the slice split by induction, take its extension in the specified slot by $b$ minus its extension by one letter outside both its support and $\{b\}$.
Deleting the specified slot cancels the two extensions, and each other deletion gives zero on each extension since the letters used for extension are fixed on the entire summand. This is a cycle using at most $2(j-1)+2$ letters. Subtract all these differences over all specified slots. No use of $b$ remains, because the extension by the other letter contains no $b$ and any injection uses $b$ at most once. Finish by induction on the alphabet.

\textup{(2)}\enspace \emph{Filling a boundary.} Start with the zero array and correct the prescribed deletions in order $1,\ldots,j$. At step $i$, the error at deletion $i$ vanishes under deletion of any earlier slot by compatibility with the prescriptions already met.
Taking the slice with fixed distinct letters in the last $j-i$ slots therefore gives a cycle on $i-1$ slots. Split it by part 1 in the alphabet remaining after those fixed letters are excluded.
Counting the fixed letters, the number of letters used by each summand is at most
\begin{equation*}
    2(i-1)+(j-i)=i+j-2\Le 2j-2.
\end{equation*}
Use a spare letter in slot $i$ for that entire summand. The added array corrects the required slice and has zero deletion at every earlier slot. This proves simultaneous lifting.

\textup{(3)}\enspace \emph{Resolving the identity.} Subtract proper-output laws while making the residual arrays zero in order of increasing input-set size. Once every smaller array vanishes, the residual on a chosen set is a cycle.
Split by part 1, padding the output alphabet of each summand to $2D$ letters. On that alphabet prescribe this summand at the chosen input set, zero at the other sets of this size and zero at every smaller set.
The prescriptions are compatible, also for size zero. Use part 2 on each larger size up to $D$. Subtracting the resulting laws removes the indicated residual without changing any prescriptions already achieved.
This process terminates after all sets of size at most $D$.
\end{proof}

\begin{lemma}\label{lem:flags-injections-weights}
An order-$D$ law from $A$ to $B$ gives weights over $k$ on partial matchings between the two sets. For every injection $\sigma:I\to B$ with $|I|\Le D$ the total weight of matchings containing $\sigma$ is its prescribed array coefficient. Write $\Lambda$ for the weighted sum and $x_{ai}$ for the indicator that input $i$ is sent to output $a$. Then
\begin{equation*}
    \Lambda\biggl(\Bigl(1-\sum_{a\in B} x_{ai}\Bigr)P\biggr)=0,
\end{equation*}
for each input $i$ and every polynomial $P$ of degree at most $D-1$ in these indicators. For a sum of laws equal to the identity law after including their alphabets back in $A$, the sum of their functionals on polynomials of degree at most $D$ in the indicators is evaluation at the identity.
\end{lemma}

\begin{proof}
Use partial matchings of size at most $D$. Write $a_\sigma$ for the coefficient assigned to $\sigma$ by the array on its domain. In decreasing order of size set
\begin{equation*}
      w_\sigma=a_\sigma-\sum_{\substack{\tau\supsetneq\sigma\\|\tau|\Le D}}w_\tau.
\end{equation*}
This triangular prescription works also for the empty matching and gives the first assertion.

An indicator monomial is zero or, after removing repetitions, the indicator of containing a particular injection. For at most $D$ slots its sum is the array coefficient just prescribed. For the asserted vanishing, consider a monomial of degree at most $D-1$. If its injection uses $i$ the displayed identity holds pointwise. Otherwise the coefficient is the sum of those of all extensions to $i$ by one-slot deletion. This gives the identity, including for constants when $D\Ge1$. The assertion about sums follows on the same monomials, with zero coefficient for any injection using an output outside the given alphabet.
\end{proof}
\fi

\section{Two uses of the same operator}\label{sec:moments-moment}
\ifoutline\else

A moment is the value of a linear combination of evaluations on a polynomial. We keep all moments up to a fixed degree. It is convenient to work in the dual of the whole space of polynomial functions of this degree, even when the evaluations used in the end come only from genuine placements.

\begin{definition}\label{def:flags-injections-moment}
Use $k=\F_p$ and $E=\F_{p^f}$. A paired space $V$ consists of its primal space and its dual, with the perfect pairing understood. A placement $U\to V$ has primal matrix $A$ and dual map given on rows by multiplication by $B$, with $BA=I$.
For an arbitrary pair $(A,B)$ of the same shapes drop this last requirement. If $(A',B')$ acts next, the composite pair is $(A'A,BB')$.

Fix a finite family of indices $\alpha$, with one ordered source of rank $s_\alpha\Le s$ per index, and a degree bound $D$. Let $\cA(V)$ be the direct sum over $\alpha$ of the duals of $\cP_D$ on \emph{all} pairs from that source to $V$.
Let $\cF(V)$ be the free $k$-space on all its indexed placements. Evaluation at each placement in its summand gives
\begin{equation*}
    \mu_V:\cF(V)\longrightarrow\cA(V),\qquad L(V)=\im\mu_V.
\end{equation*}
For a pair $g:V\to W$ and $\nu\in\cA(V)$ the induced functional $g_*\nu\in\cA(W)$ on each summand is
\begin{equation*}
    (g_*\nu)(f)=\nu\bigl((A,B)\mapsto f(g\circ(A,B))\bigr).
\end{equation*}
This is well defined since composition with a fixed pair is linear on prime coordinates. Placements act also on $\cF,L$. The family $L$ is natural, meaning preserved by every placement, and its inclusions are injective.
In fact a placement $V\to W$ admits a linear retraction in each sign, giving a left inverse on $\cA$. These retractions need not preserve pairings, so we allow arbitrary pairs in defining $\cA$.

A natural subsystem $N\Le\cA$ is a choice of subspace at each paired space preserved by placements. It is generated through rank $u$ if $N(V)$ is the sum of the images of $N(U)$ for paired subframes $U\Le V$ of rank at most $u$, in every $V$. In particular $L$ is generated through $s$. The index family is fixed throughout all changes of frames.
\end{definition}

\begin{definition}\label{def:flags-injections-block}
With $h_D$ of Lemma~\ref{lem:flags-gram-spare}, a support bound $u\Ge0$ and degree bound $D\Ge0$, define
\begin{equation}\label{eq:moment-block}
    x(D,u)=2D+\max\{u,h_D\},\qquad
    y(D,u)=x(D,u)+1.
\end{equation}
Take a paired space $V=M\oplus O$ with $\rank M=y(D,u)$ and fix paired bases of $M$. We use $M_i$ for coordinate subframes of $M$ of rank $x(D,u)$, allowing repetitions.
\end{definition}

As in \citet[Appendices~U.4--U.5]{HJSub26}, we will use one operator in two different ambient spaces. The identity decomposition will be made on $\cA(V)$. For its first use we must know what happens to an element of $N(W)$, including when the two projections of $W$ into $M$ fail to pair perfectly. We will restrict directly to a generator of small rank in $W$. For its second use we must place all of $M$ simultaneously, in order to apply equivariance in a larger space. The operators $P_i$ are fixed before either use.

\begin{lemma}\label{lem:flags-injections-operators}
In this block there exist maps
\begin{equation*}
    P_i:\cA(V)\longrightarrow \cA(M_i\oplus O),
\end{equation*}
whose sum after inclusion in $\cA(V)$ is the identity. The same maps have the two properties below.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For any natural subsystem $N$ generated through $u$, let $W\Le V$ be any full frame and $U\Le O$ any full frame containing both signed projections of $W$. Then
\begin{equation*}
    P_i N(W)\ \subseteq\ N(M_i\oplus U),
\end{equation*}
inside $\cA(M_i\oplus O)$.
\item Suppose $V$ is contained in $Y=O\oplus Y_1$ with $M\Le Y_1$ and
\begin{equation*}
    \rank Y_1\Ge y(D,u)+\max\{2D,1\}.
\end{equation*}
After inclusion into $\cA(Y)$, each $P_i$ agrees on all of $\cA(V)$ with one signed combination of the restrictions of elements of $\SL_E(Y)$ preserving both lists of $O$ pointwise.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The common maps.} Each matrix coefficient of the substitution operator on $\cA$ for a pair $(A,B)$ has prime-coordinate degree at most $D$ in this pair. Indeed a monomial pulls back to a product of at most $D$ linear functions of the input with coefficients linear in the pair. Expressing these input polynomials in a fixed basis of polynomial functions is linear. An unchanged summand in a direct sum merely supplies constants.

Apply part 3 of Lemma~\ref{lem:flags-injections-deletions} to the identity law on the axes of $M$. Each component $i$ uses output axes spanning a frame $C_i$ of rank $2D$. Choose $M_i$ of rank $x(D,u)$ containing $C_i$. Use the weights of Lemma~\ref{lem:flags-injections-weights} for this component. Each partial matching $\sigma$ gives a matrix $A=A_\sigma:M\to C_i$ of zeros and ones, with the one in row $a$ and column $j$ if $j$ goes to $a$. Use $B=A^{\mathsf T}$.

Extend each pair by the identity pair on $O$ and include the output in $M_i\oplus O$. Call the resulting pair $g_\sigma$. With the weights $w_{i,\sigma}$ of the component take
\begin{equation*}
                  P_i=\sum_\sigma w_{i,\sigma}\,(g_\sigma)_*.
\end{equation*}
The operators sum to the identity after inclusion into $\cA(V)$ by the degree bound and Lemma~\ref{lem:flags-injections-weights}. On each partial matching the nonzero columns of $A$ are distinct coordinate vectors. Hence
\begin{equation*}
    I-BA=\diag\Bigl(1-\sum_a x_{aj}\Bigr)_j.
\end{equation*}
In particular the errors are linear in the indicators up to a constant. Every prime coordinate of such an error times any polynomial of degree at most $D-1$ in the indicators has weighted sum zero, again by Lemma~\ref{lem:flags-injections-weights}.

\textup{(1)}\enspace \emph{One bounded support.} Take a generator at $W_0\Le W$ of rank $s_0\Le u$. Since $W_0\Le M\oplus U$, let $(A_0,B_0)$ be its inclusion there. Restrict the pairs with the identity on $U$ to $W_0$. Into $C_i\oplus U$ the new pair and its error are
\begin{equation*}
    A'=(A\oplus I)A_0,\qquad B'=B_0(B\oplus I),\qquad
    Z'=B_0\bigl((I-BA)\oplus 0\bigr)A_0.
\end{equation*}
Here $Z'=I_{s_0}-B'A'$ by $B_0 A_0=I_{s_0}$. All three matrices have prime coordinates affine in the indicators. Each coordinate of $Z'$ is a linear combination of the unmatched indicators. In a product of one such coordinate with a test of degree at most $D-1$ in $A',B',Z'$, the test still has degree at most $D-1$ in the indicators. Thus Corollary~\ref{cor:flags-gram-placements} applies with the $x(D,u)-2D\Ge\max\{s_0,h_D\}$ unused coordinates of $M_i$. On the whole of $\cA(W_0)$ the restriction of $P_i$ agrees with a signed sum of placements $W_0\to M_i\oplus U$, by the operator degree bound. Each carries $N(W_0)$ into $N(M_i\oplus U)$ by naturality. Sum over the generators of $N(W)$.

\textup{(2)}\enspace \emph{The whole block.} Apply Corollary~\ref{cor:flags-gram-placements} directly to the original pairs from $M$ to $C_i$, using the paired complement of $C_i$ in $Y_1$ for the extra axes. It has rank at least $y(D,u)>h_D$. Indeed
\begin{equation*}
     \rank Y_1-2D\Ge y(D,u)=\rank M.
\end{equation*}
One combination of placements $M\to Y_1$ now works on all the tests.
Extend each placement to an automorphism of $Y_1$ by choosing bases of the paired complements at source and target. There is an unused axis on which to correct the determinant since $\rank Y_1>y(D,u)$. Append the identity on $O$. The same operator degree bound gives agreement on all of $\cA(V)$, independently of any small support.
\end{proof}

We have spent $2D$ axes on the partial injections and $\max\{u,h_D\}$ on restoring the pairing for the small supports. Since $h_D\Le D+1$, equations \eqref{eq:moment-height} and \eqref{eq:moment-block} give $y(D,u)\Le 3D+u+2$ uniformly over the fields. The whole-block assertion uses room in an external space, where we will already have a group acting on the test values.

So far the placements have concerned just a vector space and its dual. We next consider the different subgroups of a $p$-cover that can stand over one frame. In order to use linear arguments on these choices we need compatible affine coordinates for their names.
\fi
\space%
\fi

\ifnum\LastChapter>42
\chapter{Affine coordinates on perfect subgroups}\label{ch:names}
\ifoutline\else
Consider the group $(V\oplus V)\rtimes\SL_E(V)$. It acts on two affine spaces by
\begin{equation*}
            x\longmapsto gx+u,\qquad y\longmapsto gy+v,
\end{equation*}
where $(u,v,g)$ denotes a group element. On a third copy it acts by $z\mapsto gz+u+v$. Fixing the origin in the first action makes the second and third actions equal. Fixing both of the first two origins forces the third origin to be fixed as well. These conclusions use the same group element in all three coordinates.

We will work with a perfect group over a special linear group, allowing any $p$-group as kernel in characteristic $p$. The linear expressions in the translations in this example will be replaced by cohomology classes. Two operations are needed. We can restrict the linear group by fixing paired axes. When the kernel supplies all the translations of an affine action we can prescribe a fixed point and retain a perfect group over the same linear group. Which affine actions can we reconstruct from their restrictions? Which fixed points can be prescribed together?

We follow \citet[Appendices~T.6 and~T.7]{HJSub26} in answering these questions. We give a direct argument for pasting across two ordinary restrictions. After extending a translation by its commutators we use two commuting elementary matrices to check equivariance. For the last question we will allow separate lists of vectors and forms, with no pairing condition. This is important when we drop one coordinate at a time from many affine points.

We first record a measure of the action on an abelian group. It will allow us to control the number of coordinates in equations even when their coefficient group has large exponent.
\fi

\section{Disjoint cycles on abelian groups}\label{sec:flags-cycles}
\ifoutline\else

A natural vector module has a useful local test. Two coordinate permutations with disjoint supports have differences whose product is zero, since the first difference lands on coordinates fixed by the other permutation. The width test of \citet[Appendix~V]{HJSub26} measures how many disjoint cycles are needed for this vanishing on more general coefficient groups. We use commuting lifts of the entire family even when the extension over the full scalar does not split.

All groups are finite. Let $E=\F_q$ of characteristic $p$ and let $\pi:G\to S=\SL_E(V)$ be a cover with $p$-kernel $P$ (see Definition~\ref{def:chart-frames-cover}).

We need the following case of the Schur--Zassenhaus theorem, including its assertion on conjugacy. We give the averaging argument so as to specify which fixed points can be lifted.

\begin{lemma}\label{lem:flags-cycles-complements}
In any extension with $p$-kernel $R$ and quotient $T$ of order prime to $p$, homomorphic sections exist and any two are conjugate by $R$. If $T$ acts on a $p$-group $U$ and preserves $N\triangleleft U$, then the natural map $C_U(T)\to C_{U/N}(T)$ is onto.
\end{lemma}

\begin{proof}
Induct on $|R|$. When $R$ is nontrivial, take the characteristic nonzero elementary abelian subgroup $A$ of the center of $R$ killed by $p$. First split modulo $A$, and take the preimage of this complement. A section as a set map $s$ there has factor set $c(g,h)=s(g)s(h)s(gh)^{-1}\in A$, written additively. Associativity gives
\begin{equation*}
    c(g,h)+c(gh,x)=g c(h,x)+c(g,hx).
\end{equation*}
Averaging in $x$ gives $c(g,h)=b(g)+g b(h)-b(gh)$ for $b(g)$ the average of $c(g,x)$. Left correction by $-b(g)$ gives a homomorphic section.

For conjugacy, first use induction to make the sections agree modulo $A$. Their difference on the left is then a cocycle $a(gh)=a(g)+g a(h)$ in $A$. Averaging gives $a(g)=u-gu$ for $u$ the average of $a(h)$. This is conjugation by $u$. Both averages exist since $|T|$ is invertible on $A$. The trivial-kernel case is immediate.

Finally if $vN$ is fixed, then $vTv^{-1}$ and $T$ are complements in $N\rtimes T$ inside $U\rtimes T$. Conjugate the first to the second by an element of $N$. The corrected representative normalizes $T$ and acts trivially on its projection, so centralizes $T$.
\end{proof}

\begin{definition}\label{def:flags-cycles-width}
In an arbitrary basis of $V$, take disjoint coordinate cycles of length three when $p\ne3$ and of length five when $p=3$. Write $c_p$ for this length. The cycles lie in $S$ and generate a subgroup of order prime to $p$. A \emph{simultaneous lift} means the images of these cycles under one homomorphic section of $\pi$ over that subgroup.

A finite abelian $p$-group $M$ with $G$-action has \emph{width at most $d$}, for an integer $d\Ge0$, if every simultaneous lift $\widehat t_1,\ldots,\widehat t_{d+1}$ of $d+1$ such cycles $t_1,\ldots,t_{d+1}$ satisfies
\begin{equation*}
    \prod_{i=1}^{d+1}(\widehat t_i-1)M=0.
\end{equation*}
By Lemma~\ref{lem:flags-cycles-complements} one lift for each scalar family suffices. Larger families then give zero too, by commutation. For a normal kernel $P$ use $M_P=M/\langle um-m:u\in P,\ m\in M\rangle$ for the coinvariants. Their action factors through $S$.

\end{definition}

For $M=V$ with its usual scalar action the width is at most one. In fact the image of one cycle difference is supported on its own axes. The dual has the same support property. The next lemma shows that an extension of either space by a module on which the cycles act trivially still has width at most one.

The simultaneous requirement matters. Over $\F_2$ in dimension at least six take $G$ to be the group of all matrices on $V\oplus V$ of the form
\begin{equation*}
    \begin{pmatrix}g&z\\0&g\end{pmatrix},\qquad g\in S,\quad z\in\End_E V,
\end{equation*}
with projection to $g$. The diagonal section gives width at most one. Take $t=(123)$ and $u=(456)$ in a basis $e_i$ of $V$, writing the same letters for their diagonal lifts. Let $b$ have identity diagonal blocks and upper block $e_1 e_4^\vee$. If only the first lift is conjugated then
\begin{equation*}
    (btb^{-1}-1)(u-1)(0,e_4)=(e_2-e_1,0).
\end{equation*}
In reverse order the same two differences give zero on $(0,e_4)$, since $(btb^{-1}-1)(0,e_4)$ has first coordinate supported on the first three axes and second coordinate zero. Thus the two order-three lifts do not commute. Conjugating the entire section would preserve the vanishing.

An invariant filtration might have many sections on which the same product of differences vanishes. Passing from one section to the next by multiplying the products would lose the width bound. The following idempotent argument keeps it unchanged.

\begin{lemma}\label{lem:flags-cycles-exact}
A bound on width passes to subquotients and to restrictions over supported blocks. A uniform bound on the sections of a finite invariant filtration holds for the entire module.
For an action of $G$ it is enough to test on a subgroup covering the same scalar. These assertions also hold for one specified family of simultaneous lifts on a filtration stable under those lifts.
\end{lemma}

\begin{proof}
For an operator $t$ of order $b$ prime to $p$ put
\begin{equation*}
    E_t=1-b^{-1}\sum_{i=0}^{b-1}t^i.
\end{equation*}
Division means multiplication by the inverse modulo the exponent of $M$. The operator is idempotent, zero on the fixed summand, and $t-1=(t-1)E_t$. Conversely $E_t=b^{-1}\sum_i(1-t^i)$ is a multiple of $t-1$.
Thus for commuting operators vanishing of the product of differences is equivalent to vanishing of the product of these idempotents. If the difference product vanishes on each section of a filtration $0=M_0\Le\cdots\Le M_s=M$, the corresponding idempotent $D=\prod_i E_{\widehat t_i}$ sends $M_j$ into $M_{j-1}$. Hence $D=D^s=0$ for a nonempty filtration. This proves the same bound on $M$ without a factor for the number of layers.
Restriction to supported blocks extends a basis by complementary axes. A lift in any subgroup over that scalar exists and is conjugate to the original lift in the full preimage, by Lemma~\ref{lem:flags-cycles-complements}.
The filtration argument for the original group only requires invariance under the chosen lifts.
\end{proof}

In the applications we can often make the necessary calculation after taking coinvariants by the kernel. The following elementary observation allows us to prove a generation statement this way.

\begin{lemma}\label{lem:flags-cycles-coinvariants}
For a finite $p$-group $P$ acting on a finite abelian $p$-group $M$, a $P$-invariant sum of subgroups mapping onto $M_P$ equals $M$.
\end{lemma}

\begin{proof}
Otherwise the nonzero quotient $Q$ by this sum would have zero coinvariants. Reducing modulo $p$ leaves a nonzero elementary quotient. Its $k$-dual, $k=\F_p$, has a nonzero fixed vector.
Indeed the number of fixed vectors is divisible by $p$ by orbit counting and includes zero. The resulting invariant nonzero functional on $Q$ contradicts zero coinvariants.
\end{proof}
\fi

\section{Cycles in a change of basis}\label{sec:names-block-ideal}
\ifoutline\else

We give two ways of using the freedom to change the basis in Definition~\ref{def:flags-cycles-width}. In the first we replace a cycle by an arbitrary element of a special linear group on the same block. In the second we choose the cycles to delete specified coordinates of a signed mark.

\begin{lemma}\label{lem:flags-cycles-block-ideal}
Suppose the action factors through the scalar $S$ and has width at most $d$. Take $d+1$ disjoint paired blocks of dimension at least the cycle length $c_p$ of Definition~\ref{def:flags-cycles-width}, meaning coordinate blocks in a common basis with the corresponding dual blocks. Choose an arbitrary special linear element supported on each block. The product of their differences is zero.
\end{lemma}

\begin{proof}
On one such block take the indicated coordinate cycle $t$, let $\theta$ be the sum of the dual coordinates on it and put $v=e_1-e_2$ on two consecutive axes. Then $\theta(v)=0$, $\theta t=\theta$ and $tv-v\ne0$. The commutator satisfies
\begin{equation*}
    t(1+v\theta)t^{-1}(1+v\theta)^{-1}
        =1+(tv-v)\theta.
\end{equation*}
This is a nontrivial transvection. Its special linear conjugates contain every nontrivial transvection by completing the prescribed vector and covector to adapted bases and correcting the determinant on a spare axis. Indeed one basis vector is the prescribed vector in the kernel of the form and a second has value one. A third lies in the kernel and can still be rescaled. This works already in dimension three. Transvections generate the special linear group by elimination. Hence the normal closure of $t$ is the full block group.

In its integral group ring the two-sided ideal of $t-1$ therefore contains each group difference. This follows by passing to the quotient where $t$ and all its conjugates become one.
Expand the chosen differences in these ideals. Since distinct block groups commute, each summand is a left and right multiple of the original product of cycle differences.
The result follows. Commutation here is in the scalar action.
\end{proof}

The second construction addresses a question about a prescribed basis. Suppose that we want to clear one coordinate in each of two lists, one primal and one dual. We have to carry both lists by the same group element. We can afford to change coordinates in a prescribed set of pivots, but on all the other axes we want exactly the two deletions. Moreover, we want the group element to be a cycle in some basis, so that we can use the width bound itself. We give a simultaneous construction for several desired deletions. In Chapter~\ref{ch:coinvariants} this will allow us to align the two signs in one application of the width bound.

\begin{lemma}\label{lem:flags-cycles-controlled-shears}
Write $V=J\oplus B$ in a given basis. Let $A=(A^+,A^-)$ be a signed mark with
\begin{equation*}
        |A|=\dim A^++\dim A^-\Le\dim J ,
\end{equation*}
such that projection to $J$ and to its paired dual is injective on the respective lists. Choose $m$ distinct axes of $B$ with $\dim B\Ge c_p m$.

There are $m$ disjoint cycles as in Definition~\ref{def:flags-cycles-width}, in a single possibly different basis, with the following effect in the given basis. On both lists of $A$ any subproduct sets the corresponding selected coordinates in $B$ to zero and leaves every other coordinate of $B$ unchanged. The coordinates in $J$ may change.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Separating the two readings.} Let $X$ and $L$ be the projections of $A^+$ and $A^-$ to $J$ and $J^\vee$, respectively. We need a decomposition $J=X\oplus Y$ such that restriction of forms from $L$ to $Y$ is injective. By the size assumption the annihilator of $L$ in $J$ contains an $X'$ with $\dim X'=\dim X$. Take a common complement $Y$ of $X$ and $X'$ in $J$. The condition on restriction holds since $X'+Y=J$.

For existence of the common complement, pass to the quotient by $X\cap X'$. There the two images are disjoint and of the same dimension. Pair their basis vectors and take the span of the sums of corresponding vectors. Adjoin a complement to the sum of the two images. The resulting subspace is complementary to each image. Lifting a basis gives the required $Y$.

\textup{(2)}\enspace \emph{Prescribing arbitrary block coordinates.} Use the order $X,B,Y$. For $H:X\to B$ and $K:B\to Y$ take the determinant-one map $b$ with primal and dual actions
\begin{equation*}
      b=\begin{pmatrix}
          1&0&0\\ H&1&0\\0&K&1
         \end{pmatrix},\qquad
      (b^{-1})^\vee=\begin{pmatrix}
          1&-H^\vee&H^\vee K^\vee\\
          0&1&-K^\vee\\0&0&1
         \end{pmatrix}.
\end{equation*}
Thus the $X$ coordinate on vectors and the $Y^\vee$ coordinate on forms are preserved. Each is injective on its respective list by part 1 and the projection assumptions. In the middle block we add $H$ of the first reading on vectors and subtract $K^\vee$ of the second on forms. Hence the two middle coordinates can be prescribed independently as arbitrary linear maps from the two lists. For the negative sign extend the required map on the image in $Y^\vee$ to the whole space and use duality to choose $K$.

\textup{(3)}\enspace \emph{Realizing the deletions.} Inside $B$ take disjoint coordinate blocks of $c_p$ axes, one for each selected axis $i$, containing that axis. In each block choose a cycle $t_i$ in some basis so that the images of $t_i-1$ in the two actions contain $e_i$ and $e_i^\vee$ respectively. Indeed in the standard cycle basis the images contain $e_2-e_1$ and $e_2^\vee-e_3^\vee$. These pair to one, including in characteristic two. A linear change of basis takes this pair to $e_i,e_i^\vee$, as is seen by completing the vector by a basis of the kernel of the form.

On the two signs write $e_i^+=e_i$, $e_i^-=e_i^\vee$, and $x_i$ for the original coordinate of $x$. Choose the middle coordinates in part 2 so that for every selected $i$,
\begin{equation*}
            (t_i-1)b x=-x_i e_i^\epsilon,\qquad x\in A^\epsilon,
\end{equation*}
using the action of the corresponding sign. Indeed on each block use $-x_i$ times a preimage of $e_i^\epsilon$. The blocks are disjoint. Their cycles fix both readings, so applying $b^{-1}$ after any subproduct undoes the same additions on the middle coordinates. Consequently
\begin{equation*}
     \operatorname{pr}_{B^\epsilon}
        \Bigl(b^{-1}\Bigl(\prod_{i\in I}t_i\Bigr)b x\Bigr)
       =\operatorname{pr}_{B^\epsilon}x-\sum_{i\in I} x_i e_i^\epsilon.
\end{equation*}
The conjugates $b^{-1}t_i b$ are disjoint cycles in one common basis, as required.
\end{proof}

The change on the pivot block can be necessary even for a single paired axis. Take $J=\langle e_1,e_2\rangle$ and $\dim B\Ge c_p$, with an axis $e_3$ in $B$. Use the lists spanned by $e_1+e_3$ and $e_2^\vee+e_3^\vee$. Deleting the third coordinate on both lists without changing any of the others would change the pairing from one to zero. The construction allows the paired contribution of the third axis to move into $J$.
\fi

\section{Names, origins and cuts}\label{sec:flags-names}
\ifoutline\else

We turn to the two restrictions described at the beginning of the chapter. Following \citet[Appendix~T.6]{HJSub26}, we use a name for the data of an affine action up to change of origin. A subgroup will be specified by a name \emph{and} an origin. We keep track of both.

Throughout $E=\F_q$, $q=p^f$, $k=\F_p$ and $S=\SL_E(V)$. We use the supported scalar of a paired complement in Definition~\ref{def:chart-frames-frame} as the new $S$ after a restriction. We take an absolute lower bound $n_*$ for the scalar dimension. Choose $n_*\Ge64$ so large that dimensions at least $n_*-16$ suffice for the signed modules, scalar cohomology, elementary frame geometry and equal-scalar intervals of Lemmas~\ref{lem:chart-thin-signed-maps}, \ref{lem:chart-thin-hom-quotient}, \ref{lem:chart-extensions-scalar-extensions} and~\ref{lem:chart-parents-equal-interval}. We require dimension at least $n_*$ at the ends of restrictions unless indicated otherwise. Temporary comparisons may use the sixteen extra axes.

\begin{definition}\label{def:flags-names-name}
Write $\pi:F\to S$ for a finite perfect cover with $p$-kernel $P_F$, and $V^+=V$, $V^-=V^\vee$ for the two signed $E$-spaces. A \emph{name} of sign $\epsilon$ is a class in the $E$-space
\begin{equation*}
    N^\epsilon(F)=H^1(F,V^\epsilon).
\end{equation*}
Use the additive signed space, with scalar action via $\pi$. A representative satisfies
$\lambda(gh)=\lambda(g)+\pi(g)\lambda(h)$.
We quotient by the coboundaries $\delta_b(g)=b-\pi(g)b$. The affine reading of $g$ sends $v$ to $\pi(g)v+\lambda(g)$. Thus an origin $b$ is fixed by a subgroup precisely when the restricted representative there equals $\delta_b$.

Let $N(F)$ denote the pair of name spaces. A signed list $T\Le N(F)$ means a pair of $E$-subspaces $T^\epsilon\Le N^\epsilon(F)$. Take sums, intersections and kernels separately in the two signs, and add dimensions when a single number is wanted. Its reading space is
\begin{equation*}
    X(T)=\bigoplus_{\epsilon\in\{+,-\}}
             \Hom_E(T^\epsilon,V^\epsilon).
\end{equation*}
Choose representatives for a basis in each sign and extend linearly. They give a joint cocycle $\lambda_T:F\to X(T)$. An origin $o\in X(T)$ specifies the zero condition $\lambda_T-\delta_o=0$.
We use compatible representatives and origins on all sublists of a given list. Changing a representative by $\delta_b$ corresponds to changing the chosen origin by $b$.

\end{definition}

We use the coboundary sign of Definition~\ref{def:chart-thin-cocycle}. Thus $ga-a$ in Lemma~\ref{lem:chart-sections-displacement} is the coboundary with parameter $-a$ when $a$ belongs to the module in question.

For example, in $V\rtimes S$ the reading $\lambda(a,g)=a$ gives the usual affine action. For this one name, the zero condition at $0$ cuts out the subgroup $\{(0,g):g\in S\}$. At $b$ it cuts out the conjugate $\{(b-gb,g):g\in S\}$. These subgroups are distinct for $b\ne0$ since $V^S=0$.

Our first observation is that a name is completely determined by the translations of the kernel. Moreover, independent names give independent translations, simultaneously in both signs. We will use this when imposing more than one zero condition.

\begin{lemma}\label{lem:flags-names-translations}
For $\Phi(P)=P^p[P,P]$ one has
\begin{equation*}
    N^\epsilon(F)\simeq\Hom_{k[S]}(P_F/\Phi(P_F),V^\epsilon).
\end{equation*}
The joint map $g\mapsto(\lambda_T(g),\pi(g))$ is onto $X(T)\rtimes S$. In particular arbitrary origins in this one list are reached by a single element of $P_F$. If a subgroup covers $S$, it can fix at most one origin on each such reading.
\end{lemma}

\begin{proof}
A cocycle restricts to an additive equivariant map on the kernel, unchanged by coboundaries. If that map is zero the cocycle is inflated from $S$ and so is a coboundary by the stable first cohomology vanishing (see Lemma~\ref{lem:chart-thin-hom-quotient}).
Conversely take such an additive map $u$, a section $s:S\to F$ with $s(1)=1$, and the factor set
$c(g,h)=s(g)s(h)s(gh)^{-1}$. Associativity in $F$ gives
\begin{equation*}
 c(g,h)c(gh,l)=s(g)c(h,l)s(g)^{-1}c(g,hl).
\end{equation*}
Applying $u$ shows that $u(c(g,h))$ is a two-cocycle with the indicated action. By Lemma~\ref{lem:chart-extensions-scalar-extensions} it is of the form
\begin{equation*}
    v(g)+g v(h)-v(gh).
\end{equation*}
For $a,b\in P_F$ the product of $a s(g)$ and $b s(h)$ has kernel coordinate
\begin{equation*}
    a\, \bigl(s(g)b s(g)^{-1}\bigr)c(g,h).
\end{equation*}
Applying $u$ gives $u(a)+g u(b)+v(g)+g v(h)-v(gh)$. Thus $a s(g)\mapsto u(a)+v(g)$ satisfies the cocycle rule, which proves the isomorphism.

The translation image of $P_F$ is an $S$-submodule of the semisimple sum $X(T)$. If proper, a projection of the quotient to a simple gives a nonzero linear combination in one sign vanishing on $P_F$.
Indeed the signed simples have endomorphism ring $E$ and no cross maps (see Lemma~\ref{lem:chart-thin-signed-maps}). By the isomorphism just proved, this linear combination would give the zero name, contrary to basis independence.
This proves surjectivity. Two fixed origins differ by a scalar-fixed vector, necessarily zero.
\end{proof}

When we impose a point condition we retain the terminal of the point stabilizer. We give these subgroups an order. The order goes in the same direction as inclusion of the lists of conditions.

\begin{definition}\label{def:flags-names-occurrence}
Write $B^\infty$ for the terminal of the derived series, the largest perfect subgroup of $B$. Under a surjection terminals map onto terminals by iteration.
\begin{itemize}[leftmargin=1.8em]
\item For a full paired frame $C$ and its complementary scalar $S_C$, \emph{ordinary restriction} gives $F[C]=(\pi^{-1}S_C)^\infty$. A name restricts by restricting the cocycle and projecting to the signed complement.
\item For a list $T$ with chosen origin write $F(T,o)$, or $F(T)$ when the origins are understood, for the terminal of its zero condition. A \emph{cut} uses a single nonzero name. An \emph{occurrence} in $F$ is the result of a finite chain of cuts, possibly empty. Over a frame $C$ we start the cuts in $F[C]$.
\item For perfect $L\Le F$ covering the same scalar use the relative elementary grades of Definition~\ref{def:chart-orbits-grades} between $P_F$ and $P_L=P_F\cap L$ with the action of $L$. When these grades are thin in the sense of Definition~\ref{def:chart-thin-thin}, $\mu_F(L)$ is the total multiplicity of moving signed simples. The number for an occurrence over $C$ is computed in $F[C]$.
\end{itemize}
We call $\mu_F(L)$ the \emph{rank} of an occurrence $L$ in $F$. It counts moving simple summands over $k$, whereas a frame rank counts paired axes over $E$. We order occurrences over a fixed frame by reverse inclusion. A larger element of this order imposes more conditions.
\end{definition}

A chain of cuts can use names which are defined only after previous cuts. Its rank is nevertheless intrinsic to the two end groups. We first compute the cost of imposing a list of names already defined on $F$.

\begin{lemma}\label{lem:flags-names-cut}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For a joint quotient $F\to X\rtimes S$ from a list $T$ with its chosen origins, with $X=X(T)$, let $F_Y$ be the terminal of the preimage of $Y\rtimes S$ for $Y\Le X$ an $S$-submodule. Put $H=F_0$. Then $F_Y$ covers $Y\rtimes S$ in that quotient, has thin relative grades above $H$, and
\begin{equation*}
    \mu_{F_Y}(H)=\operatorname{length}_{k[S]}Y,\qquad
    \ker\bigl(N^\epsilon(F_Y)\to N^\epsilon(H)\bigr)
       =\Hom_{k[S]}(Y,V^\epsilon).
\end{equation*}
In particular $\ker(N(F)\to N(F(T)))=T$. Imposing the independent names of a list successively gives exactly its simultaneous terminal.
\item A perfect subgroup $L$ covering $S$ is an occurrence in $F$ exactly when its relative grades are thin. Every cut chain to it has length $\mu_F(L)$. In any such interval strict subgroup inclusion increases rank in the reverse order.
\item Suppose $F$ acts on a position $y$ with $F_y$ covering $S$ and thin grades between $P_F$ and $P_y=P_F\cap F_y$. Then $L_y=(F_y)^\infty$ is an occurrence of that same moving count.
A name vanishes as a class on $L_y$ exactly when its translation map is zero on $P_y$. If the count is positive, there is a nonzero such name. Its affine reading can be centered at $y$, giving an equivariant map of $Fy$ onto the full corresponding affine space.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Joint quotients.} Center the readings by subtracting the stated coboundaries. Since $S$ is perfect and $[Y,S]=Y$, the image $Y\rtimes S$ is perfect. Surjectivity follows from Lemma~\ref{lem:flags-names-translations} and passage to terminals.
Let $R$ be the kernel of the joint quotient. This group normalizes $H$ and each $F_Y$, by their characteristic definition in the corresponding preimages. In particular
$[R,H]\Le P_H$. The relative layers from $R\cap F_Y$ down to $P_H$ are static for $H$, and the quotient of $P_{F_Y}$ by $R\cap F_Y$ is exactly $Y$. This computes the moving count by the equivariant refinement of Lemma~\ref{lem:chart-orbits-refinement}.
To see why the layers inside the kernel contribute zero, take an $H$-invariant elementary section with both endpoints between $P_H$ and $R\cap F_Y$. The lower endpoint contains every commutator of $H$ with the upper endpoint.

A name on $F_Y$ restricting to zero on $H$ has a translation map $u$ vanishing on $P_H$. For $r\in R\cap F_Y$ and $h\in H$ we have $hrh^{-1}r^{-1}\in P_H$, hence $\pi(h)u(r)=u(r)$. Since $H$ covers $S$, the restriction of $u$ to $R\cap F_Y$ vanishes.
Conversely every scalar map from $Y$ gives the indicated cocycle by the affine quotient. This proves the kernel identity by Lemma~\ref{lem:flags-names-translations}.
For a partial list $T_0\Le T$ the remaining directions $Y$ are the readings that vanish on $T_0$. The kernel of restriction from $F$ to the terminal for $T_0$ is $T_0$ itself by the formula applied to $T_0$. Thus on this terminal each name independent of $T_0$ has full translation image. Taking consecutive terminals is equivalent to imposing the zeros together, since every perfect subgroup satisfying all the zeros survives every step.

\textup{(2)}\enspace \emph{First available cut.} Relative grades are additive over nested perfect groups covering one scalar. To see this, for $L\Le J\Le F$ insert $P_J$ between $P_F$ and $P_L$, use the constituent filtrations on the two intervals, and compare to the original by Lemma~\ref{lem:chart-orbits-refinement}.
On simple sections the normal $p$-kernel acts trivially by the fixed vector argument. Thus restricting the $J$-action to $L$ preserves these sections as simple modules, since both groups have the same scalar image. Thin elementary extensions split by Lemma~\ref{lem:chart-thin-thin-split}. In particular when the grades are thin,
\begin{equation*}
    \mu_F(L)=\mu_F(J)+\mu_J(L).
\end{equation*}
Thus thinness on the two shorter intervals suffices and also follows from thinness on the whole. By the first part a cut consumes one moving constituent.

Conversely suppose $L<F$ has thin relative grades. Write $P=P_F$ and
$Q=P/(P_L\Phi(P))$. The denominator is normal in $P$ because it contains $\Phi(P)$, and $L$ normalizes it. The quotient is nonzero by the finite $p$-group Frattini property. Indeed $P_L<P$ lies in a maximal subgroup, which is normal of index $p$ and contains $\Phi(P)$. The equality $F=PL$ gives the epimorphism
\begin{equation*}
    F\longrightarrow Q\rtimes S,\qquad
    a l\longmapsto (\bar a,\pi(l)).
\end{equation*}
Its well-definedness uses $P\cap L=P_L$. The action on $Q$ is the actual conjugation action since $P$ acts trivially there. The elementary quotient $Q$ is thin by refinement and splitting. Indeed $P_L\Phi(P)$ is $L$-invariant, and all the simple constituents above it occur in the interval under consideration.
Perfection of $F$ excludes any nonzero trivial quotient. Projection to one signed simple therefore yields a cut retaining $L$. Repeat on its proper zero terminal.
Finiteness ends the chain at $L$, and additivity gives the asserted strictness and count.

\textup{(3)}\enspace \emph{A genuine position.} The group $F_y$ normalizes $L_y$, so $[P_y,L_y]\Le P_{L_y}$ and the added grades are fixed. Also $L_y$ covers $S$. Apply part 2. If a name is zero on $L_y$, make its representative zero there by a change of origin. For $a\in P_y$ and $l\in L_y$ the cocycle identity then gives
\begin{equation*}
    0=\lambda(ala^{-1})=(1-\pi(l))\lambda(a).
\end{equation*}
Thus the translation on $P_y$ is zero. Conversely, vanishing there gives a cocycle on $S$ after restriction to $F_y$. This is a coboundary by Lemma~\ref{lem:chart-thin-hom-quotient}. When the count is positive the first cut from part 2 gives a nonzero such name.
Center it so that $\lambda(F_y)=0$. Now $w(gy)=\lambda(g)$ is well defined and equivariant for the affine action. Its image is full by Lemma~\ref{lem:flags-names-translations}.
\end{proof}

The loss of ordinary axes is measured separately. If we project an affine action off those axes, the lost coordinates can no longer move under a perfect group with the smaller scalar.

\begin{lemma}\label{lem:flags-names-ordinary-restriction}
Nested ordinary restrictions compose. Restriction of names to $F[C]$ is injective, sends cuts to cuts with the projected origins, and preserves the rank of an occurrence. A perfect group inside $F$ with scalar $S_C$ lies in $F[C]$.
\end{lemma}

\begin{proof}
Terminal maximality gives composition and the final containment. In a one-name affine quotient $V^\epsilon\rtimes S$, the preimage of $S_C$ has terminal image $V_C^\epsilon\rtimes S_C$, where $V_C$ denotes the paired complement.
Indeed the other coordinates are fixed by $S_C$ and all of $V_C^\epsilon$ is spanned by scalar differences. Hence a nonzero name remains nonzero on perfect restriction.

On $F[C]$ the other coordinates of the cocycle give a homomorphism to an additive abelian group, which is zero by perfection. The largest perfect subgroup satisfying a cut with scalar restricted to $S_C$ is consequently both the restricted cut terminal and the cut terminal on $F[C]$ using the projected origin.
Iterate through the cuts and apply Lemma~\ref{lem:flags-names-cut} for the rank.
\end{proof}
\fi

\section{Pasting across two affine restrictions}\label{sec:names-affine}
\ifoutline\else

We now prove three assertions of the same form. In each square of Figure~\ref{fig:restrictions} the arrows denote restriction of names. The labels are groups, with the name spaces understood. For any one sign and any two classes at the upper right and lower left, agreement at the lower right is necessary and sufficient for them to come from a \emph{unique} class at the upper left. Such a diagram is called a pullback. In the notation $U\times_W V$ we take the pairs in $U\times V$ with equal images in $W$.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={gi label,inner sep=3pt}]
 \foreach \x/\lab/\topgroup/\sidegroup/\lastgroup in {
  0/Affine/{F_{Y_1}}/{F_{Y_2}}/{F_{Y_1\cap Y_2}},
  5.1/Ordinary/{F[B]}/{F[C]}/{F[B+C]},
  10.2/Mixed/{F[B]}/{L}/{L[B]}}{
   \begin{scope}[xshift=\x cm]
    \node[font=\small\bfseries,text=Accent] at (1.36,.71) {\lab};
    \node (a) at (0,0) {$F$};
    \node (b) at (2.72,0) {$\topgroup$};
    \node (c) at (0,-1.23) {$\sidegroup$};
    \node (d) at (2.72,-1.23) {$\lastgroup$};
    \draw[gi arrow] (a)--(b);
    \draw[gi arrow] (a)--(c);
    \draw[gi arrow] (b)--(d);
    \draw[gi arrow] (c)--(d);
    \draw[Accent!80,line width=.55pt] (.12,-.36)--(.36,-.36)--(.36,-.12);
   \end{scope}
 }
\end{tikzpicture}

    \caption{The three pullbacks of name spaces. The affine square uses $Y_1+Y_2=X$. The ordinary square uses orthogonal disjoint frames $B,C$. In the mixed square $L$ is obtained by cuts in $F$.}
    \label{fig:restrictions}
\end{figure}

For the first square, remove the common part of two classes by extending their restriction at $H=F_0$. After this, only linear maps on $Y_1,Y_2$ remain. The extension at $H$ is the step where we use the result on intervals with a common scalar from Chapter~\ref{ch:nodes}.

\begin{lemma}\label{lem:flags-names-affine}
In a joint quotient with terminals $F_Y$ as in Lemma~\ref{lem:flags-names-cut}, let $Y_1,Y_2$ be $S$-submodules with $Y_1+Y_2=X$. In both signs restriction induces an isomorphism
\begin{equation*}
    N(F)\ \longrightarrow\
    N(F_{Y_1})\times_{N(F_{Y_1\cap Y_2})} N(F_{Y_2}).
\end{equation*}
In particular take lists $A,B$ of imposed names with representatives and origins restricted from $A+B$. Two names on $F(A)$ and $F(B)$ agreeing on $F(A+B)$ paste uniquely to $F(A\cap B)$. The required lower bound on the scalar dimension is independent of the number of names.
\end{lemma}

\begin{proof}
\emph{Generating the two sides.} Write $H=F_0$. For a decomposition of $Y$ as a sum of simple submodules $W$, the groups $F_W$ together with $H$ generate $F_Y$. Indeed they generate its full image in $Y\rtimes S$. The residual kernel in $F_Y$ normalizes every one of them, so their join is normal in $F_Y$ with $p$-group quotient. Perfection gives equality.

\emph{Extending the common part.} Fix a sign, and suppose the two classes on $F_{Y_i}$ agree on $F_{Y_1\cap Y_2}$. To reduce to maps on $Y_i$ we need one extension of their common restriction $\lambda$ on $H$ to $F$. If it is zero use zero.
Otherwise choose one representative and one cut $H_0$ of $H$ at that representative. For each simple summand $W$ in either of the two chosen decompositions, put $U=F_W$.
On $U$ restrict the corresponding given class. Its representative can be adjusted by a coboundary to agree exactly on $H$. Cut $U$ with this representative at the chosen origin and call the result $U_0$.
We have $H_0\Le U_0$ by perfection, while $H\not\Le U_0$ because the chosen name on $H$ is nonzero. The two chains give
\begin{equation*}
    \mu_U(H_0)=\mu_U(H)+\mu_H(H_0)=2,\qquad
    \mu_{U_0}(H_0)=2-\mu_U(U_0)=1.
\end{equation*}
Here relative thinness follows along the chain through $H$ and then by refinement on the other chain. The join of perfect subgroups is perfect. Since $U_0$ is not contained in $H$ (they have equal rank over $H_0$ and are distinct), the rank-one interval from $H$ to $U$ gives $\langle H,U_0\rangle=U$.
As $W$ varies, the subgroups $U=F_W$ together with $H$ generate $F$ since $Y_1+Y_2=X$. Replacing each $U$ by $U_0$ now shows that $F$ is generated by the immediate perfect overgroups $H,U_0$ of $H_0$ just constructed.
The full relative grades from $F$ to $H_0$ are thin, using first the actual quotient $X$ and the static remainder above $H$, then the single cut in $H$.

Apply Lemma~\ref{lem:chart-parents-equal-interval} to this family in the common scalar $S$. Put
\begin{equation*}
    Q=P_F/(P_{H_0}\Phi(P_F)).
\end{equation*}
This pointed elementary quotient contains the image of $P_H$ as one simple summand. The natural surjection from $P_H/(P_{H_0}\Phi(P_H))$ to this summand is an isomorphism, since the former is nonzero, has no trivial quotient and has at most one moving constituent by the one-cut rank. Here we used the same Frattini quotient argument as in part~2 of Lemma~\ref{lem:flags-names-cut}, applied to $H_0<H$.
The translation of $\lambda$ thus gives a scalar map on this summand. Extend by a scalar-module complement in $Q$. The resulting name on $F$ extends $\lambda$ by Lemma~\ref{lem:flags-names-translations}.
The required dimension is independent of the number of summands in either decomposition.

\emph{Pasting the remainders.} Subtract that extension on the two sides. By the restriction-kernel formula in Lemma~\ref{lem:flags-names-cut} the remainders are scalar maps $u_i$ on $Y_i$. They agree on the intersection. Therefore $y_1+y_2\mapsto u_1(y_1)+u_2(y_2)$ gives their unique common extension on $X$.
This proves existence. A name restricting to zero on both sides vanishes on $H$, and the corresponding scalar map on $X$ vanishes on $Y_1+Y_2$. This proves uniqueness.
For actual representatives agreeing on the common terminal, the two coboundary adjustments use the same vector since this terminal has no fixed moving vector.

For the final assertion use $X(A+B)$ and the residual directions $Y_A,Y_B$ of readings vanishing on $A,B$ respectively. Their sum consists of all readings vanishing on $A\cap B$, and their intersection consists of the readings vanishing on $A+B$. These equalities follow by choosing bases adapted to the two subspaces in each sign.
Work in the terminal for their sum, using its genuine joint quotient. All indicated smaller terminals are unchanged by maximality among perfect subgroups.
\end{proof}
\fi

\section{Pasting across two ordinary restrictions}\label{sec:names-kernel-join}
\ifoutline\else

For ordinary restrictions we have two groups $F[B]$ and $F[C]$, both normalized by the full kernel $P_F$. Their own kernels can be smaller. We first show that they generate all of $P_F$. We will use no description of the intersection of the two kernels.

\begin{lemma}\label{lem:flags-names-kernel-join}
Assume the ambient scalar $S$ has dimension at least $n_*-16$. For disjoint mutually orthogonal full paired frames $B,C$ whose sum has complementary dimension at least three, let $P=P_F$, $P_B=P_{F[B]}$ and $P_C=P_{F[C]}$. Then
\begin{equation*}
    \langle F[B],F[C]\rangle=F,\qquad P=P_B P_C.
\end{equation*}
\end{lemma}

\begin{proof}
Both terminals are normalized by $P$. Their images generate $S$ by Lemma~\ref{lem:chart-frames-join}, so their join is normal with $p$-group quotient, hence all of $F$.
The two kernel subgroups are normal in $P$, and
\begin{equation*}
    [P,F[B]]\Le P_B,\qquad [P,F[C]]\Le P_C.
\end{equation*}
Thus $P_B P_C$ is a subgroup normalized by both terminals. Each terminal acts trivially on $P/(P_B P_C)$. As the two terminals generate $F$, this quotient is central in the perfect group $F/(P_B P_C)$, an extension of $S$.
If the kernel is nonzero, factor out an index-$p$ subgroup of this central kernel. This gives a perfect central extension of the \emph{ambient} $S$ by a group of order $p$. It splits by Lemma~\ref{lem:chart-extensions-scalar-extensions}, contradicting perfection.
\end{proof}

On $F[B]$ the translations are initially known only on $P_B$, and their values lack the coordinates in $B$. We use vanishing of first cohomology to extend the translation map from $P_B$ to $P_F$. Its values still lie in $V_B$. The map on the other side supplies the missing $B$ coordinates. The question is then whether the resulting vector transforms correctly even under matrices which mix the different summands.

\begin{lemma}\label{lem:flags-names-ordinary}
Let $B,C$ be disjoint mutually orthogonal full paired frames. Outside $B+C$ assume dimension at least $n_*$, or $n_*-1$ if both frames are single axes. Restriction induces an isomorphism
\begin{equation*}
    N(F)\ \longrightarrow\
    N(F[B])\times_{N(F[B+C])}N(F[C]).
\end{equation*}
\end{lemma}

\begin{proof}
Injectivity follows from Lemma~\ref{lem:flags-names-ordinary-restriction}. We work with the two full frames at once. Let $P=P_F$. Write $V_D$ for the complementary primal space at a full frame $D$, and $P_D=P_{F[D]}$.
We prove the primal case. Interchanging the paired spaces and using the inverse transpose action gives the dual case.

\textup{(1)}\enspace \emph{Extending each translation to the full kernel.} Let $f_B,f_C$ be compatible names. Any $a\in P_C$ normalizes $F[B]$ and $F[B+C]$. Conjugating $f_C$ by $a$ does not change its class because the action is inner. More explicitly, on a cocycle $z$ and an inner transporter $a$ one has
\begin{equation*}
    \pi(a)z(a^{-1}ga)=z(g)+(\pi(g)-1)z(a).
\end{equation*}
Therefore $a f_B$ agrees with $f_B$ on $F[B+C]$, and by injectivity on $F[B]$. The translation $u_B:P_B\to V_B$ is invariant under conjugation by $P_B$ since it is additive. It is also invariant under $P_C$ by the preceding argument. Thus it is invariant under all of $P$ by Lemma~\ref{lem:flags-names-kernel-join}.

For $x\in P$ define a cocycle on $F[B]$ by
\begin{equation*}
    c_x(a)=u_B(axa^{-1}x^{-1}).
\end{equation*}
The argument of $u_B$ lies in $P_B$ by Lemma~\ref{lem:flags-names-kernel-join}. To check the cocycle formula write
\begin{equation*}
 (ab)x(ab)^{-1}x^{-1}
   =a(bxb^{-1}x^{-1})a^{-1}\,(axa^{-1}x^{-1}).
\end{equation*}
Equivariance of $u_B$ gives $c_x(ab)=\pi(a)c_x(b)+c_x(a)$. For $a\in P_B$ the elements $a$ and $xa^{-1}x^{-1}$ have opposite images by the $P$-invariance just proved. Thus $c_x$ descends to $S_B$. Also $c_{xy}=c_x+c_y$, since
\begin{equation*}
 axy a^{-1}(xy)^{-1}=(axa^{-1}x^{-1})\,x(aya^{-1}y^{-1})x^{-1}.
\end{equation*}

By Lemma~\ref{lem:chart-thin-hom-quotient} and $V_B^{S_B}=0$ there is a unique $\widetilde u_B(x)\in V_B$ with
\begin{equation*}
    c_x(a)=(\pi(a)-1)\widetilde u_B(x)
    \qquad(a\in F[B]).
\end{equation*}
Uniqueness gives additivity. For $x\in P_B$ equivariance of $u_B$ gives $c_x(a)=(\pi(a)-1)u_B(x)$, hence agreement on $P_B$. Also $c_{axa^{-1}}(g)=\pi(a)c_x(a^{-1}ga)$ for $a,g\in F[B]$, proving equivariance for $F[B]$. Since an additive map to $V_B$ kills $\Phi(P)$, we have an $S_B$-equivariant $k$-linear map $\widetilde u_B:M=P/\Phi(P)\to V_B$.
Here the action of $F$ on $M$ factors through $S$ since inner conjugation by $P$ acts trivially. Construct $\widetilde u_C$ the same way. Their projections to $W=V_{B+C}$ agree on the image of $P_{B+C}$ by hypothesis, hence on $M$. Indeed the remaining quotient is $S_{B+C}$-trivial since $[P,F[B+C]]\Le P_{B+C}$, and $W$ has no nonzero fixed vectors.

\textup{(2)}\enspace \emph{Two commuting shears.} Use the primal decomposition $V=B\oplus C\oplus W$, denoting the primal lists by $B,C$. The agreement of the two $W$ components gives a unique $k$-linear $u:M\to V$ with the two prescribed projections. On $\Hom_k(M,V)$ let $S$ act by $g\cdot u=g u g^{-1}$. Set $\Delta_g=g\cdot u-u$. Then
\begin{equation*}
    \im\Delta_g\Le B\quad(g\in S_B),\qquad
    \im\Delta_h\Le C\quad(h\in S_C).
\end{equation*}
These containments follow by projecting, since $S_B$ commutes with projection off $B$ and $S_C$ with projection off $C$. Take paired bases and let $g=1+\lambda e_i e_j^\vee$ be an elementary shear of $S_B$, with distinct axes $i,j$ in $C\oplus W$. Take a basis vector $w$ of $W$ different from both, possible since $\dim W\Ge3$, and any $\beta\in B^\vee$, extended by zero on $C\oplus W$. Then $h=1+w\beta$ belongs to $S_C$ and commutes with $g$, since $\beta(e_i)=0$ and $e_j^\vee(w)=0$. On the space of maps this gives
\begin{equation*}
    (g-1)\Delta_h=(h-1)\Delta_g.
\end{equation*}
In evaluating the left side at $x$ we take $g\Delta_h(g^{-1}x)-\Delta_h(x)$. Thus its values lie in $gC+C$. Similarly the values on the right lie in $hB+B$. Consequently the two images lie in $C+Ee_i$ and $B+Ew$ respectively. These subspaces are disjoint, so both sides vanish. The $W$ component on the right at $x\in M$ is $w\beta(\Delta_g(h^{-1}x))$. Varying $x$ and $\beta$ gives $\Delta_g=0$.

These shears generate $S_B$. Interchanging $B,C$ also gives equivariance for $S_C$. Together the two groups generate $S$ by Lemma~\ref{lem:flags-names-kernel-join}. The isomorphism of Lemma~\ref{lem:flags-names-translations} now supplies the required class on $F$.
\end{proof}
\fi

\section{Combining the two restrictions}\label{sec:names-mixed}
\ifoutline\else

The third square in Figure~\ref{fig:restrictions} puts ordinary and affine restrictions together. Its proof reduces it to the ordinary square by using one extra axis. We are also going to paste along a path of cuts, where each next name might be defined only at its own step.

\begin{lemma}\label{lem:flags-names-mixed}
For an occurrence $L$ of $F$ and a full frame $B$, restriction induces an isomorphism
\begin{equation*}
    N(F)\ \longrightarrow\
    N(F[B])\times_{N(L[B])}N(L).
\end{equation*}
If two actual representatives agree on $L[B]$ after projecting the second to the complement, there is a representative on $F$ matching them both with these same coordinate conventions.
\end{lemma}

\begin{proof}
Consider first one axis $B$ and one cut with name $t$ giving $L$. Let $f$ on $F[B]$ and $g$ on $L$ have the stated agreement. Use an element of $L$ to carry $B$ to an orthogonal disjoint axis $C$, possible since $L$ covers $S$.
The transported name $f'$ on $F[C]$ agrees with $g$ on $L[C]$ because $g$ is invariant under inner transport. Thus the restrictions of $f,f'$ differ on $F[B+C]$ by a name vanishing on $L[B+C]$.
By Lemma~\ref{lem:flags-names-ordinary-restriction} and Lemma~\ref{lem:flags-names-cut} this difference is zero or a multiple of the restriction of $t$ in its sign.
If $f|_{F[B+C]}-f'|_{F[B+C]}$ is $\alpha$ times the restriction of $t$, add $\alpha t|_{F[C]}$ to $f'$. It still agrees with $g$ on $L[C]$ because $t$ vanishes on $L$. Only one auxiliary axis beyond $B$ is needed here, within the scalar spare.

The original $f$ and the adjusted $f'$ paste by Lemma~\ref{lem:flags-names-ordinary}. The restriction of the result to $L$ agrees with $g$ on $L[B]$, so equals $g$ by ordinary injectivity.
Uniqueness follows by the same injectivity on $F$. For the general case choose a decomposition into paired axes and a sequence of cuts
\begin{equation*}
 B=b_1+\cdots+b_m,\qquad F=L_0\Ge L_1\Ge\cdots\Ge L_s=L.
\end{equation*}
In the grid with entry $N(L_i[b_1+\cdots+b_j])$ at $(i,j)$, the given classes supply row $s$ and column $m$ by restriction. By Lemma~\ref{lem:flags-names-ordinary-restriction} each small square is of the type just proved.
Take the remaining rows in decreasing order of $i$, and in each take the columns in decreasing order of $j$. At $(i,j)$ paste the entries at $(i+1,j)$ and $(i,j+1)$ agreeing at $(i+1,j+1)$. This proves the assertion for arbitrary finite lengths.

Finally choose a representative on $F$ matching the given one exactly on $L$ by a coboundary. Its difference from the prescribed representative on $F[B]$ is a coboundary vanishing on $L[B]$.
Its defining vector is therefore fixed by the full complementary scalar and equals zero. This proves the assertion on representatives.
\end{proof}

We record the consequence for a list of additional conditions. Independence on the final group allows us to move them back past every step of the path. In applying the result it is important that all origins in this additional list are prescribed together.

\begin{lemma}\label{lem:flags-names-exchange}
Let $L$ be an occurrence of $F$. Suppose $R\Le N(F)$ restricts injectively to $L$. Fix common origins for this list. Write $F'=F(R)$ and $L'=L(R|_L)$. Then $L'$ is an occurrence in $F'$ of the same relative rank as $L$ in $F$, and
\begin{equation*}
    \begin{gathered}
        L'=(L\cap F')^\infty,\qquad N(F)\simeq N(L)\times_{N(L')} N(F'),\\
        \ker(N(F')\to N(L'))=\im \bigl(\ker(N(F)\to N(L))\to N(F')\bigr).
    \end{gathered}
\end{equation*}
One may also take $L$ to be an occurrence in an ordinary restriction $F[C]$ and $R$ a list on $F$ restricting injectively to $L$ after projection off $C$. In this case $L'$ is an occurrence in $F'[C]$ of rank $\mu_{F[C]}(L)$, and the displayed identities hold with ordinary projection in the maps to $N(L)$ and $N(L')$.
\end{lemma}

\begin{proof}
At any parent on a cut path to $L$ the names of $R$ are still independent. The next cut name is independent of them since it vanishes as a class on $L$, whereas no nonzero combination of the additional names does. Impose these two lists together in the parent's joint quotient.
By Lemma~\ref{lem:flags-names-cut}, imposing either first leaves a genuine independent list for the other. The common terminal is the terminal of the intersection, since every perfect subgroup satisfying both sets of zeros lies in both iterated terminals.
This also shows that the corresponding residual cut still has rank one. Iterating gives an occurrence in $F'$ of the same rank, with terminal $(L\cap F')^\infty$.

By Lemma~\ref{lem:flags-names-affine} the square of the four name spaces is a pullback. Paste these squares down the path. Explicitly, a pair of compatible classes at the final child and the first restricted parent determines data on the last square by restricting the latter class down the whole restricted path.
Paste on that last square, then proceed backward one parent at a time. This proves existence and uniqueness. A class on $F'$ vanishing on $L'$ pastes with zero on $L$, giving the kernel identity.
For an initial ordinary restriction use the pullbacks
\begin{equation*}
    N(F)\simeq N(F[C])\times_{N(F'[C])}N(F'),\qquad N(F[C])\simeq N(L)\times_{N(L')}N(F'[C]).
\end{equation*}
The first is Lemma~\ref{lem:flags-names-mixed} for the occurrence $F'$. The second is the result just proved inside $F[C]$, since Lemma~\ref{lem:flags-names-ordinary-restriction} identifies $F'[C]$ with the terminal for the projected list and origins. Substitution gives the desired pullback and hence the kernel identity. The rank assertion holds inside $F[C]$. Finally a perfect subgroup of $L\cap F'$ lies in $F'[C]$, so the terminal of the intersection is still $L'$.
\end{proof}
\fi

\section{A joint witness on a partial mark}\label{sec:flags-witness}
\ifoutline\else

Now take a finite cover $\pi:H\to\SL_E(V)$ with $p$-kernel. We allow $H$ to be imperfect. Keep $V^+=V$, $V^-=V^\vee$ and the bound $n_*$ from Section~\ref{sec:flags-names}. We follow the argument of \citet[Appendices~T.6 and~T.7]{HJSub26} for simultaneous choices of lifts.

Consider again the three affine actions at the beginning of the chapter. Suppose we want one group element over a given $g$ to fix $x,y,z$ in these actions. Fixing $x,y$ determines $u,v$. With these translations, the last condition is
\begin{equation*}
               g(z-x-y)=z-x-y .
\end{equation*}
Thus the individual points may occupy three axes, even though their joint stabilizer projects onto the full pointwise stabilizer of a single vector. The analogous criterion for many actions will be given by a quotient of the multiplicity space of each sign.

\begin{definition}\label{def:flags-witness-support}
For a signed mark $D=(D^+,D^-)$ let $T_D$ be its pointwise scalar stabilizer and write $|D|=\dim_E D^++\dim_E D^-$ for its size. A witness at $D$ for a tuple in an $H$-set means that the \emph{joint} pointwise stabilizer of that tuple maps onto a group containing $T_D$. We use this also for a set by listing its members.

In particular, if the entries are $z_i$, the test is
\begin{equation*}
    T_D\Le\pi\bigl(\bigcap_i H_{z_i}\bigr).
\end{equation*}
The intersection is taken before projection. A witness of size at most $b$ is one at a mark with $|D|\Le b$. The size bounds the minimum rank of a paired frame completing the mark. A line of vectors and a line of forms have total size two. The minimum rank is two if the line of forms annihilates the vector line and one otherwise (see Lemma~\ref{lem:chart-frames-completion}).

Use a size limit $b$ with $\dim V\Ge n_*+2b$. When comparing to a full frame $X$, require at least $n_*+b$ axes off $X$. The full frame itself need not have size at most $b$.
\end{definition}

If two marks witness the same tuple, their pointwise scalar stabilizers lie in the same image. When the dimension permits the scalar generation argument, the intersection of the marks is again a witness mark.

\begin{lemma}\label{lem:flags-witness-least}
If a tuple has a witness on a mark of size at most $b$, it has a least such mark, contained sign by sign in every qualifying mark of size at most $b$. This least mark is also contained in every full frame $X$ with the specified spare at which the tuple has a witness. A subtuple has a weakly smaller least mark.
\end{lemma}

\begin{proof}
For two small marks the sum of the signed dimensions is at most $2b$. By Lemma~\ref{lem:chart-frames-join} their pointwise stabilizers generate the pointwise stabilizer of the intersection.
Both are contained in the image of the same joint stabilizer. Intersect the finitely many qualifying marks. For comparison against $X$, first complete the small mark in projection off $X$ at cost at most $b$ by Lemma~\ref{lem:chart-frames-completion}.
Thus Lemma~\ref{lem:chart-frames-join} applies also to these two marks. Their intersection is small, so the claimed containment follows from minimality.
The last assertion follows by enlarging the joint stabilizer.
\end{proof}

For a partial mark $D$ one must distinguish $V/D^+$ from the middle natural module, which can be smaller. For instance, when $D^+=0$ and $D^-$ has dimension one, $V/D^+$ has a trivial quotient of dimension one. Yet it has no nonzero fixed vector. We will need both this last property and the vanishing of first cohomology.

\begin{lemma}\label{lem:flags-witness-affine-origin}
Suppose the middle dimension of $T_D$ is at least $n_*$. Then
\begin{equation*}
    (V^\epsilon/D^\epsilon)^{T_D}=0,\qquad
    H^1(T_D,V^\epsilon/D^\epsilon)=0.
\end{equation*}
Fix a subgroup of $H$ mapping onto $T_D$ and take $M$ minimal by inclusion among its subgroups still mapping onto $T_D$. On every affine space acted on by $M$ with linear part the pullback of a sum of the full signed modules, $M$ has a fixed point.
The same subgroup works simultaneously on any number of such spaces. On passage to the quotient by the corresponding copies of $D^+$ and $D^-$, the fixed point is unique.
\end{lemma}

\begin{proof}
\emph{The quotient action.} Write $X=D^+\cap\ker D^-$ and $W=\ker D^-/X$. We view $W$ inside $V/D^+$ via the natural injection. For $g\in T_D$ and $a\in V$, the displacement $ga-a$ lies in $\ker D^-$. Its class in $W$ vanishes for every $g$ exactly when $a\in D^+$, by Lemma~\ref{lem:chart-sections-displacement} with the two marks equal. Here we take a minimum completion of $D$ and its full middle group as the common support. This proves the zero fixed space.

The action modulo $W$ is trivial. Every cocycle into $V/D^+$ therefore lands in $W$ by perfection of $T_D$ (see Lemma~\ref{lem:chart-frames-normal-generation}). By the same displacement formula the cocycle has values $ga-a\bmod X$ for one $a\in V$. Inside $V/D^+$ it is the coboundary of $-a\bmod D^+$. Dualizing gives both conclusions for the other sign.

\emph{Lifting an origin.} The chosen $M$ is perfect, since its terminal still covers $T_D$. Consider one primal affine coordinate. Choose an origin and project to $V/D^+$. The displacement modulo $W$ is a homomorphism to an abelian group, so all displacements lie in $W$ by perfection.
The translations of the kernel over $T_D$ thus form a submodule of $W$ for the middle special linear group. If nonzero they fill $W$ by Lemma~\ref{lem:chart-thin-signed-maps}. Then the stabilizer in $M$ of any point of this quotient coordinate still covers $T_D$, since kernel translations correct the entire displacement.
It is proper, contradicting minimality. Thus the action on the quotient factors through $T_D$, where the cocycle calculation supplies a fixed point. Its full fiber has linear action trivial along $D^+$, so its translations are a homomorphism from the perfect group $M$.
Every point in the fiber is fixed. The same argument in each signed coordinate of each space uses this very $M$. Uniqueness in the quotient follows from the zero fixed space.
\end{proof}

We apply the preceding result to the product of all the fibers of a tuple. A point above one entry will be called a lift. The same lower point can occur several times with different lifts.

\begin{definition}\label{def:flags-witness-affine-step}
Let $\cU\to\cB$ be a surjective map of finite $H$-sets. For each $z\in\cB$ suppose the fiber is an affine space with direction
\begin{equation*}
    \bigoplus_{\epsilon} V^\epsilon\otimes_E I_z^\epsilon,
\end{equation*}
where $I_z^\epsilon$ are finite-dimensional multiplicity spaces. The stabilizer $H_z$ acts by affine maps with linear part $\pi$ on the signed factor and identity on multiplicities.
We allow one or both directions to be zero. For a tuple $(z_i)$ use the direct sums $I^\epsilon=\bigoplus_i I_{z_i}^\epsilon$. Repetitions are allowed in the tuple.
The joint stabilizer of the lower tuple acts on the product of these fibers.
\end{definition}

In each multiplicity space we will obtain a subspace $J^\epsilon$. Adding a term in $V^\epsilon\otimes_E J^\epsilon$ to a tuple of lifts will preserve the existence of a joint witness at each of the marks under consideration. Its projected stabilizer outside the specified scalar group may change. Such a term need not itself be available as a translation in the original fibers. It suffices to correct the displacement modulo the mark and then use perfection on the remaining coordinates.

\begin{lemma}\label{lem:flags-witness-witness}
In the preceding setting let a tuple $(z_i)$ have least witness mark $D$. There exist a tuple $a_*$ of lifts with a witness at $D$ and subspaces $J^\epsilon\Le I^\epsilon$ with the following property. For any mark $C\Ge D$ with at least $n_*$ middle axes, a tuple $a$ of lifts has a witness at $C$ exactly when
\begin{equation}\label{eq:joint-witness}
    (a-a_*)^\epsilon\ \in\
    V^\epsilon\otimes_E J^\epsilon+C^\epsilon\otimes_E I^\epsilon
    \qquad(\epsilon=+,-).
\end{equation}
One may replace $a_*$ by $a_*+\sum_\epsilon w^\epsilon$ with $w^\epsilon\in V^\epsilon\otimes_E J^\epsilon$ without changing the criterion. To test the displayed membership, project the multiplicity space to $I^\epsilon/J^\epsilon$. All the residual vectors or covectors of the difference must lie on $C^\epsilon$.
\end{lemma}

\begin{proof}
\emph{Finding the common translation space.} Take the joint stabilizer $B$ of the lower tuple and put $L=(B\cap\pi^{-1}T_D)^\infty$, $R=L\cap\ker\pi$. Choose one minimal subgroup of $L$ over $T_D$. It fixes a tuple $a_*$ by Lemma~\ref{lem:flags-witness-affine-origin}. Thus $L$ is the product of $R$ and this chosen subgroup.

Write
\begin{equation*}
    C_D^\epsilon=V^\epsilon/D^\epsilon,\qquad
    W_D^\epsilon=((D^{-\epsilon})^\perp+D^\epsilon)/D^\epsilon.
\end{equation*}
The latter is the copy of the signed middle module used in Lemma~\ref{lem:flags-witness-affine-origin}. The action on $C_D^\epsilon/W_D^\epsilon$ is trivial, so the displacement of $a_*$ there is a homomorphism from $L$ and vanishes by perfection. Hence the joint translation image of $R$ modulo $D$ lies in the two $W_D^\epsilon$ isotypes.
It is invariant under their full middle special linear group. They are nonisomorphic simple additive modules with endomorphism field $E$ by Lemma~\ref{lem:chart-thin-signed-maps}. The joint image is therefore of the form
\begin{equation*}
    \bigoplus_\epsilon W_D^\epsilon\otimes_E J^\epsilon.
\end{equation*}
Indeed this sum of simple ambient modules is semisimple, and every embedding of a simple summand is a tuple of $E$-scalar maps into the corresponding sign. Any correlations within a sign are retained by $J^\epsilon$.

\emph{Necessity.} A witness for $a$ at $C$ yields a perfect subgroup covering $T_C$ inside $L$, by taking the terminal of the appropriate preimage in the joint stabilizer of $a$.
Here $T_C\Le T_D$ and the joint stabilizer of $a$ is contained in $B$. Project the signed differences to
\begin{equation*}
  (V^\epsilon/C^\epsilon)\otimes_E(I^\epsilon/J^\epsilon).
\end{equation*}
All displacements of $a_*$ under $L$ vanish in this projection, since $L$ is the product of $R$ and the chosen subgroup fixing $a_*$. Thus the projected $a-a_*$ is invariant under $T_C$.
It vanishes by Lemma~\ref{lem:flags-witness-affine-origin}, proving necessity.

\emph{Sufficiency.} Suppose the stated membership holds. For $s\in T_C$ lift $s$ first to an element $h$ of the subgroup fixing $a_*$. For $r\in R$ the remaining displacement satisfies
\begin{equation*}
    (a-rha)^\epsilon=(1-s)(a-a_*)^\epsilon-(r a_*-a_*)^\epsilon.
\end{equation*}
We first make this zero modulo $C^\epsilon\otimes_E I^\epsilon$ in each sign.
The $C^\epsilon$-supported term is fixed, and the image of $1-s$ on $V^\epsilon$ annihilates the opposite list of $C$. This annihilator lies in that of the opposite list of $D$.
Thus modulo $C^\epsilon$ the required displacement lies in the projection of $W_D^\epsilon\otimes_E J^\epsilon$. One element of $R$ corrects both signs at all entries modulo $C$.
Consequently the group fixing the projected tuple in the preimage of $T_C$ covers $T_C$. Its terminal still covers $T_C$. On the remaining fibers the translations along $C^\epsilon$ are homomorphisms since $T_C$ fixes those axes.
They vanish on the terminal. This gives a witness at $C$ for the actual tuple. The membership test is unchanged by adding the indicated terms to $a_*$, and taking $C=D$ shows that the new tuple also has a witness at $D$.
\end{proof}

For the actions on $x,y,z$ above, take the single lower point with all three coordinates in its fiber. Then $D=0$, the center may be the zero tuple, and
\begin{equation*}
       I^+=E^3,\qquad J^+=\Span_E\{(1,0,1),(0,1,1)\}.
\end{equation*}
The joint translations are $(u,v,u+v)$. Projection modulo $J^+$ gives $z-x-y$.

A change in the flexible directions preserves the specified witnesses. It can still change the full image of the stabilizer. To see this, take $E=\F_3$ and $H=V\rtimes\SL_E(V)$ acting on affine hyperplanes. Over each hyperplane take a copy of the affine space $V$, with the diagonal action on pairs. At the hyperplane $R=\ker e_1^\vee$ the lower stabilizer is $R\rtimes\Stab_S(R)$, with $R$ acting by translations. The least mark is $D=(0,Ee_1^\vee)$. Indeed it is a witness, and zero cannot be a witness since $\Stab_S(R)<S$.

Here $J^+=E$ since $R\rtimes T_D$ is perfect and contains all translations in the middle space $R$. Perfection follows from that of $T_D$ and $[T_D,R]=R$, using the supported special linear group on $R$. Both $0$ and $e_1$ over $R$ have a witness at $D$. But the scalar $\diag(-1,-1,1,\ldots,1)$ lifts to an element fixing $0$, while no translation in $R$ can correct its displacement at $e_1$.
\fi

\section{One sequence of projections for all faces}\label{sec:names-deletions}
\ifoutline\else

Maps chosen separately on each tuple need not commute with taking faces. We choose one center over each lower point and use smaller tuples only to check this choice.

\begin{lemma}\label{lem:flags-witness-deletions}
Let $A\subseteq\cB$ have a witness of size at most $i$ and let $D$ be its least mark. Use the spare in Definition~\ref{def:flags-witness-support} with $b\Ge \max(1,i)$.
Let $\cU_A$ be all lifts over $A$. We also allow the version in which we restrict to the lifts fixed by a specified subgroup $Q\Le H$ with $\pi(Q)=S_X$ for a full frame $X$ with the stated spare, assuming at least one such lift over every point of $A$.

There is a sequence of set maps of $\cU_A$ over $A$, beginning at the identity, with these properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Every tuple with a witness of size at most $r\Le \min(i,b-1)$ has an image under each map with a witness of size at most $r$.
\item Its images under two consecutive maps together have one witness of size at most $r+1$.
\item The final image of all $\cU_A$ has a common witness at $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Centers and projections.} Choose by Lemma~\ref{lem:flags-witness-witness} one center $a^0$ for the tuple of all distinct points of $A$, with a witness at $D$.
In the restricted version take first a tuple of $Q$-fixed lifts. It has a witness at $X$, so $D\Le X$ by Lemma~\ref{lem:flags-witness-least}. By \eqref{eq:joint-witness} its difference from the center is the sum of a term in the flexible spaces $V^\epsilon\otimes_E J^\epsilon$ and a term on $X^\epsilon$.
Add only the former to the center. The new center still has a witness at $D$ and is fixed by $Q$, since the omitted term is fixed by the scalar $S_X$.

In each sign choose coordinates extending $D^\epsilon$ and, in the restricted version, adapted also to $X^\epsilon$. Center every lift at the chosen point over its own lower vertex.
Successively delete one coordinate axis outside $D^\epsilon$ in one sign, on all fibers at once. If $P_0$ denotes the cumulative projection in each sign, use the map
\begin{equation*}
                a\longmapsto a^0+P_0(a-a^0),
\end{equation*}
where $P_0$ acts as the identity on multiplicities.
The sets of fixed lifts are preserved, since the differences of $Q$-fixed lifts lie on $X^\epsilon$ and the projection preserves this list.

For a tuple of lifts with a witness at a mark $C$ of size at most $r$, let $D'$ be the least mark of its lower tuple. Repeated lower vertices use the same center entry. By Lemma~\ref{lem:flags-witness-least} we have $D'\Le C$ and $D'\Le D$.
Apply Lemma~\ref{lem:flags-witness-witness} to this lower tuple with its own multiplicities. The restricted center has a witness on $D$, so by \eqref{eq:joint-witness} we can adjust the tuple's own baseline $b'$ by its own flexible terms to differ from the restricted center only on $D$.
Write $a^0$ also for this restricted center. The point map uses $a^0$ throughout. Only the check of the witness uses $b'$. Because $P_0$ is the identity on $D$ we obtain in the signed coordinates
\begin{equation*}
    a^0+P_0(a-a^0)-b'
      =P_0(a-b')+(1-P_0)(a^0-b')
      =P_0(a-b').
\end{equation*}
The projection preserves the whole flexible spaces and sends the other term into $P_0(C^\epsilon)\otimes_E I^\epsilon$.
Since $D'\Le D$ and $P_0$ fixes $D$, those projected lists still contain $D'$ and have size at most $r$. The independent projections in the two signs need not preserve a pairing, which is why the witness test uses partial marks. Applying \eqref{eq:joint-witness} at this projected mark proves the assertion.

\textup{(2)}\enspace \emph{Consecutive maps.} Enlarge the witness mark of the first image by the one axis about to be deleted. Intersect its joint stabilizer with the preimage of the pointwise scalar of this enlargement. The intersection still maps onto that scalar.
The second image differs from the first only on that axis. The restricted group fixes this difference, hence fixes both images. Only one list has grown, and by at most one dimension. Thus its size has increased by at most one.

\textup{(3)}\enspace \emph{Final map.} Every final lift differs from its center only on the fixed lists of $D$. The joint stabilizer chosen for the center over $T_D$ therefore fixes them all.
\end{proof}

In particular the extra cost for two consecutive maps is one axis, independent of the number of points in the tuple and the dimensions of their multiplicity spaces. We will use this fact in Chapter~\ref{ch:placements} to fill chains of choices of initial lifts.

\fi
\space%
\fi

\ifnum\LastChapter>43
\chapter{Products of linear spaces and finite arrays}\label{ch:arrays}
\ifoutline\else
View an array with $R$ columns over a finite field $E$ as a linear map on $E^R$. Suppose a linear combination of translations becomes zero when we restrict each translating array to a fixed subspace $U$ of $E^R$. This is a joint restriction to $U$. We may express that combination using differences in directions that vanish on the subspace. What if we know such an expression for \emph{every} subspace of a given dimension? We want a single expression that works for all of them. The number of rows can be arbitrarily large. Only $R$, the ranks of the subspaces and the number of required differences should enter our bound, once the field is fixed.

Here is the issue even for one row over $\F_2$. Let $Z=\F_2^2$, $B=\langle e_1\rangle$, $\alpha=e_1^\vee$, $\beta=e_2^\vee$. Write $[\gamma]$ for translation by $\gamma\in Z^\vee$ and $\Delta(\gamma)=[\gamma]-[0]$. Neither of $\alpha,\alpha+\beta$ vanishes on $B$. Yet in characteristic two
\begin{equation*}
        \Delta(\alpha)+\Delta(\alpha+\beta)=[\alpha]\Delta(\beta).
\end{equation*}
The right side vanishes upon restriction to $B$. A condition on a sum of products of differences can thus be invisible on every individual product.

In fact even the demand of one hit on every line can require stronger hypotheses than vanishing on every line. In this same algebra $\Delta(\alpha)\Delta(\beta)$ is the sum of the four distinct basis elements. Its restriction to any line is zero, since each letter in the restricted algebra occurs twice. A product hitting all three lines would need at least three differences, since each nonzero form vanishes on just one line. But every such product is zero. Indeed the differences lie in the ideal generated by $\Delta(\alpha),\Delta(\beta)$, and the squares of both generators vanish. We will start with enough hits separately to get the desired number simultaneously.

We follow the covering argument of \citet[Appendix~R]{HJSub26}. We first obtain an expression meeting the conditions except at one subspace per term. To remove the exception we work in a tensor product on the rows. We use families of linear sections indexed in the same way for every direction, giving up one entire index when we gain a kernel factor. This keeps the number of occurrences of each type the same in every term of a relation, using only the original rows. We will also see that the number of designated factors need never exceed the starting demand.

The last sections concern the action on the coefficients of functions on arrays. We will pass between permutation modules, tensor powers and tests by rotations in disjoint planes. Both the covering result and the rotation test enter the proof about additional directions in Chapter~\ref{ch:probes}.
\fi

\section{Relations with prescribed multiplicities}\label{sec:flags-multiview}
\ifoutline\else

We need a fact about tensor slots with entries in prescribed subspaces. Each subspace specifies one type of entry. In a relation the type of the entry at one slot may vary between terms, but we require the number of slots of each type to remain fixed. We want to write every such relation as a sum of relations changing at most one slot of each type.

Following \citet[Appendix~R.2]{HJSub26}, we obtain this by grading a polynomial algebra in two ways. The degree bound we need follows from the multiview ideal theorem as stated in \citet[Theorem~4.1 and p.~7]{CDG}. For the earlier determinantal argument see \citet[Lemma~4.12]{Li13}. We give a direct proof using the same idea of a minimal violation of the rank inequalities. In this section all vector spaces are finite dimensional over an arbitrary field $k$.

\begin{lemma}\label{lem:flags-multiview-independent}
For subspaces $V_i$ of a common $W$, indexed by a finite set $I$, put $r(J)=\dim\sum_{i\in J} V_i$. Choose nonnegative integers $b_i$. There exist $b_i$ vectors in each $V_i$ forming one independent family if and only if
\begin{equation*}
    \sum_{i\in J} b_i\Le r(J)\quad(J\subseteq I).
\end{equation*}
Over an infinite field the same choices of ordered bases of all $V_i$ can realize independence of their initial segments simultaneously for all admissible counts.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Criterion.} Necessity follows by restriction. For sufficiency discard zero counts, then induct on the total count. The zero case uses the empty family. For a proper nonempty set $J$ with equality, first choose its vectors by induction. They span $\sum_{i\in J}V_i$. Quotient by that space and apply induction to the others, using the inequalities on $J\cup J'$ after subtracting $r(J)$ on both sides. Lift each chosen vector from the corresponding original subspace.

If no such set gives equality, pick any nonzero vector from any requested space. Quotient by its span and decrease that count by one. The rank of a subset containing that index decreases by at most one, and its required count decreases by one. Other nonempty subsets had at least one unit of slack. Induction and lifting again apply.

\textup{(2)}\enspace \emph{Simultaneous choices.} In the coordinates of ordered lists of the right lengths, one minor for each admissible count is a nonzero polynomial by the criterion. Include the basis determinants. Over an infinite field the finite product is nonzero at a common point.
\end{proof}

Write $\Sym(W)$ for the symmetric algebra on a vector space $W$, that is, the polynomial ring in a basis of $W$, with $W$ its degree-one part. For instance, take $V_1=V_2=W=\langle x,y\rangle$ with $x,y$ independent. In the two copies of $W$ use variables $x_1,y_1$ and $x_2,y_2$. Then $x_1y_2-y_1x_2$ is a relation for the map below. It has degree one in each copy. The variables $t_i$ in the target keep track of these separate degrees.

\begin{lemma}\label{lem:flags-multiview-generators}
Let $V_i\subseteq W$ for $i\in I$, with $I$ finite, and let $t_i$ be independent variables. Grade $\Sym(\bigoplus_i V_i)$ by the degrees in the respective summands. Consider the homomorphism
\begin{equation*}
    \Sym\bigl(\bigoplus_i V_i\bigr)\longrightarrow
    \Sym(W)[t_i:i\in I],\qquad
    v\in V_i\longmapsto t_i v.
\end{equation*}
Its kernel is generated as an ideal by multihomogeneous relations of degree at most one in every summand.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Normal forms.} We may extend to an infinite field. In any fixed multidegree the kernel, the spaces of generators of the indicated degrees and the sums of their products commute with field extension, by linear algebra. Use bases $v_{ij}$ satisfying Lemma~\ref{lem:flags-multiview-independent}, writing $X_{ij}$ for the corresponding variables. Here and below we can omit a zero summand. In a monomial let $m_i$ be the largest index used in type $i$ of positive degree. Call it standard when for every nonempty subset $J$ of its support,
\begin{equation*}
    \sum_{i\in J}(m_i-1)<r(J),\qquad
    r(J)=\dim W_J,\qquad W_J=\sum_{i\in J}V_i.
\end{equation*}
If standardness fails, take an inclusion-minimal violating $J$. Since $\sum_{i\in J}(m_i-1)\Ge r(J)$, decrease the numbers $m_i-1$ on $J$ as necessary to obtain nonnegative $b_i$ of sum $r(J)$. The proper subsets satisfy the rank inequalities by minimality. The count on the whole of $J$ is now an equality. Thus $v_{ij}$ with $i\in J$ and $1\Le j\Le b_i$ form a basis of $W_J$.

\textup{(2)}\enspace \emph{Determinant relation.} Take a square determinant in this basis with columns
\begin{equation*}
    v_{ij}X_{i,m_i}-v_{i,m_i}X_{ij}
    \quad(i\in J,\ 1\Le j\Le b_i).
\end{equation*}
There are exactly $r(J)$ columns. The image of the determinant vanishes. Indeed, over the fraction field of the target, the nonzero row functional $W_J\to\operatorname{Frac}(\Sym(W)[t_i:i\in I])$ given by the degree-one inclusion annihilates every specialized column. Applying this functional to a specialized column gives
\begin{equation*}
         v_{ij}t_i v_{i,m_i}-v_{i,m_i}t_i v_{ij}=0.
\end{equation*}
Now expand the determinant in the source ring, using the two summands of each column. In each nonvanishing term of the multilinear expansion at most one column of any type can contribute its second part, since two such columns are proportional.

Every surviving term is therefore divisible by
\begin{equation*}
    \prod_{i:b_i>0}X_{i,m_i}^{b_i-1}.
\end{equation*}
This monomial has nonzero image in a domain, so division preserves the relation. The remaining degree in type $i$ is one if $b_i>0$ and zero otherwise. The term from taking the first part in every column is $\prod_{i:b_i>0} X_{i,m_i}$ with coefficient one in matching basis order. Every other term strictly lowers the sum of variable indices. The all-first term divides the offending monomial. Repeated reduction thus gives a sum of standard monomials.

\textup{(3)}\enspace \emph{Independence.} The empty monomial is independent, so suppose a nonzero linear combination of standard monomials in one multidegree $(d_i)$ maps to zero. Ignore absent types and common $t_i$ factors. Choose a coordinatewise maximal index vector $m$ among the terms with nonzero coefficients. Put
\begin{equation*}
    L_i=\langle v_{ij}:j<m_i\rangle,\qquad L=\sum_i L_i.
\end{equation*}
The sum defining $L$ is direct in $W$, and $v_{i,m_i}\notin L$ for every $i$. Both assertions follow from the rank inequalities, since any one prefix length $m_i-1$ may be increased by one. For a subset containing that index this uses the strict inequality in the definition of a standard monomial, and the other inequalities do not change.

Pass to $\Sym(W)$ modulo the sum of the ideals $(L_i)^{d_i}$. Every other index vector has a coordinate strictly below $m_i$ by maximality, hence all $d_i$ of its factors there lie in $L_i$. It disappears. Among the terms with vector $m$ take the smallest total number of factors with indices strictly below $m_i$ in their respective types.

Write $W=L\oplus W'$ and look in that total $L$-degree. Each $v_{i,m_i}$ now contributes just its projection to $W'$, since taking any of its other components would increase the $L$-degree. Each selected monomial gives a distinct monomial in the independent prefix vectors with fewer than $d_i$ such factors per type. Indeed the prefix factors determine all remaining exponents from the $d_i$ and the fixed maxima $m_i$. No monomial of this form lies in the discarded ideals. Its coefficient is the original nonzero scalar times a product of powers of the nonzero forms $v_{i,m_i}\bmod L$ in $\Sym(W/L)$. No cancellation is possible. This contradiction proves independence and the claimed generation.
\end{proof}

We now impose the second grading, the degree in each tensor slot. We will apply the result to arrays by taking the slots to be distinct rows. A slot can hold a whole element of a row algebra.

\begin{lemma}\label{lem:flags-multiview-slots}
Fix subspaces $P_i$ of $Q$ and nonnegative counts $d_i$ of sum $N$. A layout is a word $a=(a_1,\ldots,a_N)$ using type $i$ exactly $d_i$ times. Consider the map
\begin{equation*}
    \bigoplus_a \bigotimes_{j=1}^N P_{a_j}
    \longrightarrow Q^{\otimes N}.
\end{equation*}
It adds the natural inclusions. Its kernel is spanned by relations on subsets of slots in which each participating type occurs once, tensored with identical fixed factors and types on the remaining slots. In one such relation both the participating slots and the set of types on them are fixed. Their matching may vary. For example if a vector $v$ lies in both $P_i$ and $P_j$, the same tensor $v\otimes v$ occupies both layouts $(i,j)$ and $(j,i)$. The difference of those two copies is an allowed relation.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:flags-multiview-generators} with $W=Q^{\oplus N}$ and $V_i=P_i^{\oplus N}$. The map preserves the additional grading by degrees at the $N$ slots, with the $t_i$ of slot degree zero.

Take homogeneous components of the generators also in this grading. In multidegree $(d_i)$ and degree exactly one at each slot, the source identifies with the displayed direct sum and the target with $Q^{\otimes N}$ times the common $t$-monomial. A contributing generator has degree one at some slots and zero elsewhere, and degree one at some types and zero elsewhere. Its complementary multiplier expands as a sum of fixed pure tensors on the unused slots. This gives the asserted span.
\end{proof}
\fi

\section{Translating the rows of an array}\label{sec:flags-covering}
\ifoutline\else

Return to $E=\F_q$ with $q=p^f$, and take $k=\F_p$. An array with $R$ columns and row set $\Omega$ is an $E$-linear map from $Z=E^R$ to $E^\Omega$. Each of its rows is a linear form on $Z$. We use the group algebra of the additive group of such arrays. Multiplication of translation operators adds the arrays. Restricting all rows to $U\Le Z$ gives a homomorphism of group algebras.

A single difference in one row which vanishes upon restriction will be called a hit. We are going to control the length of the lists of such hits in a simultaneous expression. All the ranks, exponents and lengths are nonnegative integers. These are arguments about spans. No enumeration of arrays or of the terms in a spanning expression will be needed by the algorithm.

\begin{definition}\label{def:flags-covering-differences}
Let $Z=E^R$, $Q=k[(Z^\vee,+)]$ and $\cA=\bigotimes_{v\in\Omega} Q_v$ with one copy for each row of a finite index set $\Omega$. The dual $Z^\vee$ here is $E$-linear. The basis elements have product $[\alpha][\beta]=[\alpha+\beta]$. Write $\Delta(\beta)=[\beta]-[0]$ in $Q$ and use a subscript $v$ to place it in a row.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For an $E$-space $U\Le Z$ use the restriction $Q\to k[(U^\vee,+)]$ with kernel $L_U$. Let $I_U$ be the ideal of $\cA$ generated by $L_U$ on all rows. Also put
\begin{equation*}
    \cF_U^h
      =\sum_{\substack{S\subseteq\Omega\\ |S|=h}}
          \bigotimes_{v\in\Omega}
          \begin{cases}L_U& v\in S,\\ Q& v\notin S.\end{cases}
\end{equation*}
Thus $\cF_U^h$ requires $h$ different rows. An arbitrary power $I_U^h$ allows repetitions. On one row $L_U$ is generated as an ideal by $\Delta(\beta)$ with $\beta|_U=0$, since any two basis letters giving the same restriction differ by a translate of one such difference.
\item In a product designate occurrences of $\Delta_v(\beta)$ with $\beta\ne0$. Such an occurrence hits $U$ when $\beta|_U=0$. The length counts designated occurrences, even for repeated directions. Other factors may be arbitrary multipliers. For example $[\alpha]\Delta(\beta)$ with $\beta\ne0$ can be given length one. Call the designations sparse if their row indices are all distinct. A span of such products permits a different choice of designations on each term. Multipliers may always be expanded into pure tensors on the rows.
\item For a decomposition into a sum of directions one may telescope a designated occurrence using
\begin{equation*}
    \Delta(\alpha+\beta)=\Delta(\alpha)+[\alpha]\Delta(\beta).
\end{equation*}
In each resulting term one new direction replaces the old one in that row. A nonzero $E$-multiple of a direction hits exactly the same spaces, so we can telescope using any $E$-linear combination. The new factor uses the actual multiple. We do not need the principal ideals of $\Delta(\beta)$ and $\Delta(c\beta)$ to coincide for $c\in E^\times$.
\end{enumerate}
\end{definition}

For a single $U$, membership in $I_U^D$ gives a sum of products with $D$ designated hits on $U$. For membership in $\cF_U^D$ the hits must occupy different rows. Our aim is to go from such a statement separately for each $U$ of dimension at most $r$ to one expression with $a$ hits for every $U$ simultaneously. We pay by starting at a larger $D$. For the precise general statement see Lemma~\ref{lem:flags-covering-cover}.

First we work with sparse designations. To advance from dimension $i-1$ to dimension $i$ we first arrange that every term meets the new demand with at most one exception. We then group by the exception and apply the result about tensor slots. We record the estimates for choosing directions and for counting successes in these arguments.

\begin{lemma}\label{lem:flags-covering-tails}
For a sum $Y$ of independent indicators whose means sum to $\mu$ and any real $h$,
\begin{equation*}
    \Pr(Y<h)\Le 2^h e^{-\mu/2},\qquad
    \Pr(Y>h)\Le 2^{-h}e^\mu.
\end{equation*}
The first bound remains valid if instead the conditional success probabilities given all past trials have fixed lower bounds of sum $\mu$.
\end{lemma}

\begin{proof}
For an indicator $X$ of mean $t$, the expectations of $2^{-X}$ and $2^X$ are $1-t/2$ and $1+t$, respectively. Bound these by $e^{-t/2}$ and $e^t$, multiply, and use Markov's inequality. In the conditional case iterate conditional expectations of $2^{-Y}$.
\end{proof}
\fi

\section{Choosing a direction with a prescribed weight}\label{sec:arrays-weighted}
\ifoutline\else

Suppose all $(i-1)$-spaces have many hits. Give weights to the $i$-spaces and try to hit a large total weight by changing a single designated factor. The change must come from a telescoping identity, so we need many directions of large weight. More precisely, we need an old direction in the span of directions of large weight. We give the argument of \citet[Appendix~R.1]{HJSub26}, keeping track of the contribution of each level of that span.

\begin{lemma}\label{lem:flags-covering-weighted}
Let $1\Le i\Le R$, and let a multiset of nonzero covectors hit every $(i-1)$-space at least $b$ times. Put weights $w_C\Ge0$ on the $i$-spaces with sum one and maximum at most $1/2$. Write
\begin{equation*}
    h(\gamma)=\sum_{C:\gamma|_C=0} w_C,\qquad
    h^*(\beta)=\max\{t:\beta\in\langle\gamma\ne0:h(\gamma)\Ge t\rangle_E\}
    \quad(\beta\ne0).
\end{equation*}
Then $\sum_{\beta} h^*(\beta)\Ge b/(4q)$, counting multiplicities in the given multiset. Here $h^*(\beta)$ is the hit weight one can guarantee on \emph{each} replacement when telescoping a difference in direction $\beta$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Nested levels.} Choose a basis $\gamma_1,\ldots,\gamma_R$ of $Z^\vee$ greedily, maximizing $h$ outside the span of the preceding vectors. For $0\Le j\Le i$ let $C_j$ be the common kernel of the first $R-j$ forms, of dimension $j$. For $0\Le j<i$ write $t_j=h(\gamma_{R-j})$ and put $t_{-1}=0$. The levels are nondecreasing. Every nonzero vector of $C_j^\perp$ has $h^*\Ge t_j$, and $h\Le t_j$ on $C_j^\perp\setminus C_{j+1}^\perp$ by the greedy choice.

\textup{(2)}\enspace \emph{Averaging a shell.} For $D\Le Z$ average the fraction of its vectors in a weighted $i$-space, writing
\begin{equation*}
    M(D)=\sum_C w_C q^{\dim(D\cap C)-\dim D}.
\end{equation*}
Choose $u$ extending $C_j$ to $C_{j+1}$ and choose $\gamma$ uniformly in $C_j^\perp$ subject to $\gamma(u)\ne0$.

If $u\in C_j+C$, then $\gamma$ cannot hit $C$, and the corresponding summand of $M$ does not change. Otherwise $u$ is independent of $C_j+C$. In the quotient by $C_j$ the form on the image of $C$ is uniform even after requiring $\gamma(u)\ne0$. Hence the probability of hitting $C$ is $q^{\dim(C_j\cap C)-i}$. Since $C_{j+1}\cap C=C_j\cap C$ in this case, its summand of $M$ loses the fraction $1-1/q$. Therefore
\begin{equation*}
    M(C_j)-M(C_{j+1})
      =(1-1/q)q^{i-j}\mathbb E h(\gamma)
      \Le (1-1/q)q^{i-j}t_j.
\end{equation*}
We have $M(C_0)=1$ and $M(C_i)\Le (1+1/q)/2$, since at most half the weight is on $C_i$ and every other $i$-space meets it in dimension at most $i-1$. Sum the differences and divide by $1-1/q$ to get $\sum_{j<i}q^{i-j}t_j\Ge1/2$.

\textup{(3)}\enspace \emph{Counting occurrences.} A uniform $(i-1)$-space containing $C_j$ is hit by a given nonzero vector of $C_j^\perp$ with probability
\begin{equation*}
    \frac{q^{R-i+1}-1}{q^{R-j}-1}\Le q^{-(i-1-j)}.
\end{equation*}
Indeed its annihilator is a uniform $(R-i+1)$-space of $C_j^\perp$, so the ratio counts the expected fraction of nonzero vectors in it. No outside direction can hit. Thus there are at least $bq^{i-1-j}$ given occurrences in $C_j^\perp$. Each occurrence in $C_j^\perp$ can be credited with $t_j-t_{j-1}$, since the total credit through its last such level is at most its $h^*$. Summing gives
\begin{equation*}
    \sum_\beta h^*(\beta)\Ge b\sum_{j<i} (t_j-t_{j-1}) q^{i-1-j}
    \Ge (b/q)(1-1/q)\sum_{j<i} q^{i-j}t_j \ \Ge\ b/(4q).
\end{equation*}
The last inequality uses the lower bound at the end of part~2 and $1-1/q\Ge1/2$.
\end{proof}

We need to rule out concentration on a single space. If all weight is placed on one $i$-space $C$, no direction outside $C^\perp$ can be expanded using only hits on $C$. Yet sufficiently many copies of all nonzero directions outside $C^\perp$ hit every $(i-1)$-space as often as desired. Indeed a space of dimension $i-1$ cannot contain $C$.
\fi

\section{All but one subspace}\label{sec:arrays-one-exception}
\ifoutline\else

Assign a weight to each pair of distinct $i$-spaces, penalizing pairs at which few hits have been obtained. Choose one endpoint uniformly after choosing a pair according to its weight. The weight of a single endpoint is then always at most $1/2$, so Lemma~\ref{lem:flags-covering-weighted} applies. This explains why we aim first for all but one space.

Changing a direction may also cost an old hit on some of the $(i-1)$-spaces. We use a second sum of weights to retain enough old hits. It will be enough to count the survivors from a fixed set of $A$ hits per space, even when some spaces start with many more.

\begin{lemma}\label{lem:flags-covering-one-exception}
Suppose $1\Le i\Le R$, $H\Ge1$, and a product has $N$ sparse designated occurrences with at least $A$ hits on every $(i-1)$-space, where
\begin{equation*}
    A\Ge 1024q(1+H+Ri\log_2(2q)).
\end{equation*}
It is a sum of products with at most $N$ sparse designations in two classes. The untouched class hits each $(i-1)$-space at least $A/4$ times. The new class gives at least $H$ hits on all but at most one $i$-space.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Old hits.} We take $A$ integral, rounding it up if necessary. If there is only one $i$-space, leave all designations untouched and use it as the exception. Otherwise take $T=\lfloor N/4\rfloor$ steps. At each step remove one occurrence from the untouched set and telescope it into one new designation per surviving term.

For each $(i-1)$-space $D$ select $A$ of its initial hits. Let $m_D$ count the selected hits still untouched. Put
\begin{equation*}
    \Xi=\sum_D 2^{A/4-m_D},\qquad
    \rho=1+\frac{A}{N-T}.
\end{equation*}
A single occurrence may be selected for several spaces. Let $S$ be the set of all untouched occurrences, distinguishing repetitions. For a uniform choice from $S$, the term for $D$ doubles with probability $m_D/|S|\Le A/(N-T)$ and otherwise stays unchanged. Thus $\mathbb E\Xi'\Le\rho\Xi$ for the next value.

\textup{(2)}\enspace \emph{Pair weights.} If $u_C$ counts the new hits at $C$, put
\begin{equation*}
    \Psi=\sum_{\{C,C'\}:\,C\ne C'} 2^{-u_C-u_{C'}},
    \qquad \tau=2^{-2H},\qquad
    \theta=1-\frac{A}{32qN},
\end{equation*}
summing over unordered pairs of $i$-spaces. Maintain the strict inequality
\begin{equation}\label{eq:array-potential}
    \rho^{T-s}\Xi+\theta^{T-s}\Psi/\tau<1,
\end{equation}
after $s$ steps. Initially both contributions are at most $1/4$, since $N\Ge A$, $N/5\Le T\Le N/4$ and
\begin{equation*}
    \rho^T\Xi\Le e^{A/3} q^{R(i-1)} 2^{-3A/4},\qquad \theta^T\Psi/\tau\Le e^{-A/(160q)} q^{2Ri} 2^{2H}.
\end{equation*}
Thus while the inequality holds $m_D>A/4$ for every $D$. At step $T$ it also gives $\Psi<\tau$, so no two distinct $i$-spaces can both have fewer than $H$ new hits.

\textup{(3)}\enspace \emph{A deletion good for every new term.} At step $s<T$ assign to $C$ the sum of weights of its incident pairs divided by $2\Psi$. These weights sum to one and none exceeds $1/2$. The remaining set $S$ still has at least $A/4$ hits per $(i-1)$-space. By Lemma~\ref{lem:flags-covering-weighted} the average of $h^*(\beta)$ on $S$ is at least $A/(16qN)$.

For a chosen occurrence with direction $\beta$, telescope its difference into directions of $h$-value at least $h^*(\beta)$. Each replacement hits at least the weight fraction $h^*(\beta)$ of pairs at one or both endpoints, since summing incident weights counts a pair at most twice. Those pairs lose at least half their weight. Thus every surviving term has new pair sum bounded by $(1-h^*(\beta)/2)\Psi$.

Averaging these upper bounds over the choice of the deleted occurrence gives
\begin{equation*}
    \mathbb E_{\beta\in S}
      \bigl(\rho^{T-s-1}\Xi'
            +\theta^{T-s-1}(1-h^*(\beta)/2)\Psi/\tau\bigr)
       \Le \rho^{T-s}\Xi+\theta^{T-s}\Psi/\tau<1.
\end{equation*}
The next value $\Xi'$ depends on the occurrence alone. The second summand inside the expectation bounds the contribution for every possible replacement. One deletion therefore maintains \eqref{eq:array-potential} for \emph{all} child terms of its telescope. Continue separately in each child. No step uses a row twice, and the procedure has at most $T$ steps on each branch.
\end{proof}
\fi

\section{Removing the exception on the original rows}\label{sec:arrays-exception}
\ifoutline\else

Group the summands with the same exceptional space $B$. As in the example at the beginning of the chapter, we use the condition at $B$ on their sum. The other spaces must continue to have enough hits term by term.

Consider the restriction of a row to $B$. A factor in the kernel of this restriction gives a hit at $B$. To obtain the other hits, we use linear sections lifting the restricted rows back to the original space, following \citet[Appendix~R.2]{HJSub26}. We assign an index to each section. For every index that we keep, we keep one row for \emph{each} line in $B^\vee$. One more kernel row may cost us all the rows of one index. This is affordable because, after projecting to $B$, the number of slots needed to apply Lemma~\ref{lem:flags-multiview-slots} then decreases by exactly one for every nonzero type.

\begin{lemma}\label{lem:flags-covering-exception}
Fix an $i$-space $B$, $1\Le i<R$, a demand $a\Ge1$, and an integer
\begin{equation*}
    k_0\Ge 100q(1+a+Ri\log_2(2q)).
\end{equation*}
Suppose $w\in\cF_B^a$ is a sum of products of sparse length at most $N$. In each product two disjoint classes of designations give at least $k_0$ hits on every $(i-1)$-space and at least $a$ hits on every $i$-space other than $B$, respectively. Then $w$ is spanned by products of sparse length at most $N$ hitting every $i$-space at least $a$ times.
\end{lemma}

\begin{proof}
We call every $i$-space $B'\ne B$ a rival of $B$. The proof has four steps. We choose sections, arrange the designated rows in the tensor product, lift relations between their projections, and then apply the lifting argument repeatedly.

\textup{(1)}\enspace \emph{Sections and types.} Let $\pi:Q\to Q_B=k[(B^\vee,+)]$ be restriction, with kernel $L_B$. The nonzero types are the $E$-lines $\ell$ in $B^\vee$. Take $P_\ell$ in $Q_B$ to be the ideal generated by the differences of nonzero elements of $\ell$, and put $P_0=Q_B$.

Choose $k_0$ linear sections $\gamma_j:B^\vee\to Z^\vee$, allowing repetitions, so that for each other $i$-space $B'$ at least $2a$ indices $j$ have $\gamma_j(\ell)\subseteq (B')^\perp$ for some line $\ell$.

To see existence, put $d=i-\dim(B\cap B')>0$. On the $d$-space of forms in $B^\vee$ vanishing on $B\cap B'$, restriction of a random section to $B'$ gives a uniform map to $(B'/(B\cap B'))^\vee$. The freedom to add any map into $B^\perp$ gives uniformity, since $B^\perp$ restricts onto that target. The map is singular exactly when some line in this $d$-space is carried by the section into $(B')^\perp$. Expose the first $d-1$ columns. If they are dependent the map is already singular, and otherwise the last one lies in their span with probability $1/q$. Independent trials, Lemma~\ref{lem:flags-covering-tails} and the bound $q^{Ri}2^{2a}e^{-k_0/(2q)}<1$ give a common choice. Write $s_j:Q_B\to Q$ for the induced algebra sections, so $s_j([\alpha])=[\gamma_j(\alpha)]$. Call an index successful for a rival if it has the indicated property for at least one line.

\textup{(2)}\enspace \emph{Complete indices.} Write $m=(q^i-1)/(q-1)$. For $0\Le h\Le a$ let $W_h$ be the span of row tensors with
\begin{itemize}[leftmargin=1.8em]
\item $h$ distinct rows in $L_B$,
\item a set $J\subseteq\{1,\ldots,k_0\}$ of size $k_0-h$, with one further row in $s_j P_\ell$ for every pair $(j,\ell)$ with $j\in J$ and $\ell$ a nonzero type, all these rows distinct,
\item arbitrary entries on the remaining rows.
\end{itemize}
We call an index \emph{complete} when it has all $m$ assigned rows. Thus $W_h\subseteq\cF_B^h$. The conditions specify $h+(k_0-h)m$ distinct rows. No condition is imposed on whether any extra row is in $L_B$. In $W_a$ at least $a$ successful indices survive for every rival $B'$. Each assigned row expands into terms with a designated difference in $\gamma_j(\ell)$, since $s_j$ is an algebra map. The $a$ kernel rows supply hits on $B$. Designating one difference on each of the specified rows works for all rivals at once. Thus $W_a$ has the required hits with length $a+(k_0-a)m$.

Expand the given products into pure row tensors. If the first class already hits $B$ at least $a$ times, accept the term. Otherwise let $h_0<a$ be the number of such hits, giving $h_0$ rows in $L_B$. For every $\ell$, the hyperplane of $B$ annihilated by $\ell$ has at least $k_0-h_0$ more first-class hits. Their designated directions restrict to nonzero elements of $\ell$, so the sets of rows for different lines are disjoint. For each such row $x$ the whole entry $\pi x$ belongs to $P_\ell$, even if $\pi x=0$. Thus $N\Ge h_0+(k_0-h_0)m\Ge a+(k_0-a)m$ whenever a term needs processing.

Choose $k_0-h_0$ of these rows per type and number them from $1$ to $k_0-h_0$ within each type. At a chosen row $x$ of type $\ell$ and index $j$ write
\begin{equation*}
    x=s_j\pi x+(x-s_j\pi x)\in s_jP_\ell+L_B.
\end{equation*}
If the kernel choices bring the count to at least $a$, accept using $a$ such kernel or original $B$-rows and the unchanged second class. These rows are among the original designated rows, so the length is at most $N$. Otherwise we now have $h<a$ chosen kernel rows and have lost at most $h-h_0$ complete indices. There remain at least $k_0-h$ complete indices. Select that many, and forget the assignments on all further rows. The tensor belongs to $W_h$.

\textup{(3)}\enspace \emph{Raising the kernel count.} We prove
\begin{equation}\label{eq:array-kernel-row}
    W_h\cap\cF_B^{h+1}\subseteq W_{h+1}\qquad (0\Le h<a).
\end{equation}
Work modulo the vector subspace $W_{h+1}$. We may always use $J=\{1,\ldots,k_0-h\}$. Indeed, suppose $j\in J$ is to be replaced by $l\notin J$. Change $s_j$ to $s_l$ on its $m$ assigned rows one at a time. The difference at the changed row is in $L_B$ because $\pi s_j=\pi s_l$. Every error has one more row in $L_B$, and all other indices are intact. For each error we keep the $k_0-h-1$ indices in $J\setminus\{j\}$, leaving the other $m-1$ rows of index $j$ unrestricted. Thus every error lies in $W_{h+1}$. Repeat to obtain the indicated set of indices. Also replace any entry on a remaining unrestricted row $x$ by $s_1\pi x$, since the error leaves every complete index intact.

Fix the $h$ kernel rows and expand in fixed bases of $L_B$ there. Project the remaining rows to $Q_B$. For each fixed set of kernel rows and fixed basis tensor there the projected sum must vanish. Indeed split $Q=L_B\oplus s_1 Q_B$. In this splitting $\cF_B^{h+1}$ has zero component on exactly these $h$ kernel rows. A tensor with a different prescribed set of $h$ kernel rows projects to zero in at least one of the other rows. Thus no other choice of $h$ rows contributes to that component, and the errors already discarded lie in $\cF_B^{h+1}$.

Regarding each unassigned row as having type zero, this is a relation of layouts with exactly $k_0-h$ slots of each nonzero type and the rest of type zero. To lift, use the sections indexed by $J$ once each in every nonzero type, and $s_1$ for type zero. With the fixed kernel tensor restored, this linear lift modulo $W_{h+1}$ is independent of the assignment of indices. Indeed a transposition in one type gives
\begin{equation*}
    s_j(x)\otimes s_k(y)-s_k(x)\otimes s_j(y)
     =(s_j-s_k)(x)\otimes s_k(y)+s_k(x)\otimes(s_k-s_j)(y).
\end{equation*}
In each error only index $j$ is lost and a kernel row is gained. In the first error the second slot retains index $k$, and in the second error the first slot supplies that index. Every permutation is a product of transpositions, giving independence for an arbitrary assignment.

By Lemma~\ref{lem:flags-multiview-slots} it suffices to lift relations with one changed slot per participating type. Use index $1$ on all changing slots and identical assignments outside. This is possible because each participating nonzero type has exactly $k_0-h-1$ unchanged slots. In particular we can take the same lift of each of the unchanged rows in all terms. The changing slots of type zero, if any, already use $s_1$. The relation lifts to zero by the tensor power of $s_1$ on the changing slots. This proves the inclusion.

\textup{(4)}\enspace \emph{Conclusion.} Subtract all accepted terms. The remaining sum lies in $\cF_B^a$ and is a sum of elements of the $W_h$. For the least count $h<a$ its whole $W_h$ contribution therefore lies in $\cF_B^{h+1}$. Replace it by an element of $W_{h+1}$ using \eqref{eq:array-kernel-row}. Iteration leaves only $W_a$, giving the claimed span and length.
\end{proof}

For instance take $i=2$ over $\F_2$. Each complete index uses three rows, corresponding to the lines of $(\F_2^2)^\vee$. When the first of those rows becomes a kernel row, the two others can remain as arbitrary entries. Thus one more kernel row requires two fewer designated rows in total. After passing to all terms with the same number of kernel rows, the counts of each of the three nonzero types agree, as does the count of type zero. This is what allows us to use the slot relation without adjoining any extra slots.
\fi

\section{The simultaneous cover}\label{sec:arrays-sparse}
\ifoutline\else

We can now give the recursion. At each rank we use the same demand for the new hits in the first step and for the final hits after removing the exception. The larger supply on the previous rank pays for all the indices.

\begin{lemma}\label{lem:flags-covering-sparse}
For $0\Le i<R$ and $a\Ge1$, put $L=\lceil\log_2(2q)\rceil$. Define
\begin{equation}\label{eq:array-sparse-threshold}
    d_0(a)=a,\qquad d_i(a)=d_{i-1}\bigl(1024 q(1+a+RiL)\bigr)\quad (i>0).
\end{equation}
For every element of
\begin{equation*}
    \bigcap_{\dim_E U\Le i} \cF_U^{d_i(a)},
\end{equation*}
there is an expression as a sum of products of sparse length at most $d_i(a)$ hitting each such $U$ at least $a$ times. We have $d_i(a)\Le (2048q)^i(1+a+RiL)$.
\end{lemma}

\begin{proof}
At $i=0$ use that $L_0$ on one row is generated by the nonzero differences. For $i>0$ put $A=1024q(1+a+RiL)$. Take an element of the stated intersection. Use the induction hypothesis at rank $i-1$ with demand $A$ and then Lemma~\ref{lem:flags-covering-one-exception} with $H=a$. Since $A/4\Ge100q(1+a+RiL)$ the untouched class meets the first requirement of Lemma~\ref{lem:flags-covering-exception} with $k_0=A/4$.

Set aside terms with at least $a$ new hits on every $i$-space and group the others by their exceptional space $B$. For a fixed $B$ every other group and every term set aside lies in $\cF_B^a$. The original tensor lies there too since $d_i(a)\Ge a$. Thus the \emph{sum} for $B$ lies in $\cF_B^a$. Apply Lemma~\ref{lem:flags-covering-exception} to the sum for $B$ without increasing the length, which is at most $d_{i-1}(A)=d_i(a)$. Extend smaller spaces to an $i$-space to obtain all hits. The numerical bound follows by induction since $1+A+R(i-1)L\Le 2048q(1+a+RiL)$.
\end{proof}

It remains to allow repeated rows, that is, to replace $\cF_U^D$ by $I_U^D$. An individual row can now carry many differences. We first establish the freedom to choose the basis in a large part of such a product.

If $\beta_1,\ldots,\beta_b$ is a $k$-basis of $Z^\vee$, then $Q$ is a truncated polynomial algebra in $X_i=\Delta(\beta_i)$,
\begin{equation*}
              Q\simeq k[X_1,\ldots,X_b]/(X_1^p,\ldots,X_b^p).
\end{equation*}
Indeed the indicated powers are zero and the elements $1+X_i$ generate all the group elements by multiplication. The two algebras have the same dimension $p^b$. The augmentation sends each group element to one, so the augmentation ideal $M$ corresponds to the ideal of the variables. In particular it is nilpotent and $M^m$ is spanned by the monomials of total degree at least $m$.

\begin{lemma}\label{lem:flags-covering-line-norms}
If $M$ is the augmentation ideal of $Q$, then $M^m$ is spanned by the products of elements of $M^{m\bmod(p-1)}$ with additive norms
\begin{equation*}
    N(T)=\sum_{\beta\in T}[\beta],
    \qquad T\Le_k Z^\vee,\qquad \dim_k T=\lfloor m/(p-1)\rfloor.
\end{equation*}
\end{lemma}

\begin{proof}
For one direction the binomial identity gives
\begin{equation*}
    \Delta(\beta)^{p-1}=\sum_{c\in k}[c\beta].
\end{equation*}
The ideal generated by these powers is $M^{p-1}$. In fact $\Delta(\beta)$ is additive in $\beta$ modulo $M^2$. Polarizing the $(p-1)$st powers modulo $M^p$ spans every product of $p-1$ such classes. Explicitly, the alternating sum of the powers of the subset sums of $p-1$ classes is $(p-1)!$ times their product, and the factorial is invertible. Hence the ideal plus $M^p$ equals $M^{p-1}$. For clarity, write $I$ for the ideal of the indicated powers. The equality $M^{p-1}=I+M^p$ gives $M^p\Le I+M^{p+1}$ after multiplying by $M$, and so on. Nilpotence then gives $M^{p-1}=I$.

In a product of line sums, linearly dependent directions give fibers of the additive sum map of size divisible by $p$, yielding zero. Independent directions give exactly the norm of their direct sum. Factoring $M^m$ into $\lfloor m/(p-1)\rfloor$ powers of order $p-1$ and a remaining multiplier proves the assertion.
\end{proof}

In a row restricted to an $E$-space of dimension $r$, all products of more than $fr(p-1)$ differences vanish by the truncated polynomial description. We use this fact to give one projection preserving all the row kernels. The part kept by the projection will admit the sparse argument, and each discarded monomial will admit a direct argument by choosing bases in the norms.

\begin{lemma}\label{lem:flags-covering-cover}
For integers $r,a\Ge0$ we can choose $D\Ge1$ as follows. For every element of
\begin{equation*}
    \bigcap_{\dim_E U\Le r} I_U^D,
\end{equation*}
there is an expression as a sum of products of designated length at most $D$ with at least $a$ hits at every such $U$. For $1\Le r<R$ and $a\Ge1$ we may take
\begin{equation}\label{eq:array-cover-length}
    D=(fr+2)(p-1)d_r(a),
\end{equation}
using \eqref{eq:array-sparse-threshold}. In all cases $D\Le (Cq)^{C(r+1)}(1+R+a)$ with $C$ absolute, independently of the number of rows.
\end{lemma}

\begin{proof}
When $a=0$ take $D=1$. When $r\Ge R$ take $D=1$ since the intersection requires membership in $I_Z=0$. At $r=0$ use the ordinary augmentation differences and $D=\max(1,a)$. With no rows the positive-order intersection is zero. Assume $1\Le r<R$ and $a\Ge1$, put $d=d_r(a)$ and use $D$ from \eqref{eq:array-cover-length}.

\textup{(1)}\enspace \emph{A common projection.} Use the preceding monomial basis independently in every row.

For row degree $m_v$ record
\begin{equation*}
    c_v=\max\{0,\lfloor m_v/(p-1)\rfloor-fr\}.
\end{equation*}
Each row projection to a fixed $c_v$ preserves every $L_U$ in question. Indeed the positive levels are in $M^{fr(p-1)+1}\subseteq L_U$ since the quotient has at most $fr$ additive coordinates. Projection to level zero subtracts only those levels. Thus the projection $\Pi$ keeping the row monomials with $\sum_v c_v<d$ preserves each $\cF_U^d$. Indeed it is a sum of tensor products of the row projections.

For each $U$ separately expand $I_U^D$ as a sum of tensor products of row ideals $L_U^{e_v}$ with $\sum_v e_v=D$. Terms with at least $d$ positive exponents belong to $\cF_U^d$. Every other term is killed by $\Pi$. Indeed its monomials have $m_v\Ge e_v$ since $L_U\subseteq M$, whence
\begin{equation*}
    \sum_v c_v\Ge \sum_{v:e_v>0}\bigl(e_v/(p-1)-1-fr\bigr)
                      \Ge D/(p-1)-(1+fr)d=d.
\end{equation*}
Thus the projection of the given element belongs to \emph{all} $\cF_U^d$ at once. Use Lemma~\ref{lem:flags-covering-sparse} on it.

\textup{(2)}\enspace \emph{The discarded monomials.} For a monomial with $\sum_v c_v\Ge d$ take $0\Le h_v\Le c_v$ of sum $d$. In each row with $h_v>0$ we have $m_v\Ge (fr+h_v)(p-1)$. Apply Lemma~\ref{lem:flags-covering-line-norms} with exponent $(fr+h_v)(p-1)$, taking the rows with $h_v=0$ as multipliers throughout. It suffices to treat products of norms on additive subspaces $T_v$ of dimensions $fr+h_v$, with arbitrary multipliers.

Choose uniform ordered $k$-bases of the $T_v$ independently. For each $r$-dimensional subspace $U\Le Z$, the subspace $T_v\cap U^\perp$ has $k$-dimension at least $h_v$. In the first $h_v$ successive draws the previous span has dimension at most $h_v-1$ and removes at most the fraction $1/p$ of this intersection. Thus the conditional probability that such a draw lies in $U^\perp$ is at least
\begin{equation*}
           (1-1/p)p^{h_v}/p^{fr+h_v}=(1-1/p)q^{-r}.
\end{equation*}
There are $d$ draws in all when we count just the first $h_v$ in each retained row. By Lemma~\ref{lem:flags-covering-tails} the probability of fewer than $\lceil a/(p-1)\rceil$ successes for at least one of these subspaces is at most
\begin{equation*}
    q^{Rr}2^{\lceil a/(p-1)\rceil} e^{-d/(4q^r)}<1,
\end{equation*}
since $d\Ge (1024q)^r(1+a+Rr\log_2(2q))$ by the recursion. Take one successful common choice and write each norm as a product of the corresponding line sums. A successful draw supplies $p-1$ actual designated differences on that row, so all subspaces of dimension $r$ and hence of smaller dimension have at least $a$ hits. The length is at most $(p-1)(fr+1)d\Le D$ because at most $d$ rows were retained. The absolute bound follows from that of Lemma~\ref{lem:flags-covering-sparse} and $f(p-1)\Le q-1$.
\end{proof}
\fi

\section{Permutation columns and tensor slots}\label{sec:flags-type}
\ifoutline\else

We now change the meaning of type. In type $(r,d)$ we allow up to $r$ permutation columns and $d$ tensor slots, as in \citet[Appendix~R.4]{HJSub26}. A column records a whole vector or covector. A slot uses it linearly, possibly after a field twist.

All groups are finite. Take $E=\F_q$ with $q=p^f$ and $k=\F_p$. Type depends only on simple constituents. To lift vanishing identities to abelian groups of high exponent we use the exactness argument of Chapter~\ref{ch:names}.

\begin{definition}\label{def:flags-type-field-type}
Let $V$ be an $E$-space. Write $V^+=V$, $V^-=V^\vee$ for its $E$-dual on the negative sign, and $S=\SL_E(V)$. A cover $\pi:H\to S$ is surjective with kernel a $p$-group. Let $M$ be a finite abelian $p$-group with an $H$-action by automorphisms, with $M^*=\Hom(M,\mathbb Q/\Z)$ and the contragredient action.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The module $M$ has \emph{type} $(r,d)$ if, on the elementary layers $p^iM/p^{i+1}M$ extended to $\bar k$, every simple constituent is a subquotient of an inflated module
\begin{equation*}
    \bar k\biggl[\prod_{j=1}^u V^{\epsilon_j}\biggr]
        \otimes_{\bar k}\bigotimes_{j=1}^{v}
          (V^{\eta_j}\otimes_{E}\bar k)^{[a_j]},\qquad
    u\Le r,\quad v\Le d.
\end{equation*}
Here $\bar k$ is an algebraic closure of $k$, containing a fixed copy of $E$. Brackets give the permutation space, signs may vary, and $[a_j]$ twists the matrices by $x\mapsto x^{p^{a_j}}$, $0\Le a_j<f$. Empty products give the trivial module. We call the permutation entries columns and the tensor entries slots. Type $(0,d)$ is \emph{pure degree} at most $d$.
\item For a partial signed mark $C=(U,L)$ with $U\Le V$, $L\Le V^\vee$, set $|C|=\dim U+\dim L$ and let $T_C\Le S$ fix both lists pointwise. We use the same terminology on the preimage of $T_C$, for its scalar on $L^\perp/(U\cap L^\perp)$.
\item For an element $v\in M$ write
\begin{equation*}
    M_C(v)=\big\langle h v : h\in\pi^{-1}T_C\big\rangle_{\mathrm{add}}.
\end{equation*}
We say $v$ is \emph{$C$-small of degree $a$} if $M_C(v)$ has pure degree at most $a$ under the \emph{whole} preimage of $T_C$, using the scalar of part 2. If the coefficient group is only defined for the preimage of $T_D$, this definition applies to $C\Ge D$. All preimages are taken in the specified cover.
\end{enumerate}
\end{definition}

For instance, functions of one vector with values in the dual space have one column and one slot, by taking the basis of indicator functions in the argument. A permutation column can be expensive to replace by slots. We shall see this directly by acting on the permutation basis with rotations.

The scalar in part~2 is the special linear group on the indicated quotient. The two kinds of coordinates in $C$ need not give a nondegenerate pairing. For example, if $U=\langle e_1\rangle$ and $L=\langle e_2^\vee\rangle$, the scalar acts on a space of dimension $n-2$ for $n=\dim V$, whereas $L=\langle e_1^\vee\rangle$ with the same $U$ leaves dimension $n-1$.

\begin{lemma}\label{lem:flags-type-Levi}
The scalar map for $T_C$ is onto and has $p$-group kernel. A minimum full paired completion of $C$ realizes the scalar on its paired complement. Every supported block of the ambient scalar fixing $C$ pointwise and of dimension at least two lies in such a complementary scalar for some minimum completion.
\end{lemma}

\begin{proof}
Set $B=L^\perp$. On the successive factors in
\begin{equation*}
    0\Le U\cap B\Le B\Le V,
\end{equation*}
the action of $T_C$ is trivial at both ends, so the middle determinant is one and the kernel is block unitriangular. A minimum paired completion has rank $\dim U+\dim L-c$ for $c$ the cross rank of the two lists (see Lemma~\ref{lem:chart-frames-completion}). Its primal complement lies in $B$, misses $U$, and has dimension $\dim B-\dim(U\cap B)$. It maps isomorphically onto the middle factor.

Thus its supported scalar gives all required elements. A supported scalar in dimension at least two fixes no nonzero vector or covector on its own block, by transvections. If it fixes $C$ pointwise, one may complete $C$ inside the complementary paired space with exactly the same minimum rank.
\end{proof}

\begin{lemma}\label{lem:flags-type-type-rules}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Type passes to subquotients, extensions, finite sums, character duals and restriction to a subgroup whose image is exactly a supported scalar. For tensor products over $\Z$ the two bounds add. One slot can instead be counted as one column.
\item Type can be tested on any subgroup covering the same scalar. If $N\triangleleft H$ covers that scalar and the $N$-span of an element has a given type, its $H$-span has that type as well.
\item Restriction from the full scalar to the preimage of a partial pointwise stabilizer keeps the type. A $C$-small element remains small with the same degree at any larger mark. A transported element has the same degree at the transported mark.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Filtrations.} A finite $p$-group acting on a nonzero vector space in characteristic $p$ has a nonzero fixed vector. This holds for the trivial group. Otherwise take a central element $g$ of order $p$. Since $(g-1)^p=0$, its fixed space is nonzero. Apply induction on group order there to the quotient by $\langle g\rangle$. For a normal $p$-group the fixed space is invariant, so it acts trivially on every simple. Thus we can work with scalar simples.

Any filtration with elementary sections computes the same simple factors, by refinement and exact extension of scalars. Finite character duality is exact. To extend a character $\chi$ over an element $t$ of order $h$ modulo the subgroup, choose its value $\alpha\in\mathbb Q/\Z$ with $h\alpha=\chi(ht)$. Dualizing an elementary section dualizes its $k$-representation through the identification $(\mathbb Q/\Z)[p]\simeq k$.

Permutation representations are self-dual and duality exchanges the signs of slots. Restricting to a supported block splits each slot into its block slot and fixed coordinates. In a permutation entry the unused coordinates simply index identical copies.

For tensors, filtering the first input by elementary sections and taking successive images in the product gives quotients of tensors of the sections with the second input, by right exactness. Apply this also to the second input and then use exact tensor products over fields. Concatenating columns and slots adds their costs. Finally, on an elementary signed space the map $[v]\mapsto v$ gives its underlying $k$-module from its permutation module. Extension of this additive module to $\bar k$ gives the direct sum of all twists, by the $f$ embeddings of $E$ into $\bar k$. Indeed $E\otimes_k\bar k$ is a direct product of $f$ copies of $\bar k$ by the distinct linear factors of the minimal polynomial of a generator of $E$ over $k$. Thus one column gives any twist of the slot.

\textup{(2)}\enspace \emph{Same scalar.} Each absolute simple remains simple on any such subgroup since it factors through the common scalar. For normal $N$, the $H$-span is a sum of $H$-translates of the $N$-span, each an $N$-module. On their simple factors conjugation acts through inner conjugation of the scalar, preserving type. Apply the first assertion of this part.

\textup{(3)}\enspace \emph{Pointwise stabilizers.} By Lemma~\ref{lem:flags-type-Levi} and part 2 the first restriction can be tested on the complement of a minimum completion. On that complement the stated bound follows from part 1. For $C'\Ge C$, a minimum completion of $C'$ contains a minimum completion of $C$ by completing inside it. The smaller orbit span is invariant under the preimage of the smaller complementary block, so has the bound by part 1. Transport follows by conjugation.
\end{proof}
\fi

\section{Induction on an affine space or a frame}\label{sec:arrays-affine-induction}
\ifoutline\else

We often have the type bound only after singling out a member of an orbit. The cost of returning to the original group depends on how the member was chosen. We record the argument of \citet[Appendix~S.4]{HJSub26}. We call passage to a subgroup a cut in the following statement. An affine action is allowed to have a nonzero translation part even on elements of the kernel of the scalar action.

\begin{lemma}\label{lem:flags-type-affine-induction}
Let $J\Le H$ and let the inducing $J$-module have type $(r,d)$ on its indicated scalar. The following bounds hold for induction to $H$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item If $J$ is normal and covers the same scalar, the bound stays $(r,d)$.
\item Suppose $J$ covers the same scalar and the $H$-set $H/J$ is an affine space whose direction has the linear action of that scalar on one additive signed space or a subquotient thereof, allowing a fixed summand. The new bound is $(r+1,d)$. A fixed direction needs no extra column.
\item If $J$ is the full preimage of the complementary scalar for a paired frame of rank $b$, the new bound is $(r+2b,d)$, measured over the original scalar.
\item Suppose a family of coefficient summands is permuted by $H$. If one representative of each orbit is fixed as a summand by a subgroup obtained by such cuts, its transported sum has the type obtained by undoing the cuts in reverse order. A uniform bound over the orbits suffices.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Stationary passage.} Induction is exact by a right module basis of coset representatives in the group ring. Thus we may filter first as additive groups with action, extend scalars on elementary layers, and then use absolute simples throughout. Restriction of the induced module to $J$ is a sum of conjugates, all of the same type since conjugation is inner on the scalar. Apply Lemma~\ref{lem:flags-type-type-rules}.

\textup{(2)}\enspace \emph{Affine passage.} A simple $J$-module factors through the common scalar and extends to $H$ by inflation from that scalar. For any $H$-module $M$ over $\bar k$,
\begin{equation*}
    \operatorname{Ind}_J^H\operatorname{Res}_J^H M
    \simeq\bar k[H/J]\otimes M,\qquad
    g\otimes m\longmapsto[gJ]\otimes gm.
\end{equation*}
The inverse sends $[gJ]\otimes m$ to $g\otimes g^{-1}m$ independently of the representative. Choose an affine origin and view the permutation space as the group algebra of the additive direction. In each augmentation grade the translation part of an affine map acts trivially because multiplication by $[t]-[0]$ raises the grade. These grades therefore equal the grades for the linear action. The filtration terminates, since the additive group is elementary abelian and in a basis the differences have zero $p$th powers.

In detail, if $I$ is the augmentation ideal and $g$ has translation part $t$ and linear part $L$, then for $u\in I^j$,
\begin{equation*}
    gu-Lu=([t]-[0])Lu\in I^{j+1}.
\end{equation*}
The permutation module of a linear subspace embeds by its subset basis and the module of a quotient is an image by the quotient map. Any fixed summand just gives a repetition of the permutation basis. The type of the permutation module of the direction is consequently at most $(1,0)$, or $(0,0)$ in the fixed case. The tensor identity and Lemma~\ref{lem:flags-type-type-rules} give the claim.

\textup{(3)}\enspace \emph{Placement.} A simple of the stipulated complementary type is a subquotient of a restricted ambient test module. Indeed the signed complement splits off on each ambient slot and its tuples form a subset in the ambient permutation basis. Exactness of induction and the tensor identity of part 2 reduce to the type of $\bar k[H/J]$. This coset set is the actual orbit of an ordered primal and dual basis of the frame, inside the tuples of $2b$ columns.

\textup{(4)}\enspace \emph{Transport.} Induction along a chain equals induction from the last subgroup, by associativity of tensor products over group rings. Sending $g\otimes m$ to the transported $gm$ gives a surjection onto the sum of all translates even if the chosen subgroup is smaller than the stabilizer. Take the sum over all orbit representatives and apply Lemma~\ref{lem:flags-type-type-rules}.
\end{proof}

Consider elements supported on disjoint paired blocks. A product of their differences checks whether every one of those blocks can act in a single tensor. We will take blocks off a mark, meaning that both lists of the mark have zero projections to every block.

\begin{lemma}\label{lem:flags-type-coprime}
Let $\tau_1,\ldots,\tau_s$ be scalar elements of orders prime to $p$, each supported on its own paired block, with disjoint mutually orthogonal blocks. They admit commuting lifts of the same orders. If the blocks are off a mark $C$, then for $v$ that is $C$-small of degree less than $s$ every such set of commuting lifts satisfies
\begin{equation*}
    \prod_{j=1}^s(\widehat\tau_j-1)v=0.
\end{equation*}
\end{lemma}

\begin{proof}
The generated scalar group has order prime to $p$. A section over it exists by Lemma~\ref{lem:flags-cycles-complements}, giving the asserted lifts. For any such commuting lifts complete $C$ minimally off all the blocks. Use the resulting complementary scalar of Lemma~\ref{lem:flags-type-Levi}. On a tensor with fewer than $s$ slots, expand each slot as a sum of the block spaces and the remaining fixed space. Each tensor summand misses a block, so the product of the differences kills it.

Thus the product vanishes on every absolute simple constituent of the orbit span defining smallness. Use the filtration argument of Lemma~\ref{lem:flags-cycles-exact} for these commuting operators of order prime to $p$, first over $\bar k$ on each elementary layer and then on the exponent filtration. Indeed the projector for the $j$th factor is the identity minus the average of the powers of $\widehat\tau_j$. Their product is idempotent, has the same kernel as the product of the differences and respects both filtrations. This gives vanishing on the original span and hence on $v$.
\end{proof}
\fi

\section{Counting slots by rotations}\label{sec:flags-promotion}
\ifoutline\else

Suppose we know a product of differences on $m$ disjoint planes acts by zero. The rotation argument of \citet[Appendix~R.10]{HJSub26} gives a bound of $2(m-1)$ slots for $n\Ge8m+4$. We will use the same highest weight test with the two signs together. We get a bound of $m-1$ slots whenever the planes fit, that is, for $n\Ge2m$. To dispense with spare axes, we will need a full rank condition on the directions of differencing a polynomial on matrices.

We use $k=\F_p$ and $E=\F_q$ as before. Our input on simple modules is Proposition~\ref{prop:chart-literature-Steinberg-weights}.

\begin{definition}\label{def:flags-promotion-probe}
In an ordered basis of a paired plane a standard rotation has primal matrix
\begin{equation*}
    \tau=
    \begin{cases}
    \begin{pmatrix}0&-1\\1&0\end{pmatrix} & p\ne2,\\\noalign{\vskip 3pt}
    \begin{pmatrix}0&1\\1&1\end{pmatrix} & p=2.
    \end{cases}
\end{equation*}
It acts dually on the negative sign and fixes the paired complement. It has determinant one and order $4$ or $3$, respectively. On the paired plane it has no nonzero fixed vector in either sign. We call these rotations probes. A family of disjoint probes uses mutually orthogonal paired planes.
\end{definition}

Any two ordered families of disjoint probes of the same positive size are conjugate under the special linear group. Map their adapted bases. To correct the determinant, on one plane use a commuting matrix of any prescribed determinant $c\ne0$. In even characteristic take a scalar with square $c$. In odd characteristic take $aI+b\tau$, of determinant $a^2+b^2=c$. Such a choice exists since the sets of squares and of $c$ minus squares each have more than $q/2$ elements. Take $c$ to be the inverse of the determinant of the original change of basis.

On the permutation basis of $k[V]$ take $[x]$ with $x$ having a nonzero component on each of $m$ probe planes. Applying the product of the $m$ differences gives $2^m$ distinct basis elements with coefficients $\pm1$. Thus this one column cannot have pure degree below $m$, by Lemma~\ref{lem:flags-type-coprime}.

We turn to the other implication. To determine when a matrix coefficient can have a nonzero alternating sum, we need its degree in prime coordinates. These are the coordinates in any fixed $k$-basis of $E$. On a finite product of copies of $k$ every function into $\bar k$ has a unique polynomial representative with each exponent below $p$, by interpolation in one coordinate at a time. The degree of that representative is unchanged by a change of basis, since linear substitutions followed by reduction can only lower the degree and the inverse substitution has the same property.

\begin{lemma}\label{lem:flags-promotion-minor-degree}
Let $0\Le a_i<q$ be integers for $1\Le i\Le b$, and write $s_p(a)$ for the sum of the base-$p$ digits of $a$. On $b$ by $b$ matrices over $E$ consider
\begin{equation*}
    F(X)=\prod_{i=1}^b\det(X_{[i],[i]})^{a_i},
    \qquad [i]=\{1,\ldots,i\}.
\end{equation*}
The degree of the reduced polynomial of $F$ in $k$-coordinates, with coefficients in $\bar k$, is
\begin{equation*}
    D=\sum_{i=1}^b i\,s_p(a_i).
\end{equation*}
If $D\Ge m\Ge1$, there are $m$ rank-one directions such that the result of taking all $m$ additive differences is nonzero at some matrix $X_0$. When $a_b>0$ and $m\Ge b$, the steps $u_jv_j^{\mathsf T}$ can be chosen so that both the $u_j$ and the $v_j$ span $E^b$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The filtered basis.} For one entry $x\in E$, the additive functions $x,x^p,\ldots,x^{p^{f-1}}$ form a $\bar k$-basis of the $k$-linear coordinate functions. By $k$-linear coordinate functions we mean $k$-linear maps from $E$ to $\bar k$, a space of dimension $f$ over $\bar k$. The displayed powers are independent since a nonzero polynomial of degree below $q$ cannot vanish on all of $E$. Their $p$th powers advance cyclically.

Hence a product of at most $h$ prime coordinates expands into powers $x^a$ with $0\Le a<q$ and $s_p(a)\Le h$. Replace any $p$ copies of $x^{p^i}$ by one copy of $x^{p^{i+1}}$, returning to $x$ for $i=f-1$. The number of factors decreases at every replacement. The converse follows from the digit expansion. The powers below $q$ form a basis by interpolation. Tensoring over entries gives a filtered basis with weight the sum of the digit sums.

\textup{(2)}\enspace \emph{The top term.} Digit expansion of the determinant powers gives degree at most $D$, since each Frobenius power of a matrix entry is an additive linear form. For the reverse bound order raw variables lexicographically by earlier rows and then later columns. The leading monomial of each determinant is its antidiagonal.

The antidiagonal sites of the $i$th square have row and column indices adding up to $i+1$. Thus the antidiagonals of the successive leading squares are disjoint. The leading product therefore uses exponent $a_i$ on each of $i$ separate sites for that square. Its exponents are already below $q$. In reducing by $x^q=x$ any altered monomial loses raw total degree. Since the product was homogeneous in raw degree, no altered monomial can cancel the leading one. Its basis weight is $D$.

\textup{(3)}\enspace \emph{Extracting differences.} In reduced prime coordinates take a monomial of total degree $D$ with nonzero coefficient. Apply one unit difference for each of its factors, counting repetition. The result is that coefficient times the product of the exponent factorials, nonzero because every reduced exponent is below $p$. A different monomial of at most that degree falls short in at least one coordinate and disappears. Thus the first $m$ differences already give a nonzero function. Each step changes one prime coordinate of one field entry, hence has rank one over $E$.

If $a_b>0$, the selected degree-$D$ monomial comes from some term of the digit expansion before prime reduction, since any reduction decreases total degree. In this expansion there is a Frobenius power of the full determinant. Each of its terms uses one entry in every row and every column in permutation order. Each entry contributes one prime coordinate at that site. Order these $b$ differences first. In fact the step at site $(i,j)$ can be written $u v^{\mathsf T}$ with $u$ a nonzero multiple of $e_i$ and $v=e_j$. Their row and column directions already give two bases.
\end{proof}

In the next lemma we use $n=\dim_E V$. The product on the scalar simples can be tested on one fixed family of $m$ disjoint planes. A product on the original module may involve arbitrary lifts in the forward direction. For the return to that module we take commuting lifts of orders prime to $p$.

\begin{lemma}\label{lem:flags-promotion-rotation-degree}
Let $n\Ge2m$, $m\Ge1$. If a finite abelian $p$-group module for a finite $p$-cover of $\SL_n(E)$ is killed by the product of the differences of lifts of $m$ disjoint standard rotations, it has pure degree at most $m-1$. It suffices that this product vanish on every absolute simple constituent, with the rotations acting on the scalar. Conversely pure degree at most $d$ gives vanishing for $d+1$ such probes with commuting coprime lifts.

In particular for $n\Ge3$ an absolute scalar simple of restricted highest weight $\lambda$ has pure degree at most $m-1$ if and only if
\begin{equation*}
    \sum_{i=1}^{n-1}\min(i,n-i)\, s_p(\lambda_i-\lambda_{i+1}) < m.
\end{equation*}
Here pure degree for an absolute simple means the slot condition in Definition~\ref{def:flags-type-field-type}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Matching weights.} The converse is Lemma~\ref{lem:flags-type-coprime}. On an absolute simple given as a subquotient of a tensor it follows directly by expanding slots according to the probe planes. For the forward implication pass to one absolute simple, using Lemma~\ref{lem:flags-type-type-rules} to discard the normal $p$-kernel. By the conjugacy argument following Definition~\ref{def:flags-promotion-probe} the product vanishes on every family of $m$ disjoint rotations.

For $n=2$ we have $m=1$, so the rotation acts trivially. In odd characteristic the signed interchange therefore acts trivially, and in characteristic two the interchange acts as an upper elementary matrix, since the rotation is the interchange times such a matrix. In either case conjugation by the signed interchange fixes the image of the upper elementary group. Thus the lower elementary group has the same image as the upper one. They generate $\SL_2(E)$, so its image is a $p$-group and the simple is trivial.

Assume $n\Ge3$. Take the rational highest weight $\lambda=(\lambda_1,\ldots,\lambda_n)$ in decreasing order, modulo simultaneous translation, with successive differences in $[0,q-1]$. Use a highest vector $v$ and its weight projection $\varphi$ normalized by $\varphi(v)=1$ (see Proposition~\ref{prop:chart-literature-Steinberg-weights}).

If there were $m$ disjoint pairs of axes with unequal entries, use those axes for the probes, with the smaller index first on each plane. In odd characteristic each probe is a signed interchange. In characteristic two it is the interchange times an upper elementary matrix on the right. These upper factors fix $v$ and commute with the other pairs. Expanding the product on $v$ gives nonzero terms in distinct \emph{algebraic} weight spaces indexed by subsets of the interchanges. No two of the exponent tuples differ by a common translation, since their sums agree. This contradicts vanishing.

All these weights refer to the algebraic torus. Restricting to the finite diagonal subgroup could identify some of them.

The pairs of indices $j,n-m+j$ for $1\Le j\Le m$ are disjoint. Some such pair therefore has equal entries. By monotonicity at least $n-m+1$ consecutive entries are equal. Subtract the common value. The weight now consists of $b_+$ positive entries, zeros and $b_-$ negative entries, with $b_++b_-\Le m-1$.

\textup{(2)}\enspace \emph{Using both signs at once.} Put $a_i^+=\lambda_i-\lambda_{i+1}$ for $i\Le b_+$ and $a_i^-=\lambda_{n-i}-\lambda_{n+1-i}$ for $i\Le b_-$. Write
\begin{equation*}
    F_\epsilon(X)=\prod_{i=1}^{b_\epsilon}\det(X_{[i],[i]})^{a_i^\epsilon},
    \qquad D_\epsilon=\sum_{i=1}^{b_\epsilon}i\,s_p(a_i^\epsilon).
\end{equation*}
Empty products are one. Since $b_++b_-<m\Le n/2$, the numerical sum in the statement is $D_++D_-$. If it is at least $m$, choose integers $m_\epsilon$ of sum $m$ with
\begin{equation*}
    b_\epsilon\Le m_\epsilon\Le D_\epsilon.
\end{equation*}
This is possible since $a_{b_\epsilon}^\epsilon>0$ for a nonempty sign. Use $h_\epsilon=2m_\epsilon$ axes in each sign, the first $h_+$ and last $h_-$ axes respectively. In reversed order on the last block, take
\begin{equation*}
    g=\diag(g_+,1,g_-^{-\mathsf T}),
    \qquad g_\epsilon\in\SL_{h_\epsilon}(E),
\end{equation*}
with identity on unused axes and empty blocks omitted.
The inverse transpose is a group automorphism. The minors formula \eqref{eq:signed-highest-coefficient}, split at any zero entry of $\lambda$, gives
\begin{equation}\label{eq:array-two-signs}
    \varphi(gv)=F_+(g_+)\,F_-(g_-),
\end{equation}
where $F_\epsilon$ uses only the leading $b_\epsilon$ square. Indeed on the negative block the inverse transpose in the coefficient cancels the one in the definition of $g$. The trailing minor then uses the first axes in the reversed order. Reversing both rows and columns preserves its determinant.

\textup{(3)}\enspace \emph{Realizing one block.} Suppress the sign. In a nonempty block write $r=m_\epsilon$, $b=b_\epsilon$, $h=2r$. Use Lemma~\ref{lem:flags-promotion-minor-degree} to choose $X_0$ and $r$ steps $u_jv_j^{\mathsf T}$ with nonzero joint difference of $F_\epsilon$, with both lists spanning. Write $X_0=\sum_j z_j v_j^{\mathsf T}$, possible since the forms span.

In the $j$th plane let $w_j$ be the first basis vector, so $w_j,(\tau_j-1)w_j$ are a basis. Define $B:E^b\to E^h$ and $A:E^h\to E^b$ by
\begin{equation*}
    B=\sum_j w_j v_j^{\mathsf T},\qquad
    A w_j=z_j,\qquad A((\tau_j-1)w_j)=u_j.
\end{equation*}
The two spanning properties make $B$ injective and $A$ onto. This is where we need the last assertion of Lemma~\ref{lem:flags-promotion-minor-degree}. The construction leaves no unused plane in this block. Since $b\Le r<h$, extend $A$ to the first rows of $g_0$ and $B$ to the first columns of $g_1$ in $\SL_h(E)$, correcting determinants on the added rows and columns. For each subset $I$,
\begin{equation*}
    \biggl(g_0\Bigl(\prod_{j\in I}\tau_j\Bigr)g_1\biggr)_{[b],[b]}
       = A\Bigl(\prod_{j\in I}\tau_j\Bigr)B
       = X_0+\sum_{j\in I}u_jv_j^{\mathsf T}.
\end{equation*}
Each $w_j$ in $B$ gains exactly $(\tau_j-1)w_j$ when $j\in I$, and all rotations of other planes fix both of these vectors. Hence the alternating sum over $I$ of the values of $F_\epsilon$ is nonzero. An empty block contributes one.

\textup{(4)}\enspace \emph{Combining the differences.} Embed the two pairs of matrices from part 3 by part 2 to obtain $G_0,G_1$ on the whole space. Embed the plane rotations by the same rule to obtain $m$ disjoint rotations $\rho_j$. On negative planes the inverse transpose is still a standard rotation in a suitable basis. It is the same matrix for odd $p$ and is conjugate by interchanging the two axes for $p=2$. The family is simultaneously conjugate to the original one even if it uses all axes, by the same conjugacy argument.

Expand
\begin{equation*}
    \varphi\biggl(G_0\Bigl(\prod_{j=1}^m(\rho_j-1)\Bigr)G_1v\biggr).
\end{equation*}
A subset of the full family amounts to an independent subset on each block, and its expansion sign is the product of the two signs. By \eqref{eq:array-two-signs} the result is the product of the two nonzero alternating sums from part 3. This contradicts vanishing.

We have proved $D_++D_-\Le m-1$. Use the signed exterior powers of Proposition~\ref{prop:chart-literature-Steinberg-weights} with the same zero entry as cut. Each $i$-th exterior power is a quotient of an $i$-fold tensor power with the same sign and twist. This realizes the simple as a subquotient with $D_++D_-$ slots. For the reverse numerical implication, for any restricted weight take the cut at $\lfloor n/2\rfloor+1$. The same exterior powers then use exactly the numerical sum in the statement, so a sum below $m$ suffices.
\end{proof}

For example take $E=\F_4$ and $\lambda=(2,0,0,0,0,-3)$. The positive and negative functions on the one by one squares are $x^2$ and $x^3$. Their degrees in prime coordinates are one and two. For the first we can use step $1$ at zero. For the second use steps $1,\alpha$ at zero, where $\alpha\in E\setminus\F_2$. We get
\begin{equation*}
      (1+\alpha)^3-1-\alpha^3=1.
\end{equation*}
Thus one plane at the first end and two at the last give a nonzero triple difference. Neither sign alone would give it. The six axes suffice for the test. The signed exterior powers also give a realization with three slots, so three is the least possible number. Inserting two more zeros in the middle leaves the same least number and allows us to test four planes. Every product of four disjoint probe differences then vanishes.

We can now compare the two tests on a module. Width uses cycles in an arbitrary basis. Pure degree can be tested by rotations on paired planes. For the passage from cycles to rotations, \citet[Appendix~V.4]{HJSub26} use special linear groups on five-dimensional blocks. Lemma~\ref{lem:flags-cycles-block-ideal} allows a block for each cycle of just the length of that cycle. Once all the cycles fit, the two tests give the same bound.

\begin{corollary}\label{cor:flags-promotion-width-degree}
Let $d\Ge0$ be an integer and let $c_p$ be the cycle length, three if $p\ne3$ and five otherwise. For
\begin{equation*}
                      n\Ge c_p(d+1),
\end{equation*}
a finite abelian $p$-group module under a finite $p$-cover of $\SL_n(E)$ has width at most $d$ if and only if it has pure degree at most $d$.
\end{corollary}

\begin{proof}
For a module of pure degree at most $d$, take $d+1$ disjoint cycles and their simultaneous lifts. Use Lemma~\ref{lem:flags-type-coprime} at the empty mark.

Conversely assume the width bound. On each elementary layer take a composition series over the prime field. Each simple factor has width at most $d$ by Lemma~\ref{lem:flags-cycles-exact}. The kernel acts trivially by Lemma~\ref{lem:flags-type-type-rules}. We therefore have a finite module with an action of the scalar itself.

Choose $d+1$ disjoint probe planes. Extend them to disjoint paired blocks of rank $c_p$ by adjoining $c_p-2$ new axes to each. A rotation on the plane, extended by the identity, is special linear on its block. Thus Lemma~\ref{lem:flags-cycles-block-ideal} gives vanishing of the product of the $d+1$ rotation differences on the simple factor. By Lemma~\ref{lem:flags-promotion-rotation-degree} its pure degree is at most $d$. Apply the extension rule through both filtrations.
\end{proof}

For $V=\F_2^5$ the module $V\otimes_{\F_2}V$ has width at most one because there is no room for two disjoint three-cycles. Its pure degree is two. Indeed, for two rotations on disjoint planes choose a nonzero vector $x_i$ in the $i$th plane. The product of their differences on $x_1\otimes x_2$ is
\begin{equation*}
             (\tau_1-1)x_1\otimes(\tau_2-1)x_2\ne0.
\end{equation*}
This rules out pure degree one and illustrates the dimension condition in the corollary.
\fi
\space%
\fi

\ifnum\LastChapter>44
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{Linear relations on subspaces}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Chains, rows and signed supports}\label{ch:support}
\ifoutline\else
Consider three equations over $\F_2$,
\begin{equation*}
         x_1+x_2=1,\qquad x_2+x_3=1,\qquad x_1+x_3=1.
\end{equation*}
Any two have a simultaneous solution. All three together have none, since the sum of the left sides is zero. Suppose instead that we are told, for every pair of variables, all the attainable pairs of values. The homogeneous equations on that pair are the characters that vanish on differences of attainable values. The inhomogeneous data give prescribed values of these characters. A common solution requires that the prescribed values add to zero at every relation among the homogeneous equations. For finite abelian groups, once the local sets are nonempty cosets, this is also sufficient.

In the application a pair of variables is replaced by all the positions specified by a paired frame. We call the resulting restriction a star. The equations on it form an abelian group of rows. A row extends to larger stars by inserting zeros at the additional positions. Our task is to control the relations among these extensions, even though an attainable tuple on a smaller star need not extend to an attainable tuple on a larger one.

We give three arguments used for this purpose. The first works with chains of inclusions of stars and cochains on a second order of labels. The second controls the dependence on a matrix argument by separating off a few unrestricted columns. In the last we describe the witness problem precisely and obtain generators for the equations. Each generator will be fixed in every occupied position and in every value by a common perfect subgroup.
\fi

\section{Moving a cycle to larger ranks}\label{sec:flags-chains}
\ifoutline\else

We give the chain calculations for the two flag arguments of \citet[Appendix~S.4]{HJSub26}. Horizontally, a flag of vertices carries a coefficient at its first vertex as in Definition~\ref{def:flags-interval-chains}. Vertically, each coefficient is resolved by cochains on a second order, using the last label of that flag. We use ordinary horizontal homology unless an augmentation is specified.

The desired conclusion is a \emph{zero transition}. A cycle using small ranks should bound when a controlled set of larger ranks is allowed. A vertical resolution lets us test this one first label at a time, at a cost depending only on the length of vertical flags. All orders are finite and all coefficient groups are abelian.

For example, take the order of nonempty subsets of a three-element set, with rank the cardinality and with constant integral coefficients. On ranks one and two there is a cycle
\begin{equation*}
   \sum_{i=1}^3\Bigl((\{i\}<\{i,i+1\})-(\{i+1\}<\{i,i+1\})\Bigr),
\end{equation*}
using cyclic indices. The terms at each pair cancel in the boundary and the terms at the singletons cancel by cyclic summation. The cycle is nonzero in homology since there are no two-dimensional chains at this cutoff. As soon as rank three is admitted we can append the whole set to each edge. The sum of the resulting triangles with the same signs has the given boundary. In this case adjoining just one vertex suffices to fill every positive cycle.

\begin{definition}\label{def:flags-chains-transition}
Use a poset $P$ with a nonnegative integer rank, strictly increasing under strict comparison, and a covariant system $F$. Write $P_{\Le R}$ for the lower truncation at $R$, and $P_{[B,R]}$ for the interval of ranks from $B$ to $R$. These ranks can be relative to a prescribed base.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A zero transition from $R$ to $R'\Ge R$ in positive degrees through $j$ means that for $1\Le i\Le j$ the inclusion of chain complexes gives a zero map
\begin{equation*}
    H_i(P_{\Le R},F)\longrightarrow H_i(P_{\Le R'},F).
\end{equation*}
Equivalently every such cycle in the first complex bounds in the second. We call $R'$ a sufficient cutoff. When a bound is also required on the available ambient dimension, we give this requirement separately or give a common upper bound for the cutoff and sufficient dimension.
\item For $R'\Ge R$ a shift through degree $j$ from $R$ to the interval $[B,R']$ is a chain map in those degrees into the interval, homotopic through that degree to inclusion in $P_{\Le R'}$. We require the shift to use integral chains with coefficients transported by incidence from the first input vertex to the first output vertex, naturally for all systems. Such shifts are provided by upper carriers (see Lemma~\ref{lem:flags-interval-shift}).
\item A system vanishes across gap $g$ if every incidence map across a rank increase at least $g$ is zero. The subsystem generated through $R$ in $F$ has value at $y$ given by
\begin{equation*}
    \sum_{\substack{x\Le y\\\rk x\Le R}}
              \im\bigl(F(x)\to F(y)\bigr).
\end{equation*}
\end{enumerate}
\end{definition}

The rank from which we start matters. A zero transition gives a filling for a cycle already present at rank $R$. It says nothing about a cycle first appearing at $R'$. For instance take two pairs of vertices, incomparable within each pair, putting each vertex of the first pair below both vertices of the second and making no further comparisons. Give the two pairs ranks zero and one. With constant integral coefficients the transition on $H_1$ from zero to one vanishes, although at rank one the four edges form a circle.

Here is how to transfer a bound on the rank of fillings when an error group disappears after going up a prescribed number of ranks.

\begin{lemma}\label{lem:flags-chains-shift-error}
Let $j\Ge1$ and $g\Ge0$. Suppose at each relevant $R$ we have a shift through degree $j$ from $R$ to ranks through $S(R)$. Require that each term transports its entry from a first vertex $x$ to a first vertex $y$ with
\begin{equation*}
                \rank y-\rank x\Ge g.
\end{equation*}
The lower output rank may depend on $x$. For $g=0$ we can take the identity.

In this lemma a transition bound $T$ for a system means zero transitions from $R$ to $T(R)$ in positive degrees through $j$, at the ranks used.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A system vanishing across gap $g$ has zero transitions to $S(R)$ also in degree zero.
\item Let $f:F\to F'$ be a surjection with kernel vanishing across gap $g$. A transition bound $T$ for $F'$ gives $S(T(R))$ for $F$.
\item Let $f:A^\bullet\to D^\bullet$ be a termwise surjection of cochain systems with kernel vanishing across gap $g$ in each degree. A transition bound $T$ for $H^v(A^\bullet)$ gives $T(S(R))$ for $H^v(D^\bullet)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Zero chain map.} Each term of a shifted chain has crossed at least the gap, so the shift map vanishes. Its homotopy to inclusion gives the result.

\textup{(2)}\enspace \emph{Filling a projection.} Project a cycle and fill its image in $F'$ at $T(R)$. Lift the filling entry by entry in $F$ and subtract its boundary. What remains is a cycle in the kernel. Part 1 removes it.

\textup{(3)}\enspace \emph{Lifting before taking cohomology.} Write $\partial$ for the horizontal boundary on flags of vertices and $\delta$ for the differential of the cochain systems. We use the term \emph{vertical} for the latter direction. The maps commute since each $\delta$ is a map of coefficient systems.

Given a horizontal cycle of degree $1\Le i\Le j$ with entries in $H^v(D^\bullet)$, take a horizontal chain $z$ of vertical cocycle representatives. Entrywise we get a chain $u$ of vertical degree $v-1$ and horizontal degree $i-1$ with
\begin{equation*}
                 \delta z=0,\qquad \partial z=\delta u.
\end{equation*}
For $i=1$, $u$ is a horizontal zero-chain. For a complex starting in degree zero take $u=0$ if $v=0$.

Choose arbitrary lifts $\tilde z,\tilde u$ to the respective terms of $A^\bullet$. The two errors are
\begin{equation*}
            \delta\tilde z,\qquad \partial\tilde z-\delta\tilde u.
\end{equation*}
Both have entries in the kernel of $f$. One shift $s$ kills both. By naturality and the chain identity we now have
\begin{equation*}
           \delta(s\tilde z)=0,\qquad \partial(s\tilde z)=\delta(s\tilde u).
\end{equation*}
Thus $s\tilde z$ represents a horizontal cycle with entries in $H^v(A^\bullet)$. Its projection represents the shift of the original cycle. We fill at $T(S(R))$ and project. The shift of the original cycle is homologous to that cycle, giving the required filling.
\end{proof}
\fi

\section{Cochains on a second order}\label{sec:support-vertical}
\ifoutline\else

Suppose a vertex $x$ has labels $e<T$ and coefficient groups $F(x),M$ with map $a:F(x)\to M$. We will replace $F(x)$ at this vertex by the complex
\begin{equation*}
      F(x)\oplus M\longrightarrow M,\qquad (z,w)\longmapsto w-a(z).
\end{equation*}
Embedding $F(x)$ by $z\mapsto(z,a(z))$ recovers its original group as the kernel. Separating the terms with the same first label leaves, at $e$, the complex $F(x)\xrightarrow{-a}M$, and at $T$ the group $M$ alone. The map from the second piece to the first in the full coboundary is the missing term $w$.

This construction works for an arbitrary finite order of labels at $x$. The coefficients are always taken at the first vertex of a horizontal flag and the last label of a vertical flag.

\begin{definition}\label{def:flags-chains-vertical}
At each $x\in P$ let $Q_x$ be a finite label order with initial element $e$ and covariant coefficients $\cA_x(T)$, $T\in Q_x$. The initial coefficient is $F(x)=\cA_x(e)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At $x$ use normalized cochains
\begin{equation*}
    C^v(x)=\bigoplus_{T_0<\cdots<T_v} \cA_x(T_v),\qquad v\Ge0.
\end{equation*}
Repetitions evaluate to zero. For $\sigma=(T_0<\cdots<T_{v+1})$ put
\begin{equation*}
    (\delta c)_\sigma
       =\sum_{i=0}^v(-1)^i c_{\sigma\setminus T_i}
            +(-1)^{v+1}\cA_x(T_v\Le T_{v+1})c_{\sigma\setminus T_{v+1}}.
\end{equation*}
Only the last deletion requires a coefficient map. In degree zero the augmentation from $F(x)$ sends $z$ to $(\cA_x(e\Le T)z)_T$.
\item Along $x\Le y$ the old labels persist, including their predecessor orders, with incidence on their coefficients commuting with projections to larger labels. An old coefficient projects to zero upon incidence followed by projection to a new larger label. Use extension by zero on all new flags.

With a single ambient label order one may implement these rules by zero groups outside a predecessor-closed set at each vertex. The sets must grow under incidence, with the same zero-projection requirement for newly admitted labels. All incidences compose. Labels have sizes $s(T)\Ge0$ preserved by transport, increasing by at least one at each strict comparison. Assume $s(e)=0$ and $s(T)\Le l$ whenever $\cA_x(T)\ne0$.
\item Write $J_E^v(x)$ for the summands of $C^v(x)$ beginning at $T_0=E$, zero if absent. The differential $\delta_E$ omits the $i=0$ term of $\delta$ and otherwise uses the same signs. In particular, a degree-zero entry $z$ at $E$ has differential $-\cA_x(E\Le T)z$ at $(E<T)$. We take vertical cohomology, writing $\cH^v_E=H^v(J_E)$. Horizontal incidence is the one on these cochains. We label first terms consistently across vertices. If only restrictions of labels are specified, we may index by equivalence classes for the identifications along incidences. We require that each vertex have at most one representative of each such class and that the size be constant on each class.
\end{enumerate}
\end{definition}

The groups with fixed first label need not be subcomplexes under the full coboundary. On each we suppress the first deletion. The total complex uses the full coboundary.

\begin{lemma}\label{lem:flags-chains-total}
With the stated incidences, $C^\bullet$ is a cochain system, and the $J_E$ are cochain systems with the indicated differential. Give horizontal degree $h$ and vertical degree $v$ total index $h-v$ with differential
\begin{equation}\label{eq:support-total}
    \partial_{\mathrm{tot}}=\partial+(-1)^h\delta.
\end{equation}
The augmentation from the horizontal chains of $F$ to this total complex induces a homology isomorphism at every cutoff, compatible with inclusion.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Incidence and signs.} Omitting two labels in opposite orders cancels by the signs and coefficient composition, also when the first label is held fixed. At a new flag with old last label all predecessors would already be old. At a new final label only dropping that last label could give an old contribution, whose projection there is zero. Thus the zero extensions commute with coboundaries and the same check applies to the augmentation. Horizontal boundaries commute with coboundaries, so the signed sum squares to zero.

\textup{(2)}\enspace \emph{Vertical exactness.} At one vertex the augmented vertical complex contracts by prepending $e$. In degree zero the homotopy evaluates at $e$ and returns the result in $F(x)$. On positive degrees it evaluates on the flag with $e$ prepended, using zero for a repeated initial label. The two terms of the homotopy identity cancel in pairs by deletion except for deletion of the prepended label, giving the identity. If $e$ is already first, the sole surviving term comes from dropping that initial label before prepending. The augmentation is injective by its $e$-component.

\textup{(3)}\enspace \emph{Total comparison.} Quotient by the image of the augmented horizontal chains. Each vertical column is exact by part 2. In a total cycle of the quotient take the greatest horizontal degree with a nonzero component. That component is vertically closed, so subtract the signed total boundary of a vertical primitive. All remaining terms have smaller horizontal degree. This proves the quotient acyclic, using boundedness at each cutoff. The inclusion of the augmented chains is natural in that cutoff.
\end{proof}
\fi

\section{The number of changes of cutoff}\label{sec:support-sweep}
\ifoutline\else

Suppose we can fill cycles with coefficients in each $\cH^v_E$. How many times must we increase the horizontal ranks to get a filling with the original coefficients? A flag beginning with a label of size $s$ has at most $l-s$ further steps that can give a nonzero coefficient. Treating the degrees separately for each $s$ could thus require quadratically many increases. Instead we use the weight of \citet[Appendix~S.4]{HJSub26}. We suppress the first deletion in the vertical differential only while treating one weight.

\begin{lemma}\label{lem:flags-chains-sweep}
Suppose that for each $E,v$ there are zero transitions for $\cH^v_E$ in positive horizontal degrees through $j+l$ with a common sufficient cutoff $T(R)\Ge R$. It suffices to have these bounds at the successive ranks in use. Then $F$ has zero transitions in positive degrees through $j$ with cutoff given by at most $2l+1$ successive applications of $T$ starting at $R$. At any one application a maximum over the involved first labels and cohomology degrees suffices.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Largest weight.} We may replace all sizes and $l$ by their integer parts, since a size increase of at least one stays at least one. Pass by Lemma~\ref{lem:flags-chains-total} to a total cycle of index $1\Le i\Le j$. On components in $J_E^v$ put weight
\begin{equation}\label{eq:support-weight}
    w=2s(E)+v.
\end{equation}
Horizontal terms preserve weight. A vertical term with the same first label raises it by one. Adding a new first label decreases it by at least one. Also $s(E)+v\Le l$ for a nonzero term, so $0\Le w\Le2l$.

\textup{(2)}\enspace \emph{A horizontal cycle of classes.} Group the terms with given $E,v,h$ in one horizontal chain. Fix such a component $z$ of largest weight, with first label $E$, cochain degree $v$ and horizontal degree $h=i+v$. The cycle identity for \eqref{eq:support-total} at horizontal degree $h$ and vertical degree $v+1$ for this label gives $\delta_E z=0$. Indeed the target weight is $w+1$. A horizontal term there would need weight $w+1$ already, and a change of first label would need even higher weight.

At bidegree $(h-1,v)$ with first label $E$ the identity is
\begin{equation*}
    \partial z+(-1)^{h-1}\delta_E b=0,
\end{equation*}
where $b$ is the component at $(h-1,v-1,E)$, taken to be zero for $v=0$. Indeed adding $E$ as a new first label requires an old first label of size at least $s(E)+1$, so a contribution of that kind would have come from weight at least $2(s(E)+1)+v-1>w$. Thus $z$ represents a horizontal cycle in $\cH_E^v$ of degree $h$, with $1\Le h\Le j+l$.

\textup{(3)}\enspace \emph{Removal.} Fill this horizontal class at the supplied cutoff. Lift the filling flag by flag to vertical cocycles of first label $E$ at bidegree $(h+1,v)$. Subtract its total boundary. The vertical term keeping the same first label is zero and the part now left at $(h,v,E)$ is a vertical boundary. If $v=0$ this part is zero. Otherwise subtract the total boundary of a primitive at $(h,v-1,E)$ with sign $(-1)^h$. All other new components are of smaller weight.

To check the two subtractions, note that the horizontal boundary of the first lift changes only the chosen component at weight $w$. Its other nonzero terms add a first label and therefore lower weight. The vertical primitive in the second subtraction has weight $w-1$, so only its vertical boundary keeping the first label has weight $w$. Thus components of the same original weight do not interfere with one another. Use a common maximum cutoff for their removals. The weight strictly decreases between rounds and there are at most $2l+1$ rounds. Return by the natural isomorphism of Lemma~\ref{lem:flags-chains-total}.
\end{proof}

For example when $l=4$, the positions $(s(E),v)=(1,3)$ and $(2,1)$ both have weight five. By \eqref{eq:support-weight} we may use the same increase of the horizontal cutoff for both. The vertical coboundary from the second position can go to weights six, four or two, as in Figure~\ref{fig:weights}. There is no vertical term from one position of weight five to another.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1.44cm,y=1.05cm,gi label,
    site/.style={draw=Ink!40,circle,fill=white,minimum size=5.8mm,inner sep=1pt},
    active/.style={site,draw=Accent,thick,fill=Accent!9},
    change/.style={-{Stealth[length=2mm]},thick,draw=Ink!82,densely dashed},
    same/.style={-{Stealth[length=2mm]},thick,draw=Accent}]
    \draw[-Stealth,draw=Ink!70] (-.55,-.55) -- (4.58,-.55) node[right] {$s$};
    \draw[-Stealth,draw=Ink!70] (-.55,-.55) -- (-.55,4.5) node[above] {$v$};
    \foreach \i in {0,...,4}{
        \node at (\i,-.88) {$\i$};
        \node at (-.79,\i) {$\i$};
    }
    \foreach \i/\j in {0/0,0/1,0/2,0/3,0/4,1/0,1/1,1/2,1/3,2/0,2/2,3/0,3/1,4/0}{
        \pgfmathtruncatemacro{\val}{2*\i+\j}
        \node[site] (w\i\j) at (\i,\j) {$\val$};
    }
    \node[active] (src) at (2,1) {$5$};
    \draw[same] (src) -- (w22);
    \draw[change] (src) -- (w12);
    \draw[change] (src) -- (w02);
    \node[anchor=west,font=\small\bfseries] at (4.75,3.62) {Weight $2s+v$};
    \draw[same] (4.85,2.68) -- (5.58,2.68);
    \node[anchor=west] at (5.69,2.68) {Same first label};
    \draw[change] (4.85,1.77) -- (5.58,1.77);
    \node[anchor=west] at (5.69,1.77) {New first label};
\end{tikzpicture}

    \caption{Weights for $s+v\Le4$ and possible vertical terms from $(s,v)=(2,1)$.}
    \label{fig:weights}
\end{figure}

To compute the cohomology with a fixed first label, we will sometimes compare the coefficients at a label with the groups at the joins obtained by adjoining another label. We give the contraction on the resulting system. All labels above the fixed one are retained, even those with zero coefficients.

\begin{lemma}\label{lem:flags-chains-join-contraction}
Let a finite order with least element $D$ have joins and use last-label coefficients $A(T)$ there. In the cochain complex with first label $D$ fixed, replace the coefficient system by $T\mapsto A(T\vee B)$ with its induced incidences for a fixed $B>D$. Use these whole groups, including $A(B)$ at $D$. This projected complex is exact, without any restriction on the groups $A(T)$ that may be zero.
\end{lemma}

\begin{proof}
View the fixed-first complex as the augmented cochains of the strict upper order of $D$, with augmentation group $A(B)$ and all coboundary signs negated. Put $f(T)=T\vee B$ on the upper order. This retraction is above the identity, and the projected coefficients at $T$ and $f(T)$ agree with identity incidence. Its image has initial object $B$, so the augmented complex there contracts as in Lemma~\ref{lem:flags-chains-total}.

Write $f^*$ for evaluating a cochain on the image of a flag, with repeated labels giving zero. For the unnegated cochain signs the homotopy comparing $f^*$ to the identity has value on $T_0<\cdots<T_{v-1}$ given by
\begin{equation*}
    \sum_{i=0}^{v-1}(-1)^i
      c(T_0,\ldots,T_i,f(T_i),\ldots,f(T_{v-1})).
\end{equation*}
It is zero from degree zero to the augmentation group. The last label has the same projected coefficient as $T_{v-1}$. Deleting a vertex away from the change of maps cancels with the term applying the homotopy after a deletion. At the changes, adjacent contributions cancel except for $f^*$ and the negative identity, just as in Lemma~\ref{lem:flags-interval-prism}. Last deletions use projection to the same join. At the augmentation both maps are identity. Negate the homotopy for the fixed-first signs. Exactness follows since the retraction factors through the contractible augmented complex.
\end{proof}
\fi

\section{An alternating sum on flags}\label{sec:flags-arrays}
\ifoutline\else

We return to modules of type $(r,d)$, with the field $E=\F_q$, $q=p^f$, and $k=\F_p$. How much freedom do we have in the choice of a mark for a vector of a module of this type? Suppose we can write the vector as a sum of elements indexed by signed marks. Given a particular $D$ of signed size at least $r+1$, we would like a sum in which no mark contains $D$.

The flag argument of \citet[Appendix~R.5--6]{HJSub26} allows this whenever the dimension is large enough. It gives a second result for functions of a matrix, where we can bound the degree except on a small space of columns. We prove both results using one idempotent. We use $K_r$ for a bound $(Cq)^{C(r+1)}$ where the absolute constant $C$ can increase a fixed number of times.

\begin{definition}\label{def:flags-arrays-flag-operator}
For $s\Ge1$, in $\SL_s(E)$ let $U$ be the upper unitriangular subgroup, $T$ the diagonal subgroup and $B=TU$. Choose determinant-one monomial representatives $\dot\sigma$ of permutations. In the group algebra over $k$ put
\begin{equation}\label{eq:flag-sum}
    X=\sum_{b\in B} b,\qquad
    W=\sum_{\sigma\in\mathfrak S_s}\sgn(\sigma)\dot\sigma,
    \qquad e=|T|^{-1}XW.
\end{equation}
Here $|T|=(q-1)^{s-1}$ is invertible in $k$. Multiplying a monomial representative by an element of $T$ on either side does not change its left or right Borel coset. Thus the products $XW$ and $WX$ are independent of the representatives.
\end{definition}

The two factors play different roles. The sum over the upper triangular group kills a short tuple of vectors and covectors. The alternating sum makes it possible to pass from simple factors to their extensions. To see this we calculate the square of $e$ by cancellation on the set of complete flags.

\begin{lemma}\label{lem:flags-arrays-idempotent}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The element $e$ is idempotent.
\item Let $s\Ge r+2$. On $d+1$ mutually orthogonal paired blocks of rank $s$, use the corresponding operators $e_i$. Their product kills every $k$-module of the ambient scalar of type $(r,d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Alternating flags.} Identify $gX$ with the flag whose $j$-space is spanned by the first $j$ columns of $g$. The stabilizer of the standard flag consists of the determinant-one upper triangular matrices, which form the Borel subgroup $B$. Distinct coset sums are independent. Write $w_0$ for the reversing permutation. In $XWX$ all terms except $X\dot w_0X$ with its sign vanish. Indeed for any other permutation there is a pair of increasing positions with increasing images, so the intersection of the two Borel subgroups contains an upper root subgroup of order $q$. Thus each orbit coefficient in $X\dot\sigma X$ is divisible by $p$. Indeed the coefficient is $|B\cap\dot\sigma B\dot\sigma^{-1}|$ by counting the elements of $B$ taking the flag of $\dot\sigma$ to one specified flag. For $w_0$ the stabilizer is $T$, giving
\begin{equation*}
    XWX=|T|\sgn(w_0)\sum_{u\in U}u\dot w_0 X.
\end{equation*}
A flag of a matrix $F$ occurs in the displayed sum exactly when the square on the bottom $j$ rows and first $j$ columns is nonsingular for every $j$. This follows by eliminating in reversed row order, scaling the successive pivots and using earlier columns to clear the other entries in the pivot rows. The resulting unitriangular coordinates give the unique $u$.

In $WXWX/|T|$ the coefficient of $F$ is thus the signed sum over row orders $\sigma w_0$ whose first $j$ rows against the first $j$ columns have nonzero determinant for every $j$. Indeed we have to test $\dot\sigma^{-1}F$ on the rows read from the bottom. This reads $F$ in the order $\sigma(s),\ldots,\sigma(1)$ up to row scalings, and the sign is $\sgn(\sigma)\sgn(w_0)$. Row scalings do not affect the test. If the first column has at least two nonzero entries, swap the first row in each admissible order with the earliest later row having such an entry. Before that later index, expansion along the first column leaves the same minor multiplied by a nonzero scalar. From that index onward the row sets coincide. This is a sign-reversing involution. It gives cancellation also in characteristic two, since then the two equal contributions sum to zero.

If the first column has only one nonzero entry the corresponding row is forced first. Delete it and the column and continue. Only coordinate flags survive, each with its permutation sign, since a full sequence of forced pivots means the reordered matrix is upper triangular. This proves $(WX)^2=|T|WX$. Inversion of group elements gives $(XW)^2=|T|XW$, since inverse representatives give the same coset sums.

\textup{(2)}\enspace \emph{Killing a tuple.} On a block with $a'$ primal and $b'$ dual tuple entries and $a'+b'\Le r$, choose a nonzero vector $v$ on the first $b'+1$ axes annihilated by the covectors, and a nonzero covector $\lambda$ on the last $a'+1$ axes vanishing on all the vectors. The two axis sets are disjoint since $s\Ge a'+b'+2$.
The upper transvections $1+c v\lambda$ for $c\in E$ form a subgroup of order $q$ fixing the tuple. The sum over $B$ therefore counts each image of that tuple with multiplicity divisible by $p$. Thus $X$ kills every tuple, and so does $e$.

Split each tensor slot according to the paired blocks and their complement. Any resulting summand of a test module misses at least one block in its slots, and the other operators preserve this assignment. Thus the product kills that summand by the tuple calculation. It kills every simple factor of a module of the indicated type after scalar extension. The product is idempotent because the blocks commute, so lowering a finite filtration forces it to be zero on the entire module.
\end{proof}

Say the subgroups $M_C$ are transported if $gM_C=M_{\pi(g)C}$ for every element of the cover. We set a missing subgroup equal to zero. The argument uses the full coefficient group $M$, which may have elements of order higher than $p$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:flags-arrays-large-mark}
Let a $p$-cover of the full scalar on $V$ act on a finite abelian $p$-group $M$ of type $(r,d)$. Suppose $M=\sum_C M_C$ is a transported sum of subgroups indexed by signed marks $C$ admitting a full paired completion of rank at most $b$. If
\begin{equation*}
    \dim_E V\Ge b+(d+1)(r+2),
\end{equation*}
then for every signed mark $D$ of size at least $r+1$,
\begin{equation*}
    M=\sum_{C:\,D\not\Le C} M_C.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Coordinates with one spare axis per block.} It suffices to take $|D|=r+1$ and to treat a summand with $C\Ge D$. Choose a full paired completion $W_0$ of $C$ of rank at most $b$. It is the rank of $W_0$ that will enter the dimension estimate. In particular $C$ itself can be a full paired frame of rank $b$ and signed size $2b$. Use a core of that rank and $d+1$ disjoint auxiliary blocks $H_i$ of size $s=r+2$. Represent the primal and dual lists of $W_0$ in paired coordinates by
\begin{equation*}
    x\longmapsto(x,(C_i x)_i),\qquad
    \ell\longmapsto(\ell,(\ell D_i)_i).
\end{equation*}
Here $C_i$ maps from the primal core to $H_i$ and $D_i$ maps back. Choose $C_i$ with image on the last $\dim D^+$ axes and inducing an isomorphism there on $D^+$. Choose $D_i$ supported on the first $\dim D^-$ input axes so the dual maps have the analogous property on $D^-$. These choices use extensions of linear maps on the two core lists. They give $D_i C_i=0$ and so preserve the pairing on the graphs. Extending paired bases realizes this description of the given $W_0$.

Let $L_i$ be the full pointwise stabilizer in $\SL(H_i)$ of the projections of the two lists of $D$. Its first $\dim D^-$ rows and last $\dim D^+$ columns coincide with those of the identity. Only one diagonal entry is left since $|D|=s-1$. With the first set of rows and last set of columns so fixed the matrix is block lower triangular, with one by one middle block. The determinant forces that entry to be one, so $L_i$ lies in the lower unitriangular group. The support of $e_i$ lies in $\bigcup_\sigma B\dot\sigma$. An upper triangular matrix times a monomial can have every diagonal entry nonzero only if $\sigma(j)\Ge j$ for all $j$, hence only for the identity permutation. Thus that support meets $L_i$ just at the identity, with a nonzero coefficient.

\textup{(2)}\enspace \emph{Lifting the identity.} Take coefficient precision $\Z/p^u$ annihilating $M$. In the group algebra of the inverse image of the block product lift $\prod_i e_i$ arbitrarily and then take an idempotent power. Such a power exists in a finite multiplicative monoid by eventual periodicity. Take an exponent in the periodic range divisible by the period. Its reduction to the scalar algebra over $k$ remains $\prod_i e_i$. This lift acts as zero on $M$. Indeed on each absolute simple factor the kernel acts trivially, and the operator is zero by Lemma~\ref{lem:flags-arrays-idempotent}. Idempotence removes the elementary filtrations and then the exponent filtration.

Split this lifted element as $A+B'$ according to membership of the group elements in the inverse image $L$ of $\prod_i L_i$, with $A$ the part supported in $L$. The augmentation of $A$ modulo $p$ is exactly the sum of the coefficients of $\prod_i e_i$ on $\prod_i L_i$. By part 1 only the identity contributes, with nonzero coefficient. Since $L$ is a $p$-group, $A$ is a unit of $(\Z/p^u)[L]$.

In fact the augmentation ideal in $k[L]$ kills every simple by the fixed-vector argument in Lemma~\ref{lem:flags-type-type-rules}, hence is nilpotent by the regular representation. An inverse modulo $p$ lifts by the finite geometric series for the nilpotent ideal generated by $p$.

\textup{(3)}\enspace \emph{Transport of summands.} On $M$ we have $1=-A^{-1}B'$. All group elements on the right have scalar outside $\prod_i L_i$ since left multiplication by $L$ preserves its complement. If the scalar $g$ of such an element had $D\Le gW_0$, the unchanged core coordinates in the two graphs would force it to fix the auxiliary projections of every vector of both lists of $D$. Thus $D\not\Le gW_0$ and $D\not\Le gC$. Applying the identity to $M_C$ proves the claim.
\end{proof}
\fi

\section{Sums over rectangles}\label{sec:support-measures}
\ifoutline\else

We next work with functions of one unrestricted array. Letting the scalar change the rows leads to the same flag operator. We now apply it to an array and then sum over all the entries of a triangle. This gives the sum over an entire square of entries. In several blocks we allow the columns of the squares to overlap.

\begin{definition}\label{def:flags-arrays-measures}
Let $H,Z$ be $E$-spaces with $\dim Z=R$. Identify $A=\Hom_E(Z,H)=H\otimes_E Z^\vee$, with the scalar acting on the rows $H$. We allow the dual row action as well. All functions here have values in $k$. We act on a function by precomposing with the inverse map on the arrays, and on a measure by moving the basis letters. Use the measures in the group algebra $k[(A,+)]$, with
\begin{equation*}
    [x][y]=[x+y],\qquad \langle[x],f\rangle=f(x),\qquad
    \Delta(x)=[x]-[0].
\end{equation*}
Thus a translated difference $[y]\Delta(x)$ pairs with $f$ to give $f(y+x)-f(y)$. For a translation-stable space of functions the measures vanishing on it form an ideal $\cI$, since multiplication by a letter translates the measure. For an additive subspace $L\Le A$ write $N(L)=\sum_{x\in L}[x]$.
\end{definition}

\begin{lemma}\label{lem:flags-arrays-rectangle}
Suppose a translation- and scalar-stable space of $k$-valued functions on $A$ has type $(r,d)$ on the row scalar. Let $s\Ge r+2$. Choose $d+1$ independent row subspaces $H_i$ of dimension $s$ forming a direct sum, and any $s$-spaces $V_i\Le Z^\vee$. Then
\begin{equation*}
    \prod_i N(H_i\otimes_E V_i)\in\cI.
\end{equation*}
\end{lemma}

\begin{proof}
The quotient of measures by $\cI$ is the dual function module, of the same type by Lemma~\ref{lem:flags-type-type-rules}. Pair the $H_i$ with their coordinate duals in a basis extending their direct sum. Use the product of the operators \eqref{eq:flag-sum} on these blocks. It kills the quotient by Lemma~\ref{lem:flags-arrays-idempotent}. In the dual row case parametrize the scalar by the matrices $h=g^{-\mathsf T}$ acting on the rows. This exchanges the signs throughout the type test. Form $XW$ with the upper triangular group in $h$ to keep the same lower triangle in the actual row coordinates.

On each block take bases $e_1,\ldots,e_s$ of the rows and $a_1,\ldots,a_s$ of its column space. Apply the block operator to the letter at $\sum_j e_j\otimes a_j$. Convolve the result with the norm of the entries at $(i,j)$ with $i\Ge j$. On all blocks together the input is the letter at the sum of the indicated arrays. The product of operators acts separately on these summands, and convolution by the norms preserves $\cI$.

Convolution with the lower-triangular norm sums the full fiber of the projection to the strictly upper entries. In one block, at a fixed diagonal scaling and permutation, this projection is affine in the free upper unitriangular coordinates. For the identity permutation it is bijective, so the convolution gives the full rectangle once. Otherwise some column $j$ goes to a row $\sigma(j)<j$.

Its projected entries have at most $\sigma(j)-1$ free coordinates, fewer than $j-1$. The map has the same number of input and output coordinates, so the projection has deficient rank and all nonempty fibers have size divisible by $p$. These terms vanish. The normalization by $|T|$ cancels the number of diagonal scalings. This proves the stated product identity in the quotient.
\end{proof}

For example in a two by two square we have just one strictly upper entry. For the identity permutation this entry runs over $E$ at fixed diagonal scaling. Using the signed interchange instead puts the first diagonal entry up to sign there, independently of the free upper entry of the triangular matrix. After convolution with the lower triangle each of the latter contributions occurs $q$ times, giving zero in $k$.

For a subspace of columns we have obtained a rectangle sum involving every entry. We need to force this sum by taking differences, each in one column direction. We use the identity of \citet[Appendix~R.6]{HJSub26} with an extra translation $z\otimes b$. This gives a choice of rows even after all the column directions have been assigned. The number of rows needed for this choice is independent of $R$.

\begin{lemma}\label{lem:flags-arrays-norm}
For a nonzero column space $V'\Le Z^\vee$ let $I_\ell$ be the ideal generated by $\Delta(w\otimes a)$ for $w\in H$ and a fixed nonzero $a$ on the line $\ell\Le V'$. It is independent of that choice of $a$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The product $\prod_{0\ne a\in V'} I_{Ea}$ lies in the ideal generated by the row sums $\sum_{b\in V'}[w\otimes b]$.
\item If $\dim_E V'=s$, the product $\prod_{\ell\in\mathbb P_E(V')} I_\ell^{s(q-1)}$ lies in the ideal generated by $N(H'\otimes_E V')$ for $s$-spaces $H'\Le H$. For a specified product of generators the subspaces $H'$ may be taken in the span of its row vectors.
\item Alternatively, for $P\Le H$ with $\codim_H P\Ge s-1+q^s$, the generating norms in part 2 can be required to have $H'\cap P=0$, dropping the row span requirement.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A single sum.} Move nonzero scalings of $a$ into $w$. For any $w_a$ and $z\in H$ consider
\begin{equation}\label{eq:shifted-row}
    \sum_{b\in V'}[z\otimes b]\prod_{0\ne a\in V'}\bigl([w_a\otimes b]-[w_a\otimes a]\bigr).
\end{equation}
At every $b\ne0$ the factor indexed by $a=b$ vanishes. The value at $b=0$ is the product of $\Delta(w_a\otimes a)$ up to sign. On the other hand, for $J\subseteq V'\setminus\{0\}$ take the first summand for $a\in J$ and the second summand elsewhere. Summing over $b$ gives, up to sign,
\begin{equation*}
   \Bigl[\sum_{a\notin J,\ a\ne0}w_a\otimes a\Bigr]
     \sum_{b\in V'} [w\otimes b],\qquad w=z+\sum_{a\in J}w_a.
\end{equation*}
For $w=0$ the sum is counted with multiplicity and is zero.

\textup{(2)}\enspace \emph{Several sums.} Take $z=0$ in part 1. Partition the factors into $s$ copies of the product of part 1 by giving each line its $q-1$ nonzero representatives in each copy. A product of the resulting $s$ row sums is zero for linearly dependent rows, since the map from $(V')^s$ to the array space has nontrivial kernel and the fibers have size divisible by $p$. Otherwise it is exactly the rectangle norm in the assertion.

\textup{(3)}\enspace \emph{Avoiding a row space.} Use \eqref{eq:shifted-row} one copy at a time. In each term enlarge $P$ to $P_*$ by adjoining the rows of the sums already obtained. Before the next choice, at most $s-1$ rows have been adjoined. Choose $z$ outside the space
\begin{equation*}
    P_*+\langle w_a:0\ne a\in V'\rangle_E.
\end{equation*}
Indeed $H/P_*$ has dimension at least $q^s$, and there are only $q^s-1$ vectors $w_a$. Every row $w=z+\sum_{a\in J}w_a$ in this expansion therefore lies outside $P_*$. The final $s$ rows are independent modulo $P$, giving the required rectangle. The vector $z$ does not change the product at $b=0$.
\end{proof}
\fi

\section{Unrestricted columns and a polynomial}\label{sec:support-presentation}
\ifoutline\else

We apply the array cover of Chapter~\ref{ch:arrays} only to the columns. Its conclusion supplies many hits at each subspace. To obtain rectangles we must direct these hits toward whole sets of lines. Once this is done we choose the rows by Lemma~\ref{lem:flags-arrays-norm}.

\begin{proposition}\label{thm:flags-arrays-presentation}
Suppose a space of $k$-valued functions on $A$ is stable under translations and scalar row changes and has type $(r,d)$ for that scalar. Set $s=r+2$. If
\begin{equation*}
    \dim_E H\Ge (d+1)s-1+q^s,
\end{equation*}
each of its functions is a sum of terms
\begin{equation*}
    f_U(x|_U)\,P_U(x),\qquad \dim_E U\Le r+1,
\end{equation*}
where $U\Le Z$, $f_U$ is arbitrary and the total degree of $P_U$ in the underlying $k$-coordinates is at most $K_r(1+R+d)$. Repetitions of the same $U$ are allowed.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{A family of column spaces.} When $R<s$ use $U=Z$. Otherwise choose a list of $T_0$ column $s$-spaces such that every codimension-$s$ subspace of $Z^\vee$ is complementary to some list member. We may take $T_0\Le C2^s(1+Rs\log_2(2q))$. A uniform $s$-space has probability at least $\prod_{j=1}^s(1-q^{-j})\Ge2^{-s}$ of being complementary to a fixed target. Indeed one may draw $s$ independent uniform vectors, require independent images modulo the target, and then condition on their own independence. The chance of missing some target in $T_0$ independent trials is at most $q^{Rs}\exp(-2^{-s}T_0)$, below one for a permitted $T_0$.

For one listed space ask for $s(q-1)$ actual designated factors on each of its lines, giving capacity $c=s(q^s-1)$. Set the demand $a_0=(T_0+d+1)c$. In the row coordinates of a basis of $H$, use $I_U$ for the ideal of the restriction to $U\Le Z$ as in Definition~\ref{def:flags-covering-differences}. This is distinct from the line ideal indexed by $\ell\Le Z^\vee$ in Lemma~\ref{lem:flags-arrays-norm}.
Apply Lemma~\ref{lem:flags-covering-cover} through rank $s-1$ with demand $a_0$. We obtain a threshold $D$ at most $K_r(1+R+d)$ after increasing the absolute constant. Indeed the estimate there is $(Cq)^{Cs}(1+R+a_0)$, and substituting the values of $a_0,c,T_0$ still gives the required linear dependence on $1+R+d$. We will show
\begin{equation}\label{eq:array-annihilator}
    \bigcap_{\dim_E U\Le s-1} I_U^D\ \subseteq\ \cI.
\end{equation}

\textup{(2)}\enspace \emph{Filling the requests.} Consider one product supplied by that cover. Keep a list for each chosen column space, with one request per required occurrence on each of its lines. Once such a set of requests is filled, keep the corresponding factors apart and begin a fresh set there. Pick a deficient line in each current set. Their span has codimension less than $s$, since otherwise it extends to a codimension-$s$ space complementary to one of the listed spaces despite containing its chosen line.

Write $L'$ for this span in $Z^\vee$. Its annihilator $U$ in $Z$ has rank at most $s-1$. While fewer than $a_0$ factors have been used, some unused original designation hits $U$. Its column belongs to $U^\perp=L'$. Express that column as an $E$-linear combination of the deficient lines and telescope. In each term a new occurrence can be assigned to one request, moving any nonzero scalar into its row. The choice of the deficient lines can be made separately in each resulting term at the next step. Earlier assignments are unchanged. The same row may occur many times.

After at most $a_0$ steps at least $d+1$ sets are complete since unfinished sets use at most $T_0 c$ factors.

\textup{(3)}\enspace \emph{Independent rectangles.} Use $d+1$ complete sets in turn. In each term put $P$ equal to the span of the row spaces of the rectangle norms already obtained. Since $\dim_E P\Le ds$, the row dimension assumption gives $\codim_H P\Ge s-1+q^s$. By part 3 of Lemma~\ref{lem:flags-arrays-norm} the next set is a sum of multiples of rectangle norms with row space disjoint from $P$.

This gives $d+1$ row spaces forming a direct sum, so Lemma~\ref{lem:flags-arrays-rectangle} puts the product, including the remaining multipliers, in $\cI$. This proves \eqref{eq:array-annihilator}.

\textup{(4)}\enspace \emph{Taking annihilators.} The orthogonal space to a finite intersection of subspaces is the sum of their orthogonal spaces by vector-space duality. For fixed $U$ split $Z$ into $U$ and a complement. Then $I_U$ is the augmentation ideal in the complementary array variables extended by the full group algebra of the restricted entries. Indeed it is the kernel of the joint restriction homomorphism, as the separate row kernels generate that kernel by the tensor product description.

On one $k$-coordinate the functions $\binom{x}{j}$ for $0\Le j<p$ are polynomials of degree $j$ dual to the basis $\Delta(1)^j$. Applying a difference lowers the binomial index by one, and evaluating at zero gives the asserted duality. Tensoring across the complementary coordinates shows that $(I_U^D)^\perp$ consists of sums of arbitrary functions on the restricted entries times polynomials of total degree below $D$ on the remaining coordinates. Linear coordinate changes preserve the degree bound. Taking the sum over the marks proves the assertion.
\end{proof}

For clarity, the unrestricted part of a term uses arbitrary linear combinations of the original columns. There is no assertion that those columns belong to a prescribed basis of $Z$. In each term of the proof we can take the polynomial to be a function of a complementary array. The list, the expansions and the separate choices of translations in the proof give a span assertion. The comparison algorithm will need none of these as data.
\fi

\section{Stars and homogeneous equations}\label{sec:flags-rows}
\ifoutline\else

At one step of a comparison in \citet[Appendix~S.2--3]{HJSub26}, some readings are prescribed and the next ones have abelian differences. A \emph{star} is a restricted instance obtained by choosing a paired frame. We want witnesses on all small stars to force a witness on the entire instance. When exact current values are prescribed, the next induction step can supply this implication by restriction. With only residues prescribed the stars can make incompatible choices of representatives.

The rows below are additive equations on the current values. We use them twice. First, locality in problems of smaller moving count gives row generators, each fixed by a single large subgroup. Second, a common choice of representatives is reduced to checking relations among rows. Both arguments keep the original witness problem on each star, even on restricting the group used to prove the bounds to a subgroup.

Throughout, $E=\F_q$, $q=p^f$, and $k=\F_p$. We pair a finite abelian group $M$ with its additive character group $M^*=\Hom(M,\mathbb Q/\Z)$ by evaluation. Thus a row $(d_y)_y$ takes the value $\sum_y d_y(t_y)$ at a tuple $(t_y)_y$.

\begin{lemma}\label{lem:flags-rows-characters}
For finite abelian groups character duality is exact, the bidual map is an isomorphism, and the annihilator of a finite intersection of subgroups is the sum of their annihilators. Coordinate restriction is dual to extension by zero.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:flags-type-type-rules}, to extend a character of $B\Le M$ over one additional element $t$ let $h$ be the order of $t+B$. Choose a value whose $h$-fold multiple is the value at $ht$. It gives a well-defined extension, and repetition proves exactness. A nonzero element is detected on its cyclic group and hence in $M$.

Cyclic groups have equally large duals, so exactness and induction by cyclic factors give $|M^*|=|M|$. The evaluation map is therefore an isomorphism. Taking annihilators twice recovers the original subgroup by exactness and separation. The intersection formula now follows by dualizing the annihilator formula for a sum. The coordinate assertion follows by evaluation.
\end{proof}

We describe a step of a comparison in which earlier values have already been prescribed. An earlier prescription can ask that all these values be the identity in their respective groups. This is called the homogeneous earlier prescription. At the current positions it is the \emph{differences} that form abelian groups. Thus with earlier values fixed we can work in an affine set for a finite abelian group, using a common choice of origin to add a difference to a value. We use the term exposure for the choice of which readings are current.

Recall from Definition~\ref{def:chart-thin-thin} that a thin abelian coefficient has an arbitrary static $p$-group summand and copies of the two additive signed modules. For a point orbit we take the grades of Definition~\ref{def:chart-orbits-grades}. We call the range in which the scalar estimates used on the given support apply the stable range. In particular we leave at least $15$ axes whenever applying the thin module and point orbit results of Chapters~\ref{ch:frames} and~\ref{ch:extensions}.

\begin{definition}\label{def:flags-rows-exposure}
A source here is a finite witness problem with its inherited restrictions. Its readings are divided into earlier, current and later ones. All three sorts are retained in the witness tests. Only the following properties of the source and its stars are used. The group used for transport may differ from the group supplying witnesses.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Operating action.} A finite perfect group $G$, called the operating group, maps by $\pi$ onto $\SL_E(V)$ with kernel $P$ a $p$-group. For a full paired frame $X$ let $S_X$ be the scalar supported on its paired complement. Write $J^\infty$ for the stable derived subgroup of $J$ and put
\begin{equation*}
    G[X]=(\pi^{-1}S_X)^\infty,\qquad
    L_y(X)=(G[X]\cap G_y)^\infty,
\end{equation*}
where $G_y$ is the stabilizer of $y$ in the finite $G$-set $Y$ of current positions. At each $y$ there is a transported finite abelian $p$-group $V_y$ of current differences. This means that transport gives isomorphisms $V_y\to V_{gy}$ compatible with multiplication.
\item \emph{Marks and point actions.} Each position has an equivariant signed mark $\mu_y$ admitting a full completion of paired rank at most $r$. Put $Y_X=\{y:\mu_y\Le X\}$. At every relevant completion $X$ with sufficient complementary dimension, $G_y\cap\pi^{-1}S_X$ covers $S_X$ and the action on $V_y$ of $L_y(X)$ is thin through $S_X$. Thus the kernel acts trivially there.

In a characteristic central elementary series $(P_i)$ of $P$, the point grades
\begin{equation*}
    P_iP_y/P_{i+1}P_y,\qquad P_y=P\cap G_y
\end{equation*}
are thin for this same scalar, with total moving multiplicity at most $m$. This is the moving count at $y$, counting both signs together and summing over $i$. These bounds include all positions in $Y_X$ irrespective of later support restrictions. They are required for all small completions and their enlargements used within the scalar room, including further restrictions to supported blocks. Stable dimension, marks and previously required room are included in a floor $E_*$.
\item \emph{Stars.} There is a star of the source at each full paired $X$. Its current positions are exactly $Y_X$. The full frame gives the whole source, with its original tests. A witness on a larger star restricts to a witness on each smaller one, preserving prescribed earlier readings. With those readings set to the homogeneous identities, the joint attainable tuples of current differences form a subgroup
\begin{equation*}
    U_X\Le\bigoplus_{y\in Y_X} V_y,\qquad
    \operatorname{pr}_{Y_X}U_{X'}\Le U_X\quad(X\Le X').
\end{equation*}
These subgroups transport under $G$. With any permitted earlier prescription, the current tuples attained are empty or a single coset of $U_X$ in the current coordinates. Coordinates for a fixed prescription are compatible under restriction. They may be torsor coordinates with any common origin at each position. Neither the origins nor the prescribed values need be equivariant.

The \emph{raw rows} are
\begin{equation}\label{eq:exposure-rows}
    D_X=U_X^\perp
       =\Bigl\{d\in\bigoplus_{y\in Y_X}V_y^*:
                      \sum_{y\in Y_X}d_y(t_y)=0
                      \text{ for all } t\in U_X\Bigr\}.
\end{equation}
They extend by zero under inclusion of frames because differences restrict. No surjectivity of the restriction $U_{X'}\to U_X$ is assumed.
\item \emph{Locality.} Take any finite set $I$ of independent copies with fixed indices. In each copy prescribe the earlier readings. At $y$ prescribe the current $I$-tuple modulo $A_y^\perp$ with $A_y\Le(V_y^*)^I$ a transported family of subgroups for the current operating group. All later readings remain free. Locality at rank $b$ means that witnesses on all stars of rank at most $b$ imply witnesses on the whole source for these same prescriptions. \emph{Complete locality} uses only exact current values and a single copy. Its implication applies separately to any finite number of copies.

For example, $A_y=0$ places no condition at $y$, and $A_y=(V_y^*)^I$ fixes all entries there. With two copies one may take $A_y=\{(d,-d):d\in V_y^*\}$ to prescribe their difference at $y$. The copies have independent witnesses, and this last condition couples their readings.
\end{enumerate}
The action and thinness hypotheses are needed only in the large-ambient case of a locality implication. At an ambient dimension below its allowance, the full original star must still belong to the family.
\end{definition}

For example, suppose the coefficient at each occurrence of an unknown is $\Z/4\Z$. Prescribing its value modulo two uses the subgroup of characters generated by $t\mapsto t/2\bmod\Z$. The two possible lifts of such a value differ by $2$. Even when all the prescriptions use only the quotients, the groups $U_X$ record the simultaneous values before taking the quotients. This distinction will let us recover one lift that works at all stars.

We call $L_y(X)$ the point terminal at $X$. Enlarging the frame inside the stable range always restricts this group in the following way.

\begin{lemma}\label{lem:flags-rows-point-terminal}
For $C\Le X$ full completions of the mark of $y$ in one operating group, both in the stable range,
\begin{equation*}
    L_y(X)=(G_y\cap\pi^{-1}S_X)^\infty
          =(L_y(C)\cap\pi^{-1}S_X)^\infty.
\end{equation*}
This group covers $S_X$. If $J\Le G_y$ is perfect and $\pi(J)\Le S_X$, then $J\Le L_y(X)$ and the action of $J$ on $V_y$ is the restriction along $\pi:J\to S_X$.
\end{lemma}

\begin{proof}
Every perfect subgroup lies in every term of the derived series of any containing group. The first equality follows by applying this fact to the right-hand stable subgroup and $G[X]$. The second follows by first inserting $L_y(C)$ by the same fact and then using the reverse inclusion of the defining groups. Surjectivity follows by taking the derived series in the scalar, which is perfect in the indicated dimensions. The remaining statements follow from the first equality and the stipulated action.
\end{proof}
\fi

\section{Fixing the entries of one row}\label{sec:support-row-condition}
\ifoutline\else

Fixing a row under a group can involve permuting its summands. We need a generating set in which the group for a given row fixes every summand separately. Moreover, we want to specify a subgroup covering a supported scalar before we ask for the generators. The image of this subgroup must be precisely that scalar. Other subgroups, such as the point stabilizers in the original group, may have larger images.

The term \emph{relative floor} below means a sufficient lower bound on the dimension we need in the specified block for this argument, independently of how many dimensions have already been removed.

\begin{definition}\label{def:flags-rows-row-condition}
Fix a frame $X$, and let $D$ denote the raw rows there, or more generally a transported group in $\bigoplus_{y\in Y_X}R_y$ for specified coefficient groups $R_y$. Use the following condition with paired rank $a$ and relative floor $D_0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Take \emph{any} paired block $Z$ in the complement of $X$ with $\dim Z\Ge D_0$, and \emph{any} subgroup $B\Le G$ mapping onto exactly the scalar supported on $Z$. Here and below a paired block has dimension equal to its paired rank. Use any finite \emph{fixed} set $I$ and any family $A_y\Le R_y^I$ transported by $B$.
\item For every row in
\begin{equation*}
    D^I\cap\bigoplus_{y\in Y_X} A_y,
\end{equation*}
there is an expression as a sum of elements of this same intersection with the following property. For each term there are a full paired frame $C$ of rank at most $a$ in $Z$ and one perfect subgroup of $B$ over the full scalar supported on $Z\ominus C$, fixing individually every position and every value in that term's support. Here $\ominus$ denotes the paired complement inside the indicated block. The same assertion applies after homomorphisms at individual positions transported by $B$.
\end{enumerate}
The floor is relative to $Z$ even if $Z$ is much smaller than the original complement. The subgroup may depend on a term. A term can have arbitrarily many occupied positions. All its positions and their values must be fixed by the \emph{same} subgroup, at a cost measured in protected axes. A single subgroup for the entire generating set is not required.
\end{definition}

The distinction between an output constraint and an input constraint is already visible for a map $\Z/4\Z\to\Z/2\Z$. Requiring zero in the output still allows the input $2$. The condition on rows is formulated for arbitrary local subgroups so that an output constraint can always be pulled back.

\begin{lemma}\label{lem:flags-rows-derived}
The row condition passes, with the same parameters, through finite products of groups obtained from the same $D$ with fixed copy indices, imposition of subgroup constraints at individual positions, and positionwise images. Any of these operations may be repeated and may include output support restrictions. All operations for a given request must be equivariant under its subgroup $B$. One may also retain only a $B$-invariant set of output positions while keeping the full input domain.
\end{lemma}

\begin{proof}
Concatenate the fixed index sets when taking products. At one position let $f_y$ be the current output homomorphism on the allowed inputs $A_y$. Imposing $f_y(t)\in B_y$ replaces $A_y$ by
\begin{equation*}
    \{t\in A_y:f_y(t)\in B_y\}.
\end{equation*}
Compose successive local maps. Requiring zero on an output therefore imposes the corresponding local kernel. Forgetting an output uses the zero map with no constraint.

This gives one expression of the original form followed by local maps. The fixing subgroup of an input term fixes all its surviving positions and their images by equivariance. Equations involving different positions and permutations of the copy indices are outside this argument.
\end{proof}

Once the positions are fixed, we can choose generators so that fixing all the values in any one generator costs at most one further paired axis. This follows from the thinness of the coefficients.

\begin{lemma}\label{lem:flags-rows-thin-terms}
Let a group covering $\SL_E(Z)$ fix all positions of a direct sum of thin coefficient groups and act on the coefficients through that scalar, with $\dim Z$ in the stable range. Character duals, invariant subgroups and quotients are thin. Every invariant subgroup is generated by terms whose entries are all fixed by the scalar off at most one paired axis. The group over that complement may be taken perfect.
\end{lemma}

\begin{proof}
Character duality exchanges the additive signs by the trace pairing $\Tr_{E/k}(\ell(v))$, identifying $k$ with the subgroup of order $p$ in $\mathbb Q/\Z$. The trace form is nondegenerate by separability. The direct sum is one thin abelian coefficient since the positions are fixed. By Lemma~\ref{lem:chart-thin-fixed-terms} an invariant subgroup splits into its static and moving parts and has the asserted generators. Quotients split as well, with moving part a quotient of a semisimple module.

Taking the stable derived subgroup in the preimage over the retained scalar gives a perfect lift, since that scalar is perfect.
\end{proof}

We will also have to produce generators of an image while recording the row terms \emph{and} some auxiliary unknowns used to obtain it. Choosing the auxiliary unknowns one position at a time need not preserve a fixing group. We take one orbit of each chosen solution and use thinness on this orbit span.

\begin{lemma}\label{lem:flags-rows-auxiliary}
Suppose the rows at $X$ satisfy the row condition and their coefficient groups have the thin point actions of the exposure, allowing thin subquotients of fixed copies or duals. For a block $Z$ and a subgroup $B$ as in Definition~\ref{def:flags-rows-row-condition}, consider a solution group consisting of fixed copies of these rows together with auxiliary entries at each position. All these are abelian groups.
Impose arbitrary homogeneous subgroup conditions locally on all entries at that position. The auxiliaries are in copies of the thin point coefficients or their duals, or in transported subquotients of such copies. The stabilizer of each position in $B$ fixes the copy indices there. Use a positionwise homomorphic image of these solutions supported only at positions fixed by $B$. Assume all local operations are $B$-equivariant and that the scalar room survives the loss of $a+1$ axes.

The output is generated by outputs of actual solutions in which the rows and all auxiliary entries together have one fixing subgroup as in the row condition with paired cost $a+1$. If $B$ fixes the output group pointwise, cost $a$ suffices.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Projection to rows.} At one position write the allowed subgroup as $C_y$ with coordinates $(t_y,z_y)$ for the rows and the auxiliaries. Eliminate the auxiliaries at each position by taking the image of its subgroup under the row projection. This gives necessary and sufficient conditions on the copies of the given rows, because a preimage can be chosen separately at each position. Decompose the row projection into generating terms by the row condition and lift each term, taking all entries zero off its support.

The kernel of the projection is the direct sum over positions of $\{(0,z_y):(0,z_y)\in C_y\}$. Keep its single-position generators only where they can contribute to the output. Each such position is fixed by $B$.

\textup{(2)}\enspace \emph{Fixing the values.} For each lifted term take its common perfect subgroup on the remaining block, or for a term of the kernel take $B^\infty$. Its orbit span lies in the solution group and uses no further positions. Indeed the action preserves the local equations and fixes each occupied position. The auxiliary values at these positions can still move.

The subgroup acts on their values through the remaining scalar by Lemma~\ref{lem:flags-rows-point-terminal}. The restricted signed modules split into the new signed modules and fixed coordinates. The same thinness holds on the auxiliary groups by Lemma~\ref{lem:flags-rows-thin-terms}. Applying that lemma again to the orbit span gives solution generators fixed in all values at a cost of at most one additional paired axis. Taking outputs proves the general bound.

Suppose now that $B$ fixes every output value. For the perfect subgroup $K$ just chosen and a solution $s$ in the generating set, put $W=\langle Ks\rangle$. By Lemma~\ref{lem:chart-thin-fixed-terms},
\[
 W=W^K\oplus [K,W].
\]
In particular the projection of $s$ to $W^K$ is still an actual solution. Its output agrees with that of $s$ because the output map kills every difference $kv-v$ with $v\in W$ and $k\in K$. This projection fixes all the values without using another axis. The hypothesis on copy indices matters here. A permutation of several copies of a static coefficient could introduce a nontrivial action on their sum.
\end{proof}
\fi

\section{Relations supplied by smaller moving counts}\label{sec:support-dual-generation}
\ifoutline\else

We will use locality twice, first at smaller moving counts and later at the current one. For the former application we give its equivalent statement in terms of generators. The equality concerns all the positions simultaneously. For example, the diagonal subgroup in $\F_p\oplus\F_p$ projects onto both factors, but its annihilator contains every row $(d,-d)$. Separate tests on the two factors would miss these rows.

\begin{lemma}\label{lem:flags-rows-dual-generation}
Suppose the homogeneous locality implication at rank $b$ holds for a fixed copy set $I$ and transported subgroups $A_y$, for every prescription of the current residues. Use \eqref{eq:exposure-rows} on the full frame, writing $U$ for the entire source's homogeneous group and $D=U^\perp$. Then
\begin{equation*}
    D^I\cap\bigoplus_y A_y
      =\sum_{\rk X\Le b}
          \operatorname{ext}_{Y_X}
             \Bigl(D_X^I\cap\bigoplus_{y\in Y_X} A_y\Bigr),
\end{equation*}
where $\operatorname{ext}$ appends zero entries outside the indicated positions.
\end{lemma}

\begin{proof}
Set $H_y=A_y^\perp\Le V_y^I$. A tuple $t$ prescribes the residues $t_y+H_y$. It has a whole-source witness precisely when $t$ belongs to $U^I+\bigoplus_y H_y$. Test the residues of an arbitrary tuple in the full product of the $V_y^I$. By the locality hypothesis and restriction, the subgroup of feasible prescriptions before taking residues satisfies
\begin{equation*}
    U^I+\bigoplus_y H_y
    =
    \bigcap_{\rk X\Le b}
         \operatorname{pr}_{Y_X}^{-1}
           \bigl(U_X^I+\bigoplus_{y\in Y_X} H_y\bigr).
\end{equation*}
Take annihilators using Lemma~\ref{lem:flags-rows-characters}. The projection on each set $Y_X$ is surjective on the ambient product. Thus annihilating a preimage gives precisely the zero extensions of the annihilator on $Y_X$. Annihilating the sum with the subgroups $H_y$ imposes membership at each $y$ in $H_y^\perp=A_y$.
\end{proof}

To use this identity on a given star, we will change the operating group and take further stars. We make explicit which parts of the instance may change. In particular, restricting the group that transports witnesses does not reduce the set of allowed witnesses at the current star.

\begin{definition}\label{def:flags-rows-inheritance}
Use a family of exposures at the same step with the following closure on the admitted range of ranks.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For a star $X$, a block $Z$ and a subgroup $B$ as in the row condition, keep the whole source of the star. In particular all $Y_X$, the transported differences and the group $U_X$ stay unchanged at this point. Take any inclusion-minimal subgroup of $B$ covering the supported scalar.
With this subgroup acting on the retained source, allow a new exposure over $Z$. In passing to the new stars keep the old restrictions frozen and use the actual marks and relative point grades of the new action. Project any old signed lists that remain required to the new block. All the data of an exposure must be supplied on this inherited source.
\item This operation is available also at the next restriction, retaining all old frames. After the initial choice of $Z$ it suffices to allow the \emph{entire} complement of each newly protected frame inside the current block. This last simplification concerns successive restrictions of one fixed row request. A separate application of the locality theorem at smaller count makes new row requests and can again use arbitrary supported blocks.

The relative room for inheritance, including any dimension needed for the admitted stars and stable scalar facts, is covered by $E_*$ and the locality floors in use. We allow a fixed positive fractional margin by increasing the absolute room constant.
\end{enumerate}
The definition concerns sources, groups, equivariant local data and their restrictions. It imposes no witness extension from a star.
\end{definition}

For a single row request we choose the first block $Z$ freely in the complement. Thereafter, as each additional star is selected in the current block, we keep its full paired frame. Its two lists have already been paired there. In the estimate of \citet[Appendix~S.2]{HJSub26} the two lists can be counted separately. Here we need only the paired rank of each new frame.

\begin{proposition}\label{thm:flags-rows-hereditary}
Use a family with the stated inheritance. At a given exposure let $u$ bound the maximum moving count. For each $0\Le w<u$ assume locality for the homogeneous earlier prescription at rank $b_w$ and supported ambient floor $L_w$ on all inherited exposures of moving count at most $w$, including all allowed copies and residues. At each such use of locality the admitted range in the inherited block includes all ranks through $b_w$. On every admitted star the raw rows then satisfy the row condition with
\begin{equation}\label{eq:exposure-cost}
    a_u=1+\sum_{0\Le w<u} b_w,\qquad
    D_u=C\Bigl(E_*+1+a_u+\max_{0\Le w<u}L_w\Bigr),
\end{equation}
where an empty maximum is zero. The constant $C$ depends only on the chosen fixed room margin.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{A common decrease.} Fix $X,Z,B$, the copy set $I$ and the local subgroups $A_y$ of Definition~\ref{def:flags-rows-row-condition}. In the original group retain for comparison the full preimage of the supported scalar on $Z$, with its original kernel $P$. Each point in $Y_X$ has a stabilizer covering that scalar there, by restriction of the point terminal over $X$. This need not hold inside $B$. Choose a single minimal lift $M\Le B$ covering the scalar. It is perfect, since $M^\infty$ still covers the same perfect scalar.

When going to the supported scalar on $Z$ a moving simple becomes the sum of one moving simple and a static part. Thus $u$ still bounds the moving counts before we take $M$.
Lemma~\ref{lem:chart-orbits-strict-drop} applies on the relative point grades of the original preimage, including positions that may disappear after a local map. On the new supports covered by the point stabilizers in $M$, every positive count drops by at least one. A position of count zero is fixed by $M$.
Hence if $u>0$ the new maximum is $w<u$, with $w=0$ allowed. Empty sets of positions require only the zero row. In both cases the inherited \emph{whole} difference group is still $U_X$. This equality is needed when dualizing locality on the new stars. Replacing the witnesses by witnesses in $M$ could change the group being dualized.

\textup{(2)}\enspace \emph{Decomposition at a positive count.} The local subgroups are transported also under $M$. For $u>0$ apply the locality hypothesis at $w$ to this inherited source with homogeneous earlier readings. By Lemma~\ref{lem:flags-rows-dual-generation}, the constrained group on $D_X^I$ is a sum of the constrained groups of its finer stars extended by zero. This is an assertion on the entire prescribed tuple. The original group need never provide independent witnesses for separate positions.

For each summand keep its actual frame $X'$ in the current block $Z$. It is a full paired frame there, of paired rank at most $b_w$, by the star definition in the inherited exposure over $Z$. All projected requirements on the retained positions have already been tested in this frame. The next block is $Z\ominus X'$, so exactly $\rk X'$ axes are lost.

Use the preimage of the remaining complementary scalar in $M$ as the next operating subgroup for the row request. This subgroup fixes the new frame and preserves all the earlier ones. The new local subgroups are its restrictions of the original ones. Inheritance gives the same procedure at the new star.

\textup{(3)}\enspace \emph{The last step and room.} Along any branch the counts at which locality is invoked are strictly decreasing. The sum of paired ranks used is at most $\sum_{w<u} b_w$ by additivity of paired rank in these successive orthogonal complements. After the first chosen block all subsequent comparisons use its whole remaining complement. Hence $D_u$ in \eqref{eq:exposure-cost} leaves all required $L_w$, the room $E_*$ and the stipulated fixed margin even at the last step. Different summands use different branches.

At zero count, including when $u=0$ to begin with, the minimal lift fixes every remaining position. It is perfect and lies in each relevant point terminal by Lemma~\ref{lem:flags-rows-point-terminal}. Thus it acts on all the coefficients through one scalar, with thin restrictions. Apply Lemma~\ref{lem:flags-rows-thin-terms} to the invariant subgroup of all constrained row copies. It costs at most one more axis per final term. After the zero extensions, its fixing subgroup is still contained in the original $B$ and fixes the whole term. The image assertion follows from Lemma~\ref{lem:flags-rows-derived}. No positive-count branch used locality at $u$.
\end{proof}

For instance, with $u=2$ a summand obtained using count one can require a further decomposition at count zero. If its two successive frames have ranks $b_1$ and $b_0$, they lie one in the complement of the other, so we allow the final term $b_1+b_0$ protected axes before the last application of thinness. Another summand may pass directly to count zero. Its protected axes are counted separately. We never take the joint stabilizer for these two summands.
\fi

\section{A common representative of prescribed residues}\label{sec:support-residual}
\ifoutline\else

We return to arbitrary earlier values. Suppose we are given a coset of allowed current values at each position, and have witnesses using these cosets on the small stars. To recover a simultaneous choice of exact current values, choose any representative at each position and use the difference from that representative as the unknown. We call the restrictions of the homogeneous rows to the new unknown groups the residual rows.

\begin{lemma}\label{lem:flags-rows-residual}
Fix the prescriptions at an exposure, with copies $I$ and $H_y=A_y^\perp$. Choose a representative of the prescribed translate in each $V_y^I$ using the common coordinates. Set
\begin{equation}\label{eq:exposure-residual}
    R_y=H_y^*,\qquad H_X=\bigoplus_{y\in Y_X}H_y,\qquad
    D_X^{\mathrm{res}}=\operatorname{res}_{H_X}(D_X^I)\Le H_X^*.
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At every star with witnesses for the prescriptions there is a unique character on $D_X^{\mathrm{res}}$ such that an unknown in $H_X$ added to the chosen references is attainable precisely when it gives that character by evaluation. These characters agree under extension by zero between comparable stars with witnesses.
\item The homogeneous groups $D_X^{\mathrm{res}}$ are transported and extend by zero. The $R_y$ have the thin point action, and the row condition on the raw rows passes to these groups.
\item Suppose all stars through rank $b$ have witnesses and every relation among the zero extensions of their residual rows is annihilated by the specified characters. Then there is a single exact current prescription satisfying the residues, attainable on all those stars. Under complete locality at $b$, full witnesses exist for the original prescriptions.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Character.} Let $t^0$ be the chosen reference tuple. If $t^0|_{Y_X}+h_X$ is attained with $h_X\in H_X$, then the feasible corrections to $t^0|_{Y_X}$ are
\begin{equation*}
    h_X+(U_X^I\cap H_X).
\end{equation*}
The annihilator of the difference group in $H_X^*$ is exactly the group $D_X^{\mathrm{res}}$ of \eqref{eq:exposure-residual}. Indeed a character trivial on the intersection extends to $U_X^I+H_X$ by zero on $U_X^I$, then to the whole ambient group by Lemma~\ref{lem:flags-rows-characters}. Conversely any such restriction vanishes on the intersection. Thus the specified character is $\chi_X(d)=d(h_X)$. It is independent of the attained $h_X$ chosen here, and biduality characterizes the whole coset by
\begin{equation*}
    d(h)=\chi_X(d)\qquad(d\in D_X^{\mathrm{res}}).
\end{equation*}
Restricting a witness from the larger star proves compatibility.

\textup{(2)}\enspace \emph{Transport.} The restrictions to the $H_y$ are transported positionwise maps and commute with zero extensions. Apply Lemma~\ref{lem:flags-rows-derived} to them and Lemma~\ref{lem:flags-rows-thin-terms} to the coefficient actions. This uses only equivariance of the subgroups, without imposing equivariance of the prescriptions.

\textup{(3)}\enspace \emph{Exact values.} Summing the character values defines a character on the sum of the extended residual rows by the relation hypothesis. Extend it to $\bigoplus_y R_y$ by Lemma~\ref{lem:flags-rows-characters}. By biduality it is evaluation at one tuple in $\bigoplus_y H_y$. Adding that tuple to the references works on every indicated star by part 1. Apply complete locality separately in each copy.
\end{proof}

In the three equations at the start of the chapter let the unknowns be unrestricted and choose zero references. Identify an element of $\F_2$ with its half in $\mathbb Q/\Z$. Each pair contributes one nonzero row and the specified character takes value $1/2$ on it. The three rows add to zero but the three values add to $1/2$. This is precisely the obstruction in part~\textup{(3)}. In the witness problem we must show that every relation is generated by ones that can be tested inside slightly larger stars. For that we will need to move a row away from additional signed coordinates.
\fi
\space%
\fi

\ifnum\LastChapter>45
\chapter{Avoiding an additional direction}\label{ch:probes}
\ifoutline\else
Take seven disjoint planes over $\F_2$, indexed by the nonzero linear forms $\alpha$ on $\F_2^3$. Embed $\F_2^3$ into their sum by
\begin{equation*}
              x\longmapsto\bigl((\alpha(x),0)\bigr)_{\alpha\ne0}.
\end{equation*}
On every two-dimensional subspace of the image, one plane projection is zero. Thus the rotation of that plane fixes the subspace pointwise. No plane rotation in the family fixes the whole image pointwise.

In this example there is a single list of vectors. We will allow both vectors and covectors. In the first half of the chapter we test a vector in a module of type $(r,d)$ by a product of differences of rotations. The hypothesis on its signed mark $C$ is imposed separately on every submark of size at most $2r+2$. Each such submark must miss a prescribed fraction of the planes. The number of planes we use is linear in $1+|C|+d+a$ for fixed $q,r$, where $a$ bounds the pure degree at $C$.

In the second half an element is given by a sum of terms on a frame $W$. We can avoid any one extra direction of $W$ over a given mark $D$ in such a sum, choosing a different sum for each direction if necessary. We want to bound the degree at $D$. The first test gives an identity for each direction separately. We will realize all these identities on a common list of rotations. Expanding one product of differences at a time, we can then use only subsets of the list whose associated forms span both quotient duals. These subsets will allow us to apply the test again, this time to bound the degree on the full stabilizer span.
\fi

\section{Shifts on the two signed lists}\label{sec:flags-shifts}
\ifoutline\else

Throughout this chapter the ambient paired space is over $E=\F_q$ with $q=p^f$, and $k=\F_p$. We use the probes of Definition~\ref{def:flags-promotion-probe}, the pointwise stabilizer $T_C$ and the notion of smallness from Definition~\ref{def:flags-type-field-type}. A commuting coprime lift of a family means a choice of commuting lifts of the same orders as the probes. For a family of disjoint probes such lifts exist by Lemma~\ref{lem:flags-type-coprime}.

We use the two arrays of \citet[Appendix~R.7--8]{HJSub26} to move the two signed lists independently. We will show that the translates for which enough probes fix the \emph{entire} moved mark already span the original vector. A separating character would otherwise give a function of two matrices to which we can apply Proposition~\ref{thm:flags-arrays-presentation} in each variable. The shifts themselves are constructed in the scalar. In the cover we use their full inverse images.

\begin{definition}\label{def:flags-shifts-invisible}
A probe is invisible on a signed mark if both projections of the mark onto its plane are zero. This is equivalent to the rotation fixing both lists pointwise. We also say that the mark is invisible on this plane. The bounds $r,b,d,a$ on columns, signed size and degrees are nonnegative integers. For the given $r$ fix
\begin{equation*}
    \ell=2r+2,\qquad \delta=q^{-2\ell}/16,\qquad K=(c q)^{c(r+1)}.
\end{equation*}
Choose the absolute integer $c$ sufficiently large that $K\Ge 10^6 q^{4\ell+1}(\ell+1)^2$ and $K$ dominates four times the entire factor $K_r$ in Proposition~\ref{thm:flags-arrays-presentation} at the same $r$. In particular, for $\eta=\delta q^{-2\ell}$ we have
\begin{equation*}
    K\eta\Ge 10^4(\ell+1)\log_2(2q).
\end{equation*}
\end{definition}

A shear adding the first array on vectors forces a dual change on covectors. To arrange a second shear adding the other array, we use a copy of the input frame. The difference map on the two primal copies kills the diagonal, so we can have both additions without their product appearing in the group law. We write $H^\pm$ for the two lists of a paired block $H$.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:flags-shifts-shears}
Let $W_0$ be a full frame of rank $b$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item With a disjoint paired copy $W_1$ and two more disjoint paired blocks $H_+,H_-$, all four mutually orthogonal, the scalar contains a copy of the additive array space
\begin{equation*}
    \cU=\Hom_E(C^+,H_+^+)
             \oplus\Hom_E(C^-,H_-^-),
\end{equation*}
for every signed $C\Le W_0$. Its element $S(A)$ acts on the two lists of $C$ by $x\mapsto x+A_\pm x$. The supported row scalars on the output blocks normalize this copy and act by the indicated row actions.
\item With $C=W_0$, take disjoint probe planes in the output blocks, each lying in just one of the two blocks and assigned a linear map from its input sign to its corresponding output sign on the plane. A single simultaneous conjugation of the rotations makes every subproduct act on the two lists of $W_0$ by adding exactly the shifts selected. The supports remain disjoint. If a submark has zero shift on each plane, it is fixed by the rotations.
\item Let $Q_*$ be a paired block whose two lists individually meet the corresponding lists of $W_0$ in zero. Given arbitrary lists of $z_\pm$ projections to $Q_*^\pm$, one can choose the blocks of part 1 and independent output vectors in $H_+^+$ and $H_-^-$ realizing these projections on the respective signs. The list vectors can be made basis vectors on separate planes when needed. Room of rank $6(1+b+\rk Q_*+z_++z_-)$ suffices for all these choices, including the helper copy.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Additive embedding.} Extend the two maps to the lists of $W_0$ by fixed linear retractions. On the two primal copies write $\omega(x,x_1)=x-x_1$, with zero action on the remaining coordinates, and put $\phi(x)=(x,x)$. Extend $A_-^\vee$ by zero off $H_-^+$. On the primal ambient space take
\begin{equation*}
    S(A)=1+A_+\omega-\phi A_-^\vee.
\end{equation*}
In the order $W_0,W_1,H_+,H_-$ its primal matrix, omitting the identity on the remaining axes, is
\begin{equation*}
       \begin{pmatrix}
          1&0&0&-A_-^\vee\\
          0&1&0&-A_-^\vee\\
          A_+&-A_+&1&0\\
          0&0&0&1
       \end{pmatrix}.
\end{equation*}
Here $A_-^\vee$ uses the paired identifications with the double dual. Write $N_A=S(A)-1$. For every $A,B$ we have $N_A N_B=0$, because $\omega\phi=0$ and the input and output blocks are separated. The two copies are used precisely to make the cross term $A_+\omega\phi B_-^\vee$ vanish. Hence $S(A)S(B)=S(A+B)$ and each matrix is unipotent of determinant one.
Since $S(A)^{-1}=1-N_A$, the dual action is $1-\omega^\vee A_+^\vee +A_-\phi^\vee$. The formulas restrict on the original $W_0$ lists to the stated shifts, so the map is injective. Both $H_+^+$ and $H_-^-$ are fixed pointwise in their respective actions. Conjugating by the output scalars gives exactly the natural and dual row changes.

\textup{(2)}\enspace \emph{Rotations.} On the input list of one sign the conjugate of a rotation supported on the corresponding output block acts by
\begin{equation*}
    S(A)^{-1}\tau S(A)x=x+(\tau-1)A_\pm x ,
\end{equation*}
because $S(A)^{-1}$ fixes the added output. Here $\tau$ uses the action of that sign. It acts trivially on the other output block. To obtain a desired addition to one plane, take the corresponding projection of $A_\pm$ to be the desired map followed by the inverse of $\tau-1$ on that plane. This inverse exists by Definition~\ref{def:flags-promotion-probe}. Replacing $\tau$ by a subproduct proves additivity over the selected planes. Conjugation preserves the direct paired decomposition.

\textup{(3)}\enspace \emph{Independent projections.} The projection from the paired complement of $W_0$ onto $Q_*$ is onto on each sign. Indeed a form on $Q_*^+$ corresponds to an element of $Q_*^-$. It vanishes on the projected complement just when it belongs to $W_0^-$, so it must be zero. The same argument with the signs exchanged proves the second surjectivity. This argument already works within a full completion of $W_0+Q_*$ of rank at most $2(b+\rk Q_*)$ by Lemma~\ref{lem:chart-frames-completion}.

Within this completion take lifts $u_i,\lambda_j$ of the prescribed projections off $W_0$. On fresh axes off this completion use distinct primal vectors $e_i$ and dual vectors $e_i^\vee$, and a further independent dual list $f_j^\vee$ on another fresh block. Replace the lifts by
\begin{equation*}
    u_i+e_i,\qquad
    \lambda_j-\sum_i\lambda_j(u_i)e_i^\vee+f_j^\vee.
\end{equation*}
All cross-pairings are now zero. These changes keep the projections and give two independent lists in the complement of $W_0$.

Complete the primal list to a paired block using mates. The dual list lies in its paired complement, so can be completed there. Enlarge these blocks by an additional axis per list vector if separate planes are required. The helper copy is taken in the remaining complement. The stated rank bound covers the initial completion, both sets of fresh coordinates, any enlargement and the copy.
\end{proof}
\fi

\section{Choosing the output projections}\label{sec:probes-remove-planes}
\ifoutline\else

We have to satisfy two conditions on the same pair of output blocks. We want to prescribe changes on a small set of planes simultaneously, with no advance knowledge of which planes will be used. We also want small submarks to miss many planes even after \emph{arbitrary} changes from the two blocks. The following deletion allows the original planes to have any position relative to the input. It is only the intersections with their sum that matter here. A plane on which the input has nonzero projection need not be deleted.

\begin{lemma}\label{lem:flags-shifts-remove-planes}
Given a full frame $W_0$ of rank at most $b$ and a family of disjoint probes, deleting at most $2b$ probes leaves a sum of planes meeting $W_0$ trivially on each sign.
\end{lemma}

\begin{proof}
On the intersection on one sign the family of coordinate projections to the planes is jointly injective. Select projections successively where they decrease the dimension of the common kernel. At most $b$ are needed, and their removal makes the remaining sum disjoint on that sign. Remove also the projections chosen on the other sign.
\end{proof}

We use random maps to establish existence. All expectations will concern projections on the remaining planes. The extra coordinates used to realize these projections by Lemma~\ref{lem:flags-shifts-shears} can then be chosen deterministically. In particular we will never require independence of the two actual output lists once the pairing conditions have been imposed.

\begin{lemma}\label{lem:flags-shifts-design}
Let $C$ be of size at most $b$ and choose nonnegative integers $d,a$. Put
\begin{equation*}
    N=1+b+d+a,\quad k_0=K^2N,\quad z=K k_0,\quad t=Kz.
\end{equation*}
Suppose $t$ disjoint probes are given and every $L\Le C$ with $|L|\Le\ell$ is invisible on at least $\delta t$ of them. In ambient dimension at least $100t$, there are a full completion $W_0$ of $C$, a remaining family of probes after at most $2b$ deletions, and two rank-$z$ blocks as in Lemma~\ref{lem:flags-shifts-shears} such that the following hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item On either sign the projection of its output space to the corresponding list of the sum of any $k_0$ remaining planes is surjective.
\item For every such $L$ and every array $A\in\cU$, the moved mark $S(A)L$ is invisible on at least $\delta q^{-2\ell}t/4$ remaining planes.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $W_0$ of rank at most $b$ by Lemma~\ref{lem:chart-frames-completion}, and apply Lemma~\ref{lem:flags-shifts-remove-planes}. Since $2b\Le\delta t/2$, there are still at least $\delta t/2$ invisible planes for each $L$. From each of two abstract $z$-spaces choose an independent uniform map to its list of the remaining plane sum. We bound the two failure probabilities in the same experiment.

\textup{(1)}\enspace \emph{Onto projections.} For one projection, failure means some nonzero linear form on $2k_0$ coordinates annihilates all $z$ columns. For a given nonzero form this has probability $q^{-z}$. Since $t/k_0=K^2$, the total probability on both signs is bounded by
\begin{equation*}
    2\binom{t}{k_0} q^{2k_0-z}
       \Le 2(eK^2)^{k_0} q^{(2-K)k_0}<1/4.
\end{equation*}
\textup{(2)}\enspace \emph{Invisibility.} For each small mark $L$ take all pairs of maps of its two lists into the two abstract spaces. There are at most $(\ell+1)^2q^{(b+z)\ell}$ such data including the choices of $L$, by listing bases and their images. For fixed data and on a plane already invisible on $L$, both projected maps vanish with probability at least $q^{-2\ell}$, independently from plane to plane. Indeed, if the two images have dimensions $l_+$ and $l_-$, vanishing costs $2(l_++l_-)$ scalar conditions, and $l_++l_-\Le |L|$. The mean number of successes is at least $\mu=\delta t q^{-2\ell}/2$. Using Lemma~\ref{lem:flags-covering-tails} at $\mu/2$, total failure is at most
\begin{equation*}
    (\ell+1)^2 q^{(b+z)\ell}
        \exp(-\delta q^{-2\ell}t/16)<1/4.
\end{equation*}
For each choice we used $2^{\mu/2}e^{-\mu/2}\Le e^{-\mu/8}$. The logarithm of the prefactor is at most $4z(\ell+1)\log_2(2q)$ while $\delta q^{-2\ell}t=\eta Kz$. The two bounds allow one common choice. Realize the maps as actual output projections by part 3 of Lemma~\ref{lem:flags-shifts-shears}, using at most $6(1+b+2t+2z)$ dimensions. When the two maps on $L$ are the restrictions of $A$, their simultaneous zeros at old invisible planes give the new invisibility. This counts only restrictions of the arrays to $L$. Counting all arrays instead would put a term of order $bz$ into the exponent.
\end{proof}
\fi

\section{A separating function of two arrays}\label{sec:probes-separator}
\ifoutline\else

We will separate an element from an additive subgroup by a character with values in $\mathbb Q/\Z$. We need the resulting function on the arrays to take values in $k$. There are two obstructions to doing this immediately. The original additive groups can have exponent larger than $p$, and a scalar array can have many lifts. We handle both by taking a nonzero invariant on a subgroup killed by $p$.

This step explains why the preceding lemma gives a condition at every array. The invariant produced by the argument can vanish at the zero array even when the original character separates at the identity.

\begin{lemma}\label{lem:flags-shifts-separator}
In the setting of Lemma~\ref{lem:flags-shifts-design} let $M$ have type $(r,d)$ under a finite $p$-cover $\pi:G\to\SL_E(V)$ of the ambient scalar, and let $v\in M$ be $C$-small of degree $a$. For a subset $\cB\subseteq\cU$ suppose
\begin{equation*}
    v\notin \langle gv:\pi(g)=S(A),\ A\in\cB\rangle.
\end{equation*}
There is a nonzero $k$-valued function on the \emph{whole} $\cU$ vanishing on $\cB$ which is a sum of terms
\begin{equation*}
    f_L(A_+|_{L^+},A_-|_{L^-})P_L(A),\qquad L\Le C,\quad |L|\Le\ell,
\end{equation*}
with $P_L$ of total degree at most $KN$ in the underlying prime coordinates. The choices of $L$ may repeat.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Descent to the field.} By Lemma~\ref{lem:flags-rows-characters} take a character $\lambda$ of $M$ vanishing on the displayed span and nonzero on $v$. On $\widetilde{\cU}=\pi^{-1}(S(\cU))$ the function $g\mapsto\lambda(gv)$ is nonzero and vanishes on all fibers above $\cB$.

Left translation by the kernel preserves each fiber. Thus the same vanishing holds throughout the additive span of its left translates by $P=\ker\pi$. The span is a nonzero finite abelian $p$-group. Its subgroup of elements killed by $p$ is nonzero. By the fixed-vector argument of Lemma~\ref{lem:flags-type-type-rules} it has a nonzero $P$-fixed element. This descends to a $k$-valued function on $\cU$ using the cyclic group of order $p$ in $\mathbb Q/\Z$.

\textup{(2)}\enspace \emph{The module of functions.} Let $M_v$ be the additive span of $v$ under the preimage of the two supported row scalars. Consider the image of
\begin{equation*}
    M^*\otimes_{\Z} M_v
       \longrightarrow \operatorname{Func}(\widetilde{\cU},\mathbb Q/\Z),
    \qquad \lambda_0\otimes v_0\longmapsto[g\mapsto\lambda_0(gv_0)].
\end{equation*}
Left translation by $u\in\widetilde{\cU}$ replaces $\lambda_0$ by $\lambda_0\circ u^{-1}$ and leaves $v_0$ unchanged. Conjugation by a row lift acts on both factors, since the function at $h^{-1}gh$ is $(\lambda_0\circ h^{-1})(g h v_0)$. Thus the image is stable under both operations. Inside the image the $P$-fixed elements for left translation that are killed by $p$ remain stable, since $P$ is normal. They are functions on the arrays, with conjugation inducing exactly the two scalar row actions. Indeed two lifts of a given row operation induce the same map on $\widetilde{\cU}/P$, and this quotient is the additive group $\cU$ by Lemma~\ref{lem:flags-shifts-shears}.

The first factor has type $(r,d)$ on either row scalar by Lemma~\ref{lem:flags-type-type-rules}. Each row block is off $W_0$, so $M_v$ lies in the $C$-small span and has pure degree at most $a$ on each such scalar by Lemma~\ref{lem:flags-type-Levi}. The tensor and subquotient rules give type $(r,d+a)$ separately on either row group. This argument uses the entire image of the tensor map to bound the function space. The vanishing on $\cB$ is needed only for the particular function from part 1.

\textup{(3)}\enspace \emph{Combining the two signs.} Evaluate this space of $k$-valued functions in the negative argument at any fixed array. The image is translation-stable in the positive argument and has the same type bound there, since both the positive translations and the positive row scalars leave the negative argument unchanged. By Proposition~\ref{thm:flags-arrays-presentation} it lies in the space $V_+$ spanned by terms with free positive mark of dimension at most $r+1$ and prime degree at most $KN/2$. The input dimension is $\dim C^+\Le b$, so $K_r(1+\dim C^++d+a)\Le KN/2$. Apply the same argument to the other sign to obtain $V_-$. There is enough row dimension since $z\Ge KN\Ge(d+a+1)(r+2)-1+q^{r+2}$.

If $F_\pm$ are the full function spaces of each argument, the descended function lies in
\begin{equation*}
    (V_+\otimes F_-)\cap(F_+\otimes V_-)=V_+\otimes V_- ,
\end{equation*}
by extending bases in both factors. In the resulting product basis all coefficients with either index outside the respective subspace vanish. Expanding the tensors gives exactly the asserted joint bound.
\end{proof}
\fi

\section{Testing every small submark}\label{sec:probes-plane-test}
\ifoutline\else

We can now prove the assertion about the rotations. We will force the projection of the entire mark to vanish on any of several planes by turning on one bit for each plane. An arbitrary function of a small submark might contain products of many of the bits. What counts is how many bits it \emph{ignores}. Each ignored bit saves one unit of degree for the interpolation.

\begin{proposition}\label{thm:flags-shifts-plane-test}
Let a finite $p$-cover of the scalar on $V$ act on a module $M$ of type $(r,d)$. Suppose $|C|\Le b$ and $v\in M$ is $C$-small of degree $a$. Let
\begin{equation*}
    t=K^4(1+b+d+a),\qquad \dim_E V\Ge100t.
\end{equation*}
Take $t$ disjoint probes. Suppose that for each $L\Le C$ of size at most $\ell$ at least $\delta t$ of the probes are invisible on $L$. Then for any commuting coprime lifts,
\begin{equation*}
    \prod_{j=1}^t(\widehat\tau_j-1)v=0.
\end{equation*}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Good shifts.} Use Lemma~\ref{lem:flags-shifts-design} and its notation. Call $A$ good when $S(A)C$ is invisible on at least $a+1$ retained planes. Every lift $g$ of such a shift has $gv$ small at $S(A)C$ with degree $a$ by Lemma~\ref{lem:flags-type-type-rules}. By Lemma~\ref{lem:flags-type-coprime} those $a+1$ invisible planes kill $gv$ by their product of differences. All probe lifts commute, so the full product annihilates $gv$. It suffices to show that the translates $gv$ for lifts of good shifts span $v$.

\textup{(2)}\enspace \emph{A set of planes for one argument.} If the span fails, Lemma~\ref{lem:flags-shifts-separator} gives a nonzero function $h$ vanishing at every good shift. Fix any $A$. For each small $L\Le C$, at least $\delta q^{-2\ell}t/4$ retained planes are invisible on $S(A)L$. Choose a common $k_0$-subset $J$ of retained planes with at least $a+KN+1$ such planes for each $L$.

Indeed, writing $t'$ for the number of retained planes, select each independently with probability $k_0/(2t')$. For each $L$ the expected count is at least $\eta k_0/8$, and the required threshold is at most $2KN\Le\eta k_0/32$. By Lemma~\ref{lem:flags-covering-tails} the probability of any deficiency or a total above $k_0$ is at most
\begin{equation*}
    (\ell+1)^2 q^{b\ell}e^{-\eta k_0/32}+2^{-k_0}e^{k_0/2}<1.
\end{equation*}
The two terms use the lower tail for a single submark, summed over the submarks, and the upper tail for a sum of mean $k_0/2$, respectively. Here $\eta k_0=\eta K\cdot KN$ dominates $100N(\ell+1)\log_2(2q)$. Enlarge to size $k_0$ if needed. This selection is allowed to depend on the chosen whole argument $A$.

\textup{(3)}\enspace \emph{Boolean interpolation.} By the first property of Lemma~\ref{lem:flags-shifts-design} take linear right inverses $R_\pm$ from the two lists of the sum of the planes in $J$ to the respective output blocks. Write $\operatorname{pr}_j$ for projection to the $j$th plane and $\iota_j$ for inclusion into that sum. Define $\Delta_j\in\cU$ on each input sign by
\begin{equation*}
    (\Delta_j)_\pm x=-R_\pm\iota_j\operatorname{pr}_j(S(A)x),
                  \qquad x\in C^\pm.
\end{equation*}
For $i\in J$ and bits $\epsilon_j\in\{0,1\}$ the right inverse property gives
\begin{equation*}
  \operatorname{pr}_i\Bigl(S\Bigl(A+\sum_{j\in J}\epsilon_j\Delta_j\Bigr)x\Bigr)
        =(1-\epsilon_i)\operatorname{pr}_i(S(A)x).
\end{equation*}
Here the sum is taken in the arrays, so the formula uses only the restriction $S(A)x=x+A_\pm x$ to the indicated list. Also $\Delta_j|_L=0$ whenever $j$ is invisible on $S(A)L$.

On $A+\sum_{j\in J}\epsilon_j\Delta_j$, the free part of the separator term indexed by $L$ depends on at most $k_0-(a+KN+1)$ bits. Any function of a specified set of bits has a multilinear expression in those bits, by expanding in the indicators of individual assignments. The polynomial part has degree at most $KN$ since the prime coordinates are affine in the bits. Reducing repeated bit powers, the whole function has multilinear degree at most $k_0-a-1$. When at least $a+1$ bits are on, the argument is good and the function is zero.

Write $H$ for this multilinear polynomial in the omission bits $1-\epsilon_j$. For $T\subseteq J$ with $|T|\Le k_0-a-1$, its coefficient indexed by $T$ is
\begin{equation*}
    \sum_{B\subseteq T}(-1)^{|T|-|B|}H(\mathbf1_B)=0,
\end{equation*}
since at least $a+1$ planes are canceled in each evaluation. By the degree bound these are all the possible coefficients. In particular $h(A)=0$. This holds for arbitrary $A$, contradicting the choice of $h$.
\end{proof}

The proof uses a separate cube of arguments for each $A$. The increments need not be independent. Even if several vertices give the same argument, the coefficient computation takes place on the full Boolean cube.
\fi

\section{One extra direction at a time}\label{sec:flags-avoidance}
\ifoutline\else

We turn to the situation of \citet[Appendix~R.9]{HJSub26}. In a quotient for the stabilizer of a mark $D$, we can give a different presentation of the same element for each enlargement of $D$ by one direction. The terms in that presentation avoid the new direction. The source of the presentations carries the full action. The quotient need carry only the action fixing $D$.

One way to exploit these presentations is to move the supporting frame, choosing a new direction in its remaining intersection with the original frame at each step. We will keep the frame fixed while choosing all our directions. Spanning in two dual spaces will take the place of a succession of intersection tests.

\begin{definition}\label{def:flags-avoidance-relative}
Work over $E=\F_q$, $q=p^f$, in a paired ambient space of rank $n$. Use nonnegative integer bounds $r,d,R,a$. Let $\pi:G\to\SL_E(V)$ be a finite $p$-cover, $M$ a module of type $(r,d)$, and $D\Le W$ a partial signed mark inside a full frame $W$ of rank at most $R$. Use
\begin{equation*}
    G_D=\pi^{-1}T_D,\qquad \rho:M\longrightarrow M',
\end{equation*}
with $M'$ a finite abelian $p$-group carrying a $G_D$-action and $\rho$ an equivariant additive map for $G_D$. A \emph{term at $C$}, for $C\Ge D$, is $\rho(m_C)$ for a $C$-small vector $m_C$ of degree at most $a$ in $M$ (see Definition~\ref{def:flags-type-field-type}). A \emph{presentation} is a finite sum of such terms. Repetitions of a mark are allowed. Use the constants $\ell,\delta,K$ of Definition~\ref{def:flags-shifts-invisible} at $r$, and set
\begin{equation*}
    t_0=K^4(1+2R+d+a),\qquad t_1=Kt_0.
\end{equation*}
A \emph{one-step enlargement} of $D$ is a mark $A>D$ with $|A|=|D|+1$.
\end{definition}

More generally, let $D\Le U\Le W$ and suppose $v\in M'$ is $U$-small of degree at most $a$. This handles directions outside $U$. For directions in $U$ we have to go back to the small lifts of the terms. The two cases agree in one respect. For each direction we get a product of differences annihilating $v$, all of whose factors use forms nonzero on that direction.

We write $D+Ey$ for the enlargement in the sign of $y$, leaving the opposite list unchanged. Write $W^\epsilon/D^\epsilon$ for the ordinary vector-space quotient in that sign. No pairing between the quotients is needed.

\begin{lemma}\label{lem:flags-avoidance-lower}
Suppose $n\Ge100t_0$ and $D\Le U\Le W$. Suppose $v\in M'$ is $U$-small of degree at most $a$. For each one-step $D<A\Le U$ suppose $v$ has a presentation by terms at marks $D\Le C\Le W$ with $A\not\Le C$.

There is a list of at most $32t_0$ forms $f_j$, each on one of the two spaces $W^\epsilon/D^\epsilon$, with the following property. Suppose we realize the forms by disjoint standard probes with commuting coprime lifts $\sigma_j$ in $G_D$. The scalar of $\sigma_j$ is to act on $W$ by
\begin{equation*}
    x\longmapsto x+f_j(x+D^\epsilon)u_j,
\end{equation*}
on the chosen sign $\epsilon$ of the $j$th form, fixing the opposite list pointwise. Here $u_j$ is an output direction fixed by every other probe. Then $v$ belongs to the integral span of $\sigma_Iv$ with $\sigma_I=\prod_{j\in I}\sigma_j$, over those subsets $I$ whose forms span \emph{both} duals of $W^\epsilon/D^\epsilon$, each on its own sign.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The lists.} For each sign take $8t_0$ independent uniform forms on $W^\epsilon/D^\epsilon$ and $8t_0$ more on $W^\epsilon/U^\epsilon$. Pull the latter back to the first quotient. Zero spaces may be omitted.

For each sign and $y\in W^\epsilon\setminus D^\epsilon$ use the first list if $y\in U^\epsilon$, and the second otherwise. Let $J_y$ be the first $t_0$ indices of that list whose forms are nonzero on $y$. Require that they exist and that every subspace of the relevant quotient of dimension at most $\ell$ not containing the class of $y$ is killed by at least $\delta t_0$ of these forms.

For fixed $y$, a trial succeeds when the form does not vanish on $y$. Each trial succeeds with probability at least $1/2$. Conditional on the pattern of successes the selected forms are independent and uniform subject to being nonzero there. Each kills a given such subspace with probability at least $q^{-\ell}$, since the value at $y$ can be prescribed independently. Listing $\ell$ spanning vectors with padding gives at most $q^{R\ell}$ subspaces. By Lemma~\ref{lem:flags-covering-tails} the total probability of failure is at most
\begin{equation*}
    2q^R\bigl(2^{t_0}e^{-2t_0}+
       q^{R\ell}2^{\delta t_0}e^{-t_0q^{-\ell}/2}\bigr)<1.
\end{equation*}
The first term counts a shortfall from a mean of at least $4t_0$. The second counts a shortfall among the selected forms from a conditional mean of at least $t_0 q^{-\ell}$. Here $\delta\Le q^{-\ell}/16$ and $t_0q^{-\ell}\Ge 10^4(1+R)(\ell+1)\log_2(2q)$.

\textup{(2)}\enspace \emph{Identities.} We claim
\begin{equation}\label{eq:direction-test}
    \prod_{j\in J_y}(\sigma_j-1)v=0,
\end{equation}
for every $y$. In the second list all these probes fix $U$ pointwise, so their supports are off $U$. Use Lemma~\ref{lem:flags-type-coprime} in the target, since $t_0>a$.

In the first list take the presentation avoiding $A=D+Ey$ on this sign. For each term at $C$, the image of $C^\epsilon$ in the quotient misses the class of $y$, since $D\Le C$. For each $L\Le C$ of size at most $\ell$, at least $\delta t_0$ of the selected forms therefore kill its list on that sign. Their probes fix $L$ pointwise because the opposite list is fixed in all cases. Apply Proposition~\ref{thm:flags-shifts-plane-test} with $b=2R$ to each lift $m_C$ in $M$. The product lies in $\Z[G_D]$, so we may project the resulting equalities by $\rho$ and sum. The shifts internal to the plane test have already served their purpose in $M$.

\textup{(3)}\enspace \emph{Expansion.} Start with $I$ empty. If its forms fail to span a quotient dual, there is a $y$ as above killed by all its forms on that sign. Then $I\cap J_y=\varnothing$. Multiplying \eqref{eq:direction-test} by $\sigma_I$ gives
\begin{equation}\label{eq:direction-expansion}
    \sigma_Iv=\sum_{\varnothing\ne J\subseteq J_y}
          (-1)^{|J|+1}\sigma_{I\cup J}v.
\end{equation}
In each term the dimension of the span on the chosen sign increases. Indeed each newly added form is nonzero on $y$, whereas the previous ones on this sign all vanish there. The other span cannot decrease. Thus at most $|W|-|D|$ expansions occur on each branch. No division in the target is required.
\end{proof}

Here is a small instance of the last calculation, abstracting from the sizes needed to obtain the identities. Take one quotient $\F_2^2$ and let the other be zero. Use the coordinate forms $\alpha,\beta$ and their sum, indexed by $1,2,3$. Suppose we have the three identities \eqref{eq:direction-test} for the sets
\begin{equation*}
  J_{e_1}=\{1,3\},\qquad J_{e_2}=\{2,3\},\qquad
  J_{e_1+e_2}=\{1,2\}.
\end{equation*}
Suppress braces and commas for the subscripts of subproducts. The first use of \eqref{eq:direction-expansion} gives $v=\sigma_1v+\sigma_3v-\sigma_{13}v$. Use $J_{e_2}$ in the first term and $J_{e_1+e_2}$ in the second. This gives
\begin{equation*}
       v=\sigma_{12}v+\sigma_{13}v+\sigma_{23}v-2\sigma_{123}v .
\end{equation*}
The coefficient $-2$ is an integer multiplier even when the field has characteristic two. The target group need not have exponent two.

For a geometric interpretation, take the auxiliary output vectors independent modulo $W$ in each sign, using separate planes off $W$. The two input copies and those planes fit since $2R+64t_0\Le n$. Use part 2 of Lemma~\ref{lem:flags-shifts-shears}. For a spanning $I$ we have
\begin{equation*}
                    \pi(\sigma_I)W\cap W=D .
\end{equation*}
Indeed, if the moved vector lies in $W$, all its selected forms must vanish on the original vector. Thus if we apply the expansion to one fixed presentation of $v$ at marks between $D$ and $W$, every moved term has a mark meeting $W$ in exactly $D$. The degree bound will follow by a different choice of the same outputs.
\fi

\section{Testing the full stabilizer span}\label{sec:probes-promote}
\ifoutline\else

There are now two families of probes. An original family tests the degree. An auxiliary family realizes the forms of Lemma~\ref{lem:flags-avoidance-lower}. It will move supports so that the original probes can be used in Proposition~\ref{thm:flags-shifts-plane-test}. The auxiliary probes must commute with one another in the cover. A member of this family can fail to commute with an original probe, even in the scalar.

We first choose the projections of the auxiliary output vectors onto the original planes. The expansion lemma tells us which subsets of the auxiliary probes will matter. We can therefore choose projections for all the required subproducts before forming any of their coefficients.

\begin{lemma}\label{lem:flags-avoidance-promote}
Assume the hypotheses of Lemma~\ref{lem:flags-avoidance-lower} and $n\Ge100t_1$. Then $v$ is $D$-small of degree at most $t_1+2R-1$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Output projections.} If $U=D$, the given degree suffices. We may thus suppose $D<U$. At least one presentation is available, since there is an enlargement of $D$ by one direction inside $U$.

Set $m=t_1+2R$ and take any $m$ disjoint probes fixing $D$ with commuting coprime lifts in $G_D$. By Lemma~\ref{lem:flags-shifts-remove-planes} retain $t_1$ planes whose sum $Q_*$ meets $W$ in zero on both signs.

For the forms of Lemma~\ref{lem:flags-avoidance-lower} prescribe the projection of each $u_j$ on each retained plane independently and uniformly on its sign. Realize these choices by Lemma~\ref{lem:flags-shifts-shears}, parts 2 and 3, with $W$ as input. Use one separate plane per output vector, then a single conjugation of all the auxiliary rotations. This fits since
\begin{equation*}
    6(1+R+2t_1+32t_0)\Le 100t_1.
\end{equation*}
The output vectors lie on the chosen output lists fixed by the conjugating shear, so each is fixed by the other auxiliary rotations. The conjugated probes fix $D$. Choose their commuting coprime lifts by Lemma~\ref{lem:flags-type-coprime}.

\textup{(2)}\enspace \emph{One choice for all subsets.} For any spanning $I$, the action on each list of $W$ adds
\begin{equation*}
    x\longmapsto
    \sum_{j\in I\text{ on sign }\epsilon} f_j(x+D^\epsilon)u_j.
\end{equation*}
On each retained plane the projection of this addition is a uniform map from $W^\epsilon/D^\epsilon$ to that plane's list. To see this, select a basis of the dual from the forms of $I$ on that sign. Condition on the projections for all the remaining forms. The two coordinates of each still random output give precisely the two coefficients for its basis form, independently and uniformly. The two signs and different planes use independent projections. For $L\Le W$ of size at most $\ell$, canceling its old projection is consistent on $L\cap D$ because the retained probes fix $D$. On each sign we need to prescribe only the values on the image of $L^\epsilon$ in $W^\epsilon/D^\epsilon$. The two prescriptions together cost at most $2|L|$ coordinates. Thus the probability that a given retained probe is invisible on $\pi(\sigma_I)L$ is at least $q^{-2\ell}$.

By Lemma~\ref{lem:flags-covering-tails} the chance that some spanning $I$ and such an $L$ give fewer than $\delta t_1$ successes is at most
\begin{equation*}
    2^{32t_0}(\ell+1)^2 q^{2R\ell}2^{\delta t_1}
             e^{-t_1q^{-2\ell}/2}<1.
\end{equation*}
Indeed $t_1q^{-2\ell}=Kq^{-2\ell}t_0$ dominates $10^4t_0(\ell+1)\log_2(2q)$. Fix one successful choice of projections, realization and lifts.

\textup{(3)}\enspace \emph{Using the two actions.} Fix any one of these presentations of $v$ for use with every spanning set. For each term at $C$ the vector $\sigma_I m_C$ is small at $\pi(\sigma_I)C$ of degree at most $a$ by Lemma~\ref{lem:flags-type-type-rules}. Each of its small submarks is the image of some $L\Le C$ from part 2. Apply Proposition~\ref{thm:flags-shifts-plane-test} in $M$ with the larger bound
\begin{equation*}
    b=K(1+2R+d+a)-1-d-a\Ge2R,
    \qquad K^4(1+b+d+a)=t_1.
\end{equation*}
Let $P$ be the product of differences of the retained original lifts, viewed in $\Z[G_D]$. For each spanning $I$, equivariance under $G_D$ gives
\begin{equation*}
    P\sigma_Iv=\sum_C\rho(P\sigma_I m_C)=0.
\end{equation*}
Thus $Pv=0$ by Lemma~\ref{lem:flags-avoidance-lower}. The omitted original factors commute with $P$, so the full product kills $v$. No commuting of original with auxiliary lifts is used.

\textup{(4)}\enspace \emph{The whole span.} Take the original family off a minimum completion of $D$, of rank at most $R$ by Lemma~\ref{lem:chart-frames-completion} inside $W$. There is room since $n-R\Ge2m$. The argument works also on conjugating the original lifts by $g^{-1}$ for any $g\in G_D$. Indeed, these new probes still fix $D$. Neither membership in a fixed complementary block nor the previous choice of auxiliary outputs is required in parts 1--3. If $P_0$ is the full original product, this gives
\begin{equation*}
       (g^{-1}P_0g)v=0,\qquad P_0(gv)=0.
\end{equation*}
Thus one fixed product annihilates the full $G_D$-span of $v$.

Use Lemma~\ref{lem:flags-promotion-rotation-degree} on this span under the preimage of the supported complementary scalar. Its pure degree is at most $m-1$. By Lemma~\ref{lem:flags-type-Levi} and Lemma~\ref{lem:flags-type-type-rules} this tests pure degree for the full $G_D$-action.
\end{proof}

The main case has $U=W$. Here one presentation in $W$ makes the original smallness condition automatic. For $D=W$ we have to impose a condition, since there are no avoidance tests at all.

\begin{proposition}\label{thm:flags-avoidance-avoidance}
In the setting of Definition~\ref{def:flags-avoidance-relative} let $v\in M'$. In case $D=W$ assume $v$ is $W$-small of degree at most $a$. For every one-step $D<A\Le W$ suppose $v$ has a presentation by terms at $C$ with
\begin{equation*}
    D\Le C\Le W,\qquad A\not\Le C.
\end{equation*}
There is an absolute $C_0$ such that whenever $n\Ge D_*$, the element $v$ is $D$-small of degree at most $D_*$, where
\begin{equation*}
    D_*=(C_0q)^{C_0(r+1)}(1+R+d+a).
\end{equation*}
The bound applies also to the sum of the spans of all such elements for fixed $D$ and varying $W$ of the prescribed rank bound, as a bound on pure degree under $G_D$.
\end{proposition}

\begin{proof}
The case $D=W$ uses the given degree. If $D<W$, a one-step enlargement inside $W$ exists, so at least one presentation is available. In that presentation each $m_C$ is $W$-small of degree at most $a$ by Lemma~\ref{lem:flags-type-type-rules}, since $C\Le W$. The sum of the projected terms is $W$-small with the same bound by equivariance and the sum and quotient rules. Take $U=W$ in Lemma~\ref{lem:flags-avoidance-promote}. One absolute $C_0$ makes $D_*$ dominate $100t_1$ and $a$, since
\begin{equation*}
    t_1=K^5(1+2R+d+a).
\end{equation*}
The resulting degree is at most $D_*$. Finite sums of these spans have the same type by Lemma~\ref{lem:flags-type-type-rules}, and all groups are finite.
\end{proof}

For instance, a single presentation at marks $D\Le C\Le W$ satisfying $C\cap U=D$ can serve for every one-step enlargement inside $U$ in Lemma~\ref{lem:flags-avoidance-promote}, provided $v$ is $U$-small as there. In the application to flags we will instead have $U=W$ and the presentations will come from different representatives of a cohomology class. All changes of representatives will be made before applying the plane test. No choice of representative compatible with a larger group is needed.
\fi
\space%
\fi

\ifnum\LastChapter>46
\chapter{The support of a row modulo translations}\label{ch:coinvariants}
\ifoutline\else
Consider a vector space $V$ over $\F_2$ with the group of translations $P=V$ and the scalar $S=\SL(V)$. Denote the basis of the permutation module $\F_2[V]$ on $V$ by $(e_y)_{y\in V}$. Take the row group
\begin{equation*}
        D=\Bigl\{\sum_{y\in V}a_y e_y:\sum_{y\in V}a_y=0\Bigr\}.
\end{equation*}
In the coinvariants $D_P$ the class of $e_{x+y}-e_x$ is the class of $e_y-e_0$. Thus $y\mapsto[e_y-e_0]$ is additive and gives an $S$-isomorphism $V\simeq D_P$. Indeed the differences generate, and sending a row to $\sum_y a_y y$ gives an inverse. The zero sum of its coefficients makes this last vector invariant under a translation of the row.

In particular the product of the differences of two disjoint cycles kills $D_P$. It need not kill $D$. In high dimension even a long product can survive on $D$, as we will see at the end of the chapter. This distinction will govern the two proofs that follow.

In the first we pass to coinvariants under the kernel of a cover of a scalar. A translation can then be applied to an entire row at once. The number of its entries can be large. We will use a condition on common fixing groups to bound the number of directions occupied by the entries. In the second proof we pass instead to the quotient by rows supported on specified stars. A hypothesis on joint stabilizers will allow us to use the coinvariant estimate on each of several projections of the original row group.
\fi

\section{Kernel orbits and row support}\label{sec:flags-private}
\ifoutline\else

We follow the two width arguments of \citet[Appendix~V]{HJSub26}. We give explicit recursions, using the two-sign deletion of Chapter~\ref{ch:names} for the alignment step. To estimate the number of shear differences used in the first argument, we will count the occurrences on each basis direction over the entire calculation with the columns.

Work in a finite $p$-cover $\pi:G\to S=\SL_E(V)$ with kernel $P$, where $E=\F_q$, $q=p^f$, $k=\F_p$ and $n=\dim_E V$. We use the width in Definition~\ref{def:flags-cycles-width}. In particular a test uses a single simultaneous lift of all the cycles. All scalar subgroups below are supported groups in the field chart. For stationary counts we use $n\Ge n_*$, and we take a new stationary count only on a supported scalar of dimension at least $n_*$. Our dimension floor $D_0$ includes this absolute bound from Section~\ref{sec:flags-names}.

\begin{definition}\label{def:flags-private-stationary}
Let $I$ be a finite $G$-set with finite abelian $p$-groups $R_y$ at its positions $y$, transported by compatible isomorphisms. We say the positions are \emph{stationary with count at most $m$} when, at every $y$,
\begin{itemize}[leftmargin=1.8em]
\item $\pi(G_y)=S$, so $Gy=Py$,
\item the actual relative elementary grades from $P$ to $P_y=P\cap G_y$ are thin, of total moving multiplicity at most $m$, and
\item $(G_y)^\infty$ acts on $R_y$ through a thin action of $S$.
\end{itemize}
The count of $y$ is its moving multiplicity. The first condition makes each kernel orbit invariant. It allows individual positions to move. For instance, on the points of the affine action of $V\rtimes S$ on $V$, translations alone act transitively. Each point stabilizer covers $S$, and the relative series for the translations has one moving grade, of multiplicity one.
\end{definition}

The first condition below is a support restriction. For example, if $D$ is the diagonal in $R\oplus R$ for a nonzero group $R$, requiring support on the first position leaves only zero. Projecting onto the first position gives all of $R$. In the induction we often restrict support, project and restrict support again.

\begin{definition}\label{def:flags-private-heredity}
For a transported subgroup $D\Le\bigoplus_{y\in I}R_y$ use
\begin{equation*}
    D[Z]=\{d\in D:d_y=0\text{ for }y\notin Z\}.
\end{equation*}
Write $\operatorname{pr}_X$ for coordinate projection and identify a group supported in $X$ with its restriction there.

Use integers $a\Ge 1$, $D_0\Ge n_*$ and the following \emph{hereditary support bound}, a consequence of the row condition. Take any full paired block $B$ of dimension at least $D_0$, any subgroup $H\Le G$ mapping onto precisely its supported scalar, and any $H$-invariant subset $Z\subseteq I$.
Then $D[Z]$ is generated by rows whose occupied positions are all fixed by one actual perfect subgroup of $H$ covering the scalar on $B$ off a full paired frame of rank at most $a/2$ in $B$. The frame and subgroup can depend on the row.

Thus $a$ bounds the \emph{signed size} of the omitted axes. For paired allowance $a_{\mathrm{pair}}$ in Definition~\ref{def:flags-rows-row-condition} it suffices to take $a=\max(1,2a_{\mathrm{pair}})$. Here we only need the fixing assertion for occupied positions, with no condition on the values there.
Whenever the remaining dimension is at least two, the fixed spaces of that complementary scalar on $B$ and its paired dual are precisely the two omitted lists. Any equivariant signed vector readings of the occupied positions in those spaces therefore lie together on lists of total dimension at most $a$.
This applies also to a family of readings indexed by labels fixed by $H$. The floor always refers to $\dim B$.
\end{definition}

\begin{lemma}\label{lem:flags-private-projection}
For $Z'\subseteq X\subseteq Z$ one has
\begin{equation}\label{eq:projection-support}
    \bigl(\operatorname{pr}_X D[Z]\bigr)[Z']
        =\operatorname{pr}_{Z'} D[(Z\setminus X)\cup Z'].
\end{equation}
For invariant sets, hereditary support passes to the supported and projected rows for all further subgroups of the acting group, with the same bounds. This applies to the outputs of allowed fixed-index operations when the original row condition holds.
\end{lemma}

\begin{proof}
A lift of an element on the left must be zero on $X\setminus Z'$ and off $Z$, precisely the zeros on the right. The entries in $Z\setminus X$ are free subject to membership in $D$. Conversely every such row projects to the required element.
For generation use these same zeros on the original row group and project each term. A subgroup fixing its occupied positions fixes those remaining after projection.
For derived groups use Lemma~\ref{lem:flags-rows-derived} to keep the constraints on the original copies, imposing output zeros by local inverse images.
\end{proof}

Thus enforcing zeros after projection calls for a lift with the prescribed zeros and no other new constraints. The ability to use all original coordinates outside the projection will matter each time we apply induction.
\fi

\section{The first moving coordinate}\label{sec:coinvariants-stationary-restriction}
\ifoutline\else

We need a reading of the positions whose fibers have lower count. We also need this decrease after fixing just one block of the reading. We start with the condition under which a position remains stationary when the group changes.

\begin{lemma}\label{lem:flags-private-stationary-restriction}
Let $H\Le G$ have image $\pi(H)=S'$, a supported scalar in the stable range. If a stationary position $y$ still has $\pi(H_y)=\pi(H)$, it satisfies the other stationary bounds for $H$ with no increase of its count. In particular this applies to all positions for $H=G^\infty$ at the same scalar. At count zero $G^\infty$ fixes the position.
\end{lemma}

\begin{proof}
Intersect a relative elementary series between $P$ and $P_y$ with $H\cap P$. Each grade injects into its old grade and the endpoint is $H\cap P_y$. The actions are those of $H_y$ on the actual sections.
Each signed old constituent restricts to one signed constituent and fixed coordinates. By the equivariant refinement and inheritance of Lemmas~\ref{lem:chart-orbits-refinement} and~\ref{lem:chart-orbits-inheritance}, the same count bound and thinness hold for the intrinsic series.
On coefficients use $(H_y)^\infty\Le(G_y)^\infty$. For $H=G^\infty$ one has $(G_y)^\infty\Le H_y$, which already covers $S$. To check the final assertion, take $H=G^\infty$, which is perfect. For a position of count zero, part 3 of Lemma~\ref{lem:flags-names-cut} applied inside $H$ gives $(H_y)^\infty=H$.
\end{proof}

\begin{lemma}\label{lem:flags-private-fiber}
Suppose $F$ is perfect over $S$ and $Y$ is one stationary $F$-orbit of positive count $j$. For some $\epsilon\in\{+,-\}$ there is a reading $w:Y\to V^\epsilon$ with full image and a cocycle $\lambda$ such that
\begin{equation*}
    w(gy)=\pi(g)w(y)+\lambda(g).
\end{equation*}
Write $P_F=\ker(\pi|_F)$, $F^0=\{g\in F:\lambda(g)=0\}$ and $P^0=P_F\cap F^0$. Then $F^0$ covers $S$, its kernel is transitive on the fibers of $w$, and the following stronger statement holds on every fiber.

For a supported scalar $S_B$ in the stable range fixing $w(y)$, use $J=F^0\cap\pi^{-1}S_B$. Then $J_y$ covers $S_B$, and at $y$ the stationary count for $J$ is at most $j-1$.
\end{lemma}

\begin{proof}
At $y_0\in Y$ take a nonzero name as in part 3 of Lemma~\ref{lem:flags-names-cut}. Change the origin to make its cocycle $\lambda$ zero on $F_{y_0}$. We can now put $w(gy_0)=\lambda(g)$, and the cocycle identity gives the required equivariance. The kernel translations fill $V^\epsilon$ by Lemma~\ref{lem:flags-names-translations}.
Every element of $P_F$ taking one point to another with the same reading has translation zero. Conversely, elements of $P^0$ preserve each reading. This proves the fiber assertion since $Y=P_F y_0$. Also $F_{y_0}\Le F^0$ covers $S$.
For $s\in S_B$ choose a lift fixing $y$ by its original stationarity. Its displacement is $w(y)-s w(y)=0$, so this very lift belongs to $J_y$.

In the relative series from $P_F$ to $(P_F)_y$ insert $P^0$. It contains $(P_F)_y$, and $P_F/P^0$ is the one signed additive space by the actual translation action.
Restricted to $S_B$ the signed space consists of a single signed space on the block and fixed coordinates off it. It therefore still contributes exactly one moving constituent. The remaining grades have the count claimed by Lemma~\ref{lem:chart-orbits-refinement}, since $P^0$ is precisely the kernel for $J$ and the point stabilizer on it is $(P_F)_y$.
The coefficient action inherits thinness by Lemma~\ref{lem:flags-private-stationary-restriction}.
\end{proof}

The count by itself gives a bound in permutation columns. This will be enough for one of the two cases of the width test. There is no support assumption in the next lemma.

\begin{lemma}\label{lem:flags-private-permutation}
For stationary count at most $j$, the full coefficient sum and all invariant subquotients have type $(j+1,0)$.
\end{lemma}

\begin{proof}
Induct on $j$. By Lemma~\ref{lem:flags-type-type-rules} we may test on $F=G^\infty$ with its actual kernel and separate its invariant orbits.
At count zero $F$ fixes the positions, so for each such $y$ we have $F=(G_y)^\infty$. The coefficients are thin, costing at most one column by Lemma~\ref{lem:flags-type-type-rules}. Otherwise use Lemma~\ref{lem:flags-private-fiber} at a positive-count orbit.
On its zero fiber the $F^0$-action is stationary with count at most $j-1$. By induction its entire coefficient sum has type $(j,0)$. The full orbit sum is induced from it along the cosets $F/F^0$. Indeed those cosets index the fibers, and the map $g\otimes z\mapsto gz$ identifies the induced module with this direct sum. On the cosets we have precisely the affine action on $V^\epsilon$ just exhibited.
This adds at most one column by Lemma~\ref{lem:flags-type-affine-induction}. Taking invariant subquotients preserves the bound.
\end{proof}
\fi

\section{Putting a mark in a prescribed basis}\label{sec:coinvariants-alignment}
\ifoutline\else

We next give an application of width to generation. We know a width bound only after dividing by kernel differences. The generating subgroups we will find are in the original module. The application to pairs later in this chapter uses this distinction.

The argument of \citet[Appendix~V.2]{HJSub26} clears one sign at a time, using conjugation on endomorphisms. For subgroups increasing with the mark their argument uses at most $a+4d$ axes when the required spare axes are available. Here $a$ bounds the size of the mark and $d$ bounds the width of the coinvariants. We will use cycles directly on both signs to get $a+d$ axes. The new basis in which they are cycles need have no relation to the basis of the desired conclusion.

\begin{lemma}\label{lem:flags-private-alignment}
Suppose $M$ is a finite abelian $p$-group with $G$-action and $M_P$ has width at most $d$. To each signed mark $A$ of size at most $a$ attach a subgroup $M_A\Le M$ equivariantly, using the scalar action on marks. Suppose $M=\sum_A M_A$. If
\begin{equation*}
    n\Ge a+c_p(d+1),\qquad
    c_p=\begin{cases}3 & p\ne3,\\5 & p=3\end{cases},
\end{equation*}
then in every chosen paired basis, $M$ is generated by the $M_A$ whose marks are contained in coordinate frames of rank at most $a+d$. This applies, for example, to the images of rows supported where a transported family of signed readings lies in $A$.
\end{lemma}

\begin{proof}
Call an axis occupied by $A$ if at least one of the two lists uses it. Work first on coinvariants. Suppose more than $a+d$ axes are occupied. Among them choose pivot axes giving an injective projection of $A^+$, and do the same for $A^-$. The union has size at most $a$. Enlarge it to $a$ occupied axes and write $J$ for their block. Choose $d+1$ other occupied axes.

Apply Lemma~\ref{lem:flags-cycles-controlled-shears} with pivot block $J$ and the $d+1$ selected axes in its coordinate complement. Let $t_i$ be the resulting cycles. For the class $\bar x$ of $x\in M_A$ in $M_P$ the product of the $d+1$ differences vanishes. Expanding the product gives
\begin{equation*}
    \bar x=\sum_{\varnothing\ne L\subseteq\{1,\ldots,d+1\}}
       (-1)^{|L|+1}\Bigl(\prod_{i\in L} t_i\Bigr)\bar x.
\end{equation*}
By equivariance each term comes from the subgroup of the corresponding moved mark. That mark has strictly fewer occupied axes. The selected coordinates in $L$ vanish on both signs and every axis of $J$ was already occupied. Induct on the number of occupied axes, choosing the pivot block anew if necessary. The sum of the resulting subgroups in $M$ is $P$-invariant because $P$ fixes every mark.
It generates before taking coinvariants by Lemma~\ref{lem:flags-cycles-coinvariants}.
\end{proof}

The kernel argument in this proof does not assert that an element of $M$ equals a particular sum of translates lifting a relation in $M_P$. The relation shows that the chosen sum of subgroups maps onto $M_P$. The quotient of $M$ by this sum then has zero coinvariants, which suffices. Also, the assignment $A\mapsto M_A$ was not required to preserve inclusions.
\fi

\section{Two tests for products of shears}\label{sec:coinvariants-matrix-packet}
\ifoutline\else

For a product of differences of commuting shears we keep a list of factors, retaining repetitions. A factor with row $u$ and column $\lambda$ comes from the map $1+u\lambda$. The first test uses a sufficiently large subspace of columns on which every line occurs many times. In the second test some of the columns will all have restrictions in a single line, possibly zero, on the readings of a generator. We first deal with the former case.

\begin{lemma}\label{lem:flags-private-matrix-packet}
Let $M$ be a finite-dimensional $k$-space with an $S$-action of type $(j+1,0)$, with $j\Ge0$. Put $s=2j+4$, $h=s(q-1)$. Let $U\Le V$ have dimension at least $s$ and let $A\Le V^\vee$ annihilate $U$.
In the array $U\otimes_E A$ we call $u$ the row vector and $\lambda$ the column of $u\otimes\lambda$, in the convention of Definition~\ref{def:flags-arrays-measures}. For any $s$-space $B\Le A$, consider differences of shears
\begin{equation*}
    \Delta(u,\lambda)=(1+u\lambda)-1,\qquad u\in U,\quad \lambda\in B.
\end{equation*}
A product of differences from the additive shear group $U\otimes_E A$ kills $M$ if, for each $E$-line of $B$, it includes at least $h$ displayed factors with nonzero column on that line.
\end{lemma}

\begin{proof}
On $U\otimes_E A$ all pairwise products of the linear increments are zero. The shears thus realize its additive group. Choose any complement of $U$ in $V$. The scalar on $U$ extended by identity on this complement fixes all forms in $A$ and acts by left multiplication on this array.
For the representation $\rho$ of $S$ on $M$, take the span of the $k$-valued functions
\begin{equation*}
    X\longmapsto \phi\bigl(\rho(1+X)m\bigr),\qquad
          \phi\in\Hom_k(M,k),\quad m\in M.
\end{equation*}
Translation by $Y$ evaluates a function at $X-Y$, so it replaces $m$ by $\rho(1-Y)m$ since $XY=0$. The row action is conjugation, making the function space a quotient of $M^\vee_k\otimes_k M$ for the supported row action. More explicitly for $g$ in this scalar we have
\begin{equation*}
   \phi\bigl(\rho(1+g^{-1}Xg)m\bigr)
       =(\phi\circ\rho(g)^{-1})\bigl(\rho(1+X)\rho(g)m\bigr).
\end{equation*}
Here $g^{-1}Xg=g^{-1}X$ as the columns vanish on $U$. The function space has type $(2j+2,0)$ by Lemma~\ref{lem:flags-type-type-rules}, which is exactly the bound $(s-2,0)$.

In the additive group algebra take $I_\ell$ generated by the differences $[u\otimes\lambda]-[0]$ for $\lambda$ on the line $\ell$ and $u\in U$. Write $\cI$ for the annihilator of the displayed function space. The two array results give
\begin{equation*}
    \prod_{\ell\in\mathbb P_E(B)} I_\ell^{\,s(q-1)}
    \ \subseteq\
    \big\langle N(U'\otimes_E B):U'\Le U,\ \dim U'=s\big\rangle_{\mathrm{ideal}}
    \ \subseteq\ \cI.
\end{equation*}
The first is part 2 of Lemma~\ref{lem:flags-arrays-norm}. The second is Lemma~\ref{lem:flags-arrays-rectangle} with one block, row space $U$, permutation bound $s-2$ and no tensor slots. The product being tested lies in the first ideal, even with additional factors. Pairing an array measure $\sum_X a_X[X]$ with a displayed function gives $\phi(\sum_X a_X\rho(1+X)m)$. Vanishing for every $\phi,m$ is exactly the required operator identity.
\end{proof}

The next lemma gives the choice between the two tests. We prove it over the integers, with an arbitrary requirement $h$ on the lines. Later we will take $h=s(q-1)$. The roles of the two vector spaces in the lemma are different. We can decompose a column in any desired basis. A row can only be rescaled. In particular the independence of the rows modulo a given space will be preserved.

\begin{lemma}\label{lem:flags-private-columns}
Let $U,A$ be $E$-spaces and let $\psi:A\to T$ be a surjective linear map with $\dim_E T=r$. In the integral group ring of the additive group $U\otimes_E A$ take the differences $\Delta(u,\lambda)=[u\otimes\lambda]-[0]$. Let $s\Ge2$, $\nu\Ge1$ and $h\Ge1$ be integers. Put
\begin{equation*}
    B(r,s,h,\nu)=r h\frac{q^s-1}{q-1}+(s-1)(\nu-1).
\end{equation*}
A product of more than $B(r,s,h,\nu)$ differences is an integral sum of translated products of the same length. Each factor retains its row up to a nonzero $E$-scalar. In each product either $\nu$ factors have column images under $\psi$ spanning at most one dimension or there is an $s$-space in $A$ such that at least $h$ columns lie on each of its lines and are nonzero.
\end{lemma}

\begin{proof}
Fix a basis of $A$ consisting of lifts of a basis of $T$ and a kernel basis. We work term by term. In each term we keep a list of factors already assigned to basis directions or to requests described below. A translated product is a product multiplied by one basis letter. Every expansion uses
\begin{equation*}
    \Delta(u,\lambda+\mu)=\Delta(u,\lambda)+[u\otimes\lambda]\Delta(u,\mu).
\end{equation*}
We also have $\Delta(u,c\lambda)=\Delta(cu,\lambda)$ for $c\in E$. Omit zero summands when writing the column as a linear combination of basis vectors. If a factor itself is zero, the entire term may be discarded.

Start with $L=0$. Keep $L$ spanned by some of the fixed $r$ lifts and require $h$ retained factors on each of its lines. At dimension $i<s$, for each outside lift $\beta$ request $h$ factors on each of the $q^i$ lines through $\beta+v$ for $v\in L$. As soon as all requests of a lift are met, adjoin that lift to $L$. These are exactly the new lines in the enlargement, since each new line has a unique representative with coefficient one on $\beta$. At dimension $s$ the alternative with an entire $s$-space holds.

Otherwise, for each outside lift choose one deficient representative $\beta+v$. These representatives together with the fixed basis of $L$ and the kernel basis still form a basis of $A$. Indeed the replacements have the same images modulo $L$. Expand the next unused column in this basis, telescope, and move each nonzero scalar into the row. Each term assigns one factor either to an outside request, to an old basis direction in $L$, or to the kernel. This also works at $i=r<s$ when there are no outside requests.

Outside assignments fill one unit of deficiency each. Even without prior credit, their number is at most
\begin{equation*}
    \sum_{i=0}^{s-1} r q^i h = r h\frac{q^s-1}{q-1}.
\end{equation*}
All other assignments together use the kernel and at most $s-1$ fixed lift directions, since the bases of $L$ are nested. Group these factors by these directions, assigning the kernel factors to any one group, using one group even if there is no lift. In each group the images span at most one dimension. Thus unless the first alternative holds, these groups account for at most $(s-1)(\nu-1)$ factors over \emph{all} stages. This contradicts the length bound.
\end{proof}

For example, take $q=2$, $s=3$ and three lifts $x,y,z$. Figure~\ref{fig:column-lines} gives the requests when the first lift has been adjoined. Each line has a single nonzero vector, written in the order $x,y,z$. The requests for $y$ are for $010$ and $110$. Once filled, they allow us to adjoin $y$. The two requests for $z$ are now joined by two more. If we had already assigned a factor to $001$, it can still be used there. The proof even allows us to omit this saving from the count.

\begin{figure}[htbp]
   \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    group/.style={draw=Accent,line width=.63pt,rounded corners=2pt},
    old/.style={group,fill=Accent!10},
    request/.style={group,densely dashed,fill=white},
    labeltext/.style={anchor=west,font=\small\bfseries},
    vector/.style={inner sep=1pt,font=\small\ttfamily}]
  \foreach \x in {0,7.45}{
    \begin{scope}[shift={(\x,0)}]
      \draw[old] (-.18,2.68) rectangle (5.82,3.46);
      \node[labeltext] at (0,3.07) {In $L$};
      \node[vector] at (2.39,3.07) {100};
      \node[labeltext] at (0,1.37) {Requests};
    \end{scope}
  }
  \node at (2.82,3.98) {$L=\langle x\rangle$};
  \node at (10.27,3.98) {$L=\langle x,y\rangle$};
  \draw[request] (1.88,1.52) rectangle (4.22,2.31);
  \draw[request] (1.88,.42) rectangle (4.22,1.21);
  \node[vector] at (2.39,1.915) {010};
  \node[vector] at (3.71,1.915) {110};
  \node[vector] at (2.39,.815) {001};
  \node[vector] at (3.71,.815) {101};
  \node at (5.09,1.915) {$y+L$};
  \node at (5.09,.815) {$z+L$};
  \draw[-{Stealth[length=2mm]},draw=Accent,thick] (5.98,2.21) -- (7.09,2.21);
  \node at (6.54,2.66) {$+y$};
  \begin{scope}[shift={(7.45,0)}]
    \node[vector] at (3.71,3.07) {010};
    \node[vector] at (5.03,3.07) {110};
    \draw[request] (1.88,.42) rectangle (4.22,2.31);
    \node[vector] at (2.39,1.915) {011};
    \node[vector] at (3.71,1.915) {111};
    \node[vector] at (2.39,.815) {001};
    \node[vector] at (3.71,.815) {101};
    \node at (5.09,1.37) {$z+L$};
  \end{scope}
\end{tikzpicture}
\space%
   \caption{The requests for the next lift. Each displayed vector represents a line with a requirement of $h$ factors.}
   \label{fig:column-lines}
\end{figure}

There is a different saving that we need for the bound in the lemma. Factors assigned to $x$ while $L=\langle x\rangle$ stay on $x$ when $L$ grows to $\langle x,y\rangle$. Thus the $\nu$ required occurrences on $x$ may come from both stages together.
\fi

\section{Width on kernel coinvariants}\label{sec:coinvariants-private-width}
\ifoutline\else

In a single orbit we will attach to each generating row two pieces of data. There is its class in the coinvariants and there is the space $W$ spanned by the readings of its occupied positions. When a family of forms on the readings spans at most one dimension on $W$, the possible joint values number at most $q$. We will use one block per possible value. On each block we can lower the moving count on a suitable set of positions.

A difficulty is that we have a single row and have no right to break it into rows according to these values. Instead we will translate the whole row once and filter by increasing unions of sets. The projection formula \eqref{eq:projection-support} applies to the increments of this filtration.

We use the argument of \citet[Appendix~V.1]{HJSub26}, with two changes in the estimates. For the test on matrix coefficients we use $s=2j+4$, and we keep the independent rows obtained from the disjoint cycles throughout the expansions. In particular we will only have to introduce auxiliary forms.

\begin{proposition}\label{thm:flags-private-private-width}
Suppose $I$ is stationary of count at most $m$ and $D$ satisfies the hereditary support bound with $a,D_0$. Take the cycle length $c_p$ of Definition~\ref{def:flags-cycles-width}. Use $t=\lfloor a/2\rfloor$, $d_0=1$ and $N_0=D_0$. For $j\Ge1$ set
\begin{equation}\label{eq:coinvariant-width}
    \begin{gathered}
        s=2j+4,\qquad h=s(q-1),\qquad \nu=q(d_{j-1}+1),\qquad d_j=t+t s(q^s-1)+(s-1)(\nu-1),\\
        N_j=t+q\max\{N_{j-1},c_p(d_{j-1}+1)\}.
    \end{gathered}
\end{equation}
If $n\Ge N_m$, the scalar module $D_P$ has width at most $d_m$. No pair-stabilizer condition is required. For an absolute $c$ put $F_m=(2q(m+2))^{c(m+1)}$. Then one can take
\begin{equation*}
    d_m\Le F_m(1+a),\qquad N_m\Le F_m(1+a+D_0).
\end{equation*}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Reduction to a single actual orbit.} Induct on $j$, the count bound in the current instance. Pass to $F=G^\infty$ with kernel $P_F$. By Lemma~\ref{lem:flags-private-stationary-restriction} all positions have the same bounds there.
Since $P_F\Le P$, the group $D_{P_F}$ surjects onto $D_P$ as scalar modules. At count zero $F$ fixes the positions. The direct sum of their thin coefficients has width at most one because two disjoint differences have zero product on each natural or dual space, and fixed summands contribute zero.
Apply Lemma~\ref{lem:flags-cycles-exact} to the subquotient.

For $j\Ge1$ filter the $P_F$-coinvariants by the images of $D[Z]$ for successive unions $Z$ of $F$-orbits. At the addition of $Y$, the increment is an image of
\begin{equation*}
    \bigl(\operatorname{pr}_Y D[Z]\bigr)_{P_F}.
\end{equation*}
Indeed the projection kernel is exactly $D[Z\setminus Y]$ and the target already has trivial $P_F$-action. Heredity passes by Lemma~\ref{lem:flags-private-projection}.
A maximum over the increments suffices by Lemma~\ref{lem:flags-cycles-exact}. Rename this projected row group $D$, its support $Y$ and its coinvariants $M=D_{P_F}$. The count is constant on this orbit by conjugation. The count-zero case was handled above, so we may assume the count positive.

\textup{(2)}\enspace \emph{One common space for the readings.} Take the first moving coordinate $w$ of Lemma~\ref{lem:flags-private-fiber}, exchanging the two signs if needed, so $w$ takes values in $V$. The inverse transpose takes a coordinate cycle to the same permutation matrix, so exchanging signs does not affect the width test.
For $F^0$ the reading is linear in the sense $w(gy)=\pi(g)w(y)$. Use the hereditary support bound with this very subgroup. In each resulting row generator $z$, the occupied readings lie in one space $W\Le V$ of dimension $r\Le t$. Indeed we use only one sign of the omitted frame, and $n-t\Ge c_p\nu$ leaves at least two complementary dimensions.
Write $[z]\in M$ for its class. We will prove the difference test on these generators, using elementary coefficient layers only after an integral reduction.

\textup{(3)}\enspace \emph{A product with one-dimensional restrictions.} Take $\nu$ shears $1+u_i\lambda_i$ with $u_i$ independent modulo $W$, each $\lambda_i$ killing every $u_l$, and the restrictions $\lambda_i|_W$ spanning dimension at most one. We claim
\begin{equation}\label{eq:single-line}
    \prod_{i=1}^{\nu}\Delta(u_i,\lambda_i)[z]=0.
\end{equation}
Only the forms need to be made independent. Choose forms $\alpha_i$ vanishing on $W$ and all the rows, linearly independent modulo $\langle\lambda_l:1\Le l\Le\nu\rangle$. Indeed the joint annihilator has dimension $n-r-\nu\Ge(c_p-1)\nu\Ge2\nu$, and its image after quotienting by the indicated span has dimension at least $\nu$. Telescope each difference using $(ab-1)=(a-1)+a(b-1)$ and
\begin{equation*}
    1+u_i\lambda_i=
    \bigl(1+u_i(\lambda_i+\alpha_i)\bigr)\bigl(1-u_i\alpha_i\bigr).
\end{equation*}
All these shears commute. Move the extra multipliers to the left. In each term the selected forms are independent, kill all the rows and still span at most one dimension on $W$. Independence follows by passing to the quotient just used, where the new forms have the images of $\pm\alpha_i$. Relabel them $\lambda_i$.

Choose $\theta_i$ dual to the rows $u_i$ and zero on $W$. Such forms exist by independence of the $u_i$ modulo $W$. Evaluation on the $u_i$ shows that the $\theta_i$ are independent modulo the $\lambda_i$. Take $q$ paired blocks each of rank
\begin{equation*}
    b=\max\{N_{j-1},c_p(d_{j-1}+1)\},
\end{equation*}
with $d_{j-1}+1$ disjoint subblocks of rank $c_p$ in each, one for each assigned pair. Prescribe $\theta_i$ and $\lambda_i$ among the dual coordinates of the corresponding subblock. The number of pairs is exactly $q(d_{j-1}+1)=\nu$. Fill out the $qb$ covectors with forms killing $W$ and all rows, possible since these forms together with the $\theta_i$ span dimension $n-r\Ge qb$. Complete further to a dual basis using forms killing the rows. Indeed the annihilator of the rows has codimension $\nu$, and the $\theta_i$ already map onto its quotient in $V^\vee$. The vectors paired with the $\theta_i$ are now exactly the $u_i$, so each shear is supported in its subblock.

Name the large blocks $B_1,\ldots,B_q$. The joint projection $\varpi:W\to\bigoplus_{i=1}^q B_i$ has rank at most one, because only the prescribed forms can have nonzero restrictions to $W$. Thus $|\varpi(W)|\Le q$. Inject this set of values into the block indices, writing $i(v)$ for the block assigned to $v\in \varpi(W)$. Choose $b_0\in V$ with
\begin{equation*}
    \operatorname{pr}_{B_{i(v)}} b_0=-\operatorname{pr}_{B_{i(v)}} v
          \qquad (v\in \varpi(W)).
\end{equation*}
These equations concern disjoint coordinates. For instance, over $\F_2$ suppose the two possible joint projections are $0$ and $(v_1,v_2)$. The translation with block values $(0,-v_2)$ puts every reading in the first projection kernel or the second projection kernel, according to its original value. By Lemma~\ref{lem:flags-private-fiber} one element $g\in P_F$ has translation $b_0$ on all readings. For each $y$ occupied by $z$, the point $gy$ has reading zero on the block assigned to $\varpi(w(y))$. The class $[gz]=[z]$ is therefore represented by a single row supported in the union of the sets
\begin{equation*}
    Y_i=\{y\in Y:\operatorname{pr}_{B_i}w(y)=0\},
       \quad 1\Le i\Le q,
\end{equation*}
so we do not need the separate restrictions of this row to the $Y_i$ to be rows.

\textup{(4)}\enspace \emph{Why each block kills the corresponding increment.} Put $Z_i=Y_1\cup\cdots\cup Y_i$, $Z_0=\varnothing$. Use the images $M_i$ of $D[Z_i]$ in $M$. The full preimage of the product of the block scalars in $F^0$ preserves each set $Y_i$ and hence this filtration. The increment $M_i/M_{i-1}$ for the scalar on $B_i$ is an image of
\begin{equation*}
    \bigl(\operatorname{pr}_{Z_i\setminus Z_{i-1}} D[Z_i]\bigr)_{P^0}.
\end{equation*}
Indeed lift a projected row to $D[Z_i]$. A different lift differs by a row supported in $Z_{i-1}$ and has the same image in the increment. Moreover $P^0\Le P_F$ acts trivially on $M$. This gives the stated map. The actual subgroup here is $F^0\cap\pi^{-1}\SL(B_i)$, using the indicated paired block.
Each retained $y$ has reading fixed by this scalar. Its count drops to at most $j-1$ by Lemma~\ref{lem:flags-private-fiber}. The support bound passes inside this same subgroup by Lemma~\ref{lem:flags-private-projection}, so induction applies at $b\Ge N_{j-1}$.

Hence the product of the $d_{j-1}+1$ selected shear differences on block $B_i$ kills that increment by Lemma~\ref{lem:flags-cycles-block-ideal}.
Write $T_i$ for that product. The operators act through the scalar on $M$, so different $T_i$ commute. As $T_i M_i\subseteq M_{i-1}$ we have
\begin{equation*}
    T_1\cdots T_q [z]\in M_0=0.
\end{equation*}
The row $gz$ gave $[z]\in M_q$. Applying $T_q$ first and then proceeding in reverse order proves the one-dimensional restriction test over the whole finite abelian group.

\textup{(5)}\enspace \emph{From cycles to one shear array.} Fix $d_j+1$ disjoint coordinate cycles in any one basis. If they do not fit, the claimed width bound is automatic. Write each as a product of nontrivial elementary transvections in its own support.
For a product of transvections we use
\begin{equation*}
        t_1\cdots t_u-1
          =\sum_{l=1}^u t_1\cdots t_{l-1}(t_l-1).
\end{equation*}
Telescoping each cycle difference this way gives products of differences with one transvection per support. Move the preceding factors of each telescope to the left of all the differences, using only commutations between disjoint supports.
Thus the remaining vectors $u_i$ are independent, and every form $\lambda_i$ kills every $u_l$. All these differences commute.

The span of the rows intersects $W$ in dimension at most $r$. Put at most $r$ differences aside on the left so the remaining rows are independent modulo $W$. Let $U$ be their span and $A$ its annihilator in $V^\vee$. We have
\begin{equation*}
    \dim U\Ge d_j+1-t > t s(q^s-1)+(s-1)(\nu-1)\Ge s.
\end{equation*}
The last inequality follows from $s\Ge6$ and $\nu\Ge4$. The restriction $A\to W^\vee$ is surjective since $U\cap W=0$. Work in the single commuting shear group $U\otimes_E A$.

\textup{(6)}\enspace \emph{Filling the columns.} On a layer $p^e M/p^{e+1}M$ take the generator represented by $p^e[z]$. The layer has type $(j+1,0)$ by Lemma~\ref{lem:flags-private-permutation}. A product with $h$ factors on each line of any $s$-space of $A$ kills the layer by Lemma~\ref{lem:flags-private-matrix-packet}. Any $\nu$ factors whose columns span at most one dimension upon restriction to $W$ kill this generator by \eqref{eq:single-line}, proved in parts 3 and 4. To retain row independence we always replace a factor by a difference on the same row up to a nonzero scalar, with a possible extra multiplier.

Apply Lemma~\ref{lem:flags-private-columns} to the restriction $A\to W^\vee$, with $h=s(q-1)$. We have more factors than required since the number kept in part 5 is at least $d_j+1-t$ and
\begin{equation*}
     B(r,s,h,\nu)=r s(q^s-1)+(s-1)(\nu-1)\Le d_j-t.
\end{equation*}
This includes $r=0$, when all restrictions vanish. Every resulting row list is independent modulo $W$ because only nonzero rescaling is used. Thus one of the two tests kills each translated product. All shears in the array commute. The earlier multipliers and the differences set aside in part 5 remain on the left throughout.

\textup{(7)}\enspace \emph{The width and dimension estimates.} The original product of cycle differences kills the whole elementary layer, since the classes of the $p^e[z]$ generate it. By Lemma~\ref{lem:flags-cycles-exact} the same product kills $M$. The initial orbit filtration then completes the induction.

The coefficient of $d_{j-1}$ in $d_j$ is $O(q(j+2))$. The remaining term is at most $C(j+2)q^{2j+4}(1+a)$ for one absolute $C$. Upon expanding the recurrence, each summand uses one such additive term and at most $m$ factors bounded by $Cq(m+2)$.
The initial term is smaller. Summing at most $m+1$ terms gives the stated $F_m$ bound for $d_m$ after increasing $c$. The recurrence for $N_m$ adds at most another $m$ factors of $q$ and a sum of terms bounded by $t+c_p q(d_{j-1}+1)$, using $\max(x,y)\Le x+y$ for $x,y\Ge0$.
This gives the claimed $N_m$ estimate with one absolute $c$. At each induction step we used the count of a position for its actual new action. The size of its orbit played no role.
\end{proof}

In the recurrence \eqref{eq:coinvariant-width}, $q^s$ multiplies the bound on the dimension of a space of readings. It occurs in the additive term. The coefficient multiplying the preceding width is just $q(s-1)$. A factor $q^s$ on the preceding width at each step would have led to a quadratic sum of the values of $s$ in the exponent of $q$.
\fi

\section{Width modulo rows on the original stars}\label{sec:flags-pairs}
\ifoutline\else

We now return to the action of the full cover $G$. For each of some specified stars we kill all rows supported on that star. The estimate on coinvariants will be used on a projection away from one star at a time. At a position used to select the star there may be extra data that enter the choice. We call a position together with these data a \emph{pin}. We use the pair condition of \citet[Appendix~V.2]{HJSub26}. It concerns the actual stabilizer of a pin.

To see the role of this condition, suppose for the moment that we are only interested in the action of the pin stabilizer on our quotient. A row can be projected off the star, since the kernel is killed. For the estimate of Proposition~\ref{thm:flags-private-private-width} we need the positions of this projection to be stationary under the pin stabilizer. The coverage hypothesis below gives exactly the missing scalar surjections. The argument will require all the original pins again after a restriction.

\begin{definition}\label{def:flags-pairs-coverage}
Let $I$ be the measured set of positions. There is an equivariant surjection $x:\cX\to I$ from the set of pins. For each pin $\xi$ a star $\cB_\xi\subseteq I$ is specified, with $g\cB_\xi=\cB_{g\xi}$. For every pin $\xi$ require on the measured group
\begin{equation*}
    \pi(G_\xi)=S,\qquad
    \pi(G_\xi\cap G_y)=S\quad
          \text{for all }y\in I\setminus\cB_\xi.
\end{equation*}
A pin can retain a comparison with its maps and addresses. The group $G_\xi$ preserves $\cB_\xi$ by equivariance. The larger stabilizer $G_{x(\xi)}$ need not preserve it. Repeated stars contribute the same supported subgroup.
\end{definition}

At each recursive call the count bound decreases on the selected positions $Y$. A row can also use positions in $Z\setminus Y$, where $Z$ is the allowed set. For some of these extra positions we know only the original bound $m$ after projection. We therefore keep $d_m,N_m$ fixed throughout the induction.

\begin{proposition}\label{thm:flags-pairs-star-width}
Suppose $I$ is stationary with count at most $m$, $D\Le\bigoplus_{y\in I}R_y$ satisfies the hereditary support bound $a,D_0$, and the pins satisfy coverage. We impose no count bound on the pins in $\cX$. Use $d_m,N_m$ from Proposition~\ref{thm:flags-private-private-width}. With $c_p$ the cycle length put
\begin{equation*}
    t=\lfloor a/2\rfloor,\quad c=t+d_m,\quad W_j=1+j c,\qquad L_j=\max\{N_m,t+c_p(d_m+1)\}+j c.
\end{equation*}
When $\dim_E V\Ge L_m$, the full $G$-module
\begin{equation*}
    M=D\bigg/\sum_{\xi\in\cX}D[\cB_\xi]
\end{equation*}
has width at most $W_m$. We may take
\begin{equation*}
    W_m\Le (2q(m+2))^{O(m+1)}(1+a),\qquad
    L_m\Le (2q(m+2))^{O(m+1)}(1+a+D_0).
\end{equation*}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{A relative induction.} Use a subgroup $H\Le G$ covering precisely the current supported scalar $S_H$ of dimension at least $L_j$. Suppose $Y\subseteq Z\subseteq I$ are $H$-invariant, and require the two surjections in $H$ for all original pins over $Y$ and second positions in $Z$ outside the respective stars.
Each $y\in Y$ is stationary under $H$ by the singleton condition and Lemma~\ref{lem:flags-private-stationary-restriction}. Require the current counts only on $Y$ to be at most $j$. Positions in $Z\setminus Y$ remain available. There is no requirement on the counts of these positions in the current group $H$.

We prove the width bound $W_j$ for every $H$-equivariant quotient $Q$ of $D[Z]$ killing $D[Z\setminus Y]$ and all $D[Z\cap\cB_\xi]$ for pins over $Y$. This includes the request at $H=G$, $Y=Z=I$, $j=m$. If $Y$ is empty the quotient is zero.

\textup{(2)}\enspace \emph{Selecting one orbit.} Pass to $F=H^\infty$. For any required stabilizer in $H$, its own terminal lies in $F$ and still surjects to $S_H$ by perfection of that scalar.
Thus the surjections persist and the counts on $Y$ do not increase, by Lemma~\ref{lem:flags-private-stationary-restriction}. It suffices to test the width in $F$ by Lemma~\ref{lem:flags-cycles-exact}. Write $Y$ as a union of $F$-orbits and filter $Q$ by images of rows supported on $Z\setminus Y$ together with successive initial segments of these orbits.
At the addition of $Y_i$ let $Z_i=(Z\setminus Y)\cup\bigcup_{l\Le i}Y_l$. The increment is a quotient of $D[Z_i]$ killing $D[Z_i\setminus Y_i]$ by the preceding filtration step. It still kills $D[Z_i\cap\cB_\eta]$ for every pin $\eta$ above $Y_i$ by the original quotient condition. Thus it has the required properties with selected set $Y_i$ and allowed set $Z_i$.
A uniform bound on the increments suffices by the same lemma. Rename this orbit $Y$, its allowed set $Z$ and its quotient $Q$.

If its count is zero, $F$ fixes the selected positions and acts thinly on their values. Since the quotient kills every row missing $Y$, it is an image of $\operatorname{pr}_Y D[Z]$. It therefore has width at most one. This includes the base case $j=0$.

\textup{(3)}\enspace \emph{Using the width on coinvariants before restricting the scalar.} For positive count use Lemma~\ref{lem:flags-private-fiber} on $F$ and $Y$. Write $w$ for the resulting reading, $F^0$ for its origin stabilizer, and $P^0=\ker(\pi|_{F^0})$.
Choose $y_0$ of reading zero and an original pin $\xi$ above it. The pin stabilizer $F_\xi$ fixes $y_0$ since the map from pins to positions is equivariant. As $w(y_0)=0$, it lies in $F^0$, and it covers $S_H$. Put
\begin{equation*}
    X= Z\setminus\cB_\xi.
\end{equation*}
By the pair condition, each position in $X$ has stabilizer in $F_\xi$ covering $S_H$. These positions are stationary for $F_\xi$ with count bounded by the original $m$, by Lemma~\ref{lem:flags-private-stationary-restriction} applied directly from $G$.

Put $D_X=\operatorname{pr}_X D[Z]$. The kernel of this projection on $D[Z]$ is $D[Z\cap\cB_\xi]$, killed in $Q$. Hence $D_X$ maps onto $Q$ for the $F_\xi$-action, inducing the scalar surjection
\begin{equation}\label{eq:pin-coinvariants}
    (D_X)_{F_\xi\cap P^0}\ \longrightarrow\ Q_{P^0}.
\end{equation}
Indeed $F_\xi$ still covers the entire current scalar. Its actual kernel is $F_\xi\cap P^0$ since $F_\xi\Le F^0$. A representative $d\in D[Z]$ maps to its class in $Q_{P^0}$ independently of the choice of lift from $D_X$, and this map kills all differences under $F_\xi\cap P^0$. The source support conditions on $D_X$ lift by Lemma~\ref{lem:flags-private-projection}, leaving all entries of $D[Z]$ outside $X$ available.
Thus Proposition~\ref{thm:flags-private-private-width} gives width at most $d_m$ on $Q_{P^0}$ with no loss of scalar dimension. The two kernels used in \eqref{eq:pin-coinvariants} can differ. In particular the group $P^0$ need not preserve the chosen star. We need only the smaller kernel to act on the projection, since its differences already vanish in $Q_{P^0}$.

\textup{(4)}\enspace \emph{Aligning the selected readings.} In $F^0$, the $w$-readings transform by the current scalar. The hereditary bound on $D[Z]$ in this subgroup gives generators whose readings on $Y$ each lie in one signed mark of size at most $t$. Only one sign occurs and at least two complementary dimensions remain.
To any mark $A$ of size at most $t$ attach the image in $Q$ of the rows supported in $Z\setminus Y$ together with those points of $Y$ whose reading lies in the corresponding sign of $A$.
The resulting subgroups are equivariant under $F^0$ and generate $Q$. Use Lemma~\ref{lem:flags-private-alignment} with size bound $t$ and the basis of the proposed cycle test.
The rank requirement holds since the current dimension is at least $L_j\Ge t+c_p(d_m+1)$. It follows that $Q$ is generated by the images $Q_C$ of $D[Z_C]$ for coordinate frames $C$ with rank at most $c$, where
\begin{equation*}
    Y_C=\{y\in Y:w(y)\in C^\epsilon\},\qquad
    Z_C=(Z\setminus Y)\cup Y_C.
\end{equation*}
Here $\epsilon$ is the sign of the chosen reading. More explicitly, alignment first gives generation of $Q_{P^0}$ by these images. The sum of the subgroups $Q_C\Le Q$ is $P^0$-invariant, so Lemma~\ref{lem:flags-cycles-coinvariants} gives $Q=\sum_C Q_C$. These are subgroups of the original $Q$.

\textup{(5)}\enspace \emph{The same pins give the new pair surjections.} Put $H_C=F^0\cap\pi^{-1}S_C$, where $S_C$ is the current scalar off $C$. For a pin $\eta$ with $u=x(\eta)\in Y_C$ and $s\in S_C$, take the old lift in $F$ fixing $\eta$, or the old joint lift fixing $\eta$ and any specified $y\in Z_C\setminus\cB_\eta$.
Either lift fixes $u$ by equivariance. Its translation on $w$ is
\begin{equation*}
    w(u)-s w(u)=0.
\end{equation*}
In both cases the chosen lift belongs to $H_C$, proving the required coverage there without modifying a star. By Lemma~\ref{lem:flags-private-fiber} every retained position of $Y_C$ now has count at most $j-1$.
The kernel of $H_C$ is $P^0$. Both new sets are $H_C$-invariant. Indeed $w$ transforms linearly in $F^0$ and $S_C$ fixes the chosen axes. The quotient map $D[Z_C]\to Q_C$ kills $D[Z_C\setminus Y_C]$ since $Z_C\setminus Y_C=Z\setminus Y$ and kills the rows on each required restricted star since they were killed in $Q$. Since $L_j-c=L_{j-1}$, induction gives width $W_{j-1}$ here.

\textup{(6)}\enspace \emph{Applying one simultaneous test.} Use simultaneous lifts in $F^0$ of a family of $W_j+1$ cycles, which suffices by Lemma~\ref{lem:flags-cycles-complements}.
For each coordinate frame $C$ in the generating sum at most $c$ cycles meet $C$. All the other lifts belong to the same $H_C$, so at least $W_{j-1}+1$ of the commuting differences kill $Q_C$ in product.
Apply the omitted differences last. Their product with the others kills $Q$ by additivity, regardless of whether the omitted operators preserve the individual $Q_C$.
This proves the relative induction and hence the proposition. The growth estimates follow by substituting the bounds of Proposition~\ref{thm:flags-private-private-width} in $W_m,L_m$.
\end{proof}

We close by checking what happens if each pin stabilizer covers the scalar but the pair condition is dropped. We return to the row group in the opening example. The calculation also distinguishes the failure of coverage from a possible failure of the hereditary condition.

\begin{remark}\label{rem:flags-pairs-singletons}
Take $E=\F_2$, $G=V\rtimes\SL_E(V)$ acting on $I=V$, with $P=V$ acting by translations. Use the positions themselves as pins, each with its singleton as star. With $e_y$ denoting a formal basis vector, let
\begin{equation*}
    D=\Bigl\{\sum_{y\in V} a_y e_y:\sum_{y\in V}a_y=0,\quad a_y\in E\Bigr\}.
\end{equation*}
Each position has count one and its stabilizer covers the scalar. The stabilizer of two different points can cover only scalars fixing their nonzero difference. Every star subgroup of $D$ is zero, since a row with just one possible nonzero entry has coefficient sum zero only when that entry vanishes.

The hereditary support bound holds with $a=4$ and a fixed sufficiently large floor. Indeed $D[Z]$ is generated by $e_y-e_{y'}$ with $y,y'\in Z$. In any subgroup over the supported scalar on a block, choose a minimal lift. On the block this lift has a fixed point by Lemma~\ref{lem:flags-witness-affine-origin} with zero mark. Off the block it acts by translations, which vanish by perfection. Thus it fixes some $b\in V$. In the block, complete the projections of $y-b$ and $y'-b$ to a paired frame of rank at most two. Inside this lift take the full preimage of the remaining scalar and then its perfect terminal. It still covers the complementary scalar and fixes both points, hence both occupied positions of this generator.

For any integer $h\Ge1$ choose $h$ disjoint coordinate three-cycles $\tau_i$ in sufficiently large dimension and let $v$ be the sum of the first coordinate vectors in their respective supports. Then
\begin{equation*}
    \Bigl(\prod_{i=1}^h(\tau_i-1)\Bigr)(e_v-e_0)
     =\sum_{J\subseteq\{1,\ldots,h\}}
         e_{(\prod_{j\in J}\tau_j)v}\ne0.
\end{equation*}
The signs are all positive in characteristic two. The term $e_0$ is fixed and is killed by the first difference. The $2^h$ images of $v$ are distinct, since each selected cycle changes the nonzero coordinate on its own three axes. Thus even at count one, without pair coverage the width of the star quotient can be arbitrarily large.
\end{remark}

Thus the width-one calculation for the coinvariants at the beginning of the chapter and arbitrarily large width modulo the stars can coexist for a row group with the same support bound. In using Proposition~\ref{thm:flags-pairs-star-width} we must verify the joint stabilizer condition on the actual pins and on every position left after removing the corresponding star.
\fi
\space%
\fi

\ifnum\LastChapter>47
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{Extending local prescriptions}\label{part:locality}
\chapter{Initial lifts and the complex of placements}\label{ch:placements}
\ifoutline\else
In the affine group of $V$, let $A_z$ be the subgroup fixing the point $z$. The intersection of $A_z$ and $A_{z'}$ has scalar image the stabilizer of the vector $z'-z$. If we protect a paired axis containing this difference, then on its complement both point conditions can still be satisfied by a lift of every scalar. This is the first case of a relation we will use between the dimension of a family of affine choices and the rank needed to compare them.

We will put a perfect subgroup over each frame. More precisely, for each frame there will be a set of possible subgroups. Enlarging the frame allows us to pass to a smaller subgroup. A path comparing two choices over the same frame can go up and down in the resulting order. Our first goal is to show that paths between base vertices need only ranks zero and one. For a cycle of dimension $j$ we will obtain an integral filling result on any interval of $j+2$ consecutive ranks, with the exterior dimension specified below.

The second goal is to allow coefficients that vary from frame to frame. We will do this for the images of one equivariant map on placements. By passing to polynomial moments we can use the operators of Chapter~\ref{ch:moments}. Their comparison on a single flag will give the same rank increment in every degree. We then return to the choices of subgroups by a comparison of the two orders.
\fi

\section{Choosing the origins}\label{sec:flags-lifts}
\ifoutline\else

We use the initial lifts and simultaneous retention of \citet[Appendix~T.5--T.7]{HJSub26}. Our groups are finite. A tagged start in the construction below keeps the choices of origins and the intervening cosets. In the order on which we will compute homology, we keep only the final subgroup at each frame.

Let $\pi:K\to\SL_E(V)$ be a finite perfect $p$-cover, with $E=\F_q$ of characteristic $p$. We use the paired frames and pointwise complementary scalars $S_X$ of Chapter~\ref{ch:frames}. All ranks in a relative source are measured from its base. We require each scalar complement in use to have dimension at least $n_*$ as in Chapter~\ref{ch:names}. Further dimension requirements will be given as the number of spare axes outside a specified frame.

Recall the two operations of Definition~\ref{def:flags-names-occurrence}. On enlarging to $X$ we may take the derived terminal of the preimage of $S_X$. At a fixed frame we may impose the zero condition for a list of names and pass to the derived terminal of that stabilizer. We will call the latter operation an \emph{activation} of the list. The names on a group obtained in this way may include classes that did not come from the parent group. This accounts for the repeated rounds in the definition.

\begin{definition}\label{def:flags-lifts-start}
Fix an integer $m\Ge0$ and use the same word of $m$ consecutive rounds $(+,-)$ at every frame. Call a chain using all the indicated names at each of the $2m$ steps a \emph{universal chain}. At a full frame $X$ put $D_0=K[X]$ using ordinary restriction (see Definition~\ref{def:flags-names-occurrence}). In step $i$ with sign $\epsilon_i$ do the following.
\begin{itemize}[leftmargin=1.8em]
\item Use the entire space $N^{\epsilon_i}(D_{i-1})$ of names of that sign, with representatives chosen on a basis. Choose an origin for its joint affine reading. Let $B_i\Le D_{i-1}$ be the stabilizer of the origin and $D_i=B_i^\infty$.
\item If the list is empty take $B_i=D_i=D_{i-1}$.
\end{itemize}
The group $A=D_{2m}$ is an \emph{allowed terminal} at $X$. Vary the origins at every step, always using all names of the indicated sign on the current group. For $m=0$ the sole allowed terminal is $K[X]$.

Fix one reference chain ending in $A$. We call the elements of $D_0/A$ \emph{tagged starts}. Their successive projections are the cosets with denominators
\begin{equation*}
    D_0,\ B_1,\ D_1,\ B_2,\ D_2,\ \ldots,\ B_{2m},\ D_{2m}.
\end{equation*}
For $m=0$ there is only the starting denominator. A step from $D_{i-1}$ to $B_i$ is an affine choice. From $B_i$ to $D_i$ there is a tag with stabilizer of index a power of $p$, since $D_i$ still covers the perfect scalar and is normal in $B_i$.
The stabilizer of a final coset $gA$ is $gAg^{-1}$. Distinct cosets can give the same stabilizer when $A$ has a larger normalizer. Only the frame and this terminal will label vertices. We use the same activation construction starting in any perfect subgroup covering the indicated scalar when comparing choices.
\end{definition}

The subgroups at larger frames will always be obtained from $K$ by the original rule. If we want to work inside a particular subgroup, we restrict the resulting set of choices by containment. We will prove that all the needed comparisons survive this restriction.

\begin{definition}\label{def:flags-lifts-source}
Let $B$ be a full paired base and $H\Le K[B]$ a perfect subgroup covering $S_B$, the scalar off $B$. Suppose $H$ contains at least one allowed terminal at $B$. The \emph{relative source} $\cY(H,B)$ consists of the decorated vertices
\begin{equation*}
    x=(X,A_x),\qquad B\Le X,\qquad A_x\Le H,
\end{equation*}
where $A_x$ is an allowed terminal of the original construction at $X$. Require that the complementary scalar have stable dimension. Write
\begin{equation*}
    x\Le y \quad\Longleftrightarrow\quad X\Le Y\ \text{ and }\ A_y\Le A_x.
\end{equation*}
The group $H$ acts on frames by the scalar and on terminals by conjugation. The unrestricted source uses $B=0$, $H=K$. For a reference terminal $A$ at $B$ contained in $H$, use the tagged base starts $O=H/A$, with the projections of Definition~\ref{def:flags-lifts-start} restricted to this orbit.
Use a reference chain ending at this $A$. At an upper vertex $v$ put
\begin{equation*}
    O_v=\{o\in O:A_v\Le A_o\},
\end{equation*}
where $A_o$ is the stabilizer of $o$ in $H$. Thus $O_v$ consists of the starts fixed by $A_v$.

A \emph{cap} of height $w$ consists of all vertices of relative rank at most $w$. A \emph{strict lower link} of a vertex $v$ of relative rank $w$ consists of $x<v$ in the source. A signed partial mark on the paired complement of $B$ imposes containment of both its lists in the frame of a vertex.
\end{definition}

The two defining inclusions make incidence a partial order. We will also need strict increase of frame rank on strict incidences. This follows from the conjugacy at equal frames proved below.

\emph{The affine example.} Take $K=V\rtimes\SL_E(V)$ and $m\Ge1$. For a full frame $X$, put $W=(X^-)^\perp$, so $V=X^+\oplus W$. In the preimage $V\rtimes S_X$ the translations on $X^+$ are central. The commutators with the scalar generate the translations on $W$, since $W$ is simple with nontrivial action. Consequently
\begin{equation*}
       K[X]=W\rtimes S_X.
\end{equation*}
By Lemmas~\ref{lem:flags-names-translations} and~\ref{lem:chart-thin-signed-maps} there is one independent primal name and no dual name. We can use translation as the primal reading. After choosing its origin we have a copy of $S_X$, with no further names.

The allowed terminal at origin $a\in W$ consists of all $(a-ga,g)$ with $g\in S_X$. Its common fixed points in $V$ are exactly $a+X^+$. In particular the choices over $X$ can be indexed by all cosets of $X^+$. For $X\Le Y$ the incidence is given by
\begin{equation*}
   (X,a+X^+)\Le (Y,b+Y^+)
       \quad\Longleftrightarrow\quad a+X^+\subseteq b+Y^+.
\end{equation*}
Indeed the second group lies in the first precisely when it fixes $a$. The comparison still requires both ordinary frame inclusions, including $X^-\Le Y^-$.

With zero base and $H=K$, take $E=\F_2$ and two coordinate axes of a large paired space. Write $ij$ for $ie_1+je_2$. Figure~\ref{fig:affine-choices} shows the four starts below the vertex $v$ of this coordinate plane with origin zero, together with the upper vertices of the two coordinate directions below $v$. We write $*j$ for the coset of the first line with second coordinate $j$, and $i*$ for the coset of the second line with first coordinate $i$.
\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
    start/.style={draw=Ink,fill=white,circle,minimum size=7.4mm,inner sep=1pt},
    linechoice/.style={draw=Accent,fill=Accent!9,rounded corners=1.4pt,
      minimum width=9.5mm,minimum height=6.5mm},
    edge/.style={draw=Accent,line width=.65pt},
    plane/.style={draw=Ink,fill=Ink!8,rounded corners=1.4pt,
      minimum width=9.5mm,minimum height=6.5mm}]
   \foreach \x/\pair in {0/00,3/10,6/11,9/01}
     \node[start] (p\pair) at (\x,0) {$\pair$};
   \node[linechoice] (a) at (0,1.82) {$*0$};
   \node[linechoice] (b) at (3,1.82) {$0*$};
   \node[linechoice] (c) at (6,1.82) {$1*$};
   \node[linechoice] (d) at (9,1.82) {$*1$};
   \node[plane] (v) at (4.5,3.51) {$v$};
   \foreach \n in {a,b,c,d}{\draw[edge] (\n) -- (v);}
   \draw[edge] (p00)--(a)--(p10)--(c)--(p11)--(d)--(p01)--(b)--(p00);
   \foreach \y/\r in {0/0,1.82/1,3.51/2}
     \node[anchor=east] at (-.97,\y) {rank $\r$};
\end{tikzpicture}

    \caption{Three ranks over the coordinate subframes of a binary plane. Each line joins two incident vertices. Other full subframes of the plane are omitted.}
    \label{fig:affine-choices}
\end{figure}

The four starts admit the path $00, *0, 10, 1*, 11$ from one corner to the opposite corner. The only rank-one frames used in this path are coordinate frames. One can also go by a single noncoordinate frame whose vector line is $E(e_1+e_2)$. In either calculation the group at each intermediate upper vertex is required to lie in both of its neighboring point stabilizers.
\fi

\section{Retaining a subgroup}\label{sec:placements-synchronization}
\ifoutline\else

In a general cover we cannot describe the choices of origins by cosets of one vector subspace. We will compare different chains of choices by retaining a common subgroup. A subgroup minimal over a given scalar here means one with image exactly that scalar, minimal by inclusion among subgroups with this image. When a larger image is available we first restrict to the preimage of the given scalar.

\begin{lemma}\label{lem:flags-lifts-synchronization}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At one scalar, all universal chains from the same starting group are conjugate under its $p$-kernel. A subgroup minimal over that scalar is contained in a unique such chain of terminals. A subgroup minimal over a smaller scalar off a full paired frame can be retained in at least one chain.
\item Suppose a chain at frame $X$ and a universal chain at $Y\Ge X$ both retain a perfect subgroup $M$ covering $S_Y$, with the second starting group contained in the perfect restriction to $Y$ of the first.
At every step the second terminal lies in the perfect restriction of the corresponding first terminal. The first chain may stop earlier and may activate just a sublist of the prescribed sign at each step. Here $M$ need not be minimal.
\item At one frame a universal terminal retaining a perfect cover $M$ of the whole current scalar lies in every occurrence of rank at most $m$ from the same starting group containing $M$. At a larger frame $Y$ take any universal chain from $K[Y]$ retaining $M$ with $\pi(M)=S_Y$. Its terminal lies in all such occurrences from $K[X]$ at frames $X\Le Y$ which contain $M$ over the new scalar.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One scalar and smaller scalars.} Within a step all choices of origins are conjugate by the joint kernel translations of Lemma~\ref{lem:flags-names-translations}.
After matching that step, use the kernel of the matched terminal for the next. This matches whole chains. It also shows that conjugation by an element transporting the original scalar and the frame transports the allowed terminals, since changing bases of names and representatives simply changes the coordinates of the chosen origins.

A subgroup minimal over a perfect scalar is perfect. At each step Lemma~\ref{lem:flags-witness-affine-origin} for the relevant full frame gives fixed origins for this subgroup on all the current affine coordinates.
It belongs to the terminal of that stabilizer by perfection. If it covers the entire current scalar, the origin is unique on every moving coordinate, giving uniqueness by induction through the word.

\textup{(2)}\enspace \emph{Two chains with one retained subgroup.} At a matched pair of prefixes, restrict each old activation to the second parent and project to the new moving coordinates.
The remaining coordinates of its cocycle vanish there because they give a homomorphism from a perfect group into a fixed additive group. Each projected class belongs to the activated sign on the second parent.
Write $\lambda$ for the projected cocycle of any one old name and $a$ for its projected origin. On the second parent we may write
\begin{equation*}
    \lambda=\sum_i c_i\lambda_i+\delta_b ,
\end{equation*}
where the $\lambda_i$ represent its activated basis. On the second terminal $\lambda_i=\delta_{a_i}$ for the chosen origins $a_i$. Thus on that terminal $\lambda$ is a coboundary at $b+\sum_i c_i a_i$. Since the same $M$ fixes that origin and the prescribed projected origin $a$, the difference belongs to the space of $S_Y$-fixed vectors of a signed module on the complement of $Y$. That space is zero.
This applies even if the restricted class is zero. Thus the new terminal satisfies all the old origin conditions and belongs to their terminal by perfection. This proves the assertion inductively, including the case of the same scalar for two nested starting groups.

\textup{(3)}\enspace \emph{Many occurrences.} By Lemma~\ref{lem:flags-names-cut} a chain of cuts for an occurrence of rank at most $m$ has length at most $m$. Put the successive cuts of one occurrence into different rounds of the word, one cut at its own sign in each such round. All other old activations are empty.
The previous part compares the universal terminal to that chain, retaining the given $M$. Use the same universal terminal in the comparison for each occurrence.
At a larger frame the same reasoning uses the projected origins, equivalently Lemma~\ref{lem:flags-names-ordinary-restriction}.
\end{proof}

For a subgroup $J$ whose image contains $S_X$, write
\begin{equation*}
    J[X]=(J\cap\pi^{-1}S_X)^\infty .
\end{equation*}
This convention includes intersections $J$ which may themselves fail to be perfect. It gives a perfect subgroup with image $S_X$. If $Y\Ge X$, then $J[X][Y]=J[Y]$. Indeed every perfect subgroup in $J$ with image in $S_Y$ lies already in $J[X]$. We apply this observation repeatedly below.

\begin{proposition}\label{thm:flags-lifts-retention}
Work in $\cY(H,B)$. Let $B\Le X\Le Y$ be full frames with the stated scalar room. Write $x,y$ for vertices over $X,Y$ when needed.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Every allowed terminal at $X$ contained in $H$ belongs to $H[X]$. Such terminals exist and constitute one conjugacy orbit under the kernel of $H[X]\to S_X$. At the base they are exactly the images of the tagged starts. Inclusion at equal frames implies equality.
\item A minimal subgroup $M\Le H$ covering $S_Y$ is retained in an allowed terminal over each $X$ inside $H$. Over $Y$ there is a unique such terminal $A_Y(M)$. For each $X\Le Y$ the group $A_Y(M)$ lies in every allowed terminal at $X$ containing $M$ and in every occurrence of rank at most $m$ from $K[X]$ containing $M$.
A finite family of such requirements can therefore be imposed inside $H$ whenever the intersection of $H$ with all the prescribed subgroups has scalar image containing $S_Y$. Given a prescribed upper vertex, one can retain a minimal subgroup of it to obtain incidences with lower frames.
\item Over a full frame $X$ the source with frames containing $X$ is exactly $\cY(H[X],X)$. Above one vertex $x$ it is $\cY(A_x,X)$. If several terminals in this source have intersection $J$ with $\pi(J)\Ge S_X$, and $X$ contains all their frames, then the common upper vertices with frames containing $X$ form $\cY(J[X],X)$.
A prescribed common upper vertex with frame containing $X$ remains in that source.
\item An incident pair admits an intermediate vertex at each intermediate full frame. The group $A_x$ is transitive on its upper vertices of any one fixed rank. The normalizer of $A_y$ in $H$ maps onto the setwise stabilizer of $Y$ in $S_B$.
For $z\Le y$, the same assertion holds in $A_z$ with its own scalar, and this normalizer in $A_z$ acts transitively on intermediate vertices of each fixed rank.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{The orbit in a relative group.} First work at one frame $X$ in any perfect subgroup $H_0\Le K[X]$ over $S_X$ containing one allowed terminal $A_0$. Choose a minimal subgroup of $A_0$ over $S_X$ and retain it in a universal chain starting in $H_0$.
By Lemma~\ref{lem:flags-lifts-synchronization} its terminal lies in $A_0$. All universal terminals built inside $H_0$ are conjugate under its kernel. Thus each is contained in an original allowed terminal conjugate to $A_0$ by that kernel.
If an original terminal $A'$ lies in $H_0$, choose a minimal subgroup $M'$ of $A'$ over $S_X$ and retain it in an internal chain, meaning a universal chain in $H_0$. For its last group $D$ we have
\begin{equation*}
    M'\Le D\Le h A_0 h^{-1},\qquad h\in H_0\cap\ker\pi.
\end{equation*}
Both $A'$ and $hA_0h^{-1}$ are original terminals retaining $M'$. Their equality follows from uniqueness in the original construction.
In particular all minimal subgroups of $H_0$ over $S_X$ are retained in original allowed terminals inside $H_0$.

Now use a terminal $A_b\Le H$ at $B$. Take a minimal subgroup in $A_b[X]$ over $S_X$. Retain it in the original chain at $X$. Part 2 of Lemma~\ref{lem:flags-lifts-synchronization} puts the resulting terminal inside $A_b$ and thus in $H[X]$.
Every allowed terminal over $X$ contained in $H$ is already in $H[X]$ by perfection. This proves the orbit assertion with $H_0=H[X]$. Conjugate subgroups have equal finite order, so inclusion forces equality.
The cosets $H/A_b$ give all the required base terminals.

\textup{(2)}\enspace \emph{Both directions of retention.} Perfection puts $M$ in $H[X]$. Run an internal chain in $H[X]$ retaining it by smaller-scalar fixation. As just proved, this internal terminal lies in an original allowed terminal at $X$ inside $H[X]$.
At $Y$ use same-scalar uniqueness. For any other terminal containing $M$, comparison of the original chains at the two frames gives the required containment by Lemma~\ref{lem:flags-lifts-synchronization}.
For the occurrences use part 3 of that lemma. For the joint requirements first restrict the intersection inside $H$ to the inverse image of $S_Y$ and then choose one minimal subgroup there. If a requirement is at an upper vertex already chosen over $Y$, taking $M$ inside that vertex recovers exactly its terminal by uniqueness.

\textup{(3)}\enspace \emph{Identifying the restricted sources.} For any vertex with frame containing $X$, membership of its terminal in $H$ implies membership in $H[X]$ by perfection.
For one lower vertex replace $H$ with its terminal. In the joint case choose a minimal subgroup of $J[X]$ and use part 2 to obtain an allowed base terminal contained in the entire joint subgroup.
Perfection puts it inside $J[X]$. For any larger frame, containment of a terminal in all the lower terminals is precisely containment in $J[X]$, using again perfection. This also keeps the prescribed upper vertex.

\textup{(4)}\enspace \emph{Motion within an incidence.} For an intermediate frame between $z$ and $y$, use part 2 in the source of $A_z$ retaining a minimal subgroup of $A_y$. The resulting terminal contains $A_y$ by the comparison in that part.
For transitivity above $x$, first match the ordinary frames by the complementary scalar of $A_x$, extending bases with a determinant correction on an exterior axis.
The kernel of the lower host at the new frame then matches the terminals by part 1.

A scalar preserving $Y$ setwise normalizes its pointwise scalar $S_Y$. Lift it in $H$ and correct the transported upper terminal by the kernel of $H[Y]$, using part 1.
Conversely the fixed spaces of $S_Y$ are exactly $Y^\pm$, so a normalizer must preserve them. This proves the normalizer assertion, also in the relative source of $A_z$.

For two intermediate vertices of the same rank, first take a lift in $A_z$ of a scalar preserving $Y$ and matching their frames inside $Y$. We can prescribe an arbitrary change of basis on the paired difference between $Z$ and $Y$, correcting its determinant outside $Y$. Use the correction from part 1 inside $A_z$ at the new intermediate frame to match the intermediate terminals.
This may move $A_y$ but keeps its frame $Y$. Correct at $Y$ inside the new intermediate terminal, again by part 1. The latter correction preserves that intermediate vertex and restores $A_y$.
\end{proof}

It follows that an incidence of equal frame ranks is an equality. We can now assign the degree of a flag by counting strict rank increases. Note also that the transitivity assertion within an incidence is about the normalizer of the actual upper terminal. Correcting just the upper frame would leave a further choice over that frame.
\fi

\section{Chains on the choices at the base}\label{sec:placements-tower}
\ifoutline\else

There may be many tagged starts associated with one base vertex. They are useful because the passage from a single point to the whole set of starts is a sequence of projections with simple fibers. We need to describe these fibers after two restrictions. We first choose a host $H$. We may then require the starts to be fixed by the terminal of a specified upper vertex.

\begin{lemma}\label{lem:flags-lifts-tower}
In the sequence of projections of $O$ to its intermediate coset sets, each step is an affine step as defined in Definition~\ref{def:flags-witness-affine-step} on the full paired complement of $B$, or a stationary tag. Every perfect subgroup fixing a given lower point fixes all its stationary tags.

For $v$ an upper vertex, the projections of $O_v$ are exactly the points of the respective stages fixed by $A_v$. In particular every such point has a next lift fixed by $A_v$.
\end{lemma}

\begin{proof}
Over a given lower coset, first use the full $K[B]$-orbit. Its affine fiber is the full joint reading space by Lemma~\ref{lem:flags-names-translations}.
Identify it using a representative of the lower coset, transporting its vector coordinates by that representative's scalar. The linear action of the lower stabilizer on those coordinates is then its own scalar, with fixed multiplicities.

Let $L$ be the lower stabilizer in $H$ and extend the lower point to some final start in $O$. Its terminal $A_o$ lies in $L$ and covers $S_B$, so
\begin{equation*}
    L=(L\cap\ker\pi) A_o.
\end{equation*}
The prescribed next point of this start is fixed by $A_o$. If two points of the relative fiber are reached by elements $h,h'\in H$ from the same reference point, then $h'h^{-1}$ belongs to $L$. Thus the prescribed next point has $L$-orbit the entire relative fiber. This orbit is the translate at that point of the translation image of $L\cap\ker\pi$.
This image is invariant under the \emph{full} base scalar. Consequently it is a sum of full signed spaces with its own multiplicities, by semisimplicity and the signed endomorphism calculation used in Lemma~\ref{lem:flags-names-translations}.
Centering inside this very fiber gives the asserted affine action. A tag fiber has action through a subgroup of the conjugate of $B_i/D_i$, a $p$-group. Any perfect subgroup of the preceding stabilizer acts trivially on it.

For the last assertion, a projection from a fixed start is fixed. Conversely take a partial coset in the relative orbit fixed by $A_v$ and choose a minimal subgroup $M$ of $A_v$ over its scalar.
Extend the partial coset inside the relative orbit while retaining $M$, one step at a time. At the affine steps use Lemma~\ref{lem:flags-witness-affine-origin} on the relative fiber just described.
At a tag step any lift is fixed by $M$. The final terminal contains $M$, hence it contains $A_v$ by Proposition~\ref{thm:flags-lifts-retention}. Thus the whole extended start is fixed by $A_v$.
\end{proof}

We use the integral cells of \citet[Appendix~T.7]{HJSub26} with one modification. An $r$-cell there allows $r$ axes in each of the two lists of a witness. We will allow only $r$ in total. This suffices because a projection in Lemma~\ref{lem:flags-witness-deletions} deletes just one coordinate in one sign. A cell will therefore require at most its own dimension in paired rank to complete its witness.

We use $A$ here for a set of points. The notation $A_x$ with a subscript continues to denote a terminal.

\begin{definition}\label{def:flags-lifts-cells}
On a stage of the tagged orbit, or on a subset of it, use the following augmented free integral complex. We call the basis elements cells. They are formal generators, so we specify their boundaries directly. Witnesses are always taken in the same original $H$ acting at the base, even on the subset of $A_v$-fixed points.
\begin{itemize}[leftmargin=1.8em]
\item In degree zero take the points with augmentation one, each supported on its singleton.
\item In degree $r\Ge1$ take a basis element $(A,c)$ for each finite nonempty set $A$ of points admitting a joint witness of size at most $r$ in the sense of Definition~\ref{def:flags-witness-support}, and each integral $(r-1)$-cycle $c$ of previously defined cells supported in $A$.
When $r=1$ the cycle condition uses the augmentation. The support of a chain is the union of the supports of the basis elements occurring with nonzero coefficient. Give this cell support $A$ and boundary $c$.
\end{itemize}
For instance, two starts $s,t$ admitting a joint witness of size at most one support the one-cell $(\{s,t\},t-s)$. A one-cell is also allowed to have a larger supporting set when the whole set has one witness of size at most one.

The complex on a subset consists of all cells whose supports are contained in that subset. In particular a cycle supported on one set of witness size at most $r$ can be filled there in dimension $r$ if it has dimension $r-1$.
A map of points preserving the prescribed support bounds induces a map of complexes in the indicated dimensions by sending $(A,c)$ to the cell with image support and the already mapped boundary. Zero boundaries are allowed.
\end{definition}

For example, over the plane in Figure~\ref{fig:affine-choices} any two distinct starts have a witness of size one, the line spanned by their difference. The three starts $00,10,01$ have a common witness of size two, given by the plane on the primal side. The oriented triangle on these starts can be filled by one two-cell. At each edge the witness may be different.

The cells on any subset are defined without changing the group of witnesses. Thus, when we impose the fixed-point condition of $A_v$, each eligible set of points still has to admit the indicated joint witness in $H$.

\begin{lemma}\label{lem:flags-lifts-cells}
Through degree $j\Ge0$ the complexes of $O$ and $O_v$ are augmented exact. It suffices to have $n_*+2(j+1)$ axes at the base and, in the second case, at least $n_*+j+1$ outside the upper frame.
Each filling through degree $j$ uses only cells of dimension at most $j+1$. In particular every zero-sum on base starts bounds by cells each supported on one set with a common witness of at most one axis in total.
All bounds are independent of the number of activation steps.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Maps on cells and comparison.} A vertex at every stage has a witness of size zero because its stabilizer contains an allowed base terminal. This also holds for the selected $A_v$-fixed vertices, using the original ambient group $H$.
For point maps $f,g$ preserving the support bounds through degree $i$, suppose the union of the two image supports of every $r$-cell has a witness of size at most $r+1$ for $r\Le i$.
We construct a chain homotopy $h$ through degree $i$, zero at the augmentation. For an $r$-cell $e$ form the chain
\begin{equation*}
    g_*(e)-f_*(e)-h(\partial e).
\end{equation*}
By the induction identity in lower degrees this is a cycle. For $r=0$ its augmentation is zero. It is supported on the union of the two image supports since the boundary cells have smaller or equal supports. Take as $h(e)$ the next allowed cell with that cycle as boundary and that union as support.

\textup{(2)}\enspace \emph{Fillings over the support of a lower cell.} For a single projection to the preceding stage, take a nonempty set $A$ of lower points with a witness of size at most $i$, $0\Le i\Le j$.
In the fixed case restrict both stages to points fixed by $A_v$. Let $\cU_A$ be the upper points projecting into $A$. The fibers are nonempty by Lemma~\ref{lem:flags-lifts-tower}, giving degree $-1$ exactness.

We need fillings in $\cU_A$ of cycles of degrees $i-1$ and $i$. For an affine step use Lemma~\ref{lem:flags-witness-deletions} with size limit $j+1$.
The optional subgroup in that lemma is exactly $A_v$. Consecutive projections give the chain homotopies from the first step above. On the final image one common witness of size at most $i$ applies to all points.
Therefore an $(i-1)$-cycle for $i\Ge1$, or an $i$-cycle for $i\Ge0$, bounds there by a single cell of the required next degree. To be explicit, write $f_0=\id,\ldots,f_N$ for the point maps and let $h_t$ have difference $f_{t+1,*}-f_{t,*}$. For the original cycle $z$, if $\partial b=f_{N,*}z$ then
\begin{equation*}
             \partial\Bigl(b-\sum_{t=0}^{N-1}h_t(z)\Bigr)=z.
\end{equation*}
For a stationary tag take the perfect terminal over the witnessing scalar in the joint stabilizer of $A$. It fixes all lifts by Lemma~\ref{lem:flags-lifts-tower}, so the final common witness is already available.

\textup{(3)}\enspace \emph{Comparison across any number of steps.} Let $p$ denote the projection of one stage to the preceding one, inducing $p_*$ on cells since a witness fixes the projected points.
Lift the lower complex by a chain map $t$ through degree $j$, taking any lift of each vertex. For a lower $i$-cell with support $A$, the lifted boundary is an $(i-1)$-cycle in $\cU_A$.
Fill it there by the second step. This makes $t$ compatible with the boundary and each lift stays over its assigned support. Indeed the boundary of a lower cell involves only cells on subsets of $A$, for which the previous choices have this property.

To compare $t p_*$ to the identity on the upper complex, on an upper $i$-cell take $A$ to be its projected support. The difference of the two chains minus the homotopy already defined on the boundary is now an $i$-cycle in $\cU_A$. Fill by the second step. This yields a homotopy through $j$.

For a cycle of degree $j$, its projection may require a lower filling \emph{in degree $j+1$}. To lift such a filling, extend $t$ to that degree. For a lower $(j+1)$-cell of support $A$, only a $j$-cycle over that support needs filling.
Repeat the second step with the least mark of $A$ of size at most $j+1$. The projection homotopies are needed only on cells through dimension $j$, so the union witnesses are still of size at most $j+1$.
The final common witness of size at most $j+1$ fills the $j$-cycle. This uses precisely the case $i=b=j+1$ of Lemma~\ref{lem:flags-witness-deletions}.

The bottom stage is a point. Its augmented complex is exact, since all its cells are supported on one point with a witness of size zero. Each projection now carries exactness through $j$ from the lower to the upper stage, using the lift of a filling and the homotopy to the identity.
More explicitly, if $z$ is an upper $j$-cycle and $\partial b=p_*z$ at the lower stage, then $\partial t(b)=t p_*z$. The homotopy supplies a chain with boundary $z-t p_*z$. The same proof applies in every smaller degree. No step reduces the degree through which the next stage is exact. This proves the assertion simultaneously at the stated ranks, including in the tower of points fixed by $A_v$.
\end{proof}
\fi

\section{Completing a partial mark}\label{sec:placements-reserve}
\ifoutline\else

We next study flags whose frames must contain a fixed pair of lists. There are two problems, even with constant coefficients. A smallest full frame containing the lists can be far from unique. Also, imposing a condition on the terminals may become a restriction to a relative source only after we have completed the lists. We handle both problems by the choices of mates in \citet[Appendix~T.2]{HJSub26}.

\begin{definition}\label{def:flags-lifts-reserve}
For $j\Ge-1$ put
\begin{equation}\label{eq:interval-spare}
    g_j=j+1,\qquad e_j=n_*+2(j+1).
\end{equation}
Write $w$ for the last permitted rank, so the cap has height $w$ and in the strict case the prescribed vertex has rank $w+1$. Measure the exterior spare beyond the cap or beyond this prescribed vertex, respectively. For a partial mark $D$ in the complement of the base write
\begin{equation}\label{eq:interval-completion}
    b(D)=|D|-\rank\bigl(\langle\, ,\,\rangle|_{D^+\times D^-}\bigr).
\end{equation}
This is its minimum completion rank by Lemma~\ref{lem:chart-frames-completion}. In a strict link all imposed marks must lie in the upper frame.

A witness of size at most $h$ in Definition~\ref{def:flags-witness-support} costs at most $h$ paired axes. Thus the identity $g_j=h+g_{j-h}$ for $0\Le h\Le j+1$ pays the entire completion cost of the support of an $h$-cell.
\end{definition}

\begin{lemma}\label{lem:flags-lifts-partial}
Suppose that for all relative sources the unmarked caps and strict lower links with last permitted rank at least $g_i$ and spare $e_i$ are acyclic through $i$, for $-1\Le i\Le t$. In a cap or strict lower link require the partial mark $D$. With spare $e_t$ the result is acyclic through $t$ if
\begin{equation*}
    w\Ge b(D)+g_t.
\end{equation*}
One may impose a further condition on the vertices provided that over each full completion $F$ of $D$ the surviving order is exactly an unmarked genuine relative cap or strict link at $F$ with last permitted rank $w-\rank F$. Here $\rank F$ is measured from the old base. The surviving vertices keep their frames, so any further containment of lists can still be tested in that relative source. Use all completions of rank at most $w$, inside the prescribed upper frame in the strict case.
\end{lemma}

\begin{proof}
The argument replaces the condition of containing a mark by a choice of mates for each unpaired vector or form. All possible choices over a fixed flag form a product of simplices. Varying a mate within one cell introduces a difference in the opposite list, which explains the drop in homology degree below.

\textup{(1)}\enspace \emph{Reduction to annihilating lists.} For $t=-1$ take a minimum completion, of rank at most $w$. The relative nonemptiness assertion suffices even at equality, where one may use a vertex at the new base. For any $t$ split off a perfectly paired submark of rank equal to the cross rank and rebase there. Concretely take bases making the cross matrix $\diag(I_s,0)$ with the zero part possibly rectangular. The first $s$ basis vectors and forms specify the new base in the old complement.
This costs that rank and removes that many dimensions from each list. By Proposition~\ref{thm:flags-lifts-retention} all further vertices containing this submark belong to the actual relative source at that base.
The remaining lists $U,L$ annihilate each other, and the remaining completion cost is $\dim U+\dim L$. The hypothesis concerning full completions is preserved. All rebasing subtracts the same rank from ambient dimension and last permitted rank.

\textup{(2)}\enspace \emph{One sign with no further condition.} We first prove the assertion simultaneously for both pure signs through every degree up to $t$ by induction on that degree.
Write $i\Ge0$ for the current degree. For a primal list $U$ fix a basis $u_1,\ldots,u_d$. The mates are forms $f_s$ with $f_s(u_r)=\delta_{sr}$.
Use as cells the product of full simplices on these choices, made in the prescribed upper frame in the strict case. For the dual statement interchange the signs.

Pair each cell with the decorated flags whose first frame contains every choice in that cell, retaining $U$. Over a flag the choices form a nonempty product of full simplices by the perfect pairing at its first frame.
Over a cell of dimension $h$, take one reference choice per basis vector. Together with the $u_r$ they make a full base of rank $\dim U$. The remaining $h$ choices differ from their references by forms vanishing on every $u_r$. Hence these differences lie in the dual part of the paired complement of the reference base. Thus the corresponding flags are the flags of an actual relative cap or strict link with just a pure opposite list of dimension at most $h$.

For example, with $U=Eu$ an edge of the choice simplex gives two forms $f,f'$ with $f(u)=f'(u)=1$. After taking $(Eu,Ef)$ as base, requiring the second form amounts precisely to requiring the line $E(f'-f)$ in the dual complement. This edge uses one degree of the comparison and leaves just a one-sign condition.

At $h=0$ the unmarked hypothesis applies through $i$. For $1\Le h\Le i+1$ apply the lower-degree pure assertion through $i-h$. There is enough height since
\begin{equation*}
    w-\dim U\Ge g_i\Ge h+g_{i-h}.
\end{equation*}
The inequality includes the case of nonemptiness at $h=i+1$. The two augmentations of Lemma~\ref{lem:flags-interval-comparison} now compare the desired complex to the full product of simplices, which is acyclic by Lemma~\ref{lem:flags-interval-integral-tools}.

\textup{(3)}\enspace \emph{Two signs with the additional condition.} Use the product for dual mates to $U$ first. As in the one-sign case a product with no factors is one point. We keep the given further condition throughout. For an $h_1$-cell retain its full reference base of rank $\dim U$. In its complement the required negative list is $L$ together with the differences from the references, of total dimension at most $\dim L+h_1$.
Apply a second product of simplices for primal mates to a basis of this entire negative list inside the paired complement. Over a flag these choices again form a nonempty product since its first frame is full and contains the reference base.

At an $h_2$-cell of the second product the two reference bases together give a full completion of the original mark, of rank at most $\dim U+\dim L+h_1$ in the complement left after step 1.
By hypothesis the additional condition there gives a genuine relative cap or strict link. Only the differences of the primal mates remain, a pure list of at most $h_2$ more axes in the resulting complement. In particular none of the extra choices in this second product has to be included in the full base. Thus step 2 gives exactness through $t-h_1-h_2$ when $h_1+h_2\Le t+1$, since
\begin{equation*}
    g_t\Ge h_1+h_2+g_{t-h_1-h_2}.
\end{equation*}
If $h_1=t+1$, just choose the second reference mates and use nonemptiness. All these completions have rank at most $w$. At equality the completed frame is still allowed, also in the strict case. For fixed $h_1\Le t$, Lemma~\ref{lem:flags-interval-comparison} with the second product gives acyclicity through $t-h_1$ on the flags compatible with that first cell. Apply the comparison again with the first product through degree $t$. This proves the assertion.
\end{proof}
\fi

\section{The gap between prescribed ranks}\label{sec:placements-interval}
\ifoutline\else

We now prove the unmarked assertions needed above and pass to a prescribed interval. We follow \citet[Appendix~T.2]{HJSub26} for the comparison with cells at the base. For the last step we will use the link of an ordinary vertex in an order containing both kinds of vertices. A high rank gives a large lower link and a low rank gives a large upper link. The sum of their contributions is enough even on the shortest interval in the next theorem.

\begin{theorem}\label{thm:flags-lifts-interval}
In any relative source and for $j\Ge-1$, the following orders are acyclic through $j$ when the exterior spare of Definition~\ref{def:flags-lifts-reserve} is at least $e_j$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item An unmarked cap of height $w\Ge g_j$, or the strict lower link of a vertex of rank $w+1$ with $w\Ge g_j$.
\item Either order with a signed partial mark $D$ when $w\Ge b(D)+g_j$, also with the extra condition permitted in Lemma~\ref{lem:flags-lifts-partial}.
\item The order on all vertices in a prescribed relative rank interval $[l,a]$ with $0\Le l\Le a$ and $a\Ge l+g_j$, measuring the exterior spare beyond rank $a$.
\end{enumerate}
The same assertions hold with any constant abelian coefficients.
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Induction on the degree.} For degree $-1$ choose a base start. In a strict lower link retain a minimal subgroup of the given upper terminal at the base by Proposition~\ref{thm:flags-lifts-retention}.
The prescribed vertex then has rank at least one, so this is a strict incidence. Suppose the unmarked statements proved in every smaller degree for all relative sources. We may therefore use Lemma~\ref{lem:flags-lifts-partial} in each such degree.

For $j\Ge0$ take the integral complex of cells of the base starts $O$, or $O_v$ in the strict lower link of $v$. Couple an $h$-cell with support $A$ to a decorated $k$-flag $x_0<\cdots<x_k$ precisely when
\begin{equation*}
    A_{x_0}\Le J_A,\qquad J_A=\bigcap_{o\in A} A_o.
\end{equation*}
Use a free generator for each such pair. The cell boundary keeps only supports inside the old support. Deleting the first decorated vertex replaces its terminal by a subgroup, preserving the condition. The two differentials commute.

Over a fixed decorated flag with first vertex $x$, the compatible cells are exactly the cells on $O_x$. The condition $A_x\Le J_A$ says that $A_x$ fixes every start of $A$. In the strict case $x<v$ implies $O_x\subseteq O_v$. They are augmented exact through $j$ by Lemma~\ref{lem:flags-lifts-cells}, as are the cells for the entire base.
The base has at least $n_*+2(j+1)$ axes, and even outside the largest frame in use we have at least $n_*+j+1$. Thus the same size bound $j+1$ applies in both comparisons.

For a fixed zero-cell the compatible decorated order has an initial vertex, the base vertex of that start, so gives a cone. For a positive $h$-cell with $1\Le h\Le j+1$, write $J=J_A$ for the joint stabilizer of its supporting starts.
Take its least witness mark $D$ by Lemma~\ref{lem:flags-witness-least}, using size limit $j+1$. The mark has $|D|\Le h$, since the least mark is contained in a supporting mark for the cell. In a strict link $A_v\Le J$ implies that $D$ lies in the frame of $v$.
Every compatible vertex has frame containing $D$ by the same least-mark assertion.

The further condition on a vertex is precisely membership of its terminal in $J$. At each full completion $F$ of $D$, the group $J$ has image containing $S_F$.
Part 3 of Proposition~\ref{thm:flags-lifts-retention} proves that the order over $F$ is the genuine source of $J[F]$ there, clipped to the cap or to the given strict lower link.
In the latter case use only completions in the prescribed upper frame, so $A_v$ lies in $J[F]$ by perfection. For these positive cells $j-h<j$, so the induction has already supplied the unmarked hypothesis needed in Lemma~\ref{lem:flags-lifts-partial}. By \eqref{eq:interval-completion} and \eqref{eq:interval-spare} we have $b(D)\Le h$ and $g_j=h+g_{j-h}$. This gives acyclicity through $j-h$.
The two augmentations of Lemma~\ref{lem:flags-interval-comparison} prove the unmarked statement through $j$. The auxiliary free cell groups can have infinitely many basis elements, since the allowed integral cycles have no coefficient bound.
Every chain and every cancellation in that comparison uses a finite sum.

\textup{(2)}\enspace \emph{Marked orders.} With part 1 established for every degree and source, Lemma~\ref{lem:flags-lifts-partial} gives the stated rank exactly.

\textup{(3)}\enspace \emph{Prescribed intervals.} Form the disjoint union of the ordinary and decorated orders at ranks $[l,a]$, adding $W<x$ exactly for an ordinary $W$ contained in the frame of the decorated $x$. This order retracts to the ordinary order by forgetting the decorations. The composite back is pointwise below the identity, so by Lemma~\ref{lem:flags-interval-prism} the union has the homology of the ordinary order. This is a cone if $l=0$, and otherwise has $a-l+1$ proper ranks. Lemma~\ref{lem:flags-interval-paired-interval} gives acyclicity through $j$.

Delete the ordinary vertices in decreasing rank order. At an ordinary vertex $W$ of rank $r$, the remaining strict lower order is the ordinary interval inside $W$ on ranks $[l,r-1]$. It is acyclic through $r-l-2$, with no requirement at $r=l$. The remaining strict upper order is the decorated cap at $W$ of height $a-r$ by Proposition~\ref{thm:flags-lifts-retention}. By part 1 it is acyclic through $s=\min(j,a-r-1)$, with $e_s\Le e_j$. This includes nonemptiness at $r=a$. In particular we have kept all decorated vertices with frame equal to $W$.
The link of $W$ is the join of these orders, hence acyclic by Lemma~\ref{lem:flags-interval-integral-tools} through
\begin{equation*}
    (r-l-2)+s+2=\min(r-l+j,a-l-1)\Ge j.
\end{equation*}
The relative complex of the current order modulo the order obtained by deleting $W$ is the augmented link complex shifted up one degree. Indeed orient flags containing $W$ with $W$ placed first, and its deletion is zero in the quotient. Thus the relative homology vanishes through $j+1$. The homology sequence preserves acyclicity through $j$ at each deletion. Only the decorated order remains.

All the decorated orders are finite, so their augmented integral complexes are finite free. Exactness for arbitrary constant coefficients follows from Lemma~\ref{lem:flags-interval-integral-tools}.
\end{proof}

The gap $j+1$ is best possible as a uniform assertion about prescribed intervals. For $j\Ge0$ take $K=\SL_E(V)$ and $m=0$, so there is just one vertex per frame. Use ranks $1$ through $j+1$ and take $j+2$ distinct axes of one paired basis. Their nonempty proper coordinate subframes give the barycentric subdivision of the boundary of a $(j+1)$-simplex. Its oriented fundamental cycle is nonzero as an integral chain, with augmentation zero when $j=0$. The full selected order has no chains in degree $j+1$, so this cycle survives. We may make the exterior dimension arbitrarily large.

For moving chains, only the boundary of the image of a flag needs filling. A flag of dimension $k$ has its first vertex at least $k$ ranks below the input cutoff. This removes one of the two rank allowances when we also impose a mark.

\begin{corollary}\label{cor:flags-lifts-transport}
Fix a covariant coefficient system on the source and let $b,l\Ge0$. Chains entering through rank $b$ admit a chain map through degree $j\Ge0$ to ranks
\begin{equation*}
    [l,a],\qquad a=\max(l+j,b) ,
\end{equation*}
whose composite with inclusion is homotopic to the entering inclusion through that degree. For an additional required partial mark $D$ use $a=\max(l+j,b+|D|)$, where $|D|$ is the sum of the two list dimensions.
Require exterior spare $e_j$ at the final top rank. The homotopy uses only ranks through that top. It preserves a lower bound or mark already satisfied by the entire input.
The integral carriers can be used simultaneously for all coefficient systems and their natural maps.

Alternatively, without an additional mark, one may require an increase of at least $g\Ge0$ \emph{from the first input vertex to the first vertex of each output term}. The top rank can then be $b+g$ with the same exterior spare there.
\end{corollary}

\begin{proof}
For each entering $k$-flag ($0\Le k\Le j$) with first vertex $x$ of rank $r$, use the upper vertices above or equal to $x$ in the destination interval. By Proposition~\ref{thm:flags-lifts-retention} this is an actual relative interval in $A_x$, with bounds $\max(0,l-r)$ and $a-r$.
The first rank satisfies $r+k\Le b$. The gap is therefore $a-\max(l,r)\Ge k=g_{k-1}$, exactly enough for acyclicity through $k-1$. These carriers shrink on taking faces and have the required acyclicity by Theorem~\ref{thm:flags-lifts-interval}. Thus Lemma~\ref{lem:flags-interval-shift} applies.
The cones in its homotopy use only upper vertices and the original inputs.

For the partial mark first move the original flags by carriers above each first vertex, imposing the two projected lists of $D$ on its complement. Their completion costs at most $|D|$. The first rank of a $k$-flag through $b$ is at most $b-k$, so the available height through $b+|D|$ is at least $|D|+k$.
Indeed, writing $X$ for the frame of the first vertex, a full frame above $X$ contains $D$ if and only if its part off $X$ contains the two projected lists. This description by containment of the original $D$ makes the carriers nested. Part 2 of Theorem~\ref{thm:flags-lifts-interval} gives acyclicity through $k-1$. Now apply the unmarked move with entering rank $b+|D|$. The mark remains in force because all new vertices are above their inputs. Both homotopies use integral chains transported by incidence, giving the asserted naturality.

For the last assertion let the carrier of a flag beginning at $x$ consist of all vertices above or equal to $x$ at ranks from $r+g$ through $b+g$. It shrinks on taking faces since the first vertex can only rise. In the relative order at $x$ the interval is $[g,b+g-r]$. Its endpoints differ by $b-r\Ge k$. The same interval argument and homotopy apply. This gives a shift of the form used in Lemma~\ref{lem:flags-chains-shift-error}.
\end{proof}
\fi

\section{The rank needed for ordinary moments}\label{sec:flags-moments}
\ifoutline\else

We return to the ordinary frames of Chapter~\ref{ch:moments}, without any hypothesis on the dimension outside the frames. Let $E=\F_{p^f}$ and $k=\F_p$. Fix the indexed sources of Definition~\ref{def:flags-injections-moment}. Write the map from the free letters to their moments as
\begin{equation*}
     \cF(V)\xrightarrow{\mu_V} L(V)\ \Le\ \cA(V),
\end{equation*}
where the ambient space is the direct sum of the duals of the polynomial spaces. The degree of the polynomial tests is at most $D$. A natural subsystem of $\cA$ is preserved under all placements. Its maps are injective, so it makes sense to add elements supported on different frames inside the ambient space.

We will prove a uniform exactness result for any such subsystem generated through rank $u$. Following \citet[Appendix~U.5]{HJSub26}, we reduce cycles to sums of cycles in proper paired subspaces and use surjectivity of the transition on homology to repeat the argument there. We use one integral map on the original flags for all the proper subspaces. As in the last proof the first frame of a flag has a tighter rank bound than the last. This will make the cost of the reduction independent of the dimension of the flag.

\begin{definition}\label{def:flags-moments-cutoff}
For an ordinary paired space $V$ and a covariant system $N$ on its full frames, let $C_{\Le R}(V,N)$ be the chains on paired subframes of ranks from zero through $R$, with coefficients at the first vertex and augmentation by incidence to $N(V)$. A fixed base, when present, stays outside all of $V$. Its rank is excluded from every bound here.

For a degree-$D$ moment subsystem generated through rank $u$ use $y(D,u)$ of \eqref{eq:moment-block} and put
\begin{equation}\label{eq:moment-cutoff}
    \Delta(D,u)=2y(D,u),\qquad
    T_j(D,u)=u+(j+1)\Delta(D,u)\qquad (j\Ge-1).
\end{equation}
In particular $T_j(D,u)=O((j+1)(1+D+u))$ for $j\Ge0$.
\end{definition}

\begin{lemma}\label{lem:flags-moments-completions}
In an arbitrary paired space $O$, the order of full frames containing a signed mark $P$ and of rank at most $w$ is integrally acyclic through $j\Ge-1$ when $w\Ge b(P)+g_j$. No exterior rank is needed.
\end{lemma}

\begin{proof}
Use the mark calculation of Lemma~\ref{lem:flags-lifts-partial} with no decorations or further condition. Here is why no scalar hypothesis from that calculation is necessary.
Every unmarked ordinary cap has the zero frame as an initial vertex, and passing above a completed full frame takes the cap in its paired complement. Thus every use of the unmarked hypothesis in that proof is valid with zero exterior requirement.
The remaining argument uses only perfect pairings and integral simplicial chains.

In detail, split off the paired part of $P$ of rank equal to its cross rank, leaving mutually annihilating signed spaces. For a single sign choose a basis and take the product of full simplices of its possible dual mates.
Over a compatible flag each basis vector has a nonempty choice simplex inside the first frame. Over an $h$-cell choose one reference mate per vector. This gives a paired base of the size of the original list, with at most $h$ further differences in the opposite sign on the complement.
For $h=0$ the remaining order has an initial vertex. For $1\Le h\Le j+1$ apply induction on $j$ to that one opposite list in degree $j-h$, using $g_j\Ge h+g_{j-h}$.
Nonemptiness at $j=-1$ is given by Lemma~\ref{lem:chart-frames-completion}. For two signs take the same product for the first list. On each cell the opposite list on the complement now consists of the original opposite list and at most $h$ differences.
The one-sign result through $j-h$ applies, including $h=0$. The two augmentations of Lemma~\ref{lem:flags-interval-comparison} give the assertion, since the products of simplices are acyclic by Lemma~\ref{lem:flags-interval-integral-tools}.
\end{proof}

To apply the operators $P_i$ of Lemma~\ref{lem:flags-injections-operators} to chains, project each frame off a whole block $M$ and then put back a subframe $M_i$ of that block. The two lists projected to the complement need not pair perfectly.

For example, let $\rank M=y$ and take two further blocks of that rank with bases $e_i,f_i$ in the complement of $M$. If $(m_i)$ is the given basis of $M$, take as basis vectors and forms of $W$ the pairs
\begin{equation*}
       m_i+e_i,\qquad m_i^\vee+f_i^\vee
       \qquad(1\Le i\Le y).
\end{equation*}
These give a paired frame of rank $y$. The projections off $M$ are the $e_i$ and the $f_i^\vee$, which annihilate one another. Their minimum completion rank is $2y$. This accounts for one of the two summands $y$ in the increment $\Delta(D,u)$. The second summand will allow us to compare all the operators with the input.

\begin{lemma}\label{lem:flags-moments-proper}
Let $N\Le\cA$ be natural and generated through $u$. Use $j\Ge-1$ and $R\Ge0$. If $\rank V>R+\Delta(D,u)$, the image of each augmented $j$-cycle from $C_{\Le R}(V,N)$ in homology at $R+\Delta(D,u)$ is a sum of images of augmented cycles in proper paired subspaces at this same enlarged cutoff.
\end{lemma}

\begin{proof}
\emph{One integral map.} Write $y=y(D,u)$ and decompose $V=M\oplus O$ as in Definition~\ref{def:flags-injections-block}. In degree $j=-1$ the conclusion follows immediately from the decomposition of each $v\in N(V)$ as a sum of $P_i v\in N(M_i\oplus O)$ by Lemma~\ref{lem:flags-injections-operators}. Let $j\Ge0$. For a frame $W\Le V$ of rank $r\Le R$, write $P_W$ for the two projected lists in $O$.
On ordered paired bases of $W$, the matrix of pairings after projection to $O$ is $I_r$ minus the contribution from $M$, the latter of rank at most $y$. Its rank is at least $r-y$. The projected lists have dimensions at most $r$ each, so Lemma~\ref{lem:chart-frames-completion} gives
\begin{equation*}
    b(P_W)\Le 2r-(r-y)=r+y.
\end{equation*}
The lists grow under inclusion of frames. Assign to a flag $\sigma=(W_0<\cdots<W_h)$ the carrier of all full $U\Le O$ containing $P_{W_0}$ and of rank at most $R+y$.
It shrinks on taking a face. Here $\rank W_0+h\Le R$ since all $h$ inclusions are strict. Thus
\begin{equation*}
    b(P_{W_0})+g_{h-1}\Le\rank W_0+y+h\Le R+y.
\end{equation*}
By Lemma~\ref{lem:flags-moments-completions} the carrier is acyclic through $h-1$. This includes nonemptiness for a vertex. Choose integral chains $B(\sigma)$ of degree $h$ there for all $h\Le j$, taking mass one at vertices and successively filling the already assigned boundary on higher flags.
The resulting integral chain map has the same choices for all operators below. In particular, in degree one its two endpoint images are the endpoints already chosen in degree zero, in the sense that
\begin{equation*}
          \partial B(W_0<W_1)= B(W_1)-B(W_0).
\end{equation*}
There is no need to select nested minimum completions for all the frames. The extra $y$ in $R+y$ allows for loss of pairing rank when projecting to $O$. The other $y$ in $\Delta(D,u)$ allows us to put the entire block $M$ back.

\emph{The full and proper images.} Replace each $U$ of a flag in $B(\sigma)$ by $M\oplus U$. Each such frame contains $W_0$. Use its incidence to carry the input coefficient from $N(W_0)$ to the first frame.
This gives a map $F$ at ranks at most $R+2y$. The cone construction of Lemma~\ref{lem:flags-interval-shift} compares $F$ to inclusion by a chain homotopy through degree $j$.
Indeed all the faces of $\sigma$ also have their chosen full images above $W_0$, and coning at $W_0$ keeps the same rank bound.

For each operator $P_i$ of Lemma~\ref{lem:flags-injections-operators} replace $U$ instead by $M_i\oplus U$ and use the coefficient $P_i v$ for input $v\in N(W_0)$. In other words, if $B(\sigma)=\sum_\nu a_\nu (U_{\nu,0}<\cdots<U_{\nu,h})$, use
\begin{equation*}
    F_i(v,\sigma)=
     \sum_\nu a_\nu\bigl(P_i v,\, M_i\oplus U_{\nu,0}<\cdots<M_i\oplus U_{\nu,h}\bigr).
\end{equation*}
Here $P_i v$ is computed on the global moment space.
It belongs to $N(M_i\oplus U_{\nu,0})$ by part 1 of that lemma. This gives a chain map $F_i$ into the proper ambient $M_i\oplus O$. In a face changing $W_0$, applying $P_i$ after incidence to $W_1$ gives the same element of the global moment space as applying it before.
The smaller coefficient groups inject into that space, so all the boundary identities from $B$ hold. In degree $-1$ use $P_i:N(V)\to N(M_i\oplus O)$, also given by part 1.
This proves that even in degree zero each image cycle is augmented in its own ambient.

\emph{Comparison in the original ambient.} Include each $F_i$ into $V$. On every flag in $B(\sigma)$ take the inclusion prism from $M_i\oplus U$ to $M\oplus U$, with coefficient $P_i v$.
The formula of Lemma~\ref{lem:flags-interval-prism} applies to this flag, and the terms from its boundary match the prisms assigned to the faces of $\sigma$ by the common choice of $B$.
The first-face identity on coefficients is the one just proved. Thus $F_i$ is homotopic to the full-image map using coefficient $P_i v$ included into $M\oplus U$.
At each such full first vertex those coefficients sum to $v$, by the ambient identity of Lemma~\ref{lem:flags-injections-operators} and injectivity.
Summing the prisms compares the sum of the included $F_i$ with $F$. This gives the required proper cycles at the stated cutoff.
\end{proof}

Reducing the ambient space costs a fixed increase in rank. Iterating that reduction might appear to cost one such increase for every ambient dimension lost. The following argument pays only once in each homology degree. It uses the smaller dimension after first lowering the cutoff in the smaller ambient.

\begin{proposition}\label{thm:flags-moments-fixed-block}
For every natural subsystem $N\Le\cA$ generated through $u$, the augmented chains $C_{\Le R}(V,N)$ are exact through $j\Ge-1$ at every $R\Ge T_j(D,u)$, uniformly over all paired spaces $V$.
\end{proposition}

\begin{proof}
Generation is precisely the assertion in degree $-1$. Assume the result in degree $j-1$ in every ambient, where $j\Ge0$.

\emph{Surjectivity by rank addition.} For a rank addition from $\ell-1$ to $\ell$ the quotient of augmented complexes has zero group in degree $-1$. In degree $i\Ge0$ each surviving flag ends in a unique frame $W$ of rank $\ell$.
Removing $W$ gives a flag of degree $i-1$ in $C_{\Le\ell-1}(W,N)$, with the empty flag carrying $N(W)$ at $i=0$. The relative boundary has no term deleting $W$ and all other terms are exactly the lower boundary with this augmentation.
The quotient thus has homology in degree $j$ given by the direct sum over $W$ of the lower homologies in degree $j-1$. For $\ell-1\Ge T_{j-1}(D,u)$ these vanish. The exact sequence therefore gives the following surjections.
\begin{equation*}
    H_j(C_{\Le R}(V,N))\longrightarrow H_j(C_{\Le R'}(V,N)),\qquad
    R'\Ge R\Ge T_{j-1}(D,u).
\end{equation*}
At $j=0$ the relative group uses degree $-1$ in $W$. Vanishing then means generation.

\emph{Vanishing by ambient induction.} Fix such an $R$ and take $R'=R+\Delta(D,u)$. We show the transition is zero by induction on $\rank V$. If $V$ itself occurs at the larger cutoff, the terminal contraction from Lemma~\ref{lem:flags-interval-prism} proves this.
Otherwise use Lemma~\ref{lem:flags-moments-proper}. Each resulting class in a proper ambient comes from that ambient at cutoff $R$ by the surjectivity just proved.
Ambient induction kills it there at $R'$. Thus the induction on ambient rank always starts from the same $R$. All the resulting fillings include into $V$ at $R'$ itself.

Taking $R=T_{j-1}(D,u)$, we conclude from \eqref{eq:moment-cutoff} that the map onto homology at $T_j(D,u)$ is both zero and surjective. Surjectivity gives vanishing at all larger cutoffs. This proves the induction.
\end{proof}
\fi

\section{The relations of one equivariant test}\label{sec:placements-test}
\ifoutline\else

We now have exactness for natural subspaces of the space of moments. The next step is to obtain such a space from a single equivariant test, following \citet[Appendices~T.4 and U.4--U.5]{HJSub26}. The test itself takes values in a representation attached to one space $Y$. The subspaces that it determines at the working ranks will have a natural extension to arbitrary paired spaces. We will construct that extension before applying exactness.

A letter at a frame $X$ is an index $\alpha$ and a placement of its ordered source into $X$. We use the same family of indices at every frame. Incidence along an inclusion is postcomposition on the placements.

\begin{definition}\label{def:flags-moments-test}
Use the fixed indexed sources of ranks at most $s$. Let $Y$ be one paired space of rank $r$. Suppose given a $k$-linear $\SL_E(Y)$-equivariant map
\begin{equation*}
    e:\cF(Y)\longrightarrow Q,
\end{equation*}
to a finite semisimple $k[\SL_E(Y)]$-module of pure degree at most $d$ as in Definition~\ref{def:flags-type-field-type}. The indices remain fixed. Choose a working rank $a_0\Ge0$ and use
\begin{equation}\label{eq:test-constants}
    D=2d+2,\quad u=x(D,s),\quad y=y(D,s),\quad M=2D+s+1,\quad b_*=\max\{u,T_0(D,s)\}.
\end{equation}
Require $r\Ge a_0+M$. At each $X$ of rank at most $a_0$ let $\cK(X)$ be the kernel of the map on $\cF(X)$ obtained by a placement into $Y$ followed by $e$.
This kernel is independent of the placement, since two choices are related by $\SL_E(Y)$ by completing the paired bases and correcting the determinant on an unused axis. These kernels are natural on the working ranks.
\end{definition}

For instance take $E=k$, one source of rank one, and $Q=Y^+$. Use the test sending a letter $(v,f)$ with $f(v)=1$ to $v$. A letter in $X$ can give a different value after a change of placement into $Y$, but a linear combination vanishes exactly when the corresponding linear combination of the source vectors in $X$ vanishes. It is the kernel, and hence the abstract quotient by this kernel, that is independent of the placement.

For a general source we use the extra dimensions off a working frame twice. We will take a fixed copy of the source there in order to write the test by a polynomial. We will also need to extend a block to use the second assertion of Lemma~\ref{lem:flags-injections-operators}.

\begin{lemma}\label{lem:flags-moments-section}
On any paired $Y_0\Le Y$ with $\rank Y-\rank Y_0\Ge s$, the value of the test on each index is polynomial of degree at most $2d$ in the prime coordinates of its placement into $Y_0$. In particular the test on $\cF(Y_0)$ factors through $L(Y_0)$.
\end{lemma}

\begin{proof}
On $Q$ the entries of the action of $g\in\SL_E(Y)$ are polynomials of degree at most $d$ in the prime coordinates of $g,g^{-1}$. To see this, extend scalars to $\bar k$.
The module stays semisimple. Indeed for a simple over $k$ the sum of the simple submodules after extension is nonzero and invariant under Frobenius, which permutes the simple submodules since all action matrices were defined over $k$. Its unique reduced echelon basis is Frobenius fixed and hence defined over $k$, so simplicity over $k$ makes that sum the entire module.
The assertion follows by taking sums. On each absolute simple use the pure type hypothesis. Each twisted signed slot acts by entries linear in the prime coordinates of $g$ or $g^{-1}$, since Frobenius is prime-linear.
Taking tensor products gives the degree bound and a subquotient uses fixed linear sections and projections. Finally the coefficients of a polynomial formula are unknowns in a linear system over $k$, since both the action and the input prime coordinates are defined over $k$. Solvability over $\bar k$ implies solvability over $k$ by elimination.

For a source of rank $t\Le s$ take a fixed paired copy $Z$ off $Y_0$ and use the paired splitting $Y=Z^\perp\oplus Z$. View a placement into $Y_0$ as $(A,B)$ in the complement. With $BA=I_t$, take
\begin{equation*}
    g=
    \begin{pmatrix}I-AB&A\\-B&0\end{pmatrix},
    \qquad
    g^{-1}=
    \begin{pmatrix}I-AB&-A\\B&0\end{pmatrix}.
\end{equation*}
The matrix $g$ sends the primal basis of $Z$ to the specified columns and its dual basis to the specified rows. Indeed the last block of columns of $g$ is $\bigl(\begin{smallmatrix}A\\0\end{smallmatrix}\bigr)$ and the last block of rows of $g^{-1}$ is $(B,0)$. The matrices are inverse by multiplication. In fact
\begin{equation*}
    g=
    \begin{pmatrix}I&A\\0&I\end{pmatrix}
    \begin{pmatrix}I&0\\-B&I\end{pmatrix}
    \begin{pmatrix}I&A\\0&I\end{pmatrix},
\end{equation*}
so $g$ has determinant one. Equivariance computes the test by acting on the value at the fixed copy. Both matrices have prime-coordinate degree at most two. This gives the bound and the factorization by evaluation of the polynomial formulas.
\end{proof}

We distinguish $\cK(X)$, defined on \emph{free} letters, from $K(X)$, the kernel after passing to moments. The map from free letters to moments itself has relations. We will account for these by a filling in degree zero.

\begin{proposition}\label{thm:flags-moments-test}
Use the single test of Definition~\ref{def:flags-moments-test}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item On ranks through $a_0$ the test factors through the moment space $L(X)$, with kernel $K(X)$ there. This kernel is independent of the placement and is generated on those ranks by its members on subframes of rank at most $u$.
In every abstract ambient define $\overline K$ as the subsystem of $L$ generated by these same kernels of ranks at most $\min(u,a_0)$. On working ranks one has natural identifications
\begin{equation*}
    \overline K(X)=K(X),\qquad
    \cF(X)/\cK(X)\simeq Q_0(X),\qquad Q_0=L/\overline K.
\end{equation*}
\item For every rank through $a_0$, the free kernel $\cK(X)$ is the sum of the images of $\cK(W)$ for $W\Le X$ of ranks at most $b_*$. Both $b_*$ and the testing reserve $M$ are $O(1+d+s)$ independently of the indices, test, field and working rank.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{The moment kernel.} The factorization follows from Lemma~\ref{lem:flags-moments-section}, and independence of the chosen placement for its kernel follows from that for $\cK$.
Use induction on the rank of the working frame $X$. At ranks at most $u$ take $X$ itself. Otherwise place $X$ in $Y$ and choose $Y_0\Le Y$ containing $X$ with exactly $s+1$ axes off $Y_0$. In $X$ use the block $M_{\mathrm{block}}$ of rank $y=u+1$ with paired complement $O$.
Since the rank of $O$ is at most $a_0-y$ and $D\Ge2$, the testing reserve gives
\begin{equation*}
    \rank Y_0-\rank O
      \Ge r-(s+1)-(a_0-y)
      \Ge y+2D.
\end{equation*}
Apply Lemma~\ref{lem:flags-injections-operators} on $X$ with support bound $s$ and with $Y_0$ as the larger space.

Let $v\in K(X)$. Each $P_i v$ belongs to $L$ on its proper output inside $X$, since $L$ is generated through $s$. After inclusion into $\cA(Y_0)$ it is the signed sum of transforms of $v$ given by the whole-block assertion there.
These transforms are under $\SL_E(Y_0)$ and extend by identity to $\SL_E(Y)$. Their test values are zero by equivariance. By Lemma~\ref{lem:flags-moments-section} the common moment in $L(Y_0)$ has only one test value, hence the proper output has test zero as well.
Each $P_i v$ is therefore in the kernel at its proper output. Their sum is $v$. Induction stays inside the original $Y$ and proves generation. The subsystem generated from the actual small kernels is natural under all placements by construction.
It coincides with the actual kernel at every working rank by generation and naturality there. In particular on these ranks we have
\begin{equation*}
            \cK(X)=\mu_X^{-1}\bigl(\overline K(X)\bigr).
\end{equation*}
Surjectivity of $\mu_X$ onto $L(X)$ gives the quotient identification.

\textup{(2)}\enspace \emph{Free letters.} First take a free relation with zero moment, in any $X$. Put each letter of the relation at its own paired image frame, of rank at most $s$.
Its evaluated moment there gives a coefficient at that vertex. With the input weights these make an augmented zero-cycle in $C_{\Le T_0(D,s)}(X,L)$. It bounds by Proposition~\ref{thm:flags-moments-fixed-block}.
For each edge of the filling choose a lift of its entry to free letters at the smaller vertex, and transport those very letters to the larger vertex. Subtract the boundary of the lifted edge chain from the free vertex chain.
Its aggregate in $\cF(X)$ is unchanged, since each lifted edge contributes compatible opposite terms. The new chain has zero moment separately at each vertex.
This expresses the original relation by moment-zero relations through rank $T_0(D,s)$.

For an arbitrary relation of the test, its moment is a sum of small kernel elements by part 1. Lift each such element to free letters on its own frame of rank at most $u$ inside $X$.
These are test relations there. Removing them leaves a zero-moment relation to which the preceding argument applies, with all vertices still inside $X$. Equations \eqref{eq:moment-cutoff} and \eqref{eq:test-constants} give the claimed bounds on $b_*$ and $M$.
\end{proof}

The ordinary comparison uses the generated system even at frames which have no placement into $Y$. At the decorated vertices only the working ranks will enter. In the notation of Definition~\ref{def:flags-lifts-source} our current $V$ denotes the paired complement of the base. Thus the ordinary frame associated to a decorated vertex is its part in $V$.

\begin{corollary}\label{cor:flags-moments-ordinary}
Use the systems of Proposition~\ref{thm:flags-moments-test}. For $j\Ge0$ take $T=T_j(D,u)=O((j+1)(1+d+s))$. Here $u=x(D,s)$ from \eqref{eq:test-constants}, so the cutoff in \eqref{eq:moment-cutoff} now uses $y(D,u)$. In every abstract paired ambient $V$ the augmented ordinary chains for $L,\overline K,Q_0$ are exact through $j$ at every cutoff at least $T$.

For a genuine relative source on this ambient take $l\Ge0$ and
\begin{equation*}
    a_0\Ge\max\{l,T\}+g_j,\qquad
    \rank V\Ge a_0+e_j.
\end{equation*}
On the decorated interval of relative ranks $[l,a_0]$ the pullback of the free test quotient along the map forgetting the decoration is exact through $j$ with its augmentation to $Q_0(V)$. In particular its ordinary positive homology through $j$ vanishes on this same interval.
\end{corollary}

\begin{proof}
By \eqref{eq:moment-block} we have $u=O(1+d+s)$ and $y(D,u)=O(1+d+s)$. Both $L$ and $\overline K$ are generated through $u\Ge s$. Apply Proposition~\ref{thm:flags-moments-fixed-block} to them. The short exact sequence of their augmented complexes and that of $Q_0$ gives exactness for $Q_0$, using degree $i$ of $L$ and degree $i-1$ of $\overline K$ for degree $i$ of the quotient.

Take as auxiliary ordinary order all frames of ranks at most $T$. Below a fixed decorated frame $X$ the auxiliary flags augment exactly through $j$ to $Q_0(X)$ by the same ordinary result inside $X$.
If $X$ itself occurs it is terminal. For a fixed auxiliary frame $W$, the decorated vertices over frames containing $W$ in the interval form a relative source at $W$ by Proposition~\ref{thm:flags-lifts-retention}, with relative bounds
\begin{equation*}
    \max\{0,l-\rank W\},\qquad a_0-\rank W.
\end{equation*}
Their difference is $a_0-\max(l,\rank W)\Ge g_j$, and the exterior spare is unchanged. Thus Theorem~\ref{thm:flags-lifts-interval} gives augmented exactness through $j$ with any constant coefficients. For each $W'\Le W$ take $Q_0(W')$. Thus an auxiliary flag $W_0<\cdots<W_h$ uses the interval above $W_h$ with coefficient $Q_0(W_0)$.
Apply Corollary~\ref{cor:flags-interval-mixed-flags} with the common augmentation to $Q_0(V)$. The identification on the working ranks from Proposition~\ref{thm:flags-moments-test} proves the conclusion.
The ambient $Q_0(V)$ uses only the generated subsystem, so no test in $V$ beyond the chosen working ranks is required.
\end{proof}

In later applications the rank $l$ will be fixed before choosing the test. There can then be many successive tests. For each test we can fill the projected cycle using just $[l,a_0]$. The number of tests will not appear in the rank bound. To make the next comparison we must find generators that are stable under suitable subgroups at the original anchors. This will be the purpose of the normalizer calculation in the next chapter.
\fi
\space%
\fi

\ifnum\LastChapter>48
\chapter{Normalizers and stable coefficients}\label{ch:normalizers}
\ifoutline\else
Take a paired frame $X$ of rank $r$ with a vector $v$ on its primal side. We can write $v$ as a sum of vectors on single coordinate axes. At every larger frame $Y$ the transported summand on one axis is fixed by every element preserving $Y$ and fixing that axis pointwise. These assertions are compatible because we began with a coefficient system of vector spaces on ordinary frames.

In this chapter $x$ is a decorated vertex over $X$, and an element $v$ of its coefficient group can be given to us without any expression by vectors. We will know a lower vertex $z\Le x$ such that all the images of $v$ are fixed by appropriate groups coming from $z$. Our goal is a decomposition
\begin{equation*}
              v=\sum_i v_i\qquad\text{in }M(x),
\end{equation*}
with the same property for each $v_i$ at a lower vertex of small rank. We call $x$ the \emph{anchor} and $z$ a \emph{support}. The decomposition has to keep the anchor. We cannot replace $x$ by any larger vertex in the course of proving the equality.

We follow the normalizer argument of \citet[Appendix~U, through U.1]{HJSub26}. It will let us remove blocks from a support by testing three different enlargements. Then the signed weights from Chapter~\ref{ch:moments} will supply the three tests. In using those weights we will need only the ability to prescribe coverage of two inputs at a time.
\fi

\section{Restriction of names along an incidence}\label{sec:flags-normalizer}
\ifoutline\else

Throughout, $E=\F_q$ has characteristic $p$ and $k=\F_p$. Use a finite relative source $\cY(H,B)$ as in Definition~\ref{def:flags-lifts-source}. The notation for a vertex $z=(Z,A_z)$ gives its frame $Z$ and terminal $A_z$. We use $U$ in place of $Z$ when several lower frames occur together.

We require at least $n_*$ axes outside each upper frame as in Section~\ref{sec:flags-names}. For any subgroup $D$ write $P_D$ for its scalar kernel. For a perfect cover $D$, $N(D)$ denotes the pair of name spaces, and $N_H(D)$ denotes the group normalizer in $H$. A frame denoted $U+F$ is a sum of mutually orthogonal full paired frames. Each of the new lists lies in the paired complement of $U$. The notation $X\ominus B$ for $B\Le X$ means that part of $X$ in the complement of $B$.

An incidence $z\Le y$ permits an ordinary restriction followed by further activations. The first operation preserves names injectively. An activation can kill names, including every name of one sign. We show that no name of the lower terminal is lost on the way to the upper terminal. This will use the fact that the same sign was activated at both ends at each step.

\begin{lemma}\label{lem:flags-normalizer-persistence}
Suppose $z=(U,A_z)\Le y=(Y,A_y)$. Then $A_y$ is an occurrence in $A_z[Y]$. Complementary projection for the change of scalar gives an injective restriction
\begin{equation*}
    N(A_z)\to N(A_y).
\end{equation*}
\end{lemma}

\begin{proof}
Use the two original universal chains, starting in $K[U]$ and $K[Y]$, whose last groups are $A_z$ and $A_y$. Follow them in parallel. The induction assertion for prefixes $D,L$ is that $L$ is an occurrence in $D[Y]$ and that $N(D)\to N(L)$ is injective. At the initial prefixes the assertion is Lemma~\ref{lem:flags-names-ordinary-restriction}. The prefixes are nested over the two scalars by Lemma~\ref{lem:flags-lifts-synchronization}, using their common upper terminal.
Suppose the assertion holds for a lower prefix $D$ and upper prefix $L$. In the current sign let $R$ be the entire list activated in $D$. Its restriction to $L$ is independent by induction.
In $L$ first impose this sublist with the projected origins. Represent the new basis of names in $L$ on this sublist by the projected cocycles, making the corresponding change of coordinates in the origins. These agree with the projected origins since $A_y$ fixes both, and covers the upper scalar.

Put $D'=D(R)$ and $L'=L(R|_L)$. By Lemma~\ref{lem:flags-names-exchange}, $L'$ is obtained from $D'[Y]$ by the remaining occurrence cuts. The same lemma, allowing an initial ordinary restriction, gives
\begin{equation*}
    N(D)\simeq N(L)\times_{N(L')} N(D').
\end{equation*}
In particular $N(D')\to N(L')$ is injective. A class $w$ in its kernel would supply a pair $(0,w)$ in the pullback. This pair comes from a class on $D$ vanishing on $L$, hence zero by induction.

Next impose the rest of the upper activation, a complement of the common list in the current sign. It remains independent by Lemma~\ref{lem:flags-names-cut}.
Suppose $w\in N(D')$ vanishes after this last restriction. In the opposite sign its image on $L'$ must already vanish, so $w$ is zero in that sign. In the current sign its image on $L'$ lies in the span of the remaining names by the kernel formula of Lemma~\ref{lem:flags-names-cut}.
In particular it is the image of some $u\in N(L)$ of that sign. The pair $(u,w)$ lifts to a name on $D$. Every name of this sign on $D$ vanishes on $D'$ by the choice of $R$, so again $w=0$.
The upper child is obtained by the indicated additional cuts, completing the induction.
\end{proof}

For the next results we take the vertices of the following diagram as given. The last part of the chapter will supply such diagrams with the specified lower vertex and anchor. Choosing arbitrary vertices above the separate ordinary frames would not guarantee the required incidences.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    vertex/.style={draw=Accent,fill=white,rounded corners=2pt,minimum width=17mm,minimum height=7mm},
    used/.style={vertex,fill=Accent!10},
    endpoint/.style={vertex,fill=Ink!8,draw=Ink},
    faces/.style={draw=Accent,line width=.66pt},
    stem/.style={draw=Ink!75,line width=.58pt}]
   \node[endpoint] (z) at (0,0) {$z$};
   \node[endpoint] (y) at (0,4.68) {$y$};
   \foreach \i/\x in {1/-3,2/0,3/3}{
      \node[used] (a\i) at (\x,1.52) {$z_{\i}$};
      \draw[faces] (z)--(a\i);
   }
   \foreach \i/\j/\x in {1/2/-3,1/3/0,2/3/3}{
      \node[vertex] (b\i\j) at (\x,3.16) {$z_{\i\j}$};
      \draw[stem] (a\i)--(b\i\j)--(a\j);
      \draw[stem] (b\i\j)--(y);
   }
   \foreach \h/\txt in {0/U,1.52/{U+F_i},3.16/{U+F_i+F_j},4.68/Y}
     \node[anchor=west] at (4.55,\h) {$\txt$};
\end{tikzpicture}

    \caption{The incidences for three compatible blocks. The frame grows from bottom to top. On every segment the terminal of the upper vertex is contained in the terminal of the lower one.}
    \label{fig:three-inputs}
\end{figure}

\begin{definition}\label{def:flags-normalizer-intermediate}
As in Figure~\ref{fig:three-inputs}, between $z=(U,A_z)$ and $y=(Y,A_y)$ take three pairwise orthogonal full paired blocks $F_1,F_2,F_3$ in $Y$ off $U$. Use intermediate vertices $z_i$ over $U+F_i$ and $z_{ij}=z_{ji}$ over $U+F_i+F_j$ satisfying
\begin{equation*}
    z\Le z_i\Le z_{ij}\Le y,\qquad
    z\Le z_j\Le z_{ij}\Le y\qquad(1\Le i<j\Le3).
\end{equation*}
Write
\begin{equation}\label{eq:lower-normalizer}
    L_z(y)=A_z\cap N_H(A_y),
\end{equation}
and similarly at each intermediate vertex. This is the stabilizer of $y$ in $A_z$ since the scalar fixed spaces determine its frame. The $L_{z_i}(y)$ lie inside $L_z(y)$ because incidence reverses inclusion of terminals. For a perfect group $D$ over one supported scalar and an occurrence $L$ in it put
\begin{equation*}
    \cV_D(L)=\ker\bigl(N(D)\to N(L)\bigr),
\end{equation*}
for its signed vanishing spaces.
\end{definition}

Our aim is to generate the group $L_z(y)$ of \eqref{eq:lower-normalizer} by the three groups $L_{z_i}(y)$. The need for more than two blocks is visible even at the scalar. To see this, take $H=\SL_E(V)$ with zero base, $m=0$, $U=0$ and $Y$ the sum of two paired axes. Take the two intermediate frames to be the two axes, keeping sufficient dimension outside $Y$. In $L_z(y)$ the action on $Y$ includes every elementary addition of one axis to the other. In the two smaller normalizers the actions on $Y$ are diagonal. No products of those actions can give the addition.

We will first need a generation assertion for just two blocks, made after ordinary restriction to the upper scalar. It will also control the relative position of all three spaces of vanishing names.

\begin{lemma}\label{lem:flags-normalizer-two-blocks}
Let $D=A_z[Y]$ and $D_i=A_{z_i}[Y]$. For distinct $i,l$ one has $\langle D_i,D_l\rangle=D$. The same assertion holds between $z_i$ and $y$ with the two further blocks $F_l,F_h$ and their vertices $z_{il},z_{ih}$ for $\{i,l,h\}=\{1,2,3\}$. The three signed spaces $\cV_D(D_i)$ have direct sum in $N(D)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:flags-normalizer-persistence} and Lemma~\ref{lem:flags-names-ordinary-restriction} the two smaller groups are occurrences in $D$. Their join is perfect since each generating subgroup is perfect. It covers the same scalar and is an occurrence by part 2 of Lemma~\ref{lem:flags-names-cut}. Indeed thinness on the interval to either smaller group implies thinness above the join, by the refinement argument in that proof.
If proper, there is a nonzero name $w$ on $D$ vanishing on the join by Lemma~\ref{lem:flags-names-cut}. For each $a\in\{i,l\}$ put $E_a=A_z[U+F_a]$. The group $A_{z_a}$ is an occurrence in $E_a$, so Lemma~\ref{lem:flags-names-mixed} gives
\begin{equation*}
    N(E_a)\simeq N(D)\times_{N(D_a)} N(A_{z_a}).
\end{equation*}
The pairs $(w,0)$ give names on $E_i$ and $E_l$. They agree on the restriction off the sum of the two blocks by ordinary injectivity, since they agree after restriction at $Y$.
Paste the two names by Lemma~\ref{lem:flags-names-ordinary}. The resulting nonzero name on $A_z$ vanishes on $A_{z_i}$, contradicting Lemma~\ref{lem:flags-normalizer-persistence}.
The proof uses only the two individual intermediate vertices, so it applies also with $z_i$ as the lower vertex.

It follows that $\cV_D(D_i)\cap\cV_D(D_l)=0$. Indeed, a representative of a common class can be made zero on both groups since $D_i,D_l$ contain $A_y$ with full upper scalar, forcing the same origin.
The join then makes it zero on $D$. For a relation among three vanishing classes restrict to $D_1$. The two remaining terms there are negatives of one another and vanish respectively on $A_{z_{12}}[Y]$ and $A_{z_{13}}[Y]$.
The same join argument in $D_1$ makes both restrictions zero. Pairwise independence now makes the original terms zero.
\end{proof}
\fi

\section{The two kernel calculations}\label{sec:normalizers-lower-kernel}
\ifoutline\else

The passage to the normalizer will use two generation statements for finite $p$-groups. Both can be tested by scalar-valued additive characters on the groups in question, meaning homomorphisms to the additive group of $k$. First we work on the kernel of the lower terminal itself.

\begin{lemma}\label{lem:flags-normalizer-lower-kernel}
For the indicated intermediate vertices,
\begin{equation*}
    P_{A_z}=\langle P_{A_{z_i}}:1\Le i\Le3\rangle.
\end{equation*}
\end{lemma}

\begin{proof}
Write $P=P_{A_z}$ and $P_i=P_{A_{z_i}}$. It suffices to show that every homomorphism $\alpha:P\to k$ killing the three $P_i$ is zero, since any proper subgroup of a finite $p$-group lies in a normal subgroup of index $p$. Put
\begin{equation*}
    E_i=A_z[U+F_i],\qquad M_i=P_{E_i},\qquad
    E_{il}=A_z[U+F_i+F_l].
\end{equation*}
On $M_i$ the map $\alpha$ factors through $M_i/(P_i\Phi(M_i))$, where $\Phi$ denotes the Frattini subgroup. This quotient is the one in part 2 of the proof of Lemma~\ref{lem:flags-names-cut} with $F=E_i$ and $L=A_{z_i}$, an occurrence by Lemma~\ref{lem:flags-normalizer-persistence}. It is a semisimple sum of signed moving modules, possibly zero when $E_i=A_{z_i}$.
Its scalar maps to signed simples are exactly the translations of names in $\cV_{E_i}(A_{z_i})$ by Lemma~\ref{lem:flags-names-translations}. Choose an $E$-basis $w_{i,b}$ of those names in each sign and write
\begin{equation*}
    \alpha(a)=\sum_b \ell_{i,b}\bigl(w_{i,b}(a)\bigr),\qquad a\in M_i.
\end{equation*}
Here $w_{i,b}(a)$ denotes the translation and each $\ell_{i,b}$ is just an additive functional on the corresponding signed complement of $U+F_i$. The formula follows because evaluation of the basis of scalar maps identifies this quotient with a sum of the signed spaces. Indeed the maps separate its points by semisimplicity and the joint translation map is surjective. No scalar equivariance of $\alpha$ is needed.

Compare these expressions on $P_{E_{il}}$ for $i\ne l$. The restriction of each basis list is independent, and the two restricted spans have zero intersection. Indeed agreeing classes on $E_{il}$ paste to a class on $A_z$ by Lemma~\ref{lem:flags-names-ordinary}, which must vanish by Lemma~\ref{lem:flags-normalizer-persistence} because the class on $E_i$ vanishes on $A_{z_i}$.
Thus the two restricted lists give a full joint translation image by Lemma~\ref{lem:flags-names-translations}. In comparing these translations, the old coordinates on the omitted axes are zero on $E_{il}$ by perfection.

Set every restricted translation on side $l$ to zero and vary just one on side $i$. Equality of the two expressions for $\alpha$ forces the corresponding $\ell_{i,b}$ to vanish on the signed complement of $U+F_i+F_l$.
There are two possible $l\ne i$, and their blocks are disjoint. The two complementary spaces span the whole signed space for $E_i$. Hence $\alpha|_{M_i}=0$ for every $i$.
Two ordinary kernels already generate $P$ by Lemma~\ref{lem:flags-names-kernel-join}, proving the result.
\end{proof}

The second calculation concerns the kernel \emph{after} ordinary restriction to $Y$. There we will have to generate a group of fixed points. Even for a coprime action, generation of a group by invariant subgroups does not by itself give generation of the fixed points by the fixed points of those subgroups.

\emph{An example with two subgroups.} Let $S=\SL_E(V)$ in the stable range. Let $R$ consist of triples $(a,f,c)\in V\times V^\vee\times E$ with multiplication
\begin{equation*}
    (a,f,c)(a',f',c')=(a+a',f+f',c+c'+f(a')).
\end{equation*}
This is a group by bilinearity. Its commutator subgroup is the entire last coordinate, since commutators have last coordinate given, up to sign, by $f(a')-f'(a)$ and these values fill $E$. Let $S$ act naturally on the first two coordinates and trivially on the third. This preserves the pairing and hence acts by automorphisms. Then $D=R\rtimes S$ is perfect because $S$ is perfect and generates both signed spaces by differences.

The projection of $R$ to either of its first two coordinates gives a name on $D$. The terminal of the zero condition on $f$ is the copy of $V\rtimes S$ with $f=c=0$, since after setting $f=0$ the last coordinate is a direct abelian factor. The other condition gives $V^\vee\rtimes S$. Their vanishing spaces lie in different signs and the two kernels generate $R$.

Take $T\Le S$ acting without nonzero fixed vectors on either signed module, for example the group of norm-one multiplications of the extension of $E$ of degree $\dim V$. Its order is prime to $p$, and a nonidentity multiplication has invertible difference from the identity. Then $C_R(T)$ consists of the last coordinate, whereas the two smaller kernels have trivial centralizer of $T$. This works also in characteristic two. The mixed commutators account for the entire difference. In the proof below a third subgroup will force every functional under consideration to vanish on them.

\begin{lemma}\label{lem:flags-normalizer-centralizers}
Let $D$ be a perfect $p$-cover with kernel $R$ over one supported scalar $S$. Let $T\Le D$ be of order prime to $p$, with no common nonzero fixed vector in either moving sign. Suppose three occurrences $D_i$ over $S$ contain $T$ and the three vanishing spaces $\cV_D(D_i)$ have direct sum. Then
\begin{equation*}
    C_R(T)=\langle C_{R\cap D_i}(T):1\Le i\Le3\rangle.
\end{equation*}
\end{lemma}

\begin{proof}
Induct on the sum of the lengths of cut paths from $D$ to $D_1,D_2,D_3$. An empty path gives the assertion at once. We first prove it when all three lengths are one.

\textup{(1)}\enspace \emph{Lifting one functional.} Suppose a homomorphism $\alpha:C_R(T)\to k$ vanishes on the three indicated subgroups. Center each defining cocycle at the origin fixed by its occurrence.
Write $\lambda_i$ for that centered cocycle, $K_i$ for the kernel of its translation on $R$ and $R_i=P_{D_i}$. We have $C_R(T)\Le K_i$ because the translation of an element centralizing $T$ is $T$-fixed. Indeed the centered cocycle is zero on $T$, and conjugating the translation by an element of $T$ applies its scalar. The group $K_i$ normalizes $D_i$ since $D_i$ is the terminal of the zero stabilizer.
In particular $R_i\triangleleft K_i$ and $[K_i,D_i]\Le R_i$. Thus $T\Le D_i$ acts trivially on $K_i/R_i$. By Lemma~\ref{lem:flags-cycles-complements} we have
\begin{equation*}
    K_i/R_i=(K_i/R_i)^T\simeq C_{K_i}(T)/C_{R_i}(T)
                          =C_R(T)/C_{R_i}(T).
\end{equation*}
Hence $\alpha$ gives a homomorphism $\alpha_i:K_i\to k$ through $K_i/R_i$. It is invariant under $D_i$ since $[K_i,D_i]\Le R_i$.

On $K_i\cap K_l$ the two maps agree. Their difference is $T$-invariant and kills the whole $T$-centralizer, so any nonzero image would contradict the surjection of centralizers onto the fixed points of that image, again by Lemma~\ref{lem:flags-cycles-complements}.

\textup{(2)}\enspace \emph{Accounting for mixed commutators.} The joint translation image of the three defining names is full by independence and Lemma~\ref{lem:flags-names-translations}.
In particular $K_1K_2=R$. Let $K_0=K_1\cap K_2$ and denote the common restriction to it by $\alpha_0$. It is invariant under $R$, because its two extensions are homomorphisms on $K_1$ and $K_2$. By the commutator identities and this invariance the following function is additive in each argument
\begin{equation*}
    (a,b)\longmapsto\alpha_0([a,b]),\qquad a\in K_1,\quad b\in K_2.
\end{equation*}
It vanishes if one argument belongs to $K_0$, since the corresponding commutator belongs to the derived group of $K_2$ or $K_1$.
Thus its value depends only on the two classes modulo $K_0$. Now use the third group. The map $\lambda_3$ on $K_0$ is onto since we may prescribe zero translations for the first two names and any translation for the third. Multiply $a$ and $b$ separately by elements of $K_0$ to make both new arguments lie in $K_3$. Their commutator lies in $K_0\cap K_3$, where $\alpha_0$ agrees with $\alpha_3$. The homomorphism $\alpha_3$ kills it.

Consequently $\alpha_1,\alpha_2$ paste to a homomorphism on $R$. Explicitly assign $\alpha_1(a)+\alpha_2(b)$ to $ab$. Agreement on $K_0$ gives independence of the expression, and commuting a factor across the other costs a commutator of zero evaluation.
For $i=1,2$ the restriction to the normal subgroup $K_i$ is $\alpha_i$, invariant under $D_i$. Conjugation by $R$ preserves any homomorphism from $R$ to $k$. Hence $D=R D_i$ preserves this restriction. Since $K_1K_2=R$, the homomorphism on $R$ is $D$-invariant.

Such an invariant homomorphism on $R$ is zero. A nonzero one gives, after quotienting by its kernel, a central elementary extension of the scalar splitting by Lemma~\ref{lem:chart-extensions-scalar-extensions}, contradicting perfection.
Thus $\alpha=0$. Testing homomorphisms to $k$ suffices by the same maximal-subgroup property used in Lemma~\ref{lem:flags-normalizer-lower-kernel}.

\textup{(3)}\enspace \emph{Longer cut paths.} If one path, say the first, has length greater than one, let $D'$ be its first cut at a name $t$. The name stays nonzero on $D_2,D_3$ by directness.
For $i=2,3$ put $D_i'=(D_i\cap D')^\infty$. By Lemma~\ref{lem:flags-names-exchange}, this is an occurrence of $D'$ of the original $i$th length, and its vanishing space there is the restriction of $\cV_D(D_i)$.
Each $D_i'$ contains $T$ because the corresponding intersection covers $S$, contains $T$ and has $p$-group quotient by its terminal.

In $D'$ the three groups $D_1,D_2',D_3'$ again have vanishing spaces in direct sum. Indeed restrict a putative relation further to $D_1$. The sum of the two old terms from $D_2,D_3$ must belong to $\cV_D(D_1)$, so both old terms are zero by the original directness.
Induction inside $D'$ proves that $C_{P_{D'}}(T)$ is generated by subgroups of the required three centralizers. Now apply induction inside $D$ with the first path shortened to $D'$ and the other two unchanged.
The first vanishing space only shrinks. To see termination, let $s_1,s_2,s_3$ be the original lengths, with $s_1>1$. Both calls reduce the total cut length. In $D'$ the first path has lost one step, while for the second call in $D$ the total is only $1+s_2+s_3$. This proves the claim.
\end{proof}
\fi

\section{Generation in the normalizer}\label{sec:normalizers-torus}
\ifoutline\else

We return to the diagram of Figure~\ref{fig:three-inputs}. To recover the remaining part of the kernel we will use an actual coprime subgroup at the top vertex $y$. It will distinguish its terminal even among all possible choices at the same frame.

\begin{lemma}\label{lem:flags-normalizer-torus}
On a full complement of dimension at least two some scalar subgroup of order prime to $p$ has no nonzero fixed vector on either sign. Let $X\Ge B$ be a full frame with the stated exterior spare. If $T\Le H$ of order prime to $p$ projects into $S_X$ and has this property off $X$, there is a unique allowed terminal in the relative source at $X$ containing $T$.
For $X\Le Y$ and such $T_Y\Le T_X$, the terminals are incident.
\end{lemma}

\begin{proof}
Partition the complement into blocks of dimension two, using one three-dimensional block if needed. On each block of dimension $e$ take multiplication by the norm-one elements of $\F_{q^e}$.
This is a determinant-one action of order $(q^e-1)/(q-1)$ prime to $p$. Every nonidentity multiplication has invertible difference from one, as does its dual. The product of the block groups works.

The quotient of $H\cap\pi^{-1}S_X$ by its perfect terminal $H[X]$ is a $p$-group, so $T\Le H[X]$. Take any allowed terminal inside $H[X]$ by Proposition~\ref{thm:flags-lifts-retention}.
Lift $\pi(T)$ in it and then use conjugacy by the kernel of $H[X]$ from Lemma~\ref{lem:flags-cycles-complements} to put the actual $T$ into a conjugate terminal.

At every activation of a chain ending in a terminal containing $T$, each chosen moving origin is $T$-fixed. Two fixed origins would differ by a vector fixed for the linear action of $T$, which is zero. Thus the choice, when possible, is forced at each step. Induction through the word proves uniqueness.
For nested frames compare the prefixes in the proof of Lemma~\ref{lem:flags-lifts-synchronization}. Both the restricted old and the new origin at each step are fixed by $T_Y$, so they agree on the new moving quotient.
The remaining coordinates vanish on the new prefix by perfection of that prefix. This proves the nested terminal assertion without requiring $T_Y$ itself to be perfect.
\end{proof}

We will use the norm-one groups in this proof as finite tori. The determinant of multiplication is the field norm. Its image is all of $E^\times$, since in the cyclic group of order $q^e-1$ it is the power $(q^e-1)/(q-1)$. This also verifies the order used in the example above.

One must keep the distinction between the image and the lift of such a group. In the example $V\rtimes S$ of Chapter~\ref{ch:placements} take the zero frame and $m\Ge1$. Conjugate a lifted torus fixing the origin by a nonzero translation $a$. The new torus has the same scalar image and fixes $a$. Its unique terminal is now $\{(a-ga,g):g\in S\}$ instead of the copy of $S$ fixing the origin.

\begin{proposition}\label{thm:flags-normalizer-generation}
For the three compatible intermediate blocks between $z$ and $y$ one has
\begin{equation*}
    L_z(y)=\langle L_{z_1}(y), L_{z_2}(y), L_{z_3}(y)\rangle.
\end{equation*}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Scalar images.} By Proposition~\ref{thm:flags-lifts-retention}, each image is the full setwise stabilizer of $Y$ inside the scalar off its own lower frame.
In paired coordinates the image for $z$ consists of arbitrary invertible blocks on $Y$ off $U$ and outside $Y$, with product of determinants one. Choose bases adapted to all three $F_i$.
Every elementary addition inside the first block misses at least one of the three $F_i$. Elementary additions in the second miss them all. Diagonal determinant corrections on a single axis of each part also miss a block.
These elements generate the required image by elimination. If the inner block is empty the exterior scalar suffices.

\textup{(2)}\enspace \emph{The kernel modulo the ordinary restriction.} Put
\begin{equation*}
    \begin{gathered}
        D=A_z[Y],\quad D_i=A_{z_i}[Y],\quad P=P_{A_z},\quad P_i=P_{A_{z_i}},\\
        R=P_D,\quad R_i=P_{D_i},\quad J=P\cap N_H(A_y),\quad J_i=P_i\cap N_H(A_y).
    \end{gathered}
\end{equation*}
Here $J$ and the $J_i$ are the kernels on the normalizers to be compared. The group $R$ is normal in $P$ by Lemma~\ref{lem:chart-frames-restriction}. An element of $P$ transports $A_y$ to another allowed terminal over $Y$ in $A_z$.
Its motion can be corrected by $R$ using Proposition~\ref{thm:flags-lifts-retention} at $Y$ within the relative source of $A_z$. Thus $P=R J$. Likewise $P_i=R_i J_i$ with $R_i\Le R$.
By Lemma~\ref{lem:flags-normalizer-lower-kernel} the map $J\to P/R$ now gives
\begin{equation*}
    J/(J\cap R)\simeq P/R=\langle P_i R/R:1\Le i\Le3\rangle
                         =\langle J_i R/R:1\Le i\Le3\rangle .
\end{equation*}
Consequently $J=(J\cap R)\langle J_1,J_2,J_3\rangle$. We still have to generate $J\cap R$ inside $J$.

\textup{(3)}\enspace \emph{The remaining kernel.} Choose $T\Le A_y$ lifting a coprime subgroup with no fixed moving vector on the complement of $Y$, by Lemma~\ref{lem:flags-normalizer-torus} and Lemma~\ref{lem:flags-cycles-complements}. We have
\begin{equation*}
    R\cap J=P_{A_y} C_R(T).
\end{equation*}
Indeed for $a\in R\cap J$, the conjugate $aTa^{-1}$ lies in $A_y$ and projects isomorphically to the same subgroup as $T$. Correct by $P_{A_y}$ to normalize $T$ by coprime conjugacy.
The corrected element has trivial scalar. It centralizes $T$ since the projection is injective on $T$. Conversely any element centralizing $T$ in $R$ fixes the frame $Y$ and preserves the unique allowed terminal at $Y$ containing $T$. The same identity holds at each $D_i$.

All $D_i$ contain $A_y$ and are occurrences in $D$ by Lemma~\ref{lem:flags-normalizer-persistence} and Lemma~\ref{lem:flags-names-ordinary-restriction}.
The direct sum in Lemma~\ref{lem:flags-normalizer-two-blocks} gives the hypotheses of Lemma~\ref{lem:flags-normalizer-centralizers}. Thus $C_R(T)$ is generated by the $C_{R_i}(T)\Le J_i$.
Since $P_{A_y}$ belongs to every $J_i$, the remaining kernel is generated as well. Combining with the scalar images gives the desired equality.
\end{proof}
\fi

\section{Stability at every larger vertex}\label{sec:normalizers-stability}
\ifoutline\else

We now introduce the invariance condition used for the coefficients. We will usually have the system only on part of our source, for example an interval of ranks. The groups in the test are still defined using the entire original source.

\begin{definition}\label{def:flags-normalizer-stability}
Use an $H$-equivariant covariant system of finite abelian $p$-groups on an invariant range of vertices containing $x=(X,A_x)$. Equivariance means that transports commute with incidences and compose as the group action.
For $z\Le x$ a coefficient $v\in M(x)$ is \emph{strongly stable at $z$} if, writing $i_{xy}$ for incidence, we have
\begin{equation*}
    g\,i_{xy}(v)=i_{xy}(v)
     \qquad\text{for every } y\Ge x\text{ in the range and every }g\in L_z(y).
\end{equation*}
This includes $y=x$. The anchor is $x$ and any such $z$ is called a support for $v$. At a larger $y$ the tested element $g$ need only fix $y$ and lie in $A_z$. It may move $x$. The supporting vertex $z$ may lie below the range. Put
\begin{equation*}
    \Gamma_x=N_H(A_x),\qquad
    G_x=\Gamma_x\cap \pi^{-1}\SL_E(X\ominus B),
\end{equation*}
using the scalar supported on the paired part of $X$ off the base. In particular $G_x$ includes the kernel of the scalar action in $\Gamma_x$. By Proposition~\ref{thm:flags-lifts-retention} this is a full preimage surjecting to that supported group.
\end{definition}

The requirement at the larger vertices is essential. For example take the ordinary source of $H=\SL_E(V)$ with zero base. At a frame $W$ take the permutation space over $k$ on all its full rank-one subframes, with inclusion of letters as incidence. The terminal at $W$ fixes every letter there. Take $z$ at rank zero and $x$ at a paired axis $X$. The single letter at $x$ is fixed by $L_z(x)$. At a rank-two frame $Y$ containing $X$, however, the group $L_z(y)$ can send this letter to a different axis in $Y$. Its image fails the test at $y$.

\begin{lemma}\label{lem:flags-normalizer-stability-rules}
When $z$ is in the range, the image at $x$ of a coefficient at $z$ fixed by $A_z$ is strongly stable at $z$. Strong stability passes from $z$ to any intermediate support $z\Le z'\Le x$. Transport by $g\in\Gamma_x$ carries stability at $z$ to stability at $gz$. Stability at all three compatible intermediate vertices $z_i$ inside $x$ implies stability at $z$.
\end{lemma}

\begin{proof}
In the first case an element of $L_z(y)$ fixes $z$ and $y$ and acts trivially on the indicated source entry, so fixes its incidence at $y$. The second assertion follows by inclusion $A_{z'}\Le A_z$.
For transport use $g L_z(y)g^{-1}=L_{gz}(gy)$ and invariance of the permitted range. For the last assertion apply Proposition~\ref{thm:flags-normalizer-generation} at every $y\Ge x$, since the compatible intermediate vertices up to $x$ also lie below such $y$.
\end{proof}

The last assertion has the following useful consequence. Suppose we have a compatible family of vertices indexed by subsets of a set of mutually orthogonal blocks over a common frame. A larger subset gives a larger vertex. A coefficient strongly stable whenever at most two blocks are omitted is strongly stable at the common lower vertex. Indeed if we omit $r\Ge3$ blocks, take any three of the omitted blocks and restore one of the three in turn. By induction on $r$ each of the three tests holds. The previous lemma removes the restored blocks. We will apply this observation to the input blocks of a matching.
\fi

\section{Compressing the support at a fixed anchor}\label{sec:normalizers-fixed-vertex}
\ifoutline\else

Consider $t$ disjoint pairs of axes in a support. We would like to move them into $t/2$ output pairs without changing the coefficient, or at least to express it as a sum of coefficients so obtained. No matching can perform all these moves. The method of \citet[Appendix~U.1]{HJSub26} provides additional private outputs and compares three such choices.

Here we will use just one graph. Its matchings can leave inputs unmatched, in which case we leave the corresponding blocks in place. In the weighted sum we can prescribe any two inputs to be matched. For each pair this gives a different expression for the same element. The last observation of the preceding section then gives the support required for that element. In particular we do not need one matching covering all the selected inputs.

\begin{lemma}\label{lem:flags-normalizer-fixed-vertex}
Use the system in Definition~\ref{def:flags-normalizer-stability} and suppose $M(x)$ has pure degree at most $d$ under $G_x$. Take $d$ integral, as we may by rounding down. Write
\begin{equation}\label{eq:anchor-constants}
    D=16d+2,\qquad t=100000D.
\end{equation}
If $v\in M(x)$ is strongly stable at $z\Le x$ and
\begin{equation*}
    \rank X-\rank Z\Ge 2t+2,
\end{equation*}
where $Z$ is the frame of $z$, then $v$ is a sum of coefficients at the same $x$, each strongly stable at a vertex below $x$ of relative rank less than $2t$. All summands lie in the additive $G_x$-span of $v$. In particular an invariant subgroup containing $v$ retains the decomposition.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Frames for one reduction.} Suppose the current support has relative rank $u\Ge2t$. Choose a full core $W_0$ in $Z$ containing $B$ and split the rest of $Z$ into $t$ paired input blocks of rank two.
Write $I_i$ for input $i$. In $X$ off $Z$ reserve $t/2$ output blocks $O_j$ and $t/2$ auxiliary blocks $U_j$, all of rank two. This uses $2t$ axes. The remaining part of $X$ off these blocks and $Z$ has rank at least two. Split it into pairs with at most one triple. Do the same outside $X$.

Use the graph constructed in Lemma~\ref{lem:flags-matching-neighbors} from the inputs to the outputs. Its edges can be colored with sixteen colors so that each color is a matching. In that proof each of eight bijections assigns every input to one of two slots at an output. Color an edge by its bijection and its slot, retaining one color per edge after removing parallel edges. The edges of that color use distinct inputs by the definition of a map and distinct outputs by injectivity.
Choose a common coordinate identification on the rank-two blocks. To the edge $(i,j)$ assign the block cycle $(I_i,O_j,U_j)$ if $p\ne3$ and the interchange $(I_i,O_j)$ if $p=3$. These have determinant one since the blocks have even rank. Each has order prime to $p$ and sends its input to its output. All edges of a matching give disjoint permutations, since the auxiliary block belongs to the output.

\textup{(2)}\enspace \emph{A compatible family of actual terminals.} Put one norm-one torus on each block off $W_0$ as in Lemma~\ref{lem:flags-normalizer-torus}, using identical tori in the matched coordinates.
Lift the subproduct off $Z$ inside $L_z(x)$, possible by Proposition~\ref{thm:flags-lifts-retention} and Lemma~\ref{lem:flags-cycles-complements}.
Its part off $X$ lies in $A_x$ because the quotient of $\Gamma_x\cap\pi^{-1}S_X$ by $A_x$ is a $p$-group. Indeed $A_x$ is normal there and covers $S_X$. The full scalar torus product preserves $X$ setwise, so lift it in $\Gamma_x$, correcting by the kernel there to agree with the first lift on the prescribed subproduct.

For each union $C$ of $W_0$ with any collection of the blocks in $X$ use the terminal containing the corresponding lifted torus off $C$. Existence, uniqueness and nesting are given by Lemma~\ref{lem:flags-normalizer-torus}. To see why these choices give the original vertices $z$ and $x$, let $\widehat T$ be the lifted product and $\widehat T_C$ its subproduct on the blocks off $C$. Then
\begin{equation*}
     \widehat T_Z\Le L_z(x)\Le A_z,\qquad
     \widehat T_X\Le A_x .
\end{equation*}
Uniqueness gives the two assertions. Moreover $C\Le C'$ implies $\widehat T_{C'}\Le\widehat T_C$. Thus the vertices are incident whenever the frames are nested.

\textup{(3)}\enspace \emph{Actual permutations and their degrees.} Fix an order of colors. Within a color the disjoint block permutations commute and normalize the scalar torus product. The group generated by that product and these cycles is of order prime to $p$, since the torus is normal and the quotient is an image of the product of cycle groups.
Lift this group in $\Gamma_x$, matching the actual full torus lift by kernel conjugacy using Lemma~\ref{lem:flags-cycles-complements}. Each lifted block permutation $g_e$ belongs to $G_x$ and normalizes the designated torus, permuting its factors as prescribed.
Once the color lifts are chosen we keep all of them fixed. Every resulting product transports the designated actual terminals according to its scalar block permutation, by uniqueness in Lemma~\ref{lem:flags-normalizer-torus}.

For each color consider the operator on $M(x)$ given by
\begin{equation*}
    \prod_{e\text{ of that color}}\bigl(1+b_e(g_e-1)\bigr).
\end{equation*}
It is a polynomial of degree at most $d$ in the activation bits $b_e$. Indeed products of $d+1$ such differences vanish by the disjoint-block test of Lemma~\ref{lem:flags-type-coprime}, using the empty mark in the supported scalar and pure type $(0,d)$.
This holds at the full group exponent. Multiplication in the fixed color order now gives degree at most $16d=D-2$. No commutation across colors is needed.

\textup{(4)}\enspace \emph{Covering two specified inputs.} Let $b_i$ be the indicator of selection of input $i$ and $A$ the set of selected inputs. On a matching with indicators $x_{ij}$ put $b_e=b_i x_{ij}$ for $e=(i,j)$. Apply the ordered product from part~3 to $v$, obtaining a value $F(b,\xi)$ of degree at most $D-2$ in the matching indicators and also of degree at most $D-2$ in the selection bits. Here $\xi=(x_{ij})$ denotes the indicator array.

Take the integer weights of Lemma~\ref{lem:flags-matching-signed}, available since $10^{-4}t=10D$ by \eqref{eq:anchor-constants}. Write $f(b)=\mathbb E F(b,\xi)$ and $m_i=\sum_{j\sim i}x_{ij}$. For any $R\subseteq A$ of size at most two,
\begin{equation*}
    f(b)=\mathbb E\biggl[\biggl(\prod_{i\in R}m_i\biggr)F(b,\xi)\biggr].
\end{equation*}
Indeed insert the factors successively. Before each insertion the degree in matching indicators is at most $D-1$. In particular for $R=\{i,l\}$ the two steps are
\begin{equation*}
    \mathbb E F=\mathbb E[m_i F]=\mathbb E[m_l m_i F].
\end{equation*}
In the first equality use the signed law with the polynomial $F$, in the second with $m_i F$. Each $m_i$ is the indicator that $i$ is matched. Thus the same $f(b)$ is a sum with integer weights of actual translates using only matchings covering $R$. This works in the given abelian group, and $f(0)=v$ by total mass one. Also every value of $f$ lies in the additive $G_x$-span of $v$.

\textup{(5)}\enspace \emph{Removing more inputs.} For $R\subseteq A$ put
\begin{equation*}
    C(R)=W_0+\sum_j O_j+\sum_{i\notin R}I_i.
\end{equation*}
We claim strong stability of $f(b)$ at the designated vertex over $C(R)$. For $|R|\Le2$, use part 4. In each contributing translate the selected matched inputs go to their outputs, and all other inputs stay put. The scalar image of $Z$ is therefore in $C(R)$. The transported terminal is the designated one at the image frame. The active permutations are disjoint on the scalar even when the lifts were chosen in different colors. By transport and enlargement in Lemma~\ref{lem:flags-normalizer-stability-rules} each such translate has the required stability.

For $|R|\Ge3$ choose any three different $i$ in $R$. By induction each of the three vertices over $C(R\setminus\{i\})=C(R)+I_i$ gives stability. These vertices are compatible by the construction of part 2, including their two-block unions. Apply Proposition~\ref{thm:flags-normalizer-generation} at every required upper vertex. This proves the claim, in particular for $C=C(A)$.

\textup{(6)}\enspace \emph{Rank decrease.} Reduce the polynomial $f$ on the bits by $b_i^2=b_i$ and expand in the complementary bits $1-b_i$. Every coefficient of this expansion is an integral combination of values with at most $D-2$ zero bits. More explicitly, with $\mathbf 1_J$ the indicator of $J$, subset inversion gives
\begin{equation*}
    v=f(0)
     =\sum_{\substack{T\subseteq\{1,\ldots,t\}\\ |T|\Le D-2}}
        \ \sum_{J\subseteq T}(-1)^{|T|-|J|}
                   f(\mathbf 1-\mathbf 1_J).
\end{equation*}
Indeed write $f(\mathbf 1-c)=\sum_T a_T\prod_{i\in T}c_i$. For $c=\mathbf 1_J$ the value is $\sum_{T\subseteq J}a_T$. The inner sum in the displayed formula recovers $a_T$ because the contributions of every proper subset of $T$ cancel. The argument holds over every abelian coefficient group. For the indicated values, $C$ consists of a core of relative rank $u-2t$, at most $D-2$ input pairs and all $t/2$ output pairs. Thus its relative rank is at most
\begin{equation*}
    (u-2t)+2(D-2)+t=u-t+2(D-2)<u.
\end{equation*}
Apply the construction again to each term whose support rank is at least $2t$. The anchor does not change, the spare increases, and the orbit span stays inside the original one. Induction on the rank proves the assertion.
\end{proof}

The matching calculation supplies an identity in the original coefficient group. Its use of sixteen colors bounds the degree before taking the weighted sum, while the two further degrees in $D$ allow the two matching indicators to be inserted. The induction on omitted inputs uses no further degree. We will use the resulting compression twice, on entering coefficients and on relations produced at the same anchors.
\fi
\space%
\fi

\ifnum\LastChapter>49
\chapter{First homology and homogeneous equations}\label{ch:homology}
\ifoutline\else
In the example at the beginning of Chapter~\ref{ch:support}, set $t_2=x_2+1$ and leave the other two bits unchanged. The equations become
\begin{equation*}
           t_1+t_2=0,\qquad t_2+t_3=0,\qquad t_1+t_3=1.
\end{equation*}
Each pair of local solution sets gives the same possible readings at the position they share. Nevertheless the three rows sum to zero over $\F_2$ whereas their right sides sum to one. In the character notation of Chapter~\ref{ch:support} the value of this relation in $\mathbb Q/\Z$ is $1/2$.

In our problem local witnesses also give characters. To extend them to a common prescription we must check \emph{all} relations on the rows, including ones using arbitrarily many frames. We follow \citet[Appendix~S.3]{HJSub26} in turning such a relation into a cycle of degree one. We will identify the ordinary zero-homology of the ambient coefficients already at two ranks above the completion bound for a single position.

The second half of the chapter develops a way to fill cycles by passing to simple quotients. It applies when a certain degree is bounded independently of the frame. We will also need the case in which that hypothesis can be obtained only after further operations on the coefficient system.
\fi

\section{The positions used by a row}\label{sec:horizontal-obstruction}
\ifoutline\else

For an edge $x<z$ in a decorated source we take coefficients at $x$. Its boundary with coefficient $u$ on the edge has entries $-u$ at $x$ and the image of $u$ at $z$. We use this convention for all covariant systems as in Chapter~\ref{ch:moments}. We use ordinary homology, in particular no augmentation in degree zero.

Write $E=\F_q$ for the scalar field, of characteristic $p$. Throughout the reduction to rows let $P=\cY(G,0)$ be the source of Definition~\ref{def:flags-lifts-source}, with the operating group $G$ of a single abelian exposure. The witness group may be different. Let $n_*$ be the dimension bound in Section~\ref{sec:flags-names}.

\begin{definition}\label{def:horizontal-obstruction-active}
Use the positions and operating cover of Definition~\ref{def:flags-rows-exposure}. Assume the scalar coverage of the point stabilizers and the thin grade bounds of that definition at every completion used below, with any inherited dimension requirement. In particular $r$ bounds the completion rank of each mark $\mu_y$, and $L_y(X)$ denotes the perfect point terminal at a completion $X$. Let $R_y$ be transported abelian $p$-groups, thin through the scalar for $L_y(X)$ at every such completion, and use $D_X\Le\bigoplus_{y\in Y_X} R_y$ for the current row groups. They are transported, extend by zero for comparable frames, and satisfy the row condition of Definition~\ref{def:flags-rows-row-condition} at parameters $a,D_0$ on the range used. In particular one may use the residual groups of Lemma~\ref{lem:flags-rows-residual} in place of the raw rows. We take $D_0\Ge n_*+a+4$ by enlargement.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Use $K=G$ and $m$ rounds of universal starts, where $m$ bounds the moving counts of all the positions. For $x=(X,A_x)$ call $y$ \emph{active} at $x$ when $y\in Y_X$ and $A_x\Le L_y(X)$.
\item Write $R=\bigoplus_{y\in Y}R_y$. Use the subgroups of $R$ and their quotient
\begin{equation}\label{eq:active-rows}
    M(x)=\bigoplus_{\substack{y\in Y_X\\ A_x\Le L_y(X)}} R_y^{A_x},
    \qquad D(x)=D_X\cap M(x),\qquad F(x)=M(x)/D(x).
\end{equation}
The support of a tuple is the set of positions with nonzero entries. In particular a row in $D(x)$ must vanish at all inactive positions of $Y_X$. Projecting arbitrary rows of $D_X$ to the active positions could give a larger group.
\end{enumerate}
\end{definition}

For example, if a row group on two positions is the diagonal of $\F_p^2$ and just the first position is active with trivial action there, the intersection in the definition is zero. Projecting the diagonal to that position would give all of $\F_p$.

\begin{lemma}\label{lem:horizontal-obstruction-pointing}
For each $y\in Y_X$, the terminal $L_y(X)$ is an occurrence of rank at most $m$ in $G[X]$. It contains an allowed terminal at $X$. At an active position $R_y^{A_x}=R_y^{L_y(X)}$. Incidence gives actual inclusions on $M,D$ and induced maps on $F$, all equivariant under the operating group.
\end{lemma}

\begin{proof}
The point stabilizer covers $S_X$ in $G[X]$ by Lemma~\ref{lem:flags-rows-point-terminal}. The relative grades for the kernel of $G[X]$ inherit thinness and the multiplicity bound by Lemma~\ref{lem:chart-orbits-inheritance}. Thus Lemma~\ref{lem:flags-names-cut} gives the occurrence and its rank. Take a minimal subgroup of this terminal over $S_X$. Retaining it in the original universal construction puts the resulting allowed terminal inside $L_y(X)$ by Proposition~\ref{thm:flags-lifts-retention}.

When $A_x\Le L_y(X)$, both cover the same scalar and this terminal acts on $R_y$ through that scalar. They therefore have identical fixed groups. In particular every $A_x$ acts trivially on each of $M(x),D(x),F(x)$. For $x\Le z$ over $X\Le Z$ the group $A_z$ is perfect, contained in $A_x$ and over $S_Z$. If $y$ is active at $x$, then
\begin{equation*}
    A_z\Le (L_y(X)\cap\pi^{-1}S_Z)^\infty=L_y(Z),
\end{equation*}
by Lemma~\ref{lem:flags-rows-point-terminal}. Thus $y$ stays active and its new fixed group contains the earlier one. The zero extensions of rows are genuine by hypothesis. These inclusions give the indicated maps on all three systems by taking intersections and quotients. Transport preserves all defining conditions.
\end{proof}

We use the activation argument of \citet[Appendix~S.3]{HJSub26} in two forms. First we need to put a given row into the system $D$, allowing a splitting of the row. Later we will already have a subgroup fixing a simultaneous assignment. We will then need to keep a given lower vertex.

\begin{lemma}\label{lem:horizontal-obstruction-activation}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Let $X$ have at least $D_0$ exterior axes. Every row in $D_X$ is a sum of rows in $D_X$ each of which extends by zero to a member of $D(x')$ for some vertex $x'$ over a frame $X'\Ge X$ with $\rank X'\Le\rank X+a$.
\item Now take $x=(X,A_x)$ and a finite tuple at positions of $Y_X$. Suppose a perfect subgroup of $A_x$ fixes all its positions and values individually, and maps onto the scalar off $X$ with at most $g$ extra paired axes protected inside the complement of $X$. At one upper vertex $x'\Ge x$ with $\rank X'-\rank X=g$ all these positions are active and their entries are fixed by $A_{x'}$, provided the rank is admissible. This includes simultaneous entries on fixed copies of thin coefficients and their transported pointwise subquotients.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Raw terms.} Apply the row condition with the entire complementary block and $G[X]$, using the identity local maps and no additional constraints. For one term take the enlarged frame $X'$ given by its common fixing subgroup $B$. For each occupied $y$, perfection puts $B$ inside $L_y(X')$ by Lemma~\ref{lem:flags-rows-point-terminal}.

Since the latter acts through the scalar, the term's values are fixed by that whole terminal. Retain one minimal subgroup of $B$ in the universal construction at $X'$. By Lemma~\ref{lem:horizontal-obstruction-pointing} and simultaneous retention in Proposition~\ref{thm:flags-lifts-retention}, the resulting terminal lies in every occupied $L_y(X')$. The term is in $M(x')$. Its zero extension is a row at $X'$, proving membership in $D(x')$.

\textup{(2)}\enspace \emph{Pointed terms.} Pad the protected axes to a frame $X'$ at the desired gap. Inside the given fixing group take a minimal subgroup $M'$ over $S_{X'}$. For the set $S$ of indicated positions, the same point-terminal argument gives
\begin{equation*}
    M'\ \Le\ A_x\cap\bigcap_{y\in S} L_y(X').
\end{equation*}
By part 2 of Proposition~\ref{thm:flags-lifts-retention}, the allowed terminal $A_{x'}$ retaining $M'$ lies in this entire intersection. In particular $x\Le x'$. On each occupied coefficient $M'$ and $A_{x'}$ have the same action image, since both cover $S_{X'}$ inside $L_y(X')$. This also holds on the stated copies and subquotients. Thus the values are fixed there.
\end{proof}
\fi

\section{Summing the ambient entries}\label{sec:homology-summation}
\ifoutline\else

We first work with the larger groups $M(x)$, where the positions are independent. Fix $y$. There need not be a distinguished full frame completing its mark. Sending all the entries to frames containing one fixed completion could cost a number of ranks proportional to the size of the mark. Instead we use all the minimum completions and compare them one pair at a time.

\begin{lemma}\label{lem:horizontal-obstruction-zero-chains}
If $w_0\Ge r+2$ and $n_*+4$ axes lie beyond the cutoff, summation in $R$ induces an isomorphism
\begin{equation*}
    H_0(P_{\Le w_0},M)\ \longrightarrow\ R.
\end{equation*}
In particular every zero-chain through $w_0$ with zero sum bounds through that same rank.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Over one completion.} Summation kills edge boundaries because the maps of $M$ are actual inclusions. The chain complex splits as a direct sum by positions, with zero group at any vertex where the position in question is inactive. Fix a position $y$ and a minimum full completion $C$ of $\mu_y$, of rank $c\Le r$.

At frames $X\Ge C$ the vertices where $y$ is active form exactly the relative source with host $L_y(C)$ at $C$. Indeed this is an allowed host by Lemma~\ref{lem:horizontal-obstruction-pointing}, and $L_y(C)[X]=L_y(X)$ by Lemma~\ref{lem:flags-rows-point-terminal}. An allowed terminal over $X$ contained in $L_y(C)$ is perfect, so it lies in $L_y(C)[X]$. Conversely $L_y(X)\Le L_y(C)$.

Under $L_y(C)$ split $R_y$ into a fixed group and elementary signed summands on the complementary space. At an active vertex over $X\Ge C$, the available entries at $y$ are exactly the fixed group and the entries of the respective signs on $X\ominus C$. Indeed the terminal covers $S_X$ and the remaining scalar has no nonzero fixed vector of either sign.

\textup{(2)}\enspace \emph{An additive class.} A fixed entry gives a single class on this relative cap by connectivity. For a nonzero vector in one signed summand impose its $E$-line on the corresponding list off $C$. The resulting suborder is nonempty and connected. Along each edge of it the vector is available at both ends, and the edge with this coefficient identifies the two classes. Both connectivity assertions follow from Theorem~\ref{thm:flags-lifts-interval} in degree zero, since the relative cap has height $w_0-c\Ge2$ and a single line has completion rank one.

Send zero to zero. For additivity in a signed summand take a paired frame off $C$ of rank at most two containing the span of the two vectors in that sign by Lemma~\ref{lem:chart-frames-completion}. Evaluate both vectors and their sum at one vertex over that extension by Proposition~\ref{thm:flags-lifts-retention}. Additivity on the fixed group holds already at the base. Adding the maps on the direct summands now gives
\begin{equation*}
    f_C:R_y\longrightarrow H_0(P_{\Le w_0},M).
\end{equation*}
At any active vertex over $X\Ge C$ it gives the class of each available entry. Indeed each component of that entry is available separately by part 1, and the vertex lies in the suborder used for that component.

\textup{(3)}\enspace \emph{Changing the completion.} Suppose $C,C'$ are minimum completions contained in a common full $U$ of rank at most $c+1$. For each full $X\Ge U$ through $w_0$, choose an active vertex over $X$. Then $f_C$ and $f_{C'}$ agree on $R_y^{L_y(X)}$ by part 2. These subgroups generate $R_y$. Indeed split at $U$ itself and add just one paired axis to $U$ to obtain each vector of a signed summand. This costs rank at most $c+2$.

All minimum completions are linked by such steps. The splittings chosen for different completions need not agree. Use Theorem~\ref{thm:flags-lifts-interval} in degree zero on the unrestricted source with mark $\mu_y$ through rank $c+1$. Here $b(\mu_y)=c$ and $g_0=1$ by \eqref{eq:interval-completion} and \eqref{eq:interval-spare}. Every minimum completion occurs and the marked order is connected. Project a path to its frames. The ranks alternate between $c$ and $c+1$ on strict steps, giving the required pairs. We use only the ordinary frames of this path. The active vertices used to compare the maps are chosen separately.

Finally every full frame containing $\mu_y$ contains a minimum completion by Lemma~\ref{lem:chart-frames-completion}. Thus the common map gives the class of each entry at any active vertex. This proves that summation followed by the direct sum of the common maps gives the identity on the classes of all zero-chains. The other composite is the identity on $R$ already by the construction on the separate summands.
\end{proof}

The two extra ranks can be necessary for this assertion about ambient coefficients. For example take $G=\SL_E(V)$ with one fixed position of mark zero and with $R_y=V$ the natural module. There are no decorations to choose, and $M(X)=X^+$ is the primal list. Thus $r=0$. Through rank one the base contributes zero, including on every edge, so
\begin{equation*}
         H_0(P_{\Le1},M)=
            \bigoplus_{\rank X=1}X^+.
\end{equation*}
Two rank-one frames can have the same primal line and different dual mates. A nonzero vector on this line and its negative in the two copies give a nonzero class with zero sum in $V$. Already at rank two the lemma rules this out.

Return to the rows of \eqref{eq:active-rows}. Exactness at the first vertex of each flag gives the short exact sequence
\begin{equation*}
    0\longrightarrow C_\bullet(P_{\Le w},D)
     \longrightarrow C_\bullet(P_{\Le w},M)
     \longrightarrow C_\bullet(P_{\Le w},F)
     \longrightarrow 0.
\end{equation*}
A relation among the rows that vanishes in zero-homology with coefficients in $M$ therefore comes from first homology with coefficients in $F$. We give the chain calculation to keep track of the two ranks at which we use this sequence.

\begin{proposition}\label{thm:horizontal-obstruction-compatibility}
Let $b\Ge0$ and put
\begin{equation*}
    b'=\max(b+a,r+2).
\end{equation*}
For $w\Ge b'$ suppose that the inclusion induces the zero map
\begin{equation*}
     H_1(P_{\Le b'},F)\longrightarrow H_1(P_{\Le w},F).
\end{equation*}
Require $\dim V\Ge\max(b+D_0,w+n_*+4)$. Suppose for all frames through $w$ there are characters on $D_X$ compatible under extension by zero between comparable frames. Then the characters at frames through $b$ annihilate every relation on their zero extensions in $R$.
\end{proposition}

\begin{proof}
Let the sum of finitely many rows at ranks at most $b$ be zero in $R$. By Lemma~\ref{lem:horizontal-obstruction-activation} split the rows into a zero-chain $d$ in $D$ at ranks at most $b+a$. Each term in a split is still in its original $D_X$, and its value under the character agrees with the value after activation. The sum of the entries of $d$ in $R$ is zero. By Lemma~\ref{lem:horizontal-obstruction-zero-chains} take a one-chain $c$ in $M$ at ranks through $b'$ with $\partial c=d$.

The projection $\bar c$ to $F$ is a cycle. By the hypothesis fill it through $w$. Lift the filling to a two-chain $e$ of $M$ there. Each chain entry uses its first vertex, so these lifts exist separately by surjectivity at the vertices. Then
\begin{equation*}
    c-\partial e\in C_1(P_{\Le w},D),\qquad
    \partial(c-\partial e)=d,
\end{equation*}
where $P$ is the decorated source. Indeed the image of $c-\partial e$ in $F$ is zero, so its entry at every edge belongs to $D$ at the first vertex of that edge. The equality for its boundary follows from $\partial^2=0$.

At a decorated vertex restrict the character on its ordinary $D_X$ to $D(x)$. These restrictions annihilate all one-chain boundaries by agreement on comparable frames. Thus their sum on $d$ is zero. By the agreement at activation, this sum is precisely the sum of the original character values on the proposed relation.
\end{proof}

This calculation does not require injective maps in $F$. The next argument gives a way to prove the zero transition when a degree bound is available. We use it later on auxiliary systems associated with the rows.
\fi

\section{Cosets as placements of coefficients}\label{sec:horizontal-letters}
\ifoutline\else

In the argument of \citet[Appendix~S.8]{HJSub26}, an entry first given at a large frame may have small support. Suppose $v\in F(x)$ has support $z\Le x$ in the sense of Definition~\ref{def:flags-normalizer-stability}. We want to use this coefficient at a new vertex $y$ that can accommodate a copy of the support.

We record a move $h$ taking $z$ below $y$, up to right multiplication by the terminal $A_z$. In this coset we can still move the rest of the anchor $x$. We first show that this gives an unambiguous value at $y$.

From now on the symbol $F$ denotes a general system, with no presentation as a quotient of row groups assumed. All the ranks are relative to one fixed base.

\begin{definition}\label{def:horizontal-letters-pure-interval}
Use a relative source $P=\cY(H,B_0)$ over $E=\F_q$ with scalar map $\pi$ on $H$, and write $k=\F_p$. A frame denoted by $X$ at $x$ is its variable part in the paired complement of $B_0$.

Thus ranks are relative and $S_X$ here means the complementary scalar off $B_0+X$. Write $\SL(X)$ for the scalar \emph{on} $X$, acting trivially elsewhere. In restrictions such as $H[X]$ we include the fixed $B_0$ in the frame. Work through a finite upper cutoff with at least $n_*+4$ exterior axes.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A system $F$ consists of finite abelian $p$-groups with covariant incidences and an $H$-action by transport commuting with all incidences. At $x$ let $\Gamma_x=N_H(A_x)$, the stabilizer of the vertex by Proposition~\ref{thm:flags-lifts-retention}. Require $A_x$ to act trivially on $F(x)$. From a given rank $b_0$ on, require pure degree at most $d$ on the preimage of $\SL(X)$ inside $\Gamma_x$. This preimage covers $\SL(X)$ by the same proposition.
\item For $z\Le x$ we say that $v\in F(x)$ is \emph{stable at $z$}, always in the strong sense, if for every $y\Ge x$ in the range, including $x$ itself, its image is fixed by $A_z\cap\Gamma_y$. A value transported from $F(z)$ has this property since $A_z$ acts trivially at $z$. Stability is useful also when $v$ has no specified preimage in $F(z)$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:horizontal-letters-letter}
Fix an \emph{anchor rank} $B\Ge b_0$. Use a finite index family $\alpha=(x,z,v)$ with $z\Le x$, $\rank x=B$, $\rank z\Le s_0\Le B$, and $v\in F(x)$ stable at $z$. Treat the indices as fixed, including when two have identical values. For each index choose dual ordered bases of the paired frame $Z$ of $z$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item An \emph{actual letter} at a vertex $y$ of rank at least $B$ is an index $\alpha$ and a left coset $hA_z$ with $h\in H$ and $hz\Le y$. Its lower vertex is $hz$. The representative need not initially send $x$ below $y$. Its ordinary endpoints are the two ordered basis lists mapped by $\pi(h)$, equivalently a paired embedding of $Z$ into $Y$.
\item For a paired frame $U$, let $L_{\mathrm{free}}(U)$ be the free $k$-space on the indices and all their paired embeddings of the corresponding $Z$ into $U$. The basis elements are called \emph{ordinary letters} at $U$. Paired embeddings preserve all primal-dual pairings. In particular the images of the basis lists remain dual to one another.
\end{enumerate}
\end{definition}

Since $\pi(A_z)$ fixes both lists of $Z$ pointwise, the ordered endpoints depend only on the coset. All the placed letters of a given index are kept separate at this stage. Even after evaluation we allow integral combinations, since the coefficients can have exponent greater than $p$.

\begin{lemma}\label{lem:horizontal-letters-evaluation}
For an actual letter at $y$ choose a representative $h$ with $hx\Le y$. Its value in $F(y)$ is
\begin{equation*}
    \operatorname{ev}_y(\alpha,hA_z)=F(hx\Le y)(hv).
\end{equation*}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Such a representative exists and the value is independent of the choice. The values commute with all further incidences and with left transport of cosets by $H$.
\item Every ordinary letter at $Y$ has an actual letter at $y$ giving those ordered endpoints.
\item For any sum of actual letters at $x'$ of rank at least $B$, if all their lower vertices are below $z'\Le x'$, the evaluated sum is stable at $z'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Choice and independence.} Put $u=hz$. Since $A_u h=hA_z$, we can adjust $h$ on the left by $A_u$. Between $u$ and $y$ choose a vertex of rank $B$. The terminal $A_u=hA_z h^{-1}$ acts transitively on all vertices of rank $B$ above $u$ by Proposition~\ref{thm:flags-lifts-retention}. Thus some element of $A_u$ takes $hx$ to our intermediate vertex.

For two such representatives put $b=h_2h_1^{-1}\in A_u$. By intermediate-vertex transitivity in part 4 of Proposition~\ref{thm:flags-lifts-retention}, choose $c\in A_u\cap\Gamma_y$ matching $h_1x$ to $h_2x$. Then $c^{-1}b\in A_u\cap\Gamma_{h_1x}$ fixes $h_1v$ by stability, so $h_2v=ch_1v$. Apply stability once more at $y$ to get
\begin{equation*}
    F(h_2x\Le y)(h_2v)
       =c\,F(h_1x\Le y)(h_1v)=F(h_1x\Le y)(h_1v).
\end{equation*}
Incidence uses the same representative at a larger vertex. Transport uses the left-translated representative, with the original index unchanged.

\textup{(2)}\enspace \emph{Realizing prescribed lists.} Extend the paired embedding to a scalar in the complement of $B_0$ by extending paired bases and correcting the determinant on a spare axis. Lift it in $H$. At the resulting endpoint frame choose a lower vertex of $y$ by Proposition~\ref{thm:flags-lifts-retention}. The kernel of the host restricted at that frame conjugates the transported lower terminal to the chosen one. This does not change either ordered list. Multiplying the lift on the left by this kernel element gives the desired coset.

\textup{(3)}\enspace \emph{Stability of a sum.} At every $y\Ge x'$, an element of $A_{z'}\cap\Gamma_y$ belongs to the terminal at each of the lower vertices. It therefore fixes each coset by left multiplication. The assertion follows by part 1.
\end{proof}
\fi

\section{What a simple quotient detects}\label{sec:homology-simple-test}
\ifoutline\else

At one high vertex we shall test the letter values by a simple quotient for the whole stabilizer. By a simple quotient of an abelian group with operators we mean a nonzero quotient with no proper nonzero invariant subgroup. Only its kernel will need to be transported. We will see that the test forgets both the choice of terminal over a frame and the choice of lift of the lists.

\begin{definition}\label{def:horizontal-letters-simple-test}
Let $P_F(y)\Le F(y)$ be generated by all actual letter values at $y$ of rank at least $B$, and set $P_F(y)=0$ at smaller ranks. It is a transported subsystem by Lemma~\ref{lem:horizontal-letters-evaluation}. Choose a rank $r>B$ in range and a vertex $y_*$ of that rank where $P_F(y_*)\ne0$.

Take a simple $\Gamma_{y_*}$-quotient $q_*:P_F(y_*)\to Q_*$. At every vertex $y$ of rank $r$ use the transported kernel and write $q_y:P_F(y)\to Q_y$ for the quotient. For $w$ of rank between $B$ and $r$ choose a vertex $y\Ge w$ of rank $r$. The test at $w$ using $y$ is
\begin{equation*}
    P_F(w)\xrightarrow{\,P_F(w\Le y)\,}P_F(y)
                    \xrightarrow{\,q_y\,}Q_y.
\end{equation*}
We compare the kernels of these tests without choosing identifications between all their targets.
\end{definition}

The kernel of the scalar map on $\Gamma_y$ may move a letter, but will act trivially on a simple quotient. We have to show that it can realize any change of a placed letter preserving the ordered endpoints and index. Merely finding an element of $\ker\pi$ that achieves the change could move the vertex $y$ at which the test is made.

\begin{lemma}\label{lem:horizontal-letters-tested}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The kernel $K(w)$ of the test at $w$ is independent of the upper choice. The kernels form a transported subsystem on $[B,r]$, and the quotient system $P_F(w)/K(w)$ has injective incidences there.
\item The simple $Q_y$ is elementary and the scalar kernel of $\Gamma_y$ acts trivially. The resulting $\SL(Y)$-module is semisimple of pure degree at most $d$. The test on letter values at $y$ induces an $\SL(Y)$-equivariant map
\begin{equation*}
    e_y:L_{\mathrm{free}}(Y)\longrightarrow Q_y.
\end{equation*}
\item Fix $a_0$ with $B\Le a_0<r$. For any paired $U$ of rank at most $a_0$ put
\begin{equation*}
    K_{\mathrm{free}}(U)=\ker\bigl(
      L_{\mathrm{free}}(U)\xrightarrow{\iota_*}L_{\mathrm{free}}(Y_*)
                            \xrightarrow{e_{y_*}}Q_*
    \bigr),
\end{equation*}
using any paired embedding $\iota:U\to Y_*$. The kernel is independent of $\iota$. On $[B,a_0]$ the system $P_F/K$ is naturally the pullback, by forgetting the decoration, of $L_{\mathrm{free}}/K_{\mathrm{free}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Genuine test kernels.} At a fixed rank the host is transitive by scalar motion of the ordinary frames followed by the kernel orbit on terminals at a fixed frame (see Proposition~\ref{thm:flags-lifts-retention}). Thus transporting the invariant kernel of $q_*$ is well defined. Above $w$ the possible test vertices are transitive under $A_w$ by part~4 of Proposition~\ref{thm:flags-lifts-retention}, and this group fixes $P_F(w)$ pointwise. Hence all choices give the same kernel. For comparable $w\Le w'$ choose one test vertex above $w'$ for both. Then $K(w)$ is exactly the inverse image of $K(w')$. Transport gives the same statement on the entire orbit.

\textup{(2)}\enspace \emph{Forgetting the decorations in the test.} A simple nonzero quotient of a finite abelian $p$-group with operator action is killed by $p$, since its subgroup killed by $p$ is nonzero and invariant. The normal $p$-kernel acts trivially by Lemma~\ref{lem:flags-type-type-rules}. The supported scalar $\SL(Y)$ is normal in the scalar image, the setwise frame stabilizer. Translating any simple submodule for this normal subgroup gives a sum of simple submodules spanning $Q_y$ by simplicity for the whole group. The pure degree bound follows because $Q_y$ is a subquotient of $F(y)$.

Take two actual letters of the same index at $y$ with cosets $h_1A_z,h_2A_z$ and the same ordered endpoints. Then $\pi(h_2^{-1}h_1)$ fixes both lists of $Z$ pointwise, so choose $a\in A_z$ with this scalar. Now
\begin{equation*}
    g_0=h_2 a h_1^{-1}\in\ker\pi,\qquad
    g_0 h_1 A_z=h_2 A_z,\qquad g_0 h_1 z=h_2z=:u.
\end{equation*}
The element $g_0$ need not fix the receiving vertex $y$.

Both $g_0y$ and $y$ have frame $Y$ and lie above $u$. Correct $g_0y$ to $y$ by a kernel element of $A_u[Y]$ using Proposition~\ref{thm:flags-lifts-retention} in the lower host. This correction fixes the second coset since $A_u=h_2A_zh_2^{-1}$. Thus an element of $\Gamma_y\cap\ker\pi$ takes the first letter to the second. It is invisible in $Q_y$. All ordinary letters occur by Lemma~\ref{lem:horizontal-letters-evaluation}, so the descended linear map exists, and the full normalizer lifts of $\SL(Y)$ give its equivariance.

\textup{(3)}\enspace \emph{The same diagram.} Any two embeddings of $U$ into $Y_*$ differ by an element of $\SL(Y_*)$, since $\rank U\Le a_0<r$ leaves at least one axis to correct the determinant. Part 2 gives independence of the kernel. In particular the kernels form an ordinary system, since an embedding into $Y_*$ can be composed with any preceding placement. For $w$ of frame $W$ choose a test vertex $y\Ge w$ then transport that vertex to $y_*$. This induces a paired embedding of $W$ into $Y_*$.

A sum of actual letters at $w$ maps to zero precisely when its ordinary endpoint sum, with coefficients reduced modulo $p$, belongs to $K_{\mathrm{free}}(W)$. Thus the map sending an actual letter to its ordinary letter induces
\begin{equation*}
    P_F(w)/K(w)\ \simeq\ L_{\mathrm{free}}(W)/K_{\mathrm{free}}(W).
\end{equation*}
Well-definedness and injectivity both follow from the zero-test criterion for sums, and surjectivity follows by Lemma~\ref{lem:horizontal-letters-evaluation}. The map commutes with incidences by unchanged ordinary endpoints and part 1. More generally, transport by $h$ takes each ordered list to the list moved by $\pi(h)$, so these identifications also respect transport.
\end{proof}
\fi

\section{Lifting the ordinary relations}\label{sec:homology-regeneration}
\ifoutline\else

It remains to understand the kernel on actual letters. We shall know that the ordinary relations are generated on small frames. A collection of ordered lists on one such frame need not come to us on a single decorated vertex there. To move among different decorations we use the paths of \citet[Appendix~S.1]{HJSub26}. With the support bound for one-cells in Chapter~\ref{ch:placements}, one extra rank suffices. In this step we must be able to stay below a given decorated vertex. Recall the affine example in Figure~\ref{fig:affine-choices}.

\begin{lemma}\label{lem:horizontal-obstruction-base-path}
In a relative source $\cY(H,W)$ any two vertices at the base frame $W$ are joined by a path of base vertices with each consecutive pair below a common vertex of relative rank at most one. If a vertex $v$ is prescribed above both endpoints, one can require $u\Le v$ at every vertex $u$ on the path, including all these common upper vertices. Require $n_*+4$ axes outside $W$ and in the latter case $n_*+2$ outside the frame of $v$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Tagged paths.} Lift the endpoints to tagged base starts, in the prescribed case taking starts fixed by $A_v$. Such lifts exist by Proposition~\ref{thm:flags-lifts-retention}, since the stabilizer of a tag is the terminal. Their difference is the boundary of an integral chain of one-cells by Lemma~\ref{lem:flags-lifts-cells}.
Each cell has a common witness at a mark of size at most one, so one axis in total suffices for its whole support. The endpoints are in the same component of the graph linking any two starts of one such support. Indeed on each component of the graph the sum of coefficients in this boundary is zero, since each individual cell boundary is confined to one component and has augmentation zero.

\textup{(2)}\enspace \emph{A joint upper vertex for a cell.} Take the intersection $J$ of the stabilizers of all starts in its support. The least mark of this joint subgroup has size at most one by Lemma~\ref{lem:flags-witness-least}. In the prescribed case $A_v\Le J$ and this mark lies in the frame of $v$ relative to $W$. By Lemma~\ref{lem:chart-frames-completion} complete the mark to a full frame $F$ over $W$ of relative rank at most one, inside that upper frame if prescribed.

The scalar image of $J$ contains the full complementary scalar off $F$, since the latter fixes the least mark pointwise. Each start stabilizer is an allowed terminal, so the common upper source at $F$ is $\cY(J[F],F)$ by part 3 of Proposition~\ref{thm:flags-lifts-retention}. It has a base vertex.
In the prescribed case it contains $v$ because $A_v\Le J$ and $A_v$ is perfect. Retain at $F$ a subgroup of $A_v$ minimal over the scalar of $v$. By part 2 of the same proposition the resulting base vertex lies below or at $v$. This vertex is above every contributing start after forgetting the tags. Replacing the steps of the graph path by these incidences proves the claim.
\end{proof}

Return to the simple test on a family of letters. Write $b_*$ for a bound on the ranks generating the kernel on ordinary letters. We will be able to take the rank in \eqref{eq:test-constants}. We first make the passage to the actual kernel assuming just this generation property.

\begin{lemma}\label{lem:horizontal-letters-regeneration}
Suppose
\begin{equation*}
    s_0\Le b_*,\qquad b_*+1\Le B\Le a_0<r.
\end{equation*}
Assume $K_{\mathrm{free}}(U)$ for each rank through $a_0$ is generated by the images of these same ordinary kernels on subframes of $U$ of ranks at most $b_*$. Then on $[B,a_0]$ the actual $K$ of Lemma~\ref{lem:horizontal-letters-tested} is generated by incidence from actual elements $v\in K(x)$ at rank $B$ stable at some $z\Le x$ of rank at most $b_*+1$. This stability holds in the entire original range of $F$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Lifting the ordinary relations.} Fix $w$ in the working interval. Express an element of $K(w)$ as an integral sum of actual letters. Its ordinary sum reduced modulo $p$ lies in $K_{\mathrm{free}}(W)$ by Lemma~\ref{lem:horizontal-letters-tested}. Split that relation over paired subframes $U\Le W$ of rank at most $b_*$. Lift each ordinary letter in those relations to an actual letter at $w$ using Lemma~\ref{lem:horizontal-letters-evaluation}, and lift the coefficients to integers.

After subtracting the lifted sums in the free integral group on actual letters, the error is generated by $p$ multiples and by differences of letters having identical index and ordered endpoints. Indeed one can first gather all coefficients over each ordinary letter at a single chosen lift and then use its zero residue. Each error generator has zero test and is supported in the ordinary endpoint frame of rank at most $s_0$. We have thus reduced to evaluated sums of test zero whose ordinary lower frames all lie in a common $U$ of rank at most $b_*$.

\textup{(2)}\enspace \emph{A common decorated support.} For each term extend its actual lower vertex to a vertex $u_i$ over $U$ below $w$. By Proposition~\ref{thm:flags-lifts-retention} these $u_i$ belong to the relative source with host $H[U]$ over $U$, and $w$ is an upper vertex in it. We may omit an empty sum. Choose one of the $u_i$ as a common base vertex. From each $u_i$ take a path to this base by Lemma~\ref{lem:horizontal-obstruction-base-path}, keeping the whole path below $w$. Consecutive base vertices have a common upper vertex at or below $w$ of rank at most $b_*+1$.

For the $i$-th term and \emph{each} base vertex of its path, choose a lower vertex in the original source at its exact old endpoint frame, below that base vertex. Reverse retention gives these vertices. Use the original lower vertex at the first step. Transport the original coset by a kernel element at the endpoint frame matching that lower vertex to the new one. This preserves the ordered endpoints. Start with the original coset.

For the resulting path of letters $\lambda_{i,0},\dots,\lambda_{i,l_i}$ use the identity
\begin{equation*}
    \lambda_{i,0}
       =\sum_{j=0}^{l_i-1}(\lambda_{i,j}-\lambda_{i,j+1})
          +\lambda_{i,l_i}.
\end{equation*}
Each consecutive difference has zero test by equality of endpoints. Its two lower vertices have a common decorated upper of rank at most $b_*+1$ below $w$. The final letters together with the original integer coefficients give one sum with zero test, and all their lower vertices lie below or at the chosen common base. Keeping the differences is essential since equal endpoints only identify the test values.

\textup{(3)}\enspace \emph{Anchoring.} For each of these new sums take a common decorated upper $z$ of the lower vertices as just obtained and an intermediate $x$ of rank $B$ between $z$ and $w$. Evaluate the same actual letters at $x$. Their sum is stable at $z$ throughout the original range by Lemma~\ref{lem:horizontal-letters-evaluation}. It belongs to $K(x)$ because its image at $w$ has zero test and the quotient incidences are injective. These incidences give the original kernel element on summing. The opposite inclusion follows from the subsystem property on the working interval.
\end{proof}
\fi

\section{Descent at one vertex}\label{sec:horizontal-pure}
\ifoutline\else

Consider a system in which every nonzero group has a long composition series. Applying a homology bound to one successive quotient at a time, increasing the cutoff at each step, could cost as many ranks as there are factors. The key point of the fixed interval argument of \citet[Appendix~S.8]{HJSub26} is that the cycle can be changed repeatedly \emph{on one interval}. All the successive fillings in the quotients take place there.

We will use just one higher vertex $y_*$ for every test. The order of the generated group at that vertex will measure the remaining steps. We use the exterior allowance $e_j$ and the rank gap $g_j$ of \eqref{eq:interval-spare}. Recall the zero transitions of Definition~\ref{def:flags-chains-transition} and the pure degree of Definition~\ref{def:flags-type-field-type}.

\begin{proposition}\label{thm:horizontal-pure-pure-transfer}
For an equivariant system $F$ on a relative source as in Definition~\ref{def:horizontal-letters-pure-interval}, assume terminal fixation everywhere and pure degree at most $d$ from rank $b_0$ onward. For every $b\Ge0$ and $j\Ge1$ there are zero transitions from $b$ in positive horizontal degrees through $j$, at cutoff
\begin{equation*}
    w=\max(b,b_0)+C(j+1)(1+d),
\end{equation*}
with $C$ absolute. It suffices that the hypotheses hold through $w$ and that the relative ambient dimension be at least $w+e_j$. All ranks are relative to the fixed base.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Uniform constants.} Take $d$ integral and use $t=100000(16d+2)$ from \eqref{eq:anchor-constants}. Put $s_0=2t$ and $c_0=2t+2$. At a vertex $x$ of rank $B\Ge b_0$, Lemma~\ref{lem:flags-normalizer-fixed-vertex} expresses any element stable at $z\Le x$ as a sum of elements stable at vertices of rank at most $s_0$ when $B-\rank z\Ge c_0$. Each summand stays in the orbit span under the supported scalar preimage at the same $x$. Thus an invariant subgroup at $x$ containing the element contains all summands.

Use the ordinary moment bounds of Proposition~\ref{thm:flags-moments-test} and Corollary~\ref{cor:flags-moments-ordinary} with source rank bound $s_0$ and pure degree $d$. Use the parameters $D=2d+2$, $u,M,b_*$ of \eqref{eq:test-constants} with $s=s_0$. The free ordinary test kernel is generated through rank $b_*$. Here $b_*\Ge u\Ge s_0$ and $M\Ge1$ is the extra testing rank. Both $b_*$ and $M$ are $O(1+d+s_0)$. The cutoff in the ordinary homology calculation is $T=T_j(D,u)=O((j+1)(1+d+s_0))$. All bounds are uniform in the number of indices and the chosen simple.

Choose the anchor rank, working interval and one testing rank by
\begin{equation}\label{eq:one-test-ranks}
    B=\max(b,b_0,b_*+1)+c_0,\qquad a_0=\max(B,T)+g_j,\qquad \cW=[B,a_0],\qquad r=a_0+M.
\end{equation}
By the linear bounds we can require $r+j\Le w$. Fix one vertex $y_*$ of rank $r$ throughout, as in Figure~\ref{fig:one-test}.
\begin{figure}[htbp]
   \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    test segment/.style={line width=4.6pt,draw=Accent!77},
    test tick/.style={draw=Ink,line width=.62pt},
    test motion/.style={gi arrow,draw=Accent}]
  \draw[gi arrow] (-.27,0)--(13.0,0);
  \draw[test segment,draw=Ink!42] (0,0)--(2.05,0);
  \draw[test segment] (3.8,0)--(7.4,0);
  \draw[test segment,draw=Ink!42] (10,0)--(12.25,0);
  \foreach \x/\lab in {0/0,2.05/b,3.8/B,7.4/a_0,10/r,12.25/r+j}{
     \draw[test tick] (\x,.16)--(\x,-.16);
     \node[below] at (\x,-.16) {$\lab$};
  }
  \node at (1,.49) {input};
  \node at (5.6,.49) {working interval};
  \node at (11.3,.49) {last shift};
  \draw[test motion] (1.1,.84) to[out=68,in=110] (4.6,.84);
  \draw[test motion] (6.55,.84) to[out=66,in=114] (11.25,.84);
  \draw[Accent,densely dashed] (10,.18)--(10,1.08);
  \node[gi point,draw=Accent,fill=Accent] at (10,1.08) {};
  \node[above right] at (10,1.08) {$y_*$};
  \draw[test tick] (7.4,-.85)--(10,-.85);
  \foreach \x in {7.4,10}\draw[test tick] (\x,-.75)--(\x,-.95);
  \node[fill=white,inner sep=2pt] at (8.7,-.85) {$M$};
\end{tikzpicture}

   \caption{Both shifts and the testing rank for the descent. Between the shifts the cycle stays on ranks $B$ through $a_0$. The testing vertex remains fixed while its quotient changes.}
   \label{fig:one-test}
\end{figure}
The exterior spare $e_j$ includes at least $n_*+4$ axes since $j\Ge1$. In particular the extra room for the second application of Lemma~\ref{lem:flags-normalizer-fixed-vertex} at support rank $b_*+1$ was included in $B$.

\textup{(2)}\enspace \emph{Starting in the working interval.} Take a cycle of degree $1\Le i\Le j$ entering at ranks through $b$. Apply Corollary~\ref{cor:flags-lifts-transport} with lower bound $B$ to get a homologous cycle on $[B,a_0]$. Its entries are sums of images from input vertices $x_0$. For each of these contributions to a vertex $y$, choose an intermediate $x$ of rank $B$ between $x_0$ and $y$, by Proposition~\ref{thm:flags-lifts-retention}.

The entry mapped to $x$ is stable at $x_0$. Part 1 gives a sum of elements at $x$ stable at lower vertices of rank at most $s_0$. Use as indices all triples $(x,z,v)$ of Definition~\ref{def:horizontal-letters-letter} with these ranks and stability in the original system. They form a finite set. The new cycle has coefficients in the system $P_F$ of Definition~\ref{def:horizontal-letters-simple-test}, since each of the values is available by the identity coset. This is a subsystem, so the cycle is already closed in it.

\textup{(3)}\enspace \emph{One comparison.} Continue with the current family of actual letters, writing $P_F$ for its generated system. If $P_F(y_*)=0$, proceed to the transitivity argument in part~5. Otherwise a nonzero simple quotient of $P_F(y_*)$ under the full stabilizer exists by finiteness. Use it for a simple test with actual kernel $K$. By Lemma~\ref{lem:horizontal-letters-tested} the test at $y_*$ is an equivariant map on ordinary ordered endpoints, with semisimple elementary target of pure degree at most $d$ for the supported scalar.

Since $r=a_0+M$, Proposition~\ref{thm:flags-moments-test} applies on every ordinary subframe $U$ through rank $a_0$, including ranks below $B$. Its free kernels are generated through rank $b_*$. In the notation of that proposition $\cF=L_{\mathrm{free}}$, the space $L$ consists of moments through degree $2d+2$ and $\overline K$ is generated by the small kernels on moments. The kernel denoted by $K$ in this proof is the kernel in the actual system. We have
\begin{equation*}
    L_{\mathrm{free}}(U)/K_{\mathrm{free}}(U)
                  \ \simeq\ L(U)/\overline K(U).
\end{equation*}
By Lemma~\ref{lem:horizontal-letters-tested} the left quotient is independent of the paired embedding into the testing frame. The source indices remain fixed. In particular the family of simple tests never requires identifying the original abelian groups with vector spaces.

By Corollary~\ref{cor:flags-moments-ordinary} the pullback of that quotient to the actual interval $[B,a_0]$ has zero positive homology through degree $j$. It is the quotient $P_F/K$ there. Project the current cycle to this quotient, fill on the same interval and lift the filling entry by entry to $P_F$. Subtracting the boundary leaves a cycle in $K$ on that interval, homologous to the previous cycle in $F$. The ordinary moment description was required only through rank $a_0$.

\textup{(4)}\enspace \emph{Regeneration at the same anchors.} The free kernel conclusion gives the hypothesis of Lemma~\ref{lem:horizontal-letters-regeneration}. It expresses $K$ on $[B,a_0]$ by actual kernel elements at anchors of rank $B$, stable at vertices of rank at most $b_*+1$. Stability holds throughout the original range. Each $K(x)$ is invariant under $\Gamma_x$ by the transport assertion of Lemma~\ref{lem:horizontal-letters-tested}. Apply Lemma~\ref{lem:flags-normalizer-fixed-vertex} again at the same anchors. The gap $B-(b_*+1)\Ge c_0$ in \eqref{eq:one-test-ranks} allows this step, and all the resulting elements remain in $K(x)$ by the orbit span assertion.

Take the next family of letters to consist of all triples with $x$ of rank $B$, $v\in K(x)$ and $v$ stable at $z\Le x$ of rank at most $s_0$. Their actual values form a subsystem of the preceding $P_F$ at every rank by Lemma~\ref{lem:horizontal-letters-evaluation}, since all their anchors belong to that system and it is equivariant. At every rank from $B$ through $r$ they lie in the actual test kernel by incidence and equivariance. On $[B,a_0]$ their values generate exactly $K$ by the preceding compression and the identity placements. Thus the residual cycle uses this new family.

\textup{(5)}\enspace \emph{Finite descent at one vertex.} After each comparison the new group at $y_*$ lies in the kernel of a nonzero quotient, so $|P_F(y_*)|$ strictly decreases. Repeat parts 3 and 4 until this group is zero. Each modification of the cycle used only $\cW$.

By transitivity all groups of this subsystem at rank $r$ are now zero. Every actual letter evaluated at any higher vertex factors through rank $r$. Indeed choose a representative taking its anchor below the receiving vertex and insert an intermediate vertex of rank $r$ by Proposition~\ref{thm:flags-lifts-retention}. Thus the whole subsystem vanishes at and above $r$.

Finally shift from $a_0$ into $[r,r+j]$ by Corollary~\ref{cor:flags-lifts-transport}. This is a zero chain map on the residual cycle because its subsystem vanishes there. The shift is homologous to inclusion in $F$ by the same integral carriers. Together with the starting shift and the successive boundaries this fills the input within $w$.
\end{proof}

The descent here proves existence of a filling. The algorithm will not enumerate the elements of the anchor groups, their orbits or the successive simple quotients. Neither the order used to prove termination nor the sizes of the letter sets enter the running time.

There is a useful version with a partial mark. Write $c=b(D)$ as in \eqref{eq:interval-completion}. A minimum full completion of $D$ adds a total of $\delta=2c-|D|$ dimensions to its two lists. If the pairing on $D$ has rank $l$, then
\begin{equation*}
                  \delta=|D|-2l,\qquad 0\Le\delta\Le c .
\end{equation*}
Thus $\delta$ counts just the missing mates. It vanishes when $D$ is already a full frame.

\begin{corollary}\label{cor:horizontal-pure-partial-transfer}
In a relative source $\cY(H,B_0)$ impose a signed mark $D$ on the complement of the base. Use a covariant system $F$ on the vertices containing $D$, with transport for the full preimage in $H$ of its pointwise stabilizer and trivial terminal actions. At $x$ of relative frame $X\Ge D$, write $T_D^X$ for the pointwise stabilizer of $D$ in $\SL(X)$.

Use $c,\delta$ as above and fix an entering rank $b$. Suppose the subsystem generated through $b$ has pure degree at most $d$ at every rank from $b_0$ onward for the full preimage of $T_D^X$ in $\Gamma_x$. Then transitions from $b$ vanish in positive degrees through $j$ at cutoff
\begin{equation*}
    \max(b+\delta,b_0)+C_1(j+1)(1+d),
\end{equation*}
for $j\Ge1$ and an absolute constant $C_1$. Require the same exterior spare $e_j$ there. The degree hypothesis is needed only through this cutoff.
\end{corollary}

\begin{proof}
\textup{(1)}\enspace \emph{Completion.} Work in the subsystem generated through $b$, which contains the entering chains and is equivariant because the generation rank is invariant. Extend it by zero off the upper order defined by $D$. This gives a covariant system whose nonzero chains already have all their vertices in that upper order. Choose a minimum paired completion $C$ of $D$ of rank $c$ by Lemma~\ref{lem:chart-frames-completion}.
If $b<c$, the entering complex is zero. Otherwise choose complements of $D^\pm$ in $C^\pm$ as a new partial mark of size $\delta\Le c$. Through degree $\min(j,b)$ use Corollary~\ref{cor:flags-lifts-transport} with lower bound zero to impose this mark. The top rank is $b+\delta$. No entering flags have degree greater than $b$. The homotopy preserves $D$, and the image contains both lists of $C$. There is no requirement that the initial choice of $C$ be invariant under the group fixing $D$.

\textup{(2)}\enspace \emph{Restriction and return.} The resulting source over $C$ has host $H[C]$ by Proposition~\ref{thm:flags-lifts-retention}. It acts on the system since its scalar fixes $D$ pointwise. At each such $x$ the new supported scalar is on $X\ominus C$ and its preimage in the new normalizer covers that scalar. The block realizes the middle scalar of $T_D^X$ by Lemma~\ref{lem:flags-type-Levi}. Its full preimage in the new normalizer is contained in the old preimage and tests the same degree by Lemma~\ref{lem:flags-type-type-rules}. Terminal fixation is inherited.

Apply Proposition~\ref{thm:horizontal-pure-pure-transfer} to the restriction of the generated subsystem in the new relative ranks with entering rank $b+\delta-c$ and lower threshold $\max(0,b_0-c)$. Restoring $c$ gives the claimed bound since $b+\delta\Ge c$. The number of exterior axes at a given frame is unchanged by this change of base. The filling in the generated subsystem is also a filling in $F$.
\end{proof}

In the next chapter the prescribed mark will be the first member of a flag. Requiring the other members as well would change the group under which the degree must be estimated. We shall keep track of the first member while taking cohomology in the rest of the flag.
\fi
\space%
\fi

\ifnum\LastChapter>50
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{Extending local prescriptions}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Two orders of flags}\label{ch:flags}
\ifoutline\else
We shall use the calculation of Section~\ref{sec:support-sweep} twice. A flag in this calculation has a first member, which we keep fixed while taking cohomology, and a last member, which determines the coefficient. The two applications differ in what we use as members of the flag.

In the first application we have a sum indexed by full paired frames. For a specified pair of subspaces we divide out the summands whose frames fail to contain the pair. With first member $D$ fixed, we bound the pure degree of the subgroup generated by cohomology classes arriving from bounded ranks, under the group fixing $D$ pointwise. This allows us to use the filling result of Chapter~\ref{ch:homology}.

In the other application we start with the positions of a row. A last member specifies which positions to keep by a subgroup inclusion. Here the problem is to compare subgroups at different frames. The result will involve two different operations on the rows, projection to a set of positions and restriction to rows supported there. We will establish the hypotheses for the first calculation in Chapter~\ref{ch:activation} and combine the two results in Chapter~\ref{ch:exposure}.

We follow \citet[Appendices~S.5--7 and V.3]{HJSub26}. We shall truncate the first system at one rank and estimate the cost of moving to a common subgroup in the second system by the initial rank of each flag.
\fi

\section{The groups arriving at a frame}\label{sec:horizontal-ordinary}
\ifoutline\else

There are two hypotheses on the simple factors, in the terminology of Definition~\ref{def:flags-type-field-type}. The receiving group is allowed permutation columns. For the image from one earlier vertex we require pure degree under the smaller scalar on the added axes. Throughout this chapter $E=\F_q$ has characteristic $p$. For the first calculation we measure the ranks of frames from the base of the relative source.

\begin{definition}\label{def:horizontal-ordinary-bounds}
Use a relative source $\cY(H,B_0)$ with relative frames $X,Y$ in the paired complement of $B_0$, and finite abelian $p$-groups $I(x)$ with equivariant incidence. Use the action of $H$ as in Definition~\ref{def:horizontal-letters-pure-interval}, without the degree hypothesis there. Write $\Gamma_y=N_H(A_y)$ and
\begin{equation*}
    \widetilde S_y=\Gamma_y\cap\pi^{-1}\SL(Y),
\end{equation*}
where $\SL(Y)$ acts on the primal space of $Y$ and fixes its complement pointwise. This is a $p$-cover by Proposition~\ref{thm:flags-lifts-retention}. Use integer bounds $b_0,\rho,d,d_1\Ge0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Each terminal $A_y$ fixes $I(y)$ pointwise. When $\rank y\Ge b_0$, the group $I(y)$ has type $(\rho,d)$ on $\widetilde S_y$.
\item For $x\Le y$ of relative frames $X,Y$ with $\rank y-\rank x\Ge b_0$, the image of $I(x)$ in $I(y)$ spans a group of pure degree at most $d_1$ under the full preimage of $\SL(Y\ominus X)$ in $\widetilde S_y$. Explicitly, writing $U$ for this preimage, the bound concerns
\begin{equation*}
    \sum_{g\in U}g\bigl(\im(I(x)\to I(y))\bigr).
\end{equation*}
Elements of $U$ can preserve the frame $X$ while moving the decoration of $x$.
\end{enumerate}
\end{definition}

Summing over all decorations at each frame before forming flags gives a family of subgroups transported by the full $\widetilde S_y$.

Fix the entering rank $R$. First we shall move the entering cycle to high enough ranks using the sum of all these groups. We can therefore use zero groups below that threshold in the entire calculation on flags. This will make the projection to the last coefficient surjective on the whole sum at each rank in use.

\begin{definition}\label{def:horizontal-ordinary-projection}
Put
\begin{equation*}
    R_0=\max(b_0,R+(d+1)(\rho+2)).
\end{equation*}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At $y$ let $G_U(y)$ be the sum of the images of $I(x)$ for all $x\Le y$ of relative frame $U$ of rank at most $R$. Put $G(y)=\sum_U G_U(y)$. For each signed mark $T\Le Y$, meaning a pair of subspaces of the two lists of $Y$, put
\begin{equation*}
    G_{\neg T}(y)=\sum_{U:\,T\not\Le U}G_U(y).
\end{equation*}
Use zero summands for missing frames. In particular $G_{\neg 0}=0$. For the vertical calculation use the whole quotient starting at rank $R_0$ and zero groups below that rank. Namely, put
\begin{equation*}
    F(T,y)=
      \begin{cases}
         G(y)/G_{\neg T}(y) & \rank y\Ge R_0,\\
         0 & \rank y<R_0,
      \end{cases}
      \qquad F(y)=F(0,y).
\end{equation*}
\item On the poset of all signed subspaces of $Y$ use size $|T|=\dim T^++\dim T^-$ and the last-label coefficients $F(T,y)$. For $D\Le Y$ write $J_D^v(y)$ and $\cH_D^v(y)$ for the fixed-first cochains and their cohomology as in Definition~\ref{def:flags-chains-vertical}, with $J_D^{-1}=0$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:horizontal-ordinary-threshold}
The systems $G,F$ are equivariant subsystems of $I$. One has $G=I$ through rank $R$ and $F=G$ at ranks at least $R_0$.

The last-label systems satisfy Definition~\ref{def:flags-chains-vertical} with $l=\rho$ and initial coefficient $F$. Each incidence $F(T,y)\to F(T',y)$ for $T\Le T'$ is onto.
\end{lemma}

\begin{proof}
Old label summands map to the same labels on incidence, since smaller contributing vertices are still below the new one. The sum includes the identity through rank $R$. Setting the groups to zero strictly below $R_0$ gives a subsystem. Scalar transport preserves the label formulas.
At rank at least $R_0$, $G(y)$ has type $(\rho,d)$ on $\widetilde S_y$ by Lemma~\ref{lem:flags-type-type-rules}. The summand labels $U$ are already full frames of rank at most $R$. By Lemma~\ref{lem:flags-arrays-large-mark}, $G_{\neg T}(y)=G(y)$ whenever $|T|>\rho$.
Hence $F(T,y)=0$ for every such $T$ at every rank.

For $T\Le T'$ we have $G_{\neg T}\Le G_{\neg T'}$, giving the stated surjection. All predecessors of an old label remain old. For an incidence $y\Le z$ and a new last label $T\Le Z$ with $T\not\Le Y$, each old summand arrived from a frame $U\Le Y$, so $T\not\Le U$. Its projection at $T$ is therefore zero. This proves the incidence and size requirements.
\end{proof}
\fi

\section{Presentations of one class}\label{sec:flags-target}
\ifoutline\else

We need a pure degree bound for arriving classes under the pointwise stabilizer of the first mark $D$. Recall the avoidance criterion of Proposition~\ref{thm:flags-avoidance-avoidance}. For each enlargement of $D$ by a single direction, we may make a fresh choice of representative of a cohomology class. The equivalence of the different representatives need hold only modulo coboundaries. We therefore map full modules onto a quotient of the cochain group, inside which the cohomology group is a subgroup.

\begin{definition}\label{def:horizontal-ordinary-target}
Fix a mark $D$ of size at most $\rho$, a cochain degree $v\Ge0$ and a vertex $y$ of relative frame $Y$ containing $D$. Let $\Sigma_v(Y)$ be the set of all strict signed flags $\sigma=(T_0<\cdots<T_v)$ in $Y$ with $|T_v|\Le\rho$. Write $T_\sigma=T_v$ and use
\begin{equation*}
    M(y)=\bigoplus_{\sigma\in\Sigma_v(Y)}G(y),\qquad
    M'_D(y)=J_D^v(y)\big/\delta_D J_D^{v-1}(y).
\end{equation*}
The summands of $M(y)$ include all possible first labels and carry the whole $G(y)$. This gives an action of the full $\widetilde S_y$. The surjection $\psi:M(y)\to M'_D(y)$ discards flags with a different first label, takes the projections to $F(T_\sigma,y)$ and then reduces modulo coboundaries. The group $\cH_D^v(y)$ is a subgroup of $M'_D(y)$ by restricting to the genuine cocycles and quotienting by those same coboundaries.
\end{definition}

For instance, when $v=1$ a representative has an entry at every $(D<T)$. The coboundaries are the simultaneous changes in all the entries by the projections of \emph{one} element of $F(D,y)$, with a minus sign. One cannot remove the entries independently. We will take a primitive after projecting every entry by the same enlargement of $D$.

\begin{lemma}\label{lem:horizontal-ordinary-lifts}
Take $x\Le y$ with $D\Le X$, $\rank y\Ge R+b_0$. Let $c$ be the image under incidence and inclusion in $M'_D(y)$ of a class in $\cH_D^v(x)$. A one-step enlargement $A$ of $D$ has $D<A$ and $|A|=|D|+1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The module $M(y)$ has type $(2\rho,d)$ on $\widetilde S_y$. The map $\psi$ is equivariant for the full preimage of the pointwise stabilizer of $D$ there.
\item There is a presentation $c=\sum_U\psi(m_U)$ with $D\Le U\Le X$ and each $m_U$ small at $U$ of degree $d_1$ in $M(y)$. In particular if $D=X$ the element $c$ is $X$-small of degree $d_1$.
\item For each one-step $D<A\Le X$, there is a presentation $c=\sum_U\psi(m_U)$ with $D\Le U\Le X$, $A\not\Le U$, and $m_U$ small at $U$ of degree $d_1$ in $M(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Type of the full module.} A flag is described by the dimensions of its two lists at each step and a pair of ordered bases of the last lists adapted to all earlier ones. This uses at most $\rho$ signed columns in total. The map forgetting adapted bases is equivariant and onto, so the flag permutation module is a quotient of sums of submodules of these tuple modules.

The exponent filtration allows coefficients modulo any $p$-power killing $G(y)$. Tensoring with $G(y)$ gives the direct sum defining $M(y)$, hence type $(2\rho,d)$ by Lemma~\ref{lem:flags-type-type-rules}. The subgroup fixing $D$ pointwise preserves the selected flags, their projections and the actual coboundaries. This gives equivariance of $\psi$.

\textup{(2)}\enspace \emph{Original support.} If $\rank x<R_0$, both presentation claims hold by the empty sum. Otherwise choose a representative of the class at $x$. Lift each entry at a flag $\sigma$ to a sum in $G(x)$ and decompose it into terms in $G_U(x)$. Terms with $T_\sigma\not\Le U$ have zero projection and may be discarded. Each remaining $U$ lies in $X$ and contains every label in the corresponding flag. Transport the terms to $y$ in that flag summand. They represent $c$ after $\psi$ by Lemma~\ref{lem:horizontal-ordinary-threshold}.

Here $U$ is a full frame. Its pointwise stabilizer in $\SL(Y)$ is $\SL(Y\ominus U)$ and fixes that flag. The span of $G_U(y)$ under its whole preimage has pure degree at most $d_1$, by part 2 of Definition~\ref{def:horizontal-ordinary-bounds} summed over the contributing lower vertices. Their ranks are at most $R$, leaving a gap of at least $b_0$. Each lifted term in $M(y)$ is therefore $U$-small of this degree. Collect terms at the same mark, preserving this bound by Lemma~\ref{lem:flags-type-type-rules}. When $D=X$ the only possible mark is $X$ and projection is equivariant for its stabilizer. The fixed-space condition here uses the lists of $U$, independently of the choice of lower decorations.

\textup{(3)}\enspace \emph{Avoiding one enlargement.} For the given $A$, at $x$ project $J_D$ to the complex with last coefficients $F(T+A,x)$, where the sum of the two signed subspaces is taken in each sign. Include all flags, even those whose displayed coefficients are zero. This complex is exact by Lemma~\ref{lem:flags-chains-join-contraction}. Each entrywise projection is onto by Lemma~\ref{lem:horizontal-ordinary-threshold}. Lift a primitive of the projected cocycle entry by entry and subtract its actual coboundary. In degree zero the projected cocycle itself is zero and no subtraction is needed.

Write $\tilde z_\sigma\in G(x)=F(x)$ for a lift of an entry at $\sigma$ after subtraction. Zero projection at $T_\sigma+A$ gives
\begin{equation*}
    \tilde z_\sigma\in G_{\neg(T_\sigma+A)}(x)
       =\sum_{U:\,T_\sigma+A\not\Le U}G_U(x).
\end{equation*}
In this decomposition discard the summands with $T_\sigma\not\Le U$, since they vanish at $T_\sigma$. Each remaining $U$ contains $D\Le T_\sigma$ and misses $A$. Transport as in part 2 and collect terms with the same $U$. Their sum is $U$-small since sums preserve the type of the stabilizer span.
The projection of the total still represents $c$, since the subtracted coboundary transports to an actual coboundary. Individual terms of the sum need not be cocycles.
\end{proof}

The maps $\psi$ were used at individual receiving vertices. In particular, setting groups to zero below $R_0$ does not give a natural projection of the whole system $G$ onto $F$. In going from $x$ to $y$ with a nonzero class we were already above the threshold at $x$. For the initial move across the threshold we shall work in $G$ throughout.
\fi

\section{Filling with the ordinary flags}\label{sec:flags-defect}
\ifoutline\else

The preceding presentations used only frames of rank at most $R$ to generate $G$. The first time we use a cohomology group we may already have a cycle at a larger rank. Write $R'$ for a current entering rank. We keep the system $G$ and the projections of Definition~\ref{def:horizontal-ordinary-projection} unchanged at all these ranks.

\begin{lemma}\label{lem:horizontal-ordinary-defect}
For $|D|\Le\rho$ and $v\Ge0$, let $R'\Ge R$. The subsystem generated through $R'$ in $\cH_D^v$ on vertices containing $D$ has pure degree at most
\begin{equation*}
    b_*=b_0+(Cq)^{C(\rho+1)}(1+R'+d+d_1),
\end{equation*}
from rank $b_*$ onward, on the whole preimage in $\widetilde S_y$ of the pointwise stabilizer of $D$. The cohomology system is equivariant for the pointwise stabilizer of $D$ in the operating cover, and its terminal actions are trivial.
\end{lemma}

\begin{proof}
Equivariance follows from the label construction, and $A_y$ fixes all flags in $Y$ pointwise on their lists and fixes $I(y)$ by hypothesis. It fixes all subquotients in question.

At a receiving vertex $y$ of rank at least $b_*$ use Lemma~\ref{lem:horizontal-ordinary-lifts} for each contribution from $x$ of rank at most $R'$. Apply Proposition~\ref{thm:flags-avoidance-avoidance} with ambient paired frame $Y$, initial support $X$, rank bound $R'$, type $(2\rho,d)$ and individual degree $d_1$. The map $\psi$ is only required to be equivariant for the preimage of the pointwise stabilizer of $D$. The type is required on the entire domain $M(y)$ before selecting $D$. Both requirements hold by part 1 of Lemma~\ref{lem:horizontal-ordinary-lifts}.
The dimension threshold and degree fit in $b_*$ after increasing the absolute constant, which also ensures $b_*\Ge R+b_0$. Sum the resulting orbit spans, which stay within the generated system since the pointwise stabilizer transports earlier vertices to earlier vertices of the same rank. The injection into $M'_D(y)$ and Lemma~\ref{lem:flags-type-type-rules} give the bound on the generated group.
\end{proof}

\begin{remark}\label{rem:flags-generated}
The restriction to the generated subsystem in Lemma~\ref{lem:horizontal-ordinary-defect} is necessary. For example, work in the undecorated source of $\SL_n(\F_2)$ with empty base, and take
\begin{equation*}
     R=b_0=\rho=1,\qquad d=d_1=0.
\end{equation*}
Choose $h\Ge2$ with ample room above rank $3h$. Up to rank $3h-1$ take $I(y)$ to be the permutation space over $\F_2$ on the nonzero vectors of $Y^+$. At rank $3h$ take the same space modulo the line generated by the sum of all basis elements. Use zero above rank $3h$. The maps for strict incidences are the inclusions followed by the indicated quotients, or zero. This satisfies both hypotheses of Definition~\ref{def:horizontal-ordinary-bounds}, since the scalar on the added axes fixes each arriving vector.

At every rank through $3h$ the arriving images from paired axes generate $I(y)$. Below rank $3h$ we have $\cH^0_0(y)=0$. Indeed below rank $R_0=4$ this follows from truncation. At the other ranks, projection at a primal line records precisely the coefficient of its unique nonzero vector, so the projections together have zero kernel. At rank $3h$ the coefficients at all nonzero marks vanish. For a primal line the single relation makes all other basis elements span. For a dual line, each vector can be given a dual mate outside that line. Every nonzero mark contains a line of one sign. Thus $\cH^0_0(y)=I(y)$ at this rank.

Take disjoint $3$-cycles $t_1,\ldots,t_h$ on a basis of $Y^+$ and let $u$ be the sum of the first basis vectors in their triples. On the element indexed by $u$, the operator $\prod_i(t_i-1)$ gives the sum of $2^h$ distinct basis elements. This is nonzero modulo the one relation, since $2^h<2^{3h}-1$. By Corollary~\ref{cor:flags-promotion-width-degree} at $d=h-1$, the pure degree of the whole cohomology group is at least $h$. Its subgroup generated from smaller ranks is zero.
\end{remark}

\begin{proposition}\label{thm:horizontal-ordinary-ordinary-transfer}
Under the hypotheses of Definition~\ref{def:horizontal-ordinary-bounds}, the system $I$ has zero transitions from rank $R$ in positive degrees through $j\Ge1$ at a cutoff at most
\begin{equation*}
    \bigl[C(2+j+\rho)(Cq)^{C(\rho+1)}\bigr]^{C(\rho+1)}
      (1+R+b_0+d+d_1).
\end{equation*}
It suffices that the hypotheses hold through the selected cutoff and that the relative ambient dimension have an additional $e_{j+\rho}$ axes there.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Entry into the projection system.} A cycle of degree $1\Le i\Le j$ entering through $R$ has entries in $G$ by Lemma~\ref{lem:horizontal-ordinary-threshold}. Apply Corollary~\ref{cor:flags-lifts-transport} with lower bound $R_0$ to this system. Its image on $[R_0,R_0+j]$ is a cycle in $F$ because $F=G$ on that interval. It suffices to fill the new cycle in $F$ and include the result into $I$.

\textup{(2)}\enspace \emph{One transfer of a cohomology class.} At one entering rank $R'\Ge R$ use Lemma~\ref{lem:horizontal-ordinary-defect} for every first mark $D$ with $|D|\Le\rho$ and every degree $v$. On the suborder containing $D$ we have the terminal and degree assumptions of Corollary~\ref{cor:horizontal-pure-partial-transfer}. Apply that corollary with both threshold and degree bounded by $b_*$, horizontal order $j+\rho$ and extra marking cost $\delta\Le |D|\Le\rho$. The resulting transitions from $R'$ vanish by rank
\begin{equation*}
    \max(R'+\rho,b_*)+C_1(j+\rho+1)(1+b_*).
\end{equation*}
The same is true on the whole order with zero coefficients outside the suborder, since all chains with nonzero first entry already stay in the suborder.

\textup{(3)}\enspace \emph{All weights.} Apply Lemma~\ref{lem:flags-chains-sweep} using the last-label system of Lemma~\ref{lem:horizontal-ordinary-threshold}. At most $2\rho+1$ rounds of part 2 suffice. If $P_0=1+b_0+d+d_1$, the updated rank plus $P_0$ at any one round is bounded above by
\begin{equation*}
    C_2(2+j+\rho)(C_2q)^{C_2(\rho+1)}(R'+P_0).
\end{equation*}
The initial shift fits one such factor as well. Indeed $R_0+j+P_0\Le C_3(2+j+\rho)(R+P_0)$. Multiplying through at most $2\rho+2$ factors and increasing $C$ gives the displayed common cutoff. The exterior spare in each transfer is measured at its own top rank within the final one. The maximum prescribed spare thus suffices for all rounds.
\end{proof}
\fi

\section{Subgroups compared at a common frame}\label{sec:horizontal-germs}
\ifoutline\else

We now start the other calculation, following \citet[Appendix~V.3]{HJSub26}. Return to the unrestricted source of Chapter~\ref{ch:homology}. The letters $G$ and $F$ will again denote the operating group and a system on the active rows, respectively. In the rest of the chapter the ranks of frames are absolute.

Recall the affine group $G=V\rtimes\SL_E(V)$ of Section~\ref{sec:flags-names}. The stabilizers of $0$ and $b\ne0$ are distinct occurrences of rank one at the empty frame. After ordinary restriction to a paired axis with primal line $Eb$, both become the group of pairs $(0,g)$ with $g$ in the scalar off that axis. Thus the two occurrences become indistinguishable. We will identify occurrences after such an enlargement, but also need a condition under which we can recover the actual subgroups at the original frame. In this example their intersection cannot project onto $\SL_E(V)$, since its image fixes $b$.

\begin{definition}\label{def:horizontal-germs-germ}
Let $G$ be a finite perfect $p$-cover of the scalar on an $E$-space $V$, and write $n=\dim_E V$. Use the dimension bound $n_*$ of Section~\ref{sec:flags-names}.
Take full frames $X$ of ranks through $w$ and occurrences $L$ of rank at most $m$ in $G[X]$. We call $(X,L)$ a label. A \emph{pointing} at $X$ is a perfect subgroup of $G[X]$ covering $S_X$.
A label $(X,L)$ is pointed by $A$ if $A$ is such a pointing and $A\Le L$. Use the unrestricted decorated source with $m$ rounds, so each $A_x$ is a pointing at $X$.

Use one working $w$ over all ranks in a comparison. It suffices to have
\begin{equation*}
    n\Ge n_*+9w+3m+2.
\end{equation*}
We impose separately any requirements on the dimension for the coefficients or for the exposure. Compare labels by writing $(X,L)\preceq(X',L')$ when some common full enlargement $Z$ of rank at most $3w+m$ has
\begin{equation*}
    L'[Z]\Le L[Z].
\end{equation*}
An occurrence over $X$ is restricted to $Z$ by the ordinary restriction of its own group. These auxiliary restrictions may use ranks above $w$. A \emph{germ} means a class under mutual comparison. We use the induced order and write $0$ for the germ of the whole group. The next results justify these conventions.
\end{definition}

Reverse inclusion makes the larger subgroups predecessors. Our first task is to descend all the predecessors of a given restriction. In the next lemma we allow any frame $Z$ with the indicated exterior dimension. We continue to write $N(F)$ for the pair of spaces of names on $F$.

\begin{lemma}\label{lem:horizontal-germs-predecessors}
Let $X\Le Z$ with at least $n_*+2$ axes outside $Z$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Among occurrences at $X$ with one common pointing, restriction to $Z$ reflects as well as preserves subgroup inclusion. In other words, $L_1[Z]\Le L_2[Z]$ if and only if $L_1\Le L_2$.
\item For an occurrence $L$ at $X$, ordinary restriction gives an order isomorphism of \emph{all} intermediate perfect overgroups between $L$ and $G[X]$ with those between $L[Z]$ and $G[Z]$. It preserves ranks. In particular every flag in the latter interval lifts uniquely, including flags with neither endpoint specified.
\item For any occurrence $D$ in a perfect group $F$ over the scalar of $X$, restriction induces an isomorphism
\begin{equation*}
    \ker(N(F)\to N(D))
      \ \xrightarrow{\ \sim\ }\
    \ker(N(F[Z])\to N(D[Z])).
\end{equation*}
All these maps commute with further ordinary restriction and transport.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Reflection.} For one added axis and a perfect group $A$ over $S_X$ contained in $L$, we have $L=\langle A,L[Z]\rangle$. Indeed a member of $A$ moves the added paired axis to a disjoint orthogonal axis, by extending paired bases and adjusting determinant.
It conjugates $L[Z]$ to the ordinary restriction at the second axis. Thus both restrictions lie in $\langle A,L[Z]\rangle$, and they generate $L$ by Lemma~\ref{lem:flags-names-kernel-join}. Hence $L_1[Z]\Le L_2[Z]$ gives $L_1=\langle A,L_1[Z]\rangle\Le L_2$. Add the axes of $Z$ one by one, using at each stage the ordinary restriction of the common pointing.
Preservation follows by inclusion of preimages and terminal maximality.

\textup{(2)}\enspace \emph{All intermediate groups.} Every intermediate perfect group is an occurrence and $L$ is an occurrence inside it by Lemma~\ref{lem:flags-names-cut}. The same holds after ordinary restriction, which preserves all the ranks by Lemma~\ref{lem:flags-names-ordinary-restriction}.
Use $L$ itself as common pointing in part 1. This gives injectivity and order reflection.

To get a prescribed intermediate group at $Z$, take a cut chain from $G[Z]$ to it. At some stage let $J$ be the parent already constructed at $X$ containing $L$.
The next cut name $t_Z$ on $J[Z]$ vanishes as a class on $L[Z]$ because that group survives the cut. By Lemma~\ref{lem:flags-names-mixed} there is a unique name $t$ on $J$ corresponding to
\begin{equation*}
    (t_Z,0)\in N(J[Z])\times_{N(L[Z])}N(L).
\end{equation*}
This name is nonzero since $t_Z$ is nonzero.
Choose its origin fixed by $L$. This origin exists by vanishing of the class and is unique on the moving space by Lemma~\ref{lem:flags-names-translations}.
Its projection is therefore the specified origin at $Z$, after matching representatives. The new terminal contains $L$ by perfection and restricts to the prescribed next group by Lemma~\ref{lem:flags-names-ordinary-restriction}.
Repeat through the chain. Lifting each element of a flag now gives a flag by order reflection.

\textup{(3)}\enspace \emph{Vanishing lists.} Use Lemma~\ref{lem:flags-names-mixed} for $D\Le F$ and pair every class in the right kernel with zero on $D$. This gives precisely the inverse map, by uniqueness in that pullback.
The constructions are intrinsic restrictions, so composition and transport follow from the corresponding properties for perfect terminals and projected cocycles.
\end{proof}

Without a common pointing we can still descend most of the way. The example at the beginning of the section shows why we must allow a loss of one axis for a single cut.

\begin{lemma}\label{lem:horizontal-germs-compression}
Suppose $L$ has occurrence rank $s$ and over a common full frame $Y$ one has $L'[Y]\Le L[Y]$. At any common frame $Z\Le Y$, there is a frame $Z'\in[Z,Y]$ with
\begin{equation*}
    L'[Z']\Le L[Z'],\qquad
    \rank Z'-\rank Z\Le s.
\end{equation*}
Thus one additional paired axis per cut of $L$ suffices to witness the inclusion. Require the stable scalar floor outside $Y$.
\end{lemma}

\begin{proof}
Read a cut chain to $L$ at $Z$, which is possible by Lemma~\ref{lem:flags-names-ordinary-restriction}. Keep a current frame $Z'\Ge Z$ within $Y$ at which $L'[Z']$ lies in the current parent.
At the next cut the restricted class on $L'[Z']$ is zero after ordinary restriction to $Y$ by the given inclusion. Injectivity in Lemma~\ref{lem:flags-names-ordinary-restriction} gives zero already on $L'[Z']$.
For a representative of the current name there are two origins, the one fixed by $L'[Z']$ and the designated one. They agree in projection to the complement of $Y$ by uniqueness of the fixed origin there.

Their difference is therefore supported in the paired difference of $Y$ and $Z'$, in the sign of this one name. If nonzero, complete its line to one paired axis there and add that axis to $Z'$.
The two projected origins now agree on the moving space. The cocycle on the removed coordinates vanishes on the new perfect restriction, since it is a homomorphism to a fixed abelian group.
Hence the new restriction of $L'$ satisfies the prescribed zero condition and belongs to its terminal. Continue, using at most one axis per cut.
\end{proof}

\begin{lemma}\label{lem:horizontal-germs-order}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The relation $\preceq$ is a preorder and its equivalence classes form a ranked order, with rank given by occurrence rank and strictly increasing along strict comparisons. The comparison is equivariant under transport. Changing the working bound within the dimension hypothesis does not change any comparison on the common range.
\item At a fixed frame, labels with a common pointing represent their germ order faithfully. Every germ preceding the germ of a label $L$ at $X$ has a unique representative in the interval of predecessors of $L$ at $X$. This identification preserves its whole order and commutes with restrictions.
\item At a decorated vertex, take the union of predecessor intervals of any labels pointed by $A_x$. This is identified with the union of their germ intervals. When two labels have a common upper label there, their join is the terminal of their intersection.
The identification persists on upward incidence. In particular labels, also after common transport, acquire no new predecessors under incidence.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Comparison range.} Two full frames of ranks $r,c$ admit a common enlargement of rank at most $r+2c$. Hold the first fixed, project both lists of the second to its complement and complete them there by Lemma~\ref{lem:chart-frames-completion}. Thus the frames of two labels have a common full enlargement of rank at most $3w$.
If the inclusion holds at any larger common frame with the stable floor, complete these spaces \emph{inside} that frame and apply Lemma~\ref{lem:horizontal-germs-compression}.
This produces a witness of rank at most $3w+m$. It proves the independence of the working bound.

For transitivity, apply the same construction to two witnesses of ranks at most $3w+m$. Their union fits in rank $3(3w+m)=9w+3m$. Both inclusions hold there by further restriction. Compress their composite as just described.
The dimension hypothesis covers these auxiliary ranks. Reflexivity is immediate. A comparison preserves the weak order of the two ranks by Lemma~\ref{lem:flags-names-cut}, and equality of ranks forces equality at the witnessing frame.
Thus the quotient is ordered with strict rank increase. A comparison with a rank gap larger than one has intermediate labels by the successive cuts at a witnessing frame, lifted to the later label's frame by Lemma~\ref{lem:horizontal-germs-predecessors}. These lifted labels have ranks at most $m$ and represent intermediate germs. The scalar and all restrictions transport by conjugation.

\textup{(2)}\enspace \emph{Pointed labels.} A comparison of labels at the same frame with common pointing reflects down from its witnessing frame by part 1 of Lemma~\ref{lem:horizontal-germs-predecessors}.
For a germ preceding $L$ use a common witness. There its representative contains the restriction of $L$. By part 2 of that lemma this predecessor lifts uniquely to the interval at $X$.
The lift represents the required germ by comparison at the witness. Any two such lifts are pointed by $L$, so reflection gives uniqueness and the exact order.

\textup{(3)}\enspace \emph{Unions and joins.} Every predecessor in the union also contains the common pointing. Hence the separate order identifications agree on overlaps and on comparisons across intervals.
For a surviving common upper label $D$, the terminal of the intersection contains $D$ by perfection and so is a predecessor of it. Every other perfect group in both given subgroups lies in that terminal.
This proves the join assertion. Under incidence each restricted label contains the new pointing by perfection. The predecessor identifications from part 2 and the actual restriction maps in Lemma~\ref{lem:horizontal-germs-predecessors} give persistence, including for transported labels.
\end{proof}

Even for $w=1$ two frames may require rank $3w$ before any cuts are considered. In a paired basis with primal vectors $e_i$ and dual forms $f_i$, take the two axes
\begin{equation*}
    (\langle e_1\rangle,\langle f_1\rangle),\qquad
    (\langle e_1+e_2\rangle,\langle f_1+f_3\rangle).
\end{equation*}
Both evaluation matrices are $(1)$. The sums of the two lists in each sign have dimension two, with pairing of rank one. Lemma~\ref{lem:chart-frames-completion} gives minimum rank three.
\fi

\section{Moving to a single representative}\label{sec:flags-anchor}
\ifoutline\else

Fix the first germ of a flag. We wish to arrange that every vertex carrying an entry of a chain uses the restriction of the same representative. It may be necessary to enlarge the frames to do so. We can use one upper order over the first vertex of each flag. The further vertices of the flag cost no additional ranks in the estimate below.

\begin{lemma}\label{lem:horizontal-germs-anchor}
Work in the cap of ranks at most $w$ in Definition~\ref{def:horizontal-germs-germ}. For a germ $\gamma$ let $\cD_\gamma$ consist of vertices $x$ admitting a representative of $\gamma$ at $X$ containing $A_x$. It is an upper order. Choose a representative $H$ of occurrence rank $s$ at a frame $C$ of rank $c\Le R$.
In degrees through $j\Ge0$, there is a chain map from $\cD_\gamma$ through rank $R$ to the relative source $\cY(H,C)$, whose composite with inclusion is homotopic to the entering inclusion in $\cD_\gamma$. The map and homotopy use only ranks through
\begin{equation*}
    w_0=R+2c+s\Le3R+m.
\end{equation*}
Take $w\Ge w_0$ in Definition~\ref{def:horizontal-germs-germ} and retain spare $e_j$ at $w_0$. The move uses the same integral chains for all covariant coefficients, also for coefficients defined on the entire source and zero off $\cD_\gamma$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:horizontal-germs-order}, the representative containing $A_x$ is unique when it exists. It restricts to a pointed representative at every larger vertex, so $\cD_\gamma$ is upward closed.
By Proposition~\ref{thm:flags-lifts-retention}, $H$ contains an allowed terminal. Indeed one may retain a minimal subgroup of $H$ over its scalar and use the rank bound $m$ on the occurrence.
The relative source is thus genuine and lies in $\cD_\gamma$.

\emph{The carrier to fill.} Fix a $k$-flag entering through $R$, with first vertex $x\in\cD_\gamma$ of rank $r$. Then $r+k\Le R$. Write $L$ for its pointed representative. The desired order over $x$ consists of all vertices $y=(Y,A_y)$ through rank $w_0$ with
\begin{equation*}
    Y\Ge X,\quad Y\Ge C,\qquad A_y\Le J=A_x\cap H.
\end{equation*}
To apply Theorem~\ref{thm:flags-lifts-interval}, we seek one mark imposed on every such $Y$. By Lemma~\ref{lem:horizontal-germs-compression} and equality of ranks, we have $L[W]=H[W]$ for some common enlargement $W$ of frame rank at most $b=r+2c+s\Le w_0-k$. Indeed inside a witness we first complete $X,C$ through rank $r+2c$ as in part 1 of Lemma~\ref{lem:horizontal-germs-order}. Compression then costs at most $s$. Thus $A_x[W]\Le J$, and $\pi(J)$ contains $S_W$.

\emph{One common mark.} Use Lemma~\ref{lem:flags-witness-least} with the single point $J$ in the coset action on $G/J$ and size bound $2b$ since $|W|\Le2b$. Its least witness mark $D$ satisfies $D\Le W$ and $T_D\Le\pi(J)\Le S_X\cap S_C$.
Since the fixed spaces of $T_D$ are exactly $D$ by Lemma~\ref{lem:chart-frames-structure}, the mark contains both $X$ and $C$. Its completion rank is at most $b$ since $W$ completes it.
Every vertex $y$ of rank at most $w_0$ with $A_y\Le J$ has frame containing $D$ by leastness. To check the dimension requirements, use $b\Le w_0\Le w$ in the bound on $n$. It gives both $n\Ge n_*+4b$ and $n-w_0\Ge n_*+2b$.

At any full completion $U$ of $D$ within the cap, $S_U\Le T_D$ and so $J[U]=(J\cap\pi^{-1}S_U)^\infty$ covers $S_U$. Retain a minimal subgroup of $J[U]$ over $S_U$ in the original construction. The resulting terminal lies both in $A_x$ and in the occurrence $H$, by simultaneous retention in Proposition~\ref{thm:flags-lifts-retention}.
Therefore $J[U]$ contains an allowed terminal at $U$. Over $U$, membership of any terminal in $J$ is precisely membership in $J[U]$ by perfection. Thus the cap with mark $D$ and extra condition $A_y\Le J$ meets the additional hypothesis of part 2 of Theorem~\ref{thm:flags-lifts-interval}.
Its height $w_0\Ge b+k\Ge b(D)+g_{k-1}$ suffices for acyclicity through $k-1$, including nonemptiness for $k=0$.

\emph{Transporting entries.} This cap is exactly the desired order of vertices of $\cY(H,C)$ above or equal to $x$. Use the entire cap as carrier for a flag beginning at $x$. This avoids choosing the same witnessing enlargement $W$ for different first vertices.
Carriers shrink on faces and lie above the input first vertex. Apply Lemma~\ref{lem:flags-interval-shift}. Its cones stay in $\cD_\gamma$, and its naturality gives the assertion for all coefficients.
In the version with coefficients zero off $\cD_\gamma$, a nonzero entry at the first vertex already puts its whole flag in $\cD_\gamma$.
\end{proof}
\fi

\section{Two operations on the row group}\label{sec:flags-literal}
\ifoutline\else

We now have two ways to select a position. Its point terminal can lie in a given subgroup, or its germ can lie above a given germ. The example of the two affine origins shows that the latter test can keep more positions. In the row calculations we will need both tests at once. We first define the coefficients on germs and then the coefficients that use actual subgroup inclusion.

\begin{definition}\label{def:horizontal-germs-literal}
Take one active system as in Definition~\ref{def:horizontal-obstruction-active}. Thus $Y_X$ is the set of all positions with mark contained in $X$, $D_X$ is the row subgroup of their coefficient sum, and $M(x)$ is the sum of the $A_x$-fixed entries at the active positions, with zero elsewhere.
Here $X$ denotes the frame of the vertex $x$. Write $R(S)=\bigoplus_{\eta\in S} R_\eta$. For any subgroup $D$ of a coordinate sum, $\operatorname{pr}_S D$ forgets entries outside $S$, whereas $D[S]$ requires those entries to vanish.

The point group $L_\eta(X)$ is an occurrence of rank at most $m$ by Lemma~\ref{lem:horizontal-obstruction-pointing}. Its germ $\gamma_\eta$ is independent of the eligible frame. Indeed at a common enlargement $Z$ as in Lemma~\ref{lem:horizontal-germs-order} the restriction from either frame is $(G_\eta\cap\pi^{-1}S_Z)^\infty$, by perfect maximality as in Lemma~\ref{lem:flags-rows-point-terminal}. This equality requires no row system at the auxiliary frame. For a germ $\xi$ let
\begin{equation*}
    Y_X(\xi)=\{\eta\in Y_X:\xi\Le\gamma_\eta\}.
\end{equation*}
We say the positions in $Y_X(\xi)$ \emph{carry} $\xi$. At $x$ take as the \emph{active order} the union of the predecessor intervals of active point germs and the initial label $0$. For a label $\xi$ use the coefficient
\begin{equation*}
    F(\xi,x)=\im\bigl(
    M(x)\longrightarrow R(Y_X(\xi))/\operatorname{pr}_{Y_X(\xi)}D_X
    \bigr).
\end{equation*}
The coordinate map here is projection. At $0$ this gives $F(0,x)=F(x)$ by \eqref{eq:active-rows}. For $\xi\Le\xi^\prime$ use projection onto the smaller set $Y_X(\xi^\prime)$. Let $J_\gamma^\bullet(x)$ be the fixed-first cochains beginning with $\gamma$, with entry at the last label, using only the faces keeping $\gamma$ first. Use zero if $\gamma$ is absent.
Incidence uses the zero extension of old outputs and zero on new flags. Old labels and their predecessors persist by Lemma~\ref{lem:horizontal-germs-order}. A new last label receives zero from every old active output, since otherwise its old position germ would have had this predecessor already.

Fix one representative $H$ of $\gamma$ at $C$. We call $\cY(H,C)$ the \emph{anchored source}. Work on this source. Write $H_X=H[X]$. Define the \emph{literal set} $J_X$, its denominator, and the vanishing lists $W_\eta$ for $\eta\in J_X$ by
\begin{equation*}
    J_X=\{\eta\in Y_X:L_\eta(X)\Le H_X\},\quad D'_X=(\operatorname{pr}_{Y_X(\gamma)}D_X)[J_X],
    \quad W_\eta=\ker(N(H_X)\to N(L_\eta(X))).
\end{equation*}
Use the order by inclusion of all signed subspaces $T\Le W_\eta$ for at least one $\eta\in J_X$, together with zero. For such $T$ set
\begin{equation*}
    Z_T=\{\eta\in J_X:T\Le W_\eta\},\quad B_X(T)=R(Z_T)/\operatorname{pr}_{Z_T}D'_X,
    \quad B_x^\circ(T)=\im\bigl(M(x)[Z_T]\to B_X(T)\bigr).
\end{equation*}
We call these $T$ the \emph{first lists} since the names are all taken on the same $H_X$ before any cuts. Use fixed-first cochains at zero for both list systems. Their maps on entries are the indicated projections as the last list increases.
\end{definition}

To obtain $D'_X$, we may forget entries outside $Y_X(\gamma)$ but must require zero on $Y_X(\gamma)\setminus J_X$. Only then do we project to $Z_T$. To see the effect, consider just the operations on coordinates, taking the binary rows
\begin{equation*}
     D_X=\langle (1,1,1,1),(0,1,0,1)\rangle.
\end{equation*}
In the order $a,b,c,d$ take $Y_X(\gamma)=\{a,b,c\}$, $J_X=\{a,b\}$ and $Z_T=\{a\}$. The first projection gives the span of $(1,1,1)$ and $(0,1,0)$. Requiring zero at $c$ leaves the span of $(0,1)$ on $\{a,b\}$. The final projection to $a$ gives zero. Direct projection of $D_X$ to $a$ would give all of $\F_2$.

\begin{figure}[htbp]
   \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
  cellset/.style={rounded corners=1pt,line width=.5pt,draw=Ink!65},
  removed/.style={text=Ink,fill=Ink!7,minimum height=8pt,inner sep=1.6pt}]
  \foreach \x/\endx in {0/2.4,4.35/6.15,8.25/9.45,11.65/12.25}{
    \draw[cellset] (\x,-.96) rectangle (\endx,.34);
  }
  \foreach \x/\letter/\upper/\lowerentry in {.3/a/1/0,.9/b/1/1,1.5/c/1/0,2.1/d/1/1,
       4.65/a/1/0,5.25/b/1/1,5.85/c/1/0}{
    \node at (\x,.66) {$\letter$};
    \node at (\x,.02) {$\upper$};
    \node at (\x,-.64) {$\lowerentry$};
  }
  \draw[Accent,thick] (5.85,.02) circle (.231);
  \foreach \x/\letter/\lowerentry in {8.55/a/0,9.15/b/1,11.95/a/0}{
    \node at (\x,.66) {$\letter$};
    \node at (\x,-.64) {$\lowerentry$};
  }
  \node[removed] at (8.85,0) {\rule{6pt}{.65pt}};
  \node[removed] at (11.95,0) {\rule{6pt}{.65pt}};
  \draw[gi arrow] (2.57,-.3)--node[above,inner sep=3pt] {forget $d$} (4.18,-.3);
  \draw[gi arrow] (6.32,-.3)--node[above,inner sep=3pt] {$c=0$} (8.08,-.3);
  \draw[gi arrow] (9.62,-.3)--node[above,inner sep=3pt] {forget $b$} (11.48,-.3);
  \node at (1.2,-1.39) {$D_X$};
  \node at (5.25,-1.39) {$\operatorname{pr}_{Y_X(\gamma)}D_X$};
  \node at (8.85,-1.39) {$D'_X$};
  \node at (11.95,-1.39) {$\operatorname{pr}_{Z_T}D'_X$};
\end{tikzpicture}

   \caption{Project to $\{a,b,c\}$, keep rows supported on $\{a,b\}$ and project to $\{a\}$. A dash marks an omitted row.}
   \label{fig:denominators}
\end{figure}

Figure~\ref{fig:denominators} also illustrates why the literal set has to be specified at the frame under consideration. If $c$ becomes literal and the last list still selects only $a$, the row $(1,1,1)$ now survives the middle operation and gives a nonzero row on $a$.

We next identify all last labels which are obtained by imposing names on $H_X$ in one step. For each nonzero list we take the terminal of the simultaneous zero conditions, as in Definition~\ref{def:flags-names-name} and Lemma~\ref{lem:flags-names-cut}. At zero we keep $H_X$.

\begin{lemma}\label{lem:horizontal-germs-first}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For $T$ in the literal list order, imposing it with any origin on $H_X$ gives the same germ $\gamma(T)$, and $\gamma(0)=\gamma$. This assignment embeds the list order. One has
\begin{equation*}
    Z_T=J_X\cap Y_X(\gamma(T)).
\end{equation*}
\item When $\gamma$ occurs in the active order at $x$, represent each active-order label $\xi\Ge\gamma$ by its unique pointed group $L$ at $X$. Put
\begin{equation*}
    T(L)=\ker(N(H_X)\to N(L)).
\end{equation*}
Replacing $L$ by the simultaneous zero terminal of $T(L)$ at the origins fixed by $A_x$ gives an order retraction $h$ to the first-list labels in this order. It satisfies $\gamma\Le h(\xi)\Le\xi$ and preserves the strict upper order of $\gamma$.
\item Old literal positions and their whole lists persist under enlargement. The retraction commutes with incidence on old labels. For an old label $\xi\Ge\gamma$ in the active order, incidence preserves and reflects first-list status.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Origins and carriers.} At $\eta\in J_X$ the group $L_\eta(X)$ is an occurrence in $H_X$ by Lemma~\ref{lem:flags-names-cut}. Each $T\Le W_\eta$ can be centered at the origin fixed by $L_\eta(X)$, since the classes vanish there.
Its terminal contains $L_\eta(X)$, hence has absolute occurrence rank at most $m$. For any other origin the rank is the same, namely the rank of $H_X$ plus $\dim T$ by the same cut calculation.
In particular $\dim T\Le m$. To remove the differences of two origins choose a basis of $T$ in each sign and complete their signed difference vectors on that basis to a paired frame in the complement of $X$.
By Lemma~\ref{lem:chart-frames-completion}, at most $\dim T$ additional axes suffice. The total rank is at most $w+m$, within the comparison range. Projecting off those axes makes the two restrictions equal by Lemma~\ref{lem:flags-names-ordinary-restriction}.

Inclusion of lists gives germ order by taking compatible origins. Conversely if simultaneous terminals compare after enlargement, the kernels of restriction from the ordinary restriction of $H_X$ at that enlargement are ordered by inclusion in the corresponding direction.
By Lemma~\ref{lem:flags-names-cut} these kernels are exactly the restricted lists. Ordinary injectivity reflects their inclusion to $X$. This proves the order embedding.

The centering at $L_\eta(X)$ proves one inclusion for $Z_T$. Conversely, if $\eta\in J_X$ and $\gamma(T)\Le\gamma_\eta$, on a common enlargement the point terminal lies in the simultaneous terminal.
Every name of $T$ there vanishes on that point terminal. Ordinary injectivity for $L_\eta(X)$ gives vanishing before enlargement. This holds also at inactive literal positions with no common pointing with $A_x$.

\textup{(2)}\enspace \emph{The retraction.} Inside the anchored source $A_x\Le H_X$. By Lemma~\ref{lem:horizontal-germs-order} the pointed representative of $\gamma$ is $H_X$ itself. For $\xi\Ge\gamma$ in the active order one has $A_x\Le L\Le H_X$.
Also $L$ contains the terminal of some active position, except possibly at the initial label itself. Thus the list $T(L)$ occurs in the literal order, using zero at $\gamma$.
Its origins fixed by $L$ are exactly those fixed by $A_x$ by uniqueness. The resulting simultaneous terminal contains $L$. Its germ still lies in the active interval and is $\gamma(T(L))$.
For nested groups the vanishing lists are nested in reverse and the origins agree on overlaps. The formula is therefore monotone and below the identity. The kernel calculation in Lemma~\ref{lem:flags-names-cut} gives identity on its image, and a proper occurrence in $H_X$ has a nonempty first cut, hence a nonzero vanishing list. This proves the strict-upper assertion.

In particular the first-list labels in the active interval are exactly the lists carried by an active position there, together with zero when the interval is present. Indeed an active position carrying $\gamma$ is literal by reflection in Lemma~\ref{lem:horizontal-germs-order} at the common $A_x$. Then use part 1 with that position.

\textup{(3)}\enspace \emph{Persistence.} The point terminal restricts by Lemma~\ref{lem:flags-rows-point-terminal}, and $H_X$ by ordinary restriction.
Thus a literal position persists and its entire $W_\eta$ restricts isomorphically by part 3 of Lemma~\ref{lem:horizontal-germs-predecessors}. The same statement applies to $T(L)$ for every pointed representative.
The origins project to the forced origins at the new pointing, so the simultaneous terminal is the restriction of the old one. If the restricted label equals its simultaneous terminal, it already did so before restriction by reflection in Lemma~\ref{lem:horizontal-germs-predecessors}.
\end{proof}
\fi

\section{Cochains on the first lists}\label{sec:flags-first-lists}
\ifoutline\else

We will compare three cochain maps. Only the first is asserted to induce isomorphisms on cohomology. Write $B^\bullet$ and $(B^\circ)^\bullet$ for the two complexes of Definition~\ref{def:horizontal-germs-literal}. We use zero on repeated labels in all the complexes.

\begin{proposition}\label{thm:horizontal-germs-first-lists}
On the anchored source write $J_{\gamma,\mathrm{first}}^\bullet$ for the restriction of $J_\gamma^\bullet$ to its simultaneous first-list flags. There are natural cochain maps
\begin{equation*}
    J_\gamma^\bullet\longrightarrow J_{\gamma,\mathrm{first}}^\bullet
    \longleftarrow (B^\circ)^\bullet
    \longrightarrow B^\bullet.
\end{equation*}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The restriction on the left induces isomorphisms on cohomology.
\item The map from $(B^\circ)^\bullet$ to the restricted system is termwise onto. The map to $B^\bullet$ is termwise injective. At every last list the literal carrying set is $Z_T=J_X\cap Y_X(\gamma(T))$. These statements use the supported denominator $D'_X$ in the literal system.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Order deformation.} Work first at a vertex with the interval present. As in Lemma~\ref{lem:flags-chains-join-contraction}, the fixed-first cochains are the augmented cochains on the strict upper order of $\gamma$, shifted one degree and with coboundary negated.
The augmentation group is the coefficient at $\gamma$. For the retraction $h$ in Lemma~\ref{lem:horizontal-germs-first}, a right inverse to restriction on this strict order is
\begin{equation*}
    (\iota c)(\xi_0,\ldots,\xi_v)
      = F(h\xi_v\Le\xi_v,x)\,c(h\xi_0,\ldots,h\xi_v).
\end{equation*}
Here $F(h\xi_v\Le\xi_v,x)$ denotes incidence on the last coefficient. This is a cochain map by the composition rule for incidences, using zero on degenerate flags. At the augmentation use identity.

For the ordinary coboundary signs on this strict order, compare $\iota$ composed with restriction to the identity by the prism evaluating $c$ on
\begin{equation*}
    \sum_{i=0}^{v-1}(-1)^i
      (h\xi_0,\ldots,h\xi_i,\xi_i,\ldots,\xi_{v-1}),
\end{equation*}
for a degree-$v$ cochain and an input flag of degree $v-1$. It is zero to the augmentation group. The displayed flags are weakly ordered because $h\Le\id$.
Deleting a vertex away from the change of maps cancels against the term first deleting that vertex in the input and then inserting the corresponding pair. At each insertion, deleting one of the pair cancels with the corresponding deletion at the neighboring insertion, except at the two ends. There remain the identity and the negative pullback of restriction.
When the final deletion changes the coefficient, the resulting incidence is precisely the last-label map in the pullback, by composition. Repetitions contribute zero in normalized cochains.
The two maps agree at the augmentation. Negate this homotopy for the fixed-first signs. This proves the cohomology isomorphism at the vertex, including for quotient coefficients.

The restriction commutes with extension by zero because first-list status persists and reflects on old labels by part 3 of Lemma~\ref{lem:horizontal-germs-first}. If the interval is absent, both sides are zero. Thus the isomorphisms are natural.

\textup{(2)}\enspace \emph{Projection from the actual rows.} The formula for $Z_T$ is part 1 of Lemma~\ref{lem:horizontal-germs-first}. Every active position carrying $\gamma(T)$ carries $\gamma$ and is literal.
Its contribution can therefore be represented inside $M(x)[Z_T]$. If $d'\in D'_X$, choose a lift $d\in D_X$. It has zero coordinates on $Y_X(\gamma)\setminus J_X$.
Since $Y_X(\gamma(T))\subseteq Y_X(\gamma)$, the projection of $d$ to $Y_X(\gamma(T))$ is exactly the projection of $d'$ to $Z_T$ extended by zero. This implication makes the map to the original coefficient well defined and surjective on the active image.
In particular we have only used the implication from a zero restriction on the whole of $Y_X(\gamma)\setminus J_X$ to a zero restriction on the corresponding omitted positions at $\gamma(T)$. If a first-list flag has no active carrier, its active image is zero. The inclusion into the literal coefficient is injective by definition.

The maps commute with the last-list projections. Under horizontal incidence old literal positions and their whole lists persist by Lemma~\ref{lem:horizontal-germs-first}.
The zero extension of a lift of $d'$ remains zero on the omitted carrying positions, so still realizes a supported denominator entry. No new last list can receive an old nonzero literal output, since every list at a persisting literal position comes from its old list space. This holds even before quotienting out the denominator.
If a flag has an old last list, every predecessor is likewise old. If its last list is new, the only face that could be old drops this list, and its coefficient projects to zero there. Thus zero extension commutes with the differential and both maps are natural.
\end{proof}

To use the ordinary flags on these groups we still have to estimate the degrees of two actions. The full normalizer of a vertex acts on all the positions of its frame. In addition, the group on the axes added since an earlier frame acts on the span of the arriving image. The first lists make it possible to distinguish the directions along which the positions themselves may change under this second action.
\fi
\space%
\fi

\ifnum\LastChapter>51
\chapter{Relations after fixing affine coordinates}\label{ch:activation}
\ifoutline\else
Suppose we impose two affine conditions at once and one of them already belongs to the first list of a position. How much movement remains at this position? The answer depends on the intersection of the imposed list and the first list. We compute the exact change in the number of moving constituents. For each nonzero intersection this lets us use the width bound of Chapter~\ref{ch:coinvariants} at a smaller count.

The argument follows \citet[Appendix~V.4]{HJSub26}. At a fixed frame the first lists give a cochain complex with a copy of the coefficient of a position on each of many flags. We can group all the conditions on those copies at the position itself. This gives a row group whose quotient kills any row supported on positions sharing a nonzero name. First we establish the consequences of this vanishing for arbitrary such quotients.

We then return to the two hypotheses of Definition~\ref{def:horizontal-ordinary-bounds}. In the notation of Chapter~\ref{ch:flags} we need the image of the cohomology on active entries in that on the literal positions. The estimate at a fixed frame will control all images coming from it. For the group at a receiving frame we will instead count the columns specifying a single position and its predecessors.
\fi

\section{The count after imposing some of the names}\label{sec:horizontal-zero}
\ifoutline\else

For now the scalar acts on a space $V$ over $E=\F_q$ with $q$ a power of $p$. In the application $V$ will be the complementary space at a frame and $F$ will be the perfect group acting on that space. Use $N(F)$ and $X(T)$ from Definition~\ref{def:flags-names-name}. A dimension of a signed list is the sum of the dimensions in the two signs.

\begin{definition}\label{def:horizontal-zero-joint}
Use a finite perfect $p$-cover $\pi:F\to S=\SL_E(V)$ with kernel $P$ and a stationary system of positions $I$ of count at most $j$ as in Definition~\ref{def:flags-private-stationary}, with coefficients $R_y$. Use the dimension bound $n_*$ of Section~\ref{sec:flags-names} on the scalar and at ordinary restrictions. For $y\in I$ put
\begin{equation*}
    P_y=P\cap F_y,\qquad L_y=(F_y)^\infty,\qquad
    A_y=\ker\bigl(N(F)\to N(L_y)\bigr).
\end{equation*}
Here $F_y$ is the point stabilizer. The index $y$ always denotes a position in this calculation, so $A_y$ here is a list of names. We will write $x$ for a decorated vertex when we need the terminal $A_x$. Use one linear choice of representatives $\lambda$ on a basis of both signed name spaces and extend linearly. For a signed list $T$ write $\lambda_T$ for its joint reading in $X(T)$ and set
\begin{equation*}
    G_T=\{g\in F:\lambda_T(g)=0\},\qquad
    P_T=G_T\cap P,\qquad F(T)=G_T^\infty.
\end{equation*}
Here $G_T$ is the entire stabilizer of the chosen zero and $P_T$ is its actual kernel over the scalar. We keep these separate from the perfect terminal $F(T)$. The origins of all these conditions are compatible. We call $A_y$ the first list of $y$. Denote the unique origin in $X(A_y)$ fixed by $L_y$ by $w_y$. It exists since all those classes vanish on $L_y$ and is unique by Lemma~\ref{lem:flags-names-translations}.
\end{definition}

For example, take $F=V^3\rtimes S$ with diagonal scalar action and let $\lambda_i$ read translation in the $i$-th copy of $V$. These names form a basis of $N^+(F)$ by Lemmas~\ref{lem:flags-names-translations} and~\ref{lem:chart-thin-signed-maps}, and $N^-(F)=0$. The group is perfect since $S$ is perfect and its differences span each copy of $V$. Let it act on $V^2$ using the first two translations, with trivial coefficients. Every position $y=(u,v)$ has count two, and we have
\begin{equation*}
       A_y=\langle\lambda_1,\lambda_2\rangle,\qquad
       w_y(\lambda_1)=u,\qquad w_y(\lambda_2)=v.
\end{equation*}

Indeed $P_y$ is the third copy of $V$, and a name vanishes on $L_y$ precisely when its translation vanishes on $P_y$ by Lemma~\ref{lem:flags-names-cut}. If we impose $T=\langle\lambda_2,\lambda_3\rangle$, only the first translation remains. On the complement of a paired frame containing $v$ in its primal space, the new count is one. We lost just the dimension of $T\cap A_y$.

\begin{lemma}\label{lem:horizontal-zero-readings}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The list $A_y$ is constant on each $F$-orbit, of dimension at most the count of $y$, and is nonzero at every position of positive count. The readings satisfy
\begin{equation*}
    w_{gy}=\pi(g)w_y+\lambda_{A_y}(g).
\end{equation*}
\item For every signed list $T$, $G_T$ covers $S$ and
\begin{equation*}
    \lambda_T(P)=X(T),\qquad
    \lambda_T(P_y)=\{u\in X(T):u|_{T\cap A_y}=0\}.
\end{equation*}
Within one $F$-orbit, the $P_T$-orbits are exactly the fibers of $w_y|_{T\cap A_y}$. Every scalar fixing this restricted reading pointwise has a lift in $(G_T)_y$.
\item Put $J=T\cap A_y$. Suppose the values of $w_y|_J$ lie in the respective lists of a full frame $C$ with at least $n_*$ axes outside it. Then $y$ is stationary for $B=G_T\cap\pi^{-1}S_C$, with count $j_y-\dim J$ if its old count was $j_y$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Fixed origins.} By Lemma~\ref{lem:flags-names-cut} the terminal $L_y$ is an occurrence whose rank is its count, and a first cut exists at positive rank.
The list $A_y$ can be imposed at the origin fixed by $L_y$. Its simultaneous terminal contains $L_y$ and has rank $\dim A_y$, giving the bound. A name lies in $A_y$ exactly when it vanishes on $P_y$ in its translation map.
This is part 3 of Lemma~\ref{lem:flags-names-cut}. Since conjugation on the translations restricted to $P$ acts by the scalar, this description makes $A_y$ invariant along the orbit.
The displayed formula follows by applying $g$ to the fixed origin and using uniqueness at $gL_yg^{-1}$. In particular $F_y$ fixes $w_y$ in the affine action.

\textup{(2)}\enspace \emph{One kernel correction.} Surjectivity of the joint translations and coverage by $G_T$ follow from Lemma~\ref{lem:flags-names-translations}. The image of $P_y$ is stable under all of $S$, since $F_y$ covers $S$ and normalizes $P_y$.
In the semisimple sum $X(T)$ a submodule is determined by the scalar maps to the two signed simples vanishing on it. Indeed the quotient is semisimple and its simple projections separate points.
These maps are precisely evaluations on the signed elements of $T$ by Lemma~\ref{lem:chart-thin-signed-maps}. Namely, on choosing a basis of $T^\epsilon$, each scalar map to $V^\epsilon$ is an $E$-linear combination of the corresponding coordinate projections and is zero on the other sign. The vanishing evaluations are exactly those at $T\cap A_y$ by part 1. This proves the second image formula.

For two positions of the same old orbit and with equal restricted readings, choose $b\in P$ taking the first to the second by stationarity. Its displacement on $T$ vanishes on $T\cap A_y$.
Right multiplication by one element of $P_y$ cancels the full displacement by the image formula. The corrected element is in $P_T$. Conversely this group preserves the readings in question.
If $s\in S$ fixes the specified reading, take a lift $g\in F_y$ with scalar $s$. Its displacement $\lambda_T(g)$ vanishes on $T\cap A_y$ by the fixed-origin formula.
Correct on the left by an element of $P_y$ with translation $-\lambda_T(g)$. This gives a lift in $(G_T)_y$.

\textup{(3)}\enspace \emph{The count on one fiber.} Part 2 gives $\pi(B_y)=S_C$, so stationarity passes by Lemma~\ref{lem:flags-private-stationary-restriction}. The key identity is
\begin{equation}\label{eq:first-kernels}
                       P_J=P_T P_y .
\end{equation}
Indeed $P_y\Le P_J$ and a member of $P_J$ has translation on $T$ vanishing on $J$. Part 2 realizes that translation in $P_y$, so the two elements differ by a member of $P_T$.
Insert $P_J$ between $P$ and $P_y$ and let $B_y$ act. The first quotient is $X(J)$ via translations on $J$. Its action is linear by the scalar and each signed coordinate contributes one moving copy on the complementary scalar. By Lemma~\ref{lem:chart-orbits-refinement} the interval from $P_J$ to $P_y$ contributes the remaining $j_y-\dim J$ moving copies, since restriction to this scalar preserves the old multiplicities.

Use the $B_y$-invariant series $(P_J\cap P_i)P_y$ of Definition~\ref{def:chart-orbits-grades}, with the original characteristic series $(P_i)$ of $P$. Intersect it with $P_T$. At each step $K\Ge K'$ of the series before intersection, \eqref{eq:first-kernels} gives $K=(K\cap P_T)P_y$ and $P_y\Le K'$, so inclusion gives an equivariant isomorphism
\begin{equation*}
    (K\cap P_T)/(K'\cap P_T)\simeq K/K'.
\end{equation*}
These are the multiplicities for the orbit under $B$ by the same refinement lemma, since the new endpoints are $P_T$ and $P_T\cap P_y$.
\end{proof}

Comparing elementary sections individually avoids any normality assumption on $P_y$ in $P_J$. We have computed the count for the actual zero stabilizer, including every element of $P_T$. It is this group that is used to take coinvariants.
\fi

\section{New names after imposing all the first lists}\label{sec:activation-intersection}
\ifoutline\else

To argue inductively on the count we shall also work with a perfect terminal. This introduces a second question. If a number of positions have no common nonzero name vanishing on their terminals, could one appear after imposing the joint conditions? A new name need not come from the starting group. We first prove an intersection formula for the images of the restriction maps.

\begin{lemma}\label{lem:horizontal-zero-intersection}
Let $A_i$ be any nonempty finite family of signed sublists of one list $R\Le N(F)$. All restrictions in the formula below take values in $N(F(R))$. Then
\begin{equation*}
    \bigcap_i\im\bigl(N(F(A_i))\to N(F(R))\bigr)
      =
    \im\Bigl(N\Bigl(F\bigl({\textstyle\bigcap_i A_i}\bigr)\Bigr)\to N(F(R))\Bigr).
\end{equation*}
This formula concerns only the groups and names, with no hypothesis on any positions.
\end{lemma}

\begin{proof}
A name on $F(\bigcap_i A_i)$ gives compatible restrictions to all the $F(A_i)$, proving one inclusion. For the converse start with two lists $A,B$. Suppose $f_A,f_B$ on $F(A),F(B)$ agree on $F(R)$. Then
\begin{equation*}
    f_A|_{F(A+B)}-f_B|_{F(A+B)}
    \in \ker\bigl(N(F(A+B))\to N(F(R))\bigr).
\end{equation*}
The group $F(R)$ is the simultaneous terminal in $F(A+B)$ for the residual list $R/(A+B)$.
More precisely take an arbitrary complement of $A+B$ in $R$ in each sign and restrict it. The restriction is injective on this complement by Lemma~\ref{lem:flags-names-cut}, and the origins use the same representatives throughout.
By the restriction-kernel formula there, the discrepancy is the restriction of a member of $R$. Subtract its restriction from the first name, without changing its image on $F(R)$.

The adjusted names now agree on $F(A+B)$. Apply Lemma~\ref{lem:flags-names-affine} to paste them to $F(A\cap B)$. The resulting name restricts on $F(R)$ to the given common image. Iterating the two-list result proves the assertion.
\end{proof}

Fix a common set of zero conditions. We retain just those positions whose forced origins are supported on a chosen full paired frame. Ordinary restriction to that frame then makes all those origins zero at once.

\begin{lemma}\label{lem:horizontal-zero-activation}
Select a union of $F$-orbits and take $R\Le N(F)$ containing all their first lists. Impose a full frame $C$ with at least $n_*+2$ axes outside it. Let $I_C$ consist of the selected positions for which all values of $w_y$ lie on the corresponding signed spaces of $C$. Write
\begin{equation*}
    F^c=F[C],\qquad R^c=R|_{F^c},\qquad
    F_*=(G_R\cap\pi^{-1}S_C)^\infty.
\end{equation*}
Restriction of names uses the projection off $C$. For $y\in I_C$ set $A_y^c=A_y|_{F^c}$, $L^c_y=L_y[C]$, and let
\begin{equation*}
    L_{*,y}=((F_*)_y)^\infty,\qquad
    A_{*,y}=\ker(N(F_*)\to N(L_{*,y})).
\end{equation*}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The group $F_*$ is $F^c(R^c)$. It preserves $I_C$, and every retained point is stationary for it. If its old count is $j_y$, the new count is exactly $j_y-\dim A_y$.
\item One has
\begin{equation*}
    A_{*,y}\subseteq
      \im\bigl(N(F^c(A_y^c))\to N(F_*)\bigr).
\end{equation*}
For any nonempty finite set of retained points $y_i$ with $\bigcap_i A_{y_i}=0$, one has $\bigcap_i A_{*,y_i}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Exchanging the cuts.} The subgroup $G_R\cap\pi^{-1}S_C$ preserves every imposed reading in $C$ and covers $S_C$, by Lemma~\ref{lem:horizontal-zero-readings}.
Its terminal is $F^c(R^c)$ by Lemma~\ref{lem:flags-names-ordinary-restriction} and terminal maximality. The same ordinary restriction gives $L_y^c$ as an occurrence of rank $j_y$ in $F^c$.
The kernel of the map of name spaces from $F^c$ to $L_y^c$ equals $A_y^c$ by Lemma~\ref{lem:horizontal-germs-predecessors}. Their prescribed origins there are zero because $w_y$ was supported in $C$.
Thus $L_y^c\Le F^c(A_y^c)$, with relative rank $j_y-\dim A_y$ by Lemma~\ref{lem:flags-names-cut}.

Choose a signed complement $T_y$ of $A_y^c$ in $R^c$. Thus $R^c=A_y^c\oplus T_y$. The residual list $T_y$ restricts injectively to $L_y^c$ since the whole restriction kernel is $A_y^c$. Apply Lemma~\ref{lem:flags-names-exchange} in $F^c(A_y^c)$ with occurrence $L_y^c$ and this residual list. The two zero terminals after imposing the residual list are
\begin{equation*}
    F^c(A_y^c)\bigl(T_y|_{F^c(A_y^c)}\bigr)=F^c(R^c)=F_*,\qquad L_y^c(T_y|_{L_y^c})=(L_y^c\cap F_*)^\infty
    = L_{*,y}.
\end{equation*}
Indeed any perfect subgroup of $F_*$ fixing $y$ lies in $L_y$ by perfection and then in $L_y^c$ by its scalar image. The reverse inclusion is immediate. The exchange shows that $L_{*,y}$ covers $S_C$ and has the unchanged relative rank $j_y-\dim A_y$ in $F_*$.
The stationary hypotheses on the actual point pass by Lemma~\ref{lem:flags-private-stationary-restriction}. Its count equals this terminal rank by the point calculation of Lemma~\ref{lem:flags-names-cut}.

\textup{(2)}\enspace \emph{No common new line.} The restriction-kernel identity of Lemma~\ref{lem:flags-names-exchange} gives the first inclusion, in fact with lifts vanishing on $L_y^c$.
For the family, $\bigcap_i A_{y_i}^c=0$ by ordinary injectivity. Apply Lemma~\ref{lem:horizontal-zero-intersection} in $F^c$ using $R^c$. A common new vanishing name lifts to some $z\in N(F^c)$.

Choose one represented position $y$. The restriction of $z$ to $L_y^c$ dies on $L_{*,y}$. The latter is the simultaneous terminal on $L_y^c$ for the residual list just used.
The kernel formula in Lemma~\ref{lem:flags-names-cut} therefore gives $r\in R^c$ whose restriction to $L_y^c$ equals that of $z$. Now $z-r\in A_y^c\Le R^c$.
Thus $z\in R^c$ and its restriction to $F_*$ is zero by Lemma~\ref{lem:flags-names-cut}. In particular we needed the isomorphism under ordinary restriction only on the kernel of a name map, as supplied by Lemma~\ref{lem:horizontal-germs-predecessors}.
\end{proof}
\fi

\section{A quotient that kills rows on each line}\label{sec:horizontal-activation}
\ifoutline\else

We will apply the following argument to cocycles modulo coboundaries. At present we need only one property of the quotient. A row supported on positions whose first lists contain a common nonzero name must have zero image. Notice the two separate inductions below. On the given scalar we change the list of imposed names in steps and bound the width of coinvariants. Then we pass to a smaller scalar and lower the moving count to bound the width of the quotient itself.

\begin{definition}\label{def:horizontal-activation-line}
Use the stationary system $I$ of Definition~\ref{def:horizontal-zero-joint} with the perfect group $F$ over $S$, kernel $P$, count bound $j$, and $n=\dim_E V$. Suppose $D\Le\bigoplus_{y\in I}R_y$ is an invariant row group with the hereditary support bound of Definition~\ref{def:flags-private-heredity}, with \emph{signed size} $a\Ge1$ and relative floor $D_0\Ge n_*$.
Recall that $A_y=\ker(N(F)\to N(L_y))$ is the first list of $y$. For a signed line $\ell$ in $N(F)$, meaning a one-dimensional $E$-subspace in just one sign, put
\begin{equation*}
    Z_\ell=\{y\in I:\ell\Le A_y\}.
\end{equation*}
A quotient $M$ of $D$ used here is $F$-equivariant and sends every $D[Z_\ell]$ to zero. In particular a row with nonzero image in $M$ has zero intersection of the first lists of its occupied positions.

Use $d_j,N_j$ from \eqref{eq:coinvariant-width} at the same $q,a,D_0$. Write $c_p$ for the cycle length in Definition~\ref{def:flags-cycles-width}. At each count $j\Ge1$ define
\begin{equation}\label{eq:activation-width}
    \begin{gathered}
        b_{j,0}=b_{j,1}=d_j,\qquad b_{j,l+1}=b_{j,l}+a+d_{j-l}\quad(1\Le l\Le j),\qquad b_j=b_{j,j+1}=ja+\sum_{s=0}^j d_s,\\
        c'_j=a+b_j,\qquad \omega_0=1,\qquad \theta_0=D_0+2,\qquad \omega_j=\omega_{j-1}+c'_j,\\
        \theta_j=\max\{c'_j+\theta_{j-1},\, c'_j+N_j,\,a+c_p(b_j+1)\}.
    \end{gathered}
\end{equation}
The dimension required at count $j$ will be $n\Ge\theta_j$. The index $l$ bounds the number of imposed names, truncated at $j+1$. The outer index $j$ controls the width $\omega_j$ before taking coinvariants.
\end{definition}

We start with a stronger condition on a quotient $Q$. Every row with nonzero image must meet every orbit. This allows us to project the group of rows to a single orbit and still recover $Q$. The choice of orbit will depend on the list of names at which the zero conditions are imposed.

\begin{lemma}\label{lem:horizontal-activation-partial}
Assume $j\Ge1$ and $n\Ge\theta_j$. Suppose $I$ consists of a nonempty collection of $F$-orbits $I_i$, called the old orbits, with constant first lists $A_i$ on them and $\bigcap_i A_i=0$. Let $Q$ be an equivariant quotient of $D$ killing every row missing any one of the $I_i$. Put $R=\sum_i A_i$. For every signed $T\Le R$ one has
\begin{equation*}
    \operatorname{width}\bigl(Q_{P_T}\ \text{for the scalar of }G_T\bigr)
          \Le b_{j,\min\{\dim T,j+1\}}.
\end{equation*}
\end{lemma}

\begin{proof}
Recall the actual zero stabilizers $G_T$ and their kernels $P_T$ from Definition~\ref{def:horizontal-zero-joint}. A larger list may leave a smaller kernel, hence larger coinvariants. At $T=0$ the group is $F$ and the assertion follows from Proposition~\ref{thm:flags-private-private-width}, since $Q_P$ is an image of $D_P$. Use induction on $\dim T$. For nonzero $T$ choose $i$ with
\begin{equation*}
    J=T\cap A_i<T.
\end{equation*}
Such an $i$ exists since $T$ is nonzero and the intersection of the $A_i$ is zero. By Lemma~\ref{lem:horizontal-zero-readings} one has $\dim J\Le j$, even when $\dim T$ is much larger. Put $l=\dim J$. Write $b=b_{j,l}$ for the bound already proved for $Q_{P_J}$. We will use it for generation of $Q$ and then test the larger quotient $Q_{P_T}$.

\emph{One old orbit.} Under $G_J$ all readings $w_y|_J$ for $y\in I_i$ transform by the scalar alone. For each mark $U$ of signed size at most $a$ allow the positions in $I_i$ whose indicated readings lie in $U$ in their respective signs.
Leave every other old orbit unrestricted. Write $D_U$ for the rows supported in the resulting set and $Q_U$ for their image in $Q$. This assignment is equivariant under $G_J$.
The groups $Q_U$ sum to $Q$ by the hereditary bound applied to $G_J$ on the whole scalar, since each term has a common subgroup fixing the occupied positions and therefore these readings, on a complement losing at most $a/2$ paired axes.

Fix a basis of $V$ for a cycle test on $Q_{P_T}$. If $l=0$, take only $U=C=0$. There is no restriction and $Q_U=Q$. If $l>0$, apply Lemma~\ref{lem:flags-private-alignment} with the group $G_J$ and module $Q$. In this case its hypothesis holds on $Q_{P_J}$ and $n\Ge a+c_p(b+1)$.
We obtain generation of $Q$ itself by the $Q_U$ with $U$ contained in a coordinate frame $C$ of rank at most $a+b$. This step uses coinvariants for $P_J$ and then lifts generation in $Q$.
Thus the images of the resulting groups generate $Q_{P_T}$ as well. We cannot use the quotient $Q_{P_J}$ to generate $Q_{P_T}$ directly, since $P_T\Le P_J$ gives the map in the other direction.

\emph{The scalar off the chosen axes.} For one $U$ take
\begin{equation*}
    B=G_T\cap\pi^{-1}S_C.
\end{equation*}
Its kernel is $P_T$. It preserves $D_U$ and its projection to the allowed positions of $I_i$, since $J\Le T$ and $S_C$ fixes $U$. The kernel of that projection consists of rows missing $I_i$ and so maps to zero in $Q$.
Writing $I_i(U)$ for these allowed positions in $I_i$, we obtain a surjection of modules for the scalar off $C$,
\begin{equation*}
    \bigl(\operatorname{pr}_{I_i(U)}D_U\bigr)_{P_T}
       \longrightarrow \im(Q_U\to Q_{P_T}).
\end{equation*}
Indeed one lifts the projection to $D_U$, maps the lift to $Q$, and passes to coinvariants. The kernel condition makes this independent of the lift.

Every retained position on this projection is stationary for $B$ with count at most $j-l$, by part 3 of Lemma~\ref{lem:horizontal-zero-readings} since $w_y|_{T\cap A_i}$ lies on $C$.
Heredity on the projection passes by Lemma~\ref{lem:flags-private-projection}, retaining all original operands outside orbit $i$ in the lifts.
The remaining scalar rank is at least $N_j\Ge N_{j-l}$. Thus Proposition~\ref{thm:flags-private-private-width} bounds the width of this image on that complementary scalar by $d_{j-l}$.

Among disjoint coordinate cycles at most $\rank C$ meet $C$. On the image of $Q_U$ apply the differences of untouched cycles first. They act through the supported scalar just tested and preserve this image.
The remaining cycle differences commute with them on $Q_{P_T}$. For $l=0$ we get width at most $d_j$ on the whole scalar. For $l>0$ the bound is $a+b+d_{j-l}=b_{j,l+1}$. This proves the recurrence step, since
\begin{equation*}
    \dim J+1\Le \min\{\dim T,j+1\}.
\end{equation*}
The earlier bound on $Q_{P_J}$ was on this same scalar. Thus each application of the width bound on a smaller scalar uses only the rank cost of the current coordinate frame.
\end{proof}

For $j=1$ the two first lists can be distinct lines, both contained in $T$. For either choice of orbit we then have $l=1$. In passing to that single line as the imposed list we can use the other orbit to get intersection zero. Thus we use $d_1$ at the starting step and pay $a+d_0$ in the next one. In general the positive intersection dimensions decrease strictly as we go back through the argument, so any one $d_s$ occurs at most once in $b_j$.
\fi

\section{Decreasing the count on every orbit}\label{sec:activation-support}
\ifoutline\else

We now have all the coinvariant bounds. We will first separate the sets of orbits on which a row can be supported. Then we will use one subgroup imposing the conditions of all these orbits. This second step takes us from coinvariants back to the rows themselves.

\begin{proposition}\label{thm:horizontal-activation-support}
For $n\Ge\theta_j$, every quotient $M$ of Definition~\ref{def:horizontal-activation-line} has width at most $\omega_j$ for $F$. For one absolute constant $c$,
\begin{equation*}
    \omega_j\Le(2q(j+2))^{c(j+1)}(1+a),\qquad
    \theta_j\Le(2q(j+2))^{c(j+1)}(1+a+D_0).
\end{equation*}
\end{proposition}

\begin{proof}
Induct on $j$. At count zero all positions are fixed by $F$ by Lemma~\ref{lem:flags-private-stationary-restriction}. Their coefficients are thin through the scalar and have width at most one, since two disjoint differences have zero product on the natural and dual spaces and single differences vanish on fixed groups.
The assertion passes to subquotients by Lemma~\ref{lem:flags-cycles-exact}. Now let $j\Ge1$.

\textup{(1)}\enspace \emph{A set of old orbits.} Each $P$-orbit is $F$-invariant by stationarity. Let $f:D\to M$ be the quotient and use the increasing filtration
\begin{equation*}
   M_v=\sum_{|U|\Le v} f\biggl(D\biggl[\bigcup_{i\in U}I_i\biggr]\biggr),
\end{equation*}
where $(I_i)$ are the orbits. Thus $M_0=0$, and the last term is all of $M$.
Each $M_v/M_{v-1}$ is a sum of images $Q$ of the groups supported on particular choices of $v$ orbits. Each $Q$ is a quotient killing rows missing one of the chosen orbits.
All the groups in this comparison are invariant. It suffices to prove the uniform width bound on these $Q$ by Lemma~\ref{lem:flags-cycles-exact}.

Rename the union of chosen orbits $I$, its row subgroup $D$, and its first lists $A_i$. Heredity passes by Lemma~\ref{lem:flags-private-projection}.
If $\bigcap_i A_i$ contains a line, the entire supported group dies in $M$. We may assume a nonempty collection with zero intersection. For $R=\sum_i A_i$, Lemma~\ref{lem:horizontal-activation-partial} gives width at most $b_j$ on $Q_{P_R}$ for $G_R$.

\textup{(2)}\enspace \emph{Alignment across all orbits.} In $G_R$ every one of the readings $w_y$ transforms linearly by the scalar. For a signed mark of size at most $a$ impose containment of these readings on \emph{all} occupied positions, across all orbits, using the same mark. We have the bound $b_j$ on the coinvariants for the kernel $P_R$ of this same group.
The images of the corresponding supported row groups generate $Q$ by heredity for $G_R$. By Lemma~\ref{lem:flags-private-alignment} and $n\Ge a+c_p(b_j+1)$, for any chosen basis we obtain generation of $Q$ by
\begin{equation*}
    Q_C=\im(D[I_C]\to Q),
\end{equation*}
with coordinate frames $C$ of rank at most $c'_j$. Here $I_C$ is precisely the position set of Lemma~\ref{lem:horizontal-zero-activation}. Replacing the smaller mark by its entire containing coordinate frame only enlarges the available groups.

\textup{(3)}\enspace \emph{Strict count reduction.} Fix one such $C$. The group $B=G_R\cap\pi^{-1}S_C$ preserves $D[I_C]$ and $Q_C$. In its perfect terminal $F_*$ every retained position is stationary with count at most $j-1$ by Lemma~\ref{lem:horizontal-zero-activation}.
Indeed each positive old count loses at least one by Lemma~\ref{lem:horizontal-zero-readings}, and zero counts stay zero. Since $\rank C\Le c^\prime_j$, the remaining dimension is at least $\theta_{j-1}\Ge D_0+2\Ge n_*+2$, as needed for activation.

The quotient $D[I_C]\to Q_C$ kills the row group on each line of the \emph{new} names. Indeed, suppose a row $z$ here has nonzero image. It must meet every old orbit, since $Q_C\Le Q$ and a row missing an old orbit maps to zero in $Q$. Choose one occupied $y_i$ in each.
Their old lists still have zero intersection, so Lemma~\ref{lem:horizontal-zero-activation} gives
\begin{equation*}
    \bigcap_{y\in\supp z} A_{*,y}
     \ \Le\ \bigcap_i A_{*,y_i}=0.
\end{equation*}
Thus the row is supported on no set $Z_\ell$ for a new line $\ell$. The set $I_C$ is $F_*$-invariant. Heredity for all further subgroups of $F_*$ follows with unchanged $a,D_0$ by applying Lemma~\ref{lem:flags-private-projection} to the support restriction.
We may apply induction to obtain width at most $\omega_{j-1}$ for $Q_C$ over $F_*$. By Lemma~\ref{lem:flags-cycles-exact} the bound holds for $B$, testing on its subgroup $F_*$ over the same scalar.

\textup{(4)}\enspace \emph{Returning to the original cover.} Take $\omega_j+1$ disjoint cycles in the chosen basis. Test them with simultaneous lifts in $G_R$, sufficient by Lemma~\ref{lem:flags-cycles-exact}.
The basis was arbitrary. For each $C$ as above, at most $c'_j$ cycles meet $C$. The chosen lifts of all remaining cycles already lie in $B=G_R\cap\pi^{-1}S_C$, and at least $\omega_{j-1}+1$ such cycles remain. Their product of differences kills $Q_C$. Since the chosen lifts commute, the full product kills each generating $Q_C$ and thus $Q$.
This uses the conjugacy of coprime lifts in actual preimages, without any need to split the entire cover.

\textup{(5)}\enspace \emph{Size.} The recurrence \eqref{eq:activation-width} gives $b_j=ja+\sum_{s=0}^j d_s$. By Proposition~\ref{thm:flags-private-private-width} the bounds on coinvariants $d_j,N_j$ already have the displayed form, with $D_0$ needed only in the second.
Summing the increments of $\omega_j,\theta_j$ through $j$ adds at most a factor $j+1$ times the largest upper bound. The factors $j+2$ and $j+1$ are absorbed by increasing the absolute $c$.
The dimension charges from successive strict count reductions are additive.
\end{proof}
\fi

\section{The rows of a cocycle}\label{sec:activation-diagram}
\ifoutline\else

To apply the preceding proposition to cohomology we will change the coefficient complex twice. The first step brings in the groups of projected rows. The second makes the maps between row groups inclusions. With inclusions the cocycle equations can be written independently at each position, exactly as required by the row condition of Definition~\ref{def:flags-rows-row-condition}.

We return to the paired rank convention for $a$. One full frame of rank $a$ has signed size $2a$.

\begin{definition}\label{def:horizontal-activation-diagram}
Write $I$ for a stationary family at a fixed $F$ as in Definition~\ref{def:horizontal-zero-joint}, using count bound $m$, and $D'\Le\bigoplus_{y\in I}R_y$ for an invariant subgroup satisfying the row condition with \emph{paired rank} $a$ and relative floor $D_0\Ge n_*$. Put $R=\sum_{y\in I}A_y$. For any signed sublist $T\Le R$ set
\begin{equation*}
    \begin{gathered}
        Z_T=\{y\in I:T\Le A_y\},\qquad \cR(T)=\bigoplus_{y\in Z_T}R_y,\qquad \cC(T)=\operatorname{pr}_{Z_T}D',\\
        B(T)=\cR(T)/\cC(T),\qquad \cK(T)=D'[I\setminus Z_T].
    \end{gathered}
\end{equation*}
Use the fixed-first cochains beginning at $0$ on this list order, with the entry at the last list. At a flag $0=T_0<\cdots<T_v=T$, $\cC(T)$ records what a row can read on the carriers of $T$ and $\cK(T)$ records the rows reading zero there. Passing to a larger list shrinks the carrying set. Thus the maps are projections for $\cR,\cC,B$ and inclusions for $\cK$. Write $H^v(B)$ and similarly for their cohomologies. Inner transport by $F$ fixes the indices of all these lists. Indeed on a cocycle $\lambda$ it gives
\begin{equation*}
    \pi(g)\lambda(g^{-1}hg)=\lambda(h)+(\pi(h)-1)\lambda(g),
\end{equation*}
so it fixes its class.

This includes the literal diagram of Definition~\ref{def:horizontal-germs-literal} in the anchored source, taking $F=H_X$ and $I=J_X$. In that application $D'$ is the prescribed support restriction \emph{after} projection.
Using all $T\Le R$ here adds no nonzero $B$ entries to that diagram, since a flag with nonzero last coefficient already lies below some $A_y$. This extension of the list order is used only at the single frame.
\end{definition}

For instance, suppose $R$ is nonzero. In degree one a cochain in $\cK$ is a family of rows $d_T$ indexed by $0<T\Le R$, each zero on $Z_T$. At $0<T<U$ its coboundary is $d_T-d_U$, viewed in the common group $D'$. Thus any such cocycle has all its rows equal to $d_R$. In higher degree we have more terms, but still only additions in $D'$.

\begin{lemma}\label{lem:horizontal-activation-cocycle}
At each $v\Ge0$ the cocycles of $\cK$ are an invariant row group on the same positions with fixed copies of their thin coefficients. They have hereditary support bound of signed size $\max(1,2a)$ and floor $D_0$.
Their quotient $H^v(\cK)$ kills every subgroup of these rows supported on $Z_\ell$ for a signed line $\ell$ in $N(F)$.
\end{lemma}

\begin{proof}
Use a fixed copy of $D'$ for each degree-$v$ flag $\sigma$ and require zero on $Z_{T_\sigma}$ for its last list $T_\sigma$. These copies now describe precisely the degree-$v$ cochains of $\cK$.
To impose the cocycle condition, for each flag $\tau=(0=T_0<\cdots<T_{v+1})$ and each position $y$ require
\begin{equation*}
    \sum_{i=1}^{v+1} (-1)^i d_{\tau\setminus T_i}(y)=0,
\end{equation*}
where $d_\sigma$ is the row in the copy indexed by $\sigma$. There is no term deleting $T_0$ and no extra projection on the last deletion. All incidences here are inclusions of subgroups of $D'$. These equations thus constrain only entries at the same position. A position counts as occupied if any of its flag entries is nonzero.
The flag indices are fixed by $F$ and each supporting set is invariant. By Lemma~\ref{lem:flags-rows-derived}, arbitrary further invariant support restrictions on the output give the hereditary support assertion. The omitted full frame costs paired rank at most $a$.
We use $\max(1,2a)$ uniformly. Thinness of the coefficient copies follows by direct sum.

When $D'$ was obtained from the anchored source, the same description is available on the unprojected rows. In the copy ending at $T$ require zero on
\begin{equation*}
    (Y_X(\gamma)\setminus J_X)\ \cup\ Z_T,
\end{equation*}
and impose the cocycle equations only at positions of $J_X$. Entries outside $Y_X(\gamma)$ are free in the lifts. Thus these constraints give the entire group of projected cocycles, keeping all hidden entries needed for lifting.

If a cocycle is supported on $Z_\ell$, it belongs to the coefficient subcomplex with groups
\begin{equation*}
    \cK^\ell(T)=D'[Z_\ell\setminus Z_T].
\end{equation*}
If $\ell$ is not contained in $R$ this is zero. Otherwise for the map $T\mapsto T+\ell$ one has $Z_{T+\ell}=Z_T\cap Z_\ell$, so $\cK^\ell(T)=\cK^\ell(T+\ell)$ with identity comparison.
By Lemma~\ref{lem:flags-chains-join-contraction} at $0$ and $\ell$ this whole fixed-first cochain complex is exact. Equivalently it retracts to the strict upper labels containing $\ell$, where $\ell$ is initial and the augmentation and initial value are both zero.
Hence the supported cocycle dies in cohomology.
\end{proof}

We now return to the literal complex $B$. The following estimate is for all its cohomology at one frame. The group in this estimate acts on the complementary space. It will give the second hypothesis of Definition~\ref{def:horizontal-ordinary-bounds} when we pass from the complementary space to a block of added axes.

\begin{proposition}\label{thm:horizontal-activation-cohomology}
There is an absolute $C$ such that with
\begin{equation*}
    L_1=2^{C(m+1)\log_2(2q(m+2))}(1+a+D_0),
\end{equation*}
and $n\Ge L_1$, the entire $H^v(B)$ has pure degree at most $L_1$ for $F$ on the supported scalar, for every $v$. We do not assume the coverage of joint stabilizers in Definition~\ref{def:flags-pairs-coverage}.
\end{proposition}

\begin{proof}
Use the width bound $\omega_m$ and dimension $\theta_m$ of Proposition~\ref{thm:horizontal-activation-support} at signed allowance $\max(1,2a)$. By Lemma~\ref{lem:horizontal-activation-cocycle} the width holds for every $H^v(\cK)$ when $n\Ge\theta_m$.
The positions counted here are the actual output positions of these cocycles. Their support preimages in the original rows retain all original constraints, as recorded in that lemma.

For $\cR$ split the cochains by position. The component at $y$ is constant in value $R_y$ on the flags ending below or at $A_y$ and zero elsewhere, with projections out of the interval equal to zero.
For $A_y\ne0$ its augmented complex on the strict upper order through $A_y$ contracts by the terminal list $A_y$, using the constant coefficient there. Indeed append $A_y$ to each strict flag, using the sign of the last face and interpreting repetitions as zero. Taking the ordinary coboundary before and after this operation cancels every deletion other than the last, and we negate the homotopy for our fixed-first signs.
For $A_y=0$ its only term is in degree zero. Such a position has count zero and is fixed by $F$ by Lemma~\ref{lem:horizontal-zero-readings} and Lemma~\ref{lem:flags-private-stationary-restriction}.
Thus every $H^v(\cR)$ has width at most one.

If $R=0$, the same fixed-position argument applies to $B(0)$ as a quotient, and there are no positive terms. Otherwise the constant system with value $D'$ has exact fixed-first cochains by coning at the terminal list $R$ of the strict upper order. Use the termwise exact sequences
\begin{equation*}
    0\longrightarrow\cK\longrightarrow D'
         \longrightarrow\cC\longrightarrow0,\qquad
    0\longrightarrow\cC\longrightarrow\cR
         \longrightarrow B\longrightarrow0.
\end{equation*}
In the first, every $H^v(\cC)$ is isomorphic to $H^{v+1}(\cK)$. Using this identification at $v+1$, the second gives an exact segment
\begin{equation*}
    H^v(\cR)\longrightarrow H^v(B)
      \longrightarrow H^{v+2}(\cK).
\end{equation*}
The connecting maps respect $F$ since the sequences are equivariant. Thus $H^v(B)$ has width at most $\max(1,\omega_m)=\omega_m$ by Lemma~\ref{lem:flags-cycles-exact}.

Take $n\Ge c_p(\omega_m+1)$. By Corollary~\ref{cor:flags-promotion-width-degree} the whole cohomology has pure degree at most $\omega_m$. Both $\theta_m$ and $c_p(\omega_m+1)$ fit in $L_1$ after increasing the absolute $C$.
\end{proof}
\fi

\section{How the two systems vary with the frame}\label{sec:horizontal-systems}
\ifoutline\else

Return to the active system on the unrestricted source in Definition~\ref{def:horizontal-obstruction-active}. Use working rank at least $r$ and the exterior conditions of Definition~\ref{def:horizontal-germs-germ} on the whole range. Recall that $r$ bounds the rank of a completion of one position mark and $m$ bounds the moving count of one position. We use $x=(X,A_x)$ for a decorated vertex and $\eta$ for a position.

The quotient $F(x)=M(x)/D(x)$ is the system for the first-homology test in Proposition~\ref{thm:horizontal-obstruction-compatibility}. We now establish the two estimates needed for the comparison of \citet[Appendix~S.5]{HJSub26}.

\begin{definition}\label{def:horizontal-systems-projected}
For each first germ $\gamma$ in the active order of Definition~\ref{def:horizontal-germs-literal} use the full set of positions carrying it,
\begin{equation*}
    \widehat J_\gamma=\{\eta:\gamma\Le\gamma_\eta\},\qquad
    Y_X(\gamma)=Y_X\cap\widehat J_\gamma.
\end{equation*}
Thus the last coefficient $F(\gamma,x)$ is the image of $M(x)$ after projection to $Y_X(\gamma)$ and reduction modulo $\operatorname{pr}_{Y_X(\gamma)}D_X$, including the inactive coordinates. For the cohomology with first germ fixed write
\begin{equation*}
                 \cH^v_\gamma=H^v(J_\gamma^\bullet),
\end{equation*}
using zero when the germ is absent.
\end{definition}

\begin{lemma}\label{lem:horizontal-systems-initial}
The germ projections form a last-label system with initial coefficient $F(x)=M(x)/D(x)$, of size bound $m$ in Definition~\ref{def:flags-chains-vertical}.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:horizontal-obstruction-pointing} all point terminals are occurrences of rank at most $m$. Their predecessor intervals are preserved by restriction as in Lemma~\ref{lem:horizontal-germs-order}, and their ranks increase under strict comparison by Lemma~\ref{lem:flags-names-cut}. The chosen position germs and all predecessors of an old active position persist, since activity persists. In particular a flag with nonzero last coefficient lies entirely in the predecessor interval of a point germ of rank at most $m$.

Increasing the germ shrinks the projected set and gives the indicated coefficient map by projection of the same denominator. Along ordinary incidence the projections of old rows extend by zero and the active sums include into the new ones. These operations commute. A new final germ cannot be carried by any old active position, so its projection of an old active array is zero. Finally $Y_X(0)=Y_X$ and the kernel of the defining map on $M(x)$ at $0$ is exactly $D(x)$.
\end{proof}

\begin{definition}\label{def:horizontal-systems-literal}
Fix a representative $H$ of $\gamma$ at a frame $C$. Choose a minimal subgroup of $H$ covering $S_C$. By part 2 of Proposition~\ref{thm:flags-lifts-retention} in the unrestricted source, the terminal retaining this subgroup at $C$ belongs to the occurrence $H$ of rank at most $m$. Thus the relative source $\cY(H,C)$ is defined. By part 1 every $x$ in it satisfies $C\Le X$ and $A_x\Le H_X=H[X]$.

Use the literal positions $J_X$, supported group $D'_X$ and first lists of Definition~\ref{def:horizontal-germs-literal}. To compare different frames write $W_\eta(X)$ for the first list at $\eta\in J_X$ and $Z_{X,T}$ for the positions of $J_X$ whose lists contain $T$. Write $B_X^\bullet$ and $(B_x^\circ)^\bullet$ for the resulting complexes of Proposition~\ref{thm:horizontal-germs-first-lists}, and put
\begin{equation*}
    I^v(x)=\im\bigl(H^v(B_x^\circ)\longrightarrow H^v(B_X)\bigr).
\end{equation*}
The entries of $B_x^\circ$ are images of the active coefficients. The image $I^v$ is taken after the cocycle and coboundary tests.
\end{definition}

\begin{lemma}\label{lem:horizontal-systems-first-diagrams}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Use the three cochain maps of Proposition~\ref{thm:horizontal-germs-first-lists} on the anchored source. Every active position carrying $\gamma$ lies in $J_X$. For $d'\in D'_X$ the projection at a last list $T$ agrees after extension by zero with the projection of any lift $d\in D_X$ to the carriers of $\gamma(T)$.
\item The literal diagram $B_X^\bullet$ and its incidence maps depend only on the ordinary frame and the fixed anchor. All diagrams are equivariant for $H$. At a fixed frame $H_X$ fixes every first-list flag as an index. The whole terminal $A_x$ acts trivially on $I^v(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Comparison.} The cochain maps and their properties are those of Proposition~\ref{thm:horizontal-germs-first-lists}. In particular an active position $\eta$ carrying $\gamma$ satisfies $L_\eta(X)\Le H_X$ by Lemma~\ref{lem:horizontal-germs-order} since both groups contain $A_x$. Recall the direction of the implication between the denominators. For $d'\in D'_X$ with a lift $d\in D_X$ we have
\begin{equation*}
    \operatorname{pr}_{Y_X(\gamma(T))}d
     =\operatorname{ext}_{Z_{X,T}}\operatorname{pr}_{Z_{X,T}}d',
\end{equation*}
where the extension inserts zeros inside $Y_X(\gamma(T))$. This follows because the lift must vanish on $Y_X(\gamma)\setminus J_X$. A row representing zero at $\gamma(T)$ need pass the test only on $Y_X(\gamma(T))$, so its other entries could prevent using it to define $d'$.

\textup{(2)}\enspace \emph{Transport.} All the maps on the literal complex use ordinary restriction, extension by zero and the quotient formula for rows. They depend only on the frames and the fixed representative. They and the maps involving active entries are equivariant for $H$, which normalizes its germ and transports all its restrictions. Inner transport by $H_X$ fixes name classes as in Definition~\ref{def:horizontal-activation-diagram}, so it fixes the first-list flags as indices. In particular $A_x$ fixes these flags. It also fixes each active position and the entries used at that position, hence acts trivially on $I^v(x)$.
\end{proof}
\fi

\section{Two actions on the cohomology image}\label{sec:activation-whole-type}
\ifoutline\else

At a receiving frame $X$ we have an action on $X\ominus C$, where $C$ is the frame of the chosen representative. To estimate the type of $I^v(x)$ for this action, we must include the motion of the first lists themselves. We shall bound its cost by inducing first from the terminal of one position. We can do this without knowing which positions will be literal at $X$.

For a contribution arriving from an earlier frame we will need a bound for the smaller scalar on the added axes. Then we can work with the cohomology at the earlier frame, under the action on its whole complementary space.

\begin{lemma}\label{lem:horizontal-systems-whole-type}
At every $x$ in the admitted range, the system $I^v(x)$ has type $(2r+m,1)$ under the full preimage of $\SL(X\ominus C)$ inside $H\cap N_G(A_x)$, where $N_G$ denotes the group normalizer. The column bound is independent of the number and lengths of the flags.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{An array before choosing the receiving frame.} Over the original group $G$ form a direct sum of values $R_\eta$ indexed as follows. Use all positions $\eta$, every full completion $U$ of $\mu_\eta$ of rank at most $r$, and all strict flags of $v+1$ occurrences in the predecessor interval of $L_\eta(U)$ in $G[U]$. Endpoints of the interval are allowed. This is a finite transported array. The genuine terminal $L_\eta(U)$ fixes $\eta$, both lists of $U$ and each occurrence in any such flag, since it is contained in every one of those subgroups.

On this terminal the value has type $(0,1)$ by the thin point action, with the additive signed simples giving the Frobenius twists on scalar extension. By Lemma~\ref{lem:horizontal-obstruction-pointing} the terminal is reached by at most $m$ cuts from $G[U]$. One cut has the subgroup chain
\begin{equation*}
    F\ \Ge\ B\ \Ge\ B^\infty ,
\end{equation*}
where $B$ stabilizes the chosen origin. The coset space $F/B$ is the entire signed affine space by Lemma~\ref{lem:flags-names-translations}, with natural or dual linear action. The group $B^\infty$ is normal in $B$ and still covers that scalar.

We induce successively up the chain. For one cut, induction from $B^\infty$ to $B$ has cost zero because this is a normal subgroup covering the same scalar. Induction from $B$ to the parent costs one column for the affine space. After all cuts, passing from $G[U]$ to the whole preimage of $S_U$ again costs zero by normality. Finally undo the paired placement of $U$. By Lemma~\ref{lem:flags-type-affine-induction}, this costs at most $m$ columns for the cuts and $2r$ for the placement. Induction from this terminal maps onto the sum on each orbit of indices, so the entire original array has type $(2r+m,1)$.

\textup{(2)}\enspace \emph{Passing to the upper frame.} Restrict to
\begin{equation*}
    H\cap N_G(A_x)\cap\pi^{-1}\SL(X\ominus C).
\end{equation*}
This group covers the indicated scalar by part 4 of Proposition~\ref{thm:flags-lifts-retention}, so Lemma~\ref{lem:flags-type-type-rules} applies. It preserves $X$ and normalizes $H_X$. Keep the subarray with $U\Le X$. Map each flag to its restriction at $X$ and each value identically to the corresponding $R_\eta$, summing over repeated images. This gives an equivariant surjection onto the array on all $\eta\in Y_X$ with all predecessor flags of $L_\eta(X)$ in $G[X]$.

Indeed there is a completion $U\Le X$ of rank at most $r$ by Lemma~\ref{lem:chart-frames-completion}, and $L_\eta(U)[X]=L_\eta(X)$ by Lemma~\ref{lem:flags-rows-point-terminal}. Restriction identifies the full predecessor intervals by Lemma~\ref{lem:horizontal-germs-predecessors}. This use of all small completions avoids choosing an equivariant system of mates and incurs no cost for the rank of $X$.

\textup{(3)}\enspace \emph{Identifying the literal entries.} At $\eta\in J_X$ every flag $0=T_0<\cdots<T_v\Le W_\eta(X)$ determines a flag of genuine predecessor occurrences of $L_\eta(X)$. Use the simultaneous origin for each $T_i$ fixed by $L_\eta(X)$. The classes vanish on that terminal, so an origin exists. It is unique since the linear action fixes only zero. These choices restrict consistently. Their zero terminals contain $L_\eta(X)$ and are nested. They are occurrences in $G[X]$ since $H_X$ is an ordinary restriction of the anchor occurrence (see Lemma~\ref{lem:flags-names-ordinary-restriction}).

The kernel of restriction of the names of $H_X$ to each zero terminal is exactly $T_i$ by Lemma~\ref{lem:flags-names-cut}, so the flag assignment is injective. It is equivariant since the origins were forced by the \emph{literal position}, even at an inactive position. Thus the unquotiented literal array for degree $v$ embeds in the array of part 2. Quotienting to $B_X^v$, taking cocycles modulo coboundaries, and taking the image $I^v(x)$ preserve the type by Lemma~\ref{lem:flags-type-type-rules}.
\end{proof}

The scalar on the added axes fixes the earlier frame pointwise. An element above this scalar can nevertheless move the earlier decoration. The literal cohomology at the earlier frame, in which $I^v(x)$ is embedded, allows us to retain the entire preimage in the upper normalizer.

\begin{lemma}\label{lem:horizontal-systems-whole-span}
Suppose $H^v(B_X)$ has pure degree at most $d_1$ under $H_X$ on its full complementary scalar. For $x\Le y$ with frames $X\Le Y'$ in the anchored source, the image of $I^v(x)$ in $I^v(y)$ spans a group of pure degree at most $d_1$ under
\begin{equation*}
    U=H\cap N_G(A_y)\cap \pi^{-1}\SL(Y'\ominus X).
\end{equation*}
This is the full preimage used by part 2 of Definition~\ref{def:horizontal-ordinary-bounds}.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{An intersection covering the same scalar.} Set $N=U\cap H_X$. Since $U$ is in the preimage of $S_X$ inside $H$, the characteristic stable derived subgroup $H_X$ of that preimage is normalized by $U$. Thus $N$ is normal in $U$.

By part 4 of Proposition~\ref{thm:flags-lifts-retention} applied to $x\Le y$, the normalizer of $A_y$ in $A_x$ covers the setwise stabilizer of $Y'$ in $S_X$. Its preimage of $\SL(Y'\ominus X)$ lies in $N$, since $A_x\Le H_X$. Hence $N$ covers the required scalar.

\textup{(2)}\enspace \emph{The literal image.} By Lemma~\ref{lem:horizontal-systems-first-diagrams} the following square commutes.
\begin{equation*}
    \begin{matrix}
      I^v(x)&\longrightarrow&I^v(y)\\
      \big\downarrow &&\big\downarrow\\
      H^v(B_X)&\longrightarrow&H^v(B_{Y'})
    \end{matrix}.
\end{equation*}
The vertical maps are inclusions. The bottom arrow is $N$-equivariant because it depends only on the ordinary frames and the fixed representative. Indeed $N$ lies in $H_X$ and preserves $Y^\prime$, so it acts on the bottom row. An element of $N$ may move $A_x$ without changing either frame. The bottom image has the required degree on $N$ by restriction from $H_X$, and it contains the $N$-span of the top image. Since $N$ is normal and covers the same scalar as $U$, part 2 of Lemma~\ref{lem:flags-type-type-rules} gives the bound on the full $U$-span.
\end{proof}

It remains to apply the estimate for the literal rows. For the first type bound we can use the full receiving frame with no further restriction. For the second we need a large scalar off the earlier frame. The rank difference in the hypothesis will already ensure this.

\begin{corollary}\label{cor:horizontal-systems-both-bounds}
Let the row condition hold with paired rank $a$ and relative floor $D_0$. There is an absolute $C_1$ such that in the admitted range the systems $I^v$ satisfy Definition~\ref{def:horizontal-ordinary-bounds} with
\begin{equation}\label{eq:literal-bounds}
    \rho=2r+m,\qquad d=1,\qquad L_1=2^{C_1(m+1)\log_2(2q(m+2))}(1+a+D_0),\qquad b_0=d_1=L_1.
\end{equation}
The required exterior dimensions are those for the point actions, the row condition and comparison of germs.
\end{corollary}

\begin{proof}
The terminal action and whole type in \eqref{eq:literal-bounds} follow from Lemma~\ref{lem:horizontal-systems-first-diagrams} and Lemma~\ref{lem:horizontal-systems-whole-type}. The whole type uses restriction to a supported scalar, which needs no lower bound on its dimension.

For the arriving image consider $x\Le y$ with frame ranks differing by at least $b_0$. At the lower frame $X$ there are at least $b_0$ complementary axes, since these include the added axes. The group $H_X$ is perfect and covers $S_X$. For $\eta\in J_X$ its point terminal in $H_X$ is $L_\eta(X)$ because this terminal lies inside $H_X$ by definition and is the largest perfect subgroup in the original point stabilizer over that scalar. Its point grades inherit thinness and count at most $m$ by Lemma~\ref{lem:chart-orbits-inheritance}. The coefficients retain their original thin point actions.

All local equations on fixed copies of $D'_X$ lift to fixed copies of $D_X$ with the zero requirements on $Y_X(\gamma)\setminus J_X$. Any further supported subgroup request in $H_X$ is a request on the same block in the complement of $X$ for the original $G$. Thus Lemma~\ref{lem:flags-rows-derived} gives the full row condition on $D'_X$ with paired cost $a$ and floor $D_0$.

In the notation of Definition~\ref{def:horizontal-activation-diagram} take $F=H_X$, $I=J_X$, $A_\eta=W_\eta(X)$ and $D'=D'_X$. Using all sublists of $\sum_{\eta\in J_X}W_\eta(X)$ at this frame adds only flags with zero last coefficient to $B_X^\bullet$. The cocycles in the support kernel of that diagram therefore have the signed support bound $\max(1,2a)$ of Lemma~\ref{lem:horizontal-activation-cocycle}. The hidden coordinates in $D_X$ remain available throughout the lifts.

Apply Proposition~\ref{thm:horizontal-activation-cohomology} at this lower frame to the literal lists. Its sufficient exterior dimension and pure degree for the \emph{whole} $H^v(B_X)$ are bounded by $L_1$ after increasing $C_1$. Now Lemma~\ref{lem:horizontal-systems-whole-span} supplies the second bound for the active images.
\end{proof}

We have thus obtained a system to which Proposition~\ref{thm:horizontal-ordinary-ordinary-transfer} applies. Two maps still separate this system from $\cH^v_\gamma$. The map on cochains from the active lists to the restricted germ complex can have a kernel. The inclusion into the literal complex can also have a kernel after taking cohomology. The next chapter deals with both losses.
\fi
\space%
\fi

\ifnum\LastChapter>52
\chapter{Locality for one abelian quotient}\label{ch:exposure}
\ifoutline\else
Suppose two witnesses on intersecting stars give the required readings modulo a subgroup. Their readings need not agree before we take the residue. In this chapter we give a rank at which the existence of local witnesses implies the existence of one choice of exact values that works on every smaller star within the range for complete locality. Complete locality will then give a global witness.

In Chapter~\ref{ch:homology} we reduced the problem to filling one-cycles in $F=M/D$. We now finish that calculation. We follow the comparison on first lists of \citet[Appendix~S.5]{HJSub26}. Two observations will shorten the rank calculation. After decomposing the rows we can project each lifted term to the fixed part of its own orbit span. This preserves its output and fixes all auxiliary entries of the term. When lifting a horizontal cycle of cohomology classes, we can lift its representatives and witnesses together. We will need one rank increase for each of the two kernels in the comparison.

The estimate involves the cost $a$ of fixing one row and the rank $b$ for complete locality. To get $a$ we use only problems with smaller moving count at this same step. For $b$ we pass to the next step, with the current readings given exactly. We keep these two inputs separate throughout the estimate.
\fi

\section{A solution with fixed output}\label{sec:horizontal-affine}
\ifoutline\else

Fix a first germ $\gamma$. For the source with one representative fixed, recall the comparison in Proposition~\ref{thm:horizontal-germs-first-lists} and the actions of Lemma~\ref{lem:horizontal-systems-first-diagrams},
\begin{equation}\label{eq:two-comparisons}
    J_\gamma^\bullet\longrightarrow J_{\gamma,\mathrm{first}}^\bullet
       \longleftarrow (B^\circ)^\bullet\longrightarrow B^\bullet.
\end{equation}
The first map induces an isomorphism on cohomology. We know how to fill cycles in the image $I^v$ of the last map on cohomology. There are two difficulties in using this to fill cycles in $\cH_\gamma^v$. The middle map can lose an active entry through a larger denominator. For the last map a primitive of an active cocycle in the literal complex can use inactive entries.

In both cases the assertion that a class vanishes leads to a system of equations on rows and auxiliary entries. To apply the row condition we keep the entire rows. It will suffice to find, for each generated term, one vertex at which all the entries of the corresponding solution become available. The fixed output will then give vanishing at every vertex we need.

\begin{lemma}\label{lem:horizontal-affine-solutions}
Work at $x=(X,A_x)$ in the anchored source of a first germ $\gamma$. Use the active system of Definition~\ref{def:horizontal-obstruction-active} with parameters $a,D_0$ and at least $D_0$ axes exterior to $X$. Take a group of solutions in fixed copies of the rows $D_X$ and in auxiliary copies of the thin position coefficients with fixed indices. Let the output be an array given by equivariant homomorphisms at the individual positions, supported on active positions with entries fixed by $A_x$. The output copy indices are also fixed at each position by its stabilizer in $A_x$. All constraints and maps are homogeneous, imposed at individual positions and transported by $A_x$.

Suppose each output $z$ gives a class $c_x(z)$ in a covariant system $C(x)$, additively in $z$ and independently of the auxiliary choices. Require the class to be fixed by $A_x$ and the assignment and incidences to be $A_x$-equivariant. Suppose the output class of each solution maps to zero at any upper vertex where all occupied positions of the \emph{entire solution} are active and all its values are fixed by the new terminal. This condition includes the full rows and the auxiliary entries, even at positions with zero output. Then
\begin{equation*}
    C(x\Le y)c_x(z)=0
    \qquad\text{whenever }\rank y-\rank x\Ge a.
\end{equation*}
Use only the range with sufficient exterior axes at those vertices.
\end{lemma}

\begin{proof}
The subgroup $A_x$ covers the full scalar off $X$. Each output has fixed values on fixed positions by hypothesis. By the fixed-output assertion of Lemma~\ref{lem:flags-rows-auxiliary} the output is a sum of outputs of actual solutions in which all entries and positions are simultaneously fixed by a perfect subgroup of $A_x$ off at most $a$ additional paired axes. The projection to the static part there acts on the \emph{whole} tuple of entries at these positions, preserving the output. By part 2 of Lemma~\ref{lem:horizontal-obstruction-activation} each resulting solution becomes active and fixed at one upper vertex of gap $a$ if such a rank is in use. This includes $a=0$, when the upper vertex is $x$ itself.

For a summand with output $z_i$ write $y_i$ for that upper vertex. Its class maps to zero there. For $t\in A_x$, equivariance and fixation give
\begin{equation*}
    C(x\Le t y_i)c_x(z_i)
        =t\, C(x\Le y_i)c_x(z_i)=0.
\end{equation*}
By part 4 of Proposition~\ref{thm:flags-lifts-retention} this orbit comprises all upper vertices at gap $a$. For a larger gap use an intermediate decorated vertex at gap $a$ and compose. Now sum the classes. The vertices $y_i$ chosen for individual summands need not agree.
\end{proof}

Consider a lifted term with an auxiliary value in one copy of the natural module and a static output. A preimage may carry an arbitrary vector in that copy. The solution equations may also involve that vector. The projection in Lemma~\ref{lem:flags-rows-auxiliary} acts within the group generated by translates of this term under the subgroup fixing its occupied positions. It therefore preserves every homogeneous equation on the whole tuple while removing the moving part. Simply erasing the auxiliary entries would have no such justification.
\fi

\section{Two kernels}\label{sec:exposure-kernels}
\ifoutline\else

All positions in what follows are positions of the original source. For $x=(X,A_x)$ use the notation of Chapter~\ref{ch:activation}. In particular
\begin{equation*}
       Z_{X,T}=J_X\cap Y_X(\gamma(T)),\qquad
       D'_X=\bigl(\operatorname{pr}_{Y_X(\gamma)}D_X\bigr)[J_X].
\end{equation*}
Here $J_X$ is the literal set and the brackets prescribe support. The order of support restriction and projection in this formula will be important.

\begin{lemma}\label{lem:horizontal-affine-kernels}
For a first germ $\gamma$ in its anchored source, under the row condition and required exterior room, the following kernels of maps from \eqref{eq:two-comparisons} vanish across gap $a$ in the sense of Definition~\ref{def:flags-chains-transition}. In particular when $a=0$ both maps are injective already at each vertex.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item In any cochain degree, the kernel of $B^\circ\to J_{\gamma,\mathrm{first}}$.
\item In any cohomology degree $v$, the kernel of $H^v(B^\circ)\to H^v(B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The first denominator.} Fix a flag of first lists ending at $T$ at $x=(X,A_x)$. An element of $B_x^\circ(T)$ is represented by
\begin{equation*}
    z\in M(x)[Z_{X,T}].
\end{equation*}
By the coefficient formula in Definition~\ref{def:horizontal-systems-projected}, its class maps to zero exactly when some $d\in D_X$ satisfies
\begin{equation*}
    d_\eta=
     \begin{cases}
        z_\eta,&\eta\in Z_{X,T},\\
        0,&\eta\in Y_X(\gamma(T))\setminus Z_{X,T}.
     \end{cases}
\end{equation*}
In particular the test includes all inactive positions carrying $\gamma(T)$, even those outside the literal set. The other coordinates of $d$ are unrestricted. These conditions are imposed at individual positions, and $A_x\Le H_X$ preserves them because it fixes the first-list flags and their germs.

The output $z$ determines an $A_x$-fixed class in $B^\circ_x(T)$. Consider a solution that has become active with fixed values at an upper vertex $y$ over $Y'$. The old $d$ still belongs to $D_{Y'}$ by zero extension. Every occupied position of $d$ carrying $\gamma$ is now active, hence literal in $J_{Y'}$ by Lemma~\ref{lem:horizontal-systems-first-diagrams}.

Consequently its projection to $Y_{Y'}(\gamma)$ belongs to $D'_{Y'}$. On $Z_{Y',T'}$, where $T'$ is the restricted list at the new frame, its projection equals the extended $z$. Indeed $\gamma(T')=\gamma(T)$, so an old position in this new set already carried $\gamma(T)$, and at genuinely new positions both extensions are zero.
Thus the class is zero in $B^\circ_y(T')$. Apply Lemma~\ref{lem:horizontal-affine-solutions} to the original active representative as output, taking zero on other flags. This proves the gap assertion flag by flag.

\textup{(2)}\enspace \emph{The cohomology kernel.} Choose representatives $z_\sigma$ in the active arrays of degree $v$, where $\sigma$ runs through the first-list flags and $T_\sigma$ denotes the last list. An active class whose image is a literal coboundary admits the equations
\begin{equation*}
    z_\sigma=(\delta u)_\sigma+
       \operatorname{pr}_{Z_{X,T_\sigma}} d_\sigma,\qquad
    d_\sigma\in D_X,\qquad
    d_\sigma|_{Y_X(\gamma)\setminus J_X}=0.
\end{equation*}
Here $u$ consists of unquotiented literal entries in degree $v-1$, or zero for $v=0$. The coboundary on arrays uses signed incidences and last projections before quotienting. Thus for $\sigma=(0=T_0<\cdots<T_v)$ and $v>0$ its entry on $\eta\in Z_{X,T_v}$ is
\begin{equation*}
    (\delta u)_{\sigma,\eta}
        =\sum_{j=1}^v(-1)^j u_{\sigma\setminus T_j,\eta}.
\end{equation*}
For the last deletion this uses $Z_{X,T_v}\subseteq Z_{X,T_{v-1}}$. All summands refer to the same original position.

To see necessity, lift the primitive in $B_X^{v-1}$ to an array $u$ on the literal sets. In each component the difference $z_\sigma-(\delta u)_\sigma$ belongs to the projection of $D'_X$. First lift it to $D'_X$ and then take a preimage in $D_X$. This gives exactly the prescribed zeros. The entries of $d_\sigma$ off $Y_X(\gamma)$ are still allowed to be nonzero.

Conversely, every solution gives a cocycle in $B^\circ$. Its image in $B$ is a coboundary, so its differential has zero image in $B$, and $B^\circ\to B$ is termwise injective. This applies to each summand in the solution argument and makes the class assignment additive on the outputs.

The indices of $u$ and the $d_\sigma$ are fixed by $A_x$ since they are first-list flags. Thus these equations, including the indicated zero tests, are allowed local conditions on fixed copies of rows and on auxiliary values. The output is the entire tuple $z$ of array entries before taking quotients. It is active with values fixed by $A_x$, so its cohomology class is fixed too.

At a vertex where the entire solution is active and fixed, the extended $u$ is represented by active entries. The $d_\sigma$ extend by zero and their projections on the carriers of $\gamma$ are still supported in the literal set. Under this extension no new flag receives an extra term in the differential by Lemma~\ref{lem:horizontal-systems-first-diagrams}. Indeed a new last list cannot be carried by an old literal position, and an old last list has only old predecessors.
The equation therefore gives a coboundary in $B^\circ$ at this vertex, including zero in degree $v=0$. Apply Lemma~\ref{lem:horizontal-affine-solutions} to conclude.
\end{proof}

For $v=1$ the equation on the flag $(0<T)$ reads
\begin{equation*}
        z_{(0<T),\eta}=-u_{(0),\eta}+d_{(0<T),\eta}
                   \qquad(\eta\in Z_{X,T}).
\end{equation*}
The same unknown $u_{(0),\eta}$ occurs for every such $T$ at this position. Keep this as one system. Choosing a primitive separately for each last list would not establish that the given cochain is a boundary.
\fi

\section{From one germ to all active rows}\label{sec:exposure-cost}
\ifoutline\else

There are now two orders of flags in the proof. The first begins with a germ $\gamma$ of rank at most $m$. The ordinary comparison applied to $I^v$ uses an order beginning with a mark of signed size at most $\rho=2r+m$. Thus to fill horizontal cycles of degree at most $j$ we shall use degrees through $j+m$ at the first comparison and through $j+m+\rho$ at the second. This explains the index on the exterior spare below.

\begin{definition}\label{def:horizontal-affine-cost}
Let $j\Ge1$ be the highest requested positive degree and $R$ the entering rank. Use the point, row and reserve parameters of Definition~\ref{def:horizontal-obstruction-active}, including $D_0\Ge n_*+a+4$. Write $n=\dim_E V$. With $\rho,L_1$ as in \eqref{eq:literal-bounds} set
\begin{equation}\label{eq:affine-factor}
    h=j+m,\quad L=2+h+\rho,\quad P_0=1+L+n_*+E_*+a+D_0+L_1,\quad \Lambda=C L(Cq)^{C(\rho+1)},
\end{equation}
where $C$ is a sufficiently large absolute integer. The scalar floor $n_*$ is the one of Section~\ref{sec:flags-names}.

For a working rank $w\Ge r$ in the unrestricted decorated source put
\begin{equation}\label{eq:working-dimension}
    N(w)=9w+3m+2+E_*+D_0+e_{h+\rho}.
\end{equation}
\end{definition}

The condition $n\Ge N(w)$ permits the comparisons through $w$ of Definition~\ref{def:horizontal-germs-germ}. These use ordinary restrictions of auxiliary groups, even at larger ranks. They do not ask for rows on these larger frames. For the lower frame in the arriving image estimate of Corollary~\ref{cor:horizontal-systems-both-bounds}, the rank difference supplies the $L_1$ axes. The exterior spare in \eqref{eq:interval-spare} already includes $n_*$. In particular it is independent of the number of germs present through $w$.

\begin{lemma}\label{lem:horizontal-affine-one-germ}
For a sufficiently large absolute integer $C_3$ and an entering rank $R^\prime$ put
\begin{equation}\label{eq:germ-cutoff}
    T_*(R')=\bigl\lceil \Lambda^{C_3(\rho+1)}(R'+P_0)\bigr\rceil.
\end{equation}
Use a working rank $w\Ge T_*(R')$ and ambient dimension at least $N(w)$. Every $\cH_\gamma^v=H^v(J_\gamma)$ has zero transitions from $R'$ in positive degrees through $h$ at rank $T_*(R')$. The exposure and row hypotheses are required over the original frames in use, including any extra room stipulated by the inherited source.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A single representative.} If there are no contributing entries through the entering rank the claim is immediate. Otherwise choose a representative $H$ at a frame $C'$ of rank at most $R'$ where the germ contributes. Indeed a nonzero coefficient implies an active carrying position. Its germ interval provides a representative containing the pointing $A_x$ by Lemma~\ref{lem:horizontal-germs-order}. All nonzero chain entries thus start in the upward closed order $\cD_\gamma$ of Lemma~\ref{lem:horizontal-germs-anchor}.

The anchored shift of Lemma~\ref{lem:horizontal-germs-anchor} moves an entering cycle, homologously in the original source, to the relative source $\cY(H,C')$ through original rank
\begin{equation*}
    R'+2c+s,\qquad c=\rank C',\quad s=\rank\gamma.
\end{equation*}
This carrier operation respects incidences, so it applies to vertical cohomology. The anchored source is a suborder of the original one. Use relative entering rank $u=R'+c+s$. At the end we restore $c$ once.

\textup{(2)}\enspace \emph{The two comparisons.} On this source use Lemma~\ref{lem:horizontal-systems-first-diagrams}. Identify the cohomology system of the first-list restriction in \eqref{eq:two-comparisons} with $\cH_\gamma^v$. Use Corollary~\ref{cor:flags-lifts-transport} with a rank increase of $a$ from each first vertex and top rank $S(t)=t+a$. When $a=0$ use the identity.

The surjection of cochain systems from $(B^\circ)^\bullet$ to the first-list restriction has kernel vanishing across gap $a$ by part 1 of Lemma~\ref{lem:horizontal-affine-kernels}. Part 3 of Lemma~\ref{lem:flags-chains-shift-error} thus gives a single shift to lift an entering cycle to $H^v(B^\circ)$, by lifting both the representatives and the witnesses for their horizontal boundary before shifting.

The surjection from $H^v(B^\circ)$ to $I^v$ has kernel vanishing across the same gap by part 2 of Lemma~\ref{lem:horizontal-affine-kernels}. Write $T$ for a transition bound for $I^v$. Part 2 of Lemma~\ref{lem:flags-chains-shift-error} uses one shift after lifting the filling. The filling itself may have horizontal degree $h+1$. After lifting it we shift only the remaining kernel cycle, of degree at most $h$. The two operations are shown in Figure~\ref{fig:two-shifts}. In original ranks the cutoff is
\begin{equation}\label{eq:one-germ}
    c+S\bigl(T(S(u))\bigr)=c+T(u+a)+a.
\end{equation}

\textup{(3)}\enspace \emph{The ordinary transfer.} The hypotheses on $I^v$ are exactly Corollary~\ref{cor:horizontal-systems-both-bounds}, with $d=1$, $d_1=L_1$ and $b_0=L_1$. Thus Proposition~\ref{thm:horizontal-ordinary-ordinary-transfer} gives
\begin{equation*}
    T(v')\Le
      \bigl[C_2(2+h+\rho)(C_2q)^{C_2(\rho+1)}\bigr]^{C_2(\rho+1)}
               (1+v'+b_0+1+d_1),
\end{equation*}
at any needed relative rank $v'$. For $v'=u+a$ we have, by $c\Le R'$, $s\Le m$ and \eqref{eq:affine-factor},
\begin{equation*}
   2+u+a+2L_1\Le 2(R'+P_0),\qquad c+a\Le R'+P_0.
\end{equation*}
Substituting in \eqref{eq:one-germ} gives a cutoff at most $T_*(R')$ on increasing $C_3$. Passing to the relative frame subtracts $c$ from both the available dimension and the cutoff. Hence $N(w)$ provides the required spare $e_{h+\rho}$ as well.
\end{proof}

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[x=1cm,y=1cm,gi label,
    dot/.style={gi point,fill=white,draw=Accent},
    move/.style={gi arrow,line width=.84pt},
    map/.style={gi arrow,draw=Ink!84}]
  \foreach \x/\lab in {0/u,3.05/u+a,7.22/t,10.38/t+a}{
     \draw[Ink!23,densely dashed] (\x,-.34)--(\x,3.47);
     \node[below] at (\x,-.34) {$\lab$};
  }
  \foreach \y/\lab in {3.12/{\cH_\gamma^v},1.56/{H^v(B^\circ)},0/{I^v}}{
    \node[anchor=east] at (-.33,\y) {$\lab$};
    \draw[Ink!27] (-.14,\y)--(10.52,\y);
  }
  \node[dot,fill=Accent] (a) at (0,3.12) {};
  \node[dot] (b) at (3.05,1.56) {};
  \node[dot] (c) at (3.05,0) {};
  \node[dot] (d) at (7.22,0) {};
  \node[dot] (e) at (7.22,1.56) {};
  \node[dot] (f) at (10.38,1.56) {};
  \node[dot,fill=Accent] (g) at (10.38,3.12) {};

  \draw[move] (a)--node[sloped,above] {lift and shift} (b);
  \draw[map] (b)--node[left] {project} (c);
  \draw[map] (c)--node[above] {fill in the image} (d);
  \draw[map] (d)--node[left] {lift} (e);
  \draw[move] (e)--node[above] {shift the error} (f);
  \draw[map] (f)--node[left] {project} (g);
  \node[above right] at (a) {cycle};
  \node[above left] at (g) {filling};
  \node[anchor=east] at (-.33,-.59) {rank};
\end{tikzpicture}

    \caption{Filling an entering cycle of classes. The ranks are relative to the anchor. Here $t=T(u+a)$, and the last shift acts on the difference between a cycle and the boundary of a lifted filling.}
    \label{fig:two-shifts}
\end{figure}

There can be many more germs than there are ranks. The weight \eqref{eq:support-weight} lets us handle all first germs of equal rank and equal cochain degree at a single cutoff. We must specify the entire range of germ comparisons in advance, since a filling may involve a new first germ.

\begin{proposition}\label{thm:horizontal-affine-positive-transfer}
Under the active row and point hypotheses, the system $F=M/D$ has zero transitions from rank $R$ in positive degrees through $j$ at a cutoff $w$. The cutoff and a sufficient ambient floor, including all exterior requirements, are bounded by
\begin{equation*}
    \Lambda^{C(m+1)(\rho+1)}(R+P_0).
\end{equation*}
This conclusion requires sufficient ambient dimension. The point and row hypotheses are needed only for the working ranks with the indicated exterior spare.
\end{proposition}

\begin{proof}
With \eqref{eq:working-dimension} and \eqref{eq:germ-cutoff} fixed, choose in advance the integers
\begin{equation*}
    W_0=R,\qquad W_{i+1}=T_*(W_i)\quad(0\Le i\Le 2m),\qquad
    w=W_{2m+1}.
\end{equation*}
Assume ambient dimension at least $N(w)$. This fixes a \emph{single} order of germs, with all occurrences through rank $w$. By Lemma~\ref{lem:horizontal-systems-initial} the augmented vertical system at germs recovers $F$ as its initial coefficient. Apply Lemma~\ref{lem:flags-chains-sweep} at size bound $m$. In the notation of that lemma $s(\gamma)+v\Le m$, and the horizontal degrees in the comparison are at most $j+m=h$. At rank $W_i$ every first label and cohomology degree uses the common cutoff $W_{i+1}$ by Lemma~\ref{lem:horizontal-affine-one-germ}.

In particular the working order and its incidence maps are fixed even for a first label seen only after a previous filling. There are at most $2m+1$ updates, one per weight. They satisfy
\begin{equation*}
    W_{i+1}+P_0\Le 3\Lambda^{C_3(\rho+1)}(W_i+P_0).
\end{equation*}
The maximum ambient requirement is $N(w)=O(w+P_0)$ since $e_{h+\rho}=n_*+2(h+\rho+1)$. This proves the estimate after increasing the absolute constant. No cost is summed over individual germs or positions.
\end{proof}
\fi

\section{Prescribing residues at one exposure}\label{sec:horizontal-exposure}
\ifoutline\else

We turn back to an exposure as in Definition~\ref{def:flags-rows-exposure}. Here are the two inputs we will need for the argument of \citet[Appendix~S.2]{HJSub26}.
\begin{itemize}[leftmargin=1.8em]
\item Locality after fixing the exact current values will supply complete locality on this source.
\item Locality at the same step with a strictly smaller moving count will supply generators for the homogeneous rows by Proposition~\ref{thm:flags-rows-hereditary}.
\end{itemize}
In this section we first leave the row parameters free. We will measure rank by a sum of two contributions before we multiply by the cost of the horizontal transitions. This way a large earlier radius enters linearly even if several families of equations have already been exposed.

\begin{definition}\label{def:horizontal-exposure-rate}
For point completion bound $r$, moving bound $m$ and field size $q$, use
\begin{equation*}
    \rho=2r+m,\qquad z=\log_2(2q),
\end{equation*}
and the logarithmic allowances
\begin{equation}\label{eq:exposure-logs}
    \Gamma= C(m+1)(\rho+1) \bigl((\rho+1)z+\log_2(2+\rho+m)\bigr),\qquad \sigma= C(m+1)\log_2(2q(m+2)).
\end{equation}
The absolute constant $C$ may be increased uniformly. In base-two logarithms $\Gamma$ accounts for the successive horizontal transitions, and $\sigma$ for the degree and floor used on literal positions. An already imposed reserve is denoted by $E_*$. It is measured relative to all frames kept fixed before this exposure.
It includes the stable scalar threshold, all current basis and site requirements, and any lower range where the smaller stars themselves are unavailable. One can still have a locality radius much larger than $E_*$. In that case, between $E_*$ and that radius the small stars remain available. The conclusion about feasibility follows from the full star, and any separate request on a smaller star keeps its own group and relative floor.
\end{definition}

We first record what it takes to use a later step of the witness problem. The stars may change with the step. When going forward we need a restriction of witnesses in the indicated direction. At the full frame the two tests with the same exact prescriptions must agree.

\begin{lemma}\label{lem:horizontal-exposure-next}
Suppose that after the exact current values of an abelian exposure are specified, the resulting witness problem on the same inherited source has locality at rank $b$ for its preceding prescription. This includes equality of the witness tests on the whole source, with the specified current values now included in the preceding prescription. Suppose also that a witness with these exact current values on any current star restricts to a witness on the next star of the same frame with the induced prescription. Then complete locality holds at $b$ at this exposure.
\end{lemma}

\begin{proof}
Take the given witnesses on the current stars of ranks through $b$ and restrict each of them. This supplies the hypotheses of next-step locality with one common prescribed prefix. The resulting whole-source witness is a witness at the present step with all the exact prescribed values. This argument applies separately to each fixed copy.
\end{proof}

The next result permits an arbitrary translate at each position. Only the group of admissible differences there must respect transport. The operating group hypotheses concern homogeneous rows.

\begin{theorem}\label{thm:horizontal-exposure-one-step}
Take one abelian exposure as in Definition~\ref{def:flags-rows-exposure}. Use the parameters of \eqref{eq:exposure-logs}. Suppose complete locality holds at rank $b$ and the row condition holds with paired cost $a$ and relative floor $D_0$ on the required stars. Then locality holds for every finite set of independent fixed copies with transported residue subgroups at individual positions, permitting separate earlier prescriptions and arbitrary prescribed translates. One sufficient rank $b'$ and the sufficient ambient dimension for the proof are both bounded by
\begin{equation*}
    \bigl\lceil C2^\Gamma
       \bigl(1+b+r+E_*+2^\sigma(1+a+D_0)\bigr)\bigr\rceil.
\end{equation*}
Only the large-ambient case needs the group, point and row hypotheses. They must hold through the ranks used, with the stated room and the support restrictions in the row condition. One may use the displayed common bound and require the hypotheses for all ranks through that bound with sufficient exterior room. Below the large-ambient threshold the full inherited source is itself a star within the allowance.
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Working ranks.} Increase $b$ to at least $r$ if needed, which preserves the complete-locality implication. Increase $D_0$ to at least $n_*+a+4$ as in Definition~\ref{def:horizontal-affine-cost}. For the first-homology input take
\begin{equation*}
    R=\max(b+a,r+2),\qquad j=1.
\end{equation*}
With these choices Proposition~\ref{thm:horizontal-affine-positive-transfer} needs a cutoff and ambient dimension at most
\begin{equation*}
    \bigl[C_2(3+m+\rho)(C_2q)^{C_2(\rho+1)}\bigr]^{C_2(m+1)(\rho+1)}
                  (R+P_0),
\end{equation*}
using $P_0$ from \eqref{eq:affine-factor}. The base-two logarithm of the first factor is
\begin{equation*}
    C_2(m+1)(\rho+1)
       \bigl(\log_2\bigl(C_2(3+m+\rho)\bigr)
             +C_2(\rho+1)\log_2(C_2q)\bigr)
       \Le \Gamma,
\end{equation*}
after increasing the absolute constant. Also
\begin{equation*}
    R+P_0\Le C_3\bigl(1+b+r+E_*+2^\sigma(1+a+D_0)\bigr).
\end{equation*}
Here the right side may use the original $b,D_0$ because the increases were additive and $\sigma$ covers the separate degree and floor for the first-list system. The same estimate permits all exterior room for Proposition~\ref{thm:horizontal-obstruction-compatibility}. Choose $b'$ at the common bound, increasing $C$ once to include this room.

\textup{(2)}\enspace \emph{Small ambient.} If $\dim_E V\Le b'$, the full frame lies among the hypothesis stars. By the definition of an exposure this is the whole inherited source with every earlier constraint and its original witness test. Its witness gives the conclusion directly. This case gives no row generation assertion at a small scalar.

\textup{(3)}\enspace \emph{Residual rows.} Otherwise fix the prescriptions and suppose every star through $b'$ has a witness. Choose the common references in the specified translates. Each position has a star of rank through $b$, so a reference requiring a local earlier origin can use such a witness. Use Lemma~\ref{lem:flags-rows-residual} to obtain $R_\eta=(A_\eta^\perp)^*$ and the restricted groups $D_X^{\mathrm{res}}$ for the copies. They inherit all the homogeneous row conditions and point actions. The group $G$ and the position grades stay unchanged. These are precisely the data of Definition~\ref{def:horizontal-obstruction-active}.

The witnesses give compatible characters $\chi_X$ on the residual rows. Apply Proposition~\ref{thm:horizontal-affine-positive-transfer} to the homogeneous data and Proposition~\ref{thm:horizontal-obstruction-compatibility} to the characters. For any rows $d_X\in D_X^{\mathrm{res}}$ through rank $b$ this gives
\begin{equation*}
    \sum_X\operatorname{ext}_{Y_X}d_X=0
                \quad\Longrightarrow\quad
    \sum_X\chi_X(d_X)=0.
\end{equation*}
This defines a single character on the sum of the extended residual groups through rank $b$, given by
\begin{equation*}
         \sum_X\operatorname{ext}_{Y_X}d_X
                  \longmapsto \sum_X\chi_X(d_X).
\end{equation*}
Thus part 3 of Lemma~\ref{lem:flags-rows-residual} provides one exact current prescription in the given translates with witnesses on every star of rank at most $b$. Complete locality independently in each copy gives the desired whole-source witnesses. Necessity follows by restriction.
\end{proof}
\fi

\section{The induction on the moving count}\label{sec:exposure-update}
\ifoutline\else

The rank calculation has so far used rows at a cost $a$ given in advance. We now derive this cost. The moving count is used in two ways. A bound $m$ valid for the entire family gives uniform estimates in \eqref{eq:exposure-logs}. A possibly smaller integer $u$ bounds the count on the current source and indexes the induction.

\begin{corollary}\label{cor:horizontal-exposure-update}
On a family with the inheritance required in Proposition~\ref{thm:flags-rows-hereditary}, let $u\Le m$ bound the current maximum moving count. Suppose complete locality is available at rank $b$ with ambient floor $L_{\mathrm{comp}}$. At every strictly smaller count $w<u$ on this same exposure suppose fixed-copy locality is available on the inherited sources at rank $b_w$ with floor $L_w$. Define
\begin{equation*}
    B=\max\bigl(1+E_*+r,\ 1+b+L_{\mathrm{comp}},\
               \max_{0\Le w<u}(1+b_w+L_w)\bigr),
\end{equation*}
with the last maximum zero if empty. Then one can take the current rank and floor both at most
\begin{equation*}
    C_4\,2^{\Gamma+\sigma}(1+u)B,
\end{equation*}
where $C_4$ includes the fixed relative room margins. All large-ambient hypotheses need hold only over these working ranks. The same conclusion is valid using the complete-locality input supplied by Lemma~\ref{lem:horizontal-exposure-next}.
\end{corollary}

\begin{proof}
Use Proposition~\ref{thm:flags-rows-hereditary} first. Its paired cost and relative floor satisfy
\begin{equation*}
    a_u=1+\sum_{w<u} b_w,\qquad
    D_u=C_5(1+E_*+a_u+\max_{w<u}L_w),
    \qquad 1+a_u+D_u\Le C_6(1+u)B.
\end{equation*}
There are $u$ smaller counts, each with $b_w\Le B$. The first two expressions are those of \eqref{eq:exposure-cost}. They use only smaller counts at this exposure. Apply Theorem~\ref{thm:horizontal-exposure-one-step} with $a_u,D_u$ and absorb $L_{\mathrm{comp}}$ in the same bound. Below the combined floor the full star again suffices for locality.
\end{proof}

For example, at $u=0$ the sum of smaller radii is empty. We have $a_0=1$ since a value in a moving coefficient can still use an axis even when the point grades have no moving constituent. The only locality input at this stage is complete locality.

Finally we state the consequence for the homogeneous rows on the full source. Obtaining fixed generators for those rows requires enough dimensions beyond the locality radius itself.

\begin{corollary}\label{cor:horizontal-exposure-total-output}
Let locality hold at rank $b'$ for the homogeneous earlier prescription and every allowed current prescription. Let $U$ be the attainable group of current differences on the whole source with the earlier readings homogeneous. If the raw rows on stars through $b'$ satisfy the row condition with $a,D_0$ and $\dim V\Ge b'+D_0$, then for every current fixed copy set $I$ and transported $A_y\Le (V_y^*)^I$ consider the group
\begin{equation*}
    (U^\perp)^I\cap\bigoplus_{y\in Y} A_y.
\end{equation*}
It is generated by terms fixed individually in all positions and values by one perfect subgroup per term over the scalar off a paired frame of rank at most $b'+a$. The result passes through the allowed positionwise operations. For an assertion inside a prescribed smaller operating group, the hypotheses must be supplied in that group on its own inherited source.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:flags-rows-dual-generation} the displayed group is the sum of the extended constrained row groups on the small stars. At each such star the full complementary scalar has at least $D_0$ axes. Use the row condition there with $B=\pi^{-1}S_X$, the full preimage of the complementary scalar. It gives at most $a$ additional axes in the complement of $X$ for each term. Extending by zero does not add occupied positions. For a succession of local operations, first concatenate the copy indices and pull all constraints back to the inputs at each position of the \emph{whole} source as in Lemma~\ref{lem:flags-rows-derived}. Apply the argument to these transported subgroups and only then map the generating terms to the outputs. An extra support restriction need not distribute over a sum of groups.
\end{proof}

Everything in the proof of Theorem~\ref{thm:horizontal-exposure-one-step} is a statement about existence. In particular the fillings, representatives of germs and groups generated by translates need never be listed by an algorithm. We now return to the comparison that led to the equations. To use the theorem there we must identify the actual positions of each problem, the attainable differences, and the stars on which witnesses restrict. We will also need the cost of finding the witnesses themselves.
\fi
\space%
\fi

\ifnum\LastChapter>53
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{Returning to the action on the equations}\label{part:return}
\chapter{The field and the choice of lifts}\label{ch:groups}
\ifoutline\else
We return to the equations in Chapter~\ref{ch:entrance}. There we selected certain subsets of a list of positions. The equations detected on these subsets generate $D_+$. For a pure translation the part still to be tested has dual $D/D_+$, with exact sequence
\begin{equation*}
           0\longrightarrow D'/D_+\longrightarrow D/D_+
                          \longrightarrow D/D'\longrightarrow0.
\end{equation*}
We have to bound the supports of characters on both end terms, and we have to use the same cycles on the two terms. These cycles come from the large classical factors of the compact coordinate.

Two actions enter the calculation. Over the matrix field we shall apply the locality result of Chapter~\ref{ch:exposure}. Over the prime field we shall use the bound on character supports in the affine comparison. As the allowed group decreases, the simple factors used in a test can change. Even if the special linear group stays the same, the subgroup above it on the original positions can change.

This chapter prepares the two actions as in \citet[Appendices~N.8--10, O.1 and~O.4--5]{HJSub26}. We first verify that the new field and prime groups are still visible on the old compact quotient. Then we bound the rank required to fix a letter of an old selector under the new group. Finally we prove that the width bound for a simultaneous lift of the cycles passes to a different lift on the actual coefficient space. We will work directly with vectors in the isotypic summands to prove this last assertion.
\fi

\section{The two blocks of a large classical group}\label{sec:return-sizes}
\ifoutline\else

In this part a field calculation always starts with the degree of the \emph{original} compact coordinate of Definition~\ref{def:basics-model-compact}. There can be many copies of a comparison. They need no new faithful action of the compact coordinate. We resume the parameters of Chapter~\ref{ch:entrance}. In particular $\rho$ will again denote a parameter in an order cutoff.

\begin{definition}\label{def:return-sizes-field}
All logarithms are binary. Let $k$ be the original comparison scale and $H=O_A(\sqrt x)$ the height bound on its paths. Take $x$ large, $\alpha\asymp x^{-1/2}$ and $\rho\asymp x^{-3}$. The subscript $A$ allows dependence on the fixed degree constants of the original presentations. Use the comparison cutoff
\begin{equation*}
    \tau=C_{\mathrm{test}}\alpha^2 k^2,\qquad
    C_{\mathrm{test}}>256D_{\mathrm{cut}},\qquad
    \log k\Ge c_*x^4.
\end{equation*}
The constant $D_{\mathrm{cut}}$ is from Definition~\ref{def:basics-model-cuts}. Rounding the cuts to integers preserves the strict margins below. The constant $c_*$ can be increased after fixing the rank estimates.

A \emph{heavy factor} here is a nonalternating simple classical group $T$ of log order $>\tau$, presented by a perfect natural matrix group of dimension $d$ over $\F_q$, $q=p^f$. Use the actual matrix field also for a unitary group. We require
\begin{equation*}
    d\log q\Le A k,\qquad d^2\log q>\tau.
\end{equation*}
The second inequality follows from $|T|\Le|\GL_d(q)|<q^{d^2}$.

A \emph{field block} is a copy $S_q=\SL_h(q)$ with $h\Ge d/4$. Here rank refers to the number $h$ of axes. In linear type use ordinary axes. In a form space use part of one hyperbolic half and act on its partner by the contragredient, with field conjugation in unitary type. Leave an unused axis or pair. This makes the intersection with the scalar matrices trivial, so the same block embeds in $T$. The \emph{prime block} $S_p=\SL_h(p)$ uses the very same axes.

When $q=p$ the two blocks coincide. For orbit estimates put
\begin{equation}\label{eq:field-scales}
    z=\log(2q),\qquad
    w=1+\frac{k}{h\log q},\qquad M=(1+H)w.
\end{equation}
\end{definition}

The factor $w$ compares the logarithm of a single position count to $h\log q$. A path can require $O_A(1+H)$ such counts, giving the scale $M$ for a joint record.

There will be several rank bounds, some fixed when the comparison is chosen, others calculated inside it. We distinguish the dimension needed to start the calculation on a supported block. The square root below will suffice because the logarithm of the defining prime part of a special linear group grows quadratically in its rank.

\begin{definition}\label{def:return-sizes-reserve}
An installed bound $b$ for widths, list lengths and ranks has $\log(2+b)\Le C_b x^4$, where $C_b$ is chosen before $c_*$. Fix a positive integer $A_{\mathrm{let}}$ depending only on the original degree constants, large enough to bound the log sizes of the individual vector spaces on which the earlier matrices act by $A_{\mathrm{let}} k$ (including the extra coordinate in an affine action). The admission rank for a fresh test of previously specified labels is
\begin{equation}\label{eq:letter-rank}
    D_{\mathrm{in}}=\min\{j\Ge15:\tbinom j2>2A_{\mathrm{let}}k\}.
\end{equation}
Thus $D_{\mathrm{in}}=\Theta_A(\sqrt k)$ and it can exceed the installed widths. A fresh test uses this much room to analyze the original action on the labels. A restriction within that test inherits the action already analyzed, even when its new rank is smaller.
\end{definition}

Suppose a comparison retains an observation in addition to a group element. To prescribe the observation without losing any values in a desired quotient, we need surjectivity on its kernel. The following elementary facts will be used for a succession of observations.

\begin{lemma}\label{lem:return-sizes-minimal}
Recall that $G^\infty$ is the stable term of the derived series of a finite group $G$. A minimal lift onto a group $S$ means a subgroup mapping onto $S$ with no proper subgroup doing so.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item A minimal lift $L$ has nilpotent kernel. If $S$ is perfect, so is $L$. If $S$ is perfect and $S/Z(S)$ is nonabelian simple, every nontrivial quotient of $L$ has $S/Z(S)$ as a section.
\item If $D$ is perfect and each nontrivial quotient has a section from a list $\cL$, a surjection $\pi:G\to D$ remains onto on the kernel of any observation homomorphism $\theta:G\to Y$ whose image has no section isomorphic to any group in the list. In this case $\theta(G)=\theta(\ker\pi)$.
\item For any surjection $\pi:G\to D$, one has $\pi(G^\infty)=D^\infty$. If $D$ is perfect with simple central quotient and $\ker\pi$ is solvable, a subgroup of $G^\infty$ whose image is not contained in $Z(D)$ normally generates $G^\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Minimality.} Let $N=\ker(L\to S)$. For a Sylow subgroup $U$ of $N$, conjugacy inside $N$ gives $L=N N_L(U)$. Thus the normalizer maps onto $S$ and equals $L$. This holds at every prime, so $N$ is the direct product of its Sylow subgroups.

If $S$ is perfect, $L'$ maps onto $S$ and equals $L$. Suppose also that $S/Z(S)$ is nonabelian simple. For a normal subgroup $J$ of $L$ with noncentral image $\bar J$ in $S$, simplicity gives $\bar J Z(S)=S$. Hence
\begin{equation*}
    \bar J\Ge [\bar J Z(S),\bar J Z(S)]=S'=S.
\end{equation*}
By minimality $J=L$. Every proper normal $J$ therefore has central image, so $L/J$ still maps onto $S/Z(S)$.

\textup{(2)}\enspace \emph{Kernels.} Since $\ker\theta$ is normal, the map $G\to D/\pi(\ker\theta)$ factors through $\theta(G)$. The resulting quotient of $D$ must be trivial. Thus $\pi(\ker\theta)=D$. For each $g\in G$ choose $u\in\ker\theta$ with $\pi(u)=\pi(g)$. Then $gu^{-1}\in\ker\pi$ realizes $\theta(g)$. This reasoning repeats on the subgroup left by the preceding observations.

\textup{(3)}\enspace \emph{Stable term.} A surjection takes a commutator subgroup onto the commutator subgroup. Iterate to stabilization on both sides. Under the extra hypotheses let $N$ be the indicated normal closure in $G^\infty$. Its noncentral image is all of $D$ by the argument in part 1. Therefore $G^\infty=N(G^\infty\cap\ker\pi)$. The quotient by $N$ is solvable and perfect, hence trivial.
\end{proof}
\fi

\section{Excluding a simple section}\label{sec:groups-valuation}
\ifoutline\else

We give explicit bounds for the valuation and degree tests used in Chapter~\ref{ch:residual}. We will be comparing the defining prime part of the order of one group with the same prime part of the order of a group in another characteristic. A bound on the whole order of the latter group would be too large.

\begin{lemma}\label{lem:return-sizes-valuation}
For a prime $p$ put $\ell_p(G)=v_p(|G|)\log p$, the logarithm of the order of a Sylow $p$-subgroup. Uniformly for prime powers $u$ with $p\nmid u$ and $e\Ge1$,
\begin{equation*}
    \ell_p(\GL_e(u))\Le 2e\log u.
\end{equation*}
For $j\Ge 2$ and $q$ a power of $p$,
\begin{equation*}
    \ell_p(\PSL_j(q))=\binom j2\log q.
\end{equation*}
\end{lemma}

\begin{proof}
In the first assertion only $\prod_{i=1}^e(u^i-1)$ contributes. For odd $p$, let $t$ be the order of $u$ modulo $p$. Only $i=ta$ contributes and
\begin{equation*}
    v_p(u^{ta}-1)=v_p(u^t-1)+v_p(a).
\end{equation*}
Indeed raising $1+p^v b$ with $v\Ge1$ and $p\nmid b$ to a power prime to $p$ preserves the valuation of the difference from one. Raising it to the power $p$ increases that valuation by one by the binomial expansion. With $n=\lfloor e/t\rfloor$, the total is at most
\begin{equation*}
    n t\log u+(\log p)\sum_{r\Ge1}\lfloor n/p^r\rfloor
    \Le e\log u+n\frac{\log p}{p-1}\Le 2e\log u.
\end{equation*}
We used $\log p\Le p-1$. For $p=2$, the odd indices each cost at most $\log u$. At $i=2a$ the same expansion applies to $u^2\equiv 1\bmod 8$, giving $v_2(u^{2a}-1)=v_2(u^2-1)+v_2(a)$. With $n=\lfloor e/2\rfloor$ the even indices cost at most $2n\log u+n$. Adding both costs gives at most $(e+n)\log u+n\Le 2e\log u$.

In defining characteristic the upper unitriangular subgroup has order $q^{\binom j2}$ and index prime to $p$ by the order formula. The determinant image and the center of $\SL_j(q)$ both have order prime to $p$.
\end{proof}

Order is also insufficient to exclude sections of an alternating group of many letters. For these we compare permutation degrees. Recall the shear argument in Lemma~\ref{lem:basics-classical-minimum}.

\begin{lemma}\label{lem:return-sizes-minimum}
Every nontrivial permutation action of $\SL_j(q)$ for $j\Ge3$ has degree at least $q^{j-1}$. A nonabelian simple section of a subgroup of $\Sym(n)$ has a proper subgroup of index at most $n$.
\end{lemma}

\begin{proof}
With $e_1$ the first basis vector, take the elementary abelian group $\{1+e_1\lambda:\lambda(e_1)=0\}$ of first-row shears. Its conjugates generate the special linear group by elementary row reduction. In a nontrivial action the complex permutation module therefore has a nonidentity character of this abelian group among its simultaneous eigencharacters. The lower $\SL_{j-1}(q)$ is transitive on all the nonzero characters. Indeed the trace pairing identifies the additive characters with vectors over $\F_q$, and any two nonzero vectors extend to bases of equal determinant. These $q^{j-1}-1$ distinct weights together with the constant vector give the lower bound.

For the second assertion take an epimorphism of a subgroup of $\Sym(n)$ onto the given simple group. Fix points one at a time, always taking the stabilizer within the current subgroup. On the first drop of the image the index of the new image is bounded by the orbit size of that point. The final pointwise stabilizer is trivial, so a drop occurs.
\end{proof}

The two blocks must pass different order tests. For the one over the matrix field we will exclude sections of a stationary action on a path. For the prime block we have to exclude sections of the kernel over the compact coordinate. Recall the respective cutoffs at $\alpha$ and $\rho$ of Lemma~\ref{lem:literal-state-vertical}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:return-sizes-margins}
At a heavy factor the following bounds hold for large $x$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The scales satisfy
\begin{equation*}
    z=O_A(x),\qquad h\gg_A k/\sqrt{xz},\qquad
    w=O_A(\sqrt{x/z}),\qquad M=O_A(x/\sqrt z).
\end{equation*}
\item For $h/2\Le j\Le h$,
\begin{equation*}
    \log|\PSL_j(q)|>D_{\mathrm{cut}}\alpha^2 k^2,
    \qquad \log|\PSL_j(p)|\gg_A \alpha^4 k^2>D_{\mathrm{cut}}\rho^2 k^2.
\end{equation*}
Both groups have $\ell_p$ exceeding every fixed multiple of $k\log(2+k)$. In a heavy simple group and in these blocks, the least proper subgroup index exceeds $2^{2\epsilon k}$ for $\epsilon=c_A\alpha^2$ with $c_A>0$ sufficiently small.
\item Let $m=O_A(M)$ be a nonnegative integer and suppose $F\Ge 1$ satisfies
\begin{equation*}
    \log F=O_A((1+m)\log(2q(m+2))).
\end{equation*}
Then $\log F=O_A(x^{3/2})$. For any fixed polynomial $P$ we can choose $c_*$ so large that $|P(x,b)|F\Le k^{1/10}$. Then in particular $F(D_{\mathrm{in}}+1+b)=o(h)$ for that choice with $P$ dominating $1+b$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Entry rank.} The order inequality and the degree bound give
\begin{equation*}
    \log q=\frac{(d\log q)^2}{d^2\log q}
            \Le \frac{A^2}{C_{\mathrm{test}}\alpha^2},
    \qquad
    h\Ge d/4\gg_A k/\sqrt{xz}.
\end{equation*}
Here $\log q\Le z\Le 2\log q$. Thus $h\log q\gg_A k\sqrt{z/x}$. For $w,M$ now apply \eqref{eq:field-scales}.

\textup{(2)}\enspace \emph{Order, valuation and index.} The order formula gives $\log|\PSL_j(u)|\Ge j^2\log u/2$ for all sufficiently large $j$ uniformly in $u$. Indeed the central divisor is at most $u-1$ and $\prod_{i=2}^j(1-u^{-i})\Ge1-\sum_{i=2}^j2^{-i}\Ge1/2$. Now $j\Ge d/8$, so the field bound is at least $d^2\log q/128$.

For the prime bound use $d\gg_A\alpha^2 k$, from $d^2\log q>C_{\mathrm{test}}\alpha^2k^2$ and $d\log q\Le Ak$. For both blocks the logarithm of the order of a Sylow $p$-subgroup is at least $\binom j2$ by Lemma~\ref{lem:return-sizes-valuation}. Thus it is $\Omega_A(k^2/x^2)$, and
\begin{equation*}
                  \frac{k}{x^2\log(2+k)}\longrightarrow\infty,
\end{equation*}
since $x^4\Le(\log k)/c_*$. Also $\rho^2/\alpha^4=O_A(x^{-4})$. For the index, Lemma~\ref{lem:return-sizes-minimum} gives a logarithm of at least $j-1=\Omega_A(\alpha^2 k)$ for either block. A nontrivial action of the heavy simple group restricts nontrivially to its embedded field block by simplicity. Thus one $\epsilon$ suffices for the index bound at every such entrance.

The projective groups in these tests are nonalternating. Indeed the same lower bound on degree for actions of the special linear group applies to its nontrivial projective quotient. An isomorphic alternating group would have a natural degree at most $O(1+\log|\PSL_j(q)|)=O_A(1+k^2)$, too small. The argument is identical with $p$ in place of $q$.

\textup{(3)}\enspace \emph{Admission.} The displayed logarithm is
\begin{equation*}
    O_A\Bigl(x\sqrt z+\frac{x}{\sqrt z}\log(2+x)\Bigr)=O_A(x^{3/2}).
\end{equation*}
The logarithm of $2+|P(x,b)|$ is bounded by a fixed multiple of $x^4$ independently of $c_*$. For the last assertion use $h\gg_A k/x$ and $k^{1/10}(1+\sqrt k)=o(k/x)$.
\end{proof}
\fi

\section{The compact coordinate after restriction}\label{sec:groups-residual}
\ifoutline\else

Let $C_1$ be an attained subgroup of the original compact coordinate $C$. To apply a bound at $C_1$ we shall have to return to the equations on which $C$ acted. We will compare two subgroups, the one extracted from $C_1$ by the order test and the one originally extracted from $C$. Both are defined at the same cutoff.

\begin{definition}\label{def:return-sizes-residual}
Suppose a compact coordinate $C$ has log order at most $k^2\poly_A(x)$. We use the following structural data at $\tau$.
\begin{itemize}[leftmargin=1.8em]
\item A normal subgroup $R_{\mathrm{all}}$ leaves a quotient whose nonalternating nonabelian composition factors have log order at most $\tau$. The subgroup $R_{\mathrm{all}}$ is a product of pairwise commuting perfect characteristic subgroups $R_p$, indexed by defining prime.
\item For $Z_p=O_p(R_p)$, the quotient $Q_p=R_p/Z_p$ is a central image of a direct product of perfect natural matrix groups with heavy simple central quotients in characteristic $p$. Its center has order prime to $p$. The empty part is trivial.
\end{itemize}
Here $O_p$ denotes the largest normal $p$-subgroup. The first condition is on composition factors of the quotient. For a subgroup of $C$ we will need to exclude the heavy defining-$p$ simple groups with our degree bound even as \emph{sections} of this quotient.
\end{definition}

\begin{corollary}\label{cor:return-sizes-structure}
For a supplied compact group with the stated log-order bound, the structure just defined is available, with the same degree estimates also for any subgroup in its given action. The construction costs $2^{\poly_A(x)k}$ times a polynomial in the actual input size, including the charts and the natural epimorphisms.
\end{corollary}

\begin{proof}
Set $\theta=C_{\mathrm{test}}\alpha^2$. For sufficiently large $x$ this is at most one and $\theta^{-1}=O_A(x)$. The original degree coefficient is fixed and the log-order coefficient is polynomial in $x$. Thus the polynomial floor in Proposition~\ref{thm:basics-residual-residual} holds at the common trial floor. Its first two parts give the asserted subgroups and its last part the construction.
The matrix dimensions and matrix field sizes satisfy Lemma~\ref{lem:basics-residual-large}, allowing a fixed enlargement of the original degree constant $A$ to write $d\log q\Le Ak$. A subgroup of the compact group in the same presentation retains both size bounds, so one can run the construction on it as well.
\end{proof}

For each prime $p$ write $R_{1,p}$ for the group extracted from $C_1$. We only need an inclusion in $R_p$. For instance, on restricting the compact group, one of the old matrix factors can have a new large simple section inside it even if the restricted action projects onto no old simple factor. The order and degree tests apply to the new section.

\begin{lemma}\label{lem:return-sizes-retained}
Suppose the structural data hold for $C$ and a restriction $C_1\Le C$, with the same cut and bounds. Write $R_{1,p},Z_{1,p},Q_{1,p}$ for the restricted data.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Each nontrivial quotient of $R_p$ or $Q_p$ has one of its heavy simple factors as a section. One has $O_p(Q_p)=1$.
\item $R_{1,p}\Le R_p$ and $R_{1,p}\cap Z_p\Le Z_{1,p}$. More generally any perfect subgroup of $C$ for which each nontrivial quotient has a heavy defining-$p$ simple section satisfying the same degree bound lies in $R_p$.
\item Let $S$ be a supported special linear block in $Q_{1,p}$. Choose a minimal lift of $S$ to $R_{1,p}$, and inside it a minimal lift of its prescribed prime block. Each projects to $Q_p$ with its map to its own block still defined, its minimality unchanged and a $p$-group kernel over that block.
\item If a joint top is a subgroup of $C\times L$ projecting onto $C$ and $L$ has no section isomorphic to a heavy simple factor of $R_p$, then this joint top contains $R_p\times1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Quotients.} The map $R_p\to Q_p/Z(Q_p)$ has solvable kernel. In a quotient, modulo the image of this kernel, one gets a quotient of a product of nonabelian simple groups. A nontrivial such quotient contains one of the factors. Otherwise the original quotient is solvable and perfect. The assertion on $O_p$ follows either by lifting across $Z_p$ or from the description of $Q_p$.

\textup{(2)}\enspace \emph{Sections at the cut.} For a normal subgroup $N$ of a group $G$, any simple section of $G$ is a section of $N$ or $G/N$. Indeed, on a subgroup mapping onto the simple group, its intersection with $N$ maps onto that group or maps trivially. Apply this along a composition series. In $C/R_{\mathrm{all}}$ the nonalternating factors are excluded by order. Alternating composition factors have degree polynomial in $k$, by the order bound, whereas the simple groups in question have least index superpolynomial in $k$ by Lemma~\ref{lem:return-sizes-margins}. Use Lemma~\ref{lem:return-sizes-minimum} here also for sections of those alternating groups.

Thus the indicated subgroup lies in $R_{\mathrm{all}}$. Otherwise its image in $C/R_{\mathrm{all}}$ would be a nontrivial quotient with an excluded section. Modulo $R_p$ the remaining commuting factors contribute only sections of groups of other defining characteristics, with their solvable kernels. Their nonabelian factors have $\ell_p=O_A(k)$ by Lemma~\ref{lem:return-sizes-valuation} on the original natural groups. An indicated heavy defining-$p$ simple section has much greater $\ell_p$ already on its field block. The subgroup therefore lies in $R_p$. Apply this to $R_{1,p}$ by part 1. Its intersection with $Z_p$ is a normal $p$-subgroup, proving the second inclusion.

\textup{(3)}\enspace \emph{The two blocks.} Let $X$ denote either lift, with prescribed scalar $S_*$ equal to $S$ or its prime block. The map $X\to S_*$ is the restriction of the quotient map to $Q_{1,p}$ with its image identified. In particular
\begin{equation*}
    \ker(X\to Q_p)=X\cap Z_p
      \ \Le\ X\cap Z_{1,p}=\ker(X\to S_*).
\end{equation*}
Hence $XZ_p/Z_p$ still maps onto $S_*$, with kernel an image of the $p$-group $X\cap Z_{1,p}$. The inverse image in $X$ of a proper subgroup still covering $S_*$ would contradict minimality. Both descents use the same projection, so the two lifted groups remain nested. In particular we have a subgroup of the old $Q_p$ mapping onto the new block. Its elements need not have the form of the original coordinate matrices used to specify the new block.

\textup{(4)}\enspace \emph{Pure top.} Set $C_0=\{c:(c,1)\text{ belongs to the joint top}\}$. Sending a second component to its first component modulo $C_0$ gives a well-defined surjection from the second projection onto $C/C_0$. The image of $R_p$ there is trivial by part 1, so $R_p\Le C_0$.
\end{proof}
\fi

\section{The kernel on an old matrix alphabet}\label{sec:return-labels}
\ifoutline\else

We now fix one of the heavy field blocks. An earlier comparison may use an ordered list of matrix labels defined over a different field. Even if the orbit of a single letter is small, an estimate for a stabilizer can give only \emph{some} lift fixing that letter for each allowed scalar. We want \emph{all} lifts in the group of the row calculation to fix the letter. We first study the action of the kernel, following \citet[Appendix~N.8]{HJSub26}.

\begin{definition}\label{def:return-labels-letters}
Let $\pi:\bar G\to S_q$ be a finite $p$-cover at a heavy entrance. Thus $\pi$ is onto with a $p$-group kernel $P$. We call the image in the special linear group the \emph{scalar} of a lift. For the orbit and label estimates of this section we also allow an initial supported restriction to any fixed positive fraction of the original $h$. We include this fraction among the fixed constants.

Take a paired block $W$ as in Definition~\ref{def:chart-frames-frame}, writing $W$ also for its vector space and $\dim W$ for its paired rank. The supported group $S(W)=\SL(W)$ acts by identity on the chosen complement. In any subgroup of $\bar G$ mapping onto exactly $S(W)$ take a minimal lift $H_1$ of $S(W)$. Use
\begin{equation*}
    \dim W\Ge D_{\mathrm{in}},\qquad
    C\triangleleft\bar G,\quad C\Le P,\qquad
    G_0=CH_1,\qquad P_0=G_0\cap P.
\end{equation*}
Here $C$ is a group of vertical maps. Its name in this section is unrelated to the compact coordinate.

An \emph{old letter} is a point of an earlier label alphabet. The alphabet has an action of $\bar G$ through a retained top coordinate on which $C$ acts trivially. The orbit of the letter has log size $O_A(k)$. Allow an action with image $\Theta$ on types or factors provided $\ell_p(\Theta)<\binom j2\log q$ for $j=\dim W$. In particular $\ell_p(\Theta)\Le2A_{\mathrm{let}}k$ suffices at every admitted rank. On the kernel of that action the letter is read through one or more of the following actual actions.
\begin{itemize}[leftmargin=1.8em]
\item An affine action over $\F_s$ in dimension $e$ with $(1+e)\log s\Le A_{\mathrm{let}}k$.
\item A projective matrix action over $\F_s$ with $e\log s\Le A_{\mathrm{let}}k$ in positive dimension $e$. This includes the actions on projective points, dual points, and a refinement on which the matrix center acts trivially.
\end{itemize}
Use the joint image of the homomorphisms to these groups, retaining all relevant factors. In particular, an earlier marked list of Definition~\ref{def:literal-field-marked} uses the actual projective and dual lines at its original split of the outer action. For an even symplectic factor it can also include the corresponding quadratic form.
In even characteristic the center of the symplectic group is trivial. Quadratic forms with a given polar form differ by the square of a linear form over the finite field, so there are at most $s^e$ choices. The letter bounds refer to that one field of origin. A complete old list need not itself have orbit bounded by $2^{O_A(k)}$.
\end{definition}

Here is why one can use \eqref{eq:letter-rank} on the old lists. In the earlier branch the factors are fixed individually and their action is inner. Even the type changes for the whole earlier comparison have order bounded by
\begin{equation*}
                     t!\prod_{i=1}^t|\Out(S_i)|,
\end{equation*}
where $t$ counts its simple factors $S_i$ at the cut. The logarithm is at most $\poly_A(x)\log(2+k)=o(k)$ by Section~\ref{sec:entrance-marked}. We will apply the bound separately for each original alphabet, even at a vertex where several lists are present. The movement of the bare address to which an old list is attached is a different action.

\begin{lemma}\label{lem:return-labels-kernel}
The whole $P_0=C(H_1\cap P)$ fixes every old letter. This conclusion also holds on its inverse images at the same top after dividing out actions invisible on the letters.
\end{lemma}

\begin{proof}
Put $j=\dim W$ and $U=H_1\cap P$. Taking scalar images in $G_0=CH_1$ gives $P_0=CU$, so it suffices to treat $U$. By Lemma~\ref{lem:return-sizes-minimal}, each nontrivial quotient of $H_1$ has an $\PSL_j(q)$ section. By Lemma~\ref{lem:return-sizes-valuation}, its Sylow $p$-subgroups therefore have log order at least
\begin{equation*}
    \ell_p(\PSL_j(q))=\binom j2\log q>2A_{\mathrm{let}} k,
\end{equation*}
since $j\Ge D_{\mathrm{in}}$. The $p$-part of $|\Theta|$ is smaller than that of this section by hypothesis. Thus $H_1$ acts trivially on the types and we can use each indicated matrix homomorphism separately.

\emph{Linear and affine actions.} In characteristic different from $p$, the matrix action has $\ell_p\Le2A_{\mathrm{let}} k$ by Lemma~\ref{lem:return-sizes-valuation}, including for a projective quotient or an affine action in homogeneous coordinates. The whole image of $H_1$ is then trivial.

In characteristic $p$ a linear representation in dimension $e$ over $\F_s$ has dimension $e\log_p s$ over $\F_p$. Use $e+1$ for an affine representation. This dimension is at most $A_{\mathrm{let}} k/\log p<\binom j2$. The dimension condition of Lemma~\ref{lem:chart-thin-minimal-kernel} holds since $j\Ge15$. By that lemma the kernel $U$ of this minimal $p$-cover acts trivially.

\emph{Projective actions in characteristic $p$.} Given $\varphi:H_1\to\PGL_e(s)$, form
\begin{equation*}
    \widehat H=\{(g,X)\in H_1\times\GL_e(s):
                                  [X]=\varphi(g)\}.
\end{equation*}
The projection to $H_1$ has central kernel $Z$ of order $s-1$, prime to $p$. The preimage of $U$ is $Z\times U'$ for a Sylow $p$-subgroup $U'$ of that preimage. Indeed the product has full order and $Z$ is central. Thus $U'$ is the unique such Sylow subgroup and is normal in $\widehat H$. We obtain a central extension
\begin{equation*}
    1\longrightarrow Z\longrightarrow \widehat H/U'
         \longrightarrow S(W)\longrightarrow 1.
\end{equation*}
It splits by Proposition~\ref{prop:chart-literature-elementary}. Choose the image of a splitting in $\widehat H/U^\prime$ and take its full preimage in $\widehat H$. This group meets $Z$ trivially and has order $|U'||S(W)|=|H_1|$. Its first projection is an isomorphism onto $H_1$, so its second projection provides a linear lift of $\varphi$. The preceding dimension argument kills $U$ on this lift.

We have proved that $U$ acts trivially on each factor, hence on their joint image and on every old letter. Pulling back by a quotient map preserves this conclusion whenever its kernel is invisible on the letters.
\end{proof}
\fi

\section{The support inherited by a smaller group}\label{sec:groups-broad}
\ifoutline\else

Let an original observation move on a set of size $2^{O_A(k)}$. At rank $h$ the cost of fixing it, measured in axes, will be of order $1+k/(h\log q)$. A calculation at a much smaller rank $j$ made directly on the orbit size could cost $1+k/(j\log q)$. To keep the first estimate we measure the action at high rank only once. We pass the resulting support and the number of moving factors to the smaller rank by comparing stabilizers.

We give the argument for a joint observation whose log orbit is allowed to have an additional factor $L$. For example, the ordered record of a path of length $L$ can specify $L$ positions.

\begin{lemma}\label{lem:return-labels-broad}
Let a finite $p$-cover $\pi:\bar G\to S_q$ act on a point $y$ with $\log|\bar G y|\Le A L k$, where $1\Le L\Le 1+H$. The same estimates hold at a rank bounded below by a fixed positive fraction of $h$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Some full paired frame of rank $O_A(Lw)$ has its complementary special linear group in the scalar image of the stabilizer of $y$.
\item The orbit grades of $y$ from Definition~\ref{def:chart-orbits-grades} are thin on this complementary group, with at most $O_A(Lw)$ moving constituents in total. If the stabilizer already covers the scalar, the assertions hold with the empty frame.
\item For any genuine subgroup over a supported scalar in the same chart, the two bounds hold relatively after projecting the frame to that scalar. Allow an additional $O_A(Lw)$ paired axes. The supported rank must exceed a sufficiently large multiple of $1+Lw$ and the fixed stable-rank floor.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Ordinary frame.} The index of the projected stabilizer in the scalar is at most $|\bar G y|$. Apply Lemma~\ref{lem:basics-classical-support}. A decomposition into a large space and an omitted space gives a full paired frame on the omitted space and the annihilator of the large space. The dimension omitted is $O_A(Lk/(h\log q))=O_A(Lw)$, negligible compared with $h$ by Lemma~\ref{lem:return-sizes-margins}. An already surjective stabilizer needs no omission.

\textup{(2)}\enspace \emph{Measured grades.} Write $P=\ker\pi$, $P_y=P\cap\bar G_y$, and let $h_0$ be the rank of the complementary group. This is still a fixed positive fraction of $h$. We have
\begin{equation*}
       \log_p [P:P_y]\Le A L k/\log p < \binom{h_0}2,
\end{equation*}
since $h\gg_A k/x$ and $L=O_A(\sqrt x)$. Apply Lemma~\ref{lem:chart-orbits-grade-action} with the part of the stabilizer over this complementary group. The grades are thin with total moving count
\begin{equation*}
             u\Le\frac{A L k}{h_0\log q}=O_A(Lw).
\end{equation*}

\textup{(3)}\enspace \emph{Inherit the measurement.} Let $J\Le\bar G$ be the specified subgroup over a supported block. Project both signs of the old frame to that block and complete them at cost at most twice the old rank by Lemma~\ref{lem:chart-frames-completion}. The complementary scalar $S'$ fixes the old frame pointwise. Hence the original point stabilizer in $\pi^{-1}(S')$ covers $S'$. Its orbit grades restrict to $S'$ with the same moving count $u$ by Lemma~\ref{lem:chart-orbits-inheritance}.

The stabilizer in $J$ may lack this coverage. Apply Lemma~\ref{lem:chart-orbits-point-mark} in $\pi^{-1}(S')$ to $J\cap\pi^{-1}(S')$. The rank hypothesis leaves at least $u+15$ axes for $S'$. Omitting at most $u$ further axes gives a scalar covered by $J_y$.

On this scalar Lemma~\ref{lem:chart-orbits-inheritance} compares the interval from $J\cap P$ to $J\cap P_y$ with the one from $P$ to $P_y$. It yields thin grades with at most $u$ moving terms. In particular we only divided the initial log orbit by the large rank $h_0$.
\end{proof}

We can now fix a letter on the smaller scalar. The implicit constant in the orbit bound for a letter depends only on the original bounds. Increase $A$ in the preceding lemma to cover this constant.

\begin{lemma}\label{lem:return-labels-letter}
In $G_0$ a full paired frame of rank $O_A(w)$ in $W$ suffices to fix any given old letter by \emph{every} lift of its complementary scalar.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:return-labels-broad} with $L=1$ to its alphabet under $\bar G$. In $G_0$ use part 3 of that lemma, retaining the projected marks. For every scalar off the resulting frame there is a lift in $G_0$ fixing the letter. Any other lift differs by $P_0$, which fixes the letter by Lemma~\ref{lem:return-labels-kernel}.
\end{proof}

If $\bar G=V\rtimes\SL(V)$ acts by affine transformations on $V$, every scalar has a lift fixing a given nonzero vector $v$. Suppose $C=1$, $W=V$ and $H_1$ is the group of linear maps in $\bar G$. A scalar moving $v$ now has no lift in $H_1$ fixing it. Retaining the mark spanned by $v$ restores the conclusion. The extra frame in part 3 of Lemma~\ref{lem:return-labels-broad} allows for just such a change of stabilizer.

\begin{lemma}\label{lem:return-labels-word}
Work in $G_0$. Let $F$ be an earlier ordered list of $u$ such letters. In $W$, for $u w$ smaller than a sufficiently small fixed fraction of $\dim W$, one can keep equivariant signed subspaces of total dimension $O_A(uw)$ so that every lift of the scalar off any full completion fixes $F$. At a later supported restriction in this chart only the projections of those two subspaces need be kept. If $u=0$ both subspaces are zero.
\end{lemma}

\begin{proof}
The action on each letter factors through $S(W)$ by Lemma~\ref{lem:return-labels-kernel}. For a letter take its scalar stabilizer in this action. A full frame as in Lemma~\ref{lem:return-labels-letter} gives an eligible mark in Corollary~\ref{cor:chart-frames-minimal-mark}, with a common size bound $d=O_A(w)$ and no prescribed columns. For $u>0$ the small fraction condition permits $2d+3\Le\dim W$. Use the two fixed spaces of the largest stabilizer given by that corollary. They transform equivariantly. For $u=0$ there is nothing to prescribe.

Sum the corresponding subspaces for all letters, separately for each sign. Any scalar off a full completion fixes every letter, so all of its lifts fix the ordered list as a whole. For a later restriction use that a supported element fixes a vector or covector exactly when it fixes its projection. The two projected spans complete at cost bounded by the sum of their dimensions.

For $u$ bounded by an earlier installed list length the small-fraction requirement holds by Lemma~\ref{lem:return-sizes-margins} and $\dim W\Ge D_{\mathrm{in}}$. The bound here counts the list at its one complete prescription. It gives no fixation of a moving attachment at which the list is read.
\end{proof}

For instance, when $q$ is fixed we have $w=O_A(\sqrt x)$. A word of length $u$ uses two spaces of total dimension $O_A(u\sqrt x)$ no matter how many times the word occurs at the same prescribed attachment. The spaces for a second word can be included by taking sums.
\fi

\section{A common lift of disjoint cycles}\label{sec:return-lift}
\ifoutline\else

Suppose we have bounded the character supports of a group of cycles on a sequence of subquotients. On each of them we may have worked with a different subgroup above the prime block. In order to combine the bounds we have to make two choices consistent.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For one subgroup and an invariant flag we want a single lift of all the cycles that works on every layer.
\item We want to transfer a bound from a preferred subgroup to the one acting on the equations.
\end{enumerate}
The first choice uses the image on the module paired with a fixed prime-block coordinate. We keep this coordinate throughout. For the second we follow \citet[Appendix~N.9]{HJSub26}.

\begin{definition}\label{def:return-lift-width}
Use finite groups and finite-dimensional modules. Fix surjections
\begin{equation*}
    X\xrightarrow{\ \kappa\ }S_0\xrightarrow{\ \pi\ } S=\SL_h(p),
    \qquad h\Ge8 ,
\end{equation*}
where $p$ is prime and $\ker\pi$ is a $p$-group. Let $X$ act on $V$ in characteristic $p$ by $\rho_V$. For a subgroup $Y$ covering $S_0$, the \emph{paired image} is
\begin{equation*}
    \{(\kappa(y),\rho_V(y)):y\in Y\}
       \ \Le\ S_0\times\GL(V).
\end{equation*}
It maps to $S$ by $\pi$ on the first coordinate. An element acts trivially in this image exactly when it has identity $S_0$-coordinate and acts trivially on $V$.

Fix $m$ disjoint coordinate cycles in $S$ of length $r=3$ or $5$, where $r\ne p$. They have determinant one and generate a group $E\cong C_r^m$. A \emph{simultaneous lift} in the paired image is a subgroup mapping isomorphically onto $E$. Use $e_i$ for the unique elements of this subgroup above the specified generators.

For an integer $b\Ge0$ say that $Y$ has \emph{width at most $b$ with $p$-kernel} on $V$ if the paired image has $p$-group kernel over $S$ and, for a simultaneous lift of $E$, every character occurring on $V$ is nontrivial on at most $b$ of the $e_i$. We count this support over the algebraic closure. Since $r\ne p$, simultaneous diagonalization gives the equivalent test
\begin{equation*}
    (e_{i_1}-1)\cdots(e_{i_{b+1}}-1)V=0
    \quad\text{for all distinct }i_1,\ldots,i_{b+1},
\end{equation*}
under the same kernel condition. The test is vacuous for $b\Ge m$. On the zero module the paired image is $S_0$ and the width is zero.
\end{definition}

\begin{lemma}\label{lem:return-lift-flags}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item With the paired $p$-kernel condition, a Sylow $r$-subgroup of the preimage of $E$ in $Y$ maps to a simultaneous lift in the paired image. All simultaneous lifts there are conjugate by the paired kernel over $S$.
\item Width with $p$-kernel passes to invariant subquotients, duals and restrictions still covering the prescribed $S_0$. On a $Y$-invariant flag, if every layer has width at most $b$ with $p$-kernel, so does the original module. The maximum of the bounds suffices.
\item If an additional coordinate of $Y$ covers $S$ with $p$-group kernel and the same scalar map, adding it to the pair preserves these bounds. So does replacing $S_0$ by this coordinate.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Lifting.} A surjection takes a Sylow subgroup onto a Sylow subgroup. In the paired image, the preimage of $E$ has order $|E|$ times a power of $p$. Its Sylow $r$-subgroups therefore have order $|E|$ and project isomorphically to $E$. Given a conjugator $g$ within this preimage, take $e$ in the source Sylow subgroup with the same scalar. Then $ge^{-1}$ lies in the kernel and effects the same conjugacy of subgroups. This conjugacy respects each generator over $E$. Representatives chosen upstairs in $Y$ may still have nontrivial powers and commutators in the kernel invisible to the pair.

\textup{(2)}\enspace \emph{Flags.} Restriction of a representation to an invariant subquotient takes the paired image to a quotient over $S_0$. Duality inverts characters without changing supports. An actual restriction of the group takes the paired image to a subgroup and part 1 applies.

For a flag $0=V_0<\cdots<V_d=V$, map the paired image on $V$ to the simultaneous image on the layers $V_i/V_{i-1}$ with the same $S_0$-coordinate. The latter kernel over $S$ embeds into a product of $p$-groups. The kernel of the map between these images is unipotent on $V$, since its elements act trivially on the layers. Each has $p$-power order by the binomial formula, so the kernel between the images is a $p$-group by Cauchy's theorem. Thus the paired kernel on $V$ is also a $p$-group.

A simultaneous lift in the paired image on $V$ now acts on every layer through a simultaneous lift there. The character projection for $\chi$ on this one lift $\widetilde E$ is
\begin{equation*}
    \frac{1}{|E|}\sum_{u\in\widetilde E}\chi(u)^{-1}u_V,
\end{equation*}
where $u_V$ denotes the matrix coordinate of $u$. This projection preserves the flag. A nonzero character space gives a nonzero space on at least one layer by taking the first $V_i$ it meets nontrivially. This proves the maximum bound.

\textup{(3)}\enspace \emph{Additional coordinate.} The kernel in the simultaneous image embeds in the product of the two kernels, and its lifted $E$ projects isomorphically to a lift in each image. Then project away the old coordinate if desired.
\end{proof}

The following example for just the cycle group explains why the lift is simultaneous. The issue already occurs for a two-step flag.

\begin{remark}\label{rem:return-lift-joint}
Even if separately chosen lifts have the right orders, their difference product can change. Over $\F_2$ let $A$ be the companion matrix of $t^2+t+1$. Use the group of upper block triangular matrices with two diagonal blocks in $\langle A\rangle$ and arbitrary upper block. Its quotient on the diagonal is $C_3^2$ with a $2$-group kernel. The two layers of the natural module have width one on the diagonal generators. Consider
\begin{equation*}
    g_1=\begin{pmatrix}A&I\\0&I\end{pmatrix},
    \qquad
    g_2=\begin{pmatrix}I&0\\0&A\end{pmatrix}.
\end{equation*}
Both have order three, since $I+A+A^2=0$. They fail to commute and
\begin{equation*}
    (g_1-I)(g_2-I)=\begin{pmatrix}0&A-I\\0&0\end{pmatrix}.
\end{equation*}
On the commuting diagonal lifts the product is zero, as on every simultaneous lift by conjugacy.
\end{remark}
\fi

\section{The action on the isotypic summands}\label{sec:groups-comparison}
\ifoutline\else

We now fix the preferred lift $L$. The difficulty is that another lift need not preserve a flag chosen for $L$. We shall pass to a flag for the whole group $X$. On a simple layer of this flag we first show that $L$ fixes each isotypic summand of any normal subgroup in the kernel over $S_0$.

\begin{definition}\label{def:return-lift-comparison}
In Definition~\ref{def:return-lift-width} write $T=\ker\kappa$ and $S_*=\PSL_h(p)$. Assume $T$ has no $S_*$ section. Fix a minimal lift $L\Le X$ over $S$ mapping onto $S_0$. On $V$ assume $L$ has width at most $b$ with $p$-kernel.

We have $X=TL$ even if $T\cap L$ is nontrivial. Put $n=\dim V$. Require
\begin{equation}\label{eq:lift-margins}
    m>12b,\qquad \binom h2\log p>4\log(2+n).
\end{equation}
In applications $S_0$ is minimal over $S$, so a minimal lift onto $S_0$ is minimal over $S$. The conditions hold for $\log(2+n)=O_A(k)$, $m=\Omega(h)$ and $b\Le k^{1/10}$ at a heavy prime entrance by Lemma~\ref{lem:return-sizes-margins}.
\end{definition}

To count the generators moving an isotypic summand, start with a common eigenvector of the subgroup stabilizing it. Each extension of this eigencharacter occurs on the given module. Thus we can count on the module itself. The argument in \citet[Appendix~N.9]{HJSub26} counts on the space of endomorphisms, where a character can involve twice as many generators.

\begin{lemma}\label{lem:return-lift-isotypes}
In Definition~\ref{def:return-lift-comparison}, take an absolute simple $X$-constituent $W$ of $V$ and $N\triangleleft X$ contained in $T$. Then $W|_N$ is semisimple and $L$ preserves each isotypic summand.
\end{lemma}

\begin{proof}
The sum of all simple $N$-submodules is nonzero and $X$-invariant, hence all of $W$. The nonzero isotypic summands are permuted by $X$. Fix one of them, $D$.

\textup{(1)}\enspace \emph{Generators moving one summand.} Let $E'$ be the simultaneous lift in the paired image of $L$ on $W$. It acts on the summands by its matrix coordinate. Its characters on $W$ have support at most $b$ by Lemma~\ref{lem:return-lift-flags}. Let $B$ be the stabilizer of $D$ in $E'$ and take a nonzero $B$-eigenvector $v\in D$ of character $\lambda$. Take an extension $\chi$ of $\lambda$ to $E'$. Such extensions exist by extending a basis of the elementary abelian group. Put
\begin{equation*}
    w_\chi=\sum_{tB\in E'/B}\chi(t)^{-1}t v.
\end{equation*}
Changing $t$ to $t b_0$ with $b_0\in B$ leaves its term unchanged since $b_0v=\chi(b_0)v$. The terms lie in distinct summands, so $w_\chi\ne0$. Multiplication by any $a\in E'$ permutes the cosets and gives $a w_\chi=\chi(a)w_\chi$. If $d_D$ generators move $D$, the expected support of a uniform extension satisfies
\begin{equation*}
    (1-1/r)d_D\Le b.
\end{equation*}
Indeed each generator outside $B$ takes every $r$-th root equally often. Thus $d_D\Le 3b/2$, also for every conjugated lift with the conjugated generators.

\textup{(2)}\enspace \emph{From cycles to transvections.} Let $U$ be the image in $S$ of the stabilizer $L_D$. Choose a uniform conjugator in $L$ and a uniform generator. Its scalar is uniform in the conjugacy class of one cycle, since the cycles are conjugate in $S$ by basis permutations adjusted in determinant on a spare axis. Preservation of the summand implies membership of this scalar in $U$. Thus at most a fraction $3b/(2m)$ of the class lies outside $U$. The same bound holds on the inverse class since $U$ is a subgroup.

Let $c$ be one cycle and take a nonzero linear form $\lambda$ supported off its axes and a basis vector $v$ on that cycle. Then
\begin{equation*}
    c(1+v\lambda)c^{-1}(1-v\lambda)
                 =1+(cv-v)\lambda.
\end{equation*}
This is a transvection, written as a product of a cycle and a conjugate of its inverse. All transvections are conjugate in $S$ by a change of basis with determinant adjusted on an unused axis. Conjugating this formula uniformly and using a union bound shows that at most $3b/m$ of them are outside $U$.

\textup{(3)}\enspace \emph{All directions.} For each nonzero vector $a$ consider
\begin{equation*}
    B_a=\{1+a\mu:\mu(a)=0\}.
\end{equation*}
A nonidentity transvection occurs in exactly $p-1$ of these indexed groups, once for each generator of its image line after subtracting the identity. Each $B_a$ has size $p^{h-1}$ and contains the identity of $U$. Averaged over nonzero $a$, the fraction $|B_a\setminus U|/|B_a|$ is $1-p^{1-h}$ times the fraction of transvections outside $U$, hence at most $3b/m$. When $B_a\not\Le U$, its missing fraction is at least $1-1/p$. Hence
\begin{equation*}
    \Pr_{a\ne0}(B_a\not\Le U)\Le\frac{3b}{m(1-1/p)}<\frac12.
\end{equation*}
The last inequality uses $m>12b$ in \eqref{eq:lift-margins}. The vectors with $B_a\Le U$ span the space, since a hyperplane contains fewer than half of the nonzero vectors. Choose a basis among them. Then $U$ contains all elementary transvections in these coordinates and equals $S$. Minimality implies $L_D=L$.
\end{proof}
\fi

\section{Changing the lift on the same module}\label{sec:groups-centralization}
\ifoutline\else

We have ruled out permutations of the isotypic summands. An action within one summand can still conjugate the image of the normal subgroup. To study that action we take one minimal normal section at a time. In both the elementary and nonabelian cases we compare the $p$-parts of the orders. For a permutation of $s$ simple factors it will suffice to count the $p$-part of $s!$.

\begin{lemma}\label{lem:return-lift-centralization}
Under the hypotheses of Definition~\ref{def:return-lift-comparison}, on every absolute simple $X$-constituent $W$ of $V$, the images of $L$ and $T$ commute.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Reduce to a central extension of a minimal normal subgroup.} Replace $X$ by its paired image on $(S_0,W)$ and use the same letters for the images. Then $T$ acts faithfully on $W$, and minimality of $L$ over $S$ persists by taking preimages. Lemma~\ref{lem:return-lift-isotypes} applies in this image by inflating its normal subgroups.

We have $X=TL$. Choose a maximal $X$-normal $Z\Le T$ centralized by $L$. Suppose $Z<T$ and take $N/Z$ minimal nontrivial $X/Z$-normal inside $T/Z$. We prove that $L$ centralizes $N$, a contradiction. Put
\begin{equation*}
    D=\langle t[l,a]t^{-1}:t\in T,\ l\in L,\ a\in N\rangle,
    \qquad [l,a]=lal^{-1}a^{-1}.
\end{equation*}
By construction $T$ normalizes $D$, and so does $L$ since $T,N$ are normal. Hence $D$ is normal in $X$. Both $l$ and $al^{-1}a^{-1}$ centralize $Z$ since $Z$ is normal. So do all $T$-conjugates of their product, giving $[D,Z]=1$.

If $[L,N]\Le Z$, then for fixed $a\in N$ the commutators $[l,a]$ lie in the center of $Z$. The map $l\mapsto[l,a]$ is then a homomorphism because $L$ centralizes $Z$ and these commutators commute. It is trivial by perfection of $L$ from Lemma~\ref{lem:return-sizes-minimal}, contrary to maximality of $Z$. Hence $DZ/Z$ is a nontrivial normal subgroup inside $N/Z$, giving $DZ=N$ and
\begin{equation*}
    D/(D\cap Z)\cong N/Z,\qquad D\cap Z\Le Z(D).
\end{equation*}
The group $N/Z$ is elementary abelian or a product of isomorphic nonabelian simple groups. To see this, take a minimal normal subgroup of $N/Z$. Its distinct $X/Z$-conjugates commute pairwise by minimality and generate $N/Z$. Take a maximal direct product from them. A remaining conjugate intersects this product trivially or is contained in it by minimality. This proves the direct product description, and a normal subgroup of one direct factor is normal in the product, proving simplicity of each factor.

\textup{(2)}\enspace \emph{Pass to one irreducible image.} Over the algebraic closure take a simple $D$-summand $Y$ of $W$ and let $D_1$ be the image of $D$ in $\GL(Y)$. By Lemma~\ref{lem:return-lift-isotypes}, $lY$ is equivalent to $Y$ for each $l\in L$. In particular the kernels on $Y$ and $lY$ are equal. They are also conjugate by $l$, so the kernel on $Y$ is $L$-invariant.

The resulting automorphism of $D_1$ is implemented by a linear isomorphism of $Y$. Compose $l:Y\to lY$ with a $D$-isomorphism back to $Y$.

Schur's lemma makes $Z(D_1)$ scalar, hence fixed pointwise. As $D\cap Z$ has central image, $J=D_1/Z(D_1)$ is a quotient of $N/Z$. We show that $L$ acts trivially on $J$, which is immediate if $J=1$.

\textup{(3)}\enspace \emph{Elementary quotient.} If $J$ is elementary abelian of prime $\ell$, the commutator of representatives is a nondegenerate alternating pairing into scalar $\ell$-th roots of unity. It is bilinear because the commutators are central, and its radical is zero by definition of $J$. For $\ell=p$ this forces $J=1$. Otherwise, one matrix representing each element of $J$ gives eigenvectors for conjugation by $J$, with distinct characters by nondegeneracy. Thus
\begin{equation*}
    |J|\Le(\dim Y)^2,\qquad
    \dim_{\F_\ell}J\Le 2\log_\ell n.
\end{equation*}
By Lemma~\ref{lem:return-sizes-valuation}, $\ell_p(\Aut(J))\Le4\log n<\ell_p(S_*)$. A nontrivial action of $L$ would have an $S_*$ section by Lemma~\ref{lem:return-sizes-minimal}, which is impossible.

\textup{(4)}\enspace \emph{Nonabelian quotient.} In the nonabelian case $J=Q^s$ with $Q$ nonabelian simple, since a normal subgroup of a product of nonabelian simple groups is a product of factors. In fact a nontrivial projection of a normal subgroup to one factor gives the entire factor by commutators with it. In $D_1$ take the stable derived groups of the preimages of the $s$ factors. Each covers its factor. They commute because their commutators are central and each is perfect. Together with the center they generate $D_1$.

The simple module $Y$ is therefore a tensor product of simple modules for these groups and a scalar factor. Indeed pull back to their direct product. Restriction to the first factor is semisimple by the socle argument, with just one isotype since all other factors commute with it. Evaluation identifies the module with the tensor of that simple type and its multiplicity space, on which the remaining factors act irreducibly. Repeat. Every perfect factor acts nontrivially by the definition of $D_1$, so each such dimension is at least two. Therefore $s\Le\log n$.

The factors of $J$ are its minimal normal subgroups, so $L$ permutes them. Its permutation action is trivial since any nontrivial image would have an $S_*$ section, whereas
\begin{equation*}
    \ell_p(\Sym(s))\Le s\frac{\log p}{p-1}\Le s\Le\log n<\ell_p(S_*).
\end{equation*}
On each factor the outer image is solvable by Lemma~\ref{lem:basics-classical-outer}, hence trivial by perfection. The remaining image in $Q$ cannot have $S_*$ as a section, since $Q$ is a section of $T$. This again forces triviality.

\textup{(5)}\enspace \emph{Restore the center.} Automorphisms of $D_1$ inducing identity on $J$ and on the center $Z(D_1)$ inject into the abelian group $\Hom(J,Z(D_1))$ by the differences $g\mapsto\sigma(g)g^{-1}$. In fact $\sigma(g)g^{-1}$ lies in the center, is multiplicative in $g$ and is unchanged on multiplying $g$ by a central element. The differences multiply under composition since each automorphism fixes the center pointwise. The image of the perfect $L$ in this abelian group is trivial. Hence $L$ centralizes $D_1$.

This holds on every isotype, so $[L,D]$ acts trivially on $W$. By faithfulness on $T$, $L$ centralizes $D$ and thus $N=DZ$. This contradiction proves $Z=T$.
\end{proof}

All that remains is to relate the paired images on the successive simple layers. The two lifts need not agree on the original module. We can allow an extra unipotent kernel when we pass from the layers back to that module.

\begin{proposition}\label{thm:return-lift-change}
Under the hypotheses of Definition~\ref{def:return-lift-comparison}, let $Y\Le X$ map onto $S_0$ and have no nontrivial quotient isomorphic to a section of $T$. Then $Y$ has width at most $b$ with $p$-kernel on $V$ and on each of its invariant subquotients. In particular this holds for any other minimal lift over $S$ mapping onto $S_0$.
\end{proposition}

\begin{proof}
Over the algebraic closure take an $X$-composition series of $V$ with layers $W_i$. Use the joint map
\begin{equation*}
    \psi:X\longrightarrow S_0\times\prod_i\GL(W_i),
\end{equation*}
with first coordinate $\kappa$ and remaining coordinates the layer actions. By Lemma~\ref{lem:return-lift-centralization}, $\psi(T)$ commutes with $\psi(L)$. Since $X=TL$, the subgroup $\psi(L)$ is normal in $\psi(X)$ and $\psi(X)/\psi(L)$ is an image of $T$. The image of $Y$ in $\psi(X)/\psi(L)$ is both a quotient of $Y$ and a section of $T$. By hypothesis it is trivial. Thus $\psi(Y)\Le\psi(L)$ on \emph{all layers together}, with the same $S_0$-coordinate.

The paired image $\psi(L)$ on the direct sum of the layers has $p$-kernel and width at most $b$ by Lemma~\ref{lem:return-lift-flags}. Its subgroup $\psi(Y)$ still covers $S_0$ and has the same bounds. Apply Lemma~\ref{lem:return-lift-flags} to this flag for $Y$ and then to its invariant subquotients. Scalar extension leaves the paired kernel unchanged. Finally every nontrivial quotient of another minimal lift has $S_*$ as a section by Lemma~\ref{lem:return-sizes-minimal}, so cannot be a section of $T$.
\end{proof}

The proposition concerns subgroups of a common $X$. To use it for a later comparison we must place that comparison and the earlier equations over the same prime cover $S_0$. In the next chapter we do so for both the original field calculation and the one with an additional marked position. We will specify which actions survive when we pass to an orbit of the vertical group.
\fi
\space%
\fi

\ifnum\LastChapter>54
\chapter{Two actions of a field group}\label{ch:measurements}
\ifoutline\else
A field group is chosen at the comparison where a bound on width is needed. A displacement on which we must prove that bound can have been recorded at an earlier comparison. Even when the group at the new comparison projects to the old one, the image of its kernel can be a proper subgroup of the kernel used in defining the displacement space.

We shall take two steps, following \citet[Appendices~N.5--7, O.1 and~O.4--5]{HJSub26}. First we project a pair of lifts, one inside the other, to the old compact quotient. We then take \emph{all} old maps over their images. The two lifts of Chapter~\ref{ch:groups} can now be compared inside a common group.

Second, in the full old group we shall remove a subgroup of order prime to $p$. To do this we will change the positions to orbits, the coefficients to invariant coefficients and the corrections to maps commuting with the removed subgroup. We must determine which original equations these operations give. We will also have to read a whole local map at an original operand, even though only the orbit of that operand is present in the new action.
\fi

\section{Corrections at a prescribed motion}\label{sec:return-system}
\ifoutline\else

Recall the entrance of Definition~\ref{def:literal-field-entrance}. We spell out which groups occur there. The distinction between fixing the top and fixing the shared motion is important. We shall select a Sylow subgroup in the first kernel and read a translation in its intersection with the second.

\begin{definition}\label{def:return-system-side}
Fix one homogeneous side of a pure translation comparison. Let $\Gamma$ be its true group and $\Gamma^\circ$ its literal envelope as in Definition~\ref{def:interfaces-model-system}. They have the same attained top image in $C_{\mathrm{in}}\times L_{\mathrm{top}}$. Write $C$ for the attained projection to the original compact coordinate $C_{\mathrm{in}}$. We write $\sigma$ for the shared motion and reserve $h$ for the rank of a field block.

The top map $\nu$ factors through $\sigma$. At top identity we have the groups $T,V$ below. At identity of the whole shared motion we have $B,A_0$, respectively. Thus
\begin{equation*}
    T=\ker(\nu|_{\Gamma^\circ}),\quad V=\ker(\nu|_\Gamma),\quad B=\ker(\sigma|_{\Gamma^\circ}),
    \quad A_0=\ker(\sigma|_\Gamma)=B\cap V.
\end{equation*}
Write $\cM=\bigoplus_{i\in I}\cM_i$ for the original direct sum of coefficient spaces over $\F_p$. Retain its genuine affine action $(m,d)$, including the permutations of positions in $m$. In a translation comparison $B$ acts trivially on the positions and $m(B)=1$. Put
\begin{equation}\label{eq:old-annihilators}
    U=d(B),\qquad D'=U^\perp,\qquad D=d(A_0)^\perp.
\end{equation}
All annihilators here are in the ordinary linear dual, identified with the additive character dual by a nonzero character of $\F_p$. For $E\Le\cM^*$ write $E[Y]$ for the subspace of rows vanishing outside $Y\subseteq I$.

If a true map $g$ realizes the specified motion, its lifts with that motion in the two groups are $Bg$ and $A_0g$. Their respective displacements range over
\begin{equation*}
    d(g)+U,\qquad d(g)+d(A_0).
\end{equation*}
Indeed $d(bg)=d(b)+d(g)$ for $b\in B$. Thus $D'\Le D$ gives the equations common to both correction problems. The additional equations for correcting by true maps are represented by $D/D'$ once those in $D'$ hold.

In the compact projection $C$ take the residual part $R=R_p$, its $p$-core $Z=O_p(R)$ and the quotient $Q=R/Z$ of Definition~\ref{def:return-sizes-residual}. In the original envelope put
\begin{equation*}
    \cR=\nu^{-1}(R\times1),\qquad
    T^+=\nu^{-1}(Z\times1),\qquad
    \pi_b:\cR\longrightarrow Q,\qquad
    \Lambda=I/T^+.
\end{equation*}
The map $\pi_b$ sends $g$ with $\nu(g)=(r,1)$ to $rZ$. For the true group take the same map on the intersections of these preimages with $\Gamma$. The set $\Lambda$ consists of the $T^+$-orbits on $I$. For $R\ne1$ the alternatives of Lemma~\ref{lem:literal-field-detector} are the \emph{moving case} when $Q$ acts nontrivially on $\Lambda$ and the \emph{stationary case} when $Q$ fixes every class. In the latter case individual positions within a class can still move.
\end{definition}

Consider the homogeneous example with $\cM=\F_p^2$ and displacements $(a,b)$ given by all translations. Take the second coordinate $b$ as the shared motion and the top trivial. Impose $a=b$ on the true group. Here $U$ is the first axis, $D'$ the second dual axis and $D$ the whole dual space. At a prescribed motion $b$ the second displacement is the same for every lift, whereas only the true lifts have first displacement $b$. In the general case we need the projection of the \emph{joint} displacement, including after a restriction at a specified position.

\begin{lemma}\label{lem:return-system-public}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item $\pi_b$ is surjective with kernel $T^+$. The groups $\cR,T^+$ are normal in $\Gamma^\circ$ and $T^+/T$ is a $p$-group. The same assertions hold on $\Gamma$ with the corresponding intersections and with $V$ in place of $T$.
\item In \eqref{eq:old-annihilators} the space $U$ is invariant under the linear action $m(\Gamma^\circ)$. The spaces $D'$ and $D$ are invariant under the dual actions of $m(\Gamma^\circ)$ and $m(\Gamma)$, respectively. For $Y\subseteq I$, the annihilator of $\operatorname{pr}_Y U$, extended by zero outside $Y$, is exactly $D'[Y]$.
\item In the representation with earlier private witnesses exposed, one obtains the same joint public images for these preimages, kernels, and the stabilizers of specified original readings. One can use this representation to prove statements about the spaces in part 2. The prescribed domain of an older affine point condition must still be retained.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Top.} By Lemma~\ref{lem:literal-field-detector}, the joint top contains $R\times1$ for both $\Gamma^\circ$ and $\Gamma$. The two preimages are normal since $R,Z$ are characteristic in $C$. Thus $\pi_b$ induces $\cR/T^+\cong Q$, and $\nu$ induces $T^+/T\cong Z$. The same maps on the true intersections give the corresponding isomorphisms.

\textup{(2)}\enspace \emph{Linear images.} The affine law gives
\begin{equation*}
    d(gbg^{-1})=m(g)d(b)\qquad (b\in B,\ g\in\Gamma^\circ),
\end{equation*}
since $m(b)=1$. The map $d|_B$ is a homomorphism, so $U$ is a subspace. Apply the same formula on $A_0$ for $g\in\Gamma$. Dualize, and use $(\operatorname{pr}_Y^*\varphi)(u)=\varphi(\operatorname{pr}_Y u)$ for the support identity.

\textup{(3)}\enspace \emph{Public data.} By Proposition~\ref{prop:literal-field-representation}, the joint image includes $\nu,\sigma$, all active positions, their true indicated paths and local maps, and the pair $(m,d)$. It is unchanged for the envelope and, separately, for the true reference.
The conditions selecting the subgroups in part 1, the shared identity and the indicated fixed readings all take inverse images of conditions on this one joint image. Thus their further projections are also unchanged. In particular the orbit of a second position after one such fixing condition is the same orbit. The argument makes no identification of the extra hidden choices in the two presentations.
\end{proof}
\fi

\section{The lifts of a later field group}\label{sec:measurements-later}
\ifoutline\else

In the notation of Lemma~\ref{lem:return-sizes-retained} we now pass from $C$ to $C_1$. For a new field block in $Q_{1,p}$, the question is how to act on the original positions in $I$. We will use the same compact element in both comparisons. The second component of each joint top needs a separate check.

\begin{definition}\label{def:return-system-later}
Allow either Definition~\ref{def:return-system-side} or the packet entrance of Definition~\ref{def:literal-field-entrance}. Both use the same definitions of $\nu,\Gamma^\circ,\Gamma,T,V,\cR,T^+$ and $\pi_b$. The packet case uses these groups here only for the top argument. The formulas with $d(B)$ in \eqref{eq:old-annihilators} will be used only in the pure translation case.

In an \emph{aligned test} the current group of allowed maps retains the original compact coordinate and access to the required earlier references. At a completed product take the preimage over its \emph{entire} recorded exterior. At a live affine condition take its group after the predecessors and before this new point condition. Take the full preimage of a restriction while the projections needed by the test are still present.

Let $C_1\Le C$ be the current compact projection and use the residual at the same cut. The current joint top contains $R_{1,p}\times1$, as it does for a medium second coordinate by part 4 of Lemma~\ref{lem:return-sizes-retained}. Choose a heavy defining-$p$ factor in $Q_{1,p}$ and nested field and prime blocks as in Definition~\ref{def:return-sizes-field}. On the compact coordinate take nested minimal lifts under $R_{1,p}\to Q_{1,p}$,
\begin{equation}\label{eq:compact-blocks}
    \widehat S_0\Le\widehat L_q\Le R_{1,p},\qquad
    \widehat L_q\twoheadrightarrow S_q,\qquad
    \widehat S_0\twoheadrightarrow S_p\Le S_q.
\end{equation}
Here $\widehat L_q$ is chosen first, then $\widehat S_0$ inside it. The current test is allowed to be the one at the original comparison.

The projection of a current map to an earlier reference keeps its actual compact value. The other earlier top readings satisfy the original stationary bound on sections, or are prescribed linear readings in a different characteristic at fixed parents. Read each on the kernel fixing its predecessors. For an affine step in characteristic $p$, the top and preceding data determine the linear part. At a prescribed child its image then fixes the displacement, as in Lemma~\ref{lem:literal-state-vertical}. This gives no extra independent whole-map coordinate.

The projections in this definition use the joint data of Proposition~\ref{prop:literal-field-representation}. In particular all the readings on an earlier reference use one projection to that reference. A later use of an earlier affine direction concerns its designated reference. A private copy indexed by a moving word need not be fixed by the current group. Its test stays in the transported family of copies.
\end{definition}

\begin{lemma}\label{lem:return-system-compatible}
Make an aligned later test using \eqref{eq:compact-blocks}. There is a genuine minimal field lift $F$ in the actual preserving group over $\widehat L_q\times1$ and a minimal prime lift $U_*$ over $\widehat S_0\times1$ inside $F$. Both can be chosen to normalize the same Sylow $p$-subgroup of a designated normal vertical group retained in the top kernel.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item They are minimal over $S_q,S_p$ respectively. In a compatible old reference with the same compact coordinate they project into the preimages of the pure components. In its $Q$ the respective images $L_q^0,S_0$ are minimal lifts of the \emph{same} $S_q,S_p$, with $p$-group kernels.
\item In the old original group the full preimage over $L_q^0$ maps onto $S_q$ with vertical kernel extended by $p$-groups. The corresponding preimage over $S_0$ has kernel over $S_0$ excluding $\PSL_h(p)$. This holds both for the envelope and the true reference. Here the preimage retains the entire old top with the second component at identity.
\item The current nested choice can be constructed on the actual supplied permutation covers in polynomial time in their explicit sizes and the supplied chart sizes. No recovery of a chosen earlier proof lift is required.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Choose the field first.} Work in the full preimage of $\widehat L_q\times1$ in the current preserving group. If the normal vertical group $N$ is retained, fix $\Pi\in\operatorname{Syl}_p(N)$. Each map sends $\Pi$ to another Sylow subgroup of $N$, so left correction by an element of $N$ puts it in the normalizer without changing its top. We therefore still have the entire prescribed top image.

Inside this normalizer, or the given preimage when no such choice is needed, take the first minimal lift $F$. Take the second lift $U_*$ in $F$ over $\widehat S_0\times1$. Suppressing the identity top components, we obtain two chains of surjections, the second by restricting the first.
\begin{equation*}
    F\twoheadrightarrow \widehat L_q \twoheadrightarrow S_q,
    \qquad U_*\twoheadrightarrow \widehat S_0 \twoheadrightarrow S_p.
\end{equation*}
A subgroup covering the last group in either chain already covers the middle group by its minimality. The first group is therefore minimal over the last one.

Under an earlier retained projection the whole compact value is unchanged. By Lemma~\ref{lem:return-sizes-retained}, $R_{1,p}$ lies in the old $R_p$ and the old $p$-core intersects it only inside $Z_{1,p}$. This last statement is made \emph{before} restricting to either block. It ensures that the maps to $S_q,S_p$ are still defined after projection to $Q$. Part 3 of Lemma~\ref{lem:return-sizes-retained} gives minimality and the two kernel assertions.

For the other earlier top coordinates first consider a stationary projection on this same $F$. The image of a nontrivial action would have the field simple section by Lemma~\ref{lem:return-sizes-minimal}, impossible at the stationary bound by Lemma~\ref{lem:return-sizes-margins}. At an original fixed parent use this test on each designated whole map after its predecessors have been fixed. In particular all the restrictions of $F$ used in this way have the \emph{same} domain $F$.
For the prescribed opposite-characteristic linear maps use Lemma~\ref{lem:return-sizes-valuation}. The same exclusions apply to any subgroup or image of these stationary actions. Since $U_*\Le F$, it inherits all the resulting identities. This uses no comparison of the prime block order with the stationary cutoff.

\textup{(2)}\enspace \emph{Separate original domains.} Take the \emph{full old} preimage $E_q=\pi_b^{-1}(L_q^0)$. It maps onto $L_q^0$ by part 1 of Lemma~\ref{lem:return-system-public}, which uses only the attained top and vertical bounds and applies to the packet entrance too. The kernel $N_q$ of $E_q\to S_q$ satisfies
\begin{equation*}
    T\Le T^+\Le N_q,\qquad
    T^+/T\cong Z,\qquad
    N_q/T^+\cong\ker(L_q^0\to S_q).
\end{equation*}
Both displayed quotients are $p$-groups. For the full preimage $E_p=\pi_b^{-1}(S_0)\Le E_q$ the kernel of $\pi_b$ is $T^+$, also an extension of $T$ by a $p$-group. The vertical bound in Lemma~\ref{lem:literal-state-vertical} and the prime margin in Lemma~\ref{lem:return-sizes-margins} exclude $\PSL_h(p)$ from these kernels.

In the true preimage the same proof starts with $V$. In either presentation the image of $F$ in the old preimage over $L_q^0$ can be proper. Keeping the whole preimage preserves every original map at top identity.

\textup{(3)}\enspace \emph{Actual computations.} After taking the pure preimages, use Proposition~\ref{thm:basics-groups-operations} for the Sylow normalizer if needed and Lemma~\ref{lem:basics-groups-minimal} for the successive minimal choices. Each minimalization uses its actual projection. In particular a normalizer in an earlier preimage can be chosen separately for a proof there. It is never imposed on the later group as an extra condition.
\end{proof}

Figure~\ref{fig:reference} shows why the subgroup in the old group must be specified by a preimage. We need both the projected current lift, to keep its prescribed action, and the whole kernel of $\pi_b$, to calculate the old equations. If $F$ maps to a subgroup $F^0$ of $E_q$, then $E_q=T^+ F^0$ since $\pi_b(F^0)=L_q^0$. The analogous identity holds over $S_0$. We will choose the lift used to prove width \emph{inside} the old group, separately from the one chosen in the current test.

\begin{figure}[htbp]
  \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
     both/.style={draw=Ink!27,fill=Ink!2,rounded corners=2pt,
                 minimum width=2.34cm,minimum height=1.33cm},
     onto/.style={gi arrow,-{Stealth[length=4.1pt,width=4pt] Stealth[length=4.1pt,width=4pt]}},
     edge note/.style={font=\footnotesize,inner sep=2.4pt,text=Ink}]
   \node[anchor=east] at (-1.4,3) {current test};
   \node[anchor=east] at (-1.4,0) {old groups};
   \node[both] (new) at (0,3) {$\begin{matrix}F\\ U_*\end{matrix}$};
   \node[both] (old) at (0,0) {$\begin{matrix}E_q\\ E_p\end{matrix}$};
   \node[both] (compact) at (4.57,3) {$\begin{matrix}\widehat L_q\\\widehat S_0\end{matrix}$};
   \node[both] (image) at (4.57,0) {$\begin{matrix}L_q^0\\S_0\end{matrix}$};
   \node[both,fill=Accent!5,draw=Accent!65] (field) at (9.02,1.5)
        {$\begin{matrix}S_q\\S_p\end{matrix}$};
   \draw[onto] (new)--node[edge note,above] {compact} (compact);
   \draw[onto] (old)--node[edge note,above] {$\pi_b$}node[edge note,below] {kernel $T^+$} (image);
   \draw[onto] (compact)--node[edge note,right] {modulo $Z$} (image);
   \draw[gi arrow,draw=Ink] (new)--node[edge note,right] {reference} (old);
   \draw[onto] (compact)--(field);
   \draw[onto] (image)--(field);
\end{tikzpicture}

  \caption{Two compatible projections. Within each box the lower group is a subgroup of the upper one. Double arrowheads denote surjections. The old groups shown are in the envelope. In the true group the kernel on the lower horizontal arrow is $T^+\cap\Gamma$.}
  \label{fig:reference}
\end{figure}
\fi

\section{Fixing the successive observations}\label{sec:return-measured}
\ifoutline\else

The two blocks in Figure~\ref{fig:reference} may now be used on one path. To fix the successive observations on that path we can test against the order of the field block, as in \citet[Appendix~O.1]{HJSub26}. The prime block can be much smaller. For instance the two log orders for equal ranks differ by a factor of order $f$ when $q=p^f$. We must show that the first test has put the observed image below the smaller bound before using the prime group.

A bare record here is a tuple of actual tagged operands before any tests on the values of whole maps there. We use each reading in the sense of Definition~\ref{def:interfaces-model-reading}. The value of a whole map is tested on the actual stabilizer of its role. In particular, a later step may require that a preceding map have value the identity before the later reading is even a homomorphism.

\begin{lemma}\label{lem:return-measured-restriction}
Take the full preimage over $L_q^0$ as in Lemma~\ref{lem:return-system-compatible}, possibly for the original factor itself. Use its map to $S_q$. We call the image of a map in $S_q$ its scalar and use the identity on all axes outside a supported block. One can work with the true group or the literal envelope.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At a fixed bare record, suppose the stabilizer covers a supported field scalar $S'$ of rank at least $h/2$. For part 1 start in the full preimage of $S'$ in this stabilizer. Impose successively the identity on any specified stationary whole maps, linear readings of characteristic different from $p$ of retained log degree, and stationary coefficient actions at the indicated roles.
Each is taken on the actual group left by its predecessors. The joint stabilizer still covers $S'$. The image on each reading, just before imposing its identity, is already the image on the kernel over $S'$ at that stage. A perfect lift in the bare stabilizer over $S'$ with solvable scalar kernel acts trivially on all those readings.
\item Take a perfect lift with solvable scalar kernel of the corresponding prime block inside the same bare stabilizer. It too acts trivially on the stated readings. More generally, the field test of part 1 may omit a further $O_A(M)$ axes, provided the remaining field support still contains a prime subblock of rank at least $h/2$ of the prime block being lifted. The conclusion is for the original perfect prime lift.
\item For a single current output $i$ a minimal field lift $L$ over $S_q$ has a subgroup $L_i$ fixing $i$ and acting trivially on $\cM_i$, minimal over the complementary scalar to a paired frame of rank $O_A(w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Successive kernels.} Let $J$ be the preimage of $S'$ in the bare stabilizer. Use $\varpi:J\to S'$ for the scalar map and $J_0=J$. After fixing the first $a$ readings, let $J_a$ be the group left and $\theta$ the next reading on this group. Use the coefficient actions at their actual fixed parents by Lemma~\ref{lem:literal-state-coefficients}.

The image of $\theta$ has no section isomorphic to $S'/Z(S')$. Indeed use the stationary cut for the stationary actions and Lemma~\ref{lem:return-sizes-valuation} for linear readings of different characteristic, with the exclusions of Lemma~\ref{lem:return-sizes-margins}. Starting from $\varpi(J_0)=S'$, part 2 of Lemma~\ref{lem:return-sizes-minimal} gives
\begin{equation}\label{eq:observed-kernel}
    J_{a+1}=\ker\theta,\qquad
    \varpi(J_{a+1})=S',\qquad
    \theta(J_a)=\theta(J_a\cap\ker\varpi).
\end{equation}
The last group is an image of a subgroup of the original top kernel extended by $p$-groups. Its sections therefore satisfy the smaller vertical cutoff by Lemma~\ref{lem:literal-state-vertical}.

A perfect lift in $J$ with solvable scalar kernel has the field simple section in every nontrivial quotient. Indeed a quotient by a normal subgroup with full scalar image is solvable and perfect, and a proper normal image in $S'$ is central. Thus the lift acts trivially on the first reading and successively on all others.

\textup{(2)}\enspace \emph{Finer test.} The vertical cutoff excludes the prime simple section at the stated rank by Lemma~\ref{lem:return-sizes-margins}. To realize a further omission, expand each omitted vector and form entrywise in a fixed prime basis of $\F_q$. Keeping all the resulting vectors and forms costs $O_A(fM)$ prime axes by Lemma~\ref{lem:chart-frames-completion}. For instance if $v=\sum_{j=1}^f e_jv_j$ with $(e_j)$ a basis of $\F_q$ over $\F_p$, then $g v=v$ for a prime matrix $g$ is equivalent to $gv_j=v_j$ for every $j$. The dual computation uses the contragredient action. Since $f\Le z$ and $M=O_A(x/\sqrt z)$, the loss is $O_A(x\sqrt z)=o(h)$.

Let $H_p$ be the given perfect prime lift. At each step use the observation homomorphism on the full bare stabilizer fixing the earlier readings. Its restriction to the field preimage is the $\theta$ of part 1. Let $S''$ be the remaining prime scalar and $K$ its full preimage in $H_p$. Assuming the earlier readings fixed on $H_p$, we have $K\Le J_a$. Thus by \eqref{eq:observed-kernel}, $\theta(K)$ satisfies the vertical bound of part 1.

By part 2 of Lemma~\ref{lem:return-sizes-minimal} the kernel on $K$ still covers $S''$. It has noncentral image in the original prime block, so it normally generates $H_p$ by part 3 of that lemma. The kernel of this reading on $H_p$ is normal and contains the kernel on $K$. Hence $H_p$ fixes this reading. Repeating on the successive kernels gives the conclusion, also when there was no additional omission. The argument compares the prime simple section with the vertical cutoff only.

\textup{(3)}\enspace \emph{One output.} Let $L_i^{\mathrm{pt}}$ denote the stabilizer of $i$ in $L$ and let $\varpi$ here denote the scalar map on $L$. By Lemma~\ref{lem:literal-field-rank},
\begin{equation*}
    \log[S_q:\varpi(L_i^{\mathrm{pt}})]\Le\log[L:L_i^{\mathrm{pt}}]
         =\log|L\cdot i|=O_A(k).
\end{equation*}
By Lemma~\ref{lem:basics-classical-support} the image contains the scalar off a frame of rank $O_A(k/(h\log q))$. This argument uses the index alone, so any $p'$-part in the kernel of $L$ causes no difficulty. Take $L_i$ minimal over this complementary scalar inside $L_i^{\mathrm{pt}}$.
Its kernel is nilpotent by Lemma~\ref{lem:return-sizes-minimal}. By part 1 the successive whole stationary maps controlling the current coefficient are fixed on this lift. In a scalar evaluation the address includes the indicated covector, so the linear and contragredient transports cancel in the pairing. In each case this gives trivial action on the current coefficient.
\end{proof}
\fi

\section{An action with a kernel of prime power order}\label{sec:measurements-plane}
\ifoutline\else

The full preimage $E_q$ of Figure~\ref{fig:reference} need not have a $p$-group kernel over $S_q$. Even a minimal lift can have a nontrivial part of its kernel of order prime to $p$. We will take invariants for this part. The name \emph{measurement} will refer to this choice of groups and the resulting observations of the old rows.

There are two choices to make. If the action on the classes $\Lambda$ is moving we work at one output $i$ at a time. We need its full coefficient space, which we preserve by making the choice \emph{after} fixing $i$. In the stationary case we shall use one choice on the entire family. We then need a larger group of motions of the positions, up to $T^+$, but still use the original kernel $T$ for corrections. In both cases these are actions used to prove the width bound. The comparison algorithm keeps its original allowed maps.

\begin{definition}\label{def:return-measured-plane}
Use the original envelope in Definition~\ref{def:return-system-side}, with the required private witnesses exposed by Lemma~\ref{lem:return-system-public}. Work inside
\begin{equation*}
    \pi_b^{-1}(L_q^0)\ \twoheadrightarrow\ L_q^0\ \twoheadrightarrow\ S_q.
\end{equation*}
For a later aligned test put its projected $L_q^0$ into this same preimage on the old comparison. The kernels $T,B,T^+$ still refer to the old comparison. In what follows $C$ denotes a centralizer of the Hall subgroup as in Definition~\ref{def:interfaces-hall-data}. The compact coordinate will always be named explicitly.

Make either of the following choices.
\begin{itemize}[leftmargin=1.8em]
\item \emph{Marked output.} Choose $\Pi\in\operatorname{Syl}_p(T)$ and a minimal lift $L$ of $S_q$ in the normalizer of $\Pi$. Put $R'$ equal to the Hall $p'$-subgroup of its scalar kernel. For the chosen $i$ take $L_i$ as in Lemma~\ref{lem:return-measured-restriction}, with scalar image $S$. Put
\begin{equation*}
    A=A_i=R'\cap L_i,\qquad C=C_\Pi(A),\qquad
    \widetilde G=C L_i.
\end{equation*}
\item \emph{Augmented position.} In the stationary case choose $\Pi^+\in\operatorname{Syl}_p(T^+)$ and put $\Pi=\Pi^+\cap T$. Take a minimal lift $L$ of $S=S_q$ in the normalizer of $\Pi^+$. Let $A$ be the Hall $p'$-subgroup of its scalar kernel and put
\begin{equation*}
    C^+=C_{\Pi^+}(A),\qquad C=C^+\cap T,\qquad
    \widetilde G=C^+ L.
\end{equation*}
\end{itemize}
Use the following maps, groups and spaces in both cases, writing $\pi$ for the induced scalar map.
\begin{equation}\label{eq:measured-data}
    \begin{gathered}
        \bar G=\widetilde G/A,\qquad \pi:\bar G\longrightarrow S,\qquad P=\ker\pi,\qquad K_0=C\cap B,\qquad C_j=C\cap K_j,\\
        \bar I=I/A,\qquad \cN=\cM^A,\qquad E=(d(K_0))^\perp\Le\cN^*.
    \end{gathered}
\end{equation}
First take the intersections with $B$ and the whole private kernels $K_j$ in the original envelope. As in Lemma~\ref{lem:interfaces-products-private}, $j$ designates a \emph{transport-closed collection} of attachments at an older completed comparison. Take this collection before choosing a particular selector. Include all permuted attachments together, with each coupled set of slots in its joint family. The private kernel fixes the entire exterior of the collection.

The positions in $\bar I$ are orbits. At $[i]\in\bar I$ use the space $\cN_{[i]}$ of invariant vectors supported on that orbit and its dual as row coefficient. Keep zero spaces. For a tuple of operands use its simultaneous $A$-orbit, including all required incidences. For example, if $A$ shifts two copies of $\Z/3\Z$ diagonally, the pairs $(0,0)$ and $(0,1)$ give different records even though their individual projections give the same two orbits.
\end{definition}

The invariants $\cN$ in \eqref{eq:measured-data} use only the linear transport $m$. Thus the translation part of the original action of $A$ does not enter $\cN$. The displacements of elements of $K_0$ define $E$.

\begin{lemma}\label{lem:return-measured-measure}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item In their respective cases both choices of Definition~\ref{def:return-measured-plane} exist. They give finite $p$-covers $\bar G\to S$ of rank $h-O_A(w)$, with $C=C_\Pi(A)$ embedded normally in $\bar G$ and contained in $P$. The normalizing representatives in $\widetilde G$ act on this $C$ by genuine conjugation and the action descends to $\bar G$.
\item One has $d(K_0)=U^A$. Evaluation at one representative gives $\cN_{[i]}\cong\cM_i^{A_i^{\mathrm{pt}}}$ for $A_i^{\mathrm{pt}}=\Stab_A(i)$. Restriction identifies $(\cM^*)^A$ with $\cN^*$, equivariantly for $\bar G$.
\item This identification takes $(D')^A$ to $E$. If $Y\subseteq I$ is $A$-invariant, it takes $D'[Y]^A$ to $E[Y/A]$. This holds on the whole invariant domain before any restriction.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Actual lifts.} Sylow conjugacy in $T$ or $T^+$ permits correction of each lift to the specified normalizer. Choose $L$ minimal there over $S_q$. Its image covers $L_q^0$ by minimality of $L_q^0$ over $S_q$. The kernel of $L\to S_q$ is nilpotent by Lemma~\ref{lem:return-sizes-minimal}. Its Hall $p'$-subgroup is characteristic in it, and lies in $T$ since the layers above $T$ in the scalar kernel are $p$-groups by Lemma~\ref{lem:return-system-compatible}.

In the marked case $L_i\Le L$ normalizes $\Pi$. Its own scalar kernel has Hall $p'$-subgroup $R'\cap L_i$. Indeed both parts of any element in a finite nilpotent group are powers of it, so the decomposition into $p$- and $p'$-parts passes to subgroups.

In the augmented case $\Pi=\Pi^+\cap T$ is Sylow in $T$ by normality of $T$ in $T^+$. The group $L$ normalizes both Sylow subgroups. Hence $C^+\cap T=C_\Pi(A)$.

In each case the chosen lift over $S$ normalizes $A$ and the indicated centralizers. Thus $A\triangleleft\widetilde G$. In $\widetilde G/A$ the kernel over $S$ is a product of the normal image of $C$ or $C^+$ with the image of the lift's scalar kernel. Both images are $p$-groups, since dividing by $A$ removes the entire Hall $p'$-part from the second. In the augmented case $C=C^+\cap T$ is normal in $C^+L$ since both factors normalize $C^+$ and $T$ is normal in the original envelope. In the marked case $C$ is already normal in $C L_i$. The embedding of $C$ follows from $C\cap A=1$, and $[C,A]=1$ gives independence of lifts in the conjugation action. The rank assertion is Lemma~\ref{lem:return-measured-restriction}.

\textup{(2)}\enspace \emph{Invariant values.} By Lemma~\ref{lem:interfaces-hall-centralize}, the full translation image of $\Pi\cap B$ is $U$ and its $A$-fixed image is attained on $C\cap B$. Hence $d(K_0)=U^A$. To recover a vector of $\cN_{[i]}$ from its value $v$ at $i$, put $m(a)v$ at $ai$ for every $a\in A$. This gives one well-defined vector precisely when $A_i^{\mathrm{pt}}$ fixes $v$. For the dual identification use
\begin{equation*}
    e_A=|A|^{-1}\sum_{a\in A}m(a).
\end{equation*}
This is a projection onto $\cN$ commuting with every normalizer action. The inverse to restriction on duals is $\lambda\mapsto\lambda e_A$. Both actions on invariants factor through $\bar G$ since $A$ fixes the invariant spaces pointwise.

\textup{(3)}\enspace \emph{Invariant rows.} Invariance of $U$ gives $e_A U=U^A$. Thus extension by $e_A$ kills all of $U$ precisely when the original functional kills $d(K_0)$. Both extension and restriction respect support on unions of $A$-orbits. This is also the dual of the identity $\operatorname{pr}_Y(U^A)=(\operatorname{pr}_Y U)^A$, since an invariant vector in the projection has an invariant lift by averaging.
\end{proof}

Let $p$ be odd and $A$ interchange the coordinates of $\F_p^2$. The restriction of the invariant row $(b,b)$ to the fixed line sends $(t,t)$ to $2bt$. A row $t\mapsto t$ on the fixed line therefore extends to $(1/2,1/2)$. The value on one representative labels the invariant vector, but dual restriction must account for the whole orbit.

In the marked choice the orbit of $i$ has just one member, and $A_i$ fixes $\cM_i$ pointwise by Lemma~\ref{lem:return-measured-restriction}. There is no loss on that coefficient. On another orbit the invariant space can be smaller, even zero.
\fi

\section{The rows to be generated}\label{sec:measurements-query}
\ifoutline\else

We can now state precisely the application of the row condition of Definition~\ref{def:flags-rows-row-condition}. We shall specify the allowance $a$ and a sufficient floor $D_0$ later. Throughout, the subscript in a bound $O_A$ refers to the original degree constants, independently of the Hall subgroup denoted by $A$.

\begin{definition}\label{def:return-measured-query}
Use the joint displacement image $d(K_0)$ on \emph{all} of $\cN$. Every initial position, including one already fixed by the group, is counted once at this initial layer. Its row space $E$ identifies with the whole $(D')^A$ by Lemma~\ref{lem:return-measured-measure}. A return from a smaller support still uses these same outputs.

We require the row condition with paired allowance $a$ and relative floor $D_0$, where
\begin{equation*}
    a\Ge1,\qquad D_{\mathrm{in}}\Le D_0\Le k^{3/4}.
\end{equation*}
For every paired block $W$ of the field scalar with $\dim W\Ge D_0$, take any subgroup $H'\Le\bar G$ with $\pi(H')=S(W)$. For any finite fixed index set of copies $J$ and any $H'$-transported family of subgroups $\cL_y\Le(\cN_y^*)^J$ put
\begin{equation*}
    E(J,\cL)= E^J\cap\bigoplus_{y\in\bar I} \cL_y.
\end{equation*}
We require $E(J,\cL)$ to be generated by terms in this intersection of the following kind. For each term there is \emph{one} perfect subgroup of $H'$ over the full complementary scalar off at most $a$ paired axes in $W$. It fixes separately every occupied position and its value in the term. The subgroup can depend on the term.

This requirement also applies after transported positionwise homomorphisms or output support restrictions, as in Lemma~\ref{lem:flags-rows-derived}. For instance imposing zero off an invariant subset of $\bar I$ still uses the whole original displacement image in defining $E$. The comparison algorithm need not search for the generating terms.
\end{definition}

The intersection in this definition is taken \emph{before} decomposing a row. For example, two copies of a coefficient at $y$ may be required to agree. Separate decompositions of the two copies would then give no reason for the summands to obey this agreement. The fixed set $J$ permits the use of such a test even when the group permutes the positions $y$.
\fi

\section{Whole maps on a representative}\label{sec:measurements-tower}
\ifoutline\else

An invariant coefficient at $[i]$ is a vector on the entire orbit. For the proof we may have to calculate with the particular point $i$, using a list of maps there. A priori a lift of a map fixing $[i]$ can send $i$ to any other member of $[i]$. In the next lemma we fix one representative of all the operands simultaneously. We can choose a single subgroup of the original group, before taking any of the whole-map readings, which will preserve each of the readings to which the exclusion applies.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:return-measured-tower}
Let $r=[t]$ be one simultaneous orbit of a bare record under $A$. The representative $t$ identifies the actual occupied path and all bare tags required for the readings below. Suppose the scalar image of $\bar G_r$ contains the pointwise stabilizer $T(U_+,U_-)$ of a mark of ordinary size $O_A(M)$. The middle field group is the special linear group of Lemma~\ref{lem:chart-frames-structure} for this stabilizer. Use
\begin{equation}\label{eq:record-terminal}
    D_r=(\bar G_r\cap\pi^{-1}T(U_+,U_-))^\infty.
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item One can choose a perfect subgroup $J_*$ of the genuine stabilizer of $t$ in $\widetilde G$, determined by $t$ and $D_r$, which maps onto $D_r$ and contains the actual representatives in $C$ of $C\cap D_r$. The same $J_*$ works for all the following readings. Every whole-map reading at $t$ whose fixed-role action lacks the middle field simple section is fixed by $J_*$. This holds successively for any ordered list of such readings, using each original homomorphism only after fixing its required predecessors. The quotient action on an invariant coefficient or on an induced orbit alphabet is then trivial on $D_r$ when determined by these readings and the bare fixation.
\item The assertion applies to the fixed-parent stationary readings, to the linear readings in different characteristic, and to the low part of the original entrance top when needed. On actual $C\cap D_r$ it also gives identity of the older designated higher maps built from the compact coordinate and these readings, with the stipulated affine readings and occupied children included. For an affine linear ambiguity in the \emph{current} characteristic one uses its original top and the small normal ambiguity group at the fixed parent.
\item A later perfect terminal in this chart acting over a supported scalar, fixing $r$ and the projections of the two signed marks, inherits these conclusions for the same readings. The qualifying marks can be chosen equivariantly. For $c,c'\in C$ in the same coset $c(C\cap D_r)$, all the indicated readings at the original tagged source agree.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Work before the Hall quotient.} By Lemma~\ref{lem:chart-frames-structure} the pointwise stabilizer maps onto a middle special linear group with $p$-group kernel. The middle rank is at least $h/2$ by Lemma~\ref{lem:return-sizes-margins}. By Lemma~\ref{lem:return-measured-measure} and passage to the derived terminal, $D_r$ in \eqref{eq:record-terminal} maps onto this middle group with a $p$-group kernel. Thus every nontrivial quotient of $D_r$ has the middle projective simple section, by the perfect quotient argument in Lemma~\ref{lem:return-measured-restriction}.

For the stabilizer $J_0$ of the \emph{joint} representative $t$ in the preimage of $D_r$ in $\widetilde G$ we get the exact sequence
\begin{equation*}
    1\longrightarrow A_t\longrightarrow J_0
                 \xrightarrow{\ \psi\ }D_r\longrightarrow1.
\end{equation*}
Indeed, a lift $g$ of an element of $D_r$ satisfies $gt=at$ for some $a\in A$, since it fixes the orbit $r$. Thus $a^{-1}g$ fixes the representative at all its operands. The kernel is the stabilizer $A_t$ of $t$ in $A$. Here $A_t$ is a nilpotent $p'$-group since $A$ lies in the nilpotent kernel of a minimal lift in both choices of Definition~\ref{def:return-measured-plane}. Take
\begin{equation*}
    J_*=J_0^\infty,\qquad \psi(J_*)=D_r,\qquad J_0=A_t J_*,
\end{equation*}
by Lemma~\ref{lem:return-sizes-minimal} and perfection of $D_r$. In particular $J_0/J_*$ has order prime to $p$. The kernel of $J_*$ over the middle group is solvable, being an extension of $J_*\cap A_t$ by a $p$-group. The perfect quotient argument of Lemma~\ref{lem:return-measured-restriction} therefore gives the middle simple section in every nontrivial quotient of $J_*$. Consequently every homomorphism on $J_*$ whose image lacks this simple section is trivial. Apply this argument to the readings in order. Fixing the predecessors makes the next map a homomorphism on the same $J_*$.

Each actual representative in $C$ of $C\cap D_r$ fixes $t$ by Lemma~\ref{lem:interfaces-hall-decode} and is a $p$-element, so lies in $J_*$. Changing the representative to $at$ for $a\in A$ conjugates $J_*$ by $a$ and leaves each of these $C$-elements unchanged. For an action downstairs determined by these observations, triviality on $J_*$ implies triviality on $D_r$ by surjectivity. Arbitrary normalizing lifts need not fix $t$.

\textup{(2)}\enspace \emph{Which readings qualify.} First use the stationary or smaller actions, including displayed stationary coefficient and frame actions, at their original parents. Use Lemma~\ref{lem:return-sizes-valuation} for the prescribed linear actions of characteristic different from $p$. These exclusions use the same large-rank margins as Lemma~\ref{lem:return-measured-restriction}. They apply also when the low part of the first top is read as a separate homomorphism. Each action used at this stage is on the actual stabilizer of the original tagged data. Where a local conjugation on an affine ambiguity group $M_0$ is needed, include this action here. A generating set of size at most $\log|M_0|$ gives
\begin{equation*}
    \log|\Aut(M_0)|\Le(\log |M_0|)^2.
\end{equation*}
The bound on $M_0$ in Lemma~\ref{lem:literal-physical-old-affine} excludes the large field simple section as well.

Up to here the observations on $J_*$ use the actual parent and child addresses, the low actions and the conjugation just described. They do not use the full affine linear part in characteristic $p$.

Now work just on the genuine $C\cap D_r$ lifts. The common compact coordinate is identity since $C\Le T$. The fixed low part puts the original entrance top at identity. In a tagged affine comparison the two tag values and this top determine the local linear map by the tag transport rule.
For an older linear ambiguity now in characteristic $p$, Lemma~\ref{lem:literal-physical-old-affine} puts its image in $M_0$ and gives $O_p(Z(M_0))=1$. With conjugation on $M_0$ already trivial its image belongs to that center and has $p$-power order, hence is identity. The fixed designated child then determines the shift whenever it is needed. This uses no kernel of a potentially large defining-characteristic linear action.

Read the earlier higher maps in their actual order of construction. A pinned stationary step uses its whole map. An affine step uses the preceding data and its stipulated child. A specified endpoint or incidence uses its real tagged occurrence with the preceding maps. A composition, projection or inverse of maps so fixed is fixed. This proves the assertion about the earlier higher maps on the given operands by Theorem~\ref{thm:literal-physical-placement}. A common motion specified by many independent path readings is tested at its actual positions. We need no $O_A(k)$ bound on the logarithm of the number of possible whole maps at a position.

\textup{(3)}\enspace \emph{Restriction and equality.} A supported transformation fixes the two earlier signed spaces pointwise as soon as it fixes their two projections. The smaller group therefore lies in $\bar G_r\cap\pi^{-1}T(U_+,U_-)$, and its perfect terminal lies in $D_r$. Thus it acts trivially on the indicated quotients and we have the claims on its intersection with $C$.

For this perfect terminal $D_1\Le D_r$ take $(\psi^{-1}D_1)^\infty$ in $J_0$. It lies in $J_*$ and so fixes the same readings. As above it maps onto $D_1$ and has index prime to $p$ in $\psi^{-1}D_1$, retaining every actual $C$-representative of $C\cap D_1$.

By Corollary~\ref{cor:chart-frames-minimal-mark} the two smallest signed spaces defining an eligible stabilizer at $r$ commute with transport. On restriction keep their projections as required columns and take the smallest eligible spaces there. Mates added only for the proof of an exclusion need not be distinguished.

Finally $c^{-1}c'\in C\cap D_r$ fixes all the values at the source by parts 1 and 2. The composition law gives equality of the indicated readings on $c,c'$. The equality uses one source and the same genuine tagged operands.
\end{proof}

One can also describe $J_*$ as the subgroup generated by all elements of $p$-power order in $J_0$. Indeed all these elements belong to $J_*$ since $J_0/J_*$ has order prime to $p$. They generate a normal subgroup containing a Sylow $p$-subgroup of $J_*$. The quotient of $J_*$ by this subgroup has order prime to $p$, so it must be trivial by the simple section assertion.

The argument with the derived series also explains why no bound on the number of whole-map readings appears in the lemma. Once the operands are specified, the same subgroup works on the entire list. For the affine linear part in characteristic $p$ we used the additional condition of compact identity only on the representatives in $C$.
\fi

\section{The groups for a row at smaller rank}\label{sec:measurements-raw}
\ifoutline\else

To prove the row condition we shall restrict the scalar group and then solve systems of equations on parts of the original domain. The subgroup prescribed by the row condition need not contain $C$. Even when it does, it is useful to separate the two tasks. We need $C$ for the possible values of the original maps. We need a subgroup of the prescribed group to fix the terms of a row.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:return-measured-raw}
For each request in Definition~\ref{def:return-measured-query} take $H_1\Le H'$ minimal over $S(W)$ and put
\begin{equation}\label{eq:operating-groups}
    G_0=CH_1,\qquad P_0=C\ker(\pi|_{H_1}).
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item $H_1$ is perfect and $G_0\to S(W)$ is a $p$-cover with kernel $P_0$. The needed normal groups of raw maps $C,K_0$ and the private groups $C_j$ are retained with their actual conjugation actions. The full domain can be used for the tests on $C$ even when the permitted constraints on the output are only $H'$-equivariant. The final fixing groups may all be taken inside $H_1$ if the row conclusion is proved there.
\item On any stipulated simultaneous bare record of original log orbit $O_A(L_0 k)$ with $1\Le L_0\Le1+H$, the high measured action gives a paired mark and a bound on the number of moving terms in the thin grades, both $O_A(L_0 w)$. They are inherited on genuine supported restrictions in this chart in the sense of Lemma~\ref{lem:return-labels-broad}. The same holds in particular with $L_0=1$ at an original single output. The fixed-parent readings of Lemma~\ref{lem:return-measured-tower} are available at the actual orbit records.
\item $P_0$ fixes the older marked selector values. The attachments of a selector can still move. Use the complete pre-zero domain of each completed marked family. If its characteristic is $p$, use an $A$-fixed origin and a private correction from the destination $C_j$ for the entire selected family. In a different characteristic use a $\Pi$-fixed origin. In this latter case, after recognition on the pre-zero system, it suffices that the operands of each rebased equality agree jointly with those of a genuine $C$-map. The earlier augmented children instead keep their actual reference, bare anchor, decorations, incidence and tests.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Operating groups.} By Lemma~\ref{lem:return-measured-measure}, $C$ is normal in $\bar G$ and centralizes $A$ before passage to that group. Taking the scalar of a product gives the kernel $P_0$ of \eqref{eq:operating-groups} and Lemma~\ref{lem:return-sizes-minimal} gives perfection of $H_1$. Conjugation on $C$ is independent of the chosen normalizing lift. Intersect with the kernel $B$ of the whole shared motion and separately with the private kernels of Lemma~\ref{lem:interfaces-products-independence}.
A complete transport-closed collection and its outside data are carried to themselves by the acting group. Its full kernel $K_j$ is therefore normal under the acting preimage. Since $C$ embeds and the conjugation descends, $C_j=C\cap K_j$ and $K_0$ are normal in $G_0$, including any $C_j$ not contained in $K_0$. An individual test inside this collection and its destination use those full groups. This requires no action of every element of $K_j$ on the orbit records.

One may use the presentation of Lemma~\ref{lem:interfaces-hall-decode} to test the genuine $C$-moves. It uses the original diagonal orbit records and checks the corresponding whole maps at their real operands. It is faithful on $C$ by uniqueness of the induced point maps on the original faithful domain. The group $H_1$ acts on the orbit presentation.
Its representatives for verifying these claims on original points are taken in $\widetilde G$. There is no asserted action of $H_1$ on individual unquotiented anchors. In particular the raw corrections are elements of $C$, whereas the final scalar lifts need to lie in $H'$. Any output constraints allowed for $H'$ are allowed for $H_1$. A proof under $H_1$ therefore suffices. No such constraint is used to discard part of the domain on which $C$ is recognized.

\textup{(2)}\enspace \emph{Bare grades.} Orbit projection does not increase the original orbit size by Lemma~\ref{lem:interfaces-hall-decode}. Apply Lemma~\ref{lem:return-labels-broad} with the full scalar kernel $P$, using the original record bounds of Lemma~\ref{lem:literal-field-rank}. This gives the bounds, including $O_A(M)$ for the whole allowed packet. Apply Lemma~\ref{lem:return-measured-tower} to the corresponding signed marks.
For the high invariant coefficient at a single output the action of its complementary perfect terminal is trivial by that lemma. Thus the transported value of a covector is known there. For $b\in K_0$ the pairing with $d(b)$ is unchanged by simultaneous transport, since $d(gbg^{-1})=m(g)d(b)$ for $g\in\widetilde G$. On smaller genuine groups one uses the projected signed marks and compares the actual smaller orbit grades by Lemma~\ref{lem:chart-orbits-inheritance}. No new orbit-size division at the smaller rank is needed.

\textup{(3)}\enspace \emph{Older observations.} We check the hypotheses of Definition~\ref{def:return-labels-letters} on the actual older letters retained before imposing the new zero equations. They are read through the retained compact coordinate in the earlier outer branch, with any indicated type action, by Proposition~\ref{prop:literal-field-representation}. Their degrees are the original ones of Lemma~\ref{lem:literal-field-rank}. In particular $A_{\mathrm{let}}$ in \eqref{eq:letter-rank} can be fixed before the list lengths. The Hall subgroup $A$ lies in the kernel $T$ of the original top. Hence the old letter actions descend to $\bar G$.

In Definition~\ref{def:literal-field-marked} each open branch already fixes its individual factors and acts by inners. Even counting transport between charts of a single original comparison, the type group has order bounded by the factorial of the number of factors times the product of their outer orders. Its log order is at most $\poly_A(x)\log(2+k)=o(k)$ by the factor count and Lemma~\ref{lem:basics-classical-outer}. A closed split supplies no further type. This verifies the bound on $\ell_p(\Theta)$ separately at the birth of each letter.

At a moving attachment use the actual transport of Lemma~\ref{lem:literal-physical-words}, with the corresponding eligible list. The group $C$ is in $T$ and acts trivially on the letters. In the augmented case we make no such assertion about all of $C^+$. Apply Lemma~\ref{lem:return-labels-kernel} to $P_0$. For a prescribed list use Lemma~\ref{lem:return-labels-word} only at its complete prescription, together with the independent marks of the attachment if needed.

For the completed marked tests use Lemma~\ref{lem:interfaces-hall-origins}. In characteristic $p$ the displacement of a genuine parent transport normalizing $A$ lies in the invariant private image at the destination. One element of $C_j$ there clears all the selected slots together.

In a different characteristic every $C$-map fixes the chosen origin since $C\Le\Pi$. For each slot require a joint agreement with one such map, including the destination and the required local readings. The map can vary from slot to slot. The assembled rebased displacement vanishes on every slot, and the recognized pre-zero transport carries the old private directions. This proves the projected equation without changing the component. Recovery of a witness with the original zero displacement can still require an element of the full private kernel. These arguments require all original private choices over the full exterior. By Lemma~\ref{lem:interfaces-products-independence} a completed augmented product can instead be kept with all its actual internal restrictions, at its original attachments. It need not offer a private translation correction of the marked kind.
\end{proof}

We now have two descriptions of the old equations. One is in the space $D'$ at its original comparison. The other is the space $E$ in \eqref{eq:measured-data}, on orbits for a chosen Hall subgroup. We shall prove the row condition in the latter description in Chapter~\ref{ch:recovery}. In the next two chapters we first derive its consequences in $D'$ and then take account of the earlier affine equations in $D/D'$.
\fi
\space%
\fi

\ifnum\LastChapter>55
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{Returning to the action on the equations}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Equations selected by a marked position}\label{ch:marks}
\ifoutline\else
We come to the choice between the two families of subsets in Chapter~\ref{ch:entrance}. Fix one translation comparison and keep the notation of Chapter~\ref{ch:measurements}. The algorithm uses the original classes in $\Lambda=I/T^+$ to decide which family to use. It needs a set of positions and a means of specifying that set through the shared motion. The proof of correctness uses additional groups on those positions.

Suppose first that $Q$ moves the classes. We will span $D'$ by rows for each of which we can mark a short list of projective points and dual points, with quadratic refinements when required. The list can depend on the row. The test for membership of a position in the resulting subset will use only the list and the original class action.

Suppose next that $Q$ fixes every class. The sets we test are the stars of positions with certain maps specified. We will use the theorem on pairs of Chapter~\ref{ch:coinvariants} to bound the width of the quotient left over from these tests. To do this we shall have to prove that one map suffices to correct two prescribed images whenever the second position is outside the first star.

We follow the two choices of \citet[Appendix~O.1--4]{HJSub26}. We assume the row condition of Definition~\ref{def:return-measured-query} at the indicated measurements. We shall also bound the length of a run of successive subset calls, independently of that condition.
\fi

\section{Fixing the factors of the compact quotient}\label{sec:return-marked}
\ifoutline\else

We begin with the moving case. For this choice the compact top needs to act on each projective alphabet through the indicated matrix group. This is arranged by a temporary split. It will be important for the bound on the number of subsets that the split is made once for the original coordinate of this comparison.

\begin{lemma}\label{lem:return-marked-outer}
Let $t$ be the number of simple factors of $Q/Z(Q)$. In the moving case one may split into cosets of the top subgroup acting by inner automorphisms on $Q/Z(Q)$. It fixes each factor individually. The number of cosets has logarithm
\begin{equation*}
    O_A(t(\log(2+t)+\log(2+k))),\qquad t=x^{O_A(1)}.
\end{equation*}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item In the subgroup the entire action on $Q$ is inner, and the top contains the same pure $R\times1$. The defining-$p$ part $R$ of the residual and the data $T,T^+,B,D'$ and $\Lambda$ remain unchanged.
\item The split and the resulting actions can be computed in time polynomial in the coset count and the explicit presentations. Each cross-comparison is pulled back with its chosen representative before installing the labels. After the complete return the branch answers can be merged.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Structure and count.} Write $Q/Z(Q)=\prod_{\nu=1}^t T_\nu$. The simple factors are its minimal normal subgroups, so an automorphism permutes them. After fixing the factors the outer actions belong to $\prod_\nu\Out(T_\nu)$. Let $\mu(T_\nu)$ denote the least index of a proper subgroup of $T_\nu$.

Each factor is a section on the original compact domain. Thus Lemma~\ref{lem:return-sizes-minimum} gives $\log\mu(T_\nu)=O_A(k)$ and Lemma~\ref{lem:basics-classical-outer} gives $|\Out(T_\nu)|\Le3\log\mu(T_\nu)$. Thus, writing $G$ for the original joint top and $G_{\mathrm{inn}}$ for the subgroup in the lemma,
\begin{equation}\label{eq:branch-index}
    [G:G_{\mathrm{inn}}]\Le t!\prod_{\nu=1}^t|\Out(T_\nu)|
                   \Le t!\,(C_A k)^t.
\end{equation}

Since $\log|T_\nu|>\tau$ and the compact projection has log order at most $k^2\poly_A(x)$, we have $t\tau\Le k^2\poly_A(x)$. Taking logarithms in \eqref{eq:branch-index} gives the stated bound on the number of branches.

For an element of $G_{\mathrm{inn}}$ the conjugating element of $Q/Z(Q)$ is unique, as this group is centerless. Lift it to $Q$ and remove its inner action. An automorphism acting trivially modulo $Z(Q)$ now has the form $u\mapsto u\,z(u)$ for a homomorphism $z:Q\to Z(Q)$. This homomorphism is trivial by perfection. Thus the action on $Q$ is determined by those same inner coordinates.

On the compact projection the kernel of the outer action contains $R$. The new defining residual lies in $R$ by Lemma~\ref{lem:return-sizes-retained}. Apply part 2 there to $R$ as a subgroup of the new projection to obtain the reverse inclusion. Hence $R,Z$ and the pure $R\times1$ are unchanged. Pulling back this top restriction retains $T,T^+$ and $B$. Consequently it retains both $D'=d(B)^\perp$ and $\Lambda=I/T^+$.

\textup{(2)}\enspace \emph{Real computation.} Read conjugation on the normal section, its factor permutation, and the individual actions when that permutation is trivial. Use Lemma~\ref{lem:basics-groups-kernels} on each fixed simple factor for innerness with a conjugator. This tests membership in the required subgroup. Traverse the coset graph with the supplied generators, testing equality by this membership test on differences. A spanning tree supplies representatives.
Products along a tree path, an edge and the reversed return path generate the subgroup, since inserting each return path and its inverse decomposes every closed walk into these products. Lift using Proposition~\ref{thm:basics-groups-operations}. Each resulting generator acts on the labels by the identified natural matrices modulo scalars using Lemma~\ref{lem:basics-classical-replacement}.

In a nonempty cross-comparison with representative $c$, write the branch as $c$ times the subgroup on the source. Pull all data back, including the target affine origins, by this very $c$. Transport of the groups and their kernels gives the same procedure on the other side. Restore $c$ only after solving the entire original system in that branch, including all remaining affine equations. The union is then exactly the permanent answer by Proposition~\ref{thm:basics-model-answer}. The two self-comparisons are solved independently even if there is no cross-map. A temporary label system of one such branch need not be preserved by maps exchanging branches.
\end{proof}

We recall the list rule of Definition~\ref{def:literal-field-marked}. For the proof we shall choose one field block of nearly the full possible rank in each factor. Neither that choice of block nor any choice of Sylow subgroup enters the test of membership in a selected set.

\begin{definition}\label{def:return-marked-list}
Work after the split of Lemma~\ref{lem:return-marked-outer}. Use the central epimorphism
\begin{equation*}
    \prod_{\nu=1}^t G_\nu\longrightarrow Q.
\end{equation*}
Here the $G_\nu$ are the perfect natural matrix groups. Use matrix sizes $d_\nu,q_\nu$ and the following near-full field blocks.
\begin{itemize}[leftmargin=1.8em]
\item In linear type take all but one axis.
\item In a form space use a hyperbolic decomposition and keep one spare pair besides the bounded anisotropic part. Use the full first remaining half, with the linked dual or conjugate dual action on the second. In even symplectic type fix the split quadratic refinement $P(u,v)=u^{\mathsf T}v$ for this construction, including the spare pair.
\end{itemize}
In both cases the field block has $h_\nu\Ge d_\nu/4$ axes in large dimension.

The labels of a factor are projective points of the natural space and of its dual. In even symplectic type one additional label is a quadratic refinement of the alternating form. At each factor take $r_\nu\Ge0$ ordered pairs of a point and a dual point, chosen independently with repetitions allowed, and one refinement when required. Concatenate in a fixed order of the factors. For a prescribed allowance $b$ we impose the single length constraint
\begin{equation*}
    2\sum_{\nu=1}^t r_\nu+e\Le b,
\end{equation*}
where $e$ counts the factors requiring a refinement. Lengths and types are retained. The two projective alphabets and all refinement choices carry their actual matrix actions. These actions descend modulo scalars, since the center in the even symplectic case is trivial.

For each such list $F$ use its full stabilizer $Q_F$ in $Q$. The support selected by $F$ and the resulting row space are
\begin{equation}\label{eq:marked-rows}
    J_F=\{y\in I:Q_F^\infty\text{ fixes }T^+y\},\qquad
    D_+=\sum_F D'[J_F].
\end{equation}
Here $T^+y$ is a class in $\Lambda$ and $Q_F^\infty$ is the stable derived group of $Q_F$. Thus two positions in the same class are selected together. The split refinement used above is one available label among all refinements in the list construction.
\end{definition}
\fi

\section{Combining invariant rows at different positions}\label{sec:marks-sum}
\ifoutline\else

Fix one factor. The measurement at $i$ uses a Hall subgroup $A_i$ that may have to change at $j$. The point of taking $L_i$ inside one original $L$ is that all the groups $A_i$ are contained in the same group of order prime to $p$. We shall use one projection commuting with that group.

\begin{lemma}\label{lem:return-marked-sum}
Fix a factor $\nu$ and its original near-full block inside $Q$. Suppose every marked measurement there satisfies Definition~\ref{def:return-measured-query} with allowance at most $a_\nu$. Write $w_\nu$ for $w$ at that factor. Assume $a_\nu+w_\nu=o(h_\nu)$ and $D_0=o(h_\nu)$.

Let $Y$ be a union of $T^+$-classes invariant under this factor on $\Lambda$. For any one marked measurement at each $i\in Y$ using the same $L$, with Hall subgroup $A_i$, we have
\begin{equation}\label{eq:invariant-rows}
     D'[Y]=\sum_{i\in Y}D'[Y]^{A_i}.
\end{equation}
Moreover $D'[Y]$ is spanned by rows each of whose occupied classes is fixed by one common supported field scalar off at most $a_\nu+O_A(w_\nu)$ paired axes in the near-full block. The scalar may depend on the row.
\end{lemma}

\begin{proof}
\emph{One measurement.} Fix the lift $L$ and Hall subgroup $R'$ of Definition~\ref{def:return-measured-plane} for this factor. For $i\in Y$ use $L_i$ and $A_i=R'\cap L_i$ there. By Lemma~\ref{lem:return-measured-restriction}, $L_i$ fixes $i$ and acts trivially on its coefficient. Hence $A_i$ fixes every row supported at $i$ and preserves the complementary sum.

The group $A_i$ preserves $Y$ since $A_i\Le T$. With $C=C_\Pi(A_i)$ the group $C L_i$ also preserves $Y$ because $C\Le T$ and the image of $L_i$ in $Q$ belongs to the chosen factor. Use Lemma~\ref{lem:return-measured-measure} at $i$ to identify
\begin{equation*}
    E[Y/A_i]\ \cong\ D'[Y]^{A_i}.
\end{equation*}
Apply the row requirement on the whole measured scalar with this support constraint. The rank is admissible since the initial omission is $O_A(w_\nu)$ and $D_0=o(h_\nu)$. The input is still the full original family.

For one generating term the row requirement supplies a perfect subgroup fixing each occupied $A_i$-orbit. Its lifts act on $\Lambda$ by the specified scalar because $L_i$ maps to this embedded block in $Q$ and $A_i,C$ act trivially there. Extending by the averaging map of Lemma~\ref{lem:return-measured-measure} only spreads the term inside each such orbit, hence inside its $T^+$-class. The omitted axes consist of the initial point frame and the new frame inside its complement. They cost at most $a_\nu+O_A(w_\nu)$ in total.

\emph{Combining the measurements.} On $V_Y=\bigoplus_{i\in Y}\cM_i^*$ choose any linear projection $\Phi_0$ onto $D'[Y]$. Each element of $R'\Le T$ preserves $Y$, and the dual action preserves $D'$ by Lemma~\ref{lem:return-system-public}. Thus $R'$ preserves both $V_Y$ and $D'[Y]$. Since its order is prime to $p$ we may put
\begin{equation*}
    \Phi=|R'|^{-1}\sum_{u\in R'} u\Phi_0 u^{-1}.
\end{equation*}
Every conjugate maps $V_Y$ into $D'[Y]$ and is identity on $D'[Y]$, so $\Phi$ is a projection with this image. Conjugation permutes the summands, so $\Phi$ commutes with $R'$. For $\lambda\in D'[Y]$ write $\lambda_i$ for its $i$-component extended by zero. The group $A_i\Le R'$ fixes $\lambda_i$, so $\Phi(\lambda_i)\in D'[Y]^{A_i}$. This gives
\begin{equation*}
    \lambda=\Phi(\lambda)=\sum_{i\in Y}\Phi(\lambda_i).
\end{equation*}
This proves \eqref{eq:invariant-rows}, since each invariant subspace is already contained in the left hand side. The projection may spread a row within $Y$. Apply the individual spanning result \emph{after} this projection to each invariant summand. No compatibility among the choices of $L_i$ is required.
\end{proof}

The ideal argument of \citet[Appendix~O.1]{HJSub26} gives a span by translates under $R'$ of the invariant subspaces. In \eqref{eq:invariant-rows} we can use the subspaces themselves. The average in the proof serves only to prove the span. Its calculation is not a step of the algorithm.
\fi

\section{The supported groups in a space with a form}\label{sec:marks-forms}
\ifoutline\else

A field block acts on one hyperbolic half, with its action on the other half prescribed. The stabilizer of a list of labels can contain elements mixing the two halves, even after we pass to the stable term of its derived series. We must show that these elements also fix the class in question. Here we can use the whole field on the two parts of a linked rectangle.

\begin{lemma}\label{lem:return-marked-forms}
Consider a class $\lambda=T^+y$ fixed by the field scalar on a remaining space or hyperbolic half of dimension $j\Ge h_\nu/2$ as above. Then the class stabilizer in $G_\nu$ contains the full supported perfect group on that residual space. In even symplectic type take the derived orthogonal group of the indicated split refinement.
\end{lemma}

\begin{proof}
In the linear case the stated group is already the given field scalar. In a form space write $K_\lambda$ for the inverse image of the class stabilizer in $G_\nu$. The index has logarithm $O_A(k)$ by Lemma~\ref{lem:literal-field-rank}, since its orbit size is bounded by the orbit of the single original bare position. Choose bases on the residual halves which are paired for the original form. In even symplectic type the refinement on them is still split, since changing one half by a matrix and the other by its inverse transpose preserves $u^{\mathsf T}v$.

Split the residual half into dimensions $a=\lfloor j/2\rfloor$ and $b'=j-a$. Consider one of the upper and lower groups of shears of Definition~\ref{def:basics-classical-packets}, supported on the residual pair of halves. Use the linked rectangle with additive parameter $M\in\Mat_{a,b'}(\F_{q_\nu})$. The partner is forced by the form, with the orthogonal choice in the even symplectic case. The shears lie in the ambient natural group, in orthogonal type by the commutator argument of Lemma~\ref{lem:basics-classical-linked}.

Intersect the group of shears just chosen with $K_\lambda$. The intersection is nontrivial. Otherwise the index is at least the order $q_\nu^{ab'}$ of the packet. But
\begin{equation*}
    ab'\log q_\nu\gg h_\nu^2\log q_\nu\gg_A k^2/x,
\end{equation*}
by Lemma~\ref{lem:return-sizes-margins}, contradicting the single-position bound.

The additive group of parameters in the intersection is invariant under $M\mapsto A M B$ for arbitrary independent $A\in\SL_a(q_\nu)$ and $B\in\SL_{b'}(q_\nu)$. Indeed let $H=\diag(H_1,H_2)$ with independent special linear entries. The Levi element $L(H)$ belongs to $K_\lambda$ by hypothesis. With the adjoint of Definition~\ref{def:basics-classical-packets}, the upper and lower shears have their free blocks transported, respectively, by
\begin{equation*}
     M\longmapsto H_1 M H_2^*,\qquad
     M\longmapsto H_1^{-*}M H_2^{-1}.
\end{equation*}
Transpose, inversion and field conjugation all preserve the set of special linear matrices of each size.

Take a member with $M_{i\ell}\ne0$. Subtract the original matrix from the result of left multiplication by $1+cE_{ri}$. On the difference do the corresponding subtraction on the right with $1+E_{\ell s}$. For $r\ne i$, $s\ne\ell$ and any $c\in\F_{q_\nu}$ this gives the following element of the intersection.
\begin{equation*}
    (cE_{ri}) M E_{\ell s}=cM_{i\ell} E_{rs}.
\end{equation*}
Signed permutations of determinant one transport that cell anywhere. Adding these single entries gives the whole rectangle. Thus both packets lie in $K_\lambda$. They and the Levi generate the claimed supported group by Lemma~\ref{lem:basics-classical-linked}.
\end{proof}
\fi

\section{The equations found by the lists}\label{sec:marks-marked}
\ifoutline\else

The next step combines the different factors. After fixing the omissions for the first factor we have to treat the \emph{entire} set of classes fixed by its remaining scalar. The support of an individual row need not be invariant under a second factor. The set of fixed classes is invariant because the two factors commute on $\Lambda$.

\begin{proposition}\label{thm:return-marked-marked}
In the moving case suppose the row conclusions on all marked measurements hold with the bounds of Lemma~\ref{lem:return-marked-sum}. A sufficient length $b$ is at most
\begin{equation*}
    C_A\sum_{\nu=1}^t (1+w_\nu+a_\nu),
\end{equation*}
for a constant $C_A$ depending only on the original presentation constants. With this length or a larger one,
\begin{equation*}
    D_+=D'.
\end{equation*}
All selections are equivariant in each outer branch. For $b\Ge t$ the number of ordered lists and their prefixes is at most $2^{O_A(k(1+b))}$. The subsets are computable from the original group presentations and the classical models in polynomial time per list in these sizes, the length and $2^{O_A(k)}$. The conclusion is separate on both homogeneous sides.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Obtain simultaneous supports.} Start with the sum in \eqref{eq:marked-rows} as our target. Begin with all classes. After processing several factors, work with a subspace $D'[Y]$ where $Y$ is the whole union of classes satisfying their particular residual scalar fixations. This is invariant under the next factor because the factor images commute on $\Lambda$. Apply Lemma~\ref{lem:return-marked-sum} for that factor.
For each scalar $S$ supplied for a generator let $Y_S$ be the union of classes in $Y$ fixed by $S$. We obtain
\begin{equation*}
    D'[Y]=\sum_S D'[Y_S].
\end{equation*}
Indeed each generator lies in the corresponding summand, while $Y_S\subseteq Y$ gives the reverse inclusion. Again the next factor preserves each $Y_S$ by commutation on $\Lambda$, even if the physical lifts do not commute. Iterate. Each final row has one choice of omitted paired axes per factor sufficing for all its occupied classes.

\textup{(2)}\enspace \emph{Record the omissions.} For a linear factor take a basis of all omitted axes including the spare axis. In a form factor take both halves of every omitted pair, the spare pair and a basis of the bounded remainder. In both cases take the matching dual coordinates vanishing on the residual space. Include the chosen split refinement in even symplectic type. Thus $r_\nu\Le 2a_\nu+O_A(1+w_\nu)$ in either case. The projective points and dual points give an allowed $F$ within the asserted total length.

Each remaining rank exceeds half the corresponding near-full rank. By Lemma~\ref{lem:return-marked-forms}, every occupied class has a stabilizer containing the supported perfect group of each factor.

To check the literal criterion, take the full preimage $J$ of $Q_F$ in $\prod_\nu G_\nu$. Then $J^\infty$ maps onto $Q_F^\infty$ by Lemma~\ref{lem:return-sizes-minimal}. On each specified projective line or dual line $J$ acts by a character. Thus $J^\infty$ fixes the corresponding vectors and covectors pointwise.
In the decomposition into omitted and residual spaces, fixing the vectors and covectors forces each matrix to have the form $\diag(1,g)$, since these are respectively its omitted columns and rows. Indeed the marked vectors force the first block column to be $(1,0)^{\mathsf T}$, and the marked covectors force the first block row to be $(1,0)$. Here the identity blocks have the omitted dimension. The image of $J^\infty$ on each residual space is perfect. It has determinant one when needed, and in orthogonal type or on the specified refinement it belongs to the derived orthogonal group. It lies in the supported group of Lemma~\ref{lem:return-marked-forms}. Since the image of each of these supported groups in $Q$ fixes the class, any product of elements from them does so as well.

It follows that each final row has support in $J_F$. The original space is spanned by such rows. The reverse inclusion holds by the definition of $D_+$. Zero rows require no list.

\textup{(3)}\enspace \emph{Transport and enumeration.} Under the allowed inner action the pointwise labels are transported by the true matrices. The stabilizer and its stable derived group go to the corresponding groups of the transported list. Thus $J_F$ goes to the corresponding subset at the destination. An element of the shared kernel $B$ acts trivially on every marker because each is read through the compact coordinate. These are therefore eligible selections for Lemma~\ref{lem:interfaces-products-eliminate}, over the whole shared exterior.

At one factor each projective alphabet has at most $q_\nu^{d_\nu}$ entries. In the refinement case two quadratic forms with the same polar form differ by an additive function $u$ with $u(cv)=c^2u(v)$. Its values on a basis determine it and can be chosen freely. Thus at most $q_\nu^{d_\nu}$ refinements occur, with explicit coordinates. The counts per letter are $2^{O_A(k)}$. One may encode factor boundaries by at most $t$ separators. Taking prefixes including partial pairs preserves the asserted count since $t\Le b$ and the type and factor index use $O_A(\log(2+x))$ bits.

On the disjoint alphabets take successive point stabilizers to compute $Q_F$ on its original cover, then its stable term by Proposition~\ref{thm:basics-groups-operations}. Compute $T^+$-orbits and use the generators of that stable term on them, by lifting to $\cR$, to identify $J_F$. The actual subgroup preimages and witnesses are those of the branch being solved. Neither a special Hall lift nor an exhibited decomposition into spanning rows is used in this computation. The calculation applies at the other end with its own attained groups.
\end{proof}

In particular, a count of the possible subspaces in the proof of \eqref{eq:invariant-rows} does not enter the cost. We only enumerate the lists in the original alphabet. A later aligned calculation may choose a new field, but the equality $D_+=D'$ already holds on the original positions.
\fi

\section{The original star of a position}\label{sec:return-decorated}
\ifoutline\else

We turn to the case where $Q$ fixes every class in $\Lambda$. Here and in the star calculations below, $x$ in a subscript such as $J_x^+$ denotes a position of $I$. We retain $x$ in asymptotic estimates as the parameter of Chapter~\ref{ch:groups}.

Recall the distinction between an original pin and a refinement used in a proof. Shrinking a stabilizer by adding an observation can shrink an orbit of $y$, which can put $y$ into a star that did not previously contain it. We must use the original star in the argument for coverage.

\begin{definition}\label{def:return-decorated-pin}
Use the stationary case of a translation comparison with its original $\cR,T^+,Q,I$ as in Definition~\ref{def:return-system-side}. A pin $\xi$ over $x\in I$ is the one of Definition~\ref{def:literal-field-augmented}. It retains the path with its designated children, the prescribed stationary whole maps and the linear part at each affine step in characteristic different from $p$. In characteristic $p$ the pin retains the child without an extra linear mark. Throughout, a stationary alphabet or whole map refers to the section bound in Definition~\ref{def:interfaces-model-cut}.

Concretely one can take the marked maps to be transports to the indicated alphabets from specified source copies, retaining the source and its incidences as fixed names. Use all attained transports of the identity pins at all positions. Further motion acts by left composition at the destination. A map stabilizing $\xi$ fixes $x$ and has identity at each marked whole map or marked linear part at the destination. This last condition does not depend on the source identifications. For the algorithm the available maps are kept in their original groups. No enumeration of all these transports is necessary.

Write
\begin{equation}\label{eq:original-stars}
    U_x=(T^+)_{\xi},\qquad J_x^+=\{y\in I: |T^+y|/|U_xy|\Ge 2^{\epsilon k}\},\qquad D_+=\sum_{x\in I}D'[J_x^+],
\end{equation}
where we now put $\epsilon k=e_k=\lfloor c_A\alpha^2 k\rfloor$, with the fixed rational $c^\star_a=c_A$ sufficiently small as in Lemma~\ref{lem:return-sizes-margins}. This preserves the strict margin there and makes the orbit test an integer comparison after clearing the denominator. The star at $\xi$ is $J_x^+$.

A \emph{refined pin} includes every whole stationary map needed to determine a qualifier or to read the current coefficient. Include each such map at its fixed parent with its predecessors. In the scalar evaluation case the actual covector belongs to the bare data. The pairing determines the coefficient transport. A refined stabilizer can be strictly smaller. In the star ratio use only $U_x$ for the original pin. No extra observation is imposed on $B$ or added to the literal equations.
\end{definition}

Here is an example of the orbit calculation in \eqref{eq:original-stars}. Take three disjoint copies of a space $V$ over $\F_p$ of dimension at least three. Let $\cR=(V\oplus V)\rtimes\SL(V)$ act on them by
\begin{equation*}
       x\longmapsto gx+u,\qquad
       y\longmapsto gy+v,\qquad
       z\longmapsto gz+u+v.
\end{equation*}
Use the translations for $T^+$ and take a bare point for its own pin. Each copy is one class. Fixing a point of the first copy sets $u=0$ in the translation group. This leaves every orbit in the other two copies unchanged and makes every point of the first copy fixed. For $1<2^{\epsilon k}\Le|V|$ the star is the entire first copy.

For a pin $x$ in the first copy and a point $y$ in the second, the joint stabilizer still covers every $g\in\SL(V)$. Use $u=x-gx$ and $v=y-gy$. The same holds for every pair in different copies. The stabilizer of a triple $(x,y,z)$ projects to exactly the stabilizer of $z-x-y$ in $\SL(V)$. We will use a correction argument valid for any tuple \emph{provided} its stabilizer covers the quotient. For pairs outside the indicated stars we will verify this hypothesis by counting.
\fi

\section{The stabilizers of successive readings}\label{sec:marks-prefix}
\ifoutline\else

We shall need two facts for an ordered sequence of readings. With the earlier ones fixed, every attainable value of the next one must be obtainable in the vertical group. Also, intersecting the stabilizer so far with a chosen Sylow subgroup of the vertical group must give a Sylow subgroup of that stabilizer in the vertical group. We will ensure the second assertion by subnormality.

\begin{lemma}\label{lem:return-decorated-prefix}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The stars are equivariant under the original envelope. Every original pin is fixed by $B$ and $D_+$ is invariant in $D'$.
\item The stabilizer in $\cR$ of any one refined pin maps onto all of $Q$. So do the stabilizers of its prefixes in the order below.
\item Take any finite ordered tuple of refined pins whose \emph{joint} stabilizer in $\cR$ maps onto $Q$. The observations admit an order, one pin at a time, in which every prefix $t$ has $(T^+)_t$ subnormal in $T^+$. If a whole-map observation $\theta$ comes next, then $\theta(\cR_t)=\theta((T^+)_t)$. If a bare point $y$ comes next, then $\cR_t y=(T^+)_t y$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{The actual star.} The original joint narrowing on an addressed path gives a true image of that path with all its stated maps by Proposition~\ref{prop:literal-field-representation}. Before an opposite-characteristic child the linear map is determined by the higher and earlier path data. Thus the pin is carried by the shared action, which is identity on $B$, as checked in Lemma~\ref{lem:literal-field-pins}. Further, $gU_xg^{-1}=U_{gx}$ under a simultaneous transport $g$.
This follows also in the model with fixed source names since left composition is free on bijections. Normality of $T^+$ in Lemma~\ref{lem:return-system-public} gives invariance of the ratio for $(gx,gy)$. The action on rows carries the corresponding supported spaces to each other, proving the sum assertion. This uses the original $T^+$ and all its original incidences.

\textup{(2)}\enspace \emph{Full quotient before selecting a scalar.} Stationarity says $\cR x=T^+x$. Thus for each $g\in\cR$ a left correction in $T^+$ puts $g$ in $\cR_x$ without changing its value in $Q$. In particular $\pi_b(\cR_x)=Q$.

In $\cR_x$ impose the identity on the marked maps in parent order. A whole stationary map has the original stationary bound. At a linear map in a different characteristic use the retained dimension and Lemma~\ref{lem:return-sizes-valuation}. Both bounds exclude every heavy factor of this original $Q$ by Lemma~\ref{lem:return-sizes-margins}, since each contains its field block. This exclusion persists on further stabilizers. An extra coefficient map uses a stationary action by Lemma~\ref{lem:literal-state-coefficients}.

Every nontrivial quotient of $Q$ contains a heavy section by Lemma~\ref{lem:return-sizes-retained}. Thus each identity kernel still covers $Q$ by Lemma~\ref{lem:return-sizes-minimal}. The bare data together with these maps give the full refined pin. Every prefix stabilizer contains this final stabilizer and therefore still maps onto $Q$.

\textup{(3)}\enspace \emph{Prefix order in the vertical group.} Concatenate the orders for the individual pins. Within each pin take parents before children, with any copied attachment and its preceding maps first. For the current pin we are already in the stabilizer of the completed pins. Every new observation restricts to this subgroup, also when the paths meet. By the original Definition~\ref{def:interfaces-model-roles} and part 3 of Lemma~\ref{lem:literal-state-coefficients}, the following list exhausts the steps.
\begin{itemize}[leftmargin=1.8em]
\item A stationary alphabet uses the \emph{whole} map at the fixed parent. Include the map determining a stationary qualifier before the qualifier itself. Its identity condition is a kernel. Any prescribed child or label then determined by this map has no additional condition.
\item At a top qualifier the vertical action is trivial on the prefix part of $T$ and hence is a $p$-group image of the prefix part of $T^+$. At a child of characteristic $p$ the prefix part of $T$ acts by translations. The extra quotient is still a $p$-group. The point stabilizer in either vertical image is subnormal since every subgroup of a finite $p$-group is subnormal. For the latter fact, in a finite $p$-group each proper subgroup is strictly contained in its normalizer, by counting its fixed cosets modulo $p$. Iterate the normalizer.
\item Before any other affine child fix its prescribed linear map by a kernel. The remaining action on that child is by translations. A point stabilizer is now the kernel of the displacement. This use of the linear map is essential for the subnormality assertion.
\end{itemize}
Taking inverse images and concatenating the resulting chains gives subnormality in $T^+$. The stabilizer of every prefix contains the joint stabilizer and so maps onto $Q$. For two consecutive prefixes $t,t'$ this gives
\begin{equation}\label{eq:next-observation}
    \pi_b(\cR_{t'})=Q,\qquad
    \cR_t=(T^+)_t\cR_{t'}.
\end{equation}
At a whole-map step $\cR_{t'}$ is the kernel of the new observation, giving equality of images. At a bare step it is a point stabilizer, giving equality of orbits at that point.
\end{proof}

Now choose the field lift $L$ normalizing $\Pi^+$ as in the augmented case of Definition~\ref{def:return-measured-plane}. Given $g\in\Pi^+L$ we want the effect of $g$ on all readings of our tuple to be attained by one element of $\Pi^+$. We will apply \eqref{eq:next-observation} at each step of the \emph{joint} sequence and correct the next image while fixing all the earlier ones.

\begin{lemma}\label{lem:return-decorated-singleton}
Use the augmented choice in the measured action over any specified $L_q^0\Le Q$ of Lemma~\ref{lem:return-system-compatible}. Put $G^\sharp=\Pi^+L$ in the original preimage. Then
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For any ordered tuple as in part 3 of Lemma~\ref{lem:return-decorated-prefix}, $G^\sharp$ preserves its simultaneous $\Pi^+$-orbit and the orbit of each prefix. This includes every single refined pin by part 2 of that lemma.
\item The Hall subgroup $A$ fixes all these pins, their original positions and their current coefficient spaces pointwise.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One correction at each step.} Take the concatenated list for the tuple. Induct from its empty prefix. For the current joint prefix $t$ put
\begin{equation*}
    J=(G^\sharp)_t,\qquad P_t=J\cap\Pi^+,\qquad V_t=(T^+)_t.
\end{equation*}
By induction each $g\in G^\sharp$ has the same effect on $t$ as some element of $\Pi^+$. Indeed after left multiplication by the inverse of such an element the resulting map belongs to $J$. Thus $G^\sharp=\Pi^+J$ and
\begin{equation*}
    J/P_t\cong G^\sharp/\Pi^+\cong L/(L\cap\Pi^+).
\end{equation*}
Every nontrivial quotient of $J/P_t$ therefore has the field simple group as a section by Lemma~\ref{lem:return-sizes-minimal}, so has order divisible by $p$. Also $P_t\in\operatorname{Syl}_p(V_t)$. Indeed $V_t$ is subnormal in $T^+$ by Lemma~\ref{lem:return-decorated-prefix} and one can intersect a Sylow subgroup successively down the chain, using the index formula at each normal step.

Consider the next entry. At a whole-map reading $\theta$, including the prescribed linear part before an affine child of different characteristic, we have
\begin{equation*}
    \theta(P_t)\triangleleft\theta(J)\Le\theta(V_t),
\end{equation*}
by normality of $\Pi^+$ in $G^\sharp$ and part 3 of Lemma~\ref{lem:return-decorated-prefix}. The image $\theta(P_t)$ is Sylow in $\theta(V_t)$. Thus $\theta(J)/\theta(P_t)$ has order prime to $p$ and is a quotient of $J/P_t$, so is trivial. This gives every needed whole-map correction in $P_t$. As $\theta$ is defined on the actual fixed parents, agreement under $\theta$ gives agreement on the entire newly marked map.

For a top qualifier or a child of characteristic $p$, the image of $V_t$ on the next operand is a $p$-group. Hence $P_t$ realizes that full image and its orbit contains the $J$-orbit by Lemma~\ref{lem:return-decorated-prefix}. For an affine child of different characteristic the preceding linear mark leaves only translations. These have order prime to $p$, so the translation image of $J$ is a $p'$-quotient of $J/P_t$ and is trivial. In every case left correction within $P_t$ fixes the next operand while keeping $t$ fixed. This proves the induction.

\textup{(2)}\enspace \emph{The Hall subgroup.} Starting at the empty prefix of a single pin, assume $A\Le J$. At a whole-map step $\theta(A)\Le\theta(P_t)$, hence $\theta(A)=1$. At a top qualifier or a defining-characteristic child use $A\Le T$ and the vertical $p$-image. At another child use the trivial translation image from part 1. Thus $A$ fixes every refined pin, including any additional stationary map used to read the coefficient.
The action on the elementary local coefficient, including its designated central or isotypic subquotient, factors through that map. For an evaluation of a difference of shifts against a covector the value is fixed under the linear and contragredient transports together. These are precisely the possibilities in Lemma~\ref{lem:literal-state-coefficients}.
\end{proof}
\fi

\section{Coverage outside a star}\label{sec:marks-pair}
\ifoutline\else

We can now use a numerical orbit ratio to obtain a joint stabilizer. We first count with one original pin and one bare position. We then add the maps of both refined pins. This is the only point at which we infer joint coverage from the definition of the star.

\begin{lemma}\label{lem:return-decorated-pair}
Use $G^\sharp=\Pi^+L$ as in Lemma~\ref{lem:return-decorated-singleton}. Let $\xi$ lie over $x$. For $y\notin J_x^+$ choose actual refined pins $\widehat\xi,\widehat\eta$ extending $\xi$ and a pin at $y$, respectively.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The stabilizer in $\cR$ of this entire pair maps onto $Q$.
\item The simultaneous $\Pi^+$-orbit of $(\widehat\xi,\widehat\eta)$ is preserved by $G^\sharp$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Density on the original pair.} For $(\xi,y)$ with the original pin, \eqref{eq:original-stars} gives
\begin{equation*}
    \frac{|T^+\cdot(\xi,y)|}{|T^+\xi|\,|T^+ y|}
    =\frac{|U_xy|}{|T^+y|}
    >2^{-\epsilon k}.
\end{equation*}
Here the equality is orbit and stabilizer counting, and the inequality is exactly $y\notin J_x^+$. The two marginal orbits are $\cR$-invariant by Lemma~\ref{lem:return-decorated-prefix} and stationarity. Since $T^+\triangleleft\cR$, the translates of this orbit are equal or disjoint inside the same product. There are fewer than $2^{\epsilon k}$ distinct translates. The action on this set of translates factors through $Q=\cR/T^+$ because each translate is itself a $T^+$-orbit.

A field block of rank at least a quarter of the natural dimension in each original heavy factor acts trivially there by Lemma~\ref{lem:return-sizes-margins}. Its image in that perfect natural factor is noncentral, so its normal closure is the whole factor, also after central projection. These factors together generate $Q$. Thus the pair orbit is invariant. For any lift in $\cR$ of a given element of $Q$ there is a member of $T^+$ with the same effect on $(\xi,y)$. Correcting on the left gives the desired element of the pair stabilizer. Add the remaining whole maps on $\xi,y$ in their actual order. The exclusions of Lemma~\ref{lem:return-decorated-prefix} apply at each step, proving full coverage for the refined pair. The ratio used only $U_x$ of the actual pin. It was not recalculated after adding a map.

\textup{(2)}\enspace \emph{Simultaneous Sylow correction.} By part 1 we may apply Lemma~\ref{lem:return-decorated-singleton} to the tuple $(\widehat\xi,\widehat\eta)$. Read the first pin completely and then the second. Every correction used for the second lies in the stabilizer of the first. For $g\in G^\sharp$ this yields $u\in\Pi^+$ such that $ug$ fixes both refined pins. Thus $u^{-1}$ gives their prescribed images together.
\end{proof}

\begin{remark}\label{rem:return-decorated-subnormal}
In Lemma~\ref{lem:return-decorated-singleton} the Sylow intersection can fail for an arbitrary bare point stabilizer. In $\Sym(3)$ acting on three letters the Sylow $2$-subgroup $\langle(12)\rangle$ has trivial intersection with the stabilizer $\langle(23)\rangle$ of the first letter. In Lemma~\ref{lem:return-decorated-pair} one can add the necessary whole maps \emph{after} the density calculation, since their kernels still cover $Q$ even at the pair.
\end{remark}

The correction so far belongs to $\Pi^+$. Our measured group uses $C^+=C_{\Pi^+}(A)$, and our displacement uses the still smaller group $C\cap B$. We verify what remains of the action when we impose these two conditions.

\begin{lemma}\label{lem:return-decorated-coefficients}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The simultaneous action of $C^+$ on the measured positions, their refined pins and their current coefficient spaces is the same as that of $\Pi^+$. All these actions descend to $\bar G=C^+L/A$ on restriction to $C^+L$. Moreover $\cN=\cM$, $d(K_0)=d(B)$ and $E=D'$.
\item The stabilizer of a refined pin in $\bar G$ covers $S_q$, and the stabilizer of a bare point has a $p$-group image on its coefficient. In particular its perfect terminal acts trivially there and on the dual.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Joint action.} Let $\beta$ be the joint action on the disjoint union of positions, pins and the underlying sets of the coefficient spaces, using the \emph{linear} coefficient transports. By Lemma~\ref{lem:return-decorated-singleton}, $A$ acts trivially here. Put $N=\ker(\beta|_{\Pi^+})$. For $a\in A$ and $u\in\Pi^+$ we have
\begin{equation*}
    (aua^{-1})N=uN.
\end{equation*}
Indeed $\beta(a)=1$, and $a$ normalizes $\Pi^+$. In particular $N$ is $A$-invariant and every coset in $\Pi^+/N$ is $A$-fixed. By Lemma~\ref{lem:interfaces-hall-fixed} each has a representative in $C^+$, giving $\beta(\Pi^+)=\beta(C^+)$ on all these data together. The actions descend modulo $A$. Since $\cM^A=\cM$, Lemma~\ref{lem:return-measured-measure} gives $d(K_0)=d(B)$ and $E=D'$. The action of $A$ on the whole shared motion may still be nontrivial, so the intersection with $B$ was taken in the original group.

\textup{(2)}\enspace \emph{Bare stabilizer.} An arbitrary scalar can be represented by $l\in L$. Use Lemma~\ref{lem:return-decorated-singleton} and part 1 to take $c\in C^+$ with the same effect as $l$ on the chosen refined pin. Then $c^{-1}l$ still represents the scalar, because $C^+\Le T^+$. This fixes the refined pin. Its stabilizer has trivial coefficient action by the included readings and the scalar pairing. For every element of the bare stabilizer choose one in the refined stabilizer with the same scalar. Their quotient lies in the intersection of the bare stabilizer with $P$, a $p$-group. Thus the whole coefficient image of the bare stabilizer is a $p$-group. A perfect subgroup has trivial image in a finite $p$-group.
\end{proof}

We emphasize the choice of rank for the next assertion. A later test can project a field group different from any of those used to define the numerical orbit ratio. We use that later group to measure the moving count. We test the density only once, with the full original $Q$.

\begin{proposition}\label{thm:return-decorated-coverage}
Use the stationary case and the \emph{entire} augmented measured group over the specified $L_q^0$. Then $I$ with row coefficients $\cM_y^*$ satisfies Definition~\ref{def:flags-private-stationary} with moving count $m=O_A(M)$. The original pins and stars satisfy Definition~\ref{def:flags-pairs-coverage}. In particular
\begin{equation*}
    \pi(\bar G_\xi)=S_q,\qquad
    \pi(\bar G_\xi\cap\bar G_y)=S_q\quad(y\notin J_x^+,\ \xi\text{ over }x).
\end{equation*}
This holds also when the measured action was requested at an earlier comparison over the projected image of a later field block from the same compact coordinate. Use the original comparison's stars and the requested field's rank and field size.
\end{proposition}

\begin{proof}
At each $y$ the stabilizer covers by Lemma~\ref{lem:return-decorated-coefficients}. In particular $\bar G y=Py$. The coefficient assertion there gives the fixed, hence thin, action on the perfect terminal. The moving count bound follows by Lemma~\ref{lem:return-labels-broad} applied at this high rank with no omission, using the original bare bounds of Lemma~\ref{lem:literal-field-rank}. The grades use the full kernel $P$ over $S_q$, including the scalar kernel contributed by $L$.

The pins project equivariantly onto $I$ by Lemma~\ref{lem:return-decorated-prefix}. Each stabilizer covers by the refined singleton assertion. For a prescribed pair as in the statement, represent a scalar by $l\in L$. By Lemma~\ref{lem:return-decorated-pair} choose one element of $\Pi^+$ giving the two images of $l$ on the refined pins. Use the joint image of Lemma~\ref{lem:return-decorated-coefficients} to replace that element by a member $c\in C^+$. The image of $c^{-1}l$ in $\bar G$ proves the second surjection.

The argument for the full old $Q$ in Lemma~\ref{lem:return-decorated-pair} took place before any choice of a later block. Its covering assertions restrict by inverse image to the entire original preimage over $L_q^0$, by Lemma~\ref{lem:return-system-public} and Lemma~\ref{lem:return-system-compatible}. From there the Sylow and Hall choices can be made for this field. No assertion on an arbitrary subgroup of the measured action in place of the entire action is required.
\end{proof}
\fi

\section{The width left by the original stars}\label{sec:return-stars}
\ifoutline\else

In the stationary case we can now use all the hypotheses of Proposition~\ref{thm:flags-pairs-star-width} except the support bound. That bound will follow from the row condition in exactly the measured group for which we have just proved coverage. The second step is to return to a prescribed prime lift in the original comparison, using Proposition~\ref{thm:return-lift-change}.

\begin{proposition}\label{thm:return-stars-augmented}
Suppose the hereditary row conclusion holds on the augmented measured action at the requested high field, with paired allowance $a$ and floor $D_0$. With $m=O_A(M)$ as in Proposition~\ref{thm:return-decorated-coverage}, there is a factor $F\Ge1$ with
\begin{equation*}
    \log F=O_A((m+1)\log(2q(m+2)))=O_A(x^{3/2}),
\end{equation*}
with the following property. Put
\begin{equation*}
    V_{\mathrm{aug}}=D'/D_+.
\end{equation*}
The measured module $V_{\mathrm{aug}}$ has disjoint cycle width at most $F(1+a)$ when $h\Ge F(1+a+D_0)$. The rank condition holds at the common floor for installed allowances and $D_0$ as in Definition~\ref{def:return-measured-query}. The conclusion also holds at a later compatible measurement of this exact quotient.
\end{proposition}

\begin{proof}
The original envelope preserves $D_+$ from \eqref{eq:original-stars} by Lemma~\ref{lem:return-decorated-prefix} and $D'$ by Lemma~\ref{lem:return-system-public}. On the augmented group Lemma~\ref{lem:return-decorated-coefficients} gives $E=D'$. Each position has a pin and all its pins give the same star. Thus the quotient tested in Proposition~\ref{thm:flags-pairs-star-width} is exactly
\begin{equation*}
    E\bigg/\sum_\xi E[J_{x(\xi)}^+]
          = D'\bigg/\sum_{x\in I} D'[J_x^+]=D'/D_+,
\end{equation*}
where $x(\xi)$ is the underlying bare position.

For any supported subgroup and invariant support in Definition~\ref{def:flags-private-heredity}, impose zeros off this support in Definition~\ref{def:return-measured-query}. The fixing subgroup for each term works at all its occupied positions. A paired frame of rank $a$ has total signed size $2a$, so we obtain the required signed allowance $2a$ with unchanged relative floor $D_0$.

The full augmented group and these pins satisfy the hypotheses on positions and pairs by Proposition~\ref{thm:return-decorated-coverage}. Apply Proposition~\ref{thm:flags-pairs-star-width}, absorbing the constant in the signed allowance in $F$. Its logarithm has the stated size by Lemma~\ref{lem:return-sizes-margins}. Increase the common floor constant until $F(1+a)\Le k^{1/10}$. Since $D_0\Le k^{3/4}$ we have $FD_0\Le k^{1/10+3/4}=o(h)$, giving the rank condition.

For a later compatible calculation, as in Figure~\ref{fig:reference}, take its projected $L_q^0$ in the old $Q$. Use the full earlier preimage over $L_q^0$ to make the new augmented measurement, with the row conclusion for this group. The coverage statement applies with the new field parameters and original stars. This gives the same proof even if the field of the scalar changes.
\end{proof}

For the transfer to the later prime lift we follow \citet[Appendix~O.5]{HJSub26}. We use the same prime cycles at every occurrence of the given field block. In the measured action we can choose their simultaneous lift. In the comparison requesting the width bound we have to use the lift chosen \emph{there}. To relate them we need a subgroup of the original group representing the measured linear action on the quotient.

\begin{lemma}\label{lem:return-stars-width}
Assume the conclusion of Proposition~\ref{thm:return-stars-augmented} for the projected field block of an aligned test, with width bound $b$ of installed size. Take $m_c=\lfloor h/r\rfloor$ disjoint cycles in the chosen prime block, $r=3$ if $p\ne3$ and $r=5$ otherwise. With width measured as in Definition~\ref{def:return-lift-width}, the actual prime lift $U_*$ from Lemma~\ref{lem:return-system-compatible} has width at most $b$ with $p$-kernel on $V_{\mathrm{aug}}$, also when paired with its current compact cover. In the original group it suffices to assume
\begin{equation*}
    \log(2+\dim V_{\mathrm{aug}})=o(h^2).
\end{equation*}
The original unreplicated translation spaces satisfy this bound.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{A preferred paired image.} Write $S_0\Le L_q^0\Le Q$ for the images in the old quotient and $S_p\Le S_q$ for their scalars. The field lift $L$ of Definition~\ref{def:return-measured-plane} covers $L_q^0$. Take $L_p$ minimal inside $L$ over $S_0$. It is minimal over $S_p$ since $S_0$ is. On $L_p$ consider the pair of maps to
\begin{equation*}
    S_0\times\GL(V_{\mathrm{aug}}).
\end{equation*}
This pair factors through the image of $L_p$ in the measured group. Indeed the normal Hall subgroup $A$ lies in $T$, so it is in the kernel of $\pi_b$, and acts trivially on the current coefficients by Lemma~\ref{lem:return-decorated-coefficients}. The measured group has $p$-kernel over $S_q$, so the paired image has $p$-kernel over $S_p$.

The cycles are the same permutation matrices in $S_p$ and $S_q$. On a linked half the inverse transpose and field conjugation both preserve these permutation matrices. Take a Sylow $r$-subgroup over their elementary abelian group in the measured image of $L_p$. This gives a simultaneous lift there to which the field width bound applies. Its image in the pair still maps isomorphically to the cycles. All such lifts in the pair are conjugate over the cycles by Lemma~\ref{lem:return-lift-flags}. Thus the preferred paired image has width at most $b$.

\textup{(2)}\enspace \emph{Return to the original domain.} In the original $\Gamma^\circ$ before the new equations put $X=\pi_b^{-1}(S_0)$, the group $E_p$ in Figure~\ref{fig:reference}. With $\rho_{\mathrm{aug}}$ denoting its action on $V_{\mathrm{aug}}$, take
\begin{equation*}
    \psi:X\longrightarrow S_0\times\GL(V_{\mathrm{aug}}),
    \qquad
    \psi(g)=(\pi_b(g),\rho_{\mathrm{aug}}(g)).
\end{equation*}
Even when $L_p$ was chosen on a presentation exposing private witnesses, its paired image $J$ in part 1 is contained in $\psi(X)$. Indeed the two coordinates are determined together by the top, the original slot action and the transported star sum, whose joint image is preserved by Lemma~\ref{lem:return-system-public}.

Take a minimal lift of $S_0$ inside $\psi^{-1}(J)$. Its paired image is a subgroup of $J$ covering $S_0$. Hence Lemma~\ref{lem:return-lift-flags} gives this actual lift width at most $b$ with $p$-kernel. The lift is taken before any later affine point condition.

\textup{(3)}\enspace \emph{Compare with the prescribed lift.} For Proposition~\ref{thm:return-lift-change} use $X\to S_0$, the preferred lift of part 2 and the projection of the actual $U_*$. Both lifts cover $S_0$. The kernel $T^+$ excludes $\PSL_h(p)$ by Lemma~\ref{lem:return-system-compatible}. Every nontrivial quotient of the projected $U_*$ has this section by Lemma~\ref{lem:return-sizes-minimal}, so none is a section of $T^+$.

To check \eqref{eq:lift-margins}, $m_c>12b$ by Lemma~\ref{lem:return-sizes-margins}, and with $u=\lceil\log(2+\dim V_{\mathrm{aug}})\rceil$ we have
\begin{equation*}
    4u=o(h^2),\qquad 4u<\binom h2\log p.
\end{equation*}
For the original spaces $u=O_A(k)$ by the coefficient and slot bounds in Lemma~\ref{lem:literal-field-rank}. Now Proposition~\ref{thm:return-lift-change} gives width with $p$-kernel on the projection of $U_*$. Adding the current cover on $\widehat S_0$ preserves both conclusions by Lemma~\ref{lem:return-lift-flags}, since this cover has the same map to $S_p$.
\end{proof}
\fi

\section{The subsets used in the algorithm}\label{sec:marks-ranks}
\ifoutline\else

We return from the measured action to the original group. A pin may specify a map on an entire alphabet. We will count the number of possible bare anchors, using a stabilizer calculation on the actual group to determine the subset at each anchor.

\begin{lemma}\label{lem:return-stars-ranks}
At a stationary entrance the subsets $J_x^+$ are computable in polynomial time in the original explicit group presentations and their displayed readings. There is at most one subset per bare position. At a specified anchor and its destination the augmented child can use the whole stationary maps as additional higher readings, with the required opposite linear maps determined from its data. Over the full original shared motion the resulting selections give exactly the tests of $D_+$.
\end{lemma}

\begin{proof}
For each $x$ take its point stabilizer in $T^+$. Impose the kernel on each specified stationary alphabet in turn and the kernel on each fixed-parent linear action of different characteristic. The required actions are known on the actual preceding group by Lemma~\ref{lem:literal-field-pins}. Use Proposition~\ref{thm:basics-groups-operations} for these kernels including the linear ones, and compute the two orbit sizes at each $y$. The criterion \eqref{eq:original-stars} uses just these integers. There is no loop over possible values of an alphabet map.

For a prescribed bare transport keep the stationary map at each indicated fixed pair of parents as a whole higher map. The higher motion and preceding actual path determine each affine linear map there. The prescribed child image determines any required translation. Iterate along the original path. This checks the entire required decoration without adding an opposite linear group to the list of stationary groups.

For a fixed shared value the pin is already determined by Lemma~\ref{lem:return-decorated-prefix}. Writing $x$ for the destination anchor, a lift with displacement $v$ passes its projected test exactly when
\begin{equation*}
    \operatorname{pr}_{J_x^+}v\in \operatorname{pr}_{J_x^+}d(B).
\end{equation*}
The correction by $B$ is on the left, so its displacement is added at the destination. This gives the criterion in Lemma~\ref{lem:interfaces-products-eliminate} for one correction on that whole family. By Lemma~\ref{lem:return-system-public} the condition is vanishing against $D'[J_x^+]$. The conjunction of all these projected tests is precisely vanishing against $D_+$.
\end{proof}

We finish by counting successive subset comparisons at the same grade, as in \citet[Appendix~O.2]{HJSub26}. Each is made with the old shared motion retained. In the augmented case we add the stationary readings on the specified path to the second top coordinate. In the marked case the constraint is through the compact coordinate. At the next call we recompute the groups used to choose subsets. Thus we must compare the orbits for two different vertical groups.

We count by the sizes of $T^+$-orbits. On each retained position the $T^+$-orbit shrinks at every augmented step and never grows at a marked step. The larger $\cR$-orbits rule out consecutive marked steps.

\begin{lemma}\label{lem:return-stars-progress}
Follow one translation at a fixed height and grade through its actual subset calls. Compare the homogeneous groups \emph{before} each new zero test. Write $R,Z,\cR,T^+$ for the groups of Definition~\ref{def:return-system-side} at any entrance, with subscript $1$ for its child. For a retained bare position put
\begin{equation*}
    v(y)=\log|\cR y|,\qquad w_o(y)=\log|T^+y|.
\end{equation*}
Here $w_o$ is an orbit logarithm, independent of the parameter $w$ of the scalar rank estimate. One has $v\Ge w_o$ and $v$ is nonincreasing along these calls.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At a marked child, $v_1=w_{o,1}\Le w_o$ on every retained position.
\item At an augmented child, $v=w_o$ at entrance and $w_{o,1}\Le w_o-\epsilon k$ on every retained position.
\item Thus along a branch there are $O_A(\alpha^{-2})$ nontrivial subset continuations in this run. This count does not prescribe an extra solve for each scalar or orbit.
\end{enumerate}
\end{lemma}

\begin{proof}
The child retains every earlier top coordinate. Its projection to the same compact coordinate is a subgroup of the previous projection. By Lemma~\ref{lem:return-sizes-retained},
\begin{equation*}
    R_1\Le R,\qquad R_1\cap Z\Le Z_1.
\end{equation*}
The child preimage $\cR_1$ projects into $\cR$, giving $v_1(y)\Le v(y)$ on the same old addresses. The displayed inclusions alone give no bound on $w_{o,1}$, so we compare the $p$-cores separately for the two kinds of selection.

\textup{(1)}\enspace \emph{Fix a top list.} After the split of Lemma~\ref{lem:return-marked-outer}, the list $F$ is prescribed through the compact top. The preimage of $Z\times1$ fixes it since $Z$ is trivial in $Q$. Thus the literal child keeps this whole preimage, including $T$. The image of $R_1$ in $Q$ lies in $Q_F$ and hence in $Q_F^\infty$ by perfection. For $y\in J_F$ this image preserves the old class $T^+y$. In the child put
\begin{equation*}
    U=\nu^{-1}((R_1\cap Z)\times1).
\end{equation*}
This group contains $T$ and is normal in $T^+$ and $\cR_1$. Indeed $R_1$ is normal in the new compact projection, which contains $Z$, and $Z$ is normal in the old projection. Thus $[R_1,Z]\Le R_1\cap Z$.

On the $U$-orbits in $T^+y$, the $T^+$-action is transitive and is a $p$-group action, since $T\Le U$. The $\cR_1$-action on the same set of orbits factors through $R_1$ since $T\Le U$. By the commutator inclusion it centralizes the $T^+$-action. A permutation group centralizing a transitive group acts semiregularly, since fixing one point forces fixation of all its translates. Its order therefore divides the degree, here a power of $p$. The image of the perfect $R_1$ in this group must be trivial. Consequently
\begin{equation*}
    \cR_1 y=Uy=T_1^+y\subseteq T^+y,
\end{equation*}
where $U\Le T_1^+\Le\cR_1$ by the intersection inclusion above.

\textup{(2)}\enspace \emph{Fix a decorated position.} Here stationarity gives $v=w_o$. Choose $\xi$ over $x$. By Lemma~\ref{lem:literal-field-pins}, the entering child uses the original permitted preimage over the bare transport, with the indicated stationary maps kept on top. Before imposing any of its new zeros this compact projection contains the projection $R_b$ of $(\cR)_\xi$. By Lemma~\ref{lem:return-decorated-prefix}, $R_b$ maps onto $Q$ with kernel in $Z$.
Its stable derived group maps onto $Q$ with $p$-group kernel. Every nontrivial quotient of this perfect group contains an old heavy simple section. Indeed after factoring out the image of the solvable kernel one obtains a quotient of $Q$, and a solvable perfect group is trivial. Apply part 2 of Lemma~\ref{lem:return-sizes-retained} inside the child's compact projection to obtain $R_b^\infty\Le R_1$. Hence $R_1$ maps onto $Q$. The image of $Z_1$ is normal in $Q$ and is a $p$-group, so it is trivial since $O_p(Q)=1$. Together with $R_1\cap Z\Le Z_1$ this gives
\begin{equation*}
    Z_1=R_1\cap Z.
\end{equation*}
We check $T_1^+\Le U_x$ on the original observations. First $\cR_1$ fixes the bare anchor and its stationary maps, the latter because they are included on the child top outside the compact coordinate. For a required opposite linear action at a fixed parent, the linear map is determined by the top and preceding designated data as in Lemma~\ref{lem:return-stars-ranks}. Its homomorphism on $\cR_1$ is trivial on the child top kernel, since there the old top is identity and the designated parent is fixed.
It therefore factors through $R_1$. Its image cannot contain any defining heavy factor of $R_1$ by Lemma~\ref{lem:return-sizes-valuation} and Lemma~\ref{lem:return-sizes-margins}. Hence this linear image is trivial by Lemma~\ref{lem:return-sizes-retained}. Apply this in parent order. Thus $\cR_1$ fixes the actual decoration, and $T_1^+$ also lies over $Z$ in the old top by the equality for $Z_1$. This proves the inclusion. For each retained $y$ the star condition in \eqref{eq:original-stars} now gives
\begin{equation*}
    |T_1^+y|\Le |U_x y|\Le 2^{-\epsilon k}|T^+y|.
\end{equation*}

\textup{(3)}\enspace \emph{Count.} Follow a surviving position $y$ through any finite segment ending in a nonempty selection. Write $w_{\mathrm{start}}$ for its initial $w_o(y)$. Count the augmented and marked steps by $n_a$ and $n_m$. By parts 1 and 2 the logarithm $w_o(y)$ never increases and drops by at least $\epsilon k$ at each augmented step. A marked step gives $v_1=w_{o,1}$ on \emph{all} retained positions, so no two marked steps are consecutive. Therefore
\begin{equation*}
    n_m\Le n_a+1,\qquad
    n_a+n_m\Le 1+2\Bigl\lfloor\frac{w_{\mathrm{start}}}{\epsilon k}\Bigr\rfloor.
\end{equation*}
This is $O_A(\alpha^{-2})$ since $w_{\mathrm{start}}=O_A(k)$ by Lemma~\ref{lem:literal-field-rank} and $\epsilon\asymp_A\alpha^2$. The bound applies to every such segment, proving termination. Empty or final calls add at most a constant.
\end{proof}

For both choices of subsets we have accounted for $D'/D_+$. The new calls are on the original maps, and all the widths refer to actual prime lifts there. The next chapter treats the quotient $D/D'$ left by the earlier affine conditions. For this we must keep the groups on which each condition was first imposed.
\fi
\space%
\fi

\ifnum\LastChapter>56
\chapter{The constraints from earlier equations}\label{ch:earlier}
\ifoutline\else
The tests on the subsets of Chapter~\ref{ch:marks} use the corrections available in the envelope. In the original problem a correction must still satisfy the earlier equations. On the shared kernel of a translation comparison, let $P_B$ be the translation image in the envelope and $d(A_0)$ that in the true group. The quotient $P_B/d(A_0)$ measures the loss of corrections. Its dual is the last term of
\begin{equation}\label{eq:two-remainders}
   0\longrightarrow D'/D_+\longrightarrow D/D_+
                      \longrightarrow D/D'\longrightarrow0.
\end{equation}
We have bounded the width of the first term, subject to a condition on rows. Here we bound the width of the last term by a maximum of earlier bounds on first terms. The argument will apply also at the entrance to a packet, where we have only the last term to consider.

We follow \citet[Appendix~O.8]{HJSub26} in keeping the earlier equations in order. We construct a flag for a Sylow normalizer and change the lift of the prime group twice to use that flag. The two changes concern different spaces. In particular the second one concerns the whole quotient $D/D'$.

Finally we put the two contributions together on the original positions. This will give all the conclusions required in Chapter~\ref{ch:entrance} under one quantitative form of the row condition. We will see why a long history of affine point tests is consistent with the bound on the lengths of the lists used by the algorithm.
\fi

\section{The Sylow groups at the original comparison}\label{sec:return-ordered}
\ifoutline\else

We must remember which maps determined each of the old affine tests. It is possible to lose the action on such a test by projecting away a private comparison. We therefore begin on the original reference with all the required actions still available. We use the notation of Chapter~\ref{ch:measurements}, with $V$ reserved for the true top kernel.

\begin{definition}\label{def:return-ordered-reference}
At a translation comparison over $\F_p$ keep the original envelope $\Gamma^\circ$, its true subgroup $\Gamma$ and the maps $\nu,\sigma,m,d$. Write $T,V$ for the kernels of the top $\nu$ in $\Gamma^\circ,\Gamma$, respectively. Similarly $B,A_0$ are the kernels of the shared motion $\sigma$. We allow also the packet entrance of Proposition~\ref{prop:literal-packets-coprime}, before the new packet tests. In either case $A_0=B\cap V$, $m(A_0)=1$ and $m(B)$ has order prime to $p$. Define
\begin{equation*}
    P_B=d(B\cap\ker m),\qquad
    D=d(A_0)^\perp,\qquad D'=P_B^\perp.
\end{equation*}
The affine law gives $d(gbg^{-1})=m(g)d(b)$ for $g\in\Gamma^\circ$ and $b\in B\cap\ker m$. Thus $d(A_0)\Le P_B$, with $P_B$ invariant under $m(\Gamma^\circ)$ and $d(A_0)$ under $m(\Gamma)$. In a translation comparison $P_B=d(B)$.

The \emph{ordered clauses} are the earlier affine point conditions retained on the one designated reference, in their original order. The $j$-th, of prime characteristic $p_j$, has an affine space of direction $W_j$ over $\F_{p_j}$ and a designated point $u_j$. Its action is defined on the subgroup satisfying the preceding clauses. Imposing the clause means fixing $u_j$.

Every element of the true homogeneous group satisfies every clause. The envelope omits only the ordered clauses on this reference. Other completed copies retain their original predicates. Keep the readings determining the earlier shared actions, their raw slots, their linear transports and their displacements on this same reference.

Let $\theta$ denote the simultaneous action on the following original observations.
\begin{itemize}[leftmargin=1.8em]
\item Include the current shared movement and the observations determining the current slot action and displacements. Record the shared movement by the family of individual decorated paths through its height and by its top. Include these paths even where no current coefficient is supported.
\item For each ordered clause include its earlier designated shared observations, the decorated raw slots with their indicated coefficient readings and the used prefixes and qualifiers. Include required pairs as joint observations with their aligned higher coordinates.
\end{itemize}
Use each path with its genuine occupied parents and indicated endpoint maps, including a whole map when used to determine a coefficient. Include its permitted transported copies, with maps at the destination read by left composition. Derived readings already determined by these data require no extra coordinates.

Let $\Omega$ be the disjoint union of these families of observations. Thus $\theta(T)$ acts faithfully on $\Omega$. One point of $\Omega$ can be a decorated slot or a required pair. It need not prescribe the simultaneous movement at any other slots. We do not include the vectors of an earlier direction as new points of $\Omega$. This use of $\theta$ in the proof requires no enumeration of $\Omega$.
\end{definition}

We use one joint image on all of $\Omega$. The equality of orbits we obtain for the two Sylow groups is an equality at each point of $\Omega$. Even when the points include all the required pairs, this need not give equality of the two images.

\begin{lemma}\label{lem:return-ordered-observations}
Choose $\Pi\in\operatorname{Syl}_p(V)$ inside $\Pi^\circ\in\operatorname{Syl}_p(T)$. Subscripts $t,e$ denote true and envelope. Set
\begin{equation*}
    Q_e=\theta(\Pi^\circ),\qquad Q_t=\theta(\Pi),\qquad
    \cN=N_\Gamma(\Pi).
\end{equation*}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item On each indicated decorated reading, including the required joint readings and their prefixes, the $\Pi$-orbit equals the $\Pi^\circ$-orbit.
\item Inside $\theta(T)$ the subgroup preserving each of these $Q_t$-orbits setwise is precisely $Q_e$. In particular $\theta(\cN)$ normalizes $Q_e$.
\item The action of clause $j$ is defined on the part $Q^{(j-1)}$ of $Q_e$ that has passed its predecessors. Its direction $W_j$ is a module for this part and for $\cN$. With $d_{\mathrm{ord}}$ clauses, their successive point stabilizers give a chain
\begin{equation}\label{eq:clause-chain}
    Q_e=Q^{(0)}\Ge Q^{(1)}\Ge\cdots\Ge Q^{(d_{\mathrm{ord}})}=Q_t,
\end{equation}
normalized by $\theta(\cN)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Use the actual narrowings.} By part 2 of Proposition~\ref{prop:literal-state-boundary} the joint image keeps the single and paired narrowings, with their actual higher movement and the prescribed reference. At top identity the $T$- and $V$-orbits on each such decorated observation therefore coincide. In detail, use the true lift of the whole indicated reading with the same top.
It has top identity. Its local maps give the same transport at every indicated operand of this observation, also when composed on the left at an already transported occurrence. Prefix readings follow by projection. The coefficient transports are determined by the included stationary maps or the indicated affine data by Lemma~\ref{lem:literal-state-coefficients}.

The stabilizer of a decorated reading at top identity is subnormal in $T$ by part 3 of Lemma~\ref{lem:literal-state-coefficients} and Lemma~\ref{lem:interfaces-model-kernel-order}, including on a prescribed pair. To see why the order matters, at a stationary role fix the whole map at the fixed parent. For an affine role take the prescribed linear part first if required, and then the child displacement, a homomorphism when the linear part is identity.
The higher coordinates of a designated earlier reference use their own indicated predecessors. A transport of the address or its label determined by these maps adds no further condition. Each designated additional map uses its own kernel in this order. Intersecting the chain with $V$ gives the same subnormality there.

For a subnormal point stabilizer, a Sylow $p$-orbit has size the $p$-part of the full orbit. Indeed the Sylow group intersects that stabilizer in a Sylow subgroup by induction along its chain. Thus the two Sylow orbits are nested with equal size. This argument is on each actual observation, and makes no assertion about a new joint realization on their entire union.

\textup{(2)}\enspace \emph{Orbit preserver.} Let $J$ be the subgroup of $\theta(T)$ preserving each $Q_t$-orbit setwise. Part~1 gives $Q_e\Le J$. For each $\omega\in\Omega$ we have
\begin{equation*}
    [J:J_\omega]=|J\omega|=|Q_t\omega|.
\end{equation*}
This index is a power of $p$. Moreover $J_\omega$ is subnormal in $J$. Take the image of the chain for $T_\omega$ from part 1 and intersect it with $J$.

Any element of $J$ of order prime to $p$ lies in $J_\omega$. Indeed in a chain from $J_\omega$ up to $J$ with each group normal in the next, every successive index is a power of $p$. Descending from $J$, the element has trivial image in each successive quotient and thus belongs to the next smaller group.

This holds for every $\omega$, so the element acts trivially on $\Omega$ and is the identity. By Cauchy's theorem $J$ is a $p$-group. Since $Q_e$ is Sylow in $\theta(T)$ it equals $J$.

Finally $\cN$ normalizes $T$ and $\Pi$, and transports the system of observations. It therefore permutes the $Q_t$-orbits and normalizes their setwise preserver. This proves the required normalization downstairs even though the choice of $\Pi^\circ$ upstairs was arbitrary subject to containment.

\textup{(3)}\enspace \emph{Operate in order.} By Remark~\ref{rem:literal-affine-order} the old affine action on its predecessor group is read from its original shared movement and raw linear and affine maps. Beginning with the first clause, the kernel of $\theta$ in $T$ acts trivially on the grade and hence passes the condition. Induct to obtain an action through $\theta$ at each step and set
\begin{equation*}
    Q^{(j)}=\{g\in Q^{(j-1)}:g u_j=u_j\}.
\end{equation*}
Since $\cN\Le\Gamma$ fixes every $u_j$, conjugation preserves these stabilizers, with its action on each direction given by the linear part.

The final subgroup contains $Q_t$. For an element of this subgroup take any lift in $\Pi^\circ$. The factorization at each step shows in turn that the lift passes every earlier condition. Thus the final subgroup lies in $\theta(V)$ by part 2 of Proposition~\ref{prop:literal-state-boundary}. It is a $p$-group containing a Sylow $p$-subgroup of $\theta(V)$, so it equals $Q_t$.
\end{proof}
\fi

\section{The flag on the space of lost corrections}\label{sec:earlier-filtration}
\ifoutline\else

We shall refine \eqref{eq:clause-chain} so that each successive quotient is visible in one earlier direction. In a characteristic different from $p$ we can lift an invariant vector to an invariant representative on raw slots. In characteristic $p$ the point condition can cut down the group. We use the action on the dual of the direction to obtain the required flag in this case.

\begin{lemma}\label{lem:return-ordered-filtration}
With $\cN=N_\Gamma(\Pi)$ as in Lemma~\ref{lem:return-ordered-observations}, there is a natural $\cN$-isomorphism
\begin{equation*}
    D/D'\ \cong\ (P_B/d(A_0))^*.
\end{equation*}
The ordered contribution $D/D'$ has a finite $\cN$-invariant filtration. Its nonzero layers are subquotients of $W_j^*$ for the older clauses with $p_j=p$, on their genuine predecessor domains restricted to $\cN$. Moreover
\begin{equation*}
    \dim_{\F_p}(D/D')\Le\sum_{j:\,p_j=p}\dim_{\F_p}W_j.
\end{equation*}
In particular $D/D'=0$ if there are no such clauses.
\end{lemma}

\begin{proof}
Use the chain of Lemma~\ref{lem:return-ordered-observations}. For the clause at step $j$ abbreviate $Q'=Q^{(j-1)}$, $W=W_j$ and $u=u_j$. Here $gu$ uses the affine action at the specified point and $gw$ for $w\in W$ its linear part.

\textup{(1)}\enspace \emph{A different prime makes no drop.}
Suppose $p_j\ne p$. The $p$-group $Q'$ has an affine fixed point $v$, the average of the translates of any point over $Q'$. Since $Q_t$ fixes the tested point $u$, it fixes $w=u-v\in W$.

By Remark~\ref{rem:literal-affine-order}, $W$ is a subquotient of the earlier raw slot module or its dual on this very predecessor group. Write $W=L/L'$ in that presentation. Lift $w$ to $w_0\in L$ and take
\begin{equation*}
    \widetilde w=\frac{1}{|Q_t|}\sum_{g\in Q_t}g w_0.
\end{equation*}
This is a $Q_t$-fixed representative of $w$, since $Q_t\Le Q'$ and $|Q_t|$ is invertible in $\F_{p_j}$.

Let $g\in Q'$ and let $i$ be a raw slot. Part 1 of Lemma~\ref{lem:return-ordered-observations} gives $g_i\in Q_t$ with the same destination $g i$ and the same coefficient transport there, also on duals by inverse transpose. Hence
\begin{equation*}
    (g\widetilde w)_{g i}=(g_i\widetilde w)_{g i}=\widetilde w_{g i}.
\end{equation*}
As $i$ ranges over the slots all destinations are covered. Thus $Q'$ fixes $\widetilde w$, hence $w$ and $u$. We have $Q^{(j)}=Q'$. The witnesses $g_i$ can differ from one slot to the next.

\textup{(2)}\enspace \emph{The same prime gives elementary drops.}
Suppose $p_j=p$. Starting with $W_0'=W$ put
\begin{equation*}
    W_{i+1}'=\Span_{\F_p}
      \{g w-w:g\in Q',\ w\in W_i'\},
\end{equation*}
using the linear parts. Each space is $Q'$-invariant and $\cN$-invariant since $\theta(\cN)$ normalizes $Q'$. Whenever $W_i'\ne0$, the number of fixed points of $Q'$ on $(W_i')^*$ is divisible by $p$, since every nonsingleton orbit has size divisible by $p$. Zero is fixed, so there is a nonzero invariant functional $f_i$ on $W_i'$. Then
\begin{equation*}
    W_{i+1}'\Le\ker f_i<W_i'.
\end{equation*}
Thus the series reaches zero in at most $\dim W$ steps. The chosen functional need not be invariant under $\cN$. The subspace $W_{i+1}'$ used for the next step is independent of the choice.

Put
\begin{equation*}
    J_i=\{g\in Q': gu-u\in W_i'\}.
\end{equation*}
These are stabilizers modulo $W_i'$ and run from $Q'$ to $Q^{(j)}$. Each is normalized by $\theta(\cN)$ since $\cN$ fixes $u$. We obtain a homomorphism
\begin{equation*}
    J_i\longrightarrow W_i'/W_{i+1}',\qquad g\longmapsto (gu-u)+W_{i+1}'.
\end{equation*}
Indeed for $g,h\in J_i$ the affine law gives
\begin{equation*}
    ghu-u=(gu-u)+g(hu-u)
        \equiv(gu-u)+(hu-u)\pmod {W_{i+1}'}.
\end{equation*}
The kernel of the homomorphism is $J_{i+1}$ and the map is equivariant for conjugation by $\cN$, since every element of $\cN$ fixes $u$. Thus the steps of this refined chain have elementary abelian quotients before duality.

\textup{(3)}\enspace \emph{Restrict the current shared motion.}
The observations include the whole current shared motion $\sigma$. In $Q_e$ intersect every subgroup of the refined chain with the kernel of $\sigma$. This kernel is normalized by $\theta(\cN)$, as $\sigma$ is a group action determined by the observations. On this intersection the current linear action is trivial. Indeed it gives a $p$-group image in $m(B)$, of order prime to $p$. Thus the current displacement $d$ is a homomorphism there and is $\cN$-equivariant by affine conjugation. The images at the two ends are
\begin{equation*}
    d(\Pi^\circ\cap B)=P_B,\qquad d(\Pi\cap A_0)=d(A_0).
\end{equation*}
Indeed an element of $Q_e$ with shared identity lifts to $\Pi^\circ\cap B$ and an element of $Q_t$ with shared identity lifts to $\Pi\cap A_0$. For the first equality $\Pi^\circ\cap B$ is Sylow in $B$, lies in $\ker m$, and is Sylow also in $B\cap\ker m$. The latter's translation image is a $p$-group. The other equality follows by the same Sylow argument with $\Pi$ and $A_0$.

Discard the repeated subgroups from part 1. For consecutive subgroups $K\Ge K'$ after intersection, the old and current displacements give the two maps
\begin{equation*}
    W_i'/W_{i+1}'\ \longleftarrow\ K/K'\ \longrightarrow\ d(K)/d(K').
\end{equation*}
The first is injective by part 2, and the second is surjective. Both are $\cN$-equivariant. This gives the required layers on $P_B/d(A_0)$ before duality.

Finally restrict functionals in $D$ to $P_B$. The kernel is $D'$ and the image is $(P_B/d(A_0))^*$ since linear functionals extend. Each $W_i'/W_{i+1}'$ at a given $j$ is used at most once, so the dimensions at that step sum to at most $\dim W_j$. Dualizing the filtration gives both assertions.
\end{proof}

\begin{remark}\label{rem:return-ordered-pair}
Here is a point condition for which the inclusion at one step of \eqref{eq:clause-chain} is strict despite agreement on all pairs of decorated rows. Take $T=\F_3^3$ and $V=\{x:\sum_i x_i=0\}$. Let $T$ shift the three rows of a three-by-three array separately by $x_i$, with column labels $j\in\F_3$. The third coordinate can always be chosen to give zero sum. Thus $T$ and $V$ project to the same group on the complete shifts of any two rows. Over $\F_3$ the permutation module on this array has the quotient
\begin{equation*}
    s_i=\sum_j z_{ij},\qquad t=\sum_{i,j}j z_{ij},
    \qquad x(s,t)=\Bigl(s,t+\sum_i x_i s_i\Bigr).
\end{equation*}
Indeed the change of index $j\mapsto j+x_i$ adds $x_i s_i$ to the first moment of row $i$. A unit entry at $(i,0)$ supplies the corresponding unit vector in $s$, and the difference of unit entries at $(1,1)$ and $(1,0)$ supplies $t$ independently. The point $((1,1,1),0)$ has stabilizer $V$, of index three.

Every $V$-fixed vector on the original array has constant rows and is fixed by $T$. In characteristic three this property was lost on passing to the quotient. In a different characteristic it passes to every subquotient by averaging, exactly the step in Lemma~\ref{lem:return-ordered-filtration} which requires $p_j\ne p$.
\end{remark}
\fi

\section{Projecting a later test to its earlier groups}\label{sec:earlier-history}
\ifoutline\else

For the rest of the width argument we fix a test on a subgroup reached later in the comparison. One element of this group can be used in several earlier actions. We need the agreement of the actions on each space common to two of these earlier comparisons. We also need to record the group on which each of these actions was originally defined.

\begin{definition}\label{def:return-ordered-history}
Within one invocation of the construction of Chapter~\ref{ch:kernel}, retain the actual earlier comparisons from which the ordered point predicates of the designated reference arose. Index a comparison by $a$ in order of first formation. Use subscripts $a$ for its groups and spaces before its own new equations. The following are the two possible sources of a completed grade.
\begin{itemize}[leftmargin=1.8em]
\item At a translation comparison put $Z^{\mathrm{ret}}_a=D_a/D_{+,a}$. Here $D_{+,a}$ is the sum for the original subset selections. It is zero when the defining residual is trivial.
\item At a comparison with the prime-to-characteristic linear packet use $Z^{\mathrm{ret}}_a=D_a/D'_a$, computed before the new packet pins.
\end{itemize}
Thus $Z_a^{\mathrm{ret}}$ is the dual of the remaining direction before taking its successive grades. On its predecessor group the direction of a completed affine grade is an invariant subquotient of the corresponding return or its dual. Follow each ordered clause at the entrance of $a$ back to the earlier comparison where its direction arose. Include a completed grade even on a fiber still being processed. Neither its later unfinished grades nor private witnesses of an unfinished projection are available.

For a current test of characteristic $p$ make the aligned choice of Lemma~\ref{lem:return-system-compatible} once, in the preserving preimage. Use its actual nested prime lift $U_*$, the scalar $S=\SL_h(p)$ and the $m_c=\lfloor h/r\rfloor$ cycles of Lemma~\ref{lem:return-stars-width} on $S$, of length $r=3$ if $p\ne3$ and $r=5$ otherwise.

For each required earlier reference let $U_a$ be the image of $U_*$ in the true group $\Gamma_a$, retaining the same compact coordinate. A live reference uses the actual predecessor domain. A completed product uses the full joint preimage of its recorded exterior. Take a projection needed for a test while its action is still retained. Follow the designated reference or a role that has already been fixed. For example, in a product indexed by a moving list $F$, the projection giving the internal action at $F$ is a group homomorphism only on the stabilizer of $F$. These comparisons and projections are the \emph{history} for this test.
\end{definition}

The image $U_a$ just defined retains the entire compact coordinate. It need not normalize the Sylow subgroup used to prove Lemma~\ref{lem:return-ordered-filtration}. In the next argument $H_a$ will denote a second lift at $a$, chosen in a normalizer. Figure~\ref{fig:ordered} records the two uses of Proposition~\ref{thm:return-lift-change}.

\begin{figure}[htbp]
  \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
    cell/.style={draw=Ink!33,rounded corners=2pt,fill=Ink!2,minimum width=3.13cm,minimum height=0.94cm},
    step note/.style={font=\footnotesize,text=Ink,inner sep=3pt}]
    \node[anchor=east] at (-1.96,0) {actual lift $U_a$};
    \node[anchor=east] at (-1.96,-2.1) {auxiliary lift $H_a$};
    \node[cell] (au) at (0,0) {$W_j\quad(p_j=p)$};
    \node[cell] (ah) at (0,-2.1) {$W_j\quad(p_j=p)$};
    \node[cell] (bh) at (6.42,-2.1) {$D_a/D'_a$};
    \node[cell,draw=Accent!70,fill=Accent!6] (bu) at (6.42,0) {$D_a/D'_a$};
    \draw[gi arrow] (au)--node[step note,right] {first change} (ah);
    \draw[gi arrow] (ah)--node[step note,above] {dual layers}node[step note,below] {maximum} (bh);
    \draw[gi arrow] (bh)--node[step note,left] {second change} (bu);
\end{tikzpicture}
\space%
  \caption{Transfer of a width bound at comparison $a$. Each arrow is an implication for the bounds on the displayed modules. The lower horizontal arrow uses the filtration of Lemma~\ref{lem:return-ordered-filtration}.}
  \label{fig:ordered}
\end{figure}

\begin{lemma}\label{lem:return-ordered-archive}
Consider a comparison $a$ of characteristic $p$ in this history. Write $S_{0,a}$ for the compatible prime image in its old $Q_a$. At this entrance put
\begin{equation*}
    E_a=(\pi_{b,a}|_{\cR_a\cap\Gamma_a})^{-1}(S_{0,a}),
    \qquad T_a^*=T_a^+\cap\Gamma_a.
\end{equation*}
Here $\pi_{b,a}$ is the quotient by $T_a^+$ on the preimage of the old pure residual. The same top preimages apply to a packet. The group $E_a$ is taken \emph{before} any of the new equations of $a$.

Suppose the directions $W_j$ of all earlier ordered clauses at this entrance with $p_j=p$ have width at most $b$ with $p$-kernel under the actual $U_a$ paired with $S_{0,a}$. Take $b$ of installed size. Then $D_a/D'_a$ has width at most $b$ with $p$-kernel under that same paired action. An empty set of relevant clauses allows $b=0$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Common group for both changes.} By Lemma~\ref{lem:return-system-compatible} we have surjections
\begin{equation*}
    E_a\xrightarrow{\ \pi_{b,a}\ }S_{0,a}\longrightarrow S.
\end{equation*}
The first has kernel $T_a^*$, an extension of $V_a$ by the old $p$-core. The only exclusion we need on $T_a^*$ is that it has no $\PSL_h(p)$ section. This uses the attained top and the vertical bounds, valid also for a packet before pinning by Lemma~\ref{lem:literal-state-vertical}.

The \emph{second} map has $p$-group kernel. The actual $U_a$ lies in $E_a$, maps onto $S_{0,a}$ and is minimal over $S$. Indeed any proper subgroup of this image mapping onto $S$ would pull back to a proper subgroup of $U_*$ with the same scalar projection.

Choose $\Pi\in\operatorname{Syl}_p(V_a)$ and put $\cN=N_{\Gamma_a}(\Pi)$ as in Lemma~\ref{lem:return-ordered-observations}. For $e\in E_a$, both $\Pi$ and $e\Pi e^{-1}$ are Sylow subgroups of $V_a$, since $V_a$ is normal in $E_a$. Choose $v\in V_a$ with $v\Pi v^{-1}=e\Pi e^{-1}$. Then $v^{-1}e\in E_a\cap\cN$, giving
\begin{equation*}
    E_a=V_a(E_a\cap\cN).
\end{equation*}
Since $V_a\Le T_a^*$, the group $E_a\cap\cN$ still maps onto $S_{0,a}$. Choose $H_a$ there minimal over $S$. It covers $S_{0,a}$ since this image is itself minimal over $S$. This auxiliary choice at the old comparison needs only the prime preimage. The actual $U_a$ still comes from a nested choice in the later field lift.

Every nontrivial quotient of either $H_a$ or $U_a$ has a $\PSL_h(p)$ section by Lemma~\ref{lem:return-sizes-minimal}. No such quotient is isomorphic to a section of $T_a^*$.

The modules below use original unreplicated slots. By Remark~\ref{rem:literal-affine-order} and Lemma~\ref{lem:literal-field-rank}, $\log(2+\dim W_j)$ and $\log(2+\dim(D_a/D'_a))$ are $O_A(k)=o(h^2)$. Hence the inequalities of \eqref{eq:lift-margins}, including $m_c>12b$, follow as in Lemma~\ref{lem:return-stars-width}. Use the same rank, cycles and bound in both directions.

\textup{(2)}\enspace \emph{First change, on the older directions.} Each $W_j$ is an $E_a$-module. Indeed the true $\Gamma_a$ satisfies all preceding conditions on its designated reference, so it acts on this grade and fixes its tested point. That action is still available through the old shared movement and original readings by part 4 of Proposition~\ref{prop:literal-state-boundary}. The assertion uses only the domain of $j$ after its predecessors. It imposes no newer point tests on $E_a$.

For each $W_j$ of characteristic $p$ apply Proposition~\ref{thm:return-lift-change} with
\begin{equation*}
    X=E_a,\qquad T=T_a^*,\qquad L=U_a,\qquad Y=H_a.
\end{equation*}
By hypothesis the paired image under $U_a$ on $S_{0,a}$ and $W_j$ has $p$-kernel over $S$ and width at most $b$. We obtain both conclusions under $H_a$.

\textup{(3)}\enspace \emph{One filtration and one cycle group.} Since $H_a\Le\cN$, it preserves the filtration of $D_a/D'_a$ in Lemma~\ref{lem:return-ordered-filtration}. Its layers are subquotients of the $W_j^*$ of part 2. Hence by Lemma~\ref{lem:return-lift-flags} each has the asserted bound paired with $S_{0,a}$.

Apply the flag assertion of the same lemma to the whole filtration. A single simultaneous lift in the paired image projects to simultaneous lifts on every layer. The bound on the entire ordered quotient under $H_a$ is therefore $b$, independently of the number of clauses or layers.

\textup{(4)}\enspace \emph{Second change, on the original ordered quotient.} The two original translation images defining $D_a/D'_a$ are invariant under $E_a$. Thus we can apply Proposition~\ref{thm:return-lift-change} to \emph{this whole quotient} with
\begin{equation*}
    X=E_a,\qquad T=T_a^*,\qquad L=H_a,\qquad Y=U_a.
\end{equation*}
This gives the conclusion. The intermediate flag only needed to be $H_a$-invariant. The proof uses no compatibility of $H_a$ with preferred lifts at any other comparison.
\end{proof}
\fi

\section{The maximum of the earlier widths}\label{sec:earlier-ordered}
\ifoutline\else

We can now induct on the time at which a comparison was formed. Two different comparisons may have the same original shared height. The strict order we use here is that each point condition in force at a comparison must have been introduced earlier. We continue to fix the later test and its actual lift $U_*$.

\begin{proposition}\label{thm:return-ordered-ordered}
Fix a heavy defining factor in an actual aligned test of characteristic $p$. Assume the marked sum at each required moving comparison and the augmented width estimate at each required stationary comparison $c$ over the compatible field image, with bound $b_c$ of installed size. For a source $a$ of characteristic $p$ go back to the source of each earlier clause of characteristic $p$, and repeat this operation. Let $\cS_p(a)$ consist of the stationary translation sources thus used, including $a$ itself if it is one. Put
\begin{equation*}
    b(a)=\max\bigl(\{0\}\cup\{b_c:c\in\cS_p(a)\}\bigr).
\end{equation*}
Then $Z^{\mathrm{ret}}_a$ under $U_a$ has width at most $b(a)$ with $p$-kernel, paired with the projected prime cover. The same holds on every required invariant subquotient at this test and its dual and when paired back with the original current compact cover. These bounds supply the support test at the chosen factor when the uniform maximum is within its allowance. There is no condition on an increase of shared height for an ordered clause.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Sources and projections.} Take the return spaces of Definition~\ref{def:return-ordered-history}. At a translation this follows from Lemma~\ref{lem:interfaces-products-eliminate}, which computes the image on the whole shared movement. At a prime-to-characteristic packet it follows from Proposition~\ref{prop:literal-packets-coprime} with the original $P_B$. The active comparison uses such a packet by Lemma~\ref{lem:literal-packets-anchor}.
Its internal translation comparisons have their own translation returns. By Remark~\ref{rem:literal-affine-order} only the completed grades on the remaining fiber add ordered clauses. The data at a comparison are frozen before the first of its own new point conditions. Thus every clause entering the filtration there comes from a strictly earlier comparison.

The projection needed for an earlier grade is made on the original reference left by its predecessors. For a completed product the joint preimage exists over the entire recorded exterior by Lemma~\ref{lem:interfaces-products-independence}. For a live grade use the earlier actual reference by Proposition~\ref{prop:literal-state-boundary}, including the already imposed point tests. This works before later forgetting of any needed projection. In particular the action induced on that grade by a current true element is the action through these original data.

\textup{(2)}\enspace \emph{Induction with the actual scalar.} Keep the same $U_*$ throughout. For each surviving earlier comparison of characteristic $p$, Lemma~\ref{lem:return-system-compatible} applies before any projection to an auxiliary witness group. If the earlier defining residual is trivial there can be no such later heavy factor retained on this compact coordinate at the same cut, by Lemma~\ref{lem:return-sizes-retained}. If a component is read only through a vertical action excluding the prime simple section, its image of $U_*$ is trivial by Lemma~\ref{lem:return-sizes-minimal}. The history excludes clauses dropped at a restart.

Induct in order of formation. The base for the ordered part is Lemma~\ref{lem:return-ordered-filtration}. With no earlier clause of characteristic $p$ we have $D_a/D'_a=0$, even if there are clauses of other characteristics.

Suppose a clause $j$ at $a$ with $p_j=p$ comes from $c$. Its direction $W_j$ on the predecessor group is a subquotient of the return at $c$, using duality if necessary. The actions of $U_*$ on it through $U_c$ and through $U_a$ agree by part 1. Denote this action by $\rho_j$. Write $\lambda_c:U_*\to S_{0,c}$ and $\lambda_a:U_*\to S_{0,a}$ for the two prime projections. To change the paired coordinate, take the following images of the \emph{same} $U_*$. The arrows forget one coordinate.
\begin{equation*}
    (\lambda_c,\rho_j)
       \ \longleftarrow\
    (\lambda_c,\lambda_a,\rho_j)
       \ \longrightarrow\
    (\lambda_a,\rho_j).
\end{equation*}
By induction and Lemma~\ref{lem:return-lift-flags} the left image has $p$-kernel over $S$ and width at most $b(c)$. The additional coordinate $\lambda_a$ has the same map to $S$ with $p$-kernel in its image. Thus the middle and right images retain both bounds by part 3 of that lemma. The right image is exactly the pair through $U_a$. The two original $p$-cores need not be equal.

Now Lemma~\ref{lem:return-ordered-archive} gives width with $p$-kernel on $D_a/D'_a$, bounded by the maximum of these previous widths. Each is at most $b(a)$ since $\cS_p(c)\subseteq\cS_p(a)$.

\textup{(3)}\enspace \emph{Combine at this comparison.} For a packet the ordered term is the whole required return. For a translation use \eqref{eq:two-remainders} under this one actual lift $U_a$, giving the sequence
\begin{equation*}
    0\longrightarrow D'_a/D_{+,a}
      \longrightarrow D_a/D_{+,a}
      \longrightarrow D_a/D'_a\longrightarrow0.
\end{equation*}
In the moving case the first term is zero by Proposition~\ref{thm:return-marked-marked}. The equality $D_{+,a}=D'_a$ was established for the original subspaces, so no new pin calculation is needed. In the stationary case Lemma~\ref{lem:return-stars-width} applies on the original star quotient. Its change of lift in the envelope gives width at most $b_a$ on this same $U_a$ for the same cycle generators. By Lemma~\ref{lem:return-lift-flags}, the maximum suffices for the middle term. This completes the induction.

Finally pair the action with the original current $\widehat S_0$ by exactly the simultaneous-image argument of part 2. Pass to the needed invariant subquotient or its dual by Lemma~\ref{lem:return-lift-flags}. There are $m_c$ disjoint coprime cycles, more than the bound at the common floor.
This gives Definition~\ref{def:interfaces-contracts-support} on the tested factor in the prescribed actual subgroup. Repeat separately for each defining factor and each actual later affine restriction, always beginning with its own genuine field and prime choice. The maximum used here concerns only the affine return. In particular it does not enter the length needed to span $D'$ in a moving comparison.
\end{proof}

For example, suppose that two earlier stationary comparisons contribute widths $b_1$ and $b_2$, that a packet uses a grade from each, and that a later moving comparison has a clause from the packet. If there are no other relevant clauses, the packet and the moving comparison each have width at most $\max(b_1,b_2)$. Even a long chain of further moving comparisons can use this same bound. The reason is that a character on a filtered space at each step is already present on one layer, for the simultaneous lift at that step.
\fi

\section{Choosing all lengths in advance}\label{sec:return-dispatch}
\ifoutline\else

Besides the old affine directions, another kind of earlier data enters the comparison. Suppose a list from an earlier call can still move, and its value has to be prescribed to test some equations. The cost can depend on the length of that list. Here we follow the analysis of \citet[Appendix~O.6--7]{HJSub26}, keeping track of the height where each list is needed. We resume the lengths of Definition~\ref{def:literal-field-field-output}. We will use a cost of order $x^{7/2}$ in their logarithms per unit of height.

\begin{definition}\label{def:return-dispatch-budget}
Fix the original shared height cap $H_*=O_A(\sqrt x)$, including the required stationary padding. Use a common upper bound for all original families in this invocation, on both sides and on their transported choices. For positive integers $A_0^{\mathrm{len}},A_1^{\mathrm{len}}$ to be fixed below put
\begin{equation}\label{eq:earlier-lengths}
    Y_x=\lceil\sqrt{x^7}\rceil,\qquad \ell_s=A_0^{\mathrm{len}} x^4 +A_1^{\mathrm{len}}(H_*-s)Y_x,
    \qquad B_s=2^{\ell_s},\qquad 0\Le s\Le H_*.
\end{equation}
The superscript distinguishes these constants from original kernels. The parameter $x$ is a positive integral power of two. Compute $Y_x$ as the least positive integer whose square is at least $x^7$. Choose the constants before the common floor constant $c_*$.

At original shared height $s$ use all ordered markers of Definition~\ref{def:return-marked-list} through \emph{total} length $B_s$ in the moving case. In the stationary case use the original orbit test of Definition~\ref{def:return-decorated-pin}. There $B_s$ will bound a width.
\end{definition}

We first record what can be included in the term $A_0^{\mathrm{len}}x^4$ of \eqref{eq:earlier-lengths}. This term is available even at the greatest height. All constants in the following lemma are independent of $A_0^{\mathrm{len}}$, $A_1^{\mathrm{len}}$ and $c_*$.

\begin{lemma}\label{lem:return-dispatch-initial}
At a literal entrance the following quantities have logarithm $O_A(x^4)$, also after fixed powers, fixed products, sums of $2^{O_A(x^4)}$ such quantities and maxima.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The initial size coefficients of the original presentation, the number of height and factor types, the tag group orders along a retained path, and the numbers of their induced tag permutations in fixed charts.
\item Counts of all matrices with $O_A((1+M)^3)$ rows and $O_A(1+M)$ columns over the measured field.
\item A population of at most $b_\circ^{O_A(1+H_*)}$ for $\log(2+b_\circ)=O_A(x^2)$.
\end{enumerate}
These bounds concern initial lists and coefficients. They do not count all members of a bare position orbit as new marks.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Presentation and tags.} The normalized data at the original entrance and the tag permutations satisfy this bound by Lemma~\ref{lem:literal-field-supply}. There are $O_A(\sqrt x)$ original heights and only polynomially many heavy factors by Lemma~\ref{lem:return-marked-outer}. This suffices for their type indices as well.

\textup{(2)}\enspace \emph{Small matrices.} Use $M=(1+H)w$ at the measured field. Allow each dimension to range up to its stated bound. The number of entries of one matrix is $O_A((1+M)^4)$, so the logarithm of the number of matrices is $O_A((1+M)^4\log(2q))=O_A(x^4)$ by Lemma~\ref{lem:return-sizes-margins}. The number of pairs of dimensions costs another $O_A(\log(2+M))$ in the logarithm. The field in this count is the one defining the actual positions. This also holds when the measured field itself has prime order.

\textup{(3)}\enspace \emph{Short paths.} The stated log population is $O_A(x^{5/2})$. The closure assertions follow by taking logarithms. The admission rank $D_{\mathrm{in}}$ for a fresh test is separate from these allowances.
\end{proof}

Here is the input which remains to be proved. It assigns to each earlier list a term in a maximum, charging that list by the difference between its original height and the height of the current comparison. A path using the list could continue much further. The rest of that path cannot be charged in full to the length of this list.

\begin{definition}\label{def:return-dispatch-charge}
A \emph{producing comparison} $v$ is a pure translation comparison on the original system before merging its new subset equations. Write $s=s(v)$ for its original shared height. Use the system at $v$ with the preceding comparisons in force there. The input is required on both homogeneous sides for each of the following measurements.
\begin{itemize}[leftmargin=1.8em]
\item In the moving case use every required original marked measurement.
\item In the stationary case include the original augmented measurement for each factor tested and every required later measurement over a compatible high field. Keep the original positions and stars.
\end{itemize}
For this measurement let $\cC_v$ be the earlier producers whose nonfixed complete words have to be prescribed in this row calculation. Include $c$ when a suffix of its word has already been completed with its own exterior at a still open prefix. The entire raw test of $c$ need not have returned. For each such $c$ put $\Delta_c=s(c)-s(v)$ and use its original length limit $B_{s(c)}$. Require $\Delta_c\Ge1$ and Definition~\ref{def:return-measured-query} with $D_0=D_{\mathrm{in}}$ and paired allowance $a$ satisfying
\begin{equation}\label{eq:earlier-requirement}
    \log(2+a)\ \Le\
    \max\bigl(\{Cx^4\}\ \cup\
      \bigl\{\log(2+B_{s(c)})+C(1+\Delta_c)Y_x:
               c\in\cC_v\bigr\}\bigr).
\end{equation}
The allowance $a$ may depend on the measurement. One constant $C=C(A)$ must work for both sides, all producers and all indicated measurements, independently of the installed lengths and of $c_*$. Initial bounds of log size $O_A(x^4)$ enter the first term of this maximum. The second term uses the height difference for the \emph{same producer} as the length in that term. The calculation may use the common trial floor to justify the small fractions of rank required for earlier lengths.

In particular the initial layer of the row problem includes the \emph{complete} joint output of this measurement, even the values already fixed. Returning to the invariant dual uses these same coordinates by Lemma~\ref{lem:return-measured-measure}. It costs no further allowance per original output. No width of an ordered affine remainder occurs on the right.
\end{definition}

To see why $B_{s(c)}$ and $\Delta_c$ in \eqref{eq:earlier-requirement} must refer to the same producer, take two producers at respective heights $s+1$ and $s+t$, where $t>1$. Their two terms, up to an additive constant, are
\begin{equation*}
    \ell_{s+1}+2CY_x,\qquad \ell_{s+t}+C(1+t)Y_x.
\end{equation*}
The first length has only one height step available. Replacing both lengths by the larger one and using the larger height difference for both would require $\ell_s-\ell_{s+1}$ to absorb $C(1+t)Y_x$. For unbounded $t$ no fixed $A_1^{\mathrm{len}}$ would suffice in \eqref{eq:earlier-lengths}.

\begin{lemma}\label{lem:return-dispatch-install}
Under the row input of Definition~\ref{def:return-dispatch-charge}, the constants in the installed lengths and then the common floor constant can be fixed so that all the following inequalities hold simultaneously.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Every marked sum is valid using all lists through total length $B_s$. Every stationary star quotient has width at most $B_s$ on its full measured action, including on the required fresh measurements.
\item $\log(2+B_0)=O_A(x^4)$ and each of the finitely many fixed polynomials needed in $x,B_0$ is at most $k^{1/10}$ after increasing $c_*$.
\item All fresh rank admissions, supported-rank fractions in the marked construction, rank conditions in the augmented estimate and changes of lift are valid. All ordered widths are at most $B_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Lists and stationary quotients.} We choose the lengths by comparing numerical upper bounds, with the rank conditions to be checked in part 3. Thus the choices do not depend on a prior execution of the algorithm. The moving case needs total length at most
\begin{equation*}
    C_A\sum_\nu(1+w_\nu+a_\nu)
       \ \Le\ \poly_A(2+x)(1+\max_\nu a_\nu),
\end{equation*}
by Proposition~\ref{thm:return-marked-marked}, Lemma~\ref{lem:return-marked-outer} and Lemma~\ref{lem:return-sizes-margins}. Take $a_\nu$ to be the maximum allowance over all measurements for factor $\nu$. In the stationary case Proposition~\ref{thm:return-stars-augmented} gives width at most $F(1+a)$, with $\log F=O_A(x^{3/2})$.

By \eqref{eq:earlier-requirement}, in both cases the log of the required length or width, rounded up to at least one, is at most
\begin{equation*}
    \max\bigl(\{C' x^4\}\ \cup\
       \bigl\{\ell_{s(c)}+C'(1+\Delta_c)Y_x:c\in\cC_v\bigr\}\bigr).
\end{equation*}
Here take the union over the measurements used in the bound at $v$. Indeed $\log(2+B_{s(c)})\Le\ell_{s(c)}+2$, and the logarithms of all the extra multipliers are $O_A(x^{3/2}+\log(2+x))$. They fit in the increase from $C$ to $C'$ in \emph{each} term. This uses the linear dependence on $1+a$ in both estimates.

Choose $A_0^{\mathrm{len}}>C'+1$ and $A_1^{\mathrm{len}}>2C'+2$. The first term fits in $\ell_s$ at every height. For each remaining term use $\Delta_c\Ge1$ to get
\begin{equation*}
    \ell_s-\ell_{s(c)}
    =A_1^{\mathrm{len}}\Delta_c Y_x
    \Ge C'(1+\Delta_c)Y_x.
\end{equation*}
Starting at $s=H_*$ with no possible higher producer and descending in $s$ proves the bound for every measurement. A path in the literal system can still extend beyond the occurrence where an old list is prescribed. The input bounds the cost of this continuation separately from that of the list.

\textup{(2)}\enspace \emph{One size floor.} The height cap $H_*=O_A(\sqrt x)$ gives
\begin{equation*}
    \ell_0=A_0^{\mathrm{len}} x^4+A_1^{\mathrm{len}} H_* Y_x
              =O_A(x^4).
\end{equation*}
With these constants fixed, apply part 3 of Lemma~\ref{lem:return-sizes-margins} to the finitely many needed polynomials. Increase $c_*$ to work for all of them.

\textup{(3)}\enspace \emph{Admissions and ordered returns.} Now every allowance in part 1 is $o(D_{\mathrm{in}})$ and $D_{\mathrm{in}}=o(h)$ since $h\gg_A k/x$. The marked omissions leave at least half the near-full rank. For the stationary estimate the same choice gives
\begin{equation*}
    F(1+a+D_{\mathrm{in}})\ \Le\ k^{1/10}(1+D_{\mathrm{in}})=o(h).
\end{equation*}
The prime cycle and valuation inequalities needed for changing lifts hold by the estimates in Lemmas~\ref{lem:return-stars-width} and~\ref{lem:return-ordered-archive}. This checks the rank hypotheses using only the predetermined lengths.

Finally Proposition~\ref{thm:return-ordered-ordered} bounds each ordered return by the maximum of the applicable stationary bounds. All are at most $B_0$. This induction runs in order of formation of the comparisons. It consumes no height and contributes no term to the row input.
\end{proof}
\fi

\section{Enumerating the subsets and computing their row spaces}\label{sec:earlier-population}
\ifoutline\else

All length limits are now fixed. To count the work at one comparison, we must distinguish disjoint domains indexed by all lists from a product on which every list would be a separate input coordinate. We keep disjoint domains, with the stated identifications over their common exterior. The number of generators on the union can be kept polynomial in its size.

\begin{lemma}\label{lem:return-dispatch-population}
For the field operation use the original retained alphabets and their explicitly supplied auxiliary domains. At one marked or augmented comparison the log count of indices and prefixes is $O_A(k(1+B_s))$, plus the outer log count of Lemma~\ref{lem:return-marked-outer} when used. If an entering auxiliary domain has size at most $2^{b'k}$, a disjoint copy product over these indices has normalized log size
\begin{equation*}
    O_A\bigl(b'+1+B_s\bigr),
\end{equation*}
before the separately counted outer trials. The same bound holds with a fixed multiplier on the normalized logarithm for a fixed number of simultaneous operand and pair enumerations. The number of indices and the factor by which the entering data are replicated on one chain of same-grade subset calls, including serial processing of the list prefixes, are bounded in the logarithm by
\begin{equation*}
    \poly_A(2+x+B_0)\, k\log(2+k).
\end{equation*}
The group and comparison operations on the indicated domains are separate.
\end{lemma}

\begin{proof}
Enumerate the lists of Proposition~\ref{thm:return-marked-marked} with their prescribed types, retaining all prefixes. For an alphabet of size $2^{Pk}$ the number of ordered prefixes through length $u$ is at most
\begin{equation*}
    (1+u)(2^{Pk}+1)^{1+u}.
\end{equation*}
Here $u=B_s$ and $P$ is bounded in terms of $A$ alone, using the whole alphabet with its factor and type information. In the stationary case there are $2^{O_A(k)}$ possible bare positions by Lemma~\ref{lem:literal-field-rank}. Their additional whole maps are carried on their own presentations by Lemma~\ref{lem:return-stars-ranks}.

A disjoint product takes a union of the copied domains and the common data. Its copied part has size at most the number of choices times the largest copied size, giving normalized log size
\begin{equation*}
    \frac1k\log\bigl(2^{O_A(k(1+B_s))}2^{b' k}\bigr)
          =O_A(b'+1+B_s).
\end{equation*}
A common projection identifies entries in this union. A fixed number of simultaneous operands raises the size bound to a fixed power, multiplying the normalized logarithm by at most a constant. Keeping the whole reference in Lemma~\ref{lem:interfaces-products-independence} is compatible with this count.

There are $O_A(x)$ successive nontrivial subset choices by Lemma~\ref{lem:return-stars-progress}. Their log counts add along a branch. Each outer log count is at most $\poly_A(x)\log(2+k)$ and each list has at most $1+B_s$ successive prefixes. Even multiplying the full log estimate by this last number leaves a fixed polynomial in $2+x+B_0$ in the final bound. Writing out the copies also costs a factor polynomial in the explicit length of the entering data. In particular the initial degree $2^{b'k}$ contributes $b'k$ to the log degree bound. Each disjoint product multiplies the largest copied degree by at most the number of indices, with any additional domains counted separately. Calls on shorter shared heights and the solution of each child are separate charges. No auxiliary copy domain is used as a new original retained degree.
\end{proof}

\begin{lemma}\label{lem:return-dispatch-local}
At one entrance, besides the required comparisons, one can execute the field operation in deterministic time at most a fixed polynomial in the explicit input length times
\begin{equation*}
    2^{\poly_A(2+x+B_0) k\log(2+k)}.
\end{equation*}
This includes computing the subspaces $D,D'$ and, in a pure translation, $D_+$ at the entrance. The subspaces refer to the original addresses, with separate spaces for each outer branch when used.
\end{lemma}

\begin{proof}
Obtain the top groups and charts of Lemma~\ref{lem:literal-field-detector} and Corollary~\ref{cor:return-sizes-structure}. Compute the word or anchor subsets and the necessary representatives by Lemma~\ref{lem:return-marked-outer}, Proposition~\ref{thm:return-marked-marked} and Lemma~\ref{lem:return-stars-ranks}. These computations use actual generator images, including the kernels of the indicated maps in the order in which they are defined. The number of choices, including prefixes and outer branches, fits the stated bound by Lemma~\ref{lem:return-dispatch-population}.

Compute generators of $A_0,B$ on their respective groups by Proposition~\ref{thm:basics-groups-operations}. In the coprime packet also take the kernel of $m$ on $B$. The relevant translation images are spanned over $\F_p$ by the displacements of these generators since each restricted displacement is a homomorphism. In a pure translation, for a selected sublist $J$ project the translation image of $B$ to $J$, take its annihilator and extend by zero to obtain $D'[J]$, by Lemma~\ref{lem:return-system-public}.
Use the sum of these subspaces for $D_+$. The matrices for ordinary elimination have $2^{O_A(k)}$ columns by Lemma~\ref{lem:literal-field-rank}. After adjoining the rows from each new sublist reduce to a basis. We retain at most as many rows as columns, even when there are more sublists. On each preserving group use basis extension and the supplied generator maps for the action on the corresponding quotient.

Apart from construction of the residual charts, each group calculation is polynomial in the stated covers, alphabets and supplied maps. The chart cost fits the bound above. For successive prefixes use compressed generators on the same covers, the specified disjoint copies and the original matrix spaces. Their sizes satisfy Lemma~\ref{lem:return-dispatch-population} for a fixed number of simultaneous operands. This proves the cost for the entire explicit input and tables. The algorithm needs the spaces and the quotient actions. It does not construct the generating terms in the hereditary row conclusion.
\end{proof}
\fi

\section{The field operation conditional on row generation}\label{sec:earlier-field-output}
\ifoutline\else

We can now summarize the conclusions which will be used in the algorithm. Only the generation of rows with the allowance in \eqref{eq:earlier-requirement} remains to be proved for this part of the algorithm.

\begin{theorem}\label{thm:return-dispatch-field-output}
Assume the row input of Definition~\ref{def:return-dispatch-charge} for the indicated producing comparisons. Use the lengths and common floor of Lemma~\ref{lem:return-dispatch-install}. Then all four requirements of Definition~\ref{def:literal-field-field-output} hold on the original presentations.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At original shared height $s$ the moving case uses all marked lists through total length $B_s$ and the stationary case uses the original stars.
\item The subset comparisons have the required continuations, progress and local costs.
\item At height $s$ the stationary quotient has width at most $B_s$. The ordered and combined returns have support bound $B_0$.
\item These tests use common actual lifts on each required factor, including under the prescribed later affine restrictions.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{Subsets on the original groups.} Use Lemma~\ref{lem:literal-field-detector} on the attained projection at the coefficient prime $p$, with the compact data of Corollary~\ref{cor:return-sizes-structure}. The top and vertical kernels are those of Lemma~\ref{lem:return-system-public}. If $R=1$, take $D_+=0$ and no field subsets. A heavy defining factor cannot reappear at this cut by Lemma~\ref{lem:return-sizes-retained}. The original affine comparison including the genuine $A_0$ correction still applies.

In the moving case use Lemma~\ref{lem:return-marked-outer} for both homogeneous calculations and the actual pulled-back cross. In each branch Proposition~\ref{thm:return-marked-marked} gives $D_+=D'$ with the predetermined lists. In the stationary case use the pins of Definition~\ref{def:return-decorated-pin} and compute their original stars by Lemma~\ref{lem:return-stars-ranks}.

\textup{(2)}\enspace \emph{Continuations and costs.} The common value is the entire original shared movement. Keep all private constraints of each pre-zero comparison. One selector uses a single envelope lift on its whole selected sublist. Its existence is required even for an empty sublist. By Lemma~\ref{lem:interfaces-products-eliminate}, a true map passes the simultaneous product exactly when its displacement vanishes against $D_+$ on the target. Return all preimages by Lemma~\ref{lem:interfaces-products-returned}.

The number of nontrivial same-height subset continuations is $O_A(\alpha^{-2})$ by Lemma~\ref{lem:return-stars-progress}. Their indexing is bounded in Lemma~\ref{lem:return-dispatch-population} and the local space and group computations in Lemma~\ref{lem:return-dispatch-local}.

\textup{(3)}\enspace \emph{Directions.} In a pure translation the remaining affine direction is dual to $D/D_+$, with $D$ computed from the original $A_0$. In a prime-to-characteristic packet the separately returned direction is dual to $D/D'$ from the packet's original translation image.

For a stationary comparison Proposition~\ref{thm:return-decorated-coverage} and Proposition~\ref{thm:return-stars-augmented} give width at most $B_s$ for $D'/D_+$ on the full measured action. This estimate holds on each required later measurement with the same original positions, stars and quotient. For a moving comparison this quotient is zero. Thus Proposition~\ref{thm:return-ordered-ordered} bounds the ordered and combined returns by the maximum of the applicable stationary widths, at most $B_0$.

\textup{(4)}\enspace \emph{Common lifts.} At each actual later restriction choose a defining heavy factor there. Use its field block on its natural chart and the nested prime lift in the genuine preserving preimage, as in Lemma~\ref{lem:return-system-compatible}. Each stationary source in its history uses the row input on that original source over the projected field. By Lemma~\ref{lem:return-stars-width} and Proposition~\ref{thm:return-ordered-ordered} the pure translation uses the same actual prime lift on the submodule and the quotient of \eqref{eq:two-remainders}. For a packet the same choice of actual lift tests only the ordered quotient $D/D'$. In either case the bound on the return persists on the stated subquotients and duals. This gives Definition~\ref{def:interfaces-contracts-support} per factor on both sides.

The choices of lifts in the proof place no additional conditions on the allowed maps. Return the permanent zero equations and their lifted answers before restoring and combining any outer branches.
\end{proof}

The condition in Definition~\ref{def:return-dispatch-charge} is about an annihilator on the \emph{entire} original list. Testing its rows requires the available maps on earlier comparisons, including intermediate grades, before the output positions are restricted. In the next part we order these tests along paths and apply the locality result of Chapter~\ref{ch:exposure}. The last step in Chapter~\ref{ch:recovery} will verify the height and size bounds for each term of \eqref{eq:earlier-requirement}.
\fi
\space%
\fi

\ifnum\LastChapter>57
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \part{The order of the comparisons}\label{part:paths}
\chapter{Addresses, occurrences and restrictions}\label{ch:schedule}
\ifoutline\else
We now prove the row condition of Definition~\ref{def:return-dispatch-charge}. We have a prescribed displacement at each of a set of output positions. When is the joint displacement attainable? The answer will use further positions at which we prescribe whole maps, and tests on short lists of those positions. We shall need the witnesses passing these tests on many different subsets of the positions.

There are three tasks in setting up the tests. First we must bound the extra rank required by a reading once its address is known. Then we must specify which maps accompany it on a test. A map prescribed earlier can be needed again, even at a different address. Finally, when we compare two witnesses on a restricted set of positions, we must know that their target sets coincide. Only then can we take a difference of witnesses on this set.

This chapter gives the order of the tests. We shall use the maps and component trees of Chapter~\ref{ch:boundary} and the interval bounds of Chapter~\ref{ch:chains}. In Chapter~\ref{ch:differences} we shall correct the maps at a fixed address. Chapter~\ref{ch:radii} will turn this construction into a locality estimate. In Chapter~\ref{ch:recovery} we shall show that these tests recover the displacements of the original problem.
\fi

\section{Two trees for the same action}\label{sec:paths-model}
\ifoutline\else

The input to the row argument is a joint action on all the positions in one comparison. A row is an additive equation satisfied by the possible displacements. We seek generators for the equations with the property that the terms of \emph{each generator} are fixed together by one subgroup projecting onto a large scalar. We bound the rank of the paired frame off which this group projects onto the full special linear group. A row can have many nonzero entries.

We keep the field construction of \citet[Appendices~P.8--9, Q and~W]{HJSub26} on one cover and use two rooted trees for different tasks.
\par\medskip\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lXX@{}}
\toprule
Tree & Data at a vertex & What an edge records\\
\midrule
Components & One group element in a passing tuple & The allowed ratio and the zero displacement at the child\\
Physical blocks & An address and the readings required there & The next part of an actual path, with its additional labels\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

A component may be visited at several blocks. We use a single chart for its group elements, even after restricting to a subtree. The order of processing the readings will let us use a smaller point bound conditional on the address already reached. The trees and the chart are finite objects used to prove a bound. The comparison algorithm need never enumerate them.

\begin{definition}\label{def:paths-model-entrance}
Use the parameters $p,q=p^f,z,k,x,h,H,w,M$ of Chapter~\ref{ch:groups} at a heavy field entrance, so that
\begin{equation*}
    z=\log(2q),\qquad w=1+\frac{k}{h\log q},\qquad M=(1+H)w.
\end{equation*}
Constants implicit in $O_A$ are uniform in the rank of the requested support, the list lengths and the numbers of occurrences. They may depend on the fixed presentation bounds. Use the following data.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item We begin with the high measured $p$-cover $\bar G$ over $\SL(\bar V)$, with $\dim\bar V=h-O_A(w)$, and $C\trianglelefteq\bar G$ contained in its scalar kernel. A paired block $W$ of $\bar V$ has dimension $h'\Ge D_{\mathrm{in}}$. As in Lemma~\ref{lem:return-measured-raw}, inside $\bar G$ let $H_1$ be a perfect subgroup with scalar the special linear group supported on $W$. Use the original cover
\begin{equation*}
    G_0=C H_1,\qquad \pi:G_0\longrightarrow \SL(W),\qquad P_0=\ker\pi.
\end{equation*}
The full chart of nodes, ancestors and whole maps is always formed in $G_0$, which need not be perfect.
\item Take a tree of components as in Definition~\ref{def:chart-tuples-tree}, of height $j=O_A(1+H)$ in this cover, with passing tuples $\cT$, root group $K_0\Le C$ and normal ratio groups $L_e\Le C$. All these normalities are in $G_0$. Use a group $\cJ$ of operating transports as in Definition~\ref{def:chart-tuples-transports} with component maps in $G_0$, with root projection onto $H_1$ and $p$-group kernel.
In particular $\cJ$ acts on $\cT$ and gives a $p$-cover over the same scalar. Write $\cA=\cT\rtimes\cJ$. For $a\in\cA$ use $a_v$ for its map at source component $v$. Thus $(t b)_v=t_{bv} b_v$ for $t\in\cT,b\in\cJ$. The root is $0$.
\item We have an initial output homomorphism
\begin{equation*}
    d:K_0\longrightarrow\bigoplus_{i\in I} N_i,
\end{equation*}
to finite abelian $p$-groups, equivariant for $H_1$. Each $i$ is a point of a high $\bar G$-set, with log orbit $O_A(k)$ there. The action of $\cJ$ on positions and values is through the root, and $\cT$ fixes the positions, contributing the translations $d(t_0)$.
At $i$ the action on $N_i$ of each supported perfect lift in the high point stabilizer off a specified intrinsic pair of signed spaces of total size $O_A(w)$ is thin through its scalar. These spaces are transported with $i$. The special case of a trivial action on these lifts suffices for our application. We need the assertion only for lifts occurring as root projections in $H_1$ in the stable range.
\end{enumerate}
For an element $t$ of $\cT$, the term \emph{whole map} at $(v,D)$ always denotes $t_v(C\cap D)$, with destination $t_vDt_v^{-1}$. We use the composition and transport convention of Definition~\ref{def:chart-maps-whole-map} throughout.
\end{definition}

The second tree orders the addresses at which we ask for the maps of a tuple. We call its vertices \emph{blocks}. A block has a last component indicating the map of the tuple to be used there. In the applications a change of component will be needed only when some earlier tests require a common private correction. Within this chapter we impose the exact conditions needed on such a tree.

\begin{definition}\label{def:paths-model-blocks}
Take a second finite rooted tree $\cB$ with an action of $\cA$ by rooted tree automorphisms. Use a common upper bound $d_*\Le C_A(1+H)$ on its height. Physical depth is measured in this original tree, with depth zero at the root. It is preserved by all transports. A restriction to a branch keeps these same depths. A block $\beta$ has a last component $v_\beta$, equal to $0$ at the root.
The map $\beta\mapsto v_\beta$ is equivariant. At a step down the path the last component stays the same or passes to an immediate child. In the latter case the ratio group $L_e$ of that edge fixes the entering bare address in the action of $G_0$, hence every earlier address by projection. Components can serve at many blocks.

Use the following conventions.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Bare path.} The block has an address $b_\beta$ in a high $\bar G$-set, with a fixed dummy point at the root. The address records the whole path of bare points, using equivariant projections. At the parent $\beta$ of $\delta$ the next address $b_\delta$ is a designated fresh record, possibly using just one repeated or dummy point. Child indices above a fixed parent are distinguished by this address and labels. The destination child is determined by the destination parent, the address image and the transported labels.
\item \emph{Labels.} Keep types and ordered selectors separately from the bare address. The labels are fixed by $\cT$. They may move under $\cJ$. For each $1\Le d\Le d_*$ take a nonnegative integer $\Lambda_d$. Each child $\delta$ at depth $d$, with parent $\beta$, admits a pair of signed spaces in $W,W^\vee$ of total dimension at most $\Lambda_d$ for \emph{all additional labels at this entry}.

Specifically, let $Z\Le W$ be a paired block and $X$ a full frame there containing the projections of these spaces in both signs. Every operating transport fixing $\beta$ and the bare address of $\delta$ with scalar supported on $Z$ off $X$ fixes the required labels of $\delta$, hence fixes $\delta$. Use the zero spaces when no additional condition is needed.

The spaces may differ between children. The bound at one depth is a maximum of the costs for the individual children. It does not bound the dimension of their joint span. A label retained as part of the parent is already prescribed on that path.
\item \emph{Fresh records.} Each block has a transported family of bare records $\xi$ in high $\bar G$-sets. Each fresh record has a $\bar G$-equivariant projection to its bare address $b_\beta$ on the uncut high domains. Its underlying point can be used at several physical occurrences, including occurrences with different selectors. For $a\in\cA$ the bare records at $\beta$ move by $a_{v_\beta}$ in $G_0$. In particular
\begin{equation*}
    b_{a\beta}=a_{v_\beta}b_\beta,\qquad
    b_{a\delta}=a_{v_\beta}b_\delta=a_{v_\delta}b_\delta.
\end{equation*}
This condition includes agreement across changes of component on all the earlier bare points. When $a\beta=\beta$, evaluation at $v_\beta$ gives a homomorphism on the block stabilizer. We use records in this uncut ambient action even when some occurrences have been removed.
\item \emph{Conditional orbit.} For every fresh $\xi$ at $\beta$, including each next address, require
\begin{equation}\label{eq:schedule-conditional}
    \log |(\bar G_{b_\beta})\xi|\Le C_A k.
\end{equation}
The group in this bound is taken before any selector is fixed. In particular the bound concerns the point naming the reading. A table of possible values at that point can be much larger.
\end{enumerate}
An address can be the tuple of the bare points already used. If a point comes from a simultaneous orbit under an auxiliary group, use the actual orbit and its projections. Taking separate projected addresses as a tuple also works when these alone are used to determine all the respective child indices.
\end{definition}

In Figure~\ref{fig:addresses} the two children of $\beta_1$ have the same bare address. To a passing tuple $t$ there belongs only one element $t_u$ for both children and for $\gamma$. At the entrance to either child we can use $t_0$ to read the image of $b$, since $t_u t_0^{-1}\in L_e$ and the normal subgroup $L_e$ fixes $b$ and hence its translates. The two labels stay fixed under $t$. In a larger tree, operating transports in $\cJ$ may also move the labels.

\begin{figure}[htbp]
  \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
    atblock/.style={draw=Ink!44,rounded corners=2pt,minimum width=2.25cm,
                     minimum height=.61cm,fill=Ink!2},
    child/.style={atblock,draw=Accent!66,fill=Accent!6},
    comp/.style={circle,draw=Ink!75,minimum size=.67cm,inner sep=1pt}]
    \node at (0,.85) {Components};
    \node at (6.3,.85) {Blocks and last components};
    \node[comp] (root) at (0,0) {$0$};
    \node[comp] (u) at (0,-2.23) {$u$};
    \node[comp] (v) at (0,-4.45) {$v$};
    \draw[gi arrow] (root)--node[right] {$L_e$} (u);
    \draw[gi arrow] (u)--node[right] {$L_{e'}$} (v);
    \node[atblock] (a) at (6.3,0) {$\beta_0,\ 0$};
    \node[atblock] (b) at (6.3,-1.08) {$\beta_1,\ 0$};
    \node[child] (c) at (4.35,-2.23) {$\delta,\ u$};
    \node[child] (d) at (8.25,-2.23) {$\delta',\ u$};
    \node[atblock] (f) at (4.35,-3.34) {$\gamma,\ u$};
    \node[atblock] (g) at (4.35,-4.45) {$\eta,\ v$};

    \draw[gi arrow] (a)--(b);
    \draw[gi arrow] (b)--(c);
    \draw[gi arrow] (b)--(d);
    \node[anchor=east] at (4.89,-1.53) {$b,F$};
    \node[anchor=west] at (7.71,-1.53) {$b,F'$};
    \draw[gi arrow] (c)--(f);
    \draw[gi arrow] (f)--(g);
\end{tikzpicture}
\space%
  \caption{The component used at a block. Each step on the right either keeps the last component or traverses one edge on the left. The children $\delta,\delta'$ have different labels at the same address.}
  \label{fig:addresses}
\end{figure}
\fi

\section{The node which determines a reading}\label{sec:schedule-readout}
\ifoutline\else

We use separate names for the point $\xi$ at which a value is read and the subgroup which suffices to read it. For example, the same point may be used first as a bare address and later as a position carrying an actual coefficient. In the second use we can specify additional column spaces intrinsic to the point. We will show why these spaces already lie in the least mark at the point.

\begin{definition}\label{def:paths-model-readout}
For each fresh record allow a bare reading of its destination and any required whole readings at that same point. A point can occur with more than one reading. For a bare reading prescribe no columns. For a whole reading prescribe a pair of signed spaces in $\bar V,\bar V^\vee$, of ordinary size $O_A(M)$, intrinsic under high transport of the bare data. By intrinsic we mean equivariant as a function of the point, with fixed role types allowed. In particular every stabilizer of that point preserves the two spaces. They need not be paired.

For a specified reading at $\xi$ take the least signed mark in the high scalar, containing those columns and with pointwise scalar contained in the image of $\bar G_\xi$. Use the common size limit $C_A' M$, large enough for all these choices. We use the term \emph{high mark} for this mark in $\bar V$. Write $\bar T_\xi$ for its pointwise scalar and put
\begin{equation*}
    \bar D_\xi=(\bar G_\xi\cap\pi^{-1}\bar T_\xi)^\infty ,
\end{equation*}
using $\pi$ here also for the high scalar map. We require the relevant readings of elements $c\in C$ to be unchanged under right multiplication by $C\cap\bar D_\xi$, at the stipulated source. This is automatic for bare destinations. On simultaneous data this requirement concerns the actual readings needed in a test, including all their incidence information. A whole reading can ask for more information than a bare reading at the same point. Both use the actual source point with all its required roles.

For the initial output in Definition~\ref{def:paths-model-entrance}, the intrinsic spaces can always be enlarged by the least high mark with the point coverage just described. The point action on its coefficient has to be known on the specified complementary lifts.
\end{definition}

\begin{lemma}\label{lem:paths-model-records}
For each indicated reading, project the two spaces of its least high mark to $W,W^\vee$. In $G_0$ take the least signed mark containing those projections and with pointwise scalar $T_\xi$ contained in $\pi((G_0)_\xi)$. Define
\begin{equation}\label{eq:schedule-terminal}
    D_\xi=((G_0)_\xi\cap\pi^{-1}T_\xi)^\infty.
\end{equation}
This subgroup is a node of rank $O_A(M)$ in the chart of $G_0$. These choices exist and are equivariant on each kind of record. A whole map at $D_\xi$ suffices for the reading. Use the same convention with empty prescribed columns at the high level for every joint bare address. Along a physical path,
\begin{equation*}
    D_{b_\gamma}\Le D_{b_\delta}\quad
      \text{if $\gamma$ descends from $\delta$}.
\end{equation*}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Cost before a restriction.} Every address on a path is the image of the last one by projection. By the stabilizer index formula and \eqref{eq:schedule-conditional}, the log orbit of a record at depth $l$ is at most $C_A(1+l)k$. This also holds at a child address. The estimate in Lemma~\ref{lem:return-labels-broad} with $L=1+H$ and an increased constant gives a paired frame of rank $O_A(M)$ at high rank, with coverage and thin orbit grades of moving count $O_A(M)$. Complete its union with the prescribed columns by Lemma~\ref{lem:chart-frames-completion}. The complementary scalar only decreases. The high mark exists by Corollary~\ref{cor:chart-frames-minimal-mark}.

\textup{(2)}\enspace \emph{Original group.} Apply the supported-subgroup part of the same orbit lemma to $G_0$ on $W$, adding the projections of the required high columns. This gives a completed frame of rank $O_A(M)$ with the required coverage. The actual orbit grades on its complement are thin of count $O_A(M)$. Restriction to a still smaller supported scalar, if needed to include the additional projections, preserves this assertion by Lemma~\ref{lem:chart-orbits-inheritance}.
Take the least mark using a common sufficiently large bound $C_A'' M$. The frame just used is a completion of that mark leaving more than half the axes. Apply Lemma~\ref{lem:chart-nodes-record-terminal}. The rank margin in all these steps follows from Lemma~\ref{lem:return-sizes-margins}. Intrinsic choices and stable derived subgroups commute with conjugation.

\textup{(3)}\enspace \emph{Readings and addresses.} A supported scalar fixing the projections of both high signed spaces fixes the original spaces pointwise. Hence $D_\xi\Le\bar D_\xi$ by perfection. This proves the reading claim by Definition~\ref{def:paths-model-readout}. For bare addresses, inclusion of point stabilizers under projection gives inclusion of their least pointwise scalars by Corollary~\ref{cor:chart-frames-minimal-mark}, first at high rank and then in $G_0$, since the projected required marks are nested as well. Taking the terminal of the two nested preimages gives the subgroup inclusion.
\end{proof}

\begin{remark}\label{rem:paths-model-roles}
The path order will be used to postpone a selector until its address has been processed. Filters on the positions of an entire current exposure never impose the new selector of a future child. Every physical reading needed in a parent test already has a record at that parent or an earlier occurrence on its path. Distinguishing occurrences from components is essential for this convention.
\end{remark}
\fi

\section{The additional rank at an address}\label{sec:schedule-increment}
\ifoutline\else

The estimate for \eqref{eq:schedule-terminal} allows for an entire path of addresses. In one block we can use the much smaller conditional index of \eqref{eq:schedule-conditional}. A possible difficulty is that we still need nodes in $G_0$, where the scalar space $W$ can be much smaller than $\bar V$. We estimate the two parts of the index in $\bar G$ first. The resulting denominator will be a dimension in $\bar V$.

\begin{lemma}\label{lem:paths-model-increment}
At a block $\beta$ put $b=b_\beta$. For a fresh reading at $\xi$, including a designated next address, let $d_\xi$ be the dimension of a full middle for its least high mark. The terminal of Lemma~\ref{lem:paths-model-records} satisfies
\begin{equation}\label{eq:schedule-increment}
    D_\xi\Le D_b,\qquad
    0\Le r(D_\xi)-r(D_b)
       \Le \frac{\log_q[\bar G_b:\bar G_\xi]}{d_\xi}=O_A(w).
\end{equation}
In this formula $r(X)$ is the rank of a chart node. For a fixed underlying point with the same stabilizer, prescribing intrinsic columns leaves its least high mark and both terminals unchanged. The same estimate holds at the dummy root address $b$, where $D_b=G_0^\infty$. In particular on a path of bare addresses $b_0,\ldots,b_l$ from the root,
\begin{equation*}
    \sum_{i=1}^l d_{b_i}\bigl(r(D_{b_i})-r(D_{b_{i-1}})\bigr)
        \Le\log_q|\bar G b_l|.
\end{equation*}
\end{lemma}

\begin{proof}
Write $\bar a_b,\bar a_\xi$ for the least high marks, and $a_b,a_\xi$ for the least projected marks in the original cover $G_0$. Every column space required at $\xi$ is intrinsic under the point action. There are no extra columns at $b$. We have $\bar a_b\subseteq\bar a_\xi$ by projection of points and Corollary~\ref{cor:chart-frames-minimal-mark}. Projecting those marks to $W$ gives $a_b\subseteq a_\xi$ by the same argument. Thus $D_\xi\Le D_b$ by perfection.

Use $R_0=O_A(M)$ large enough for all the preceding mark and node bounds. We can increase this constant and the formal cap $R_0\Le R=O_A(M)$ by fixed factors in the argument. Both the high dimension $\bar n=\dim\bar V$ and $n=\dim W$ exceed $100(R+1)+100$ at the common floor by Lemma~\ref{lem:return-sizes-margins}. Increasing the mark cap does not change an existing least mark. Indeed its intersection with a candidate under the larger cap is still eligible under the old cap by Lemma~\ref{lem:chart-frames-join}.

\textup{(1)}\enspace \emph{Scalar index.} Put $\widehat P=\ker(\pi|_{\bar G_b})$. The equivariant projection to $b$ gives $\bar G_\xi\Le\bar G_b$. Factoring the index through $\widehat P\bar G_\xi$ gives
\begin{equation}\label{eq:schedule-factors}
    [\bar G_b:\bar G_\xi]=I_s I_p,\qquad
    I_s=[\pi(\bar G_b):\pi(\bar G_\xi)],\qquad
    I_p=[\widehat P:\widehat P\cap\bar G_\xi].
\end{equation}
Here $I_p$ is the kernel index, a power of $p$. The factor $I_s$ may also be divisible by $p$. The group $T(\bar a_b)\cap\pi(\bar G_\xi)$ preserves $\bar a_\xi$ setwise by equivariance. Its index in $T(\bar a_b)$ is at most $I_s$ by coverage at $b$. By Lemma~\ref{lem:chart-intervals-index},
\begin{equation*}
    d_\xi\bigl(s(\bar a_\xi)-s(\bar a_b)\bigr)\Le\log_q I_s,
    \qquad d_\xi\Ge\bar n-2R\asymp_A h.
\end{equation*}
In particular compare two readings at the same point, one bare and one with intrinsic columns. The bare high mark is contained in the other, and the pointwise scalar of the former preserves the latter setwise. The same index estimate with $I_s=1$ forces equality of the marks, hence equality of both the high terminals and the projected terminals. This argument requires invariance of the two column spaces under the whole point stabilizer. It does not apply to a new selector.

\textup{(2)}\enspace \emph{A high kernel and a smaller scalar.} Put $a_0=a_b+\operatorname{pr}_W\bar a_\xi$ on both signs, and take $T_0=T(a_0)$ supported on $W$. Then
\begin{equation*}
    a_b\subseteq a_0\subseteq a_\xi,\qquad
    s(a_0)-s(a_b)\Le s(\bar a_\xi)-s(\bar a_b).
\end{equation*}
Indeed in each sign the space added to $a_b$ modulo that mark is an image of the corresponding quotient for the two high marks. Consider the covers of $T_0$
\begin{equation*}
    J=(G_0)_b\cap\pi^{-1}T_0,\qquad
    \widehat G=\bar G_b\cap\pi^{-1}T_0.
\end{equation*}
The first projects onto $T_0$ by the mark at $b$. The second contains the first, and $\widehat G_\xi$ covers $T_0$ since $T_0$ fixes the high mark $\bar a_\xi$ pointwise. We do not assume that $J_\xi$ covers $T_0$.

Choose a full middle of $T_0$. Its paired complement in $\bar V$ contains $\bar a_\xi$ by projection, so contains a minimum completion of $\bar a_\xi$ by Lemma~\ref{lem:chart-frames-completion}. The complementary high middle has dimension $d_\xi$ and contains the chosen smaller middle as a supported block.

Use the characteristic central series of $\widehat P$ for the point $\xi$, first with lifts of that high middle in $\bar G_\xi$. The orbit grades have total prime dimension $\log_p I_p=O_A(k/\log p)<\binom{d_\xi}{2}$ by the conditional bound in Definition~\ref{def:paths-model-blocks} and $k=o(h^2)$. By Lemma~\ref{lem:chart-orbits-grade-action} they are thin. Each moving simple has prime dimension $fd_\xi$ by Definition~\ref{def:chart-thin-thin}. Thus the total moving count $m$ satisfies
\begin{equation*}
    d_\xi m\Le\log_q I_p.
\end{equation*}
On restriction to the smaller middle these are the very grades in $\widehat G$, since the kernel, point and series are unchanged. The lifts of each scalar used on that support can be taken in $\widehat G_\xi$. The count stays $m$ by Lemma~\ref{lem:chart-orbits-inheritance}.

\textup{(3)}\enspace \emph{Projected mark and kernel together.} Use Lemma~\ref{lem:chart-intervals-observations} on $\xi$ with these $J,\widehat G$. The final least mark in Definition~\ref{def:chart-intervals-chain} is $a_\xi$. Indeed $a_\xi$ contains $a_0$ and is eligible. Every candidate at the end is also a candidate at $\xi$ with just its projected high columns required. At the end we have $J_\xi=(G_0)_\xi\cap\pi^{-1}T_0$ and $T(a_\xi)\Le T_0$. The terminal at $a_\xi$ is consequently $D_\xi$ of \eqref{eq:schedule-terminal}. Part 2 gives the thin modules for this chain, with each count at most $R$.

Let $S$ be a full middle of $T(a_\xi)$. By Lemma~\ref{lem:chart-intervals-balance},
\begin{equation*}
    s(a_\xi)-s(a_0)+m_S(P_0\cap J,P_0\cap D_\xi)\Le m.
\end{equation*}
The group $P_0\cap J$ is the stabilizer of $b$ in $P_0$, containing $P_0\cap D_b$. Hence the count from $P_0\cap D_b$ to $P_0\cap D_\xi$ is no larger, by Lemma~\ref{lem:chart-orbits-inheritance} using the lifts in $D_\xi$. By Lemma~\ref{lem:chart-nodes-rank-drop} this is $u(D_\xi)-u(D_b)$. Thus
\begin{equation*}
    d_\xi\bigl(r(D_\xi)-r(D_b)\bigr)
    \Le d_\xi\bigl(s(\bar a_\xi)-s(\bar a_b)+m\bigr)
    \Le\log_q I_s+\log_q I_p.
\end{equation*}
This gives \eqref{eq:schedule-increment} by \eqref{eq:schedule-factors} and \eqref{eq:schedule-conditional}. The indices along a path multiply to $[\bar G:\bar G_{b_l}]$, since every address projects to the preceding one and the root is fixed. Summing proves the path bound.
\end{proof}

We give two checks on the estimate. First take $\bar G=V\rtimes\SL(V)$ acting on an affine space $V$ of dimension $n$ over $\F_q$, with $W=V$ and $H_1=\SL(V)$. Use large $n$, a single component with trivial root group and no outputs, and no extra labels. The group used to compute ranks can vary with $C$. The indices in \eqref{eq:schedule-factors} are always computed in $\bar G$.

With $C=V$ consider the two distinct points $a,b$ of the example in Section~\ref{sec:intro-rank}. For the first point from the dummy address we have $I_s=1$, $I_p=q^n$, $d_a=n$ and rank increase one. At the next step the new record is $(a,b)$. In the stabilizer of $a$ the kernel of the scalar projection is trivial. Hence $I_p=1$, while $I_s=q^n-1$ by the action on $b-a\ne0$. The new mark fixes $b-a$, its full middle has dimension $n-1$ and the rank increases by one again.

For the second check we make both terms of \eqref{eq:schedule-factors} contribute to the same step. Here \eqref{eq:schedule-increment} will be an equality. Take a bare address $u\in V\setminus\{0\}$, with the linear action on $u$. At this address use a fresh record
\begin{equation*}
    \xi=(u,\lambda,v+\F_q u),\qquad
    \lambda\in V^\vee,\quad \lambda(u)=1.
\end{equation*}
The form moves by the dual action and the last entry by the affine action on cosets of the moving line. Use the full families of these records and addresses. Choose $v\ne0$ in $\ker\lambda$. These examples satisfy the conditional bound with $n\log q=O_A(k)$, for instance with fixed $q$ and $n$ of order $k$ in the range of the field entrance.

The scalar stabilizer of $u$ permutes the $q^{n-1}$ possible forms transitively by shears along $u$. Translations supply all $q^{n-1}$ cosets. The two least high marks are $(\F_q u,0)$ and $(\F_q u,\F_q\lambda)$, since every scalar fixing $u,\lambda$ can be accompanied by a suitable translation and the fixed spaces are exactly those in the marks. Thus
\begin{equation*}
    d_\xi=n-1,\qquad I_s=I_p=q^{n-1}.
\end{equation*}

For $C=1$ a linear map fixing $u,\lambda$ and the coset must fix $v$, since its displacement at $v$ belongs to $\F_q u\cap\ker\lambda=0$. The two pointwise scalar groups in $G_0$ are perfect by Lemma~\ref{lem:chart-frames-normal-generation}. The ranks are $1$ and $3$, entirely from the ordinary marks. In particular $J_\xi$ in the proof need not cover $T_0$.

For $C=V$ the stabilizer of $u$ contains every translation even in its perfect terminal. Indeed differences under the special linear group on $\ker\lambda$ span $\ker\lambda$, and differences under the shears give $\F_q u$. At $\xi$ the stabilizer is a direct product of translations along $\F_q u$ and the group fixing $u,\lambda$ linearly, with the latter acting about the affine origin $v$. The central translation subgroup disappears in the terminal. Thus the ordinary sizes are $1,2$ and the moving counts are $0,1$, respectively. Both cases attain \eqref{eq:schedule-increment} with increase $2$.
\fi

\section{The order of the maps in a block}\label{sec:paths-schedule}
\ifoutline\else

We now give the schedule of comparisons. As in \citet[Appendix~Q.1--4]{HJSub26}, a test of one map must include its predecessors in the chart and the pointers to earlier components. We begin the order at each block with the terminal of its own address. The same map can then occur in several lists. We must keep track of its earlier occurrences to compare two witnesses.

\begin{definition}\label{def:paths-schedule-bounds}
Write $\gamma\Le_t\beta$ for physical ancestry, allowing equality. The path through $\beta$ always means the finite path from the root \emph{ending at} $\beta$. Thus an entrance on this path ends at a child $\delta\Le_t\beta$. Use $u\preceq v$ for component ancestry. With the terminals of Lemma~\ref{lem:paths-model-records} put
\begin{equation*}
    B_\beta=D_{b_\beta},\qquad
    B^\beta_u=F_{u,v_\beta}(B_\beta)\qquad (u\preceq v_\beta).
\end{equation*}
The first is the upper node at the last component of $\beta$. The others are its successive pointers to the component root.

Fix an absolute test length $l\Ge2$ and common positive integers $R_0=O_A(M)$ and $w_0=O_A(w)$. Take $R_0$ to bound all original record ranks. Take $w_0$ to bound $r(D_\xi)-r(B_\beta)$ for all fresh record terminals at their block $\beta$, possible by Lemma~\ref{lem:paths-model-increment}. Thus $R_0$ is an absolute rank bound for records within a chart and $w_0$ is an increment bound. Use the parameters
\begin{equation}\label{eq:schedule-cost}
    t=l w_0,\qquad
    R_0\Ge t,\qquad R=3(l+1)R_0.
\end{equation}
Increase $R_0$ by a fixed factor if necessary. All these ranks are in $G_0$. We retain the original formal rank cap $R$. The quantity $t$ bounds the rank differences in the augmented tests and in the intervals inherited by children. In Chapter~\ref{ch:differences} we will show that at a correction root the allowed parents at one node fit in rank difference $\max\{t,w_0+2\}$. In particular $r(B_\gamma)+t\Le R$ at every block. The dimension condition $\dim W\Ge 100(R+1)+100$ holds by Lemma~\ref{lem:return-sizes-margins}.
\end{definition}

\begin{lemma}\label{lem:paths-schedule-nested}
For $a\in\cA$ the upper node $B^\beta_u$ is carried to $B^{a\beta}_{au}$ by conjugation by $a_u$. For $\gamma\Le_t\beta$ and $u\preceq v_\gamma$ we have
\begin{equation*}
    B^\beta_u\Le B^\gamma_u.
\end{equation*}
If $\delta$ is the child of $\gamma$ on this path, then also $B^\beta_{v_\gamma}\Le B_\delta$.
\end{lemma}

\begin{proof}
At the last component use the point transport of Definition~\ref{def:paths-model-blocks} and equivariance of terminals. Transport of pointers is Lemma~\ref{lem:chart-tuples-predecessor}. For nesting, $B_\beta\Le B_\gamma$ by Lemma~\ref{lem:paths-model-records}. Every ratio group used on the way back to $v_\gamma$ fixes the earlier bare address by Definition~\ref{def:paths-model-blocks}, hence normalizes its terminal by equivariance. Thus $F_e(B_\gamma)=B_\gamma$ for each such edge $e$. Use monotonicity first up to $v_\gamma$ and then to $u$.

The same proof with $B_\delta$ works up to $v_\gamma$ since at a change of component the ratio group fixes the entering address itself. When the component stays the same, just use nesting at $\delta$.
\end{proof}

Suppose that a reading gives a key $(v,D)$. If the same component has to supply a whole map at an overgroup of $D$, this map is a restriction of the first one. If $v$ has an incoming edge, its immediate predecessor has to supply a map at the pointer. We close under both operations, with the upper bounds just specified. The closure concerns a single block. We will then add requirements from the path to that block.

\begin{definition}\label{def:paths-schedule-birth}
At $\beta$ start with all $(v_\beta,D_\xi)$ for fresh readings, including the designated keys for next addresses. Each such pair is a key as in Definition~\ref{def:chart-tuples-tree}. Close this list under both steps
\begin{equation}\label{eq:schedule-close}
    \begin{array}{ll}
        (v,D)\longmapsto(v,E) & D<E\Le B^\beta_v,\\
        (v,D)\longmapsto(u,F_e(D)) & e:u\to v.
    \end{array}
\end{equation}
Call the resulting set $Z_\beta$. Keep one occurrence $y=(\beta,v,D)$ for each key in this set. Its birth block is $\beta$. The same pair at another block has a distinct occurrence. At a fixed occurrence use grade
\begin{equation*}
    r(D)-r(B^\beta_v)+\operatorname{depth}(v).
\end{equation*}
The prerequisites of $y$ are the transitive closure of the following moves.
\begin{itemize}[leftmargin=1.8em]
\item Use a step of \eqref{eq:schedule-close} within this block.
\item Include every occurrence $(\gamma,v,E)$ with $\gamma<_t\beta$ and $D\Le E$, allowing equality of nodes.
\item Take the designated key at the parent for any entrance on the path through $\beta$.
\end{itemize}
Prerequisites always refer to the uncut system. The variables are the whole maps at occurrences with their targets in the image blocks, the target of each block even when it has no keys, and one value in $N_i$ for each initial output position $i$ at the root. In particular on a path with two occurrences of $(v,D)$, the second has the first among its prerequisites. Their equality will follow from the test at the second.
\end{definition}

\begin{lemma}\label{lem:paths-schedule-separation}
All occurrences and prerequisite lists are transported by $\cA$. For $y=(\beta,v,D)$ we have the following properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item We have $v\preceq v_\beta$, $D\Le B^\beta_v$ and $0\Le r(D)-r(B^\beta_v)\Le w_0$. All grades lie between $0$ and $w_0+j$. Prerequisites occur in earlier blocks on the path or at strictly smaller grades of the current block.
\item Each $L_e$ on the component path from $v$ to $v_\beta$ normalizes $D$. The node of every prerequisite in component $v$ contains $D$.
\item There is a fresh terminal $D_\xi$ at $\beta$ contained in $D$ and in the nodes of all its prerequisites. The bound applies for each starting terminal from which this occurrence was reached. Including the occurrence itself, the list has size at most
\begin{equation*}
    N_*=(d_*+1)(j+1)(1+h_*),\qquad \log(2+N_*)=O_A\bigl((1+M)^2 z+\log(2+j+d_*)\bigr),
\end{equation*}
where $h_*$ is the ancestor bound of Lemma~\ref{lem:chart-intervals-ancestor-bound}.
\end{enumerate}
\end{lemma}

\begin{proof}
Transport follows from Lemma~\ref{lem:paths-model-records}, Lemma~\ref{lem:paths-schedule-nested} and the pointer formula of Lemma~\ref{lem:chart-tuples-predecessor}. A comparison with an older occurrence in the same component uses one conjugating element at both blocks.

\textup{(1)}\enspace \emph{Order.} For a fresh terminal use \eqref{eq:schedule-increment} and the choice of $w_0$. Within the interval an enlargement strictly decreases the rank by Lemma~\ref{lem:chart-nodes-rank-drop}. At an upward pointer apply Lemma~\ref{lem:chart-tuples-predecessor} to both the node and its bound. The rank difference cannot increase and the depth falls by one. The remaining moves to prerequisites always pass to a strictly earlier block. These facts prove all the grade assertions.

\textup{(2)}\enspace \emph{A fixed component.} Each pointer introduces normalization by its ratio group. This and all earlier normalizations pass to enlargements by Lemma~\ref{lem:chart-tuples-predecessor}. This proves the assertion about $D$.

Follow a sequence of prerequisite moves from $y$. Whenever it reaches $(\gamma,u,E)$ with $v\preceq u$, we claim that $D\Le F_{vu}(E)$. This holds initially. An enlargement within a block or at an earlier block preserves it by monotonicity. The upward pointer step preserves it by composition as long as the component remains at or below $v$.

A move to an entering address can start again in a deeper component. For an entrance from $\alpha$ to $\delta$ its key is $(\alpha,v_\alpha,B_\delta)$. If $v\preceq v_\alpha$, then by Lemma~\ref{lem:paths-schedule-nested}
\begin{equation*}
    D\Le B^\beta_v
              \Le F_{v,v_\alpha}(B_\delta).
\end{equation*}
This establishes the claim anew at every such move. All other moves stay in the same component or go up. In particular the claim at $u=v$ gives $D\Le E$.

\textup{(3)}\enspace \emph{One starting terminal.} Each occurrence is constructed from a fresh terminal $D_\xi$. The two steps of \eqref{eq:schedule-close} preserve containment of $D_\xi$. So does a move to an earlier occurrence above the current node. Any entering address on this or a shorter physical path contains $B_\beta$ on the level of nodes by Lemma~\ref{lem:paths-model-records}, and $D_\xi\Le B_\beta$. This proves the containment after any number of moves.

There are at most $d_*+1$ older or current blocks and $j+1$ components on their paths. Each block and component uses each node at most once. The number of nodes containing $D_\xi$ is at most $1+h_*$. Apply Lemma~\ref{lem:chart-intervals-ancestor-bound} with $R=O_A(M)$ for the logarithm.
\end{proof}

Thus the number of earlier entries needed by one occurrence and the number of grades have quite different bounds. The bound on the logarithm of the former is of order $M^2z$. The latter is at most $1+w_0+j=O_A(\sqrt x)$, since $w=O_A(\sqrt{x/z})$ by Lemma~\ref{lem:return-sizes-margins}. Each grade starts a new sequence of movement and map stages. The length of a prerequisite list contributes no additional stages.
\fi

\section{What can move with earlier maps fixed?}\label{sec:schedule-motion}
\ifoutline\else

Fix one grade. Prescribing its earlier maps may still permit changes to the destinations of its keys. Two passing tuples with common earlier maps act on each movement orbit by bijections whose right difference is a translation in an elementary abelian group. We must take the action of genuine passing tuples here, since the same component may have maps already fixed in several different blocks.

\begin{definition}\label{def:paths-schedule-motion}
For $y=(\beta,v,D)$ put
\begin{equation}\label{eq:schedule-orbit}
    T_y=\{t\in\cT:t\beta=\beta,\
 t\text{ has identity whole maps at every prerequisite of }y\},\qquad O_y=T_y y.
\end{equation}
The set $T_y$ is a subgroup by Lemma~\ref{lem:chart-maps-composition}, since it fixes the block path and each prerequisite. It does not impose a zero initial output. We call $O_y$ the \emph{movement orbit} of the occurrence. It consists of actual occurrences, with their birth tags. Let $V(O_y)$ be the permutation group induced by $T_y$ on $O_y$.

Let $J_y$ be the intersection of the underlying nodes of \emph{all} prerequisites in component $v$, taking $G_0$ for the empty intersection. By Lemma~\ref{lem:paths-schedule-separation}, $D\Le J_y$. With $U=K_0$ at the root component and $U=L_e$ at a component with incoming edge $e$, put
\begin{equation*}
    W_y=W_D(U;J_y)
         =(U\cap J_y\cap N_{G_0}(D))/(U\cap D).
\end{equation*}
We keep these groups from the uncut system through all restrictions of the source. As in Definition~\ref{def:chart-tuples-loop} the quotient $W_y$ is a group. The group $V(O_y)$ controls where the members move. The group $W_y$ controls differences of maps at $y$ once its destination is known.
\end{definition}

\begin{lemma}\label{lem:paths-schedule-orbits}
The following properties hold in each block and grade.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item The sets $O_y$ partition the occurrences. Members of a set have the same prerequisites entry by entry, the same block and component, the same ordinary mark, and the same group $T_y$. All orbits, their permutation groups and the groups $W_y$ transport under $\cA$.
\item With upper node $B^\beta_v$, $O_y$ identifies on its nodes with a subset of $O_D$ in Definition~\ref{def:chart-maps-movement}. The group $V(O_y)$ embeds as a subgroup of the elementary abelian $V_D$ and acts regularly. For a true transport with specified scalar and target block and component, the whole map at any one member determines the induced bijection on $O_y$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Common prerequisites.} By Lemma~\ref{lem:paths-schedule-separation} and normality of $\cT$ in $\cA$ we have $aT_ya^{-1}=T_{ay}$. If $y'=t y$ with $t\in T_y$, the tuple $t$ takes every prerequisite of $y$ to itself, so $y'$ has precisely these prerequisites. It is in the same block, component and grade. The definition in \eqref{eq:schedule-orbit} gives $T_{y'}=T_y$ and hence $O_{y'}=O_y$. This gives a partition, and $t_v\in C\Le P_0$ leaves the mark unchanged.

The action on permutation groups is conjugation of the induced permutations. The intersection $J_y$ is carried by the conjugation in component $v$, since all its defining occurrences are in this same component. Apply Lemma~\ref{lem:chart-tuples-loop-action} for $W_y$.

\textup{(2)}\enspace \emph{The interval action.} Each $t\in T_y$ has $t_v\in P_0$ normalizing $B^\beta_v$ by Lemma~\ref{lem:paths-schedule-nested}. It belongs to each $D<E\Le B^\beta_v$, by the same-component prerequisites in the block. Thus $t_v\in Q_D$ for this interval. By Lemma~\ref{lem:chart-maps-orbit} the induced action is by translations. Its image in $V_D$ acts regularly on the orbit of $D$ under that image. In particular the image is identified faithfully with $V(O_y)$. When $D=B^\beta_v$ the normalization of this upper node already makes $O_y$ a singleton.

For any specified scalar, changing the representative at $D$ with the same whole class multiplies it on the right by a member of $P_0\cap D$, which fixes all the nodes in $O_D$ by Lemma~\ref{lem:chart-maps-induced-map}. The same holds on $O_y$. The target tags are given, so the resulting bijection of occurrences is determined.
\end{proof}

\begin{remark}\label{rem:paths-schedule-actual}
The whole interval action only bounds the permutations. An element of $Q_D$ need not preserve the earlier maps in the same component outside this interval. The subgroup $T_y$ fixes the earlier maps required in the comparison. Its orbit is already present since the uncut list at $\beta$ is transported by every passing tuple fixing $\beta$. Passing from a member to its movement orbit adds no keys.
\end{remark}
\fi

\section{A test on a short list}\label{sec:schedule-lists}
\ifoutline\else

The principal entries of a test are chosen by a length bound. Once these entries and the endpoint have been chosen, we enlarge the list by a fixed rule. For example, the test at an endpoint with no principal entries still checks the entering addresses of the entire path.

\begin{definition}\label{def:paths-schedule-lists}
For a physical endpoint $\gamma$ choose an ordered list of at most $l$ principal entries. An entry may be any initial output position or any variable for a key born on the path through $\gamma$. The empty list is included. Its augmentation consists of
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item the principal entries and all prerequisites of their keys, using their birth occurrences,
\item all blocks on the path to $\gamma$, the designated keys reading their entering bare addresses, and every prerequisite of those keys.
\end{enumerate}
A test requires \emph{one} $g\in\cT$ realizing the assignment on the entire augmentation, including target blocks, whole maps with their targets and the selected translations $d(g_0)_i$. Take every such list at every endpoint. In particular a list having no principal variable born at the endpoint is tested there too. All appearances of one variable in all tests use its one assigned value. The tuple realizing these values can vary with the test.

A witness on the uncut system is an assignment passing these tests. A subset of blocks and variables will be used only if it contains the path of each of its blocks, the entering address keys for that path, and the prerequisites and birth block of each of its keys. There a witness uses every retained endpoint and every list of retained variables permitted there. For a retained source the targets of a witness always lie in the original system. No requirement that they survive a source restriction is made.
\end{definition}

\begin{lemma}\label{lem:paths-schedule-cost}
For every test at $\gamma$ there is a node $Z$ below all the nodes read on the augmentation with
\begin{equation*}
    Z\Le B_\gamma,\qquad r(Z)-r(B_\gamma)\Le l w_0=t.
\end{equation*}
In particular the readings form a permitted test of Definition~\ref{def:chart-correction-allowance} when placed on a block path ending at $\gamma$ with this upper bound. A tuple giving the whole maps at $Z$ in every component determines all the requested whole maps by restriction. Initial outputs are read separately. For fixed block labels the entering address images give the path of block targets.
\end{lemma}

\begin{proof}
For each principal key with birth block $\delta_i$ choose a fresh terminal $D_i$ at its birth contained in its node and in all its prerequisite nodes, by Lemma~\ref{lem:paths-schedule-separation}. There are at most $l$ such choices. By Lemma~\ref{lem:paths-model-increment} and Lemma~\ref{lem:paths-schedule-nested},
\begin{equation*}
    D_i,B_\gamma\Le B_{\delta_i},\qquad
    r(D_i)-r(B_{\delta_i})\Le w_0.
\end{equation*}
By Lemma~\ref{lem:chart-intervals-meet} the node $Z_i=D_i\wedge B_\gamma$ exists and $r(Z_i)-r(B_\gamma)\Le w_0$, since $r(B_\gamma)+w_0\Le R$. Apply the same lemma to the $Z_i$ below $B_\gamma$. Their meet $Z$ exists and satisfies the claimed bound since $r(B_\gamma)+l w_0\Le R$ by \eqref{eq:schedule-cost} and $r(B_\gamma)\Le R_0$. In the absence of principal keys take $Z=B_\gamma$.

For all the entering keys and their prerequisites use $B_\gamma$ itself. Each such key starts at its own bare address terminal, which contains $B_\gamma$ by Lemma~\ref{lem:paths-model-records}. Its prerequisites contain the same starting terminal by Lemma~\ref{lem:paths-schedule-separation}. Thus all the indicated nodes contain $Z$.

The nodes along the block path also satisfy the single-step bounds of Definition~\ref{def:chart-correction-allowance} by \eqref{eq:schedule-increment}. For an occurrence $(\delta,v,E)$ use $C_0=B^\delta_v$ by Lemma~\ref{lem:paths-schedule-separation}. At the original root both chains can be trivial. We will specify the two chains separately when starting a correction at an internal block.

Whole maps restrict by Lemma~\ref{lem:chart-maps-composition}. The address at its designated component is a bare reading of that restriction, and Definition~\ref{def:paths-model-blocks} gives the child target at every step. The initial positions separately require the values of $d$ in the test.
\end{proof}

At a test on two keys with different birth blocks, those blocks must be on one path. Two children of one parent need not lie on one path. Nevertheless we can distinguish their destinations by using the two keys at the parent.

\begin{lemma}\label{lem:paths-schedule-injection}
A witness on any retained system as above maps blocks injectively to a rooted subtree, preserving and reflecting ancestry. It is injective on the set of key occurrences. On any of its tests the augmentation maps onto the augmentation of the image list in the uncut system. The latter statement refers only to the named operands of that test.
\end{lemma}

\begin{proof}
The empty test sends each path to an actual path. For distinct children of a retained parent, take their two designated address keys as principal entries in a test at that parent. A true tuple there sends the two children to their prescribed destinations, since the parent destination, bare images and fixed labels determine them. They are distinct. This applies to equal bare points with differing labels as well, since passing tuples fix the labels. The two keys are available even when the children themselves have no fresh readings. The joint test at the parent is allowed by $l\Ge2$. Ancestry in both directions follows by taking the first split of two paths, with lengths preserved.
For two keys born at one block use their pair test and the bijection on these occurrences given by a true tuple. For keys with different births use the injectivity on blocks. Initial positions are fixed. Finally every augmentation has a true representative, and these representatives and their inverses preserve the prerequisite, address, birth and path rules by Lemma~\ref{lem:paths-schedule-separation}. This proves the last assertion.
\end{proof}

We have specified how to test witnesses without asserting that such a witness comes from one passing tuple on the whole source. To recover the correct equations at the initial output we shall need just the following assertion.

\begin{definition}\label{def:paths-schedule-recovery}
The recognition condition on the physical presentation is that the joint initial output of \emph{every witness on the uncut system} belongs to $d(K_0)$. It suffices to recognize a true original map with this output in the full shared kernel, together with membership of the output in its designated invariant summand, if that intersection is $d(K_0)$. A witness need not be induced on all its maps by a single passing tuple.
\end{definition}

\begin{lemma}\label{lem:paths-schedule-root}
Under the recognition condition the set of initial outputs of witnesses on the uncut system is $d(K_0)$. On a restricted source a prescription of zero values at earlier stages is imposed only on those earlier positions which are still present.
\end{lemma}

\begin{proof}
Recognition gives one inclusion. For the other inclusion extend any root value $g_0\in K_0$ to a passing tuple by Lemma~\ref{lem:chart-tuples-tuple-group}. Its assignment is a witness. The last assertion is the definition of a test on a retained system.
\end{proof}
\fi

\section{Prescriptions and restrictions of the source}\label{sec:paths-scope}
\ifoutline\else

The next definitions specify the partial information on a key at each stage. We use the order of movement and abelian quotients of \citet[Appendix~Q.3--6]{HJSub26}, applied separately at the original occurrences just constructed. Once an output or map has been processed, we regard it as prescribed on the surviving positions. We must keep track of what survives through repeated restrictions, even at a stage with no new prescription.

\begin{definition}\label{def:paths-scope-stages}
Select the root first. At the root process all initial outputs together. In each selected block $\beta$ use the successive grades of $Z_\beta$ in increasing order. Include empty grades if convenient. At a grade use one simultaneous movement stage over all components, one simultaneous stage per quotient index over the remaining members, then one simultaneous free stage.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item \emph{Movement.} At a component $v$ process each $O_y$ of Definition~\ref{def:paths-schedule-motion} as one position, prescribing the induced bijection to its destination orbit. Include singleton orbits even when the reading is already determined. Use every member of the orbit at this stage.
\item \emph{Map quotients.} At each individual remaining key process $c$ successive abelian quotients, for a common integer $c\Ge 1$. Use the group $W_y$ of Definition~\ref{def:paths-schedule-motion} at the occurrence $y$ and put
\begin{equation*}
    W_y^{[0]}=W_y,\qquad
    W_y^{[i+1]}=[W_y^{[i]},W_y^{[i]}].
\end{equation*}
Prescribe the whole map successively modulo $W_y^{[i+1]}$, starting at $i=0$, by the right action at its source. This means composition on the right with a loop in the indicated derived subgroup.
\item \emph{Free choice.} Now prescribe the entire remaining map at each member. We shall choose $c$ in Chapter~\ref{ch:differences}. There we prove the independence assertion needed for these final choices on the stars used to test witnesses.
\end{enumerate}
For example, if $W_y$ is abelian, the first quotient already determines the whole remaining map. Additional quotients at that site then have zero coefficient group. The site stays on the list until this grade is finished. In particular no new choice of the positions to be acted on is made when passing a zero quotient.

After all grades take an end stage for the block. The continuation selects one child, with the preceding values prescribed on that child's path. The implication to be proved will use all children separately. A \emph{prefix} consists of the prescriptions made at completed stages, restricted to the variables still present. These are prescriptions on readings of complete maps. Their consistency on any specified test is required of the witness. When a movement has been prescribed and only part of the orbit survives, require the prescribed action as read at each remaining member. No reading is required on an empty orbit.
\end{definition}

The destination of a member and the destination of its orbit become known at different times. For the first step we know which orbit is the target. Once the movement is prescribed we know the destination of every member in the source. Only then do we start using the loop group $W_y$.

\begin{lemma}\label{lem:paths-scope-order}
The prerequisites of an orbit at a movement stage are common to its members, using the same birth occurrences. Its destination orbit is fixed by the prefix. The prescribed movement fixes the individual destinations on every retained member. At a quotient or free stage the maps at a given member, with all prerequisites and movement prescribed, differ on the right by elements of $W_y$.

These assertions compare witnesses passing the indicated tests. For single-site comparisons the two witnesses can be on different sources retaining that site with the same preceding prescription.
\end{lemma}

\begin{proof}
The prerequisite list is common by Lemma~\ref{lem:paths-schedule-orbits}. Each map on it is prescribed in full when the movement stage is reached by Lemma~\ref{lem:paths-schedule-separation}. For any retained member take a representative of its singleton test with augmentation. The target block is determined by the designated entering maps and fixed labels.

Two such representatives for this member with the same preceding prescription have right difference fixing its block and all prerequisite maps. In fact for representatives $g,h\in\cT$ the difference $h^{-1}g$ lies in $T_y$ by \eqref{eq:schedule-orbit}. It need not have zero on the entire initial output. By Lemma~\ref{lem:paths-schedule-orbits} the target orbit is the same, and the induced bijections differ on the right by a translation in $V(O_y)$. Any one whole map at this member determines the bijection once the block target is given. A pair test on two retained members therefore forces their induced bijections to agree. This applies also when only part of a previously prescribed orbit is retained.

For comparisons between witnesses using different members of the orbit, use the common list at those members. Their representatives again have right difference in $T_y$, since the block and all prerequisite maps have the same prescribed images. This gives the asserted independence of the target orbit. For a fixed individual member after movement, the destination is known. Use Lemma~\ref{lem:chart-tuples-loop-difference} with $J_y$, since the incoming pointer if present and every defining occurrence for $J_y$ are prerequisites. This gives the relative class in $W_y$. At a later quotient, agreement through the first $i$ quotients means precisely that this class belongs to $W_y^{[i]}$.
\end{proof}

We restrict the source by two operations. Selecting a child continues the comparison down one branch. Applying a filter removes positions, which can also remove the blocks or positions requiring them.

\begin{definition}\label{def:paths-scope-source}
Start with the uncut system. Keep the selected path ending at the current block $\beta$ and, below it, the branches not removed. Retain the earlier variables on that path. A selection of a child deletes the other branches but retains the variables on the path to its parent. Every set so obtained has the original tests of Definition~\ref{def:paths-schedule-lists} on precisely its surviving operands. No deleted occurrence can be restored. A later occurrence of the same key on this path requires the earlier one and so is also lost.

A cut can apply a Boolean filter at the positions of an initial, movement, map or free stage already reached. At the end there is no additional position. A filter may depend on the position name in the uncut system, including its occurrence. It may be defined just on the set present when used. For an initial output it tests $i$.
For movement it tests the orbit as a whole. For an individual map it tests the member, after its movement has been determined. A movement test applied again after a later deletion tests the orbit name on all its remaining members. In particular it does not restore a deleted member.

Within the previous source an initial position stays exactly when it passes the applied tests there. A key stays exactly when it passes the tests at its own applicable positions and all its prerequisites remain, with its birth block present. A child stays precisely when its parent and the designated address key there remain. For a future key use only the tests reached on any of these requirements.
Retain every future label above a retained address. All filters are intersected with the previous source. After selection a cut is admissible only if the selected path with all its entering requirements survives the rules above. A cut used to select a child must itself contain that child. Selecting the child separately removes the other branches. Restrictions at the same stage may be repeated before any new prescription is made.

A star will mean one more such cut by a frame, applied to this fixed inherited source. We will require the projected visibility conditions of \emph{all} earlier stages again at a star. The requirement also applies to an earlier position that occurs in no currently active test. The new filters need not equal the functions used at an earlier cut.
\end{definition}

\begin{lemma}\label{lem:paths-scope-closure}
Whether a block or variable survives is determined without any of its assigned values. The retained set satisfies the closure requirements for witnesses. A movement position reached but not yet prescribed is either wholly present or absent.
\end{lemma}

\begin{proof}
For each cut first decide the initial positions independently. Visit the blocks from the root down and visit their keys by grade. All address requirements are on a shorter path. All other prerequisite tests are determined by Lemma~\ref{lem:paths-schedule-separation}. If some prerequisite has been removed, stop at that failure. This never uses a filter where it was undefined.
The decisions imply the closure requirements. By Lemma~\ref{lem:paths-scope-order} every prerequisite before a movement is common to the orbit. No individual member test has occurred and every current orbit test applies to it as a whole. The retained set at this movement is therefore saturated there.
\end{proof}
\fi

\section{The image of a retained source}\label{sec:schedule-names}
\ifoutline\else

Consider two witnesses having the same prefix. If they came from two passing tuples on the whole source, we could use the action of each tuple to study the image of the retained positions. We have a representative only on one test at a time. The idea is to partition the source into classes according to all the names used in deciding which positions survived. A representative for just one entry of a class will suffice to count its image.

\begin{definition}\label{def:paths-scope-names}
Temporarily disregard the results of all filters. Work on the uncut system consisting of the selected path through $\beta$ and the full subtree below it, with the selected path marked. Use the same history of stages and cut types, disregarding the particular filter functions. Call this the comparison domain.

An entry is a block, a key occurrence or an initial position. Form its singleton test, or the empty list for a block, at its own block. If that block is at or above $\beta$, use $\beta$ as endpoint instead. Also use $\beta$ for an initial position. The following data of the augmentation form its \emph{signature}.
\begin{itemize}[leftmargin=1.8em]
\item Keep the kind of entry, the selected path, and the sets of uncut position names in the augmentation at which a filter has been used or could be used at the reached stages. Record each set with its stage. Use the orbit at a movement stage. Use the member only at an individual map or free stage. For initial positions use their own names. When several operands use one name it suffices to list it once.
\item Record only names at stages along the selected path. In particular do not test a future branch by its unprescribed address image, and do not use the individual name of an unresolved moving member as a filter. A name includes its birth occurrence when applicable. The history indicates which stages of a grade have been reached. At a repetition it also indicates which name type was used.
\item Use the analogous signature on any uncut comparison domain with another selected path of the same length transported by a passing tuple. Use the transported path and the same stage types there. All grade ranges are the common padded ones.
\end{itemize}
For example an address key used along a future path contributes its tested prerequisites even before any member at its own grade can be tested. It contributes a movement name if this is the stage currently reached for it.
\end{definition}

The need for different kinds of names is already apparent for a regular orbit of size three. Identify it with $\F_3$ and suppose all three translations are allowed by the preceding prescriptions. Before choosing the translation we know the target orbit. A filter retaining only the member $0$ would let two choices of translation give different images of the retained set. At this stage a filter on the orbit name retains all three members or none of them.

\begin{lemma}\label{lem:paths-scope-footprint}
The inherited source or any star of it is a union of entire signature classes in the comparison domain. A true passing tuple takes such an uncut class bijectively to the corresponding uncut class on the image comparison domain. For any two witnesses on the same retained source with the same prefix, the target signature of an entry is the same, depending only on its source signature and the prefix.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Dependence of the cut.} In each augmentation the needed keys and all earlier entering keys are accompanied by their complete prerequisite and path requirements. If the entry lies strictly above $\beta$, the additional addresses on the selected path must all survive. They were retained at every earlier cut, since no removed block is ever restored. An entry in the comparison domain is in the surviving source exactly when every applicable test on its required names passed, in order.
This follows by the decision procedure of Lemma~\ref{lem:paths-scope-closure}. For the extra names on the selected path it follows from the preceding observation. Thus membership is constant on the class. If functions were defined only on previously surviving names, first compare the two entries up to the first failure. Before that failure all the relevant names are present.

\textup{(2)}\enspace \emph{True transport.} A passing tuple and its inverse transport paths, births, grade types, prerequisites and address keys. They transport the orbit partition and all its members by Lemma~\ref{lem:paths-schedule-orbits}. Therefore they transport equality of signatures in both directions. This statement ignores all filter values.

\textup{(3)}\enspace \emph{Prefix.} Initial position names are fixed, even before their outputs are prescribed. Every block on the selected path has a determined destination by the prescribed entering keys and the labels. For every reached movement the image of the orbit name is determined by Lemma~\ref{lem:paths-scope-order}. For each reached individual map position its destination name is already determined by the same lemma. In particular this does not require that the map itself be prescribed.
These rules use only the name in question with its prescribed prerequisites, available on every retained occurrence carrying that name. At an unresolved movement the prerequisites are independent of the member carrying the orbit name. The image of the entry's augmentation is the augmentation of its image by Lemma~\ref{lem:paths-schedule-injection}, using the singleton or empty test at the chosen endpoint. Hence these rules determine exactly its image signature.
\end{proof}

\begin{lemma}\label{lem:paths-scope-image}
Two witnesses on the same source with the same prefix map it bijectively onto the same subsystem of the original domain. This holds at every cut including a repetition of the current stage. Within the image, block paths, prerequisites and their incidences pull back under either witness.
\end{lemma}

\begin{proof}
The selected path is the same in both images by Lemma~\ref{lem:paths-scope-footprint}. Write $X_s$ for the class of signature $s$ in the uncut comparison domain, and $\Sigma$ for the signatures retained in the source. For $s\in\Sigma$ the prefix determines the target signature $\tau(s)$. We claim that for either witness $f$,
\begin{equation*}
      f(X_s)=X'_{\tau(s)}\qquad(s\in\Sigma),
\end{equation*}
where the prime indicates the target comparison domain. Fix one such class $X_s$. A representative for the indicated singleton or empty test of any one member is a true tuple and hence gives a bijection from this full class to the target class by that lemma. Its target class is the one determined by the prefix, since the entire augmentation is read. By the same lemma each witness maps every member into that class.
Each witness is injective by Lemma~\ref{lem:paths-schedule-injection}. The classes have the same finite cardinality, so its image is the whole class. Both images are therefore $\bigcup_{s\in\Sigma}X'_{\tau(s)}$. Inverses respect paths by that injection lemma. On a key or an endpoint, pull back the relevant incidences using the true representative of the single-entry or empty test, which acts bijectively on the entire augmentation. Uniqueness of pullbacks follows from injectivity.
\end{proof}

We can consequently compare two witnesses $f,g$ with the same prefix by forming $g^{-1}f$ on their common source. To use the result on a test we must still show that this difference has one representative on that test. To apply the locality estimates we will also need to change a map at one occurrence without losing earlier prescriptions. We do both in the next chapter.
\fi
\space%
\fi

\ifnum\LastChapter>58
\chapter{Correcting the maps at one address}\label{ch:differences}
\ifoutline\else
We compare the possible next readings at one address. At the start of a grade a movement orbit contributes one position. Once its movement has been prescribed, every remaining member contributes a position of its own. We then take abelian quotients of a group of loops at that member. After a bounded number of quotients we shall be free to choose the remaining whole maps independently.

Three facts make this possible. First, the attainable tuples in each abelian comparison form a coset, even on a restricted source. Second, the correction theorem of Chapter~\ref{ch:chains} applies with a short interval at every address. We will see that the address chain and just one step on the pointer chain suffice at any one node. Third, fixing the path already traversed leaves only a small cost for the next position. This last fact must survive changes of the operating group and repeated tests on the previously prescribed positions.

We use the source cosets and the free stage of \citet[Appendix~Q.3--6]{HJSub26}. We give the arguments for the order of Chapter~\ref{ch:schedule}, including the effect of keeping the same key at several different blocks. Throughout the chapter we use the data and the uncut groups of that construction.
\fi

\section{The group on a retained source}\label{sec:paths-differences}
\ifoutline\else

For two witnesses $e,f$ on the same retained source with the same prescribed prefix, Lemma~\ref{lem:paths-scope-image} gives equality of their images. With left actions we want the right difference $e^{-1}f$. Consider a key $y$ with source and target as in
\begin{equation*}
          y \xrightarrow{\ f_y\ } z
            \xleftarrow{\ e_{y'}\ } y',\qquad y'=e^{-1}(z).
\end{equation*}
The occurrence $y'$ belongs to the same restricted source as $y$. It can be different from $y$ until movement has been prescribed. We need this matching to work simultaneously on every operand of a test.

\begin{definition}\label{def:paths-differences-homogeneous}
Use any history of selections, stages and cuts of Definition~\ref{def:paths-scope-source}, including the current stage. Write $S$ for the resulting source. This includes any further admissible cut at this stage, in particular a star. Call a witness homogeneous at this stage if all its prefix prescriptions are the identity readings. These are the zero translations, identity movements and identity whole maps or their specified classes from the identity tuple. Denote their set by $\cH_S$. No prescription on a current residue or future value has yet been imposed.

At the additive stages take the current coefficient $V_y$ to be
\begin{equation*}
    V_y=
    \begin{cases}
       N_i &\text{at an initial output $y=i$},\\
       V(O_y) &\text{at the movement orbit of a member $y$},\\
       W_y^{[i]}/W_y^{[i+1]} &\text{at quotient step $i$ at a key $y$}.
    \end{cases}
\end{equation*}
Use the groups from Definition~\ref{def:paths-schedule-motion}. These are finite abelian $p$-groups at the stated stages. The group $V(O_y)$ is a single permutation group common to all members by Lemma~\ref{lem:paths-schedule-orbits}. The coefficient for a singleton orbit is zero. In the middle line the subscript on $V_y$ labels the orbit, and any member may be used to name it.
\end{definition}

\begin{lemma}\label{lem:paths-differences-composition}
For any prefix, the witnesses on $S$ form either the empty set or a set $e\cH_S$ for any one of them $e$. Here $\cH_S$ is a group under composition of bijections with their assigned whole maps and translations.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Right difference.} Take $e,f$ on $S$ with that prefix. By Lemma~\ref{lem:paths-scope-image} their images agree. For a source key $y$ put $y'=e^{-1}(f(y))$ on occurrences. Thus $e_{y'}$ and $f_y$ have the same destination name and can be compared, even if $e_y$ and $f_y$ end at different names. Use
\begin{equation*}
    (e^{-1}f)_y=(e_{y'})^{-1} f_y,
\end{equation*}
on maps, and subtract the initial translations. This formula is defined by Lemma~\ref{lem:chart-maps-composition}.

For a principal list at $\gamma$ pull its image under $f$ back by $e$ on the names of occurrences. Keep the initial positions fixed. The pullback stays on the path to $e^{-1}f(\gamma)$ since both assignments preserve and reflect ancestry by Lemma~\ref{lem:paths-schedule-injection}. This is a permitted list at the retained endpoint $e^{-1}f(\gamma)$. The test is required even when none of its principal entries was born at that endpoint. Its augmentation has as image under $e$ exactly the image of the original augmentation under $f$, by Lemma~\ref{lem:paths-schedule-injection}. Let $g$ realize $f$ on the original augmentation and $h$ realize $e$ on the pulled back augmentation. Then $h^{-1}g\in\cT$ realizes the assigned difference on the whole original test. Its root displacement is $d(g_0)-d(h_0)$ on the initial positions in that test. Thus all tests hold.

\textup{(2)}\enspace \emph{Prefix.} At every completed movement the prescribed images coincide on retained members, and the right difference reads identity there. At every previously processed individual map position the matched source is that same occurrence by Lemma~\ref{lem:paths-scope-order}. The resulting loop is identity or belongs to the last prescribed derived subgroup. Initial translations cancel where prescribed. So the difference lies in $\cH_S$. No equality $y'=y$ was used for an unresolved movement.

\textup{(3)}\enspace \emph{Products.} A homogeneous witness has image $S$ by comparison with the identity in Lemma~\ref{lem:paths-scope-image}. These decorated bijections compose associatively by Lemma~\ref{lem:chart-maps-composition}. We have a group since the identity belongs to $\cH_S$ and the set is closed under right differences. For $n\in\cH_S$ and an arbitrary witness $e$ with the given prefix, use $n$ on the original test and $e$ on its image test, composing their two true representatives.
This gives the tests of $en$. A previously prescribed movement is unchanged by the identity action, and right multiplication by an element of the indicated derived subgroup preserves the prescribed map class. This gives the whole set of witnesses, since $f=e(e^{-1}f)$.
\end{proof}

The next statement compares solutions in two ways. On one source we take differences on all tests, as above. Between two sources we can compare any two local readings at the same position by the test of that position alone, provided the two prescriptions agree on the earlier data required there.

\begin{lemma}\label{lem:paths-differences-coset}
At each additive stage there is a homomorphism
\begin{equation*}
    \Delta_S:\cH_S\longrightarrow\bigoplus_{y\in Y(S)}V_y ,
\end{equation*}
where $Y(S)$ is the set of retained current positions. For a fixed prefix the joint tuples of current readings, expressed relative to local origins, are empty or one coset of $U(S)=\im\Delta_S$. Origins at a single position work across all sources retaining that position and the same preceding prescription. For stars $S_1\subseteq S_2$ of the same exposure, witnesses restrict from $S_2$ to $S_1$ and the coordinate projection sends $U(S_2)$ into $U(S_1)$.
\end{lemma}

\begin{proof}
For initial positions use translations, since each position is fixed. At a current movement all of $O_y$ is retained by Lemma~\ref{lem:paths-scope-closure}. A homogeneous witness acts by one translation there. Indeed the representative on a singleton with its prerequisites belongs to $T_y$, since the block and the prerequisite maps are fixed. The pair tests force its induced action to give the assigned movements on the entire orbit by Lemma~\ref{lem:paths-scope-order}.

Translations compose additively. For an arbitrary prefix two witnessing choices give bijections to the same orbit, and the inverse of the first composed with the second acts by a translation, by Lemma~\ref{lem:paths-scope-order}. This is the reading of their right difference, including the change to the matched source member in Lemma~\ref{lem:paths-differences-composition}.

At a map position an identity movement fixes the member for a homogeneous witness. Its map represents a loop in $W_y$ by Lemma~\ref{lem:paths-scope-order}. It lies in $W_y^{[i]}$ by the prefix. Products at that member therefore give addition in the indicated quotient. More generally two witnessing choices, one at a time on the singleton test, have a relative loop in $W_y^{[i]}$.
For a movement this comparison needs the common earlier maps at all its prerequisites, including the entering maps. At a member at step $i$ it also uses the prescribed movement there and all earlier quotient readings at that member, through step $i-1$ if $i>0$. Hence one reference reading from any witnessing star containing the site serves on every such star, with coordinates obtained by composing its inverse on the left. If no such choice exists the corresponding local problem is already infeasible.

These rules give a homomorphism on homogeneous witnesses. In any of the indicated coordinates, writing $v_y(f)$ for the reading of a witness $f$, we have
\begin{equation*}
    v_y(en)=v_y(e)+\Delta_S(n)_y\qquad(n\in\cH_S).
\end{equation*}
Thus Lemma~\ref{lem:paths-differences-composition} gives the claimed coset for any fixed choices of origins. On a smaller star every test is an old test at precisely that endpoint. Its prefix readings are inherited, including a specified movement on any remaining members. Restriction therefore gives the last assertion.
\end{proof}

Only the group of differences needs an action. We can therefore compare two source sets transported to each other even if their prescribed values fail to correspond.

\begin{lemma}\label{lem:paths-differences-action}
Let a subgroup of $\cJ$ preserve the history of selected blocks and stage types. For $a$ in it and a source $S$ carried to $aS$, conjugation induces a group isomorphism
\begin{equation*}
    \cH_S\longrightarrow\cH_{aS},
\end{equation*}
equivariant under composition of transports. At an additive stage the homomorphisms $\Delta$ intertwine this isomorphism with the coefficient transports. The assertion requires no invariance of a nonidentity prefix.
\end{lemma}

\begin{proof}
For each test of $aS$ take its inverse image by the true operating transport. A representative $t$ on that augmentation gives the representative $a\cdot t$ by Lemma~\ref{lem:chart-tuples-tuple-group}. On maps the rule for $n\in\cH_S$ is
\begin{equation*}
    (a n a^{-1})_{a y}=a_{n(y)}\, n_y\,a_y^{-1},
\end{equation*}
where $a_y$ is the transport class of the appropriate component at the indicated occurrence. The composition law and representative independence follow from Lemma~\ref{lem:chart-maps-composition}. On initial outputs use the specified root action. This carries identity prefixes to identity prefixes. For movement use conjugation of $V(O_y)$ by the bijection of occurrences in Lemma~\ref{lem:paths-schedule-orbits}. For loops use Lemma~\ref{lem:chart-tuples-loop-action} and functoriality of derived subgroups. Thus the transports on the coefficients depend only on the true operating action. The inverse assertion follows on using $a^{-1}$.
\end{proof}
\fi

\section{An address and one more pointer}\label{sec:differences-chains}
\ifoutline\else

To apply Theorem~\ref{thm:chart-correction-correction} inside a physical tree, we must also supply the earlier readings on the path to the selected block. There are two ways of going back along this path. One forgets entries of the address. The other follows pointers in the component tree. The two resulting chains give more information than the abstract hypotheses of that theorem require.

\begin{lemma}\label{lem:paths-differences-chains}
Fix a physical block $\beta$ before restrictions. In the physical subtree rooted at $\beta$ put all the occurrences born along the path through $\beta$ at its root, retaining the original labels $(u,E)$ and keeping distinct occurrences separate. Leave all occurrences at strict descendants in their own birth blocks. This gives data of Definition~\ref{def:chart-correction-allowance}, with the parameters $R,w_0,t$ of Definition~\ref{def:paths-schedule-bounds}. Every test at or below $\beta$ uses a permitted set of readings in that description.
\end{lemma}

\begin{proof}
Take the chains starting at $B_\beta$ formed respectively by
\begin{equation*}
    B_\gamma\quad (\gamma\Le_t\beta),\qquad
    P_u=B^\beta_u\quad (u\preceq v_\beta),
\end{equation*}
in order back up the two paths, deleting repetitions. These are increasing by Lemma~\ref{lem:paths-schedule-nested} and Lemma~\ref{lem:chart-tuples-predecessor}. For $\gamma\Le_t\beta$ and $u\preceq v_\gamma$ we have
\begin{equation*}
    P_{v_\gamma}\Le B_\gamma,\qquad B^\gamma_u=F_{u,v_\gamma}(B_\gamma)=B_\gamma\vee F_{u,v_\gamma}(P_{v_\gamma})
    =B_\gamma\vee P_u.
\end{equation*}
The inclusion follows from nesting at component $v_\gamma$. The equalities use the relative pointer formula. Thus every such $B^\gamma_u$ is a center, also after refining the chains. It contains $B_\beta$, and by Lemma~\ref{lem:paths-schedule-separation} any occurrence $(\gamma,u,E)$ satisfies $E\Le B^\gamma_u$ and $r(E)-r(B^\gamma_u)\Le w_0$.

In each case the reading and its birth address also determine the center. Indeed,
\begin{equation}\label{eq:differences-center}
    B_\gamma\vee E=B^\gamma_u=B_\gamma\vee P_u.
\end{equation}
Take a fresh terminal $D_\xi\Le B_\gamma$ giving the occurrence. By Definition~\ref{def:paths-schedule-birth}, enlargements and monotonicity of each pointer give $F_{u,v_\gamma}(D_\xi)\Le E$. Joining it with $B_\gamma$ gives $B^\gamma_u$ by Lemma~\ref{lem:chart-tuples-predecessor}.

At a strict descendant $\gamma$ use the corresponding $B^\gamma_u$, which contains $B_\gamma$ and obeys the same estimate. Each child address is a fresh reading at its parent, so the change of its rank is at most $w_0$ by Lemma~\ref{lem:paths-model-increment}. All the cap and dimension requirements hold by Definition~\ref{def:paths-schedule-bounds}.

Moving the earlier occurrences to the root of this auxiliary tree only places them together for applying the correction theorem. Every test ending in this subtree still uses one path and has the required node $Z$ for its augmentation by Lemma~\ref{lem:paths-schedule-cost}. It retains the original endpoint, order and identifications of the readings.
\end{proof}

In Lemma~\ref{lem:chart-correction-centers} we had to reach the prescribed reading $E$ knowing that it lay at distance at most $w_0$ below a join of the two chains. By \eqref{eq:differences-center}, once the birth address has been reached, joining with $E$ has exactly the same effect as joining with the indicated pointer. Thus one step on the second chain suffices.

\begin{lemma}\label{lem:paths-differences-step}
For the data of Lemma~\ref{lem:paths-differences-chains} there is a choice of allowed edges satisfying both conclusions of Lemma~\ref{lem:chart-correction-centers} with parent length bound
\begin{equation*}
    t'=\max\{t,w_0+2\}.
\end{equation*}
The bound $t'$ equals $t=l w_0$ unless $l=2$ and $w_0=1$.
\end{lemma}

\begin{proof}
Put $B=B_\beta$ and $\delta_X(A)=r(X)-r(X\vee A)$. Form $D_X$ by the rules in Lemma~\ref{lem:chart-correction-centers} using only the address chain. Thus join $X$ with $B$ if $\delta_X(B)\Le t$ and with each refined address $A$ with $\delta_X(A)\Le w_0+1$.

If $\delta_X(B)\Le w_0$, adjoin also the first member of the refined pointer chain not contained in $D_X$, if any, to give $H_X$. In all other cases take $H_X=D_X$. The extra join costs one by Lemma~\ref{lem:chart-boundaries-exchange}, since the preceding member lies in $D_X$. When this rule applies, $r(X)-r(D_X)\Le w_0+1$. Thus $r(X)-r(H_X)\Le t'$.

If $X\Le Y$, then $D_X\Le D_Y$ and eligibility persists by Corollary~\ref{cor:chart-intervals-modular}. The first missing member at $X$ either belongs to $D_Y$ or is still the first missing member at $Y$. Thus $H_X\Le H_Y$. Allow all parent edges from $X$ up to $H_X$. The diamond and internal edge arguments in Lemma~\ref{lem:chart-correction-centers} apply unchanged.

For a root reading $E$ let $A=B_\gamma$ and $P=P_u$ as in Lemma~\ref{lem:paths-differences-chains}. Take $Z\in I(B)$ with $Z\Le X<E$. The first rule gives $B\Le D_X$, since $\delta_X(B)\Le \delta_Z(B)\Le t$. Suppose $E\wedge D_X=X$. Then the induction up the address chain in Lemma~\ref{lem:chart-correction-centers} gives $\delta_X(B)\Le w_0$ and $A\Le D_X$. Indeed each member $A'\Le A$ already in $D_X$ satisfies $E\wedge(X\vee A')=X$, whence
\begin{equation*}
    \delta_X(A')=r(E)-r(E\vee A')\Le r(E)-r(A\vee P)\Le w_0.
\end{equation*}
The successor, if still below or equal to $A$, therefore qualifies by the exchange lemma.

Now $E\not\Le D_X$ since $E>X$. By \eqref{eq:differences-center},
\begin{equation*}
    D_X\vee P=D_X\vee A\vee P=D_X\vee A\vee E=D_X\vee E>D_X.
\end{equation*}
The first missing pointer lies below or equal to $P$, so $D_X<H_X\Le D_X\vee E$. In the interval above $X$ we have by Corollary~\ref{cor:chart-intervals-modular}
\begin{equation*}
    D_X\vee(H_X\wedge E)=H_X\wedge(D_X\vee E)=H_X.
\end{equation*}
Thus $H_X\wedge E>X$. This also holds when $D_X\wedge E>X$. Taking a parent towards that meet at each step gives the required path.
\end{proof}

The exception in this lemma can occur. We give the details to distinguish a restriction on the allowed edges from a possible lower bound on a derived length. Take the affine group
\begin{equation*}
       G_0=\bar G=V\rtimes\SL(V),\qquad C=K_0=L_e=V,
\end{equation*}
with $V$ of sufficiently large dimension over $\F_q$ and $W=V$. Take one component edge $e$, zero displacements and diagonal linear transports. Enter the child component at a dummy address. In that component first specify an affine point, then successively append two independent vectors in the linear action. Use all transported choices. At the affine point include every nonzero vector as a possible fresh record. At the last block read its bare address again. Use each new vector together with the earlier address so that the equivariant projections are defined on the entire high domains. All readings can be bare. Each successive rank increase is at most one, and the conditional orbit sizes are at most $q^{\dim V}$. For instance one may take $q=2$ and $\dim V$ of order $k$ in the high-rank range.

At the affine origin with vectors $a_1,a_2$, write $T(U,0)$ for the linear subgroup fixing $U$ pointwise. The upper node of the last block and two of the earlier readings are
\begin{equation*}
      X=T(\langle a_1,a_2\rangle,0),\qquad Y_i=T(\langle a_i\rangle,0)
            \quad(i=1,2).
\end{equation*}
They have ranks three and two respectively. Indeed the scalar has two or one prescribed vectors and the affine point costs one moving copy in each case. All these linear stabilizers are perfect by the description of a pointwise scalar in Chapter~\ref{ch:frames}.

Rereading gives the pointer $F_e(X)=V\rtimes X$ of rank two. In fact $[V,X]=V$ by the linear action on a complement of the two vectors and the shears into their span. At the root of the auxiliary tree for this last block take $Z=X$. Each of the three required paths to $Y_1,Y_2,F_e(X)$ must consist of its single parent edge. Now $Y_1\vee Y_2=\SL(V)$ since the two distinct parents of $X$ lie under that rank-one node. Adjoining the pointer gives all of $G_0$. Thus a common upper node for the allowed parents requires a drop of three, even when $t=2$.
\fi

\section{Free choice after the last quotient}\label{sec:differences-protected}
\ifoutline\else

Suppose that one map at a given grade is to be changed. This must leave all other members of the grade fixed, including those in other components. The correction theorem asks for a containment in each join of the selected node with a protected one. We will identify that join with a prerequisite at which the whole map has already been prescribed.

\begin{lemma}\label{lem:paths-differences-protected}
Fix $y=(\beta,v,D)$ in the uncut system. Protect all occurrences in strict ancestor blocks of $\beta$, all at earlier grades of $\beta$, and all others at the same grade in $\beta$. Let $\cY$ be the upward closure in the full formal chart of the nodes of the protected occurrences in components at or below $v$. Then
\begin{equation*}
    Z\Ge D,\quad Z\in\cY
            \quad\Longrightarrow\quad J_y\Le Z.
\end{equation*}
In particular $W_y$ is trivial if $D\in\cY$.
\end{lemma}

\begin{proof}
For a protected occurrence $(\gamma,u,E)$ with $v\preceq u$, we have $u\preceq v_\gamma\preceq v_\beta$. All the ratio groups from $v$ to $u$ normalize $D$ by Lemma~\ref{lem:paths-schedule-separation}, hence also its ancestors by Lemma~\ref{lem:chart-tuples-predecessor}. In particular they normalize $D\vee E$, a node by Lemma~\ref{lem:chart-nodes-rank-drop}. Consequently
\begin{equation*}
    D\vee E=D\vee F_{vu}(E)=:D'.
\end{equation*}
Indeed the left side contains $E$ and each successive pointer, and the reverse containment uses $E\Le F_{vu}(E)$.

The pointer steps place $F_{vu}(E)$ in component $v$ at block $\gamma$. The bound $B^\gamma_v$ there contains both this node and $D$ by Lemma~\ref{lem:paths-schedule-nested}. Thus $D'$ itself occurs there by interval closure in Definition~\ref{def:paths-schedule-birth}. For a strict ancestor block it is a prerequisite of $y$, even if $D'=D$.

Suppose $\gamma=\beta$. For $u=v$ we have $E\ne D$ and $r(E)\Le r(D)$ by the grade comparison. Thus $E\not\Le D$ by strict rank drop under proper containment. If $u\ne v$, the pointer inequality of Lemma~\ref{lem:chart-tuples-predecessor} and the grade comparison give
\begin{equation*}
    r(F_{vu}(E))-r(B^\beta_v)\Le r(E)-r(B^\beta_u)
    \Le r(D)-r(B^\beta_v) +\operatorname{depth}(v)-\operatorname{depth}(u) <r(D)-r(B^\beta_v).
\end{equation*}
Then $F_{vu}(E)\not\Le D$. In both cases $D'$ is a strict ancestor of $D$ in its interval at $\beta$, hence a prerequisite at $v$.

This proves $J_y\Le D'=D\vee E$ for every indicated occurrence. Every $Z$ in the assertion contains at least one such join. The final claim follows from $J_y\Le D$ and the formula for $W_y$.
\end{proof}

We now choose the common number of map quotients in Definition~\ref{def:paths-scope-stages}. This is the same integer throughout the uncut system and all its restrictions. The choice uses the rank difference $t$ at a test and the absolute rank cap $R$ for separate purposes.

\begin{lemma}\label{lem:paths-differences-correction}
For the original chart with padded $R$ as in Definition~\ref{def:paths-schedule-bounds}, there is a positive integer
\begin{equation*}
    c=O_A\!\bigl((R+1)\bigl((t+1)z+\log(2+R+j)\bigr)\bigr),
\end{equation*}
common to all map stages. At a free step fix a retained occurrence $y=(\beta,v,D)$. For any $w\in W_y^{[c]}$ there is a homogeneous witness on the retained system with loop $w$ there, with identity at all other keys at this same step and zero initial output. It may change later maps.
\end{lemma}

\begin{proof}
Choose the common integer of Definition~\ref{def:chart-correction-cutoff}, using $t'$ from Lemma~\ref{lem:paths-differences-step} in place of $t_+$. The proof of the correction theorem uses this length only for descent on the permitted parent edges, including the descent on each child in Lemma~\ref{lem:chart-correction-inheritance}. The new edges supply both the paths to the root readings and all internal edges. The child intervals have length at most $t\Le t'$. More precisely, apply Definition~\ref{def:chart-gauge-parameters} with $\ell=2^{\lceil t'\log q\rceil}$, still using $\tau=R$ and the absolute stages $R-r(X)$. Use the resulting $b$ in \eqref{eq:chains-cutoff}. Since $t'\Le t+1$, this gives the stated estimate.

For $w=1$ the identity suffices. Otherwise use both chains and the tree of Lemma~\ref{lem:paths-differences-chains}. Apply Theorem~\ref{thm:chart-correction-correction} at $(v,D)$ with $J=J_y$ and the protected set of Lemma~\ref{lem:paths-differences-protected}. In the physical subtree at $\beta$ use the resulting component maps at every occurrence. Use the identity elsewhere and zero at all initial outputs.

The maps given by the theorem agree with the identities assigned on the physical path strictly above $\beta$, since a component either lies outside the component subtree at $v$ or its protected node lies in $\cY$. The same argument preserves all preceding grades and all other occurrences of this grade at $\beta$. The map at $y$ itself fixes the name and lies in the prescribed derived subgroup.

For the movement use a representative $b_0\in U\cap J_y\cap N_{G_0}(D)$ of $w$ as in the correction theorem. If $D<B^\beta_v$, then every $D<E\Le B^\beta_v$ occurs among the prerequisites, so $b_0$ belongs to $U_D$ of Definition~\ref{def:chart-maps-movement}. Thus it fixes the entire interval orbit by Lemma~\ref{lem:chart-maps-orbit}. If $D=B^\beta_v$ the orbit is a singleton. In either case the chosen loop has trivial class in every previously prescribed quotient since $w\in W_y^{[c]}$.

To define target blocks follow the assigned entering maps, using the fixed labels. For any endpoint in this physical subtree, Lemma~\ref{lem:paths-schedule-cost} places the augmentation of each test within the required rank difference $t$. The correction theorem gives \emph{one passing tuple} on the readings of that augmentation, with entire original output zero. This includes the unchanged keys on the path above $\beta$. Consequently the assigned maps at addresses give a valid target path, and the assigned keys have their required targets at the corresponding births.
Singleton and empty tests suffice for these assertions. In particular the choice of a tuple for a longer test cannot change a target already determined on one of these lists. For a test with any allowed principal list use the corresponding representative on that augmentation. At every other endpoint the identity tuple suffices. This proves all tests in the uncut domain, and restriction proves them on the retained source. The unchanged prefix makes this a homogeneous witness, which maps the retained source onto itself by Lemma~\ref{lem:paths-differences-composition}.
\end{proof}

At this point there is no need to coordinate the choice of representatives of maps in the different stars. The map itself, including its target, is specified on a member of the source, and the correction acts there by composition on the right.

\begin{lemma}\label{lem:paths-differences-free}
At a free step assume the same prefix has witnesses on a family of stars covering every current site. At each site choose the full map from any one of those witnesses. Every star of the family then has a witness with all its current maps equal to the chosen ones.
\end{lemma}

\begin{proof}
In one star compare each of its present maps with the chosen map for that member. Both have a true representative on their singleton augmentations. By Lemma~\ref{lem:paths-scope-order} the relative value is a loop, and by the common prescribed quotient it lies in $W_y^{[c]}$. Explicitly, write $g_y$ for the present class in the star and $h_y$ for the chosen class. They have the same destination. Apply Lemma~\ref{lem:paths-differences-correction} with $w=g_y^{-1}h_y$ and compose the witness in this star on the right by that homogeneous witness. At $y$ the new class is $g_y w=h_y$ since the correction fixes the name.
This preserves the prefix by Lemma~\ref{lem:paths-differences-composition}, changes the map as required and leaves each of the other current maps unchanged. Repeat over its finite set of current members. No commutation on later keys is needed. Use the same chosen values in every star.
\end{proof}

It remains to construct the stars on which we will do this. The frames used to index the stars must be small enough for a single abelian comparison. The absolute cap $R$ used in correcting the maps can be larger.
\fi

\section{The cost of a point after the address is fixed}\label{sec:paths-conditional}
\ifoutline\else

A fresh record $\xi$ at the end of a long path can have a large orbit. To name its chart node once and for all, we allow rank of order $M=(1+H)w$ for that orbit. To prescribe its map we first fix the path so far. The next record then costs only order $w$. We use the orbit calculus of \citet[Appendix~W.1--2]{HJSub26} in these two different groups.

The second estimate is needed also on subspaces much smaller than the original ambient space. For this reason we take the conditional orbit estimate first in the high group, then restrict the resulting scalar and point grades. There is a second issue. One point may lead to many members and movement orbits by \eqref{eq:schedule-close}. We will bound the cost of naming all these positions at once.

\begin{definition}\label{def:paths-conditional-support}
For an omitted paired frame in the high space we say that a block $Z$ avoids it if $Z$ is in its paired complement. In either sign the projection of the omitted frame to $Z$ is then zero. We will work with paired blocks $Z$ inside $W$ and perfect subgroups $G\Le\cJ$ fixing a selected block $\beta$, with scalar precisely $\SL(Z)$ supported there. Its kernel is denoted by $P$. The group acts on all the original data, including the uncut records at $\beta$.

An orbit bound at a point $y$ for $G$ consists of a frame $B$ inside $Z$ with
\begin{equation*}
    S_B\Le\pi(G_y),
\end{equation*}
and a bound on the moving count of the actual grades from $P$ to $P_y=P\cap G_y$, thin on $S_B$. Here $S_B$ denotes the scalar on $Z$ off $B$ acting trivially elsewhere. The action on grades is through the scalar by Lemma~\ref{lem:chart-orbits-grade-action}. The two bounds on an orbit refer, respectively, to the paired rank of $B$ and to this moving count. For operating groups use $\pi$ also for the common scalar of the component maps.

Throughout the large-ambient argument use enough scalar room, for instance
\begin{equation*}
    \dim Z\Ge E_{\mathrm{site}}=C_A\bigl(1+(1+M)^2 z+\log(2+j+d_*)\bigr),
\end{equation*}
with a sufficiently large constant. This covers the logarithm of the number of prerequisites of a single key. In particular after $O_A(w)$ further omissions the dimension $a$ is at least $30$, larger than the individual signed spaces in the tests on positions, and
\begin{equation*}
    N_*<q^{a-1}-1,
\end{equation*}
by Lemma~\ref{lem:paths-schedule-separation}. These dimensions concern original record marks, coefficient columns and short marks from preceding tests. The additional spaces for entry to a child in Definition~\ref{def:paths-model-blocks} are separate. None is needed for a point bound at the parent, even for the point naming that child's bare address. Earlier entries are already fixed by $G$. In the small-dimensional cases the locality implication of Chapter~\ref{ch:radii} will include the whole source among its hypotheses.
\end{definition}

\begin{lemma}\label{lem:paths-conditional-original}
There are paired frames $B_\beta^0$ in $\bar V$ of rank $O_A(\operatorname{depth}(\beta)w)$, increasing along paths by $O_A(w)$ paired axes per step and empty at the root, with surjective projection
\begin{equation*}
    A_\beta=\bar G_{b_\beta}\cap\pi^{-1} S_{B_\beta^0}
             \longrightarrow S_{B_\beta^0}.
\end{equation*}
For every fresh bare point $\xi$ at $\beta$, in this cover of the high complement, both the rank of an orbit frame and the moving count there are $O_A(w)$. These frames for analysis do not enter the permanent point names or the tests of the current source.
\end{lemma}

\begin{proof}
Use induction down the physical path. It starts with the fixed root address and the measured cover. The complement of $B_\beta^0$ still has a fixed positive fraction of the high dimension by Lemma~\ref{lem:return-sizes-margins}, since the total number of steps is $O_A(1+H)$ and the sum of the ranks to be omitted is $O_A(M)$. At a fixed such frame, $A_\beta$ has $p$-group kernel and
\begin{equation*}
    \log|A_\beta \xi|\Le C_A k,
\end{equation*}
by the conditional estimate \eqref{eq:schedule-conditional}. Apply Lemma~\ref{lem:return-labels-broad} at this high dimension with $L=1$. For a child $\delta$ use its address as $\xi$ and append the frame just obtained inside the preceding complement. The old frame and the new one form a paired direct sum. The stabilizer of the child address then covers the new complementary scalar. Its projection to the old address is genuine, so this gives the required $A_\delta$. At other fresh records use the assertion without changing the block frame.
\end{proof}

If $Z$ has small dimension compared with $h$, a bound obtained directly from the size of an orbit under the supported group may be too large. We use the high group to estimate the moving count. We will then obtain point coverage in the desired group by the affine displacement calculation of Chapter~\ref{ch:extensions}.

\begin{lemma}\label{lem:paths-conditional-fresh}
Suppose $Z$ avoids $B_\beta^0$ of Lemma~\ref{lem:paths-conditional-original}. At every fresh point of $\beta$ the orbit bound for $G$ has paired rank and moving count $O_A(w)$. The same holds at each initial position, in any supported group at the root. At such a position include the projections of its specified coefficient columns in the frame at cost $O_A(w)$.
\end{lemma}

\begin{proof}
The map at $v_\beta$ on $G$ is a homomorphism over the scalar into $A_\beta$. It lands there by the avoidance assumption and the true address equality in Definition~\ref{def:paths-model-blocks}. Its image could have a much smaller scalar than that of $A_\beta$. Apply the supported-subgroup assertion of Lemma~\ref{lem:return-labels-broad} in $A_\beta$ to this image. Concretely project the short high frame inside the high complement to $Z$ in both signs and complete the projections.
For the ambient high stabilizer, the new complementary scalar is still covered. Its point grades restrict with unchanged moving counts. Use Lemma~\ref{lem:chart-orbits-point-mark} to fix the point in the indicated image group. This may use another axis per moving copy. The grades there have at most the old multiplicities by Lemma~\ref{lem:chart-orbits-inheritance}. In particular the number of additional axes is bounded by the count at high dimension.

Pull back this estimate to $G$. The homomorphism kernel fixes the point since the record action is that of the indicated component. Thus preimages of the image orbit series have the prescribed endpoints $P,P_\xi$ and exactly the same factors. Apply Lemma~\ref{lem:chart-orbits-refinement} for the intrinsic series. For initial positions use the root homomorphism and the original orbit bound $O_A(k)$, adding also the specified columns by Lemma~\ref{lem:chart-frames-completion}.
\end{proof}

Here is a related fact about small spaces that a stabilizer preserves setwise. It will determine how many old tests we must include when making the next mark.

\begin{lemma}\label{lem:paths-conditional-spans}
Suppose $R'\Le G$ projects onto the full scalar on a paired subblock $Z'\Le Z$, with identity outside it. If $R'$ preserves a signed subspace of either sign over a larger block containing $Z'$ and that subspace has dimension less than $\dim Z'$, then its projection onto $Z'$ in that sign is zero.

In particular let $a$ be a signed mark in $Z$ with a completion $B$ leaving a complement $Z'$ of dimension at least three. If $T(a)$ preserves a signed space in $Z$ of dimension less than $\dim Z'$, then this space is contained in the corresponding space of $a$.
\end{lemma}

\begin{proof}
If $\dim Z'\Le1$, the strict dimension inequality already forces the given space to be zero. Otherwise the projection is invariant since $R'$ respects the paired decomposition. The special linear group on $Z'$ acts irreducibly on both signed spaces, as follows already by transitivity on nonzero vectors of either sign. Dimensions exclude the whole space.

In the second assertion use the first one on the supported scalar on $Z'$, or just use irreducibility there. The given space projects to zero on $Z'$, so this scalar fixes it pointwise. Its pointwise kernel inside $T(a)$ is normal since $T(a)$ preserves the space. By Lemma~\ref{lem:chart-frames-normal-generation} the kernel is all of $T(a)$. Use the two fixed spaces in Lemma~\ref{lem:chart-frames-structure}.
\end{proof}
\fi

\section{Ordering all the names from one record}\label{sec:differences-origin}
\ifoutline\else

We cannot in general recover a particular occurrence from a fresh record by an equivariant choice. Closing the record under both operations in \eqref{eq:schedule-close} does give an equivariant \emph{set} of occurrences. We keep the whole set until after the calculation of its orbit grades.

\begin{lemma}\label{lem:paths-conditional-origin}
Fix $G,Z$ as in Lemma~\ref{lem:paths-conditional-fresh} and a fresh point $\xi$ in the uncut system. Let $B$ be the short frame from that lemma. Define
\begin{equation*}
    R'=(G_\xi\cap\pi^{-1}S_B)^\infty.
\end{equation*}
For each occurrence $y$ in the within-block closure of $(v_\beta,D_\xi)$, $R'$ fixes both $y$ and its orbit name $O_y$.
\end{lemma}

\begin{proof}
The group $R'$ is perfect and covers $S_B$. The entire stabilizer $G_\xi$ fixes the starting key in the original chart by the true point action and Lemma~\ref{lem:paths-model-records}, including equivariance of its qualification. The set of occurrences obtained by iterations of the two steps in the block from that key is invariant under $G_\xi$ by Lemma~\ref{lem:paths-schedule-nested} and Lemma~\ref{lem:chart-tuples-predecessor}. It has size at most $N_*$, since every resulting node contains $D_\xi$, with one occurrence per component in the block for each such node. Use the count of Lemma~\ref{lem:paths-schedule-separation}.

Hence $R'$ fixes each of those occurrences by Lemma~\ref{lem:chart-frames-small-permutation} and the room of Definition~\ref{def:paths-conditional-support}. The orbit name is then fixed by Lemma~\ref{lem:paths-schedule-orbits}. This does not require a bound on the number of members of a movement orbit.
\end{proof}

\begin{lemma}\label{lem:paths-conditional-scheduled}
Under the hypotheses of Lemma~\ref{lem:paths-conditional-fresh}, each movement-orbit position and each individual map position in $Z_\beta$ has a frame and moving count $O_A(w)$. For a member from a record $\xi$ as in Lemma~\ref{lem:paths-conditional-origin}, its frame and that of its movement position can be the very frame for $\xi$, with no more moving copies than $\xi$ on the complementary scalar. In fact this one bound holds for an ordered tuple of all the members obtained from that starting key within the block, together with their movement orbit names. It holds even if the record's own key is absent from an inherited source.
\end{lemma}

\begin{proof}
For a member take a starting record $\xi$ by Definition~\ref{def:paths-schedule-birth}. For a movement position first choose any of its members. Use the set of occurrences in Lemma~\ref{lem:paths-conditional-origin}. It is invariant under $G_\xi$ and has size at most $N_*<q^{a-1}$ where $S_B=\SL_a(q)$.

Adjoin to $\xi$ an arbitrary ordering of this entire set. By Lemma~\ref{lem:chart-orbits-ordered} this preserves coverage of $S_B$ and adds no moving copies. Each occurrence determines its movement orbit by Lemma~\ref{lem:paths-schedule-orbits}. The ordered tuple in the assertion, and any specified entries of that tuple, are thus equivariant images on the orbit of this enlarged point. For example, for one member $y$ in this order, write $\widetilde \xi$ for the enlarged point. We have
\begin{equation*}
       P_{\widetilde \xi}\Le P_y\Le P_{O_y}.
\end{equation*}
The entire ordered tuple with its orbit names also has kernel stabilizer containing $P_{\widetilde \xi}$. Apply Lemma~\ref{lem:chart-orbits-inheritance} with this enlarged lower endpoint.

Transport the chosen ordering on $G\widetilde \xi$. Different points above the same record may carry different orderings. No invariant rule for ordering a whole family is required. The action throughout is on the original uncut records. In particular, if a restriction has removed the key of $\xi$ while retaining a key at a larger node, the calculation of the latter's cost can still use $\xi$.
\end{proof}

When we have the required point action for one choice of frame, we shall often pass to a different frame containing a specified signed mark. A common supported group compares the two actions on the same intrinsic grades.

\begin{corollary}\label{cor:paths-conditional-repeat}
At any one of these positions, let a signed mark admit an $O_A(w)$ completion and ensure point coverage off each such completion. On any such complement the point grades are thin with the same counts as in the orbit bound. This persists on every supported subblock of that complement in the stable range. When bounds are used within a further subgroup with the point still covered there, the counts can only decrease.
\end{corollary}

\begin{proof}
Complete the two frames together in both signs. The common supported dimension is at least half the dimension of the second support by the room in Definition~\ref{def:paths-conditional-support}, enlarging its constant if needed. For the same grade series the two actions agree on that common scalar, since point lifts of a scalar have the same action by Lemma~\ref{lem:chart-orbits-grade-action}. Use part 3 and then parts 1 and 2 of Lemma~\ref{lem:chart-orbits-inheritance}.
\end{proof}
\fi

\section{The least mark and all earlier tests}\label{sec:paths-visibility}
\ifoutline\else

A star tests the source positions visible on a chosen frame. We adapt the horizontal argument of \citet[Appendices~Q.5--6 and~W.1--2]{HJSub26}. At every visit to a position, test all the earlier marks needed to reach it. This makes restriction to the next stage possible even if the operating group has been replaced by a subgroup since the first visit.

The cost could appear to grow with the number of earlier marks. For a single current position, one perfect stabilizer preserves every one of the old spaces. The pointwise scalar at the least mark of the position is normally generated by the scalar off a short frame. The latter fixes each of the old projected spaces pointwise by its dimension. Thus the least mark computed from the position alone already contains all the required spaces, however many earlier tests have been made.

\begin{definition}\label{def:paths-visibility-history}
In a calculation start at the root, with $Z=W$ and $G=\cJ^\infty$. Use one current supported block $Z$ and one operating group $G$ as in Definition~\ref{def:paths-conditional-support}. The high frame $B_\beta^0$ of Lemma~\ref{lem:paths-conditional-original} is avoided. The group acts on the uncut system, preserving the selected physical path and the inherited source. At the same support it is unchanged on advancing one stage.

A restriction keeps a subgroup of the present group on a nested supported scalar, acting trivially on the paired complement of the new support. It may keep a whole star as its new inherited source, fixing the frame of that star. At the end of a block it may select one child, fixing that child and retaining the earlier prescribed part of the path. We require that all entering address tests of the selected path have their signed spaces in the omitted frames. We will verify this condition when we construct the group at an entry. In particular they impose no further rank on stars within $Z$. The root requires no such tests.

Assume the dimension room of Definition~\ref{def:paths-conditional-support} in making a new mark. At each reached stage keep the marks used for the restriction tests, with their original group and support. Under later restrictions, use their projections to the current support on each sign. Changing a support by selecting a paired subblock counts the entire paired complement as omitted for this convention.

At an entry to a child also omit the projections of the signed spaces for its additional labels (see Definition~\ref{def:paths-model-blocks}). These spaces have zero projection to the support after that entry and to every subsequent support, by Lemma~\ref{lem:chart-frames-completion}. They are used to choose the subgroup at the entry. They are never a filter on the parent's positions.
\end{definition}

For example, a member in a later map quotient may have been tested first through its movement orbit, then individually on a frame $X$, and then again after passing to a group over a smaller support. We must retain the mark of its movement orbit, the mark used at $X$ and the mark for the smaller support. The test at the new quotient must imply all three tests after projection.

\begin{definition}\label{def:paths-visibility-required}
At a current position $y$ in the inherited source take the following pairs of signed spaces projected to the current support.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For initial positions take their specified coefficient columns. For a member $D$ take the ordinary mark of $D$. At a movement take the common ordinary mark of the orbit.
\item Include all earlier marks at this position, its earlier movement if applicable, and all earlier marks at its true prerequisites. For a movement these prerequisites are common by Lemma~\ref{lem:paths-scope-order}. Include repeated tests made in smaller-count calculations at this very exposure.
\item The entering tests of the selected path are already in omitted frames. No additional label of any future child is required, even at the key reading its bare address. No earlier output is a required operand of a map solely because it is an output. When an output is included as a principal entry of a list, it uses its own visibility test.
\end{enumerate}
Write $\lambda_y$ for the two spans of the resulting spaces. At a free stage use the same member and include the last map test. Once a stage has passed, its mark is kept, without recalculating it for the old position. When the same exposure is repeated with a smaller operating group, keep its previous mark as well as constructing the new one.
\end{definition}

\begin{lemma}\label{lem:paths-visibility-mark}
There is an absolute presentation constant $C_{\mathrm{vis}}$ with the following property. Put $r_*=\lceil C_{\mathrm{vis}}w\rceil$. At the position $y$ take the least signed mark $\mu_y$ in $Z$ of ordinary size at most $2r_*$ satisfying
\begin{equation*}
    T(\mu_y)\Le \pi(G_y),
\end{equation*}
with no prescribed columns. It exists, admits a completion of rank at most $r_*$ and is equivariant for $G$. It already contains $\lambda_y$ on both signs.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:paths-conditional-fresh} and Lemma~\ref{lem:paths-conditional-scheduled} take a frame $B$ of rank $O_A(w)$ giving coverage for $y$. Choose $C_{\mathrm{vis}}$ once to bound these ranks in units of $w$ and then enlarge the constant in $E_{\mathrm{site}}$ so that, in particular, $4r_*+3\Le\dim Z$. By Corollary~\ref{cor:chart-frames-minimal-mark}, the least mark exists, lies in $B$ and is equivariant. Its choice uses only the current point action. This defines the marks at all visits before we check their containments. Use
\begin{equation*}
    T=T(\mu_y),\qquad L=(G_y\cap\pi^{-1}T)^\infty.
\end{equation*}
By Lemma~\ref{lem:chart-frames-normal-generation}, $T$ is perfect and normally generated by $S_B$. Thus $L$ is a perfect $p$-cover of $T$ by Lemma~\ref{lem:chart-frames-restriction}.

\textup{(1)}\enspace \emph{Fixed names.} If $y$ is a member, $L$ preserves the entire prerequisite list, including the earlier occurrences at other blocks. At a movement use the common prerequisite list by Lemma~\ref{lem:paths-schedule-orbits}. In each case the size is at most $N_*$ by Lemma~\ref{lem:paths-schedule-separation}. The group $L$ fixes this list pointwise by Lemma~\ref{lem:chart-frames-small-permutation} and the room in Definition~\ref{def:paths-conditional-support}. A fixed member also fixes its earlier orbit name. All these fixations hold in the uncut action. They give the required names on any earlier inherited set containing the present position. They assert nothing about values of whole maps.

\textup{(2)}\enspace \emph{Old columns.} The stabilizer of the current member preserves its ordinary signed spaces. An orbit stabilizer preserves the common ones by Lemma~\ref{lem:paths-schedule-orbits}. At an initial position use the intrinsic coefficient columns. Each old mark in part (2) of Definition~\ref{def:paths-visibility-required} was equivariant for the operating group when it was chosen. The group $L$ is contained in that group and fixes the corresponding position name. Thus every one of the old signed subspaces, in its own former support, is invariant under $L$.

Since the supports are nested, projection of each space to $Z$ commutes with the scalar action of $L$. Each projection is $T$-invariant and has dimension at most $O_A(M)+2r_*$ by the original cap and the uniform bound just proved for marks of positions. This dimension is less than the dimension off $B$ by Definition~\ref{def:paths-conditional-support}. Apply Lemma~\ref{lem:paths-conditional-spans} separately to each projected space. All lie in $\mu_y$. Taking their spans proves the assertion.
\end{proof}

Two scalar groups occur at a single position. The pointwise scalar $T(\mu_y)$ has just been used to prove containment of all the old columns. For the coefficient action we use the scalar $S_X$ off a completion $X$ of $\mu_y$. We will need this for large completions as well as minimal ones.

\begin{lemma}\label{lem:paths-visibility-action}
At every completion $X$ of $\mu_y$ in the stable range the point preimage covers $S_X$. The point grades there are thin with moving count at most $m_*=C_{\mathrm{mov}} w$ for a fixed presentation constant, including all positions irrespective of support conditions on values. At an additive stage put
\begin{equation*}
    L_y(X)=(G_y\cap\pi^{-1}S_X)^\infty.
\end{equation*}
Its coefficient action is thin through $S_X$, with at most one moving copy on a movement coefficient and trivial action on a map quotient. We can keep all marks of Lemma~\ref{lem:paths-visibility-mark} throughout.
\end{lemma}

\begin{proof}
Point coverage follows from the choice of $\mu_y$. Use Corollary~\ref{cor:paths-conditional-repeat} for the grades first at a short completion, then at a general one by choosing a minimal completion inside it by Lemma~\ref{lem:chart-frames-completion}. The point terminal restricts inside one operating group as in Lemma~\ref{lem:flags-rows-point-terminal}. In particular the displayed lift is the same as $(G[X]\cap G_y)^\infty$ of Definition~\ref{def:flags-rows-exposure}. Indeed its perfection puts it in $G[X]$, and the reverse inclusion follows from the two preimages. When moving to a different group we only need inclusion in the earlier point terminal on the supported scalar.

At an initial position the root projection of the perfect lift is perfect, fixes the point and has the specified scalar off the required columns. Apply Definition~\ref{def:paths-model-entrance}. 
At a movement position consider first a short completion. The lift preserves the tagged orbit $O_\eta$ containing a member $\eta=(\beta,v,D)$, so it fixes the component and preserves the upper node $B^\beta_v$ by Lemma~\ref{lem:paths-schedule-nested}. Its scalar fixes the common ordinary mark. It fixes every strict ancestor through $B^\beta_v$, since these are among the common prerequisites and the small-permutation argument of Lemma~\ref{lem:paths-visibility-mark} applies.

The larger interval orbit $O_D$ is also preserved. Indeed the image of $D$ is in $O_\eta\subseteq O_D$ on nodes, so transport of the interval partition in Lemma~\ref{lem:chart-maps-orbit} gives this assertion. The lift acts on $O_D$ by affine maps by Lemma~\ref{lem:chart-maps-coefficient}. On the smaller orbit it conjugates $V(O_\eta)$ to itself by Lemma~\ref{lem:paths-schedule-orbits}. Each such translation is the restriction of a unique translation from $V_D$ because the action on $O_D$ is regular. Consequently the coefficient action is a submodule of the linear action on $V_D$ through the scalar. It is thin with at most one moving copy by Definition~\ref{def:chart-thin-thin}.

For a member position $\eta$ the image in that component normalizes the node and has scalar in its pointwise scalar, so it lies in the node by Lemma~\ref{lem:chart-maps-coefficient}. Now Lemma~\ref{lem:chart-tuples-loop-action} gives the trivial action on $W_\eta$ and its derived quotients. For a larger completion the same assertions follow by passing first to a minimal completion inside it and restricting the scalar and the point terminal.
\end{proof}
\fi

\section{Stars on a retained source}\label{sec:differences-stars}
\ifoutline\else

We can now specify all the filters of Definition~\ref{def:paths-scope-source}. When the stage changes, the set of positions to be tested may change as well. We retain the tests of previous stages on every surviving position. This includes old positions that are no longer prerequisites of any new reading.

\begin{definition}\label{def:paths-visibility-star}
Write $s$ for the current stage, $S$ for the inherited source. At a full paired frame $X$ in $Z$ define $S_{s,X}$ by the following cut.
\begin{itemize}[leftmargin=1.8em]
\item Test every applicable old position on the surviving source by containment of its projected mark in $X$, on both signs. Use every old test, including those on previously prescribed positions unrelated to the current grade. At the current stage also test containment of $\mu_y$ in $X$. At an end stage use just the old tests.
\item Take the prerequisite and address requirements of Definition~\ref{def:paths-scope-source}. In particular do not add a condition on a future position beyond the tests on its already reached requirements. Keep all future labels over each surviving bare address. Remove no variable by information about the value of a prescription.
\item Intersect with the inherited source. All tests on the retained lists and their endpoints are exactly those of Definition~\ref{def:paths-schedule-lists}.
\end{itemize}
If the ambient dimension is below the fixed site room and only full-source locality is requested, use the whole inherited source at the full frame. One can take the new marks to be the entire current support there. No small-support row assertion or further descent is required of this convention.
\end{definition}

\begin{lemma}\label{lem:paths-visibility-star}
The current positions of $S_{s,X}$ are exactly the retained positions $y$ with $\mu_y\Le X$. The full frame gives $S$. For $g\in G$ and $X\Le X'$ one has
\begin{equation*}
    g S_{s,X}=S_{s,gX},\qquad
    S_{s,X}\subseteq S_{s,X'}.
\end{equation*}
If the stage advances within a block without changing the inherited set, support or operating group, then
\begin{equation*}
    S_{s+1,X}\subseteq S_{s,X}.
\end{equation*}
In each inclusion a witness restricts to the smaller source with all surviving prescriptions.
\end{lemma}

\begin{proof}
A current mark already contains all required old tests by Lemma~\ref{lem:paths-visibility-mark}. All original path conditions needed to reach this block are in the omitted frames. Therefore when the current test passes, every retained prerequisite also passes the necessary filters. The reverse implication is part of the test. For movements we used the same position for every member until the movement was prescribed. The full frame passes all tests.

Projection and the marks commute with the indicated transports. Monotonicity follows by containment on each sign. At an advance every earlier filter, including the current one just passed, is still applied, even when no current site requires it. The individual map tests that may now appear can only delete further members. All future keys retain the requirements on their prerequisites and addresses. Thus $S_{s+1,X}\subseteq S_{s,X}$, including a transition to a free or end stage. After a new prescription this restriction applies to a witness satisfying the prescribed values on the surviving operands. The witness assertion follows since every list was already tested at that same endpoint.
\end{proof}

Consider an additive stage, including its prefixes and all choices of a star. In the change of group in Chapter~\ref{ch:support} we shall keep a star as the new full source. We check that its homogeneous subgroups and its actual witnesses are still the ones just calculated.

\begin{lemma}\label{lem:paths-visibility-inheritance}
The exposure with the positions, coefficients and witnesses just defined satisfies the group, star and difference requirements of Definition~\ref{def:flags-rows-exposure}. The family is closed under the restrictions of Definition~\ref{def:flags-rows-inheritance}, in the stated relative room. When a restriction to a star is used to lower the moving count, the group of attainable differences on the resulting full source is the group on that star before changing the operating group.
\end{lemma}

\begin{proof}
Take the current point and coefficient properties from Lemma~\ref{lem:paths-visibility-action}. The subgroups of attainable tuples and the prefix cosets are those of Lemma~\ref{lem:paths-differences-coset}. The transport of subgroups follows by Lemma~\ref{lem:paths-differences-action} and Lemma~\ref{lem:paths-visibility-star}. Earlier values need no invariance.

Fix $X$, keep $S_{s,X}$ with all its tests, and choose any paired subblock $Z'$ off $X$ inside $Z$ with a subgroup of $G$ mapping onto exactly the scalar on $Z'$. Every such subgroup preserves this frozen set by Lemma~\ref{lem:paths-visibility-star}. Take any minimal subgroup in it over that scalar. This is perfect by Lemma~\ref{lem:return-sizes-minimal}. The old projected tests and the one just used remain part of the history.
Every later mark and every new orbit calculation uses this actual subgroup, which still fixes the selected path and avoids the high frame. All previous assertions apply relative to $Z'$. The point stabilizers need not have covered its full scalar inside the prescribed subgroup before taking their new marks. The full preimage in the old group over that scalar does retain the old coverage, since every retained mark lies in $X$.

The new full source has exactly the same assignments, tests and earlier identities as the old star, and the same current coefficient groups and position names. Its difference group is therefore unchanged. Further cuts can only remove operands. The argument repeats for every supported subgroup permitted in a new row request, including one on a proper subblock of the new complement.

In particular these assertions require only the site room, even if a future child's label allowance exceeds $\dim Z'$. A present star still keeps that child whenever its address survives. All its retained tests use the original passing tuples and original target domain. Neither the group of those tuples nor the available assignments are restricted to the subgroup chosen for the new scalar. This proves the claimed inheritance.
\end{proof}
\fi

\section{Finishing a block and entering a child}\label{sec:differences-old}
\ifoutline\else

A star at the end of a block has no new positions to test. We need two assertions about these stars. A short list of the old positions must be visible on one of them. A star at the first stage of a child must fit inside an end star of controlled rank at the parent.

\begin{lemma}\label{lem:paths-visibility-old}
Assume the dimension condition of Definition~\ref{def:paths-conditional-support}. Any retained initial position or fully prescribed key on the selected path can be put on an end star, with all its true prerequisites, at cost at most $r_*$ paired axes. If $\dim Z\Ge E_{\mathrm{site}}+(l-1)r_*$, any test of length at most $l$ at or above the selected block is covered by one end star of rank at most $lr_*$. This includes a test with no principal entry. Only tests in the inherited source are considered.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One position.} Consider a principal entry $y$ at any earlier or current selected block $\gamma$. Work inside any paired subblock $Z_1$ of the present support of dimension at least $E_{\mathrm{site}}$. Take the terminal of the preimage in $G$ of its supported scalar. This perfect group fixes the path and $Z_1$ avoids $B_\gamma^0$ by nesting in Lemma~\ref{lem:paths-conditional-original}.

For a key at $\gamma$ use Lemma~\ref{lem:paths-conditional-scheduled} there in the uncut action. For an initial position use Lemma~\ref{lem:paths-conditional-fresh} at the root. Both give a short point frame inside $Z_1$. Apply the proof of Lemma~\ref{lem:paths-visibility-mark} to $y$ with all stored tests at that site, its movement when applicable and its prerequisites. The new subgroup lies in every earlier group at which a test was made. Its perfect point terminal over the least mark fixes the corresponding names and each projected space is contained in that mark. Thus a frame of rank at most $r_*$ in $Z_1$ contains all these projections. This auxiliary calculation does not add or replace any filter on the source.

\textup{(2)}\enspace \emph{Several positions.} Start with the zero frame and treat the principal entries one at a time. Take $Z_1$ to be the paired complement in $Z$ of the frame already built. Append the frame just found there. This direct sum contains every required pair for this entry in the present support, since projections compose by Lemma~\ref{lem:chart-frames-completion}. If this is the $i$-th entry, then
\begin{equation*}
     \dim Z_1\Ge\dim Z-(i-1)r_*\Ge E_{\mathrm{site}},
\end{equation*}
so the argument for one entry applies. Earlier entering addresses are already in omitted frames. The final frame therefore retains all operands of the test by Definition~\ref{def:paths-visibility-star}.
\end{proof}

There is a reason to work in the complement at each step. Projecting an old frame of rank one may require two paired axes. For instance, take axes $e_0,e_1,e_2$ with dual axes $f_0,f_1,f_2$ and use the pair
\begin{equation*}
                e_0+e_1,\qquad f_0+f_2.
\end{equation*}
After omitting the zeroth axis, the projections $e_1,f_2$ pair to zero. They do not fit on one paired axis. In the proof we find the short frame anew for the actual point stabilizer over each remaining support. The old tests are contained in that frame by Lemma~\ref{lem:paths-visibility-mark}.

When passing to a child, the additional labels of that child can require more space than a test. We count them just at the entrance, keeping their cost separate from that of the bare record. The omitted high frame grows by just $O_A(w)$ axes at this step.

\begin{lemma}\label{lem:paths-visibility-child}
Let $\beta$ be complete in the inherited source $S$ and $\delta$ a retained child of original depth $d$. Put
\begin{equation*}
    e_{\mathrm{short}}=\lceil C_A w\rceil,\qquad
    e_d=e_{\mathrm{short}}+\Lambda_d,
\end{equation*}
with $C_A$ sufficiently large independently of all label lengths. Assume $\dim Z>e_d+E_{\mathrm{site}}$. In the supporting block $Z$ there is an entering frame $X_\delta$ of rank at most $e_d$ such that, upon omitting it, one can take a perfect subgroup fixing the path through $\delta$ over the entire remaining scalar.

Let $S^\delta$ consist of the retained path through $\delta$, all retained positions on that path and the surviving subtree of $\delta$. In particular it keeps earlier variables even when no new key uses them. For every paired frame $X$ in the new support one has
\begin{equation*}
    S^\delta_{\mathrm{start},X}
              \ \subseteq\ S_{\mathrm{end},X_\delta+X}.
\end{equation*}
Here the left star uses the child problem, its old tests and its first stage, and the right star is at the end of $\beta$ on the preceding support. The sum is a paired direct sum. All tests on the smaller source occur on the larger.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Frame.} Include the following signed spaces before completing inside $Z$.
\begin{itemize}[leftmargin=1.8em]
\item Include the projections of $B_\delta^0$ from Lemma~\ref{lem:paths-conditional-original}. The support already avoids $B_\beta^0$. Only the new paired axes at this step contribute, so the total projected dimension is $O_A(w)$.
\item Use Lemma~\ref{lem:paths-visibility-old} for the designated entering key. Also include a frame for the action on the \emph{bare address} $b_\delta$ itself, obtained from Lemma~\ref{lem:paths-conditional-fresh} in the current $G$ at $\beta$. Knowing the name of its terminal would not in general fix that bare point. These two costs are $O_A(w)$, including both signs.
\item Include the projections of the additional label spaces of Definition~\ref{def:paths-model-blocks} for this child alone. Projection does not increase their total dimension, which is at most $\Lambda_d$.
\end{itemize}
By Lemma~\ref{lem:chart-frames-completion} the displayed cost suffices. For the label term, complete all the listed spaces together. The paired rank needed is at most their total signed dimension. This gives coefficient one on $\Lambda_d$ even if its two spaces pair to zero. Use the subgroup
\begin{equation*}
    G^\delta=(G_{b_\delta}\cap\pi^{-1}S_{X_\delta})^\infty,
\end{equation*}
where the address action is through $v_\beta$. It covers the remaining scalar because of the actual point frame, and all these lifts fix the labels. They fix the child and hence the last component there. The new support avoids the high child frame. Since $G$ preserves $S$ and the selected path, $G^\delta$ preserves $S^\delta$. Thus the hypotheses of Definition~\ref{def:paths-visibility-history} persist. The frame may depend on $\delta$. It did not filter any branches before this choice.

\textup{(2)}\enspace \emph{Inclusion.} Consider each previously tested pair of signed spaces in the parent support. Its containment in $X_\delta+X$ is equivalent, sign by sign, to containment in $X$ after projection off $X_\delta$. The old entering conditions lie in omitted frames and the conditions to enter $\delta$ have just been included. The left star retests the projected old marks at the surviving earlier positions, prerequisites and entering addresses.
In particular a key still in the future on the left has all its previously tested requirements checked. The parent retained all labels on a surviving address. No previously deleted operand is restored. Decisions in the order of Lemma~\ref{lem:paths-scope-closure} therefore give the inclusion. Every list on the left, even one using just older keys far above its endpoint, was tested at precisely that endpoint on the right.

\textup{(3)}\enspace \emph{After entry.} Every subsequent operating group is a subgroup of $G^\delta$ on a nested support. It continues to fix $\delta$ and its labels. The old label spaces already project to zero there. The only new candidate labels are for later entries. These facts hold also under arbitrarily many further restrictions at a single stage. They require no bound on the sum of the label spaces used at different children.
\end{proof}
\fi

\section{What changes the moving count?}\label{sec:differences-count}
\ifoutline\else

The map quotients at a given grade can have different coefficients. A position tested at the last quotient may have had no residue condition in a previous comparison. This differs from having a zero derived quotient. For a finite $p$-group a zero derived quotient means the corresponding derived subgroup is perfect and therefore trivial. We keep all positions on the list. This will allow us to measure progress in two different ways at every step of the next chapter.

\begin{lemma}\label{lem:paths-visibility-count}
Fix a physical block and one grade. Include \emph{all} retained member positions at every map quotient of that grade, with zero coefficient groups when necessary. At a sufficiently large support define $u$ to be the maximum of the actual moving counts of these positions, computed on short completions of their marks. Take $u=0$ for an empty set.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Advancing from one map quotient to the next on the same inherited source and operating group preserves $u$, all marks of current members and the source of each star. This holds for every prefix and every copy.
\item On keeping a star as the inherited source at one of these stages and invoking the smaller-count restriction of Proposition~\ref{thm:flags-rows-hereditary}, the new maximum at this stage is at most $u-1$ when $u>0$. This refers to the new source with its actual operating group and its \emph{new} marks, whenever the dimension is large enough for this count to be needed.
\item The second assertion also holds separately at the initial and movement stages, with their own positions. No assertion of nonincrease is made on changing from movements to members, or from one grade to another.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Changing the quotient.} The moving count is defined on the point grades of the permutation action on the names. The groups $W_y^{[i]}/W_y^{[i+1]}$ do not enter the definition. The next-stage locality implication in Lemma~\ref{lem:horizontal-exposure-next} has as its conclusion a witness on the \emph{same} inherited source with the same operating group. No earlier cut is undone. The full member set used to invoke that implication is unchanged, regardless of the coefficients visible in particular residue subgroups.
In fact Lemma~\ref{lem:paths-visibility-mark} uses only the point stabilizer on the given support. Neither changes, so neither does the least mark. Repeating the same containment test at each member gives exactly the same star by Definition~\ref{def:paths-visibility-star}. The counts agree on the same completions and are independent of those choices by Corollary~\ref{cor:paths-conditional-repeat}.

\textup{(2)}\enspace \emph{Changing the group.} For the restriction first take the full preimage of the requested scalar off the frozen frame before passing to the given subgroup. Every retained site has point coverage there by Lemma~\ref{lem:paths-visibility-inheritance}. Its moving count is unchanged on this scalar by Lemma~\ref{lem:paths-visibility-action}. Use Lemma~\ref{lem:chart-orbits-strict-drop} with one minimal lift inside the requested subgroup. For each position of positive count the new calculation loses at least one moving copy at the first layer of positive count. This holds for any minimal lift, so one choice works at every position.
The assertion holds on any supported scalar of dimension at least $15$ covered by the new point stabilizer, in particular off any short paired completion of the new mark of Lemma~\ref{lem:paths-visibility-mark}. A zero-count site is fixed by the lift. Every member in the new source was a retained member, so the maximum has the stated drop.

\textup{(3)}\enspace \emph{Initial and movement stages.} For an initial position use its point stabilizer on the output positions. For a movement use the stabilizer of the entire orbit name before resolving its individual members. In each case Lemma~\ref{lem:paths-visibility-action} and Lemma~\ref{lem:paths-visibility-inheritance} give the same coverage on the frozen frame. The argument in step~(2) uses only this coverage and the action on the current set of names, so it gives the strict drop there too. Replacing a movement by its members changes this set and starts a new count.
\end{proof}

Thus if there are $a$ map quotients left at a grade and the current maximum is $u$, advancing the quotient lowers $a+u$ by one. Passing at that quotient to a star and the smaller group in part (2) lowers the same sum by at least one when $u>0$. In Chapter~\ref{ch:radii} we will show that the two continuations occur under a maximum in the estimate of the required radius.
\fi
\space%
\fi

\ifnum\LastChapter>59
\chapter{Locality along a path and its cost}\label{ch:radii}
\ifoutline\else
The output of a comparison is a group of simultaneous displacements. We want generators for its annihilator. To get them we shall work with the dual question throughout a physical tree. Given prescriptions on the current displacements, when can we infer joint feasibility from feasibility on small stars?

There are two inductions. The first takes place at one block. Its steps are the successive movement and map comparisons of Chapter~\ref{ch:schedule}. In each such comparison we have to pay for both the number of stages still to come and the changes to a smaller group. By Chapter~\ref{ch:differences} we can use the same positions through an entire sequence of map quotients. We will add the two counts once for that sequence.

The second induction passes from a child to its parent. A long list of columns can be needed to fix a child. How many times will its length be multiplied on the way back to the root? We show that only the blocks strictly above the entry to this child contribute factors. This is the estimate needed for the choice of lengths in Chapter~\ref{ch:earlier}.
\fi

\section{The locality assertion}\label{sec:paths-locality}
\ifoutline\else

We combine the order of prescriptions with the one-exposure theorem derived from the method of \citet[Appendices~Q.6 and~W.3--4]{HJSub26} in Chapter~\ref{ch:exposure}. At an abelian stage we ask whether solutions on all small stars force a solution on the current source. In addition to the group and coefficient properties we need two inputs.
\begin{itemize}[leftmargin=1.8em]
\item Prescribe the whole current value. This lets us use the next stage with one fewer quotient to process.
\item Keep the current stage but use a star as the entire new source. For a positive maximum moving count, taking one minimal lift inside the requested subgroup lowers this maximum. At zero the lift fixes every position. Here the attainable values are still those of the full problem on that star. Dualizing this smaller-count assertion will give the required generators for its row group.
\end{itemize}
A single radius has to cover both calls. During one sequence of map quotients the sum of the remaining length and the moving count decreases along \emph{either} call. We make the locality assertion for all finite families of copies so that taking duals also handles constraints coupling their values at one position.

\begin{definition}\label{def:paths-locality-problem}
Use the inherited sources and the stars of Definition~\ref{def:paths-visibility-star}. At the current stage, prescribe every earlier reading on the retained set. At an additive stage use any finite set $I_0$ of copies with fixed indices, with a separate prefix in each. At each current site $y$ prescribe the tuple of readings in the copies modulo
\begin{equation*}
    A_y^\perp\Le V_y^{I_0},\qquad A_y\Le(V_y^*)^{I_0}.
\end{equation*}
Require the subgroups $A_y$ to transport under the present operating group. The residues and the prefixes need not transport. Here $V_y^*$ denotes the finite character dual. Thus a prescription at $y$ is one translate of $A_y^\perp$ in the product of the current coefficient groups. The positions and groups are common to all the copies. Each copy has its own witness on the source. For a torsor use the same source origins in every star of that copy. Leave all subsequent readings free. At a free or end stage prescribe only the prefix in one copy.

Locality at allowance $b$ means that feasibility on every star of rank at most $b$ implies feasibility on the whole inherited source, with these very prescriptions. In the small-dimensional case the family includes the full source. All allowances can be increased. The converse implication always holds by restriction. In particular this definition permits prescribing the entire current reading, or placing no condition at all on it. Every additive conclusion is uniform in the finite copy set.
\end{definition}

At an additive stage the choices $A_y=(V_y^*)^{I_0}$ and $A_y=0$ prescribe, respectively, an exact value and no value at $y$. A third example with two copies is
\begin{equation*}
           A_y=\{(\chi,-\chi):\chi\in V_y^*\}.
\end{equation*}
Then $A_y^\perp$ is the diagonal, so the prescription fixes the difference between the two readings. Such constraints across copies are important when we take an annihilator and then a positionwise image.

There is no analogous requirement to fix all the future labels at the present comparison. For instance, over $\F_2$ suppose every ordered independent $L$-tuple, with $1\Le L\Le\dim Z$, in the ambient space labels a different child over one fixed address. A given child can be fixed off a completion of its $L$ columns. Fixing all children would fix every nonzero vector. Even on a smaller supported block of dimension at most $L$ there are children whose columns project onto a spanning family. No nontrivial supported scalar there can be required to fix each such child.

The current source keeps all eligible labels of its future branches. An entering frame is needed when one child is selected. We therefore allow different radii at different original depths, including the cost of a new label only in the transition across its edge.
\fi

\section{Two ways of reducing the problem}\label{sec:radii-radii}
\ifoutline\else

For the moment fix a common upper bound on all test lengths, rank caps and numbers of grades as in the preceding two chapters. We use $\nu$ for the number of remaining additive stages in one sequence, keeping $t=l w_0$ for the rank difference allowed in a test.

\begin{definition}\label{def:paths-locality-radii}
Take $r,m$ to be the rounded uniform bounds $r_*,m_*$ in Lemma~\ref{lem:paths-visibility-mark} and Lemma~\ref{lem:paths-visibility-action}. Use the same bounds also when the actual counts are smaller. Fix
\begin{equation*}
    E\Ge 10(1+E_{\mathrm{site}}+e_{\mathrm{short}}+lr+m+n_*),\qquad F=\bigl\lceil C_F 2^{\Gamma+\sigma}\bigr\rceil,
\end{equation*}
where $e_{\mathrm{short}}$ and $e_d=e_{\mathrm{short}}+\Lambda_d$ are as in Lemma~\ref{lem:paths-visibility-child}, $n_*$ is the fixed stable threshold of Definition~\ref{def:horizontal-affine-cost}, and $\Gamma,\sigma$ are from Definition~\ref{def:horizontal-exposure-rate}. One may include additional initial room in $E$. Both $E$ and $F$ can be chosen independently of the $\Lambda_d$. Use $C_F\Ge2$ sufficiently large for the fixed room margins. Choose all radii as integers.

Use the same upper depth bound $d_*$ and the same bounds $\Lambda_d$ at each absolute depth in the uncut tree. These remain in force after every restriction. For a block at depth $d$ write $b_{\mathrm{in}}(d)$ for its radius at the first stage, starting with the initial output only at $d=0$. Define the radii backwards, using the following rules.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item At the end of a block use
\begin{equation*}
    b_{\mathrm{end}}(d_*)=2E,\qquad
    b_{\mathrm{end}}(d-1)=\max\{2E,\ e_d+b_{\mathrm{in}}(d)\}
                    \quad(1\Le d\Le d_*).
\end{equation*}
The same allowance applies even when the block has no surviving children or is an original leaf at an earlier depth. Within one block suppress its depth from the notation.
\item $b_{\mathrm{free}}=b_{\mathrm{next}}$ at a free stage.
\item Group the map quotients at one grade into one sequence of length $c$. Each movement stage is a separate sequence of length one. The initial output is another sequence of length one. Let $b_{\mathrm{after}}$ be the radius immediately after a sequence, and $\nu\Ge1$ the number of its remaining stages, including the current one. At a current maximum moving count bounded by $u\Le m$ use
\begin{equation*}
    b_\nu(u)=F^{\nu+u} b_{\mathrm{after}}.
\end{equation*}
For the entry to a new sequence of length $\nu_0$ use $b_{\nu_0}(m)$. When $\nu>1$ the call after prescribing exact values at the current step uses $b_{\nu-1}(u)$, retaining the same bound $u$. At the last stage the successor uses $b_{\mathrm{after}}$.
\end{enumerate}
Use the common padded grades $0,\ldots,w_0+j$ by Lemma~\ref{lem:paths-schedule-separation}. Thus the first entry of each block is defined after its end allowance. Every radius within that block is at least $b_{\mathrm{end}}$ for its depth. A smaller support or a deletion of some descendants never renumbers the remaining stages or depths. In small dimension use the whole star as in Definition~\ref{def:paths-visibility-star}. Whenever a relative floor for a locality implication is needed it may be taken equal to the corresponding radius. The resulting use of a floor gives no row condition on a scalar smaller than the floor required for that condition.
\end{definition}

Figure~\ref{fig:radius} gives an example with three quotient stages and moving count at most two. In the top right corner, specifying the present quotient leaves two quotients and moving count at most two. Keeping the same quotient and restricting the group can leave moving count one or zero. The two largest radii required in these alternatives are both $F^4 b_{\mathrm{after}}$. Our choice of $F$ will allow even the sum of all the smaller-count radii.

\begin{figure}[htbp]
    \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
  state/.style={draw=Ink!58,rounded corners=2pt,fill=Ink!2,
    minimum width=1.05cm,minimum height=.60cm},
  along/.style={gi arrow,draw=Ink!80},
  belowcount/.style={gi arrow,draw=Accent,densely dashed}]
  \node[state,minimum width=1.84cm] (after) at (0,1.28) {$b_{\mathrm{after}}$};
  \foreach \i in {1,2,3}{
    \foreach \j in {0,1,2}{
      \pgfmathtruncatemacro{\expo}{\i+\j}
      \node[state] (p\i\j) at ({0.85+2.04*\i},{1.28*\j}) {$F^{\expo}$};
    }
    \node at ({0.85+2.04*\i},-.70) {$\nu=\i$};
    \draw[belowcount] (p\i2)--(p\i1);
    \draw[belowcount] (p\i1)--(p\i0);
  }
  \foreach \j in {0,1,2}{
    \node[anchor=west] at (7.78,{1.28*\j}) {$u=\j$};
    \draw[along] (p3\j)--(p2\j);
    \draw[along] (p2\j)--(p1\j);
    \draw[along] (p1\j)--(after);
  }
\end{tikzpicture}

    \caption{The multiplier of $b_{\mathrm{after}}$ in one sequence. A solid arrow advances the quotient. A dashed arrow decreases the moving count at the same quotient. A decrease by more than one can skip rows.}
    \label{fig:radius}
\end{figure}
\fi

\section{The separate branches below a completed block}\label{sec:radii-end}
\ifoutline\else

We prove the two transitions which require no new abelian comparison. At the end of a block, the prescribed maps include all maps on the selected path. We can therefore combine extensions into its different branches. At a free stage we first have to make a common choice of the current maps across all the small stars.

\begin{lemma}\label{lem:paths-locality-end}
Fix a block $\beta$ at depth $a$. If $a<d_*$ assume locality at the first stage of each possible inherited child problem with radius $b_{\mathrm{in}}(a+1)$. Then locality holds at the end of $\beta$ with radius $b_{\mathrm{end}}(a)$. The assertion at the upper depth $d_*$ needs no successor hypothesis.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Completed path.} Suppose all end stars through this allowance have witnesses. If $\dim Z\Le b_{\mathrm{end}}(a)$, use the full star. Otherwise every test with endpoint on the selected path at or above $\beta$ is verified by Lemma~\ref{lem:paths-visibility-old}, since $\dim Z>2E\Ge E_{\mathrm{site}}+lr$. Its maps and translations are prescribed. Their values determine the targets of the path, so repeated uses at different endpoints agree.

Each immediate child remaining in the source has its destination prescribed by its parent, the entering map and its labels. For any two such children test their designated keys together at the parent, using a single entry when they coincide. The test is available since $l\Ge2$. The end star for this pair of keys is available by the same bound. A true tuple there realizes the prescribed address images. It fixes the labels and takes the children to distinct children by Lemma~\ref{lem:paths-schedule-injection}. This test uses no frame for either set of additional labels.

\textup{(2)}\enspace \emph{One child at a time.} For any retained child $\delta$ put $d=a+1$. By Definition~\ref{def:paths-locality-radii},
\begin{equation*}
    \dim Z>b_{\mathrm{end}}(a)
            \ \Ge\ e_d+b_{\mathrm{in}}(d)
            \ \Ge\ e_d+2E.
\end{equation*}
Use Lemma~\ref{lem:paths-visibility-child} for this child. Its new support $Z'$ has dimension at least $\dim Z-e_d>b_{\mathrm{in}}(d)$, with the requisite site room. The inherited child problem is on all of $S^\delta$, with the entire earlier path retained from the parent source $S$.

For each first-stage child star on a full $X\Le Z'$ of rank at most $b_{\mathrm{in}}(d)$ use a parent end star on $X_\delta+X$. Its rank is at most $e_d+b_{\mathrm{in}}(d)$. By the test inclusion in that lemma the parent's witness restricts to the child star with the prescribed prefix. This is a separate restriction for each $X$. We have not cut the full child problem down to just one of these stars.

Use the child hypothesis, with one copy and $A_y=0$ if the first stage is additive. This leaves the current child values free and gives a witness on all of $S^\delta$. No rank used to fix another child enters this argument.

\textup{(3)}\enspace \emph{Union.} Every common variable of two child problems is on the path through $\beta$ and prescribed there. The remaining variables are separate births. Their targets in the different subtrees are separate by part~(1) and preservation of ancestry. Every test below $\beta$ uses just one of these branches and the prescribed path. All other tests were verified in part~(1). The union therefore gives a witness on $S$, without any requirement that a single passing tuple supply the entire union. With no retained child, including at depth $d_*$, part~(1) already gives the witness.
\end{proof}

\begin{lemma}\label{lem:paths-locality-last}
If the next stage has locality with its stated radius, so does the free stage just before it.
\end{lemma}

\begin{proof}
Suppose its stars through that radius have witnesses. They cover every current member by Lemma~\ref{lem:paths-visibility-mark} and Lemma~\ref{lem:paths-visibility-star}, or include the full source. In the former case choose consistent full maps in every star by Lemma~\ref{lem:paths-differences-free}. Restrict each resulting witness to the next star at the same frame by Lemma~\ref{lem:paths-visibility-star}. Apply next-stage locality to this extended common prefix, leaving the next values unrestricted. This gives a witness on the entire source.
\end{proof}
\fi

\section{A single additive comparison}\label{sec:radii-step}
\ifoutline\else

We give the induction step for arbitrary earlier prescriptions. The input about smaller counts will concern only identity prescriptions at the earlier stages. It is needed with all current residue subgroups and all copies. We use the following order.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Use the next stage to test \emph{exact} current readings on the whole inherited source.
\item On a star, obtain generators for the homogeneous rows by applying locality at strictly smaller counts on that star as a new source.
\item Apply Theorem~\ref{thm:horizontal-exposure-one-step} to pass from the exact current readings to the prescribed residues.
\end{enumerate}
The second step distinguishes operating groups from groups supplying witnesses. We replace the group acting on the names by a minimal lift. The attainable group being tested is unchanged.

\begin{lemma}\label{lem:paths-locality-step}
Assume locality at the next stage with the allowance of Definition~\ref{def:paths-locality-radii}, uniformly on inherited sources. At a current additive stage with $\nu$ remaining stages of its sequence and count bounded by $u\Le m$, locality holds with radius $b_\nu(u)$. Moreover at this stage, on every star in the stable site range, the homogeneous row condition of Definition~\ref{def:flags-rows-row-condition} holds with paired cost $a_u$ and relative floor $D_u$ bounded by
\begin{equation*}
    a_u+D_u\Le b_\nu(u).
\end{equation*}
This holds for every row request on a paired subblock of dimension at least $D_u$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Complete locality first.} Put $b_{\mathrm{next}}=b_{\nu-1}(u)$ for $\nu>1$, and $b_{\mathrm{next}}=b_{\mathrm{after}}$ for $\nu=1$. The former is sufficient by Lemma~\ref{lem:paths-visibility-count}, part (1), since the call after prescribing the exact readings uses the same inherited source. Suppose exact current values have witnesses on all stars through the next radius.
Restrict these witnesses to the next stars of the same frames using Lemma~\ref{lem:paths-visibility-star}. The new prefix on remaining operands includes all the specified values. In particular a movement read at only some surviving members is read as prescribed there. Next-stage locality now applies in each copy, leaving the next readings unrestricted. At the full frame all tests are the same with these exact values included in the prefix. This proves complete locality by Lemma~\ref{lem:horizontal-exposure-next}.

\textup{(2)}\enspace \emph{A row statement before current locality.} Induct on $u$ at this same stage, over the whole family of inherited sources. Let $S_{s,X}$ be a star. The raw subgroup is the joint attainable $U(S_{s,X})$ with earlier identities and its rows are $D_X=U(S_{s,X})^\perp$. For any permitted row request on $D_X$ keep the entire star and choose the specified subgroup over a paired block off $X$. By Lemma~\ref{lem:paths-visibility-inheritance} the data satisfy Definition~\ref{def:flags-rows-inheritance}.
In particular the original full preimage over that block still has the original point coverages. The single minimal lift taken inside the requested subgroup loses at least one positive count at every positive-count point by Lemma~\ref{lem:chart-orbits-strict-drop}. It fixes all zero-count points. By Lemma~\ref{lem:paths-visibility-count}, parts (2) and (3), for $u>0$ the inherited maximum is therefore strictly smaller even with the new marks, including the possibility of count zero at every remaining point. Empty position sets contribute only zero groups.

For $u>0$, on these inherited sources use the induction hypothesis with homogeneous earlier values and arbitrary copies and transported residue subgroups. The new locality conclusion concerns the same witness problem on the frozen source. In the notation $I_0,A_y$ of Definition~\ref{def:paths-locality-problem}, annihilating that locality identity gives a decomposition of
\begin{equation*}
    D_X^{I_0}\cap\bigoplus_{y\in Y_X} A_y.
\end{equation*}
The summands are the finer groups extended by zero, by Lemma~\ref{lem:flags-rows-dual-generation}. Indeed the source of the new exposure has entire group $U(S_{s,X})$, with the \emph{same} position set $Y_X$. Thus the annihilator on its entire source is exactly $D_X$. Taking copies and imposing the local constraints takes place in this entire annihilator, before the sum of the finer groups is formed. 
For $u=0$ the common lift fixes all positions and Lemma~\ref{lem:flags-rows-thin-terms} applies directly to the constrained rows. More precisely Proposition~\ref{thm:flags-rows-hereditary} gives, by \eqref{eq:exposure-cost}, the required cost and relative floor
\begin{equation*}
    a_u=1+\sum_{0\Le w'<u} b_\nu(w'),\qquad
    D_u=C\Bigl(E+1+a_u+\max_{0\Le w'<u} b_\nu(w')\Bigr).
\end{equation*}
Use zero for an empty maximum. The coefficient actions there are those of Lemma~\ref{lem:paths-visibility-action}. The assertion allows local constraints and images and arbitrary genuine subgroups inside the relevant operating group. It makes no demand that a prescribed subgroup itself have had the original point coverage.

\textup{(3)}\enspace \emph{Current residues.} The groups and cosets furnished by Lemma~\ref{lem:paths-differences-coset} and Lemma~\ref{lem:paths-differences-action} satisfy the remaining hypotheses of Theorem~\ref{thm:horizontal-exposure-one-step}, as established in Lemma~\ref{lem:paths-visibility-inheritance}. If local origins require a witnessing singleton, the stars under the claimed bound cover it.
The origin can be fixed independently in each copy, and restrictions then use that same origin. For comparison of the hypotheses note that the residual rows of the copies on $H_X=\bigoplus_{y\in Y_X}A_y^\perp$ are the restrictions of $D_X^{I_0}$ to $H_X$. They are positionwise images. The prescribed characters on these rows agree under extension by zero between comparable stars with witnesses, by Lemma~\ref{lem:flags-rows-residual}. The horizontal theorem uses only the homogeneous equivariance and the complete locality just obtained.

\textup{(4)}\enspace \emph{Room.} The relative reserve in Definition~\ref{def:flags-rows-exposure} is covered by $E$. To see this even after repeated restrictions, all preceding selected labels remain fixed by the current subgroup. Their spaces project to zero by Definition~\ref{def:paths-visibility-history}. Every future label stays present above its retained address, with its original tests and targets, by Lemma~\ref{lem:paths-visibility-inheritance}.

Thus the current stars exist on \emph{all} frames as soon as the site room is available. This remains true on supports too small for a future entry. On those supports the applicable locality radius already includes the full star. This is an implication from one of the hypothesis stars. It does not replace the other stars by the full source for purposes of row generation.

The call requiring a new label frame is precisely the end call of Lemma~\ref{lem:paths-locality-end}. The relevant $e_d$ occurs there inside the next-stage radii. At $u=0$ the independent row assertion of part (2) makes no smaller-count call and needs no such entry. For $u>0$ the floors of all smaller-count calls occur explicitly in $D_u$.

We can sum the smaller radii in Proposition~\ref{thm:flags-rows-hereditary} directly. Put $B=F^{\nu+u-1}b_{\mathrm{after}}$. Then
\begin{equation*}
    b_{\mathrm{next}}\Le B,\qquad
    \sum_{w'=0}^{u-1}b_\nu(w')
      =B\sum_{i=0}^{u-1}F^{-i}\Le 2B.
\end{equation*}
The sums are zero for $u=0$. Since $B\Ge2E$, both $a_u$ and $D_u$ are $O(B)$ uniformly in $u$. Increase the constant in $D_u$ as necessary to include the stable threshold, $a_u$ and the required extra axes. With $E_*=E$ apply Theorem~\ref{thm:horizontal-exposure-one-step} directly. Its bound for the radius and the ambient room, including the floor $b_{\mathrm{next}}$ for complete locality, is at most
\begin{equation*}
    \Bigl\lceil C 2^\Gamma
      \bigl(1+b_{\mathrm{next}}+r+E+2^\sigma(1+a_u+D_u)\bigr)\Bigr\rceil
       \Le C'2^{\Gamma+\sigma} B.
\end{equation*}
Choose $C_F$ once so that this last bound and the sum $a_u+D_u$ are at most $FB=b_\nu(u)$. This includes $\nu=1,u=0$. In large dimension use the stated application, with the fixed relative margins absorbed by this increase. If $\dim Z\Le b_\nu(u)$, the locality assertion follows from the full inherited source as one of the hypothesis stars. Whenever the row assertion is used separately, part (2) applies with its own relative floor and the same smaller-count induction.
\end{proof}
\fi

\section{From local witnesses to equations at the root}\label{sec:radii-local}
\ifoutline\else

We now assemble the induction. Its conclusion about locality uses only the rules for a physical presentation. The assertion about the equations for $d(K_0)$ uses the additional recognition condition of Chapter~\ref{ch:schedule}. Verifying that condition for the presentations of the algorithm will be the main task of Chapter~\ref{ch:recovery}.

\begin{theorem}\label{thm:paths-locality-local}
Locality as in Definition~\ref{def:paths-locality-problem} holds with the radii of Definition~\ref{def:paths-locality-radii} on the uncut tree and on every inherited source constructed by the rules above. At the initial output let $b_{\mathrm{root}}$ be the resulting radius. Suppose $\dim W\Ge 2b_{\mathrm{root}}$ and assume the recognition condition of Definition~\ref{def:paths-schedule-recovery}. Then for each fixed copy set $I_0$ and each family $A_i\Le(N_i^*)^{I_0}$ transported by $H_1$ consider the group
\begin{equation*}
    (d(K_0)^\perp)^{I_0}\cap\bigoplus_{i\in I} A_i.
\end{equation*}
It is generated by terms with the following property. For each term there is a perfect subgroup of $H_1$ projecting onto the scalar off a paired frame of rank at most $2b_{\mathrm{root}}$ in $W$. That subgroup fixes every occupied position and its value separately. This persists under transported positionwise homomorphisms.
\end{theorem}

\begin{proof}
At absolute depth $a$ induct in lexicographic order on $d_*-a$, the number of remaining stages of this block, and the maximum moving count at an additive stage. For each triple the assertion is simultaneous for all allowed histories of cuts, preceding choices of omitted frames and nested subgroups. No induction on the length of that history is needed.

The end case reduces the remaining upper bound on the height by Lemma~\ref{lem:paths-locality-end}. The free stage reduces the number of stages by Lemma~\ref{lem:paths-locality-last}. In Lemma~\ref{lem:paths-locality-step} the complete-prescription argument reduces the number of stages and the row input uses a strictly smaller count at the same stage. The source construction, the stars and the tests were fixed independently of whether any prefix had witnesses. This proves locality in the stated generality.

Take $b_{\mathrm{root}}=b_{\mathrm{in}}(0)$. At the first stage the difference group of the whole source is $d(K_0)$ by Lemma~\ref{lem:paths-schedule-root}. Its preceding prescription is empty. Apply Corollary~\ref{cor:horizontal-exposure-total-output} with the row cost and floor from Lemma~\ref{lem:paths-locality-step}. Here $b_\nu(u)\Le b_{\mathrm{root}}$ at the initial stage. The remaining room after any initial star of rank at most $b_{\mathrm{root}}$ is at least $b_{\mathrm{root}}$, and hence at least the required $D_u$.
Each term has one perfect fixing subgroup in $\cJ^\infty$, with the sum of the two rank costs at most $2b_{\mathrm{root}}$. The root homomorphism maps this subgroup into $H_1$ with the same scalar. Its image is perfect and fixes the indicated positions and values because both actions are root actions. Use Lemma~\ref{lem:flags-rows-derived} for the final positionwise maps.
\end{proof}
\fi

\section{The multiplier for a block}\label{sec:paths-rates}
\ifoutline\else

We estimate the preceding induction before invoking any particular physical comparison. Following \citet[Appendices~O.6 and~X.9]{HJSub26}, we charge an earlier ordered selector at its use. We use the individual length allowances from Chapter~\ref{ch:earlier}. The cost of an earlier selector enters where the child using it is selected. Its contribution to the radius at the root passes only through the blocks above this entry. The part independent of all earlier lengths may pass through the entire tree.

\begin{definition}\label{def:paths-rates-scale}
Use a nonnegative integer initial reserve $E_0$ with $\log(2+E_0)=O_A(x^4)$ independent of the installed lengths. Take $E$ equal to $E_0$ plus the ceiling of the lower bound in Definition~\ref{def:paths-locality-radii}. The admission rank $D_{\mathrm{in}}$ of the initial caller is separate.

For each depth $1\Le d\Le d_*$ let $\cC_d$ index the earlier comparisons whose nonfixed ordered lists require a complete prescription \emph{on entry to that depth}. Write $B(c)$ for the length allowance of such a comparison $c$. This use of $c$ as an index in $\cC_d$ is separate from the number of map quotients per grade. Take the union over the possible children at that depth, including every allowed occurrence before restricting the tree. A comparison may occur at several depths. Require the bounds of Definition~\ref{def:paths-model-blocks} to satisfy
\begin{equation*}
    L_d=\max\bigl(\{0\}\cup\{B(c):c\in\cC_d\}\bigr),\qquad \Lambda_d\Le E_0+(2+x)^{C_A}(1+L_d).
\end{equation*}
The bound applies to \emph{all} additional labels needed together for any one child. For instance a number of words at a child bounded by a fixed polynomial in $2+x$ can be counted by adding their separate costs and using their maximum length in this formula. Different children use the maximum even if at the same depth they have the same bare address. There is no restriction on their number. For the estimates use
\begin{equation*}
    Y(q)=\frac{x^{7/2}}{\sqrt z},\qquad
    z=\log(2q),\qquad Y_x=\lceil\sqrt{x^7}\rceil.
\end{equation*}
In choosing the integer lengths of Chapter~\ref{ch:earlier} we use the uniform value $Y_x$. We keep $Y(q)$ in the proof to track the contribution from this field.
\end{definition}

\begin{lemma}\label{lem:paths-rates-block}
Using uniform bounds $r,m=O_A(w)$ on the positions of all stages, the multiplier from an end radius to the entry of the block is at most $2^{C_A Y(q)}$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{One recurrence step.} By Lemma~\ref{lem:return-sizes-margins},
\begin{equation*}
    z=O_A(x),\quad w=O_A(\sqrt{x/z}),\quad
    M=O_A(x/\sqrt z),\quad 1+H=O_A(\sqrt x).
\end{equation*}
In Definition~\ref{def:horizontal-exposure-rate} use $\rho=2r+m$, the local degree of that calculation. By \eqref{eq:exposure-logs} we have
\begin{equation*}
    \log F=O_A(1+\Gamma+\sigma)
          =O_A(w^3 z)
          =O_A(x^{3/2}/\sqrt z).
\end{equation*}
Indeed $w\Ge1$, $z\Ge2$, $\rho=O_A(w)$ and $\log(2+w)=O(w)$. Thus the two contributions are bounded by $O_A(w^2(wz+w))$ and $O_A(w(z+w))$, respectively. The number of path tests is not a parameter of the one-exposure theorem. The tests determine a subgroup and cosets of current coefficients by Lemma~\ref{lem:paths-differences-coset}, with the position bounds of Lemma~\ref{lem:paths-visibility-action}.

\textup{(2)}\enspace \emph{Number of grades and quotients.} On the original chart the cap is $R=3(l+1)R_0=O_A(M)$ for fixed $l$. Apply Lemma~\ref{lem:paths-differences-correction} with rank difference parameter $t=l w_0=O_A(w)$ from Definition~\ref{def:paths-schedule-bounds}. The address and pointer chains of Lemma~\ref{lem:paths-differences-chains} keep the parents used at a single node in one interval of rank difference at most $t'=\max\{l w_0,w_0+2\}\Le t+1$ by Lemma~\ref{lem:paths-differences-step}. The number $g$ of grades instead uses Lemma~\ref{lem:paths-model-increment} and Lemma~\ref{lem:paths-schedule-separation}. We obtain
\begin{equation*}
    c=O_A\Bigl((1+M)\bigl((1+w)z+\log(2+M+j)\bigr)\Bigr)=O_A(x^{3/2}),\quad g=1+w_0+j=O_A(1+w+j)=O_A(\sqrt x),
\end{equation*}
with $j=O_A(1+H)$. Indeed $(1+M)(1+w)z=O_A(x^{3/2})$ and $(1+M)\log(2+M+j)=O_A(x^{3/2})$. The correction still uses the full rank bound $R$ for the number of stages in the chart. Its dependence on the height $j$ in this bound for $c$ is logarithmic. After adding the component depth, the only rank contribution to a grade is the difference from the address bound in that component. Even an occurrence with many older prerequisites stays at this grade, since these prerequisites are occurrences in already processed blocks.

\textup{(3)}\enspace \emph{Number of factors.} In one grade the movement has one stage and all the map quotients form one sequence. The free choice has no multiplier. The number of factors $F$ in the entire block, including the allowance for the initial output, is at most
\begin{equation*}
    (1+m)+g\bigl((1+m)+(c+m)\bigr)
            =O_A\bigl(\sqrt x(1+\sqrt x+x^{3/2})\bigr)
            =O_A(x^2),
\end{equation*}
by Definition~\ref{def:paths-locality-radii}. In particular the map term is $c+m$. To see the dependence explicitly, with $\nu$ quotient stages left the complete-prescription call goes to $\nu-1$ with unchanged moving count, or leaves the sequence. The smaller-count call retains $\nu$ and strictly lowers the count.

The complete-prescription radius and the sum of the smaller-count radii are both bounded by twice the next lower power of $F$ times the radius after the sequence, by Lemma~\ref{lem:paths-locality-step}. The common bound $\nu+u$ on the remaining number of factors follows from Lemma~\ref{lem:paths-visibility-count}. Resetting the count at each successive quotient would lose this estimate. Multiplying the displayed bound by $\log F$ gives $O_A(x^{7/2}/\sqrt z)=O_A(Y(q))$.
\end{proof}
\fi

\section{The depth at which a length enters}\label{sec:radii-depth}
\ifoutline\else

Write $Q$ for a uniform upper bound on the multiplier of one block at this field size. At depth $d$ the entering frame is needed at the \emph{end} of the parent. A contribution from this frame therefore appears with a power $Q^d$. We keep separate terms even when the same earlier comparison supplies lists at different depths.

\begin{lemma}\label{lem:paths-rates-depth}
Use $b_{\mathrm{root}}=b_{\mathrm{in}}(0)$ and $a=2b_{\mathrm{root}}$ for the initial paired allowance.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item There is a constant $C_A$ independent of the earlier lengths and of $c_*$ such that
\begin{equation*}
    \log(2+a)\Le\max\bigl(\{\log(2+E_0)+C_A(d_*+1)Y(q)\}\cup\{\log(2+B(c))+C_A d Y(q):1\Le d\Le d_*,c\in\cC_d\}\bigr).
\end{equation*}
In particular one can replace the first entry by $C'_A x^4$ and use $Y_x$ in every other entry.
\item Suppose the current comparison $v$ and each $c$ have integer shared heights $s(v)$ and $s(c)$, with
\begin{equation*}
    s(c)>s(v),\qquad d\Le C_{\mathrm{path}}(1+s(c)-s(v))
                  \quad(c\in\cC_d).
\end{equation*}
Then for each such $c$ in either bound replace the coefficient $C_A d$ of $Y(q)$ or $Y_x$ by $2C_A C_{\mathrm{path}}(s(c)-s(v))$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Expanding the recursion.} The quantities $r,m$, the number of grades, the stable threshold, the ranks of the ordinary marks at the original addresses, $e_{\mathrm{short}}$ and $E_{\mathrm{site}}$ are bounded by fixed polynomials in $2+x$. Thus $\log(2+E)=O_A(x^4)$. In particular this estimate is independent of every $L_d$. The additional cost at one child is used in Lemma~\ref{lem:paths-visibility-child} only upon entering that child.

Put $Q=2^{C_1 Y(q)}$ with $C_1$ large enough for Lemma~\ref{lem:paths-rates-block}. By Lemma~\ref{lem:paths-locality-end} and Definition~\ref{def:paths-locality-radii},
\begin{equation}\label{eq:radii-expand}
    b_{\mathrm{in}}(d_*)\Le 2EQ,
    \quad b_{\mathrm{in}}(d-1)\Le Q\bigl(e_d+b_{\mathrm{in}}(d)\bigr) \quad (1\Le d\Le d_*),
    \quad b_{\mathrm{root}}\Le 2E Q^{d_*+1} +\sum_{d=1}^{d_*} e_d Q^d.
\end{equation}
The middle inequality uses $b_{\mathrm{in}}(d)\Ge 2E$. A depth with no actual child can still use its numerical bound. In the bound for $b_{\mathrm{root}}$ we add the entering cost at depth $d$ \emph{after} calculating the radius at that depth. It is multiplied only at depths $d-1,\ldots,0$. Descendant restrictions reuse the omission and the resulting subgroup, by Definition~\ref{def:paths-visibility-history}. No label from this entry is required in the site reserve.

With $P=(2+x)^{C_A}$ from Definition~\ref{def:paths-rates-scale} we have $e_d\Le e_{\mathrm{short}}+E_0+P+P L_d$. Consequently
\begin{equation*}
    b_{\mathrm{root}}
      \Le (1+2d_*)\max\Bigl(
          \{(2E+e_{\mathrm{short}}+E_0+P)Q^{d_*+1}\}
                   \cup\{P L_d Q^d:1\Le d\Le d_*\}
                        \Bigr).
\end{equation*}
Since $E-E_0$, $e_{\mathrm{short}}$ and $P$ have polynomial size in $2+x$, the logarithm of the first term is at most $\log(2+E_0)+O_A(\log(2+x)+(d_*+1)Y(q))$. For each positive second term the logarithm is at most $\log(2+L_d)+O_A(\log(2+x)+dY(q))$. The factor $1+2d_*$ and the inequality $2+a\Le4b_{\mathrm{root}}$ cost only $O_A(\log(2+x))$ more. Absorb these additions using $Y(q)\gg_A x^3$ by $z=O_A(x)$ and $d\Ge1$ for the second terms. This proves the maximum bound, also when $d_*=0$ or all the families are empty.

Finally $Y(q)\Le Y_x$, $d_*=O_A(\sqrt x)$ and $\log(2+E_0)=O_A(x^4)$. These give the uniform bound.

\textup{(2)}\enspace \emph{Height condition.} A positive integer height difference $\Delta=s(c)-s(v)$ has $1+\Delta\Le 2\Delta$. Apply the stated depth hypothesis separately to each occurrence in the maximum. An occurrence with no greater height cannot be covered by this argument.
\end{proof}

For a tree of depth two the last inequality in \eqref{eq:radii-expand} reads
\begin{equation*}
    b_{\mathrm{root}}\ \Le\ 2E Q^3+e_2 Q^2+e_1 Q.
\end{equation*}
A long list first used at depth one contributes to $e_1$. On this path its signed spaces have zero projection at depth two, even if the list occurs again in the child index. On another path the same list may first occur at depth two and contribute to $e_2$.

The preceding estimates are uniform for the lengths which have already been chosen in earlier comparisons. The next assertion explains why one can prove the radius bound for a new comparison before choosing the length of a list that will be made from its rows.

\begin{proposition}\label{thm:paths-rates-allowance}
For a request as in Definition~\ref{def:return-measured-query} with $\dim W=h'\Ge D_{\mathrm{in}}$, take $H_1\Le H'$ minimal over $S(W)$. Assume for this choice the data of Definition~\ref{def:paths-model-entrance}, Definition~\ref{def:paths-model-blocks}, Definition~\ref{def:paths-model-readout} and the recognition condition of Definition~\ref{def:paths-schedule-recovery}, with the bounds in Definition~\ref{def:paths-rates-scale} and uniform constants. Suppose $\log(2+B(c))\Le C_B x^4$ for all contributing earlier lengths. Then for this request the conclusion of Theorem~\ref{thm:paths-locality-local} holds with the paired allowance in Lemma~\ref{lem:paths-rates-depth}, provided the common constant $c_*$ is sufficiently large in terms of the fixed presentation and length constants. The length of the current producer need not be assumed to apply the result to it.
\end{proposition}

\begin{proof}
Use the uniform numerical bound in part (1) of Lemma~\ref{lem:paths-rates-depth}. Since $d_*=O_A(\sqrt x)$, the new log allowance is at most $(C_B+C'_A)x^4$ for a fixed $C'_A$. Both this estimate and the bounds for the entry frames are independent of $c_*$. Take $c_*$ so large that $a$ and all the $e_d$ are at most $k^{1/10}$ under $\log k\Ge c_* x^4$, and use Lemma~\ref{lem:return-sizes-margins} for the original high frames.

At $\dim W\Ge D_{\mathrm{in}}=\Theta_A(\sqrt k)$ we therefore have the room of Theorem~\ref{thm:paths-locality-local} and the original formal cap. All smaller supports use their own relative floors within this same measurement. In particular if a support is too small to make the next entry, the current locality allowance includes the full star. No fresh high-rank admission is needed for such a support.

The constraints transported by $H'$ are transported by $H_1$, and each fixing subgroup obtained inside $H_1$ lies in $H'$. Thus the bound is uniform over requests for which we have the stated uniform estimates.
\end{proof}

For the graph algorithm we must supply a physical tree and show that a witness on the uncut system gives the correct original displacement. Once we have those two facts, the bound on the length at a comparison depends on the earlier lengths through the maximum in Lemma~\ref{lem:paths-rates-depth}. We now return to the original domains of the comparisons.
\fi
\space%
\fi

\ifnum\LastChapter>60
  \ifoutline
    \clearpage\OutlineHeading{Part \thepart\ (continued)}{The order of the comparisons}
  \else\addtocontents{toc}{\protect\NextContentsPage}\fi
\chapter{Equations on the original domains}\label{ch:recovery}
\ifoutline\else
We return to the two actions of Chapter~\ref{ch:measurements}. Fix a comparison at which the algorithm needs a list of subsets. The equations defining the list concern \emph{all} slots at that comparison. We must prove the row condition before choosing any of the subsets. We may already have used other lists in forming this same comparison.

Our first task is to construct the two trees of Chapter~\ref{ch:schedule}. The component tree records where one may have to change a witness by a private correction. The physical tree records where one reads the maps, including the maps inside these witnesses. We construct them on the original system and then take orbits. We shall need the size of an orbit conditional on the path to a reading.

Our second task is recognition. A test at one position can use a different representative from a test at another. We shall obtain one map on the original positions that gives the prescribed displacement. The map need only belong to the kernel of the shared action in the envelope. The displacement, being invariant, will then have a lift to the smaller group used for the measurements.

This will give the input to Chapter~\ref{ch:earlier} and complete the proof of the field operation stated in Chapter~\ref{ch:entrance}.
\fi

\section{The groups before taking orbits}\label{sec:paths-components}
\ifoutline\else

We use the earlier comparisons as in \citet[Appendices~W.4 and~X.1--3]{HJSub26}. A complete earlier word can require a private witness for a whole family of slots. A prescribed part of that witness is visible outside its copy. One choice over this exterior has to supply the required shifts at \emph{all} the slots simultaneously. For a marked family in the present characteristic we shall use a single new component for this correction. A family in a different characteristic will require no such component.

We use $C$ for the centralizer in a Sylow group as in Definition~\ref{def:return-measured-plane}, and $E$ for the space of measured rows. We write $E_{\mathrm{loc}}$ for the numerical reserve denoted by $E$ in Chapter~\ref{ch:radii}.

\begin{definition}\label{def:paths-components-actual}
Take one homogeneous literal envelope at a producing translation, before its selected subsets are imposed. Include also the version measured on the old pre-merge system using a later compatible subgroup. Use the entire joint representation of Proposition~\ref{prop:literal-field-representation} with the earlier private witnesses exposed.
Use its top kernel $T$, shared kernel $B$, displacement $d$ on $B$, and all its actions on the original and earlier data. In particular $B\Le T$ as in Definition~\ref{def:interfaces-model-system}. The ordered affine point tests omitted from the designated reference of the envelope have their own prescribed earlier domains. We will make no claim of recognizing their kernels by tests on private copies.

Use either choice in Definition~\ref{def:return-measured-plane} of $\Pi,A,C,\widetilde G,\bar G$. Put $I_{\mathrm{out}}=\bar I=I/A$ and $N_i=\cN_i$ for $i\in I_{\mathrm{out}}$. The class $i$ denotes an orbit of slots, with the simultaneous invariant summand on that orbit. At an arbitrary request $(W,H')$ in Definition~\ref{def:return-measured-query} choose $H_1\Le H'$ minimal above the same supported scalar. As in \eqref{eq:operating-groups} use
\begin{equation*}
    G_0=CH_1,\quad P_0=\ker(\pi|_{G_0}),\quad
    K_0=C\cap B.
\end{equation*}
Here $C$ and its subgroups are taken before dividing by $A$ and identified with their embedded images. Write $\widetilde G_0$ for the full preimage of $G_0$ in $\widetilde G$.
\end{definition}

\begin{lemma}\label{lem:paths-components-outside}
In Definition~\ref{def:paths-model-entrance} the covers satisfy part (1) and the initial output with the indicated root actions satisfies part (3). Moreover
\begin{equation*}
    d(K_0)=d(B)^A,\qquad
    (d(K_0))^\perp=E,
\end{equation*}
in the measured coordinates of the row query.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:return-system-public} and Lemma~\ref{lem:return-system-compatible} this is a permitted joint representation, also in a compatible later test. Use Lemma~\ref{lem:return-measured-measure} and Lemma~\ref{lem:return-measured-raw}. In particular $C=C_\Pi(A)$ is normalized by $\widetilde G_0$, centralizes $A$ and intersects it trivially. The high rank is $h-O_A(w)$, and $H_1$ is perfect by Lemma~\ref{lem:return-sizes-minimal}.

The shared identity is invariant under conjugation on this representation, so $K_0$ is normal in $G_0$. The action of $K_0$ on the original output is by translations with all slot positions fixed. Conjugation transports a translation vector by the linear part of the affine action. On $K_0$ these vectors are $A$-fixed. Take the full image by Lemma~\ref{lem:interfaces-hall-centralize} \emph{before} the quotient. This gives the first identity and Lemma~\ref{lem:return-measured-measure} gives the second.

At an initial position the original log orbit is $O_A(k)$ by Lemma~\ref{lem:literal-field-rank}, and passing to the $A$-orbit cannot enlarge it. Take the minimal high signed mark with point coverage furnished by Lemma~\ref{lem:return-labels-broad} and Corollary~\ref{cor:chart-frames-minimal-mark}. Its size is $O_A(w)$. By Lemma~\ref{lem:return-measured-tower} the corresponding perfect terminal acts trivially on the invariant coefficient. Every supported perfect group in the stabilizer fixing the projections of these columns lies in that terminal, by Lemma~\ref{lem:chart-frames-restriction}. Thus the required coefficient action holds.
\end{proof}

In particular the coefficient at one orbit of slots is an invariant subspace of their sum. A test comparing a proposed displacement with a value in this coefficient may evaluate the value at a real slot of the orbit. To see that the tests are sufficient we shall have to recover the values at all real slots of all the orbits together.
\fi

\section{The edges of the component tree}\label{sec:recovery-index}
\ifoutline\else

At an old marked comparison we must vary the part of a witness that has been projected away. There are two different sets of indices involved. The private kernel is defined using the entire collection of attachments of the indicated type, so that this kernel will be normal. The displacement of a particular witness is tested only on the selected slots in the eligible attachments.

\begin{definition}\label{def:paths-components-index}
Begin with the root component. In the physical placement use the following steps.
\begin{itemize}[leftmargin=1.8em]
\item For a completed marked family whose old characteristic equals the current $p$, make an edge $e:u\to v$ when testing the copy belonging to a selected \emph{whole} word $F$ over its earlier exterior. Use the earlier system just before zero, with all its prior predicates. Retain all attachments of this same type over the current index. The edge test is on all the eligible selected slots of these attachments together.
\item Keep the current component through a completed marked family in another characteristic and through a completed augmented family. Each keeps its own physical blocks. Keep the component through ordinary copies too. A required pre-zero existence with no selected zero needs no ratio edge.
\end{itemize}
The index of a new component retains its parent index, the history of construction types and all complete marked words used along this part of the path, including intervening marked words in other characteristics. An augmented anchor stays a bare address. The component index does not single out a moving bare attachment.

Use each independent product occurrence with its own construction type, allowing transports of the attachments of that type. If two indices agree, use their common transported collection. Retain coupled constraints together. At a repeated construction the history specifies the occurrence in the original program, independently of the index values on its transported copies.

For an edge of type $i$, take the whole private kernel $K_i$ of Lemma~\ref{lem:literal-physical-words} and use
\begin{equation*}
    L_e=C\cap K_i.
\end{equation*}
The collection here is closed under the full homogeneous group of the joint representation, before imposing the eligibility of any particular $F$ or the earlier selectors recorded in the index. Eligibility still determines which slots are tested. For a child retaining a smaller indicated set of the independent copies, the other copies of this type remain in the kernel definition.
\end{definition}

Figure~\ref{fig:addresses} allows two labels at one address to share a child component. Here two \emph{different complete words} at a step requiring a new component give separate indices. One index can still serve many attachments. Two different words need never share a private change under this convention.

\begin{lemma}\label{lem:paths-components-kernels}
The private groups $L_e$ are normal in $G_0$ and the same at transported edges. All component indices transport by the action on the indicated old labels, with $P_0$ acting trivially. On each edge the private group fixes the bare data and observations required outside that collection, including all earlier entry addresses. On the eligible subfamily $K_i$ realizes the full joint direction and $L_e=C\cap K_i$ realizes exactly its $A$-fixed part.
\end{lemma}

\begin{proof}
The private kernel is a kernel in the top-identity group on the entire outside action by Lemma~\ref{lem:interfaces-products-private}. By Lemma~\ref{lem:literal-physical-words} the whole collection is preserved under the full homogeneous group. In particular $K_i\trianglelefteq T$, so $\Pi\cap K_i$ is Sylow in $K_i$. Conjugation by $\widetilde G_0$ preserves both $K_i$ and $C$. Consequently $\widetilde G_0$ normalizes $C\cap K_i$, and $C\cap K_i$ embeds under the projection with kernel $A$. This gives the asserted normality even if the underlying single attachments are permuted. In particular $L_e$ need not be contained in $K_0$.

The top coordinate acts on the labels in their original branch, including transfers between attachments, by Proposition~\ref{prop:literal-field-representation}. At compact identity that action is trivial. Thus $A,\Pi$ fix the labels, and the action of $\widetilde G_0$ on them descends to $G_0$. The assertion for $P_0$ follows from Lemma~\ref{lem:return-labels-kernel}. The index retains all earlier selector values, so the descendant's destination needs no new choice of transporter at a bare attachment.

At outside identity the independent attachments have product fibers, and the private kernel fixes everything displayed outside this collection, by Lemma~\ref{lem:interfaces-products-independence} and Lemma~\ref{lem:literal-physical-words}. The positions used to enter this copy are among such outside data. A direction on the indicated slots is therefore exactly the image of $K_i$ there.
In a coupled attachment it is the image on the \emph{joint} comparison. The $A$-fixed part of this direction is attained from $C\cap K_i$ by Lemma~\ref{lem:interfaces-hall-centralize}, since the slot subfamily at a fixed index is $A$-invariant. Thus enlarging the collection for normality introduces no spurious joint translation on the selected slots.
\end{proof}

We give two examples of the distinction between the collection and the selected family. For a simple illustration of normality before any field restriction, take $\F_p^2\rtimes\Sym(2)$ on two copies, each with one translation coordinate. Let the transposition interchange both the copies and their two selectors. The subgroup translating the first copy alone can fail to be normal. A selector can test the first coordinate on an edge transported to one testing the second. The full kernel projects onto the required direction in each case.

For the second example suppose two slots in one copy have joint direction
\begin{equation*}
          \{(a,a):a\in\F_p\}\ \Le\ \F_p^2.
\end{equation*}
Each coordinate admits every translation. If both are selected, the correction must preserve the difference of the two coordinates. This is why we use the whole displacement image at the edge.
\fi

\section{Affine transports on an edge}\label{sec:recovery-affine}
\ifoutline\else

Take first an edge of the component tree. The old characteristic is $p$. Although the selected family can move under an operating transport, it is fixed as a set by $A$. The affine origin used to pass to invariant coordinates must be chosen before we divide by $A$.

\begin{lemma}\label{lem:paths-components-affine}
For every edge $e$ there is a finite abelian $p$-group $M_e$ and a transported affine action on the indicated groups, with linear part $m_e(g)$ and rebased displacement $d_e(g)$ at source edge $e$, for $g\in G_0$. Its restriction to $C$ is an affine action on $M_e$ and satisfies
\begin{equation*}
    m_e(L_e)=1,\qquad
    d_e(C)\subseteq d_e(L_e).
\end{equation*}
For every $g\in G_0$ there is $\ell\in L_{ge}=L_e$ with $d_e(\ell g)=0$.
\end{lemma}

\begin{proof}
On the full pre-zero family average the old affine translates of zero by $A$, as in Lemma~\ref{lem:interfaces-hall-origins}. For each index $e$ let $\cM_e$ denote the original direct sum over its actual selected slots, $U_e$ the joint direction, and $o_e$ the projection of that average. Each $o_e$ belongs to $U_e$. It is an affine fixed point for $A$ there. With $d_e^0$ denoting original displacements put
\begin{equation*}
    M_e=\cM_e^A,\qquad
    d_e(g)=m_e(\tilde g)o_e+d_e^0(\tilde g)-o_{ge},
\end{equation*}
for any lift $\tilde g\in\widetilde G_0$. In this formula $m_e(\tilde g)$ denotes the original linear transport from $\cM_e$ to $\cM_{ge}$, including its permutation of slots. The difference lies in $U_{ge}^A$ by Lemma~\ref{lem:interfaces-hall-origins}, since all these genuine maps already satisfy the projected condition and normalize $A$. The linear maps take invariants to invariants. Changing the lift by a left factor in $A$ fixes the target affine origin and acts trivially on its invariant differences. Thus both maps descend. In particular the affine action from $M_e$ to $M_{ge}$ is
\begin{equation*}
    v\longmapsto m_e(g)v+d_e(g).
\end{equation*}
The displacements obey
\begin{equation*}
    d_e(gh)=d_{he}(g)+m_{he}(g)d_e(h),
\end{equation*}
by composition with the intervening origin.

The indices are fixed by $C$ by Lemma~\ref{lem:paths-components-kernels}. For $\ell\in L_e$ we have $m_e(\ell)=1$ and $d_e(\ell)=d_e^0(\ell)$, since changing the origin does not affect a translation. Lemma~\ref{lem:paths-components-kernels} gives $d_e(L_e)=U_e^A$. Given $g$, choose $\ell\in L_{ge}$ with $d_{ge}(\ell)=-d_e(g)$. Then
\begin{equation*}
       d_e(\ell g)=d_{ge}(\ell)+d_e(g)=0.
\end{equation*}
Taking $g\in C$ gives the stated inclusion. The assertion permits a different left factor at a different edge, including different selectors on overlapping slot sets.
\end{proof}

The two groups acting on a physical presentation have different root maps. The group $\cT$ supplies witnesses, and the group $\cJ$ transports the tests. The latter may permute components.

\begin{lemma}\label{lem:paths-components-tree}
With these indices and tests, the passing tuples and operating transports satisfy the group conditions in part (2) of Definition~\ref{def:paths-model-entrance}. Their actions on records come from actual component maps in $G_0$.
\end{lemma}

\begin{proof}
Take an arbitrary root value $t_0\in K_0$ and require all components to lie in $C$. At a child $v$ with edge $e:u\to v$ take $t_v=\ell t_u$ with $\ell\in L_e$ clearing $d_e(t_v)$. Such choices exist one edge at a time by Lemma~\ref{lem:paths-components-affine}. This is the tree of Definition~\ref{def:chart-tuples-tree}. Every component index is fixed by such maps. They give $\cT$ by Lemma~\ref{lem:chart-tuples-tuple-group}, with all root values in $K_0$ attained.

For $\cJ$ let $a_0\in H_1$ be arbitrary. Use its indicated action on component indices. At every child choose
\begin{equation*}
    a_v a_u^{-1}\in L_{ae}=L_e,\qquad d_e(a_v)=0.
\end{equation*}
These choices extend all the way down by Lemma~\ref{lem:paths-components-affine}. Each component map has the same scalar and sends every index to its prescribed destination by Lemma~\ref{lem:paths-components-kernels}. Use all choices with the multiplication $(ab)_v=a_{bv}b_v$. On the edge $e:u\to v$ the new ratio is
\begin{equation*}
    (a_{bv}a_{bu}^{-1})\,
          a_{bu}(b_v b_u^{-1})a_{bu}^{-1}\in L_{abe},
\end{equation*}
by normality. The zero condition composes by the transported affine law. Inversion takes the inverse transport at the corresponding destination and also respects the ratios. These formulas give a finite group. The kernel over root identity fixes the indices, so it embeds by its component maps in a product of copies of $C$ and is a $p$-group. The scalar kernel of $\cJ$ is then a $p$-group by the corresponding assertion for $H_1$.

For $g\in C$ the transport $a_v$ carries the origin in $M_e$ to the origin in $M_{ae}$. Hence
\begin{equation*}
   d_{ae}(a_v g a_v^{-1})=0
        \quad\Longleftrightarrow\quad d_e(g)=0.
\end{equation*}
The output is equivariant by Lemma~\ref{lem:paths-components-outside}. This proves the operating conditions of Definition~\ref{def:chart-tuples-transports}.

To interpret an element in actual observations, choose a lift of its root in $\widetilde G_0$ and then multiply on the left by the unique genuine elements of the indicated $L_e$ giving the successive ratios.
A change of that lift by a left factor in $A$ changes all component representatives by the same left factor, because $[A,C]=1$. Thus the action on the orbit records is well-defined. We use this independence only on orbit records. A change of lift can move an individual attachment.
\end{proof}

Two further kinds of comparisons retain the same component. For the first kind the group used for averaging changes. The second kind does not require averaging.

\begin{lemma}\label{lem:paths-components-other}
At an old marked test in characteristic different from $p$ use the old pre-zero comparison at the parent component and the original slot readings. At a completed augmented test use the actual retained comparison including its selected zero equations. Both choices are compatible with the operating action.
\end{lemma}

\begin{proof}
In the first case average the old affine translates of zero over $\Pi$ by Lemma~\ref{lem:interfaces-hall-origins}. For the old prime $\ell$ we have $\gcd(\ell,|\Pi|)=1$, so the average is defined. Each projected origin is in the old joint direction and every $C$-map preserves the rebased equality there since $C\Le\Pi$. The tests we take on the assignment are agreements with true $C$-maps on the real operands. These agreements transport under $\cJ$ since it acts by genuine normalizing maps on $C$ at the indicated components. The transported test again has a true $C$-representative and hence satisfies its own rebased equality. No invariance of this particular $\Pi$-origin under $\cJ$ is required. The equality is used for recognition at the original operands, where it follows from the agreement.

For an augmented comparison keep the genuine child as in Lemma~\ref{lem:literal-physical-suffixes}. Each component map is a map of the joint representation with the original anchors and tests transported together by Proposition~\ref{prop:literal-field-representation}. Thus its restriction already gives the actual equations of this child on its original selected slots. These slots are not selected anew after taking a subgroup.
\end{proof}
\fi

\section{The orbits of the physical blocks}\label{sec:paths-addresses}
\ifoutline\else

To use the groups on the tree of Chapter~\ref{ch:tree} we take simultaneous orbits, as in \citet[Appendix~X.3]{HJSub26}. Each physical block has an address. We need the orbit of the path to the address together with the fresh reading. Its projections include all the earlier addresses.

\begin{definition}\label{def:paths-addresses-points}
Use the placement of Theorem~\ref{thm:literal-physical-placement} on the auxiliary representation of Definition~\ref{def:paths-components-actual}. Record every complete old selector on entry to its own copy, before any reading that needs its private choice. A completed comparison using only an exterior is represented on that entire exterior. The placements before and after a displayed value has been made common are those of Lemma~\ref{lem:literal-physical-suffixes}.

Take the $A$-orbits of physical blocks. Write $\beta$ for such an orbit and $t$ for the full bare path of a representative of $\beta$. Put $b_\beta=[t]$, with the complete selector values and fixed types retained separately. Use the last component of Definition~\ref{def:paths-components-index}. When no new bare position is needed, use the old path, extended by a dummy point. Take as fresh points the orbits of all indicated bare readings at this attachment, each with its path. Include all the real operands of a packet jointly when a reading requires that packet. Use a designated fresh bare point also for each next address.

In interpreting these points, the underlying bare domain is the one before conditioning on the complete earlier selectors. Indicate eligibility at an address by its actual transported relation to those labels. Away from a particular eligible copy the same earlier pre-zero system can be used to transport the bare data. This is the domain of the high action on the bare points. An already prescribed earlier higher map is a reading. An actual anchor, including an old augmented anchor, is an address whenever it distinguishes attachments.
\end{definition}

\begin{lemma}\label{lem:paths-addresses-physical-action}
These are physical blocks with the indicated actions and path projections. The action is through the last component on every fresh point, with the actual projections to all earlier addresses preserved. In particular the designated destination rule of Definition~\ref{def:paths-model-blocks} holds.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Tree.} The $A$-action respects the path projections by Theorem~\ref{thm:literal-physical-placement}. The parent orbit of any block orbit is well-defined and the depth is unchanged. The root orbit is a singleton. A block in the original tree is determined by its bare path, types and actual selector values. Since $A$ fixes these labels, its orbit is determined by the orbit of the bare path and the same labels. Taking the orbit of the full path retains the incidences which would be lost on replacing each entry separately by an orbit. The component assignment is constant on the orbit. It stays the same or advances by an edge on entering a child.

\textup{(2)}\enspace \emph{Maps.} Take a passing tuple or an operating transport as in Lemma~\ref{lem:paths-components-tree}. At a physical block apply the genuine lift of its last component to the original bare records. This respects the eligible domain with its transported indices by Lemma~\ref{lem:literal-physical-words}. It gives well-defined maps on the orbits since the lift normalizes $A$.
On a child with no change of component the maps agree at the address. At a component change the ratio belongs to $L_e$. The \emph{whole group} $L_e$ fixes the entering bare address, every earlier bare projection and the common exterior readings at that entrance. This holds also at the transported entrance, since the kernel was taken on the whole transported family by Lemma~\ref{lem:paths-components-kernels}. In symbols, if $\delta$ is a child of $\beta$ and $a$ is the transport, then
\begin{equation*}
     a_{v_\delta}b_\delta
       =(a_{v_\delta}a_{v_\beta}^{-1})a_{v_\beta}b_\delta
       =a_{v_\beta}b_\delta.
\end{equation*}
The labels move by the root value, independently of the left ratios. They are fixed for a passing tuple.

\textup{(3)}\enspace \emph{Composition.} These rules respect composition at the indicated destinations by the component formulas of Lemma~\ref{lem:paths-components-tree} and by the parent-child agreement. They give bijections using inverses. Conjugating the passing action by an operating transport gives the tuple action of Lemma~\ref{lem:chart-tuples-tuple-group}, so they give the required action of $\cA$. This construction did not use an action of the quotient $\bar G$ on individual representatives of $[t]$.
\end{proof}

For the size estimate we can work at the actual address, even though we only require its orbit to be fixed. In the next lemma the groups act on the full bare domains.

\begin{lemma}\label{lem:paths-addresses-conditional}
At a physical block the orbit of any fresh point, including a next address, under the \emph{high} stabilizer of the joint bare address has log size $O_A(k)$. More precisely, for a bare path $t$ and additional data $u$ put $A_t=A\cap\widetilde G_t$. Then
\begin{equation*}
    |\bar G_{[t]}\cdot[(t,u)]|
       =\frac{|\widetilde G_t\cdot u|}{|A_t\cdot u|}.
\end{equation*}
The denominator is prime to $p$. The physical and component heights are $O_A(1+H)$.
\end{lemma}

\begin{proof}
The projection $\widetilde G_t\to\bar G_{[t]}$ is onto. If $gt$ lies in $At$, choose a single $a\in A$ with $agt=t$. This choice corrects the entire path.

The map $u'\mapsto[(t,u')]$ from $\widetilde G_t\cdot u$ to the displayed orbit is therefore onto. Its fibers are exactly the $A_t$-orbits. Since $A_t$ is normal in $\widetilde G_t$ by Lemma~\ref{lem:return-measured-measure}, each fiber has size $|A_t\cdot u|$, which divides $|A|$. This proves the equality, also for a dummy entry.

For a path $t'=t_j$ extending $t=t_0$ by $t_i=(t_{i-1},u_i)$, orbit-stabilizer gives
\begin{equation*}
    \prod_{i=1}^j |A_{t_{i-1}}\cdot u_i|=[A_t:A_{t'}],\qquad
    \prod_{i=1}^j |\widetilde G_{t_{i-1}}\cdot u_i|
              =[\widetilde G_t:\widetilde G_{t'}].
\end{equation*}
The quotient gives the whole index of the stabilizer of $[t']$ in the stabilizer of $[t]$.

The action on the new data $u$ with $t$ fixed exists without specifying the moved complete words by Lemma~\ref{lem:literal-physical-words}. The log size of the orbit $\widetilde G_t\cdot u$ is $O_A(k)$ by Lemma~\ref{lem:literal-field-rank} and Theorem~\ref{thm:literal-physical-placement}. A newly released sibling or anchor uses its own genuine descriptor. A carried fixed pin has one destination once its stipulated attachment is fixed. A prior predicate keeps its roles and counts the common attachment only once. A complete table at a role adds no factor equal to the number of its possible values.

The original path has the depth bound of Lemma~\ref{lem:literal-physical-depth}. Taking orbits preserves it. Component changes are only among those entries. The projection $[(t,u)]\mapsto[t]$ is equivariant under $\bar G$ on the uncut high domains, since the action on both orbits is by a common lift. Each component history is realized by at least one eligible physical path, since we included precisely the histories required for the tests. Hence its length satisfies the same bound.
\end{proof}

For example, consider just the orbit formula with $p=2$ and the group of all permutations of $\F_3$. Let $A$ consist of the translations. The first point $0$ has three images before division and one after, since the denominator is three. For the second point $1$ with $0$ fixed, the numerator is two and the denominator one. The two joint orbits are distinguished by the differences $1$ and $-1$. Taking the two one-point orbits separately would give only one destination. The two joint orbits account for the full index $6/3$.
\fi

\section{What a whole map determines}\label{sec:recovery-qualify}
\ifoutline\else

The estimate of the last lemma is \eqref{eq:schedule-conditional}. We must next check that the terminal determined from such a point can be used to read the required maps. A representative of an arbitrary coset of $A$ may move the underlying point. We need the stronger conclusion about the actual readings only on $C$.

\begin{lemma}\label{lem:paths-addresses-qualify}
The requirement of Definition~\ref{def:paths-model-readout} holds for every original principal record, for each entering bare address and for every reading of the initial translation. One can use the least signed high mark of the actual joint bare point. In particular a projected whole map on a scheduled variable at its reading terminal determines the corresponding actual $C$-reading on \emph{every} represented source operand.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Bare point.} The log orbit of a whole addressed point in the high cover is $O_A((1+H)k)$ by the successive stabilizer indices in Lemma~\ref{lem:paths-addresses-conditional}. Take the high point mark by Lemma~\ref{lem:return-labels-broad} and Corollary~\ref{cor:chart-frames-minimal-mark}. Its size is $O_A((1+H)w)=O_A(M)$ and the choice is intrinsic. Two $C$-elements in the same whole map class at that terminal differ on the right by a member of $C$ fixing the orbit. Such a difference fixes the actual points by Lemma~\ref{lem:interfaces-hall-decode}. In fact its action on this orbit commutes with the transitive action of $A$. A permutation commuting with that action and fixing one point fixes all of them. Thus its cyclic group on the orbit acts freely, and the order of the induced permutation divides both a power of $p$ and the size of the orbit. In particular the ordinary address terminal requires no choice of extra columns for reading its bare image.

\textup{(2)}\enspace \emph{Maps at the point.} The principal readings of Lemma~\ref{lem:literal-physical-scopes} and Lemma~\ref{lem:literal-physical-higher} have their necessary tags and qualifying real operands in this same point. The low part of the original top, whole stationary and frame actions at their indicated parents, and linear actions in other characteristics are successive observations of Lemma~\ref{lem:return-measured-tower}.
Apply it at the high point terminal $\bar D_\xi$ of the joint point $\xi$. The compact value is already the identity on $C$. On the genuine $C$-intersection, the original affine data in the present characteristic use the tag interpretation or the small conjugation ambiguity and occupied child of Lemma~\ref{lem:literal-physical-old-affine}. In particular an observation which was a different-characteristic matrix at its birth can be a same-characteristic one now. On $C\cap\bar D_\xi$ those conjugation and child tests still give the actual whole reading.

\textup{(3)}\enspace \emph{Prior top and packet.} Read the composite higher coordinates in the order prescribed on these real operands, as in part (2) of Lemma~\ref{lem:return-measured-tower}. A legal table uses that value on its indicated reference, including any inherited pins there. It must agree with each of the actual readings supplying it. A shared action on a large collection of independent paths is retained at all of their separate positions.
A packet test uses its original marked operands and incidence maps by Lemma~\ref{lem:interfaces-records-recognition}. The slot displacements and any specified coefficient transports are read from their real operands by Lemma~\ref{lem:literal-state-coefficients}. Thus all readings required at each point are constant on its indicated whole classes. This argument applies at each representative of its orbit. No passage to a quotient of a whole same-characteristic linear group by an arbitrary stabilizer was used.

In particular the marks can be taken on the joint bare point, before any selector-specific test of its values. If fixed observation types are used, they transport together with that bare data. The inheritance and inclusion at the projected terminal $D_\xi$ in \eqref{eq:schedule-terminal} now follow by Lemma~\ref{lem:paths-model-records}. In particular $C\cap D_\xi$ still acts trivially on the readings at the indicated source.
\end{proof}

It remains to fix the additional labels of a child. We pay for an earlier selector at the depth where a complete word is required, including when the entry leaves the component unchanged.

\begin{lemma}\label{lem:paths-addresses-labels}
At an original producer $v$, use the uncut placement. For each $d\Ge1$ take $\cC_d$ to consist of the earlier producers $c$ whose nonfixed complete selectors are newly required on some physical edge entering depth $d$. Use the lengths in \eqref{eq:earlier-lengths} and set
\begin{equation*}
    B(c)=B_{s(c)},\qquad L_d=\max(\{0\}\cup\{B(c):c\in\cC_d\}).
\end{equation*}
With the high-rank margin for these lengths, these bounds hold even in each compatible later measurement.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item For every $c\in\cC_d$ one has
\begin{equation*}
    s(c)>s(v),\qquad d\Le C_A(1+s(c)-s(v)).
\end{equation*}
\item The label condition of Definition~\ref{def:paths-model-blocks} holds with
\begin{equation*}
    \Lambda_d\Le(2+x)^{C_A}(1+L_d).
\end{equation*}
No earlier label in the index of this component needs to be included again.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Locate the actual occurrence.} Use Lemma~\ref{lem:literal-physical-depth} before taking the orbits. An edge with a complete word enters its pre-zero copy after the public readings required outside it have been displayed. This applies also to a choice inside an open prefix, with the immediate sibling kept separately. A completed word in another characteristic still has this edge even when its component does not change.

The group $A$ preserves depths and the construction of the products. In particular taking its orbits preserves the entering edge, with the same word, even where several bare attachments give one orbit. By Lemma~\ref{lem:paths-addresses-physical-action} the projection to every earlier block remains defined. This proves the depth inequality for every occurrence in the union over this level.

\textup{(2)}\enspace \emph{Fix the indicated labels.} By Proposition~\ref{prop:literal-field-representation} the words use the original compact action. Individual letters in it satisfy Definition~\ref{def:return-labels-letters} by Lemma~\ref{lem:literal-field-rank} and Lemma~\ref{lem:return-measured-raw}. Use Lemma~\ref{lem:return-labels-word} on each word newly required for the chosen child. The total ordinary dimension of its two signed spaces is $O_A(w B(c))$. Every lift off a completion fixes the word, since $P_0$ fixes all its letters. The same assertion holds at a narrower support using the projections.

A single step uses a bounded number of new complete words. Sum their spaces separately in the two signs. The single sibling still open for comparison was included in the bare estimate of Lemma~\ref{lem:paths-addresses-conditional}. A prescribed earlier pin already has its required move at the indicated attachment. Fixed types use no new columns. Now $w=O_A(\sqrt x)$ by Lemma~\ref{lem:return-sizes-margins}, proving the bound for a single child, uniformly over every child at this depth.

A later component index in Definition~\ref{def:paths-components-index} can repeat the whole path of earlier selector values. When entering that component the operating group is already a subgroup of the stabilizer of the preceding path. The earlier labels are fixed by the very same compact action, since each ratio has trivial compact coordinate. The omitted columns from their selections also project to zero on every subsequent support by Lemma~\ref{lem:paths-visibility-child}. Neither the copies of their names nor the old incidence restrictions add to $\Lambda_d$.

At a later measurement return to the original system at $v$ by Lemma~\ref{lem:return-system-compatible}. Use the original placement and make the signed-space calculation afresh over the new measured group. The families $\cC_d$ include syntactically variable choices even when some measured group happens to fix them. The estimate therefore does not rely on any fixation in a previous measurement.
\end{proof}
\fi

\section{A single assignment on the original domains}\label{sec:paths-recovery}
\ifoutline\else

We now go back from orbit records to a permutation of each of the original domains. A test may have a long augmentation. Its principal entries, however, have to fit within the absolute bound used for the rank calculation. We specify that bound here. We shall use it to reconstruct the maps in the order of Lemma~\ref{lem:literal-physical-recognize}.

\begin{definition}\label{def:paths-recovery-length}
Choose the absolute length $l\Ge2$ in Definition~\ref{def:paths-schedule-lists} large enough for each of the following lists.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.15em]
\item Use all the readings of any one test of Lemma~\ref{lem:literal-physical-scopes}. Include the entire designated higher reading on a reference whenever needed, in particular for a legal table or for the comparison with any one projection of that higher reading.
\item Include both ends of each equality joining a repeated reading to its designated value, as in Lemma~\ref{lem:literal-physical-public}. For each original slot include together its indicated affine displacement and linear readings, with a principal initial entry when comparing to an output value.
\item Permit any two such lists on the same path together. Also allow a pair of arbitrary bare positions at one attachment.
\end{enumerate}
Each principal record uses its reading terminal. Several roles can use the same variable repeatedly. Use this one $l$ and the corresponding rank cap on the entire physical tree.
\end{definition}

The bound exists by Theorem~\ref{thm:literal-physical-placement} and Lemma~\ref{lem:literal-physical-higher}. A whole earlier reading has one position even if there are many tests relating it to its projections. Only the operands of one projection test have to accompany it on the list for that test. The number of prerequisites then added to such a list plays no part in $l$.

\begin{lemma}\label{lem:paths-recovery-decode}
From a witness on the uncut system one obtains complete readings on the original positions of every indicated occurrence. All repeated uses of one displayed value have consistent destinations, tags and whole maps. On each prescribed bounded list along a path they agree with the readings of one passing tuple, using its indicated components. All original bounded predicates and exterior agreements follow at these readings, with the following interpretation at a marked family. There one first obtains the pre-zero readings and the tests at the rebased origins. The projected zero requirement is dealt with separately.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Readings at real points.} At a reading variable in component $v$ take the representative of its singleton test. Project its $v$-coordinate in $C$ onto each real operand represented there. The result is independent of this representative by Lemma~\ref{lem:paths-addresses-qualify}. In particular the actual point map on a whole $A$-orbit for a $C$-element is uniquely determined by its destination orbit, by Lemma~\ref{lem:interfaces-hall-decode}. A child at a specified parent is read from the orbit of the tagged pair, with its genuine incidence to the parent.

One key can serve several roles. Evaluate its class at the stipulated source and in the role of each reading separately. If the same component and node occur again on this path, the later singleton test includes the earlier occurrence by Definition~\ref{def:paths-schedule-birth}, so their whole classes agree. A shared bare point alone imposes no equality of private maps at different components.

For two readings of the same displayed point or map on the path use the corresponding pair test. If one role is a transported copy of an earlier displayed value, use the connection in Lemma~\ref{lem:literal-physical-public}, including both ends of the stipulated equality. Across a change of component the ratio fixes the entire outside data by Lemma~\ref{lem:paths-components-kernels}. Thus such appearances supply the same actual reading. Two incomparable occurrences required to agree each connect to the same displayed value. The construction of Lemma~\ref{lem:literal-physical-public} leaves no further equality to check between private choices on two incomparable paths.

\textup{(2)}\enspace \emph{Destinations.} At one reference all indicated position maps use the actual tagged points. The images of distinct points are distinct by the pair test at that reference. On a single orbit this also follows from the genuine point bijection. Repeated readings of the same point use the same image by part (1). A pair of distinct child indices has distinct images by Lemma~\ref{lem:paths-schedule-injection} on the orbits and the preceding actual transport on each orbit, with all selector labels fixed.

The uncut system is finite and includes the complete sets of positions, copies and types. These maps are bijective. On a whole union of a source sort they are injective into that sort, hence onto. Projection to a parent or to a prescribed incident occurrence commutes with these bijections by the corresponding bounded incidence test. This gives bijections also on the fibers at matched parents.

\textup{(3)}\enspace \emph{Predicates.} For any required list of Definition~\ref{def:paths-recovery-length} use its actual endpoint on the path. The test has one representative on the whole augmentation. Its values at the indicated roles are the readings of part (1). At an ordinary predicate the representative on that component is an actual map satisfying it.

External roles referred to along the path have the same values at the component where that predicate is evaluated, since changes of component fix the required outside data. For a displayed projection or equality the same argument applies to its two actual readers. The role list for the new predicate never expands to include all predicates defining these readers. This is the packet recognition of Lemma~\ref{lem:interfaces-records-recognition} on each list, with the equalities imposed on one assignment.

\textup{(4)}\enspace \emph{Old tests.} At a completed augmented family use the literal child of Lemma~\ref{lem:paths-components-other}. Its selected zero readings hold at every original slot. For a marked family use the true pre-zero system at that attachment. In characteristic $p$ a representative at an edge $e$ satisfies $d_e(t_v)=0$ on its \emph{whole} selected family by Lemma~\ref{lem:paths-components-tree}. This is zero in the original selected sum in the rebased coordinates, since the displacement of this particular representative belongs to its invariant summand by Lemma~\ref{lem:paths-components-affine}.
In a different characteristic every component representative satisfies the rebased equality by Lemma~\ref{lem:paths-components-other}. Use the original operands of each slot in both cases. In the second case use the equality directly in the old characteristic, where $|A|$ need not be invertible. Thus all the assembled readings satisfy the rebased equality at each real slot. This does not place their collection of values in any Sylow subgroup.
\end{proof}
\fi

\section{The original zero equations}\label{sec:recovery-one-selector}
\ifoutline\else

Consider an old marked child. For each selected slot, we have an equation obtained from the readings of a passing tuple. At different slots the tuples may be different. The point of recognizing the entire comparison \emph{before} its zero equations is that we can then use every one of these equations on the same map.

\begin{lemma}\label{lem:paths-recovery-one-selector}
Suppose the choice of Lemma~\ref{lem:paths-recovery-decode} for a whole selector $F$ has been recognized on all the preceding pre-zero comparisons over the same designated exterior. Include the real maps of its independent attachments, using one joint comparison for any coupled slots. Then the choice supplies a genuine zero witness over that exterior for this selector.
\end{lemma}

\begin{proof}
Let $b_F$ be the assembled pre-zero map. On its selected source and target affine spaces write the original directions as $U_{\mathrm{src}},U_{\mathrm{dst}}$. The actual linear part $m_F(b_F)$ transports the first to the second, since conjugation transports the entire private kernel. This holds on the indicated independent collection by Lemma~\ref{lem:literal-physical-words}. Let $o_{\mathrm{src}},o_{\mathrm{dst}}$ be the original vectors of the two chosen origins. They belong to the respective directions by Lemma~\ref{lem:interfaces-hall-origins}. Let $d_F^0$ be the original displacement. The slot equations of Lemma~\ref{lem:paths-recovery-decode} give
\begin{equation*}
    m_F(b_F)o_{\mathrm{src}}+d_F^0(b_F)=o_{\mathrm{dst}}.
\end{equation*}
Indeed each coordinate of this equation is a function of the readings already assembled on the single map $b_F$. It has the same value on those operands as on the true representative of their list. The linear transport here includes the entire actual permutation of the slots. It follows that
\begin{equation*}
    d_F^0(b_F)\in U_{\mathrm{dst}}.
\end{equation*}
The direction is the \emph{image on that entire family}. Choose $k$ in the true target private kernel of the pre-zero comparison with translation $-d_F^0(b_F)$ on this family. As $k$ acts by translations there, $kb_F$ has zero displacement and the same exterior. The choice exists on a product of independent attachments by the fiber formula, and on a joint comparison by the definition of its direction. No simultaneous correction for distinct $F$ is required.
\end{proof}

We can now check recognition. We use the assignment of the preceding section, the construction of the private images, and the induction already proved in Chapter~\ref{ch:tree}.

\begin{proposition}\label{thm:paths-recovery-recognize}
For either measured action the path presentation satisfies Definition~\ref{def:paths-schedule-recovery}. Thus the initial vectors of uncut witnesses belong to $d(K_0)$. This also holds on a compatible later measurement of the original producing system.
\end{proposition}

\begin{proof}
\textup{(1)}\enspace \emph{Verify the ordinary hypotheses.} Apply Lemma~\ref{lem:literal-physical-recognize} on the original placement. Steps (1) and (2) in the proof of Lemma~\ref{lem:paths-recovery-decode} give the connected readings and the bijections on the actual domains, including the attachments. Every shared root reading is identity since its singleton has a representative with root in $K_0$. At a reference the test for its entire top gives one genuine map with that top and attachment move by Lemma~\ref{lem:literal-physical-higher}. Step (3) in the proof of Lemma~\ref{lem:paths-recovery-decode} gives one genuine representative per defining predicate, with this same top when needed. When the whole top is required, let $a$ be the genuine map at that reference and $a_P$ the map for one such predicate $P$. Then $a^{-1}a_P$ is genuine at top identity and agrees on the operands of $P$ with the readings transported back by $a^{-1}$. This uses the same $a$ for every $P$. It verifies the simultaneous top requirement of Lemma~\ref{lem:literal-physical-recognize}.

\textup{(2)}\enspace \emph{Verify the earlier comparisons.} At a marked step the genuine representatives here are taken before imposing its own zero. All earlier predicates and any independent pre-zero existence, also for an empty selector family, remain in the placement. Step (4) in the proof of Lemma~\ref{lem:paths-recovery-decode} gives exactly the displaced equations of the recognition lemma on the original slots.

The origins and full private images meet its hypotheses by Lemma~\ref{lem:paths-recovery-one-selector} and its proof. The induction corrects \emph{after} recognizing the joint pre-zero map. Each selector returns a witness over the same exterior. Augmented children retain their literal zero tests by the same step (4). Thus Lemma~\ref{lem:literal-physical-recognize} supplies a genuine root map preserving all the prescribed public readings. No omitted ordered point clause is needed.

\textup{(3)}\enspace \emph{The original displacement.} Write $b\in B$ for this map, using the shared readings for membership in $B$, and let $z_0\in\cN$ be the prescribed initial vector. For each original orbit of output slots test its initial entry with the actual readings needed to compute a displacement coordinate there. Every such test has a representative with root in $K_0$.
It gives the specified invariant vector at that orbit and the displacement at the indicated real coordinate. The exterior data of part (2) were preserved, so each comparison uses the corresponding readings of $b$. Letting the real slot vary gives
\begin{equation*}
      z_0=d(b)\in d(B)\cap\cN=d(B)^A=d(K_0),
\end{equation*}
by Lemma~\ref{lem:paths-components-outside}. We have recovered a lift of $z_0$ in $K_0$ without making any assertion that $b$ itself belongs to $C$.

\textup{(4)}\enspace \emph{Domain of measurement.} The argument was made at the actual comparison of Definition~\ref{def:paths-components-actual}. For a compatible later measurement take the full old preimage $E_q=\pi_b^{-1}(L_q^0)$ of Lemma~\ref{lem:return-system-compatible}. This group contains $T^+\Ge T\Ge B$ and retains the original $d(B)$. On this preimage the two presentations have the same joint public images, with the preceding constraints, by Lemma~\ref{lem:return-system-public} and Proposition~\ref{prop:literal-field-representation}. Choose $\Pi,A$ and take all actual readings afresh there. The fixed summands can change. The proof applies to those of this measurement.
\end{proof}
\fi

\section{Returning the rows to the original comparison}\label{sec:paths-entry}
\ifoutline\else

We apply Chapter~\ref{ch:radii} with the positions, labels and tests just constructed. We fixed the meaning of support in Definition~\ref{def:return-measured-query} before we formed either tree. The entry for a whole orbit still occupies one position.

\begin{lemma}\label{lem:paths-entry-reserve}
At the physical comparisons of the row input we may use $E_0=0$ in Definition~\ref{def:paths-rates-scale}, taking $E_{\mathrm{loc}}$ to be the ceiling of the lower bound in Definition~\ref{def:paths-locality-radii}. This assertion concerns the radius of the physical row calculation. It does not decrease the size of the explicit input or the admission floor $D_{\mathrm{in}}$.
\end{lemma}

\begin{proof}
At the start use each original output position on its full measured orbit with its own coefficient, by Lemma~\ref{lem:paths-components-outside}. At other stages use the actual positions of Lemma~\ref{lem:paths-conditional-scheduled}. Their marks and coefficients meet the stated bounds by Lemma~\ref{lem:paths-visibility-mark} and Lemma~\ref{lem:paths-visibility-action}. In particular the support dimensions and moving counts in Lemma~\ref{lem:paths-locality-step} depend on one position at a time. This step already permits arbitrary numbers of positions and copies, and takes its extra room from $E_{\mathrm{loc}}$.
\begin{itemize}[leftmargin=1.8em]
\item For the perfect lifts in Lemma~\ref{lem:paths-conditional-origin} to fix the occurrences from a single starting key it suffices to reserve $E_{\mathrm{site}}$ by Definition~\ref{def:paths-conditional-support}. This uses the logarithm of a bound on one prerequisite list.
\item At a free step use Lemma~\ref{lem:paths-differences-free} with no new rank requirement. At a completed endpoint use the absolute $l$ of Definition~\ref{def:paths-recovery-length} and the rank bound $lr$ of Lemma~\ref{lem:paths-visibility-old} when $\dim Z\Ge E_{\mathrm{site}}+(l-1)r$. Both the stable threshold and this last rank are covered in $E_{\mathrm{loc}}$. Below this dimension the locality allowance includes the full star.
\item Each step to a child uses $e_{\mathrm{short}}$ and the additional label spaces by Lemma~\ref{lem:paths-visibility-child}. The estimate for all the new labels at that particular child is part (2) of Lemma~\ref{lem:paths-addresses-labels}, with no additive initial term.
\end{itemize}
These are all the cases of Theorem~\ref{thm:paths-locality-local}. In particular no population counted in Lemma~\ref{lem:return-dispatch-initial} has to be added to this radius.
\end{proof}

\begin{remark}\label{rem:paths-entry-prime}
Each row request takes place in the measured field. This also covers $q=p$. A restriction to a smaller block uses the point grades already measured in that field. In the finer test of Lemma~\ref{lem:return-measured-restriction}, expansion of a given set of field columns and forms in a prime basis uses $O_A(fM)$ prime axes with $q=p^f$. It constructs a supported subgroup inside the scalar preserving those columns and forms.

The return in Lemma~\ref{lem:return-stars-width} uses the same cycle matrices over the prime and the measured fields. The ordered return in Proposition~\ref{thm:return-ordered-ordered} keeps the widths of the earlier comparisons by a maximum. These steps use no additional row request on an arbitrary prime block. The algorithm of Lemma~\ref{lem:return-dispatch-local} enumerates words and uses the actual translation generators, projections and annihilators.

This distinction matters for the exponent. If one were to include every binary matrix of $a^2$ rows and $a$ columns for $a=\lfloor x^{3/2}\rfloor$ as a separate initial rank requirement, the number of such matrices would have logarithm $a^3=\Theta(x^{9/2})$. The argument in Lemma~\ref{lem:paths-entry-reserve} avoids that requirement.
\end{remark}

For a single measurement we keep the field size in the logarithmic estimate to separate its contribution from the inherited lengths. The algorithm needs lengths valid for all fields at once.

\begin{theorem}\label{thm:paths-entry-rows}
Take the earlier lengths of Definition~\ref{def:return-dispatch-budget}, and use a sufficiently large common $c_*$ in the trial floor. Then every producing comparison $v$ satisfies the row input of Definition~\ref{def:return-dispatch-charge}, on both homogeneous sides and in all its prescribed compatible measurements. Write $a_v$ for the paired allowance of this measurement, $s=s(v)$ and $\Delta_c=s(c)-s$. Then $\Delta_c\Ge1$ for every contributing $c$, and
\begin{equation*}
    \log(2+a_v)\Le\max\Bigl(\{C_A x^4\}\cup
    \{\log(2+B_{s(c)})+C_A(1+\Delta_c)Y_x:c\in\cC_v\}\Bigr).
\end{equation*}
For a single measurement over $\F_q$ the two terms $C_A x^4$ and $C_A(1+\Delta_c)Y_x$ may be replaced, respectively, by $C_A x^4/\sqrt z$ and $C_A(1+\Delta_c)Y(q)$ for $z=\log(2q)$ and $Y(q)=x^{7/2}/\sqrt z$. The floor in the row query is $D_0=D_{\mathrm{in}}$. The constant $C_A$ does not depend on the two length constants or on $c_*$.
\end{theorem}

\begin{proof}
\textup{(1)}\enspace \emph{On the whole measured system.} Take a paired block $W$ of rank at least $D_{\mathrm{in}}$ and an arbitrary subgroup $H'$ in Definition~\ref{def:return-measured-query}. Use the minimal $H_1$ of Definition~\ref{def:paths-components-actual}. Fix a copy set and transported subgroups at the requested positions. They are transported under $H_1$ too. The initial system uses all the summands $\cN_i$ on the orbit set, including those that might disappear after application of a local map or imposition of a local constraint. No conditions have yet been used to remove any original slot.

\textup{(2)}\enspace \emph{Realization.} The group and output requirements in parts (1) and (3) of Definition~\ref{def:paths-model-entrance} follow from Lemma~\ref{lem:paths-components-outside}. The tree required in part (2) is supplied by Lemma~\ref{lem:paths-components-tree} with the older zero equations of Lemma~\ref{lem:paths-components-affine} and the separate comparisons of Lemma~\ref{lem:paths-components-other}.

Lemma~\ref{lem:paths-addresses-physical-action} gives the block action. Lemma~\ref{lem:paths-addresses-conditional} gives the height and the conditional orbit bound, and Lemma~\ref{lem:paths-addresses-labels} gives the bounds on the new labels. Lemma~\ref{lem:paths-addresses-qualify} supplies the full readings. Use the fixed length of Definition~\ref{def:paths-recovery-length} and the recognition assertion of Proposition~\ref{thm:paths-recovery-recognize}. Thus Lemma~\ref{lem:paths-schedule-root} identifies the joint output of the witnesses with $d(K_0)$ and Lemma~\ref{lem:paths-components-outside} identifies its annihilator with the requested measured row space $E$.

\textup{(3)}\enspace \emph{Numerical inputs.} At a later measurement keep the original pre-merge system at $v$ and use its earlier lengths. At each absolute depth $d$ take precisely the families $\cC_d$ of Lemma~\ref{lem:paths-addresses-labels}. Their union is $\cC_v$ in Definition~\ref{def:return-dispatch-charge}. For each of their members put $B(c)=B_{s(c)}$. From the trial lengths and $H_*=O_A(\sqrt x)$ we have $\log(2+B(c))\Le C_B x^4$, where $C_B$ can depend on the two trial constants and the height bound. We use $C_B$ only for choosing the rank floor.

By the same label lemma, these choices satisfy Definition~\ref{def:paths-rates-scale} and every occurrence satisfies $d\Le C_A(1+\Delta_c)$. This bound refers to the original producer $v$, including for a stationary quotient measured on behalf of some later affine test.
Use $E_0=0$ by Lemma~\ref{lem:paths-entry-reserve}. The common high-rank conditions required in these statements hold by Lemma~\ref{lem:return-sizes-margins}, increasing $c_*$ after fixing the length constants.

\textup{(4)}\enspace \emph{One term at a time.} Apply Proposition~\ref{thm:paths-rates-allowance}. This gives generators in the constrained copies of the whole measured row space, each with one perfect fixing subgroup inside $H_1\Le H'$ as required. Local images and restrictions are permitted by Lemma~\ref{lem:flags-rows-derived}.
In Lemma~\ref{lem:paths-rates-depth} apply $d\Le C_A(1+\Delta_c)$ to the term for this $c$ before taking the maximum. Explicitly at each such occurrence
\begin{equation*}
       \log(2+B(c))+C_A dY(q)
             \Le\log(2+B_{s(c)})+C'_A(1+\Delta_c)Y(q).
\end{equation*}
Since $E_0=0$ and $1+d_*=O_A(\sqrt x)$, the independent term is $O_A(1+(1+d_*)Y(q))=O_A(x^4/\sqrt z)$ in the logarithm. This gives the single-field estimate. Use $z\Ge1$ and $Y(q)\Le Y_x$ to pass to the common estimate. The proof uses no width of the ordered return on $D/D'$ to bound this row space. Its constants are independent of the particular field, block, operating subgroup, copy count and support conditions. This establishes the uniform maximum in the claim.
\end{proof}

\begin{corollary}\label{cor:paths-entry-operation}
At the literal entrances all four requirements of Definition~\ref{def:literal-field-field-output} hold with
\begin{equation*}
    \ell_s=A_0^{\mathrm{len}} x^4
                  +A_1^{\mathrm{len}}(H_*-s)Y_x,\qquad B_s=2^{\ell_s},
\end{equation*}
for $Y_x=\lceil\sqrt{x^7}\rceil$ and suitable fixed constants. In particular $\log(2+B_0)=O_A(x^4)$.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:paths-entry-rows} to discharge the input of Theorem~\ref{thm:return-dispatch-field-output}. The constants can be chosen in the order in Lemma~\ref{lem:return-dispatch-install}. The independent term fits in $A_0^{\mathrm{len}} x^4$. If the maximum is attained by the term of $c$, the available length difference is
\begin{equation*}
     \ell_{s(v)}-\ell_{s(c)}
                 = A_1^{\mathrm{len}}\Delta_c Y_x.
\end{equation*}
Since $\Delta_c\Ge1$, this absorbs $C_A(1+\Delta_c)Y_x$ with room for the other charges in Lemma~\ref{lem:return-dispatch-install}. To see the total cost, take a chain of complete prescriptions with
\begin{equation*}
    s(v_0)<s(v_1)<\cdots<s(v_j)\Le H_*.
\end{equation*}
The increments along this chain satisfy
\begin{equation*}
    \sum_{i=1}^j(1+s(v_i)-s(v_{i-1}))
          =j+s(v_j)-s(v_0)\Le2H_*.
\end{equation*}
Thus a fixed $A_1^{\mathrm{len}}$ pays for those increments with $H_*Y_x=O_A(x^4)$. A term using the independent estimate inherits no further length. Fix $c_*$ after these constants for the required rank margins.

This argument supplies the field operation on a history with its preceding comparisons already made. Calls to solve the new selected equations and to merge their projections are still the literal algorithm's recursive operations. The row proof has used only their specified \emph{earlier} completed systems. It never calls the field operation to produce a witness for the row calculation itself.
\end{proof}

In particular the term of the field operation that increases the size of the comparison data has logarithmic length allowance $O_A(x^4)$. The last step is to account for its use throughout the algorithm, including recursive calls made while solving a single coefficient problem.
\fi
\space%
\fi

\ifnum\LastChapter>61
\chapter{The running time on graphs}\label{ch:algorithm}
\ifoutline\else
We prove Theorem~\ref{thm:main}. At the end of Chapter~\ref{ch:outer} we needed a comparison on a group with bounded alternating sections. We required the comparison on the actual permutations, including both stabilizers and the restoration of an allowed coset representative. All the ingredients are now available.

The cost of this last comparison depends on the scale $k$ of the original graphs and a parameter $x$. In the exponent of the running time we have room for $O(k^2/x)$. Some of the terms to be included are products of $k$ with powers of the list lengths found in Chapter~\ref{ch:recovery}. We shall choose $x$ so that even these products take a vanishing fraction of the available exponent.

There are two uses of the reduction of Chapter~\ref{ch:links}. We first specify which algorithms supply their terminals. We can then use the reduction on the input from the graphs. At the end we trace the fourth root in the time bound back to the two chains used in the correction of maps.
\fi

\section{The scale of the original graphs}\label{sec:assembly-scale}
\ifoutline\else

The choice is made once for both graphs. In the order of parameter choices of \citet[Appendix~Y.4--5]{HJSub26}, one must leave room for all the earlier data before choosing the relation between $\log k$ and $x$. Here the required lower bound on $\log k$ will be a fixed multiple of $x^4$.

\begin{definition}\label{def:assembly-scale-parameters}
For two graphs with larger order $n\Ge2$, let
\begin{equation*}
    K=\lceil\log(2n+2)\rceil,\quad N=4n,\quad
    K_g=\lceil\log(N+2)\rceil,\quad k=aK_g.
\end{equation*}
Take the fixed integer $\kappa$ and then the sufficiently large fixed integer $a$ of Definition~\ref{def:alternating-ports-scale}. We use $a$ here only for the padding in \eqref{eq:axes-scale}. Fixed coefficients of retained log degrees may be larger. Choose an integer $D_{\mathrm{cut}}\Ge128$ as in Definition~\ref{def:basics-model-cuts} and an integer $C_{\mathrm{test}}>256D_{\mathrm{cut}}$.

For a positive integer $j$ put $x=2^j$ and take
\begin{equation*}
    \rho=x^{-3},\qquad
    \eta=\delta=\tfrac12 x^{-3},\qquad
    \gamma=x^{-1},\qquad
    \alpha=2^{-\lfloor j/2\rfloor}.
\end{equation*}
Keep the same parameters in all invocations. In particular a small orbit does not change the denominator in a cut.

Use a common height bound and list constants as in Definition~\ref{def:return-dispatch-budget} for the retained sizes in the literal calculation. With $C_{\mathrm{out}}$ from \eqref{eq:axes-window}, choose a sufficiently large integer $C_*\Ge C_{\mathrm{out}}$ \emph{after} these constants. Put $J=\lfloor\log K\rfloor$. Use the largest $x=2^j$ with $j\Ge1$ satisfying
\begin{equation*}
    C_* x^4\Le J.
\end{equation*}
If no such $j$ exists or the resulting $x$ lies below a fixed initial threshold, use exhaustive search on the original graphs. Call the remaining orders the \emph{unbounded range}.
\end{definition}

\begin{lemma}\label{lem:assembly-scale-arithmetic}
On the unbounded range we have
\begin{equation*}
    K\Le K_g\Le K+1,\quad C_* x^4\Le \log K < 16 C_*x^4+1,\quad k=\Theta(K),\quad K\Ge 2^{C_{\mathrm{out}} x^4},
    \quad x=\Theta\bigl((\log K)^{1/4}\bigr).
\end{equation*}
All four cutoffs in Table~\ref{tab:cuts} apply. The cutoff for medium groups is below $k^2$ at sufficiently large $x$. The parameters and comparisons in Definition~\ref{def:assembly-scale-parameters} and the decisions at the group order cutoffs admit deterministic integer implementations.
\end{lemma}

\begin{proof}
For the first comparison, $4n+2$ lies between $2n+2$ and twice that number. The test succeeds at $x$ and fails at $2x$, which gives both inequalities for $\log K$. The remaining growth bounds follow, since $C_*$ is at least $C_{\mathrm{out}}$ and the latter exceeds one. The finite branch in the definition thus covers a fixed finite set of graph orders.

By Lemma~\ref{lem:basics-classical-minimum}, $128$ suffices for \eqref{eq:cut-degree}. The definitions give
\begin{equation*}
     \eta\Le\rho\Le\gamma\Le\alpha,\qquad
     1/x\Le\alpha^2\Le 2/x,\qquad
     \delta\Le a\eta.
\end{equation*} Thus the cuts have all their required separations for sufficiently large $x$, including $C_{\mathrm{test}}\alpha^2<1$.

Compute $J$ by bit length. For the speed test compare the integers $C_* x^4$ and $J$. For a positive integer $m$ and a rational cutoff $r/s$, $s>0$, the comparison $\log m\Le r/s$ is $m^s\Le 2^r$ for $r\Ge0$. For $r<0$ the test fails. Our cut numerators and denominators have size polynomial in $x,k$ by value. For example, to compare the degree $m$ of an alternating section with $2^{\eta k}$ it suffices to compare $m^{2x^3}$ with $2^k$. The threshold $Q$ of \eqref{eq:axes-scale} is the least positive integer $h$ with $h^{2x^3}\Ge N$. Find it by binary search in $[1,N]$. The other ceilings there are computed as in Chapter~\ref{ch:axes}. The time for these tests is polynomial in the lengths of the orders and in $k,x$.
\end{proof}
\fi

\section{The order of choice of constants}\label{sec:algorithm-absorption}
\ifoutline\else

Suppose for the moment that a length $b$ has logarithm at most $C_b x^4$. Replacing this length by a fixed power of it changes the coefficient $C_b$. We have to allow for these powers when choosing $C_*$. The following observation will take care of all of them at once.

\begin{lemma}\label{lem:assembly-scale-absorption}
Suppose there are finitely many fixed cost and admission formulas. Let $b\Ge1$ be a common bound with
\begin{equation*}
    \log(2+b)\Le C_b x^4,
\end{equation*}
where $C_b$ is independent of $C_*$. For each formula let $P$ be a fixed polynomial with nonnegative coefficients independent of $C_*$. Put $U_*=2+x+b+\log(2+k)$. Then one can choose $C_*$ so that, simultaneously for all the formulas on the unbounded range,
\begin{equation*}
    P(U_*)\Le k^{1/10},\qquad
    xP(U_*)\log(2+k)=o(k).
\end{equation*}
In particular fixed polynomial admission floors in these quantities and fixed lower bounds on $\log k/x^4$ can be met at once. Costs of log size $P(U_*)k\log(2+k)$ are $o(k^2/x)$.
\end{lemma}

\begin{proof}
Take a fixed polynomial majorant for the finite list, including any powers in the floors. If it has degree $d$, its value is at most
\begin{equation*}
    C\bigl(1+x^d+(2+b)^d+\log^d(2+k)\bigr),
\end{equation*}
for a fixed $C$. Choose $C_*>20(d+1)(1+C_b)$. By Lemma~\ref{lem:assembly-scale-arithmetic},
\begin{equation*}
        (2+b)^d\Le 2^{d C_b x^4}
             \Le K^{d C_b/C_*}\Le K^{1/20}\Le k^{1/20}.
\end{equation*}
The other terms in the parentheses are $o(k^{1/20})$. Increasing the initial threshold gives the first conclusion. For the second use $x\Le\log k$ to get
\begin{equation*}
      \frac{xP(U_*)\log(2+k)}{k}
                  =O\bigl(k^{-9/10}\log^2(2+k)\bigr)=o(1).
\end{equation*}
Take the maximum with the separately required fixed bounds for $\log k/x^4$.

The finite list here concerns the \emph{formulas}, including the exponents in them. The number of objects to which any one of them is applied can grow. That number enters the time estimate in each algorithm.
\end{proof}

To apply the lemma we have to obtain $C_b$ independently of $C_*$. The possible dependence comes from selecting a list at a high field rank. We used the trial floor $\log k\Ge c_*x^4$ in that calculation.

\begin{corollary}\label{cor:assembly-scale-lengths}
At every literal terminal of Definition~\ref{def:core-stars-terminals} the list length $B_0$ and the support, auxiliary and numerical bounds polynomial in $2+x+B_0$ satisfy the hypotheses of Lemma~\ref{lem:assembly-scale-absorption} with common constants.
\end{corollary}

\begin{proof}
First fix the conventions of Definition~\ref{def:alternating-ports-scale} and the cuts of Table~\ref{tab:cuts}. By Theorem~\ref{thm:core-stars-driver} and Definition~\ref{def:core-stars-terminals}, the literal terminals have a fixed retained degree coefficient and compact log-order coefficient $O(\rho^{-4})=O(x^{12})$. This bound is obtained in the reduction before using a terminal algorithm. The bound on the log order is the stated coefficient times $k^2$. The constants for retained alphabets can be chosen for that bound. Inside a literal terminal the path calculation uses $u=\alpha$, so $1+1/u=O(\sqrt x)$. Take a common original height cap $H_*\Le C_H\lceil\sqrt x\rceil$ for these terminals, as allowed by Lemma~\ref{lem:interfaces-paths-cost}. The terminal algorithms may use the same upper cap at different entrances.

With these fixed conventions, Corollary~\ref{cor:paths-entry-operation} and Lemma~\ref{lem:return-dispatch-install} choose the two length constants independently of the subsequent admission constant $c_*$. Thus
\begin{equation*}
    \log(2+B_0)\Le 2+
    A_0^{\mathrm{len}} x^4
          +A_1^{\mathrm{len}} C_H\bigl\lceil\sqrt{x}\bigr\rceil\bigl\lceil\sqrt{x^7}\bigr\rceil
    \Le C_b x^4,
\end{equation*}
with $C_b$ independent of $C_*$. The bounds likewise hold for all smaller installed lengths within the invocation. Use Lemma~\ref{lem:assembly-scale-absorption} with $b$ the maximum of these $B_0$ and take $C_*\Ge\max(c_*,C_{\mathrm{out}})$. Here the constant $c_*$ takes account of the trial floor for all these terminals. This gives the stated estimates for the original $k$ and $x$.
\end{proof}
\fi

\section{The two uses of the reduction}\label{sec:assembly-calls}
\ifoutline\else

In the reduction of Theorem~\ref{thm:core-stars-driver} we begin with the entire group as kernel. Large nonalternating sections can be transferred to a compact action. At the terminal it is the remaining kernel for which we have to provide an algorithm.

Figure~\ref{fig:uses} shows the order in which we obtain these algorithms. Read an arrow from an input to the result using that input. In the generated case the kernel at a terminal is specified by generators and is fine. The result on medium strings is used in solving the general comparison of coefficients. In the literal case we have the additional information of relations recognizing the kernel at the terminal. The algorithm there can use the general comparison of coefficients and the results of the previous chapter.

\begin{figure}[htbp]
  \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
    unit/.style={draw=Ink!55,rounded corners=2pt,align=center,minimum width=3.05cm,
                  minimum height=1.05cm,inner sep=3pt,fill=Ink!2},
    reduction/.style={unit,draw=Accent!90,fill=Accent!6},
    gi dependency/.style={gi arrow,draw=Ink!82}]
  \node[unit] (fine) at (0,0) {Fine\\comparisons};
  \node[unit] (gen) at (3.85,0) {Generated\\terminal};
  \node[reduction] (med) at (7.70,0) {Medium strings\\$u=\gamma$};
  \node[unit] (coeff) at (11.55,0) {General affine\\comparison};
  \node[unit] (field) at (11.55,-3.6) {Field equations\\and support};
  \node[unit] (lit) at (11.55,-1.8) {Literal\\terminal};
  \node[reduction] (cap) at (7.70,-1.8) {Literal strings\\$u=\rho$};
  \node[unit] (exit) at (3.85,-1.8) {Small-cap\\request};
  \node[unit] (graphs) at (0,-1.8) {Graphs};
  \draw[gi dependency] (fine)--(gen);
  \draw[gi dependency] (gen)--(med);
  \draw[gi dependency] (med)--(coeff);
  \draw[gi dependency] (coeff)--(lit);
  \draw[gi dependency] (field)--(lit);
  \draw[gi dependency] (lit)--(cap);
  \draw[gi dependency] (cap)--(exit);
  \draw[gi dependency] (exit)--(graphs);
\end{tikzpicture}

  \caption{The order of the reductions. The boxes labeled by $u$ use Theorem~\ref{thm:core-stars-driver} with different hypotheses on the terminal. Each arrow indicates a dependence. Only the inputs relevant to this order are shown.}
  \label{fig:uses}
\end{figure}

We first convert a terminal in the second use to the literal input of Definition~\ref{def:interfaces-model-entry}. In this conversion $K$ denotes the terminal kernel. We return to the logarithmic scale $K$ of the graphs at the end of the chapter.

\begin{lemma}\label{lem:assembly-calls-terminal}
Each literal terminal of Definition~\ref{def:core-stars-terminals} with fixed entering coefficient $A$ has a literal extension input of bit length $2^{O(k)}$. It has the same solutions and allows conversion of a complete extension answer with compressed generators on $X\sqcup Y$ to the required answer on the original sets in time $2^{O(k)}$.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Original maps.} Use the specified faithful action of $E$ on $X$ and its kernel $K\triangleleft E$ over the supplied faithful compact action $C=E/K$. Use $E\to C\times L$ with $L=1$. The log order of $C$ is $O(\rho^{-4}k^2)$ and $K$ is low at $\rho$. If an allowed cross-map is supplied, pull back the target along it and compare the two strings on the same $E$-set $Y$. If there is no allowed cross-map, compare each string with itself in its own allowed group.

\textup{(2)}\enspace \emph{Decoder relations.} Take disjoint named copies of $X$ and $Y$, with the actual joint action of $E$. Keep all the original defining predicates for $K$ on $X$. Add the graph of each partial decoder, with its actual signature. For example, if the decoder at $y$ uses a tuple $v$ with $K_v\Le K_y$ as in Definition~\ref{def:core-series-state}, its graph is
\begin{equation*}
             R_{v,y}=\{(gv,gy):g\in K\}.
\end{equation*}
For $gv=g'v$ the quotient $(g')^{-1}g$ belongs to $K_v\Le K_y$, and so $gy=g'y$. Enumerate the graph as a tuple orbit. Color the remaining tuples of that signature blank. A partial decoder already given by its graph needs only the same completion by blanks.

Each member of $K$ preserves these predicates. Conversely any sort-preserving permutation satisfying them restricts to some $g\in K$ on $X$. At each $y\in Y$ take a decoder and an input $v$ with output $y$. Its image is forced to have value $g y$ at $g v$ by equivariance. This proves that the full group recognized on $X\sqcup Y$ is the given joint action of $K$. In particular several decoders at $y$ give consistent values. No hypothesis on how $E$ permutes the separate names of decoders is needed. On the transported tuple domains the test of equality of $K$-orbits is $E$-equivariant by Lemma~\ref{lem:basics-kernel-recognition}.

\textup{(3)}\enspace \emph{Size and return.} The arities are bounded by absolute constants including the one extra output per decoder. There are at most $2^{O(k)}$ supplied bits and we need at most one covering decoder per point of $Y$. Tuple powers of $X\sqcup Y$, the additional transported scopes and their orbit tables still use $2^{O(k)}$ bits and work.
After normalization, the logarithm of each total size divided by $k$ is bounded by a constant. There is no preinstalled list of marks at this entrance. Each individual decoder uses a bounded number of operands, regardless of the number of separate decoder graphs. This gives the initial allowance $2^{x^4}$ of Definition~\ref{def:interfaces-model-entry} for sufficiently large $x$.

For the query on the new domain give the points of $X$ one common blank and use the specified string on $Y$. All group maps are supplied on the disjoint union and its action restricts faithfully to $X$. Charge compression of the answer to the extension algorithm as in Chapter~\ref{ch:kernel}. The two lists on $X\sqcup Y$ then have at most $(|X|+|Y|)^2$ generators each. Restrict a successful map and homogeneous generators to their original domains, and restore a pulled-back target using its given identification. This loses no maps since the action on $Y$ was specified, and no new choices on it have been introduced.
\end{proof}

Theorem~\ref{thm:literal-kernel-kernel} now asks for two inputs. We check that both can be supplied at the stages where the algorithm uses them. For an affine comparison the support condition concerns the actual restrictions in that comparison. This is the reason for having included the later measurements in Theorem~\ref{thm:paths-entry-rows}.

\begin{lemma}\label{lem:assembly-calls-oracles}
For the literal inputs of Lemma~\ref{lem:assembly-calls-terminal}, the two inputs of Definition~\ref{def:literal-kernel-extension-oracles} are available with common constants. They use no recursive solution of a new literal extension at the entering scale.
\end{lemma}

\begin{proof}
\textup{(1)}\enspace \emph{Comparison of coefficients.} Theorem~\ref{thm:coefficients-cost-cost} supplies the prescribed-position and the general affine comparisons under their actual hypotheses. Its use of Theorem~\ref{thm:core-stars-driver} is only the generated reduction in Proposition~\ref{thm:coefficients-generated-strings}. At $u=\gamma$ the starting group there is medium. The compact parent, being an image of a subgroup of this medium group, stays medium. Its log order is $O_A(\gamma^{-4} k^2)=O_A(x^4 k^2)$. The remaining kernel is fine. Its terminal solver is Proposition~\ref{thm:coefficients-generated-generated}. That solver uses the fine case of Section~\ref{sec:coefficients-fine}, already proved before the general affine comparison. Its cost with $s=x$ in the reduction allows the $2^{O_A(x^4 k)}$ terminal calls, since $x^5=o(k)$. Thus the coefficient bound includes this use of the generated reduction.

In a literal calculation the actual positions, preimages and linear witnesses are those checked by Lemma~\ref{lem:literal-kernel-admission}. The fine bound over the compact coordinate in the affine calls follows from $\rho\Le\gamma$. The size parameter of Definition~\ref{def:interfaces-contracts-sizes} is bounded by a fixed polynomial in $2+x+B_0$ by Lemma~\ref{lem:literal-kernel-complexity}, leaving the support assertion to the field calculation.

These size estimates count the work of constructing the calls separately from the charge for solving each one. By Corollary~\ref{cor:assembly-scale-lengths} and Lemma~\ref{lem:assembly-scale-absorption} the common floor includes every required power $U^{d_A}$. This supplies the comparisons with the fixed polynomial in their own explicit bit lengths. The summation over calls takes place in Theorem~\ref{thm:literal-kernel-kernel}.

\textup{(2)}\enspace \emph{Field input and support.} For the histories preceding a new selection use Corollary~\ref{cor:paths-entry-operation}. It supplies Definition~\ref{def:literal-field-field-output}, including the common lifts in the actual restrictions on both sides. In particular the ordered direction with prime-to-characteristic ambiguity is included. For a pure translation one uses the entire selected sublist on a single map. The remaining affine direction is $D_+^\perp/d(A_0)$ by Lemma~\ref{lem:interfaces-products-eliminate}. On its dual $D/D_+$ the same lift acts on the submodule $D'/D_+$ and on the quotient $D/D'$.

Thus the asserted support for the direction, including on the required affine restrictions, is precisely the premise of Definition~\ref{def:interfaces-contracts-support}. The affine procedure does not have to find a witness to the row bound. The actual subsets and their annihilators use the operations of Theorem~\ref{thm:return-dispatch-field-output}.

\textup{(3)}\enspace \emph{Induction.} The field input uses the original observations and the systems of \emph{previously completed} comparisons on a history, before the proposed new zeros. When a shorter comparison has returned over one exterior in a longer prefix, its equations are available over that exterior, as required in Definition~\ref{def:return-dispatch-charge}. Solving a selected comparison and merging its answer are steps of the surrounding induction in Lemma~\ref{lem:literal-kernel-termination}. At a given step, the hypotheses about previous comparisons in the admission and field statements are supplied by this induction. The retained and numerical bounds are uniform for the initial segments in that same proof. Thus the preceding use of the call count and sizes does not require any as yet unavailable answers.
\end{proof}
\fi

\section{The comparison at small alternating degree}\label{sec:algorithm-directions}
\ifoutline\else

We can now take the literal use of Theorem~\ref{thm:core-stars-driver}. Its parameter $u=\rho$ allows more transfers than $u=\gamma$ in the generated case. Here we count all the terminal calls, each of which already includes the generated comparisons it uses.

\begin{proposition}\label{prop:assembly-calls-directions}
At the chosen scale every literal entrance in Definition~\ref{def:core-stars-terminals} with fixed retained coefficient $A$ has a complete deterministic solution in time $2^{O_A(k^2/x)}$.
\end{proposition}

\begin{proof}
Use Theorem~\ref{thm:core-stars-driver} in literal mode with $u=\rho$ and precision $s=x$. Its polynomial floor follows from Lemma~\ref{lem:assembly-scale-absorption}. At a terminal use Lemma~\ref{lem:assembly-calls-terminal} followed by Theorem~\ref{thm:literal-kernel-kernel} with Lemma~\ref{lem:assembly-calls-oracles}. The floor $\log k\Ge c_*x^4$ holds by Lemma~\ref{lem:assembly-scale-arithmetic} and the choice in Corollary~\ref{cor:assembly-scale-lengths}. A terminal has cost at most
\begin{equation*}
    T\Le 2^{O_A(k^2/x)}(2^{O_A(k)}+2)^{O(1)}
      =2^{O_A(k^2/x)}.
\end{equation*}
Here we used $k=O(k^2/x)$ and the size bound of Lemma~\ref{lem:assembly-calls-terminal}. Every answer includes both stabilizers and the required original preimages.

The given input length $I$ is at most $2^{Ak}$. The whole reduction therefore takes at most
\begin{equation*}
    (I+2)^{O(1)}+2^{O_A(\rho^{-4}k)} \bigl(T+2^{k^2/x}\bigr)\Le 2^{O_A(k)}+ 2^{O_A(x^{12} k)+O_A(k^2/x)}
    =2^{O_A(k^2/x)}.
\end{equation*}
Indeed the ratio of $x^{12}k$ to $k^2/x$ is $x^{13}/k=o(1)$ by Lemma~\ref{lem:assembly-scale-arithmetic}. This counts the terminal calls additively over the reduction tree. The preimage and merging rules of Proposition~\ref{thm:basics-model-answer} return the claimed complete answer.
\end{proof}

We again write $K=\lceil\log(2n+2)\rceil$ for the original scale. It remains to check the precise form of the request in Chapter~\ref{ch:axes}.

\begin{corollary}\label{cor:assembly-calls-exit}
The operation of Definition~\ref{def:alternating-ports-exits} is available in deterministic time $2^{O(K^2/x)}$.
\end{corollary}

\begin{proof}
Let $X$ be the full presentation and take $E_0=K_0$ equal to its supplied automorphism group. The defining relations have arity at most seven. The unary string is on $Y=X$ with identity decoder. The group is given by generators on the actual set, and both the number of points and the total bit length are at most $2^k$. Its alternating sections have degrees at most
\begin{equation*}
    Q-1<N^\delta\Le 2^{\eta k}.
\end{equation*}
Thus Proposition~\ref{prop:assembly-calls-directions} applies at a fixed degree coefficient. The bound follows from $k=aK_g=O(K)$. The allowed cross-map, when supplied, is restored after comparison. For a domain of size $b\Ge2$, reduce each generating list by retaining only a generator that enlarges the subgroup generated so far, using Proposition~\ref{thm:basics-groups-operations}. Every retained generator at least doubles the order. Thus the number of retained generators is at most
\begin{equation*}
     \log(b!)\Le b\log b\Le b^2.
\end{equation*}
For $b=0,1$ the empty list suffices. This costs at most a fixed polynomial in the running time just obtained, which preserves the stated bound. This produces the required output also when only the self-comparisons succeed.
\end{proof}
\fi

\section{Proof of the graph bound}\label{sec:assembly-theorem}
\ifoutline\else

In the proof of Theorem~\ref{thm:alternating-graph-graph} the input coloring of a pair records equality and adjacency. A solution to that comparison acts directly on the original vertices. In particular we can trace an answer back through all the reductions without a further search for an isomorphism.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $n<2$ both automorphism groups are trivial, and a bijection exists precisely for equal orders. When it exists it is unique and preserves adjacency. For the other orders outside the unbounded range in Definition~\ref{def:assembly-scale-parameters} enumerate all permutations on each vertex set and all bijections between sets of equal size. Use \eqref{eq:adjacency} to test them. Keep the successful self-maps as generators and one successful cross-map if there is one. The cutoff on this range is an absolute constant.

For the unbounded range take $K,N,K_g,k,x$ and the cuts in Definition~\ref{def:assembly-scale-parameters}. By Lemma~\ref{lem:assembly-scale-arithmetic} we have the parameters required in Theorem~\ref{thm:alternating-graph-graph}. Supply each small-cap request there by Corollary~\ref{cor:assembly-calls-exit}. It follows that we obtain both full automorphism groups, the isomorphism decision and a bijection on success in deterministic time $2^{O(K^2/x)}$. For unequal orders the cross is empty. Both homogeneous questions still use the original $K$.

We have $x=\Theta((\log K)^{1/4})$ by Lemma~\ref{lem:assembly-scale-arithmetic}. Consequently
\begin{equation*}
        \frac{K^2}{x}
            =O\biggl(\frac{K^2}{(\log(2+K))^{1/4}}\biggr).
\end{equation*}
Increasing the absolute constant to cover the bounded orders proves \eqref{eq:main}. Finally $K=\Theta(\log n)$ and $\log K=\Theta(\log\log n)$ as $n$ tends to infinity. This gives the stated exponent of $n$.
\end{proof}
\fi

\section{The exponent}\label{sec:algorithm-gain}
\ifoutline\else

We finish the calculation begun in Table~\ref{tab:fourth-root}. Keep the relative grades at an address and consider what happens to the calculation of Chapter~\ref{ch:radii} if we vary the set of immediate overgroups used for the corrections.

In \eqref{eq:congruences-height} the number of steps down the chart is bounded using its full rank $R$. The other rank parameter there is the length of an interval containing all the parents used at one node. Write $t'$ for the chosen length. With $j$ now denoting component height, the bound for the number $c$ of successive abelian quotients of maps has the form
\begin{equation*}
       O_A\Bigl((R+1)\bigl((t'+1)z+\log(2+R+j)\bigr)\Bigr),
       \qquad z=\log(2q).
\end{equation*}
Indeed the extra depth term of \eqref{eq:chains-cutoff} is absorbed in this expression by the rank padding. We can take $R=O_A(x/\sqrt z)$, $j=O_A(\sqrt x)$ and $z=O_A(x)$.

If we use every parent, $t'=R$ suffices. This gives $c=O_A(x^2)$. The address and pointer chains of Lemma~\ref{lem:paths-differences-chains} let us instead use $t'=O_A(\sqrt{x/z})$ by Lemma~\ref{lem:paths-differences-step}. To obtain this bound we needed the relative rank estimate of Lemma~\ref{lem:chart-intervals-meet}. It gives one common lower node for the entries of each test. Lemma~\ref{lem:chart-correction-inheritance} then retains the prescribed readings even on a branch that starts with an old map. This yields $c=O_A(x^{3/2})$ by Lemma~\ref{lem:paths-differences-correction}.

By Lemma~\ref{lem:paths-model-increment} and Lemma~\ref{lem:paths-schedule-separation} the number of grades per block is $O_A(\sqrt x)$. At a grade the number of factors in the calculation of Lemma~\ref{lem:paths-rates-block} is at most
\begin{equation*}
            (1+m)+(c+m),\qquad m=O_A(\sqrt x).
\end{equation*}
Here $m$ bounds the moving count. The map quotients together use $c+m$ because the two continuations either prescribe a whole quotient or decrease the moving count on the same set of positions. The logarithm of each factor is $O_A(x^{3/2})$. Thus the bounds for the logarithm of the multiplier for one block in these two calculations are, respectively,
\begin{equation*}
   O_A(\sqrt x\,x^2 x^{3/2})=O_A(x^4),\qquad
   O_A(\sqrt x\,x^{3/2}x^{3/2})=O_A(x^{7/2}).
\end{equation*}

For either calculation Lemma~\ref{lem:literal-physical-depth} puts the entry for a word of height difference $\Delta$ within $O_A(1+\Delta)$ blocks. Only those blocks contribute to its multiplier by Lemma~\ref{lem:paths-rates-depth}. On a chain of such words the sum of the positive height differences is at most $H_*=O_A(\sqrt x)$. The term at the end of the chain, independent of all earlier lengths, passes through at most $O_A(\sqrt x)$ further blocks. The widths of the ordered directions enter by a maximum, as in Lemma~\ref{lem:return-dispatch-install}.

Consequently using the full intervals in this estimate would give a logarithmic length allowance $O_A(x^{9/2})$. For that calculation one would use a base log allowance of order $x^{9/2}$ in \eqref{eq:earlier-lengths}, with increment of order $x^4$ per unit of height. Taking the largest power of two $x$ with $C_*^2x^9\Le J^2$ would then give $x\asymp(\log K)^{2/9}$. Using the short intervals gives $O_A(x^4)$ by Theorem~\ref{thm:paths-entry-rows} and Corollary~\ref{cor:paths-entry-operation}. This is the allowance that permits the fourth root in \eqref{eq:main}.
\fi
\space%
\fi

\ifnum\LastChapter>61
  \clearpage
  \appendix
  \ifoutline\else\addtocontents{toc}{\protect\NextContentsPage}\fi
  \phantomsection
  \addcontentsline{toc}{part}{Appendices and end matter}
  \ifoutline\OutlineHeading{Supplement}{Appendices and end matter}\fi
\chapter{Two calculations of the rank}\label{app:ranks}
\ifoutline\else
The rank of a node $D$ is the sum of the dimensions of its two scalar fixed spaces and the number of moving copies in the relative grades from $P$ to $P_D=P\cap D$. We give a family in which both counts can be read from one pair of subspaces. In this family a new condition on a moving copy can force an ordinary fixed vector. It is possible to compute the join and the greatest common descendant directly, without the rank inequality of Chapter~\ref{ch:chains}. The computation works also in characteristic two.

We then give an example with a nonabelian kernel. Two nodes of rank one have a greatest common descendant of rank two, but their intersection has a nontrivial abelian quotient. This is the example promised in Section~\ref{sec:chains-meet}.

Use $F=\F_q$ of characteristic $p$, an $F$-space $V$ of dimension $n$, and $S=\SL(V)$. Throughout this appendix take a rank cap $R\Ge2$ and $n\Ge100(R+1)+100$, as in Definition~\ref{def:chart-nodes-node}. All vector space dimensions in the appendix are over $F$.
\fi

\section{Affine conditions on two spaces}\label{sec:appendix-affine}
\ifoutline\else

Put $V^+=V$ and $V^-=V^\vee$. Write $\epsilon$ for either sign and $-\epsilon$ for the other. An element $g$ of $S$ has actions $g^+=g$ and $g^-=(g^{-1})^{\mathsf t}$. Take two finite-dimensional spaces $C^+,C^-$ with trivial $S$-action. Form the group
\begin{equation*}
    P=\bigoplus_{\epsilon=\pm}\Hom_F(C^\epsilon,V^\epsilon),
       \qquad G=P\rtimes S.
\end{equation*}
For $A=(A^+,A^-)\in P$ the action on $V^\epsilon\oplus C^\epsilon$ is
\begin{equation}\label{eq:ranks-action}
        (A,g)(v,c)=(g^\epsilon v+A^\epsilon c,c).
\end{equation}
For a basis vector $e_j$ of $C^\epsilon$ the kernel acts on the slice $c=e_j$ by translation by the freely chosen column $A^\epsilon e_j$. The group $P$ is elementary abelian. The scalar acts on each column by its natural or dual action, and $G$ is perfect since $S$ is perfect and $[S,P]=P$.

A pair of subspaces $W^\epsilon\Le V^\epsilon\oplus C^\epsilon$ will be denoted by $W$. Identify $V^\epsilon$ with the first summand and put
\begin{equation*}
    d(W)=\sum_{\epsilon=\pm}\dim W^\epsilon,\qquad
    U^\epsilon=W^\epsilon\cap V^\epsilon,\qquad
    B^\epsilon=\operatorname{pr}_{C^\epsilon} W^\epsilon.
\end{equation*}
We assume $d(W)\Le R$. Choose linear maps $X^\epsilon:C^\epsilon\to V^\epsilon$ such that
\begin{equation}\label{eq:ranks-graph}
     W^\epsilon=\{(X^\epsilon c+u,c):c\in B^\epsilon,\ u\in U^\epsilon\}.
\end{equation}
Indeed, lift a basis of $B^\epsilon$ to $W^\epsilon$, take the first coordinates of the lifts, and extend linearly to $C^\epsilon$. Let $G_{(W)}$ fix every vector of both $W^\epsilon$, and put
\begin{equation*}
   D(W)=G_{(W)}^\infty,\qquad
   T=T(U^+,U^-),\qquad Z^\epsilon=(U^{-\epsilon})^\perp\Le V^\epsilon.
\end{equation*}
The perpendicular space is for the evaluation pairing. By \eqref{eq:ranks-action} and \eqref{eq:ranks-graph} the conditions defining $G_{(W)}$ are
\begin{equation*}
    g\in T,\qquad
    A^\epsilon|_{B^\epsilon}
          =(1-g^\epsilon)X^\epsilon|_{B^\epsilon}
          \quad(\epsilon=\pm).
\end{equation*}
Here $T$ is the pointwise stabilizer of the two ordinary spaces. We examine passage to the terminal.

\begin{lemma}\label{lem:ranks-differences}
The group $T$ is perfect. In either sign the additive subgroup generated by the differences $g^\epsilon v-v$ for $g\in T$ and $v\in V^\epsilon$ is $Z^\epsilon$. Restricting $v$ to $Z^\epsilon$ gives the same subgroup. For any $w\in Z^\epsilon\setminus U^\epsilon$ the additive span of its $T$-orbit is $Z^\epsilon$.
\end{lemma}

\begin{proof}
In a given sign write $U=U^\epsilon$ and $Z=Z^\epsilon$. By Lemma~\ref{lem:chart-frames-structure} the roots $1+z\lambda$ with $z\in Z$ and $\lambda(U+Fz)=0$ generate $T$ in this sign. Choose $v\in Z\cap\ker\lambda$ outside $U+Fz$ and a form $\mu$ vanishing on $U+Fz$ with $\mu(v)=1$. We have room since $\dim Z-\dim U\Ge n-R$. The two allowed roots have commutator
\begin{equation*}
       [1+z\mu,1+v\lambda]=1+z\lambda.
\end{equation*} This proves perfection.

All differences lie in $Z$ because $T$ fixes the prescribed opposite space. Given $z\in Z$, choose $v\in Z$ outside $U+Fz$ and a form $\lambda$ vanishing on $U+Fz$ with $\lambda(v)=1$. Then $(1+z\lambda)v-v=z$. This already uses $v$ in $Z$.

Fix now $w\in Z\setminus U$. We can take $v=w$ in the preceding construction whenever $w\notin U+Fz$. Otherwise choose $y\in Z$ independent of $w$ modulo $U$. For $y$ and $z-y$ the construction with $v=w$ works, and we add the two differences. This proves the assertion about the additive span, including for a nonprime field.
\end{proof}

\begin{proposition}\label{prop:ranks-terminal}
The group $D(W)$ consists exactly of the maps with $g\in T$ and
\begin{equation}\label{eq:ranks-terminal}
    A^\epsilon=(1-g^\epsilon)X^\epsilon+Y^\epsilon,\qquad
      Y^\epsilon\in\Hom_F(C^\epsilon/B^\epsilon,Z^\epsilon)
      \quad(\epsilon=\pm).
\end{equation}
We view each $Y^\epsilon$ as a map on $C^\epsilon$ vanishing on $B^\epsilon$. The group is a node with
\begin{equation}\label{eq:ranks-sum}
   s(D(W))=\sum_\epsilon\dim U^\epsilon,\qquad
   u(D(W))=\sum_\epsilon\dim B^\epsilon,\qquad
   r(D(W))=d(W).
\end{equation}
The fixed spaces of this group on the two spaces in \eqref{eq:ranks-action} are precisely $W^\epsilon$.
\end{proposition}

\begin{proof}
Conjugation by the translation $(X,1)$ carries the problem with both $X^\epsilon$ zero to the given problem. First take them zero. Then $G_{(W)}$ is the semidirect product of all maps on the two quotients $C^\epsilon/B^\epsilon$ into $V^\epsilon$ with $T$. By Lemma~\ref{lem:ranks-differences}, the first commutator subgroup has scalar $T$ and translation spaces with images in $Z^\epsilon$. Indeed we may take differences separately on each column. Taking a second commutator leaves the group unchanged, by the same lemma on $Z^\epsilon$. Conjugating back gives \eqref{eq:ranks-terminal}.

The fixed spaces on the scalar are $U^\epsilon$ by Lemma~\ref{lem:chart-frames-structure}. On a full middle with space $V_0$, write $V^\epsilon=V_0^\epsilon\oplus V_1^\epsilon$ with $V_1^\epsilon$ fixed by the middle. The subspace $Z^\epsilon$ contains $V_0^\epsilon$. To see the relative grades, choose a basis of $C^\epsilon$ starting with a basis of $B^\epsilon$. In $P/P_{D(W)}$ a column in the initial part gives the entire $V^\epsilon$. Each other column gives only $V^\epsilon/Z^\epsilon$, which is fixed on the middle. Thus the grade is thin, with one copy of $V_0^\epsilon$ for each basis vector of $B^\epsilon$. These are all the moving copies since the characteristic series of $P$ has one step when $P\ne1$. This proves \eqref{eq:ranks-sum}, also when $P=1$.

Finally, if $c\notin B^\epsilon$, choose a map $Y^\epsilon$ nonzero at $c$. There is room for a nonzero image in $Z^\epsilon$, so no $(v,c)$ is fixed. If $c\in B^\epsilon$, fixation is precisely that $v-X^\epsilon c$ is fixed by $T$. This is equivalent to $v-X^\epsilon c\in U^\epsilon$, as required.
\end{proof}

For example, let $C^+=F$, $C^-=0$, and impose the two point conditions $(a,1),(b,1)$ on the positive side. For $a\ne b$ the common constraints have $B^+=F$ and $U^+=F(a-b)$. Thus they use one moving copy and one ordinary dimension. For $a=b$ only the moving copy is used.

One can also see the effect of taking the terminal before computing the rank. Keep $C^+=F$ and take $W^+=0$ and $W^-=F\lambda$ for a nonzero $\lambda\in V^\vee$. All positive translations preserve this requirement. Only the translations in $\ker\lambda$ survive in $D(W)$. The missing quotient is fixed on the middle. There is one ordinary dimension and no moving contribution to the rank.
\fi

\section{The sum and intersection of the conditions}\label{sec:appendix-join}
\ifoutline\else

For two pairs $W_1,W_2$ put $W_\Sigma=W_1+W_2$ and $W_*=W_1\cap W_2$, using both operations separately in the two signs. Assume $d(W_\Sigma)\Le R$. Attach subscripts $1,2,\Sigma,*$ to the groups and spaces just defined.

In one sign put $B=B_1^\epsilon\cap B_2^\epsilon$ and $U=U_1^\epsilon+U_2^\epsilon$. The possible disagreements on the common input are measured by
\begin{equation}\label{eq:ranks-disagreement}
    \Phi:B\longrightarrow V^\epsilon/U,\qquad
    \Phi(c)=(X_1^\epsilon-X_2^\epsilon)c+U.
\end{equation}
This map is independent of the choices of lifts. The two conditions over $c$ have a common value exactly when their prescribed cosets intersect. In the sum a vector with last coordinate zero uses final coordinates $c,-c$ in the two summands. It follows that
\begin{equation}\label{eq:ranks-exchange}
     B_*^\epsilon=\ker\Phi,\qquad
     U_\Sigma^\epsilon/U=\im\Phi.
\end{equation}
Thus each independent disagreement adds an ordinary dimension to the sum and removes one column from the common input space of the intersection.

\begin{proposition}\label{prop:ranks-lattice}
The two nodes $D_i=D(W_i)$ satisfy
\begin{equation*}
       D_1\wedge D_2=D(W_\Sigma),\qquad
       D_1\vee D_2=\langle D_1,D_2\rangle=D(W_*).
\end{equation*}
In particular
\begin{equation*}
       r(D_1\wedge D_2)+r(D_1\vee D_2)=r(D_1)+r(D_2).
\end{equation*}
\end{proposition}

\begin{proof}
Every perfect subgroup fixing both $W_i$ pointwise lies in $D(W_\Sigma)$. This terminal lies in each $D_i$ by Lemma~\ref{lem:chart-frames-restriction} and is a node by Proposition~\ref{prop:ranks-terminal}, proving the meet assertion.

The group $J=\langle D_1,D_2\rangle$ fixes $W_*$ pointwise. It is perfect since its commutator subgroup contains each $D_i$. Thus $J\Le D(W_*)$. Its scalar image is $T_*$ by Lemma~\ref{lem:chart-frames-join}, since $U_*^\epsilon=U_1^\epsilon\cap U_2^\epsilon$ in each sign. It remains to obtain the whole kernel in \eqref{eq:ranks-terminal} for $W_*$. Work in the sign of \eqref{eq:ranks-disagreement}. We construct translations supported on that sign alone.

\textup{(1)}\enspace \emph{Maps killing $B$.} For $i=1,2$ choose $w\in Z_i^\epsilon\setminus U_*^\epsilon$. This is possible since $\dim Z_i^\epsilon\Ge n-R$ and $\dim U_*^\epsilon\Le R$. For every functional $\varphi$ annihilating $B_i^\epsilon$, the translation $w\varphi$ belongs to $D_i$. Conjugation by lifts in $J$ gives the orbit of $w$ under $T_*$ as directions for this same functional. By Lemma~\ref{lem:ranks-differences}, their additive span is $Z_*^\epsilon$. Adding the two spaces of functionals gives
\begin{equation*}
       (B_1^\epsilon)^\perp+(B_2^\epsilon)^\perp=B^\perp.
\end{equation*}
We have thus obtained all translations from $C^\epsilon/B$ to $Z_*^\epsilon$.

\textup{(2)}\enspace \emph{Maps on $B$.} Let $\varphi\in B^\vee$ vanish on $B_*^\epsilon$. By \eqref{eq:ranks-exchange} it factors through $\Phi$. Extend the resulting functional on $\im\Phi$ to the whole quotient. This gives a form $\lambda$ on $V^\epsilon$ with
\begin{equation*}
        \lambda(U)=0,\qquad
        \lambda(X_1^\epsilon-X_2^\epsilon)|_B=\varphi.
\end{equation*}
We need only treat $\varphi\ne0$. In $Z_1^\epsilon\cap Z_2^\epsilon\cap\ker\lambda$ choose $w,u$ independent modulo $U$. The space has codimension at most $2R+1$, and $\dim U\Le R$.

Take $g\in T_1\cap T_2$ acting by $1+w\lambda$ on this sign. Its opposite action is $1-\lambda w$, using the natural identification with the double dual. For $i=1,2$ take $a_i\in D_i$ over $g$ using $Y=0$ in \eqref{eq:ranks-terminal}. Then $a_1a_2^{-1}$ is a translation $A$ in $J$ with
\begin{equation*}
   A^\epsilon=-w\lambda(X_1^\epsilon-X_2^\epsilon),\qquad
   A^{-\epsilon}=\lambda w(X_1^{-\epsilon}-X_2^{-\epsilon}).
\end{equation*}
Its opposite component can be nonzero. We remove it by a second root.

Choose $\mu$ vanishing on $U+Fu$ with $\mu(w)=1$. Take a lift in $J$ of the scalar acting by $1+u\mu$ in our sign. This scalar belongs to $T_1\cap T_2$. In the opposite sign $1-\mu u$ fixes $\lambda$, since $\lambda(u)=0$. Subtract $A$ from its conjugate by this lift. The result is zero in the opposite sign, and in our sign it is
\begin{equation*}
          -u\lambda(X_1^\epsilon-X_2^\epsilon).
\end{equation*}
On $B$ this is $-u\varphi$. The vector $u$ belongs to $Z_*^\epsilon$ and lies outside $U_*^\epsilon$. Conjugating under lifts of $T_*$ and adding again gives all maps on $B$ into $Z_*^\epsilon$ killing $B_*^\epsilon$, as restrictions of translations in $J$ on our sign alone.

Together with step (1) this gives $\Hom_F(C^\epsilon/B_*^\epsilon,Z_*^\epsilon)$ on either sign separately. Hence $J$ has the full translation kernel and the full scalar of $D(W_*)$. This proves equality. The rank identity now follows from \eqref{eq:ranks-sum} and the dimension formula on each sign.
\end{proof}

The second root removes the opposite component by fixing its entire image. The calculation does not require projecting onto a sign by dividing by two.
\fi

\section{An intersection which is not perfect}\label{sec:appendix-intersection}
\ifoutline\else

We use the group of triples in Section~\ref{sec:normalizers-lower-kernel}, with one extra copy of $V$. As a set take
\begin{equation*}
    P=V\times V^\vee\times F\times V.
\end{equation*}
Give $P$ the multiplication
\begin{equation*}
   (x,\lambda,z,y)(x',\lambda',z',y')
      =(x+x',\lambda+\lambda',z+z'+\lambda(x'),y+y').
\end{equation*}
Let $G=P\rtimes S$ using the natural action on $x,y$, the dual action on $\lambda$ and the trivial action on $z$. The pairing in the product is invariant. Write $Z$ for the additive group of the third coordinate. The commutator has only a third coordinate, given by
\begin{equation*}
           \lambda(x')-\lambda'(x).
\end{equation*}
These values fill $F$. Since $P/Z$ and $Z$ are elementary abelian, the characteristic series of Definition~\ref{def:chart-orbits-grades} is $P,Z,1$. In characteristic two a square can be nonidentity, but it is still in $Z$.

For $i=0,1$ let $D_i$ be the subgroup of $G$ given by $y=ix$. Both groups contain $S$. In each of them the kernel commutators still generate $Z$, and modulo $Z$ the kernel consists of one natural and one dual copy. Taking differences with elements of $S$ generates both copies, so each $D_i$ is perfect. For its relative grades in $G$ the only loss is the natural copy given by $y-ix$. Thus $s(D_i)=0$, $u(D_i)=1$, and both groups have rank one.

Their intersection imposes $x=y=0$. In this subgroup the mixed term in the group law vanishes, leaving the direct product
\begin{equation*}
   D_0\cap D_1=Z\times (V^\vee\rtimes S).
\end{equation*}
The projection to $Z$ is a nonzero abelian quotient. The other factor is perfect, again by taking differences. The terminal of the intersection is therefore
\begin{equation*}
       D=\{(0,\lambda,0,0):\lambda\in V^\vee\}\rtimes S.
\end{equation*}
For the relative grades of $D$ we lose the two natural copies $x,y$ in the first grade and the static group $Z$ in the second. Consequently $r(D)=2$ and $D$ is a node. Every common descendant is perfect and lies in this same terminal, so $D=D_0\wedge D_1$.

The two subgroups generate $G$. For each $v\in V$ the elements $(-v,0,0,0)\in D_0$ and $(v,0,0,v)\in D_1$ have product $(0,0,0,v)$, giving the entire extra copy. The remaining coordinates and $S$ are already in $D_0$. Thus $G$ is perfect as well and $r(G)=0$. In Figure~\ref{fig:rank-terminal} the two rank-one nodes account for both moving copies lost on reaching $D$. The static group removed at the last step contributes zero to the rank.

\begin{figure}[htbp]
  \centering
\begin{tikzpicture}[gi label,x=1cm,y=1cm,
     rnode/.style={draw=Accent!70,rounded corners=2pt,fill=Accent!5,
                 minimum height=.70cm,minimum width=2.5cm,inner sep=3pt},
     inc/.style={draw=Ink!72,line width=.6pt}]
  \node[rnode] (G) at (0,0) {$G$};
  \node[rnode] (A) at (-2.70,-1.36) {$D_0\quad y=0$};
  \node[rnode] (B) at (2.70,-1.36) {$D_1\quad y=x$};
  \node (I) at (0,-2.72) {$Z\times D$};
  \node[rnode] (D) at (0,-4.08) {$D$};
  \draw[inc] (G)--(A)--(I)--(B)--(G);
  \draw[inc,densely dashed] (I)--(D);
  \node[right] at (4.7,0) {rank $0$};
  \node[right] at (4.7,-1.36) {rank $1$};
  \node[right] at (4.7,-4.08) {rank $2$};
\end{tikzpicture}

  \caption{The ordinary intersection and the greatest common descendant. The dashed segment removes a central direct factor. Boxes indicate nodes in the diagram.}
  \label{fig:rank-terminal}
\end{figure}
\fi

\chapter{External theorems}\label{app:external}
\ifoutline\else
A bound of the form $2^{O(\log^2 m)}$ is useful early in the proof. The value of $m$ matters. In one application the permutation group acts on $q$ letters, but the strings to be compared are indexed by tuples of letters. In a second application the group acts on a list of vector spaces. Even the orbit of a single vector in one of the spaces may be too large for the same estimate.

We give the inputs to these comparisons and to the arguments on simple groups and their modules. We use the classification of the finite simple groups through the results cited below. As throughout the paper, an algorithm on a quotient is given the permutation cover and a description of the denominator. Constructing a new action and recovering the answer on the old one are included in the work of making the comparison.
\fi

\section{Binary strings and tuple colors}\label{sec:external-strings}
\ifoutline\else

Let a group on $m$ points be given by generating permutations. For two binary strings on these points we use a deterministic algorithm returning the transporter, with generators of the source stabilizer and one representative when the transporter is nonempty. With $U$ the bit length of the input, the time allowed is
\begin{equation*}
     2^{O(\log^2(m+2))} U^{O(1)}.
\end{equation*}
This is \citet[Proposition~4.15, with $\nu=2$]{YeChuLin}, from the earlier paper of \citet[version~2, Proposition~7.2]{HJ26}. A stabilizer given on the target side can be conjugated back by the representative. Separate self-comparisons give both stabilizers even on failure.

In Lemma~\ref{lem:basics-mixed-giant} the group is alternating on $q$ letters. Let $b$ be the number of ordered tuples used. The arity $\kappa$ is fixed. An alphabet of size $2b$ suffices on the union of the two lists of tuples. Give each color one code, using the same code on both sides. The bit positions are fixed by the action. Thus
\begin{equation*}
    b\Le q^\kappa,\qquad m=b\lceil\log(2b)\rceil,\qquad
    \log(m+2)=O(\log(q+2)).
\end{equation*}
Each letter occurs in some tuple, so the action is faithful. The output can be read on the letters and lifted through the quotient on which the comparison was made. The use of a common code also gives the full color stabilizer. If the colors were numbered afresh on each side, even the existence of a match could change.

This application uses neither the intersection algorithm in Chapter~12 of \citet{YeChuLin} nor the degree bound deduced from it. In particular the square-root subdivision in that chapter does not determine a parameter here. In Chapter~\ref{ch:products}, where one natural vector space can already have $2^k$ elements, applying the displayed cost to that many points would allow an exponent of order $k^2$. Section~\ref{sec:external-lists} describes the different estimates used there.
\fi

\section{Permutation sections and matrix actions}\label{sec:external-permutations}
\ifoutline\else

\subsection*{The permutation cover}

Proposition~\ref{thm:basics-groups-operations} uses the following polynomial algorithms, with the degree $b$ of the cover included in the input size.
\begin{itemize}[leftmargin=1.8em]
\item \leavevmode\phantomsection\label{loc:external-membership}For orders, constructive membership, presentations, blocks and maps of permutation sections we use \citet[Lemmas~3.1, 3.3 and~3.4]{YeChuLin}. To evaluate on a new domain we retain straight-line programs in the original generators. In a homomorphism onto a section the graph on the two covers includes all lifts of every image.
\item \leavevmode\phantomsection\label{loc:external-chief}For normal sections, composition and chief series, the solvable radical and the algorithms at a prime we use \citet[Proposition~4.17]{YeChuLin}. In computing $A\cap B$ by the kernel of the quotient map on $A$ we require $A$ to normalize $B$. The normalizer used in Lemma~\ref{lem:basics-groups-supplement} is that of a Sylow subgroup of a normal subgroup.
\item \leavevmode\phantomsection\label{loc:external-sylow}For a nonabelian simple section we use \citet[P10(iii) and P12]{KL90} for a faithful action on at most $b$ points and for the abstract type. A Sylow subgroup in a section lifts to a Sylow subgroup of the whole numerator by taking a Sylow subgroup in its preimage. Hence the conjugacy algorithm of \citet[Corollary~3.5]{Kantor85} on the numerator suffices for conjugacy in the section.
\end{itemize}

\subsection*{The image of a matrix action}

\leavevmode\phantomsection\label{loc:external-kernel}For a homomorphism to a matrix group we use two algorithms under different hypotheses. In Proposition~\ref{thm:basics-groups-operations} we take the kernel of the homomorphism on the cover, by \citet[Lemma~3.16, Problem~16]{LM11}. For matrices over $\F_{p^f}$ the dependence on $f$ and $\log p$ is polynomial, and the image may be arbitrary. The kernel contains the denominator.

\leavevmode\phantomsection\label{loc:external-solvable}In Lemma~\ref{lem:basics-groups-affine} we need membership and vector stabilizers in the image. Here the linear image is solvable. Adding the translations in homogeneous coordinates preserves solvability, as does the interchange of two copies used to find an element of the transporter. The algorithms of \citet[Theorem~3.2(2), (5) and Section~6.2]{Luks92} allow polynomial dependence on the largest prime divisor of the group order other than the characteristic. The order of one homogeneous image divides $b!$. Two copies have the same prime divisors as one, and the interchange can add only the prime two. Thus the primes to be allowed for are at most $\max\{2,b\}$. We use membership to choose lifts and the first algorithm to recover the kernel.

\subsection*{Modules over finite fields}

For a list of matrices over a finite field we use module composition series and isomorphism, the commuting field of a simple module and the isotypic decomposition of a semisimple module. Here we include the characteristic $p$ by value. The results we need, including field construction and the structure of the semisimple quotient of a finite algebra, are \citet[Lemmas~5.2, 5.3 and~5.10 and Propositions~5.13, 5.15 and~5.16]{YeChuLin}. Elementary abelian sections with specified action matrices are obtained by their Lemma~3.4 and Proposition~4.17.

For example, in Chapter~\ref{ch:quotients} the action algebra of a simple module is a full matrix algebra over its commuting field. Its center may split on extending the ground field. In Chapter~\ref{ch:weights} we apply semisimplicity separately to grades annihilated by the radical. Neither requires absolute irreducibility of the original representation.
\fi

\section{Simple groups and primitive actions}\label{sec:external-simple}
\ifoutline\else

\subsection*{Replacing a simple action}

Let $\mu(S)$ be the least proper subgroup index of a nonabelian simple group $S$. Lemma~\ref{lem:basics-classical-outer} uses the bounds
\begin{equation*}
     |\Out(S)|\Le 3\log\mu(S),\qquad
     \Out(S)^{[4]}=1.
\end{equation*}
The superscript uses the derived series of Definition~\ref{def:basics-model-sections}. For these facts and the automorphisms of the alternating groups of degree at least seven we use \citet[Lemmas~4.7 and~4.20]{YeChuLin}. For a transitive group of degree $\ell$ mapping onto $\prod_i S_i$ we use their Lemma~7.13 in the form
\begin{equation*}
                         \prod_i\mu(S_i)\Le\ell^2.
\end{equation*}
Here the product is a simultaneous quotient. To treat an intransitive action, Lemma~\ref{lem:core-series-packing} assigns each factor to an orbit on which that quotient can be read.

On a faithful action of degree at most $b$, the replacement step of \citet[Theorems~9.1--9.3 and Convention~9.4]{Kantor85} is used when $|S|>b^{128}$. This is above the required eighth power of the degree. Lemma~\ref{lem:basics-classical-replacement} obtains the natural alternating action or a classical action with fewer than $b^2$ vectors, with conversions on the given generators. For the elementary bounds in these models, including the hyperbolic subgroups, we use \citet[Definition~5.5 and Lemma~5.6]{YeChuLin}. The matrix field has order $q^2$ in unitary type when the form parameter is $q$.

\subsection*{Covers, outer classes and bases}

For the perfect central covers in Lemma~\ref{lem:basics-cycles-covers} we use the universal groups and center orders in \citet[Lemma~6.3]{GKKL07}. The dimensions here exceed eight. In the orthogonal case in odd characteristic we also check the restriction of the spin involution in the proof of that lemma in Chapter~\ref{ch:classical}.

\leavevmode\phantomsection\label{loc:external-classical}For automorphisms in Lemma~\ref{lem:core-charts-supplement} we use \citet[Section~2.1]{KL90classical}. In the dimensions used there the semilinear similarities, with inverse transpose added in linear type, supply all the automorphisms. The exceptional graph automorphisms in symplectic dimension four and orthogonal dimension eight need no representatives. The algorithm constructs a subgroup of order at most $q^{12}$ meeting every required inner coset.

To recognize this subgroup on an orbit of subgroups we use the fixed-point ratio estimate of Liebeck and Saxl in \citet[Theorem~2.3]{GK00}. Lemma~\ref{lem:interfaces-records-bases} passes to a faithful primitive action of an almost simple group and uses the bound $4/(3q)$ there. We exclude the alternating socles, the two-dimensional linear groups and $\PSp_4(3)$ in that lemma. The estimate supplies an existence proof for a base of length at most $21$. Searching for such a tuple and computing the orbit colors on tuples of length $22$ are deterministic.

\subsection*{Primitive groups and tuple orbits}

We use the numbering of version~3 of \citet{GNS23}. Lemma~2.2 there bounds the order of a permutation group with no alternating composition factor of degree greater than $d$, for $d\Ge6$. Our bound on sections implies this condition. The affine base bounds of their Theorem~3.2 are used on a primitive affine group with linearly primitive stabilizer. Their Lemma~3.7 supplies the alternative of an action on subsets in the almost simple case with alternating socle. Section~\ref{sec:width-structure} checks the bounds for the sections that occur in these applications, including the groups on individual summands of an imprimitive linear action.

The closure theorem of \citet{PS92} gives the same socle for a primitive group and its six-closure. In Lemma~\ref{lem:basics-primitive-closure} we use equality of orbits on ordered tuples, including repetitions. In Lemma~\ref{lem:basics-residual-transfer} the points on which we need six-tuples are themselves represented by triples. Hence we use ordered $18$-tuples.

\subsection*{Components in the defining characteristic}

The linear group in Lemma~\ref{lem:basics-linear-components} is first divided by its normal $p$-core and represented faithfully on the sum of its simple layers over $\F_p$. For dimension $d\Ge71$ we apply \citet[Theorem~A]{Collins07} over the algebraic closure. The components of Lie type in characteristic $p$, together with an abelian normal subgroup, give index at most $(d+2)!$. The abelian normal subgroup is of order prime to $p$. Its order is bounded by $p^d$ by counting the elements of its matrix span over the original field.

For a faithful completely reducible action of the resulting central product over $\F_p$, with component quotients $S_i$, we use the first assertion of \citet[Lemma~22.2]{YeChuLin},
\begin{equation*}
           \sum_i\sqrt{\log |S_i|}\Le d\sqrt{\log p}.
\end{equation*}
The restriction to the central product is completely reducible by normality. The other estimate in Lemma~\ref{lem:basics-linear-components}, involving the sum of the logarithms of the least indices, uses the two projections of Lemma~\ref{lem:two-projections}.
\fi

\section{Comparisons on a list of matrix groups}\label{sec:external-lists}
\ifoutline\else

The input of Definition~\ref{def:coefficients-products-labels} gives the individual lists. A subgroup of their product with a solvable permutation group acts projectively on a vector space. We seek all labels carrying one cyclic space for a commuting algebra to another. The fields of the lists and the space may differ, but they have a single characteristic $p$. Transposition and inversion put this question in the convention of \citet[Definition~19.1]{YeChuLin}. The numbers in the rest of this section referring to Chapters~18--22 are those of that paper.

Consider two positions on $\F_2^a$ with $a\Ge2$, one with the general linear group and one with the group generated by a single transvection. Specifying a vector costs $a$ bits at either position. The first list has logarithmic size $\Theta(a^2)$ and the second has two entries. We use the following bounds separately in the proof of Lemma~\ref{lem:coefficients-products-maximum}.

\subsection*{Deleting positions}

Definitions~18.1--2 and~20.1 specify the movement of the group and the entries to be tested in a batch of positions. The two counts used in choosing a batch and in adding the costs of its children are
\begin{equation*}
    \sum_{i\ \mathrm{in\ the\ batch}} (1+\lceil\log|G_i|\rceil),
       \qquad
    b=\sum_{i\ \mathrm{in\ the\ batch}}\log\max_{g\in G_i}|g|.
\end{equation*}
The first pays for enumeration. For a single pair of rows, Proposition~20.7 bounds the sum of squared prime dimensions of the children by $5\cdot 2^{2b}$ times the squared dimension at the parent. A weight of $2^{c_i}$ at position $i$, with $c_i$ twice the log maximum element order or larger, absorbs this exponential factor when the batch disappears. The row count and the depth of the tree are charged separately.

Definitions~20.8--9, Lemma~20.11 and Proposition~20.12 give the recursion, including the option of one residual comparison at a node with all positions retained. In Definition~22.1 each active position has two representations in characteristic $p$, both with central kernel. The first gives the inherited width and the second measures movement. For every nontrivial perfect subgroup of the residual group acting trivially at the passive positions, the total movement on the active second representations exceeds $4t$, where $t$ is the frame parameter. This is the hypothesis for the change below. For a solvable group of labels we use Lemma~21.7(b). The same case applies after enumerating the remaining matrix image at a terminal node.

\subsection*{Changing the representations}

Use Definition~21.6 for the small sections. Proposition~22.6 gives the paired covers and the quotient to which the comparison descends. Lemma~22.7 bounds the inherited widths, the kernel sizes and the sum of the quadratic costs of the second representations. At each change we keep the attained joint subgroup. The labels at its different positions can still be correlated.

There are two costs here. In the search for a large classical model, \citet[Proposition~5.7 and Lemma~22.4]{YeChuLin} give a polynomial in the order of the simple group. This search and the local tables in the proof of Proposition~22.6 use only individual lists and pairs of lists. Each new large simple group is a section of some original group. Part~(4) of the proof of Lemma~\ref{lem:coefficients-products-maximum} bounds the logarithm of every new list size by $O(e)$, where $e$ is one plus the maximum rounded log order at entry. This is where using the full group of all invertible matrices of a given size as a bound could cost too much.

\leavevmode\phantomsection\label{loc:external-descent}For descent we use Proposition~19.12. Take the surjection $\pi$ of part~(5) of the proof of Lemma~\ref{lem:coefficients-products-maximum} from $H_0$ to the product of the attained passive image and the new simple groups. For its kernel $N_1$, there is a normal $p$-subgroup $D_0$ of $H_0$ contained in $N_1$ with $N_1/D_0\Le Z(H_0/D_0)$. If this central quotient has order $a$, the sum of the resulting prime dimensions is at most $a^3$ times the incoming prime dimension for each coset of $H_0$ in the residual group $H_c$. There is no factor for enumerating the $p$-subgroup. Inflation to the paired cover leaves those dimensions unchanged. Lemma~19.2 gives the correcting unit after recovery of a label. Theorem~\ref{thm:coefficients-products-product} uses Lemma~19.3 to pass from a subspace to a cyclic space by stacking a basis.

\Needspace{8\baselineskip}
The combined estimate we prove has exponential factor
\begin{equation*}
                 2^{O(e+r\sqrt W+r^{7/8}W)},
\end{equation*}
with $W$ the sum of the initial widths and $r$ as in Definition~\ref{def:coefficients-products-labels}. In Theorem~\ref{thm:coefficients-products-product} this permits $r$ of order $k$ when each list has log size $O_A(k^2/x)$ and $W=O_A(Bk)$ at the stated polynomial floor. The cost $2^{O(W+r^2)}$ of Theorem~22.9 of \citet{YeChuLin} alone would leave the $r^2$ term.
\fi

\section{The special linear group and its extensions}\label{sec:external-linear}
\ifoutline\else

\subsection*{The finite matrix group}

\leavevmode\phantomsection\label{loc:external-weights}In Section~\ref{sec:chart-literature} we use the simply connected group in type A. In particular the finite group is $\SL_n(q)$, including any scalar center. Let $q=p^f$. For the list of simple modules over an algebraically closed field of characteristic $p$ and the tensor product formula we use \citet[Theorems~6.1 and~7.4]{Steinberg63}. The paragraph after Corollary~7.6 there identifies $\Gamma_q$ with $\SL_n(q)$ in type A. For the finite group we choose the $q$-restricted highest weights, whose successive differences lie between $0$ and $q-1$. The $f$ base-$p$ digits of these differences specify the twists in the tensor product. Proposition~\ref{prop:chart-literature-Steinberg-weights} also gives the required matrix coefficient using both vectors and forms.

For $n\Ge3$ we use the finite field presentation by elementary matrices in \citet[Section~6, example following Theorem~9]{Steinberg68}. For $n\Ge5$, Proposition~\ref{prop:chart-literature-elementary} deduces splitting and uniqueness for central extensions. The fifth axis allows lifts of commuting root groups to be compared through a third root group. Here the kernel is central. Later, a general $p$-kernel requires extra conditions on its sections.

\subsection*{Simultaneous congruences}

\leavevmode\phantomsection\label{loc:external-curtis}Suppose $X$ is a connected free simplicial group. We use freeness in the sense of \citet[Definition~4.1]{Curtis71}, with the degeneracies taking basis elements to basis elements. The degreewise lower central subgroup $\gamma_\ell X$ for $\ell\Ge2$ satisfies
\begin{equation*}
         \pi_i(\gamma_\ell X)=0
           \qquad(0\Le i\Le\lfloor\log\ell\rfloor-1).
\end{equation*}
For degree zero this means connectedness. We use Theorem~7.2 there and the description by the Moore complex in Definition~3.6 and Theorem~3.7. Proposition~\ref{prop:chart-simplicial-Curtis} gives the form with cycles and boundaries. In Chapter~\ref{ch:congruences} the group used for a collection of parents is constructed with such bases. The bound permits filling the boundaries in the required range of dimensions. The passage from these fillings to a single word satisfying the congruences is given there.

\subsection*{Relations between linear forms}

\leavevmode\phantomsection\label{loc:external-forms}A useful auxiliary result is the bound of one in each summand for the degrees of generators of the ideal in Lemma~\ref{lem:flags-multiview-generators}. This bound follows from \citet[Theorem~4.1 and p.~7]{CDG}. For the method of a minimal violation of the rank inequalities see \citet[Lemma~4.12]{Li13}. Section~\ref{sec:flags-multiview} gives a proof over the fields used here, including the passage from an infinite extension to the original field.
\fi

\ifoutline\else\clearpage\fi
\section{The reductions used in this paper}\label{sec:external-reductions}
\ifoutline\else

The reduction at a large alternating section, the use of a shared map and the extension problem on flags are due to \citet{HJSub26}. Table~\ref{tab:external-method} locates the arguments in the order used here. The proof of Theorem~\ref{thm:main} includes the reductions it uses from that preprint. Theorem~1.1 of \citet{HJSub26} supplies the comparison in \eqref{eq:hj}. Chapters~\ref{ch:matrices}--\ref{ch:phases} use the separation by characteristic of \citet[Section~5 and Appendix~F]{HJSub26} and the matrix comparison method of \citet[Appendix~E]{CL26}. The graph bounds in both preprints and the result of \citet{YeChuZhang} mentioned in Section~\ref{sec:prior} are background.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\linewidth}{@{}l l >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Chapters here} & \textbf{Appendices} & \textbf{Question}\\
\midrule
\ref{ch:actions}--\ref{ch:residual} & A, B, D.7 & Which simple sections can be seen on a short tuple?\\
\ref{ch:axes}--\ref{ch:outer} & C, D & How can a test on letters reduce the alternating degree?\\
\ref{ch:readings}--\ref{ch:private} & I, J, K, N & What must two extensions agree on?\\
\ref{ch:core}--\ref{ch:links} & E, F & How many times do we have to cross a large simple factor?\\
\ref{ch:prefix}--\ref{ch:kernel} & I, J, N, O & Which equations are imposed on the original maps?\\
\ref{ch:products}--\ref{ch:medium} & K, L, M & Which groups act on the coefficients of those equations?\\
\ref{ch:frames}--\ref{ch:chains} & P, Q & When can changes at parent subgroups be realized together?\\
\ref{ch:moments}--\ref{ch:exposure} & R--V & Which equations follow from restrictions to small spaces?\\
\ref{ch:groups}--\ref{ch:earlier} & N, O & How do the two field actions give conditions on a common lift?\\
\ref{ch:schedule}--\ref{ch:recovery} & P, Q, W, X & At which comparison is an earlier list first needed in full?\\
\ref{ch:algorithm} & Y & In which order are the parameters fixed?\\
\bottomrule
\end{tabularx}
\caption{Questions in the proof and corresponding appendices of \citet{HJSub26}. The matrix comparison is discussed separately.}
\label{tab:external-method}
\end{table}

In the matrix comparison we allow both the number of characteristics and the logarithm of the largest characteristic to grow with the dimension parameter, as in Definition~\ref{def:matrix-parameters-scale}. We also keep the permutation of the points on which the colors are read. An element fixing all matrix coordinates can move these points. The hypothesis on the kernel in each characteristic in Definition~\ref{def:matrix-parameters-inputs} permits successive changes of the matrix representations. We prove the needed bound in Theorem~\ref{thm:matrix-matrix-strings}.

In the field calculation the rank inequality of Lemma~\ref{lem:chart-intervals-meet} and the two chains in Theorem~\ref{thm:chart-correction-correction} limit the parents needed to correct one table. A separate argument concerns moments of placements. For the lists required here, Corollary~\ref{cor:flags-gram-placements} uses the error $I-BA$ and a choice of a left inverse for each added full column rank matrix. We can sum at fixed left inverse before varying the added matrix. This avoids the general question about the Gram ideal in Appendix~U.3 of \citet{HJSub26}.

Finally, Lemmas~\ref{lem:paths-rates-block} and~\ref{lem:paths-rates-depth} charge a list only through the blocks above its entry, and Theorem~\ref{thm:paths-entry-rows} verifies the estimate on the original equations. These are the bounds used for the logarithmic lengths in Chapter~\ref{ch:algorithm}.
\fi

  \ifoutline
    \OutlineEndMatter{Sources and verification}
    \OutlineEndMatter{References}
    \OutlineEndMatter{Index of notation}
    \OutlineEndMatter{Index of algorithms}
    \OutlineEndMatter{Subject index}
  \else
\clearpage
\phantomsection
\addcontentsline{toc}{part}{Sources and verification}
\markboth{Sources and verification}{}
\chapter*{Sources and verification}\label{note:verification}

\section*{Versions of the sources}

The technical references to \citet{HJSub26} use the \href{https://github.com/mahdi-jfri/GraphIsomorphismSubLog2/blob/92320d89e929aa13325a055c362724855e1d1521/paper/paper.pdf}{23 December manuscript}. The comparison with \citet{CL26} in Section~\ref{sec:prior} refers to \href{https://arxiv.org/pdf/2612.39483v1\#page=1}{footnote~1 of the arXiv version} of \citet{HJSub26}. The string algorithm used in Section~\ref{sec:external-strings} is Proposition~7.2 of the \href{https://arxiv.org/pdf/2611.01399v2\#page=24}{10 November revision} of \citet{HJ26}.

The numbering in citations of \citet{YeChuLin} is that of the \href{https://github.com/xuda-ye-math/Graph-Isomorphism/tree/fe51ade3376d0bbd28c91dae0b2f2b1751f22b28/Paper}{24 December manuscript}. Appendix~\ref{app:external} specifies the results used from it.

\section*{Proof materials}

The accompanying files include a shorter proof in modules and a reader showing the dependencies between them. The source of this manuscript gives the corresponding module and statement at the relevant arguments. For example, for the fourth root one can start with the estimate on one block in Lemma~\ref{lem:paths-rates-block}, then read the charge for an earlier word in Lemma~\ref{lem:paths-rates-depth} and the installation of the resulting lengths in Corollary~\ref{cor:paths-entry-operation}. The final conversion to the graph input is in Chapter~\ref{ch:algorithm}.

The proof is mathematical. It uses no graph dataset or experimental running times. Theorem~\ref{thm:main} has not been formally verified.

\section*{Declaration of AI use}

OpenAI Codex was used to develop the arguments, write the manuscript and review the proofs and their presentation. The reviews included separate readings of the chapters by AI agents. These checks do not constitute independent peer review.

  \fi
\fi

\ifoutline\else
  \clearpage
  \phantomsection
  \addcontentsline{toc}{part}{References}
  \renewcommand{\bibname}{References}

  \ifnum\LastChapter>61
\newcommand{\IndexHeading}[2]{%
  \clearpage
  \phantomsection
  \addcontentsline{toc}{part}{#1}%
  \chapter*{#1}\label{#2}%
  \markboth{#1}{}}
\newcommand{\IndexBlock}[1]{%
  \multicolumn{3}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Notation}[3]{\(#1\) & #2 & \pageref{#3}\tabularnewline}
\newenvironment{NotationList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.34}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{112pt}>{\raggedright\arraybackslash}p{305pt}r@{}}
    \toprule
    \textbf{Notation}&\textbf{Meaning in this setting}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\AlgorithmBlock}[1]{%
  \multicolumn{4}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Procedure}[4]{%
  \hyperref[#4]{#1} & #2 & #3 & \pageref{#4}\tabularnewline}
\newenvironment{ProcedureList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.3}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{103pt}>{\raggedright\arraybackslash}p{133pt}>{\raggedright\arraybackslash}p{172pt}r@{}}
    \toprule
    \textbf{Calculation}&\textbf{Input}&\textbf{Output}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\SubjectLetter}[1]{%
  \par\addvspace{.65\baselineskip}%
  \noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\SubjectEntry}[2]{%
  \par\noindent\hangindent=1.3em\hangafter=1\relax
  #1\nobreak\hspace{.45em}\dotfill\hspace{.45em}\mbox{#2}\par}
\newcommand{\Topic}[2]{\SubjectEntry{#1}{\pageref{#2}}}
\newcommand{\NextSubjectPage}[2]{%
  \ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax\else, \pageref{#2}\fi}
\newcommand{\TopicPair}[3]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}}}
\newcommand{\TopicTriple}[4]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}\NextSubjectPage{#3}{#4}}}

\IndexHeading{Index of notation}{idx:notation}
The symbols are grouped by the comparison or proof in which they occur. A page number leads to the definition or to the statement or formula using that convention. In particular $k$ denotes a numerical scale in the algorithm and can denote the prime field in a calculation on modules.

\begin{NotationList}
\IndexBlock{The graphs and the scale of the comparison}
\Notation{V(G),E(G)}{Vertex set and edge set of a graph}{eq:adjacency}
\Notation{\Aut(G)}{Group of all vertex permutations preserving adjacency}{sec:result}
\Notation{n,K}{Larger graph order and $\lceil\log(2n+2)\rceil$}{thm:main}
\Notation{T(n)}{Worst-case number of bit operations}{eq:main}
\Notation{x,k}{Common power of two controlling the saving and logarithmic scale of a comparison}{def:basics-model-scale}
\Notation{\mathfrak C(k;A,C)}{Groups with given faithful action of degree at most $2^{Ak}$ and order at most $2^{Ck^2}$}{def:basics-model-compact}
\Notation{\eta,\delta}{Exponents in the alternating degree bounds at the working and original scales}{def:basics-model-cuts}
\Notation{\rho,\gamma,\alpha}{Parameters of the order bounds for vertical kernels, fine groups and paths}{tab:cuts}
\Notation{D_{\mathrm{cut}},C_{\mathrm{test}}}{Coefficients in the four order tests}{tab:cuts}
\IndexBlock{Actions and stabilizers}
\Notation{U/N}{Permutation section with cover $U$ and denominator $N$}{def:basics-model-cover}
\Notation{\tau G,\cT(X,Y)}{Allowed coset and the subset transporting $X$ to $Y$}{def:basics-model-transport}
\Notation{G_X,G_Y}{Source and target stabilizers}{eq:two-sides}
\Notation{[g,h]}{Commutator $ghg^{-1}h^{-1}$}{def:basics-model-sections}
\Notation{G^{[i]},G^\infty}{Derived series and its stable member}{def:basics-model-sections}
\Notation{O_p(G),\mu(S)}{Largest normal $p$-subgroup and least proper index of a nonabelian simple group}{def:basics-model-sections}
\Notation{\Phi(H)}{Frattini subgroup}{lem:basics-groups-minimal}
\Notation{a\sim b}{Equality of the kernel orbits of two tuples}{eq:class-test}
\IndexBlock{Natural groups and their frames}
\Notation{Q,p,f,d}{Matrix field order, characteristic, degree over its prime field and natural space dimension}{def:basics-classical-models}
\Notation{C,V}{Natural perfect group and its space}{def:basics-classical-models}
\Notation{\Inn(T),\Out(T)}{Inner and outer automorphism groups of $T$}{lem:basics-classical-outer}
\Notation{s_i,d_i(a)}{Exchange of partners and reciprocal scaling in a hyperbolic pair}{lem:basics-classical-parity}
\Notation{c_g}{Cocycle measuring change of a quadratic refinement in characteristic two}{eq:quadratic-cocycle}
\Notation{U,W}{Named subspace of a frame and complementary space for the supported action}{def:basics-classical-frame}
\Notation{\widetilde S_i}{Universal perfect central cover of $S_i$}{def:basics-cycles-lifts}
\Notation{m_i,\ell,a_i}{Available axes, cycle length and number of disjoint cycles in factor $i$}{def:basics-cycles-cycles}
\IndexBlock{Primitive groups, slots and rows}
\Notation{D,M,R}{Bounds by permutation degree, order or matrix dimension for nonabelian composition factors}{def:basics-primitive-mixed}
\Notation{h}{Mixed width for these three bounds}{eq:mixed-width}
\Notation{a(G)}{Largest degree of an alternating simple section, with value zero if none exists}{def:basics-primitive-mixed}
\Notation{\sigma_\omega(J,z)}{Largest total weight of quotient steps visible at $z$}{def:basics-primitive-budget}
\Notation{p_0,b_0}{Structural projection and row action}{def:basics-mixed-rectangle}
\Notation{\cB_0}{Blocks of rows permuted freely within blocks at structural identity}{eq:row-kernel}
\Notation{C,\Gamma,q}{Active slots, letters of the alternating action and number of letters}{def:basics-mixed-test}
\Notation{F_X,F_Y}{Subgroups of the stabilizers obtained from the tests on sets of letters}{lem:basics-mixed-certificates}
\Notation{b_i,c_i}{Branching ratio and cap on alternating degree at one partition interval}{def:basics-mixed-hierarchy}
\Notation{W,\Psi}{Weight of a comparison and its exponential parameter}{eq:width-tree}
\IndexBlock{Linear images, residuals and coset labels}
\Notation{\F_p[\Omega]}{Permutation module on the original letters}{lem:basics-linear-witness}
\Notation{\theta,S_i}{Threshold coefficient and simple central quotients of the components}{def:basics-linear-component}
\Notation{l,Y'}{Chosen line and span of its orbit under the restricted group}{lem:basics-linear-span}
\Notation{H,K,T_i}{Numerator, joint kernel and simple factors of the product tested on triples}{def:basics-triples-factor}
\Notation{B_i}{Kernel of projection to the $i$th factor in the triple test}{thm:basics-triples-visibility}
\Notation{R,R_p}{Residual for the permitted quotients and its perfect subgroups by characteristic}{thm:basics-residual-residual}
\Notation{P_p,T_p}{Normal $p$-core of $R_p$ and corresponding central cover}{thm:basics-residual-residual}
\Notation{(i,xL_i)}{Label of type $i$ given by a left coset}{def:basics-implicit-data}
\Notation{S,K}{Chief layer and its subgroup from the chosen label stabilizer}{def:basics-implicit-refinement}
\IndexBlock{Alternating sections on the original domain}
\Notation{N,K_g}{Padded order $4n$ and its logarithmic size}{def:alternating-ports-scale}
\Notation{a,Q,B}{Padding coefficient, minimum degree for this reduction and factor of decrease}{eq:axes-scale}
\Notation{r,h,m,t}{Packing parameters, pack length for testing uniformity and tuple length}{eq:axes-lengths}
\Notation{W_*,C_{\mathrm{out}}}{Length allowance in the outer reduction and coefficient in the lower bound on $\log K$}{eq:axes-window}
\Notation{\operatorname{cap}(G)}{Bound measured by the alternating sections of the supplied group}{def:alternating-ports-literal}
\Notation{X}{Active set determining the maps of a literal presentation}{def:alternating-ports-instance}
\Notation{c(u,y)}{Value at output vertex $y$ for address $u$}{def:alternating-encodings-outputs}
\Notation{A_i,\lambda}{Alphabet of axis $i$ and action on the union of the alphabets}{def:alternating-axes-axes}
\Notation{e_i(g),\pi:G\to C}{Sign in the chosen charts and action on oriented axes}{def:alternating-axes-axes}
\IndexBlock{Disjoint tests on one axis}
\Notation{D,\kappa}{An unordered test and its cardinality}{def:alternating-tests-pack}
\Notation{H_D,K_D}{History stabilizer acting evenly on $D$, and its kernel on $D$}{def:alternating-tests-pack}
\Notation{\theta_D,V(D)}{Restriction to the test and the next slice of visible addresses}{def:alternating-tests-visible}
\Notation{J_D}{Subgroup of $H_D$ fixing every uninspected address}{lem:alternating-tests-positions}
\Notation{E_j}{Points whose stabilizer misses part of the $j$th quotient}{lem:alternating-packing-index}
\Notation{P_I,H_I,K_I}{Groups permuting the tests in $I$, fixing each test, and fixing all their letters}{def:alternating-packing-joint}
\IndexBlock{Graphs on neighborhoods and profiles of columns}
\Notation{Y_z}{Immediate out-neighbors with their colored graph}{def:alternating-neighborhoods-data}
\Notation{b,b'}{Degree parameters for the graph comparisons}{def:alternating-neighborhoods-degrees}
\Notation{\cC,A_i(c),Z_i(c)}{Column domain, membership bit and centered bit}{def:alternating-scalar-columns}
\Notation{\ell,\tau,J}{Block length, fourth moment threshold and bound on completions}{def:alternating-scalar-thresholds}
\Notation{\cH}{Heavy quartets with four distinct entries}{def:alternating-scalar-thresholds}
\Notation{w_R(i),P_R(T,c)}{Row weight and profile sum for a block of columns}{def:alternating-decoding-profile}
\Notation{d_z(i,j),M_0}{Completion count at the anchor and its sum over pairs}{def:alternating-anchor-raw}
\IndexBlock{Probability measures on triples and sites}
\Notation{\mu,T}{Point probability and symmetric triple measure}{def:alternating-smoothing-law}
\Notation{Q(i,j),r_i(j)}{Pair transition and density of its row}{def:alternating-smoothing-move}
\Notation{L_*,D}{Bound on positive completions per pair and base in the growth test}{def:alternating-partitions-weights}
\Notation{P_j(A)}{Partition at level $j$ for a list $A$ of marks}{def:alternating-partitions-hierarchy}
\Notation{[x],p(X),T_A}{Site containing $x$, mass of site $X$ and projected triple measure}{def:alternating-partitions-transition}
\Notation{K(X,Y;Z)}{Transition probability to $Z$ for inputs $X,Y$}{def:alternating-partitions-transition}
\Notation{c_j(A)}{Entropy allowance for passing to the next level}{def:alternating-exchange-budget}
\Notation{D_J(d)}{Prediction of the subtotal for positions in $J$ given the data $d$}{def:alternating-patterns-pattern}
\Notation{p_R,S_R,H_J}{Reference law for a decorated input, its support and the pair of predictions for $J$}{def:alternating-decoration-labels}
\Notation{F_R}{Partial product for a shared position with value $R$}{def:alternating-decoration-product}
\Notation{G,E}{Kept letters and the abelian group into which they inject}{thm:alternating-completion-table}
\IndexBlock{Growth on the alphabet}
\Notation{V_0,L_0}{Domain of the raw relation and support of the point measure}{def:alternating-growth-input}
\Notation{D_0,W}{Growth base and bound on the number of units selected at one step}{def:alternating-growth-input}
\Notation{U,a_C,m_1}{Closed set, mass of unit $C$ and mass of $U$}{def:alternating-growth-units}
\Notation{C_{\mathrm{loc}}}{Local cap bound for an enlargement}{def:alternating-closure-expansion}
\Notation{U_s,X_s}{Copy of the old set at site $s$ and the exterior part of the site}{def:alternating-host-copies}
\IndexBlock{Actions on records and paths}
\Notation{E,K,G}{Original group, kernel and image in the two coordinates}{def:interfaces-model-entry}
\Notation{H}{Height of the forest of original positions}{def:interfaces-model-roles}
\Notation{\Gamma,\Gamma^\circ}{Actual group and literal envelope}{def:interfaces-model-system}
\Notation{h,\Lambda,\nu}{Shared projection, its target and the projection to the top}{def:interfaces-model-system}
\Notation{V,T}{Kernels of the top projection in the actual group and the envelope}{def:interfaces-model-system}
\Notation{A_0,B}{Kernels of the shared projection in the same two groups}{def:interfaces-model-system}
\Notation{\sigma,y,\ell}{Tag, displayed affine child and chosen representative on directions}{eq:readings-tag}
\Notation{\cP_a(e)}{Allowed maps of the child at attachment $a$ over exterior $e$}{def:interfaces-products-child}
\Notation{J_F,M_F,U_F}{List of slots, coefficient space and space of private translations for selector $F$}{def:interfaces-products-prezero}
\Notation{\Delta_F(e)}{Displacement modulo the translations at the destination}{lem:interfaces-products-eliminate}
\Notation{\Pi,A,C}{Sylow subgroup, coprime group normalizing it and its fixed subgroup in $\Pi$}{def:interfaces-hall-data}
\Notation{R_p,P_p}{Defining-$p$ part of the heavy residual and its normal $p$-core}{def:interfaces-contracts-support}
\IndexBlock{Several matrix actions on the same group}
\Notation{M,\cP,L}{Dimension allowance, primes and upper bound on their logarithms}{def:matrix-parameters-scale}
\Notation{D,C,w}{Bound on the number of large directions, span growth factor and refinement length}{def:matrix-parameters-scale}
\Notation{j,J,u}{Exponents used for small classes, density and shrinkage}{def:matrix-parameters-scale}
\Notation{t_0,t_*}{Short tuple length and its extension for the increment argument}{def:matrix-parameters-scale}
\Notation{V_p}{Given matrix space of characteristic $p$}{def:matrix-parameters-inputs}
\Notation{E,P}{Elementary subgroup and full classical group}{def:matrix-windows-supports}
\Notation{X_i,K_i,f_i}{Simple layer of type $i$, commuting field and its prime-field degree}{def:matrix-dimension-layers}
\Notation{r_i,m_i}{Dimensions over $K_i$ and over the prime field}{def:matrix-dimension-layers}
\Notation{Z_p,B_p(G)}{Space with a trivial line and a dual added, and the algebra spanned by the action}{def:matrix-dimension-charges}
\Notation{\Psi,\Phi}{Total nontrivial prime dimension with multiplicities and quadratic sum over distinct types}{def:matrix-dimension-charges}
\Notation{\cU(b)}{Solutions of $u^*u=b$ in the unit group}{def:matrix-adjoint-adjoint}
\Notation{B[O]}{Subalgebras for the stabilizer conditions on the object $O$}{def:matrix-objects-paid}
\Notation{S_b^i,\nu(S_b)}{Span of small extension cells and sum of the dimensions over the named fields}{def:matrix-spans-refinement}
\Notation{D_{b,x}}{Increment $S_{b,x}/S_b$}{def:matrix-spans-slow}
\Notation{\cE_{ia},\cL_{ia}}{Global and local prime-linear maps from $X_i$ to $X_a$}{def:matrix-graphs-maps}
\Notation{[T],d(H,R)}{Graph of a map and distance between two subspaces}{def:matrix-graphs-medians}
\Notation{m(t)}{Maximum increment with at most $t$ preceding vectors}{def:matrix-growth-plateau}
\IndexBlock{Entropy, geometry and phases}
\Notation{H,D_{\mathrm{KL}}}{Entropy and relative entropy in bits}{def:matrix-entropy-entropy}
\Notation{\Sigma(B),W(B)}{Biased functionals and their common kernel}{def:matrix-entropy-spectrum}
\Notation{V(A)}{Equivariant subspace obtained from the difference bound on $A$}{lem:matrix-periods-periods}
\Notation{\ell,s,b,t}{Auxiliary prime, rounded square root of $M$, block length and total length}{def:matrix-detection-cycle}
\Notation{\rho,N,H}{Large quotient map, nilpotent kernel and upper bound on its log order}{def:matrix-corrections-table}
\Notation{v,c_\gamma}{Table on the positions and additive correction under $\gamma$}{eq:fiber-law}
\Notation{T_a,\partial_a,b_q}{Translation operator, difference operator and degree threshold}{def:matrix-corrections-differences}
\Notation{R_h,\xi_h}{Cyclotomic field and the chosen root of unity}{def:matrix-phases-transform}
\IndexBlock{Residual orbits and occupied labels}
\Notation{R_{\mathrm{all}},T_p}{Residual and quotient of its defining-$p$ subgroup by its $p$-core}{def:core-residual-residual}
\Notation{\cM,\varpi}{Product of natural perfect groups at one prime and map to $T$}{def:core-residual-residual}
\Notation{\Gamma_p}{Group matching the inner action and a matrix lift at $p$}{prop:core-residual-prime}
\Notation{\widehat J}{Cover of the indicated group fixing a point on the residual orbit}{thm:core-residual-anchor}
\Notation{s}{Reciprocal accuracy requested in the compact comparison}{def:core-retained-budget}
\Notation{xU_i}{Coset label of type $i$ with the group acting on the left}{def:core-auxiliary-marks}
\Notation{G_0,\pi_C,\pi_L}{Joint group and projections to the two coordinates}{def:core-mixed-data}
\IndexBlock{The series and the actions on a simple factor}
\Notation{\lambda}{Log-order cutoff for a high factor}{def:core-charts-high}
\Notation{E,K,H}{Current group, kernel and compact parent}{def:core-series-state}
\Notation{N_t,M_t}{Term of the frozen series and its intersection with $K$}{def:core-series-intervals}
\Notation{B_t,L_t}{Preimages of the low radical and of the socle modulo that radical}{def:core-series-intervals}
\Notation{I_t,S_a,T_a}{Indices, simple factor at $a$ and preimage of the pure factor}{def:core-series-intervals}
\Notation{\Sigma_t}{$M_t$-orbits on triples and factor names at layer $t$}{def:core-series-charts}
\Notation{w(P),b_i}{Total high weight and scaled maximum orbit weight at the first nonlow layer}{def:core-progress-weight}
\Notation{D_a}{Star of axis $a$ on the ordinary query}{def:core-progress-star}
\Notation{A_a}{Stabilizer of the star string in the original kernel at $a$}{def:core-exhaustion-task}
\Notation{\overline A_a}{Image of the star stabilizer intersected with $L_t$ in the simple product}{def:core-exhaustion-diagram}
\Notation{\theta_j(g),\beta_j(g)}{Original and second isomorphisms from $S_j$ to $S_{gj}$}{def:core-second-equation}
\Notation{c_j}{Specified automorphism in the equation between the two actions}{eq:links-two-actions}
\Notation{t(j)}{First layer supplying the inner group in the second action}{def:core-controllers-controller}
\IndexBlock{Local maps and affine comparisons}
\Notation{\gamma_\infty(U)}{Stable member of the lower central series of $U$}{eq:prefix-residual}
\Notation{D,E,Z}{Annihilator of $d(A_0)$, space of forms already imposed and quotient $D/E$}{def:literal-affine-return}
\Notation{x_i}{Common local tuple used by the occurrences over $i$}{def:literal-packets-occurrences}
\Notation{P_B}{Translation image of the kernel of the linear action within $B$}{prop:literal-packets-coprime}
\Notation{A_i,S_i}{Image of the true shared kernel at $i$ and its legal subgroup}{def:literal-frames-incidence}
\Notation{N_i,R_i}{Chief section and image of $S_i$ modulo $W_i$}{def:literal-frames-incidence}
\Notation{D_\beta,J_\beta}{Image at an incidence and the inner group of its factor product}{def:literal-frames-incidence}
\Notation{A_*}{Subgroup acting by inner automorphisms at every incidence}{lem:literal-frames-inner}
\Notation{H_\beta}{Image of the legal part on the frame at $\beta$}{def:literal-proper-proper}
\Notation{F_e}{Specified frame bijection along an oriented edge}{eq:simple-links}
\IndexBlock{An entrance and its earlier comparisons}
\Notation{D,D'}{Rows annihilating the true and envelope translations at a pure translation}{def:literal-field-entrance}
\Notation{D'[Y]}{Rows of $D'$ supported on the sublist $Y$}{def:literal-field-entrance}
\Notation{\tau,R,Z,Q}{Heavy cutoff, defining-$p$ part of the residual, its $p$-core and quotient $R/Z$}{def:literal-field-entrance}
\Notation{\cR,T^+}{Preimages of $R\times1$ and $Z\times1$ in the envelope}{def:literal-field-entrance}
\Notation{F,r_i,e}{Word, number of pairs in factor $i$ and number of required refinements}{def:literal-field-marked}
\Notation{\xi^*}{Pin of an actual address in the stationary case}{def:literal-field-augmented}
\Notation{d,q,h}{Natural dimension, matrix field size and current rank}{lem:literal-field-rank}
\Notation{z,w}{Field logarithm $\log(2q)$ and width $1+k/(h\log q)$}{lem:literal-field-rank}
\Notation{E_0}{Initial allowance for sizes at the field entrance}{lem:literal-field-supply}
\Notation{H_*,Y_x}{Original height cap and rounded value of $x^{7/2}$}{def:literal-field-field-output}
\Notation{\ell_s,B_s}{Log length allowance at shared height $s$ and corresponding length bound}{def:literal-field-field-output}
\Notation{\widehat\Gamma}{Homogeneous group of the presentation before the new equations}{def:literal-physical-placement}
\Notation{s(v)}{Original shared height at the producer $v$}{def:literal-physical-birth}
\Notation{\Delta_c}{Difference in height from the present producer to the earlier one at $c$}{lem:literal-physical-depth}
\IndexBlock{Orders of lists and actions on weights}
\Notation{G_i,P,H}{Individually listed matrix groups, solvable permutation group and joint label group}{def:coefficients-products-labels}
\Notation{w_i,W,r}{Width of a position, total width and bound on individual widths and log count}{def:coefficients-products-labels}
\Notation{e}{One plus the largest rounded log order of an individual list, or one for no lists}{def:coefficients-products-labels}
\Notation{D,S_i}{Extra group and factors in the affine comparison}{def:coefficients-products-coordinates}
\Notation{\ell,F}{Defining prime and matrix field in the opposite-characteristic calculation}{def:coefficients-unipotents-weight}
\Notation{X,W,X',n(t,u)}{Three summands of the space with form and a unipotent matrix in these coordinates}{def:coefficients-unipotents-parabolic}
\Notation{Z_X,\lambda_A}{Central subgroup and functional specifying a character}{def:coefficients-unipotents-parameters}
\Notation{L}{Full supported group on the retained summand}{def:coefficients-frames-support}
\Notation{B_A,D}{Weight space with parameter $A$ and space of maps from $X'$ to $W$}{def:coefficients-symbols-space}
\Notation{L_t,\alpha(t,s)}{Operators and their multiplier on the weight space}{eq:weights-symbol-law}
\Notation{B_0,H_0,D_0}{Common weight space and its two tensor factors over the algebraic closure}{thm:coefficients-symbols-symbol}
\Notation{aJ',aY}{Tag of a translated slot and the corresponding dual test space}{def:coefficients-slots-slot}
\Notation{R,R^{\mathrm h}}{Residuals at the fine and medium cutoffs}{def:coefficients-residual-parts}
\Notation{T_p,T_o}{Quotients in the coefficient characteristic and in the other characteristics}{def:coefficients-residual-parts}
\Notation{T_{\mathrm h},T_{\mathrm m}}{Heavy and intermediate parts of $T_p$}{def:coefficients-residual-parts}
\IndexBlock{Tensor tags and transport on the positions}
\Notation{\cA}{Dual of the selected simple direction $V$}{ch:tensors}
\Notation{H_a,N_a}{Intersections of $J_a$ with $R_o$ and with $N$}{lem:coefficients-opposite-point}
\Notation{\tau,J_\tau,Y_\tau}{Triple of a space and two groups, its stabilizer and the fixed space in the fourth power}{def:coefficients-opposite-tag}
\Notation{m_\tau(v)}{Fourth power of the evaluation at $v$, restricted to $Y_\tau$}{lem:coefficients-tensors-readout}
\Notation{W,U_0,D/E}{Prefix group, subgroup defining the final label and elementary chief section}{def:coefficients-marginal-level}
\Notation{c(g),p(g)}{Action on the palette and permutation induced on the occupied colors by the address action}{eq:medium-palette}
\Notation{aU_i}{Coset in the medium group assigned to a row of type $i$}{def:coefficients-rows-assignment}
\IndexBlock{Signed spaces and relative movement}
\Notation{F,V,V^\vee}{Matrix field, natural space and dual over that field}{sec:chart-frames}
\Notation{(U,L),T(U,L)}{Signed mark and pointwise stabilizer in the special linear group}{def:chart-frames-frame}
\Notation{X^+,X^-,S_X}{Two halves of a full paired frame and the group on its complementary support}{def:chart-frames-frame}
\Notation{\pi,P,P_D}{Cover map, kernel and intersection of the kernel with $D$}{def:chart-frames-cover}
\Notation{D[T_0]}{Perfect terminal of the preimage of $T_0$ in $D$}{def:chart-frames-cover}
\Notation{V^+,V^-}{Natural and dual moving modules over the prime field}{def:chart-thin-thin}
\Notation{H^1(A,M)}{Cocycles modulo coboundaries}{def:chart-thin-cocycle}
\Notation{P_i,H_i,B_i}{Terms of the central elementary series, their intersections with $H$ and products with $C$}{def:chart-orbits-grades}
\Notation{V_i(H,C)}{Relative elementary grade $B_i/B_{i+1}$}{def:chart-orbits-grades}
\Notation{R_u,r(v)}{Kernel of the middle projection and a signed root}{def:chart-radical-radical}
\Notation{W_*,S_*}{Common complementary space and its special linear group}{def:chart-sections-common}
\Notation{\mathfrak m(D),s(D)}{Fixed spaces of the scalar image in both signs and the sum of their dimensions}{def:chart-nodes-node}
\Notation{u(D),r(D)}{Moving count on the relative grades and rank $s(D)+u(D)$}{def:chart-nodes-rank}
\Notation{\cD,R}{Family of nodes and bound on node rank}{def:chart-nodes-rank}
\Notation{I,H_j}{Augmentation ideal and subgroups defined by its powers}{def:chart-lie-algebra}
\Notation{\cC,F_d L}{Lie subspace for $C$ and filtration by relative weight}{def:chart-lie-relative}
\IndexBlock{Maps, boundary subgroups and congruences}
\Notation{J,J_0}{Join of the parents and an intermediate subgroup with only ordinary rank drop}{thm:chart-boundaries-boundary-chart}
\Notation{c(C\cap D)}{Whole map at a node $D$ represented by $c\in C$}{def:chart-maps-whole-map}
\Notation{J_D,Q_D}{Intersection of $N_G(B)$ with all nodes $D<E\Le B$, and its part in $P$}{def:chart-maps-movement}
\Notation{O_D,U_D,V_D}{Movement orbit, stabilizer in $Q_D$ and regular quotient}{def:chart-maps-movement}
\Notation{K_0,L_e}{Root condition subgroup and edge ratio subgroup}{def:chart-tuples-tree}
\Notation{F_e(D)}{Pointer from a child to its parent component}{def:chart-tuples-pointer}
\Notation{B_D(U;J),W_D(U;J)}{Allowed normalizer intersection at the key and its quotient by $U\cap D$}{def:chart-tuples-loop}
\Notation{\cT^A,T(H)}{Passing group with root subgroup $A$ and tuples with all entries in $H$}{def:chart-finite-restriction}
\Notation{J_A,\operatorname{cl}(A)}{Join of the indexed parents and closure on their index set}{def:chart-gauge-flat}
\Notation{D_N^b(X)}{Group generated by brackets of height at most $b$ with at least $N$ leaves}{def:chart-gauge-tree}
\Notation{\Psi_s(X),Y_s(X)}{Bracket groups at the stage and intermediate thresholds}{def:chart-gauge-stage}
\Notation{R_F,V_i,L_C}{Normal subgroups from the complements of flats}{def:chart-gauge-sectors}
\Notation{C(K)_n}{Compatible arrays on $[n]^K$ in simplicial degree $n$}{def:chart-simplicial-grid}
\Notation{\bigwedge_i D_i}{Greatest common descendant in the formal family, when it exists}{lem:chart-intervals-meet}
\Notation{B_\delta,w_0}{Node assigned to a block and allowance for a single change in rank}{def:chart-correction-allowance}
\Notation{t_+,c_q}{Enlarged rank allowance and derived cutoff for correction}{def:chart-correction-cutoff}
\IndexBlock{Flags, placements and affine restrictions}
\Notation{C_r(P,M)}{Chains on the poset with coefficients at the first vertex}{def:flags-interval-chains}
\Notation{\cS(V,A)}{Pairs of a nonzero subspace of $A$ and a complement in $V$}{def:flags-interval-splittings}
\Notation{\cM,x_{ij}}{Partial matchings of the bipartite graph and indicator of a chosen edge}{def:flags-matching-law}
\Notation{h_D}{Lower bound on spare axes from the degree $D$ in the evaluation at zero}{eq:moment-height}
\Notation{\Lambda,Z}{Weighted sum and pairing error $I_s-BA$}{cor:flags-gram-placements}
\Notation{\cA(V),\mu_V,L(V)}{Ambient moment space, moment map of placements and its image}{def:flags-injections-moment}
\Notation{x(D,u),y(D,u)}{Block parameters for degree $D$ and support bound $u$}{eq:moment-block}
\Notation{P_i}{Operators giving a decomposition of the identity after inclusion}{lem:flags-injections-operators}
\Notation{c_p}{Length of a coordinate cycle of order prime to $p$}{def:flags-cycles-width}
\Notation{N^\epsilon(F)}{Names of sign $\epsilon$, the classes in $H^1(F,V^\epsilon)$}{def:flags-names-name}
\Notation{F[C]}{Ordinary restriction of a perfect cover off the paired frame $C$}{def:flags-names-occurrence}
\Notation{T_D}{Pointwise scalar stabilizer of a witness mark}{def:flags-witness-support}
\Notation{a_*,J^\epsilon}{Reference lifts and subspaces in the joint witness criterion}{eq:joint-witness}
\IndexBlock{Arrays and support of a row}
\Notation{Q,\cA,\Delta(\beta)}{Group algebra for a row, tensor product over the rows and a first difference}{def:flags-covering-differences}
\Notation{M^*}{Character group of a finite abelian group, with contragredient action}{def:flags-type-field-type}
\Notation{(r,d)}{Type bounding permutation columns and tensor slots}{def:flags-type-field-type}
\Notation{\tau}{Standard rotation on a paired plane}{def:flags-promotion-probe}
\Notation{P_{[B,R]}}{Rank interval in the ordered set}{def:flags-chains-transition}
\Notation{Q_x,C^v(x)}{Order of labels at $x$ and cochains with coefficients at the last label}{def:flags-chains-vertical}
\Notation{X,W,e}{Borel sum, alternating sum of representatives and normalized flag operator}{eq:flag-sum}
\Notation{A}{Arrays in $\Hom_E(Z,H)$, with the scalar acting on rows}{def:flags-arrays-measures}
\Notation{U_X,D_X}{Group of simultaneous differences and its annihilator, the group of raw rows}{eq:exposure-rows}
\Notation{a,D_0}{Paired rank bound and relative dimension floor in row generation}{def:flags-rows-row-condition}
\Notation{G_D,\rho}{Preimage of the pointwise stabilizer and the coefficient map}{def:flags-avoidance-relative}
\Notation{D[Z]}{Rows in $D$ with support contained in $Z$}{def:flags-private-heredity}
\Notation{d_m,N_m}{Width bound on kernel coinvariants and sufficient dimension}{thm:flags-private-private-width}
\Notation{\cX,\cB_\xi}{Pins and the star specified at the pin $\xi$}{def:flags-pairs-coverage}
\Notation{W_m,L_m}{Width of the star quotient bounded by $W_m$ in dimension at least $L_m$}{thm:flags-pairs-star-width}
\IndexBlock{Decorated frames and their coefficients}
\Notation{D_i,A}{Successive perfect terminals of the activations and the final allowed terminal}{def:flags-lifts-start}
\Notation{\cY(H,B)}{Relative source over the paired base $B$ with terminals contained in $H$}{def:flags-lifts-source}
\Notation{x=(X,A_x)}{Decorated vertex with frame $X$ and terminal $A_x$}{def:flags-lifts-source}
\Notation{g_j,e_j}{Rank gap and exterior spare for integral exactness}{eq:interval-spare}
\Notation{b(D)}{Minimum completion rank of a partial signed mark}{eq:interval-completion}
\Notation{\Delta(D,u),T_j(D,u)}{Rank increment and ordinary moment cutoff}{eq:moment-cutoff}
\Notation{e:\cF(Y)\to Q}{Equivariant test at the chosen ambient $Y$}{def:flags-moments-test}
\Notation{N(D),N_H(D)}{Pair of name spaces and group normalizer in $H$}{sec:flags-normalizer}
\Notation{L_z(y)}{Elements of the lower terminal normalizing the upper one}{eq:lower-normalizer}
\Notation{M(x),D(x),F(x)}{Active coefficients, active rows and their quotient $M(x)/D(x)$}{eq:active-rows}
\Notation{\alpha=(x,z,v)}{Index of a letter from a coefficient at $x$ stable at $z$}{def:horizontal-letters-letter}
\Notation{P_F(y)}{Subgroup generated by the actual letter values, zero below the anchor rank}{def:horizontal-letters-simple-test}
\IndexBlock{Flags of marks, first lists and local prescriptions}
\Notation{\Gamma_y,\widetilde S_y}{Normalizer of the terminal and subgroup over the special linear group on $Y$}{def:horizontal-ordinary-bounds}
\Notation{\rho,d,d_1}{Columns and slots for the whole group, and pure degree for the span of an arriving image}{def:horizontal-ordinary-bounds}
\Notation{\Sigma_v(Y),T_\sigma}{Flags of signed marks with the stated size bound, and last mark of a flag}{def:horizontal-ordinary-target}
\Notation{(X,L)}{Label formed by a frame and an occurrence}{def:horizontal-germs-germ}
\Notation{\operatorname{pr}_S D,D[S]}{Projection onto positions in $S$ and rows supported on $S$}{def:horizontal-germs-literal}
\Notation{L_y,A_y}{Perfect terminal of the point stabilizer and kernel of restriction of names to it}{def:horizontal-zero-joint}
\Notation{Z_T,\cR(T)}{Positions carrying $T$ and their coefficient sum}{def:horizontal-activation-diagram}
\Notation{\cC(T),B(T),\cK(T)}{Image of the rows on those positions, quotient by the image and kernel of projection}{def:horizontal-activation-diagram}
\Notation{\widehat J_\gamma,Y_X(\gamma)}{All positions carrying the germ and those in $Y_X$}{def:horizontal-systems-projected}
\Notation{N(w)}{Ambient dimension requirement at working rank $w$}{eq:working-dimension}
\Notation{T_*(R')}{Cutoff for one germ with entering rank $R'$}{eq:germ-cutoff}
\Notation{\Gamma,\sigma}{Log allowances for horizontal transitions and literal positions}{eq:exposure-logs}
\IndexBlock{Field blocks and comparisons on the original equations}
\Notation{S_q,S_p}{Special linear groups on the same axes over the matrix field and the prime field}{def:return-sizes-field}
\Notation{z,w,M}{Field logarithm, width of one position and allowance $(1+H)w$ for a path}{eq:field-scales}
\Notation{D_{\mathrm{in}}}{Admission rank for a fresh test of the earlier labels}{eq:letter-rank}
\Notation{T,S_*}{Kernel of the first projection and projective simple group in the change of lift}{def:return-lift-comparison}
\Notation{U,D',D}{Envelope translation image and annihilators of the envelope and true images}{eq:old-annihilators}
\Notation{F,U_*}{Nested minimal lifts chosen over the field and prime blocks}{lem:return-system-compatible}
\Notation{\bar G,P}{Measured quotient by $A$ and its scalar kernel}{eq:measured-data}
\Notation{K_0,C_j}{Intersections of $C$ with the shared kernel of the envelope and the private kernel $K_j$}{eq:measured-data}
\Notation{\bar I,\cN,E}{Orbits of positions, invariant coefficients and annihilator of the measured translations}{eq:measured-data}
\Notation{D_r}{Perfect terminal for the record $r$ over its signed mark}{eq:record-terminal}
\Notation{G_0,P_0}{Operating group at a smaller rank and kernel over its scalar group}{eq:operating-groups}
\Notation{G_{\mathrm{inn}}}{Subgroup fixing the simple factors and inducing inner actions}{eq:branch-index}
\Notation{J_F,D_+}{Positions selected by the marker $F$ and sum of the supported row spaces over all markers}{eq:marked-rows}
\Notation{U_x,J_x^+}{Pin stabilizer inside $T^+$ and original star at $x$}{eq:original-stars}
\Notation{v(y),w_o(y)}{Log orbit sizes of $y$ under $\cR$ and $T^+$}{lem:return-stars-progress}
\Notation{D'/D_+,D/D'}{Two successive quotients for the return from a pure translation}{eq:two-remainders}
\Notation{Q_e,Q_t}{Sylow images on the observations before and after the ordered clauses}{eq:clause-chain}
\Notation{\ell_s,B_s}{Installed log length and length at original shared height $s$}{eq:earlier-lengths}
\IndexBlock{Scheduling comparisons on a path}
\Notation{\bar V,W,h'}{High natural space, paired block and dimension of the block}{def:paths-model-entrance}\noalign{\nobreak}
\Notation{\cT,\cJ,\cA}{Passing tuples, operating transports and their semidirect product}{def:paths-model-entrance}
\Notation{\cB,d_*}{Physical tree and bound on its original depth}{def:paths-model-blocks}
\Notation{b_\beta,v_\beta}{Bare path address and last component at the block $\beta$}{def:paths-model-blocks}
\Notation{\Lambda_d}{Signed size allowance for the additional labels on entry at depth $d$}{def:paths-model-blocks}
\Notation{D_\xi}{Perfect terminal of a reading in the original chart}{eq:schedule-terminal}
\Notation{d_\xi}{Middle dimension for the least high mark of the reading}{eq:schedule-increment}
\Notation{I_s,I_p}{Factors of the fresh index from the scalar image and the kernel}{eq:schedule-factors}
\Notation{B_\beta,B^\beta_u}{Address terminal and its pointer to component $u$}{def:paths-schedule-bounds}
\Notation{l,R_0,w_0}{Test length, absolute record rank bound and bound on one increment}{def:paths-schedule-bounds}
\Notation{Z_\beta,y}{Keys closed under the two steps and an occurrence at the block}{def:paths-schedule-birth}
\Notation{T_y,O_y}{Passing tuples fixing the block and earlier required maps, and their orbit of $y$}{eq:schedule-orbit}
\Notation{c}{Derived cutoff sufficient for the final choice at one occurrence}{lem:paths-differences-correction}
\Notation{B_\beta^0}{Paired frame omitted in the high space when the bare address is fixed}{lem:paths-conditional-original}
\Notation{Z,G}{Supported space and operating group along a history}{def:paths-visibility-history}
\Notation{S_{s,X}}{Star at stage $s$ and frame $X$ in the inherited source}{def:paths-visibility-star}
\IndexBlock{The fourth root in the exponent}
\Notation{I_0,A_y^\perp}{Indices of fixed copies and subgroup modulo which the values at $y$ are prescribed}{def:paths-locality-problem}
\Notation{E,F}{Common reserve and multiplier for one step of the locality induction}{def:paths-locality-radii}
\Notation{b_{\mathrm{in}}(d),b_{\mathrm{end}}(d)}{Radii at entry to a block of depth $d$ and at its end}{def:paths-locality-radii}
\Notation{b_\nu(u)}{Radius with $\nu$ stages left and moving count bounded by $u$}{def:paths-locality-radii}
\Notation{E_0,\cC_d}{Independent initial reserve and earlier comparisons with a full list required at depth $d$}{def:paths-rates-scale}
\Notation{B(c),L_d}{Length allowance of an earlier comparison and maximum such allowance at depth $d$}{def:paths-rates-scale}
\Notation{Y(q),Y_x}{Field quantity $x^{7/2}/\sqrt z$ and uniform integer allowance $\lceil x^{7/2}\rceil$}{def:paths-rates-scale}
\Notation{b_{\mathrm{root}},a}{First radius and initial paired allowance $2b_{\mathrm{root}}$}{lem:paths-rates-depth}
\Notation{a_v,\Delta_c}{Paired allowance at the producing comparison and height difference for an earlier one}{thm:paths-entry-rows}
\Notation{K,K_g,k}{Logarithmic sizes before and after padding, and scale $aK_g$}{def:assembly-scale-parameters}
\Notation{C_*,J,x}{Final fixed constant, integer part of $\log K$ and largest allowed power of two in the unbounded range}{def:assembly-scale-parameters}
\IndexBlock{Examples of the rank formula}
\Notation{C^\epsilon,A^\epsilon}{Space of column indices and a map to the natural space of the indicated sign}{eq:ranks-action}
\Notation{U^\epsilon,B^\epsilon,X^\epsilon}{Ordinary space, projected space and a lift of the first coordinate modulo the ordinary space}{eq:ranks-graph}
\Notation{D(W),d(W)}{Perfect terminal fixing the two subspaces and the sum of their dimensions}{prop:ranks-terminal}
\Notation{\Phi}{Map measuring disagreement of the two conditions on their common inputs}{eq:ranks-disagreement}
\end{NotationList}

\IndexHeading{Index of algorithms}{idx:algorithms}
The links lead to the hypotheses and constructions. In a complete comparison the output includes both stabilizers even when no match exists. A necessary test retains every match. When the algorithm branches, the branches together cover all matches. Where an algorithm changes the group or the domain, the construction also specifies how to recover the maps on the input.

\begin{ProcedureList}
\AlgorithmBlock{Graphs and allowed maps}
\Procedure{Graph isomorphism}{Two simple undirected graphs}{Both automorphism groups and, on success, an isomorphism}{sec:assembly-theorem}
\Procedure{Choice of scale}{Larger order and fixed constants}{Common parameters or a bounded exhaustive search}{def:assembly-scale-parameters}
\Procedure{Joining answers}{Branch transporters covering all solutions}{A single coset or the empty answer}{thm:basics-model-answer}
\Procedure{Trial images}{One tuple and a group of known symmetries}{Representatives of the candidate image orbits}{lem:basics-model-pins}
\Procedure{Lifting a coset}{An old answer, the new kernel and a test for admissible lifts}{Lifted generators on success and a bound on the number of trials}{lem:basics-model-restart}
\AlgorithmBlock{Permutation sections}
\Procedure{Maps of sections}{Generating permutations and their prescribed images}{Images, kernels, lifts and full preimages}{thm:basics-groups-operations}
\Procedure{Simple section}{A nonabelian simple quotient of a subgroup}{Abstract type and a faithful permutation action}{thm:basics-groups-operations}
\Procedure{Sylow calculations}{A section and a prime}{A Sylow subgroup and conjugators between such subgroups}{thm:basics-groups-operations}
\Procedure{Supplement}{A normal subgroup}{A supplement with nilpotent intersection}{lem:basics-groups-supplement}
\Procedure{Minimal subgroup}{A map onto a specified quotient}{An inclusion-minimal subgroup still mapping onto it}{lem:basics-groups-minimal}
\Procedure{Automorphisms}{An action on another permutation section}{The kernel of the action}{lem:basics-groups-kernels}
\Procedure{Affine transporter}{Two vectors and an affine action with solvable linear image}{All maps carrying one vector to the other}{lem:basics-groups-affine}
\Procedure{Occupied labels}{Two weighted lists, single-label tests and string transport on unions of short orbits}{Transporter of the multisets}{lem:basics-groups-occupied}
\Procedure{Kernel recognition}{Generators of $E$ and $K\triangleleft E$, and predicates defining $K$}{Orbit tests recognizing membership on the given candidate domain}{lem:basics-kernel-recognition}
\AlgorithmBlock{Recovering natural actions}
\Procedure{Simple action}{A nonabelian simple permutation section}{An element list, a natural alternating action or a classical model}{lem:basics-classical-replacement}
\Procedure{Letter identification}{An alternating section of known degree at least seven}{The natural action and letter maps realizing isomorphisms}{lem:basics-classical-alternating}
\Procedure{Quadratic refinement}{A split quadratic form in characteristic two}{A linear action with the derived orthogonal group as a vector stabilizer}{lem:basics-classical-orientation}
\AlgorithmBlock{String and rectangle comparisons}
\Procedure{Primitive action}{A primitive group of mixed width $h$}{A small group or a product action on subset coordinates}{lem:basics-primitive-dichotomy}
\Procedure{Tuple colors}{Two rectangles with an alternating action on letters}{A common palette and subgroups from full tests}{lem:basics-mixed-certificates}
\Procedure{Large alternating image}{Tuple colors, test subgroups $F_X$ and the structural projection}{Rejection, a lower degree cap or smaller slot orbits}{lem:basics-mixed-giant}
\Procedure{Ordered entries}{A rectangle with an inherited one-slot algorithm}{Transport of the whole rectangle}{thm:basics-mixed-ordered}
\Procedure{Strings}{Two strings under an action of mixed width}{Full transport in the supplied group}{thm:basics-mixed-strings}
\Procedure{Coupled rows}{Two fixed-color rectangles with linked row and slot actions}{All simultaneous row and slot maps}{thm:basics-mixed-rectangle}
\Procedure{Comparison on blocks}{A width bound on the block action and comparisons within blocks}{String transport on all positions}{cor:basics-mixed-boundary}
\AlgorithmBlock{Linear images and cosets}
\Procedure{Elementary chief factor}{A permutation group and a chief factor in characteristic $p$}{Lifts preserving the linear image and permutation module subquotients for the factor and its dual}{lem:basics-linear-witness}
\Procedure{Large components}{A finite linear group as in the component bound}{Retained product and a map from the natural covers}{lem:basics-linear-components}
\Procedure{Sparse affine lists}{Two colored multisets on a chief section}{Affine transport with multiplicities}{lem:basics-linear-sparse}
\Procedure{Simple quotient on triples}{A simple quotient of sufficiently large least index}{All orbits of the kernel on triples moved by the quotient}{cor:basics-triples-single}
\Procedure{Removing a denominator}{Coset labels with an invisible normal subgroup}{Comparison on the same domain with trivial denominator}{lem:basics-implicit-denominator}
\Procedure{Positioned table}{Transported tags and their local entries}{Simultaneous tests by ordinary string comparisons}{lem:basics-implicit-diagonal}
\Procedure{Child symbols}{A prefix and a child at a nonabelian chief layer}{An encoding by graphs or symbols with small local action}{lem:basics-implicit-nonabelian}
\Procedure{Occupied cosets}{Lists of coset labels at mixed width}{Weighted transport with the original preimages}{thm:basics-implicit-implicit}
\AlgorithmBlock{Finding and comparing the alphabets}
\Procedure{Address records}{A transported set of distinct addresses}{A presentation with one forced record per address}{lem:alternating-encodings-address}
\Procedure{Output occurrences}{Lists of vertices and their values, indexed by old addresses}{Two literal comparisons keeping repeated uses of a vertex consistent}{lem:alternating-encodings-occurrences}
\Procedure{Forgetting trial marks}{A covering family of directed comparisons}{The directed answer on the original points}{lem:alternating-encodings-union}
\Procedure{Alternating coordinates}{An outer question of large cap}{A chief factor with letters read from pairs of triples}{lem:alternating-axes-chart}
\Procedure{Parity constraints}{Local isomorphism tables without signs}{Joint comparison with the required relative signs}{lem:alternating-axes-join}
\Procedure{Stable palette}{Selected tuple colors on several alphabets}{Compatible colors of shorter and longer tuples}{def:alternating-palette-stable}
\Procedure{First nonconstant color}{A nonconstant selected table}{A transported partition or a reduction of the full table comparison}{prop:alternating-palette-stable}
\AlgorithmBlock{Simultaneous tests}
\Procedure{Visible orbits}{Test group, inspected domains and addresses}{New slice and the kernel on the unread addresses}{lem:alternating-tests-positions}
\Procedure{Comparing packs}{All placements on both sides}{A nonuniform axis with the placement colors, or the final groups $J_D$}{lem:alternating-rounds-round}
\Procedure{Agreement on all axes}{Final groups in the uniform case}{One table comparison with signs and at most one continuation}{lem:alternating-rounds-normalize}
\AlgorithmBlock{Small neighborhoods and sparse relations}
\Procedure{Root propagation}{Neighbor comparisons and one prescribed image}{A rooted comparison with the same cap bound}{lem:alternating-neighborhoods-propagation}
\Procedure{Local graphs}{A small valency or the required cell degrees}{Comparison of the selected table using fresh requests}{prop:alternating-neighborhoods-anchor}
\Procedure{Column selection}{The source bit matrix in the sparse case}{Source columns chosen by conditional expectation}{lem:alternating-decoding-sample}
\Procedure{Recovery of the rows}{A selected table in the sparse case with pins}{All maps of the table}{prop:alternating-decoding-decode}
\Procedure{Pruning at an anchor}{A dense relation on distinct letters}{A graph comparison or a law with bounded pair density}{lem:alternating-anchor-prune}
\Procedure{Cover by two reads}{A set of letters of the specified density}{Pairs allowing recovery of the rest by two reads of the relation}{lem:alternating-anchor-cover}
\AlgorithmBlock{From triples to a group table}
\Procedure{Smoothing}{The pruned law on triples}{Marks and a measure with small row deficit}{lem:alternating-smoothing-smooth}
\Procedure{Hierarchy}{Point and triple measures, $L_*$ and $D$}{A growth choice or nested partitions for the lists of marks}{lem:alternating-partitions-hierarchy}
\Procedure{Subtotal prediction}{Leaves and total of a tree}{Most probable subtotal or a failure symbol}{def:alternating-patterns-pattern}
\Procedure{Shared site}{Patterns from a good list and level}{A marked site giving small errors of the partial operation}{prop:alternating-decoration-orient}
\Procedure{Abelian completion}{A weighted commutative partial operation with the required error bounds}{Group table and injection of the kept letters}{thm:alternating-completion-table}
\Procedure{Weighted sites}{Rational point and triple measures with pair bounds and small mass loss}{Marks yielding growth or a group table with site labels}{thm:alternating-sites-sites}
\Procedure{Maps of a table}{Finite abelian groups given by addition}{Generators and isomorphism coset}{lem:alternating-sites-abelian}
\AlgorithmBlock{Enlargement and return to the alphabet}
\Procedure{Choice of units}{A closed set with its marks}{A stopping decision, a larger closure or a table choice}{prop:alternating-growth-growth}\noalign{\nobreak}
\Procedure{Releasing roots}{Local comparisons with the roots specified}{All allowed maps of the enlargement}{lem:alternating-closure-release}
\Procedure{Agreement over sites}{Local objects and a group table with site labels}{Maps inducing one common map on the old set}{prop:alternating-host-host}
\Procedure{Return to all letters}{Comparison on the reached set for a trial of the marks}{Comparison including all the unreached letters}{lem:alternating-dense-finish}
\Procedure{Alphabet structures}{Family of selected tables}{Local structures with all their maps}{thm:alternating-local-local}
\Procedure{Outer reduction}{A starting question}{Complete answer using the single scale for small caps}{thm:alternating-recursion-outer}
\Procedure{Graph reduction}{Two graphs}{Comparison via the outer reduction}{thm:alternating-graph-graph}
\AlgorithmBlock{Shared maps and private choices}
\Procedure{Packet recognition}{A clause on boundedly many addressed operands}{An equivalent packet test with a unique extension to the records}{lem:interfaces-records-recognition}
\Procedure{Stationary levels}{A transitive action or quotient and its normal kernel}{Greatest stationary equivalence refining the kernel orbits}{lem:interfaces-paths-stationary}
\Procedure{Affine directions}{One original transitive family}{Path presentation with linear parts prescribed by the top}{lem:interfaces-paths-paths}
\Procedure{Inner actions}{Simple charts with independent inner actions and supplements}{Normalized maps preserving the whole image modulo $L$}{lem:interfaces-paths-transport}
\Procedure{Full lifts}{Exterior maps and admissible child fibers}{A representative and generators on all coordinates}{lem:interfaces-products-returned}
\Procedure{Private translations}{A comparison before a zero test}{A quotient condition on the exterior}{lem:interfaces-products-eliminate}
\Procedure{Affine origins}{Completed tests and a coprime action}{Origins for testing the displacements on each selector}{lem:interfaces-hall-origins}
\Procedure{Successive quotients}{An affine comparison with an invariant flag}{Point comparisons on the successive directions}{lem:interfaces-cover-successive}
\AlgorithmBlock{Vector tables and restrictions of the action}
\Procedure{Extension of vector maps}{Two short lists with matching linear and form data}{Extension of the prescribed images to the full group}{lem:matrix-geometry-extension}
\Procedure{Vector readings}{Colorings on a short orbit with noninvariant target}{Necessary vector tables with target still moved by $E$}{lem:matrix-cosets-vector-reading}
\Procedure{Isometry equation}{Algebra with involution and a self-adjoint unit $b$}{The full coset solving $u^*u=b$ or an empty answer}{thm:matrix-adjoint-lift}
\Procedure{Transport of objects}{Two specifications and a subgroup of the classical product}{Complete transporter in the subgroup}{thm:matrix-objects-transporter}
\Procedure{Refinement on vectors}{Named tables and the initial linear and form data}{Stable colors or an earlier target output}{lem:matrix-spans-stability}
\Procedure{Graph marks}{Current spans, local map classes and global maps}{Marks on graphs and on single directions}{lem:matrix-graphs-median}
\Procedure{Test for ordinary spans}{Refined vector data}{A target output or ordinary linear spans on short tuples}{thm:matrix-growth-ordinary}
\AlgorithmBlock{From density to a complete matrix comparison}
\Procedure{Equivariant subspace}{A set with a given difference bound}{A subspace with bounds on both sides of its dimension}{lem:matrix-periods-periods}\noalign{\nobreak}
\Procedure{Geometric target}{Short named vector tables with target moved by $E$}{A permitted output, possibly a family of branches}{thm:matrix-cells-target}
\Procedure{Large quotient}{A subgroup of the joint image}{A proper subgroup for coset branching with a decrease in $\Psi$ or $\Phi$, or a quotient containing the elementary product}{thm:matrix-detection-detect}
\Procedure{Fiber correction}{An action on tables over fibers}{Coordinates with constant or bounded-degree corrections}{lem:matrix-corrections-normalize}
\Procedure{Fourier comparison}{A transitive family in the Fourier case}{Conditions on the same group for the transformed tables}{lem:matrix-phases-phase}
\Procedure{Degree descent}{Equal-characteristic tables after matching the Fourier data}{Exact comparison by descending degree}{lem:matrix-phases-lower}
\Procedure{Nilpotent kernel}{A kernel comparison of ordinary tables}{Exact cross-comparison or a necessary vector comparison with its source translation}{thm:matrix-reductions-kernel}
\Procedure{Matrix strings}{Point colors and the paired matrix input}{All allowed color transports and both stabilizers}{thm:matrix-matrix-strings}
\AlgorithmBlock{Compact groups and occupied labels}
\Procedure{Anchored orbit}{A subgroup of $G_{\mathrm{in}}$ fixing the anchor}{One cover retaining the action on points and all prime coordinates}{thm:core-residual-anchor}
\Procedure{Compact strings}{A compact group acting on the string positions}{Complete string transport within the compact comparison budget}{thm:core-retained-ordinary}
\Procedure{Compact intersection}{Two cosets under the compact bounds}{Intersection with representatives lifted}{cor:core-retained-diagonal}
\Procedure{Occupied labels}{Typed cosets in the compact group with multiplicities}{All maps preserving the weighted lists}{lem:core-auxiliary-occupied}
\Procedure{Mixed comparison}{Weighted cosets or positioned objects with the two actions}{Complete comparison under the joint group}{thm:core-mixed-occupied}
\AlgorithmBlock{Crossing nonalternating factors}
\Procedure{Outer classes}{A high simple section $S$ in its chart and $S\Le F\Le\Aut(S)$}{A small subgroup meeting every outer class present}{lem:core-charts-supplement}
\Procedure{Chart cuts}{A current layer and the original point action}{Decoders and restrictions retaining the required quotient}{lem:core-series-cut}
\Procedure{Ordinary star}{A prescribed move of an axis}{Comparison of the strings on the corresponding stars}{lem:core-progress-promotion}
\Procedure{Above a layer}{Ordinary strings with the specified trivial action}{Complete comparison using an advanced call in each direction}{lem:core-above-above}
\Procedure{Consistent links}{Links between simple axes including a nontrivial one}{A necessary proper restriction or failure}{lem:core-links-linked}
\Procedure{Alternatives at a layer}{Full comparisons on the stars}{Failure, restart, second actions or source correctors}{thm:core-exhaustion-alternatives}
\Procedure{Temporary star}{A specified axis move at a later layer}{Comparison with low kernel and lifts to the original group}{lem:core-controllers-direct}
\Procedure{Nonalternating factors}{An entrance in either mode}{Complete comparison using terminal requests}{thm:core-stars-driver}
\AlgorithmBlock{From prefixes to equations between frames}
\Procedure{Narrowing}{Whole observations of the given scope}{Restriction to their attained projections}{lem:literal-prefix-narrow}
\Procedure{Central descent}{A legal table with nilpotent ambiguity modulo a legal normal subgroup}{Maps satisfying the legal table after successive translation tests}{lem:literal-prefix-blind}
\Procedure{Affine return}{Projected test and the original affine action}{Exact zero test on the original space}{prop:literal-affine-affine-return}
\Procedure{Coprime ambiguity}{Affine packet with $m(A)=1$ and $m(B)$ a nilpotent $p'$-group}{Reduction of the packet comparison}{prop:literal-packets-coprime}
\Procedure{Chief section}{Permanent legal table of a local comparison}{Preparation of a critical section or progress on the table}{lem:literal-packets-chief}
\Procedure{Frames}{A stable family of nonabelian incidences}{Faithful frames on retained letters}{lem:literal-frames-frames}
\Procedure{Equations on frames}{Full projections of the legal images}{An oriented graph with frame equations}{lem:literal-links-construction}
\Procedure{Partial anchor}{An oriented edge and proposed image}{Comparison retaining the tail frame and actions on names}{lem:literal-links-arrival}
\Procedure{Local and shared maps}{Local-map task or shared linear readings}{Solution at the given height from the stated lower operations}{cor:literal-links-progress}
\AlgorithmBlock{Retaining the maps of a literal comparison}
\Procedure{Reference observations}{A history of the comparison}{Reference system and its envelope with the required projections}{prop:literal-state-boundary}
\Procedure{Generated extension}{Generated input with the indicated compact and second coordinates}{Full comparison using the first affine operation}{cor:literal-state-medium}
\Procedure{Field case}{Pure translation entrance, envelope action and top projection}{Trivial $R$, or whether $Q$ moves any class in $I/T^+$}{lem:literal-field-detector}
\Procedure{Public image}{A field entrance before the new zeros}{Presentation on the public observations}{prop:literal-field-representation}
\Procedure{Reconstruction}{Consistent joint readings satisfying the stated local tests}{A map of the literal envelope realizing the joint public values}{lem:literal-physical-recognize}
\Procedure{Return from sublists}{Selected comparisons and the two inputs at this height}{Zero comparison on the entering system}{lem:literal-kernel-selection}
\Procedure{Literal extension}{An action with literal kernel, given the field and coefficient operations}{String comparison and both groups with full preimages}{thm:literal-kernel-kernel}
\AlgorithmBlock{From lists to a test on a simple quotient}
\Procedure{Cyclic spaces}{Listed groups, joint projective labels and a commuting algebra}{All labels carrying one cyclic space to the other}{lem:coefficients-products-maximum}
\Procedure{One extra factor}{Affine points or projective subspaces in the listed coordinates}{Complete comparison on the actual cover}{thm:coefficients-products-product}
\Procedure{Supported groups}{A classical model and the permitted omissions}{Enumeration of the indicated supports}{lem:coefficients-frames-enumerate}
\Procedure{Common weight}{A nonzero module for factors in other characteristics}{An extension field and nonzero weight space with supported groups}{thm:coefficients-symbols-symbol}
\Procedure{Preparing slots}{A direction with a permutation witness flag}{Finer flag and translated test spaces for its grades}{lem:coefficients-slots-prepare}
\Procedure{Primitive actions}{A specified slot of the refined flag}{A record of the primitive actions at the slot}{lem:coefficients-slots-companion}
\Procedure{One fine value}{Aligned slot and genuine offsets}{Comparison of the value under the allowed maps}{lem:coefficients-slots-whole-fine}
\AlgorithmBlock{The three coefficient operations}
\Procedure{Choice of a letter}{A simple dual with its effective group}{A subgroup $J_a$ of bounded index with $\cA^{J_a\cap N}\ne0$}{lem:coefficients-opposite-point}
\Procedure{Paired tensor tags}{Weight space and the two families of supported actions}{Transported tags and their test spaces}{lem:coefficients-opposite-span}
\Procedure{Central product}{A section with the required linear quotient and actual affine offsets}{Complete affine point comparison}{thm:coefficients-centralizer-terminal}
\Procedure{Simple direction}{Two vectors and any allowed subcoset of the effective group}{Linear transporter and its actual preimages}{thm:coefficients-tensors-linear}
\Procedure{Displacements}{An affine action on a simple quotient for the alignment}{Affine point transporter}{lem:coefficients-ascent-simple}
\Procedure{Assembly at slots}{An affine operation}{Reduction to comparisons on prescribed positions}{thm:coefficients-ascent-positions}
\Procedure{Generated kernel}{A fine normal subgroup with medium compact quotient}{String comparison in the given subcoset}{thm:coefficients-generated-generated}
\Procedure{Medium strings}{Ordinary strings in the medium case}{Complete comparison}{thm:coefficients-generated-strings}
\Procedure{Occupied values}{Lists with multiplicities at an aligned pair of tags}{Comparison under the cover}{lem:coefficients-marginal-list}
\Procedure{Compact palette}{Maps or binary relations between the two coordinate sets}{Exact transporter in the joint group}{lem:coefficients-medium-palette}
\Procedure{Implicit labels}{Rows carrying cosets of specified types}{Complete transport of the assignment}{thm:coefficients-rows-rows}
\Procedure{Prescribed positions}{Positioned object data with both coordinates acting}{All allowed transports of the objects}{thm:coefficients-positions-positions}
\Procedure{General affine action}{Compact first and medium second coordinate with the permutation witness, fine kernel and support bound}{Complete comparison of the two points}{thm:coefficients-singleton-singleton}
\AlgorithmBlock{Calculations with paired frames}
\Procedure{Paired completion}{A signed mark in the given space}{A containing paired frame of minimum rank}{lem:chart-frames-completion}*
\Procedure{Canonical restriction}{A node and a larger admissible mark}{Perfect terminal with unchanged moving count}{lem:chart-nodes-canonical-restriction}
\AlgorithmBlock{The comparisons on selected sublists}
\Procedure{Inner actions on factors}{The joint top acting on $Q/Z(Q)$ at a moving entrance}{The subgroup acting by inner automorphisms and its coset representatives}{lem:return-marked-outer}
\Procedure{Stationary subsets}{Original group action with the indicated readings}{The subsets $J_x^+$ and data for the corresponding comparisons}{lem:return-stars-ranks}
\Procedure{List enumeration}{Length allowances and the entering domains}{Selected lists and indexed copies with the stated size bounds}{lem:return-dispatch-population}
\Procedure{Row spaces}{One entrance and the comparison data}{Row spaces for the projected tests and the ordered return}{lem:return-dispatch-local}
\Procedure{Field operation}{Literal histories with the hereditary row input}{All four field conclusions}{thm:return-dispatch-field-output}
\AlgorithmBlock{Returning to the original graphs}
\Procedure{Field comparison}{Original literal comparison at the common scale}{Field operations with the chosen list lengths}{cor:paths-entry-operation}
\Procedure{Literal strings}{Literal entrance satisfying the alternating bound}{Complete comparison at cost $2^{O_A(k^2/x)}$}{prop:assembly-calls-directions}
\Procedure{Small alternating degree}{Small-cap request after the outer reduction}{Exact answer on the initial domains of that request}{cor:assembly-calls-exit}
\end{ProcedureList}

\IndexHeading{Subject index}{idx:subject}
\begingroup
\small
\setlength{\columnsep}{24pt}
\begin{multicols}{2}
\raggedcolumns
\SubjectLetter{A}
\Topic{Abelian completion}{thm:alternating-completion-table}
\TopicPair{Abelian exposure}{def:flags-rows-exposure}{eq:exposure-rows}
\Topic{Abelian group table, maps}{lem:alternating-sites-abelian}
\Topic{Absolute padding exponent}{lem:alternating-recursion-lengths}
\Topic{Activation of local solutions}{lem:horizontal-affine-solutions}
\Topic{Activation of names}{def:flags-lifts-start}
\TopicPair{Active coefficients}{def:horizontal-obstruction-active}{lem:horizontal-obstruction-activation}
\Topic{Active roles and stored copies}{lem:literal-state-retained}
\TopicPair{Active set}{def:alternating-ports-literal}{def:alternating-ports-instance}
\TopicPair{Actual denominator}{def:horizontal-systems-literal}{lem:horizontal-systems-first-diagrams}
\TopicPair{Actual kernel of a letter system}{lem:horizontal-letters-tested}{lem:horizontal-letters-regeneration}
\Topic{Actual pin}{def:literal-field-augmented}
\Topic{Additional labels at entry}{lem:paths-addresses-labels}
\Topic{Additive stage}{lem:paths-locality-step}
\Topic{Address}{def:interfaces-model-roles}
\Topic{Address records}{lem:alternating-encodings-address}
\Topic{Adjacency under a vertex permutation}{eq:adjacency}
\Topic{Adjoint cocycle}{lem:chart-thin-adjoint}
\TopicPair{Adjoint equation}{def:matrix-adjoint-adjoint}{thm:matrix-adjoint-lift}
\Topic{Admission rank}{def:return-sizes-reserve}
\TopicPair{Advanced call}{def:core-above-calls}{lem:core-above-above}
\Topic{Affected point}{lem:alternating-packing-index}
\Topic{Affine comparison, sparse lists}{lem:basics-linear-sparse}
\TopicPair{Affine origin}{lem:private-average}{lem:interfaces-hall-origins}
\TopicPair{Affine prefix}{def:chart-orbits-prefix}{lem:chart-orbits-virtual}
\TopicPair{Affine tag}{eq:readings-tag}{fig:readings-tag}
\TopicPair{Affine transport under a central product}{def:coefficients-centralizer-section}{thm:coefficients-centralizer-terminal}
\Topic{Agreement on all pairs}{rem:return-ordered-pair}
\Topic{Algorithms on permutation sections}{sec:external-permutations}
\TopicPair{Aligned slot}{def:coefficients-residual-aligned}{lem:coefficients-residual-effective}
\Topic{Alignment with a basis}{lem:flags-private-alignment}
\TopicPair{Allowed edges}{def:chart-free-edges}{lem:chart-free-descent}
\TopicPair{Allowed maps}{def:basics-model-transport}{eq:two-sides}
\TopicPair{Allowed terminal}{def:flags-lifts-start}{thm:flags-lifts-retention}
\TopicPair{Alphabet of a factor}{def:alternating-axes-axes}{lem:alternating-axes-chart}
\Topic{Alphabet size}{def:alternating-ports-scale}
\TopicPair{Alternating bound}{def:basics-model-cuts}{tab:cuts}
\TopicPair{Alternating degree}{def:basics-primitive-mixed}{lem:basics-primitive-heredity}
\TopicPair{Alternating flag operator}{def:flags-arrays-flag-operator}{lem:flags-arrays-idempotent}
\TopicPair{Alternating support}{lem:basics-primitive-large-alt}{lem:basics-primitive-index}
\Topic{Ambient relations}{lem:horizontal-obstruction-zero-chains}
\TopicPair{Anchor, triples at}{def:alternating-anchor-raw}{lem:alternating-anchor-prune}
\Topic{Arriving span}{def:horizontal-ordinary-bounds}
\TopicPair{Assembly of affine slots}{lem:coefficients-ascent-aligned}{thm:coefficients-ascent-positions}
\TopicPair{Atom of a fixed-scalar interval}{def:chart-parents-interval}{lem:chart-parents-equal-interval}
\TopicPair{Attachment}{def:interfaces-products-exterior}{def:interfaces-products-child}
\TopicPair{Attained compact coordinate}{cor:return-sizes-structure}{lem:return-sizes-retained}
\Topic{Attained image}{def:basics-model-cover}
\Topic{Attained narrowing}{def:interfaces-model-joint}
\Topic{Augmentation ideal, nilpotence}{lem:chart-radical-nilpotent}
\Topic{Augmentation power}{lem:flags-covering-line-norms}
\TopicPair{Automorphism groups of the input graphs}{sec:result}{sec:assembly-theorem}
\Topic{Automorphisms of classical groups}{loc:external-classical}
\Topic{Auxiliary unknown}{lem:flags-rows-auxiliary}
\Topic{Avoiding a signed mark}{lem:flags-arrays-large-mark}
\TopicPair{Axis of a chief factor}{def:alternating-axes-axes}{lem:alternating-axes-chart}
\SubjectLetter{B}
\TopicPair{Bare path address}{def:paths-model-blocks}{eq:schedule-conditional}
\Topic{Base for chart maps}{lem:interfaces-records-bases}
\TopicPair{Biased functional}{def:matrix-entropy-spectrum}{prop:matrix-entropy-spectrum-size}
\TopicPair{Binary encoding of tuple colors}{lem:basics-mixed-giant}{sec:external-strings}
\Topic{Binary string transport}{sec:external-strings}
\TopicPair{Binary tree of subtotals}{def:alternating-patterns-tree}{lem:alternating-patterns-trees}
\TopicPair{Bit complexity}{eq:main}{sec:assembly-theorem}
\Topic{Block size for moments}{def:flags-injections-block}
\TopicPair{Block tori}{def:chart-thin-blocks}{lem:chart-thin-weights}
\Topic{Block tree}{def:chart-correction-allowance}
\TopicPair{Bound for a join}{def:chart-gauge-parameters}{thm:chart-gauge-gauge}
\Topic{Bounded rank, additive spaces}{lem:basics-classical-compression}
\TopicPair{Bounded spans}{def:matrix-spans-refinement}{def:matrix-spans-slow}
\TopicPair{Bracket tree}{def:chart-gauge-tree}{lem:chart-gauge-commutator-tree}
\Topic{Branch answers}{thm:basics-model-answer}
\Topic{Branch split}{lem:paths-locality-end}
\SubjectLetter{C}
\Topic{Canonical kernels}{lem:chart-boundaries-product}
\Topic{Canonical restriction}{lem:chart-nodes-canonical-restriction}
\Topic{Centered function on triples}{cor:basics-triples-centered}
\Topic{Centered rows}{def:alternating-scalar-columns}
\TopicPair{Central descent}{def:literal-prefix-translation}{lem:literal-prefix-blind}
\TopicPair{Central product}{def:basics-linear-component}{lem:basics-linear-components}
\Topic{Centrality in positive weights}{lem:chart-lie-evaluations}
\TopicPair{Chains of flats}{def:chart-free-diagram}{lem:chart-free-diagram}
\TopicPair{Chains with coefficients}{def:flags-interval-chains}{lem:flags-interval-prism}
\TopicPair{Change of lift}{def:return-lift-comparison}{thm:return-lift-change}
\TopicPair{Chart cut}{def:core-series-charts}{lem:core-series-cut}
\TopicPair{Chief series}{thm:basics-groups-operations}{loc:external-chief}
\TopicPair{Choice of constants}{lem:assembly-scale-absorption}{cor:assembly-scale-lengths}
\Topic{Classical groups}{def:basics-classical-models}
\TopicPair{Clause}{def:interfaces-records-packet}{lem:interfaces-records-recognition}
\TopicPair{Clearing both signs}{lem:flags-cycles-block-ideal}{lem:flags-cycles-controlled-shears}
\Topic{Clipping pair masses}{lem:alternating-smoothing-delete}
\TopicPair{Closed walks}{lem:literal-links-walk}{prop:literal-links-full}
\Topic{Closure on a boundary}{def:chart-gauge-flat}
\TopicPair{Cocycle at fixed positions}{def:matrix-readings-quotient}{lem:matrix-readings-exact}
\TopicTriple{Coefficient comparisons}{def:interfaces-contracts-comparison}{thm:coefficients-cost-cost}{tab:medium-order}
\Topic{Coinvariants of private rows}{thm:flags-private-private-width}
\Topic{Collisions in a partial operation}{def:alternating-completion-permutations}
\TopicPair{Column profile}{def:alternating-decoding-profile}{prop:alternating-decoding-decode}
\TopicPair{Common fixing subgroup}{def:flags-rows-row-condition}{lem:flags-rows-derived}
\TopicPair{Common moving label}{lem:chart-sections-extend}{sec:boundary-obstruction}
\TopicPair{Common normalizer}{lem:chart-boundaries-exchange}{thm:chart-boundaries-boundary-chart}
\Topic{Commutator}{def:basics-model-sections}
\TopicPair{Commuting field of a layer}{def:matrix-dimension-layers}{lem:matrix-dimension-restriction}
\Topic{Compact group, degree and order}{def:basics-model-compact}
\TopicPair{Compact palette}{lem:coefficients-medium-palette}{eq:medium-palette}
\TopicPair{Compact string comparison}{thm:core-retained-ordinary}{thm:core-auxiliary-auxiliary}
\Topic{Comparable weights}{lem:alternating-completion-core}
\TopicPair{Comparison at small alternating degree}{prop:assembly-calls-directions}{cor:assembly-calls-exit}
\Topic{Compatibility from first homology}{thm:horizontal-obstruction-compatibility}
\TopicPair{Compatible arrays}{def:chart-simplicial-grid}{lem:chart-simplicial-grid-choice}
\TopicPair{Compatible history}{def:return-ordered-history}{thm:return-ordered-ordered}
\TopicPair{Compatible intermediate frames}{fig:three-inputs}{def:flags-normalizer-intermediate}
\Topic{Complementary summand}{lem:coefficients-symbols-complement}
\TopicPair{Complementary support}{def:chart-frames-frame}{lem:chart-frames-completion}
\TopicPair{Complete answer}{def:basics-model-transport}{eq:two-sides}
\TopicPair{Component tree}{def:chart-tuples-tree}{lem:chart-tuples-tuple-group}
\Topic{Compression at an anchor}{lem:flags-normalizer-fixed-vertex}
\Topic{Compression of an inclusion}{lem:horizontal-germs-compression}
\Topic{Computation of the row spaces}{lem:return-dispatch-local}
\Topic{Conditional expectation}{lem:alternating-decoding-sample}
\Topic{Conditional orbit}{lem:literal-physical-conditional}
\TopicPair{Conditional orbit on the original domain}{def:paths-addresses-points}{lem:paths-addresses-conditional}
\TopicPair{Consecutive equal maxima}{def:matrix-growth-plateau}{lem:matrix-growth-overlap}
\TopicPair{Consistent links}{def:core-links-links}{lem:core-links-linked}
\TopicPair{Constants, order of choice}{rem:basics-model-uniform}{sec:algorithm-absorption}
\TopicPair{Constructive membership}{thm:basics-groups-operations}{loc:external-membership}
\Topic{Continuation after agreement}{lem:alternating-rounds-normalize}
\Topic{Continuation of a table of words}{lem:chart-correction-inheritance}
\TopicPair{Coprime action}{def:interfaces-hall-data}{lem:interfaces-hall-centralize}
\Topic{Coprime ambiguity}{prop:literal-packets-coprime}
\Topic{Corrected lift}{lem:interfaces-cover-cover}
\TopicPair{Corrected table}{def:matrix-corrections-table}{lem:matrix-corrections-normalize}
\Topic{Correction after separate witnesses}{lem:literal-kernel-selection}
\Topic{Correction on two chains}{thm:chart-correction-correction}
\TopicPair{Correlation on a geometry class}{def:matrix-cells-slice}{lem:matrix-cells-correlation}
\TopicPair{Correspondence with earlier reductions}{sec:external-reductions}{tab:external-method}
\Topic{Coset intersection}{cor:core-retained-diagonal}
\TopicPair{Coset label}{def:basics-implicit-data}{thm:basics-implicit-implicit}
\Topic{Cost of copied domains}{lem:return-dispatch-population}
\TopicPair{Cost of one block}{def:paths-rates-scale}{lem:paths-rates-block}
\Topic{Counting ancestors}{lem:chart-intervals-ancestor-bound}
\TopicPair{Counting parents}{lem:chart-boundaries-line}{lem:chart-boundaries-parent-count}
\TopicPair{Coverage outside a star}{lem:return-decorated-pair}{thm:return-decorated-coverage}
\TopicPair{Critical chief section}{lem:literal-packets-chief}{prop:literal-packets-active}
\TopicPair{Cross-comparison}{def:basics-model-transport}{eq:two-sides}
\TopicPair{Curtis connectivity}{prop:chart-simplicial-Curtis}{loc:external-curtis}
\TopicPair{Cutoff for a germ}{lem:horizontal-affine-one-germ}{fig:two-shifts}
\TopicTriple{Cyclic space}{def:coefficients-products-labels}{lem:coefficients-products-maximum}{sec:external-lists}
\SubjectLetter{D}
\TopicPair{Decorated input}{def:alternating-decoration-labels}{lem:alternating-decoration-independent}
\Topic{Decrease on imposing an object}{lem:matrix-objects-drop}
\Topic{Degree descent}{lem:matrix-phases-lower}
\Topic{Degree over the prime field}{def:flags-gram-functions}
\Topic{Denominator of a section}{def:basics-model-cover}
\Topic{Dense comparison}{prop:alternating-dense-dense}
\TopicTriple{Depth of an earlier word}{lem:literal-physical-depth}{lem:paths-rates-depth}{eq:radii-expand}
\Topic{Derived cutoff for correction}{def:chart-correction-cutoff}
\Topic{Derived series}{def:basics-model-sections}
\Topic{Descent of the comparison on lists}{loc:external-descent}
\Topic{Designated reference}{prop:literal-state-boundary}
\Topic{Dickson invariant}{lem:basics-classical-parity}
\TopicPair{Difference group at a key}{def:chart-tuples-loop}{lem:chart-tuples-loop-difference}
\TopicPair{Dimension charges}{def:matrix-dimension-charges}{cor:matrix-dimension-decreasing}
\TopicPair{Disagreement of two affine conditions}{eq:ranks-disagreement}{eq:ranks-exchange}
\TopicPair{Disjoint cycle width}{def:flags-cycles-width}{lem:flags-cycles-exact}
\TopicPair{Disjoint cycles}{def:basics-cycles-cycles}{lem:basics-cycles-count}
\TopicPair{Displacement of a section}{def:chart-sections-common}{lem:chart-sections-displacement}
\TopicPair{Dyadic choice}{def:assembly-scale-parameters}{lem:assembly-scale-arithmetic}
\SubjectLetter{E}
\TopicPair{Earlier bounds}{sec:prior}{sec:external-reductions}
\Topic{Earlier test in another characteristic}{lem:paths-components-other}
\Topic{Earlier whole reading}{lem:literal-physical-higher}
\Topic{Eighteen-tuples}{lem:basics-residual-transfer}
\Topic{Elementary abelian chief factor}{lem:basics-linear-witness}
\Topic{Elementary matrix presentation}{prop:chart-literature-elementary}
\TopicPair{Elementary prefix transition}{def:coefficients-marginal-level}{lem:coefficients-marginal-copies}
\Topic{Elimination of private variables}{eq:intro-rows}
\TopicPair{Energy decrease}{def:alternating-smoothing-move}{lem:alternating-smoothing-energy}
\TopicPair{Enlargement of a literal object}{def:alternating-closure-expansion}{prop:alternating-closure-stages}
\Topic{Enlarging a scalar mark}{lem:chart-intervals-index}
\Topic{Entire ordered selector}{lem:return-labels-word}
\TopicPair{Entropy gain}{lem:matrix-entropy-stability}{lem:matrix-entropy-gain}
\TopicPair{Entropy loss}{def:alternating-exchange-budget}{lem:alternating-exchange-recover}
\TopicPair{Entry into a child}{lem:paths-visibility-old}{lem:paths-visibility-child}
\TopicPair{Entry of a word}{def:literal-physical-birth}{lem:literal-physical-depth}
\TopicPair{Equal images on a retained source}{def:paths-scope-names}{lem:paths-scope-image}
\Topic{Equivariant subspace}{lem:matrix-periods-periods}
\TopicPair{Equivariant test on placements}{def:flags-moments-test}{thm:flags-moments-test}
\Topic{Evaluation at the zero matrix}{lem:flags-gram-spare}
\TopicPair{Exactness on a rank interval}{thm:flags-lifts-interval}{cor:flags-lifts-transport}
\Topic{Example with four slots}{sec:kernel-selection}
\TopicPair{Exceptional subspace}{lem:flags-covering-one-exception}{lem:flags-covering-exception}
\Topic{Exclusions at entry}{lem:return-sizes-margins}
\Topic{Exponents for full and short intervals}{sec:algorithm-gain}
\TopicPair{Extension cells}{def:matrix-spans-refinement}{def:matrix-spans-slow}
\Topic{Extensions of a pointwise stabilizer}{thm:chart-extensions-ordinary-extensions}
\TopicPair{Exterior}{def:interfaces-products-exterior}{def:interfaces-products-child}
\TopicPair{Extra factor}{def:coefficients-products-coordinates}{thm:coefficients-products-product}
\TopicPair{Extra pointer}{lem:paths-differences-chains}{lem:paths-differences-step}
\SubjectLetter{F}
\TopicPair{Factorization of deep terms}{lem:chart-finite-prefix}{thm:chart-finite-finite-supply}
\Topic{Field block}{def:return-sizes-field}
\TopicPair{Field comparison}{thm:return-dispatch-field-output}{cor:paths-entry-operation}
\TopicPair{Field entrance}{def:literal-field-entrance}{lem:literal-field-detector}
\TopicTriple{Field output}{def:literal-field-field-output}{thm:paths-entry-rows}{cor:paths-entry-operation}
\TopicPair{Field type}{def:flags-type-field-type}{lem:flags-type-type-rules}
\TopicPair{Final choice at one occurrence}{lem:paths-differences-protected}{lem:paths-differences-correction}
\Topic{Fine generated kernel}{thm:coefficients-generated-generated}
\TopicPair{Fine group}{def:basics-model-cuts}{tab:cuts}
\Topic{Fine second coordinate}{cor:coefficients-fine-fine}
\Topic{Finite duality}{lem:flags-rows-characters}
\TopicPair{First cohomology}{def:chart-thin-cocycle}{lem:chart-thin-cocycle-rules}
\TopicPair{First lists}{lem:horizontal-germs-first}{thm:horizontal-germs-first-lists}
\Topic{First moving coordinate}{lem:flags-private-fiber}
\Topic{Fitting subgroup}{lem:basics-groups-kernels}
\TopicPair{Fixed address}{def:literal-prefix-fixed}{lem:literal-prefix-narrow}
\Topic{Fixed origin}{lem:flags-witness-affine-origin}
\Topic{Flattening of suffixes}{lem:interfaces-products-suffix}
\Topic{Four supports}{lem:coefficients-frames-intersection}
\TopicPair{Fourier data}{def:matrix-phases-transform}{lem:matrix-phases-phase}
\TopicPair{Fourth moment}{def:alternating-scalar-thresholds}{lem:alternating-scalar-quartets}
\TopicTriple{Fourth root in the exponent}{lem:paths-rates-depth}{thm:paths-entry-rows}{sec:algorithm-gain}
\TopicPair{Fourth root in the running time}{tab:fourth-root}{sec:algorithm-gain}
\TopicPair{Fourth tensor power}{lem:coefficients-symbols-four}{thm:coefficients-symbols-symbol}
\TopicPair{Frame equation}{def:literal-links-link}{eq:simple-links}
\TopicPair{Frame for a natural group}{def:basics-classical-frame}{lem:basics-classical-single-frame}
\TopicPair{Frame of an incidence}{def:literal-frames-incidence}{lem:literal-frames-frames}
\Topic{Frattini criterion}{lem:chart-lie-frattini}
\Topic{Frattini subgroup}{lem:basics-groups-minimal}
\TopicPair{Free group}{sec:chart-simplicial}{lem:chart-simplicial-free-subgroup}
\Topic{Free stage}{lem:paths-locality-last}
\Topic{Fresh request}{def:alternating-palette-local}
\TopicPair{Frozen series}{lem:core-series-radical}{def:core-series-intervals}
\TopicPair{Full supported group}{def:coefficients-frames-support}{lem:coefficients-frames-product}
\TopicPair{Full test on a set of letters}{def:basics-mixed-test}{lem:basics-mixed-certificates}
\SubjectLetter{G}
\Topic{Generated extension}{cor:literal-state-medium}
\Topic{Generation before coinvariants}{lem:flags-cycles-coinvariants}
\TopicPair{Generation of a normalizer}{lem:flags-normalizer-torus}{thm:flags-normalizer-generation}
\Topic{Geometric target}{thm:matrix-cells-target}
\TopicPair{Germ}{def:horizontal-germs-germ}{lem:horizontal-germs-order}
\TopicPair{Germ projection}{def:horizontal-systems-projected}{lem:horizontal-systems-initial}
\TopicPair{Global lift of a local map}{def:matrix-graphs-maps}{lem:matrix-graphs-lift}
\TopicPair{Good list of marks}{def:alternating-exchange-coarse}{lem:alternating-exchange-coarse}
\TopicPair{Grade of an occurrence}{def:paths-schedule-birth}{lem:paths-schedule-separation}
\TopicPair{Graph isomorphism}{sec:result}{sec:assembly-theorem}
\TopicPair{Graph of an isomorphism between simple groups}{def:core-links-diagonal}{lem:core-links-diagonal}
\Topic{Greatest common descendant}{lem:chart-intervals-meet}
\TopicPair{Greatest common descendant, examples}{prop:ranks-lattice}{fig:rank-terminal}
\TopicPair{Growth choice}{def:alternating-partitions-weights}{lem:alternating-partitions-hierarchy}
\Topic{Growth on units}{prop:alternating-growth-growth}
\SubjectLetter{H}
\Topic{Hall subgroups at different positions}{lem:return-marked-sum}
\Topic{Heavy factor}{def:return-sizes-field}
\TopicPair{Heavy quartet}{def:alternating-scalar-thresholds}{lem:alternating-scalar-quartets}
\Topic{Heavy residual}{def:interfaces-contracts-support}
\Topic{Held vertices}{lem:alternating-dense-read}
\TopicPair{Hereditary row generation}{def:flags-rows-inheritance}{thm:flags-rows-hereditary}
\TopicPair{Hereditary row input}{def:return-dispatch-charge}{thm:paths-entry-rows}
\TopicPair{Hereditary support}{def:flags-private-heredity}{lem:flags-private-projection}
\TopicPair{High factor}{def:basics-model-cuts}{tab:cuts}
\TopicPair{High simple section}{def:core-charts-high}{lem:core-charts-sizes}
\Topic{Highest weight matrix coefficient}{eq:signed-highest-coefficient}
\Topic{History of a comparison}{def:literal-state-history}
\Topic{Hits in a row}{def:flags-covering-differences}
\TopicPair{Homogeneous witness}{def:paths-differences-homogeneous}{lem:paths-differences-coset}
\TopicPair{Homotopy lifting}{fig:prism}{lem:chart-simplicial-prism}
\Topic{Hyperbolic pair}{lem:basics-classical-parity}
\SubjectLetter{I}
\TopicPair{Immediate overgroup}{lem:chart-parents-equal-interval}{lem:chart-parents-immediate}
\TopicPair{Increment from one vector}{lem:matrix-spans-increment}{def:matrix-growth-plateau}
\Topic{Independent diagonal actions}{lem:alternating-rounds-agreement}
\Topic{Independent reserve}{lem:paths-entry-reserve}
\Topic{Independent translations}{lem:literal-affine-independent}
\Topic{Induction on fibers}{lem:flags-type-affine-induction}
\Topic{Inherited partitions}{def:basics-mixed-hierarchy}
\TopicPair{Inherited star}{def:paths-visibility-star}{lem:paths-visibility-inheritance}
\Topic{Initial joint image}{thm:paths-recovery-recognize}
\Topic{Inner automorphism test}{lem:basics-groups-kernels}
\TopicPair{Installed lengths}{def:return-dispatch-budget}{lem:return-dispatch-install}
\TopicPair{Integral cells at the base}{def:flags-lifts-cells}{lem:flags-lifts-cells}
\Topic{Integral products and joins}{lem:flags-interval-integral-tools}
\Topic{Intermediate cells}{lem:matrix-density-intermediate}
\TopicPair{Intersection of perfect subgroups}{sec:appendix-intersection}{fig:rank-terminal}
\Topic{Intrinsic columns}{def:paths-model-readout}
\Topic{Invisible plane}{def:flags-shifts-invisible}
\Topic{Invisible table}{cor:literal-prefix-blind}
\Topic{Irreducible comparison}{def:literal-packets-occurrences}
\Topic{Isotropic halves}{fig:halves}
\Topic{Isotypic summands}{lem:return-lift-isotypes}
\SubjectLetter{J}
\TopicPair{Join of pointwise stabilizers}{lem:chart-frames-join}{cor:chart-frames-minimal-mark}
\TopicPair{Joint action on disjoint tests}{def:alternating-packing-joint}{lem:alternating-packing-affected}
\TopicPair{Joint first readings}{def:horizontal-zero-joint}{lem:horizontal-zero-readings}
\TopicPair{Joint image of subnormal subgroups}{lem:literal-prefix-clifford}{lem:literal-prefix-joint-image}
\TopicPair{Joint observations}{def:return-system-side}{lem:return-system-public}
\TopicPair{Joint parity}{lem:alternating-axes-oriented}{lem:alternating-axes-join}
\TopicPair{Joint reading}{def:interfaces-model-reading}{def:interfaces-model-joint}
\Topic{Joint restriction}{thm:basics-model-answer}
\Topic{Joint translation correction}{lem:literal-affine-correct}
\Topic{Joint translation image}{lem:flags-names-translations}
\TopicPair{Joint witness for lifts}{def:flags-witness-affine-step}{eq:joint-witness}
\SubjectLetter{K}
\Topic{Kernel condition on matrix actions}{lem:matrix-parameters-kernels}
\TopicPair{Kernel of a linear action}{thm:basics-groups-operations}{loc:external-kernel}
\Topic{Kernel over the compact coordinate}{lem:interfaces-products-low}
\TopicPair{Kernel recognition}{def:basics-kernel-scope}{lem:basics-kernel-recognition}
\Topic{Kernels in the first lists}{lem:horizontal-affine-kernels}
\TopicPair{Killing rows on carriers of a signed line}{def:horizontal-activation-line}{thm:horizontal-activation-support}
\SubjectLetter{L}
\Topic{Large matrix quotient}{thm:matrix-detection-detect}
\TopicPair{Last-label cochains}{def:flags-chains-vertical}{lem:flags-chains-total}
\TopicPair{Layer of control}{def:core-controllers-controller}{lem:core-controllers-unique}
\Topic{Leading minors}{lem:flags-promotion-minor-degree}
\Topic{Least degree of a simple group}{lem:basics-classical-minimum}
\TopicTriple{Least proper index}{def:basics-model-sections}{lem:basics-classical-minimum}{lem:core-series-packing}
\TopicPair{Least witness mark}{def:flags-witness-support}{lem:flags-witness-least}
\TopicPair{Letter at an anchor}{def:horizontal-letters-letter}{lem:horizontal-letters-evaluation}
\TopicPair{Letter in a permutation representation}{lem:coefficients-opposite-point}{lem:coefficients-opposite-supported}
\Topic{Lift modulo the prime squared}{lem:chart-extensions-no-lift}
\Topic{Lift of an element}{def:basics-model-cover}
\Topic{Lift of small total rank}{lem:matrix-detection-lift}
\TopicPair{Lifts of one cohomology class}{def:horizontal-ordinary-target}{lem:horizontal-ordinary-lifts}
\TopicPair{Line in a simple module}{lem:basics-linear-weight-line}{lem:basics-linear-span}
\TopicPair{Linear ambiguity}{lem:interfaces-paths-commutant}{lem:interfaces-paths-paths}
\TopicPair{Literal cohomology}{def:horizontal-activation-diagram}{thm:horizontal-activation-cohomology}
\Topic{Literal envelope}{def:interfaces-model-system}
\TopicPair{Literal extension}{def:literal-kernel-extension-oracles}{thm:literal-kernel-kernel}
\TopicPair{Literal presentation}{def:alternating-ports-literal}{def:alternating-ports-instance}
\TopicPair{Literal terminal}{lem:assembly-calls-terminal}{lem:assembly-calls-oracles}
\Topic{Local injectivity}{lem:paths-schedule-injection}
\TopicPair{Local interval}{def:chart-boundaries-local}{lem:chart-boundaries-local}
\Topic{Local-map comparison}{cor:literal-links-progress}
\Topic{Local maps}{def:interfaces-model-task}
\Topic{Local structure on an alphabet}{thm:alternating-local-local}
\TopicPair{Locality of a remaining problem}{def:paths-locality-problem}{thm:paths-locality-local}
\TopicPair{Locality recurrence}{cor:horizontal-exposure-update}{cor:horizontal-exposure-total-output}
\Topic{Locality under duality}{lem:flags-rows-dual-generation}
\Topic{Localization on blocks}{lem:basics-primitive-localization}
\TopicPair{Logarithmic scale}{def:basics-model-scale}{def:assembly-scale-parameters}
\TopicPair{Lost corrections}{eq:two-remainders}{lem:return-ordered-filtration}
\TopicPair{Low group}{def:basics-model-cuts}{tab:cuts}
\TopicPair{Low radical}{lem:core-series-radical}{def:core-series-intervals}
\Topic{Lower central series}{def:chart-brackets-series}
\Topic{Lower kernel}{lem:flags-normalizer-lower-kernel}
\SubjectLetter{M}
\TopicPair{Marked sum}{def:return-marked-list}{thm:return-marked-marked}
\TopicPair{Marking in a prescribed subgroup}{lem:chart-orbits-affine-prefix}{lem:chart-orbits-point-mark}
\Topic{Matrix field}{def:basics-classical-models}
\TopicPair{Matrix input, several primes}{def:matrix-parameters-scale}{def:matrix-parameters-inputs}
\Topic{Matrix string comparison}{thm:matrix-matrix-strings}
\TopicTriple{Maximum listed order}{def:coefficients-products-labels}{lem:coefficients-products-maximum}{sec:external-lists}
\Topic{Maximum over earlier widths}{thm:return-ordered-ordered}
\TopicPair{Measured action}{def:return-measured-plane}{lem:return-measured-measure}
\TopicPair{Median of graphs}{def:matrix-graphs-medians}{lem:matrix-graphs-median}
\TopicPair{Medium group}{def:basics-model-cuts}{tab:cuts}
\Topic{Medium second coordinate}{thm:coefficients-singleton-singleton}
\Topic{Medium strings}{thm:coefficients-generated-strings}
\Topic{Membership bits}{def:alternating-scalar-columns}
\Topic{Merging cosets}{thm:basics-model-answer}
\Topic{Middle block}{lem:chart-frames-structure}
\Topic{Minimal covering group}{lem:chart-thin-minimal-kernel}
\Topic{Minimal lift}{lem:return-sizes-minimal}
\Topic{Minimal supplement}{lem:basics-groups-minimal}
\TopicPair{Mixed restrictions}{lem:flags-names-mixed}{lem:flags-names-exchange}
\TopicPair{Mixed width}{def:basics-primitive-mixed}{lem:basics-primitive-heredity}
\TopicPair{Mixed width and the second coordinate}{def:core-mixed-operations}{thm:core-mixed-occupied}
\Topic{Modularity on an interval}{cor:chart-intervals-modular}
\Topic{Moved spaces}{lem:core-residual-inherited}
\TopicPair{Movement coefficient}{def:chart-maps-local-action}{lem:chart-maps-coefficient}
\TopicPair{Movement in the tuple group}{def:paths-schedule-motion}{rem:paths-schedule-actual}
\TopicPair{Movement orbit}{def:chart-maps-movement}{lem:chart-maps-orbit}
\Topic{Moving case}{def:literal-field-marked}
\TopicPair{Moving count}{def:chart-nodes-node}{def:chart-nodes-rank}
\Topic{Moving count through successive quotients}{lem:paths-visibility-count}
\Topic{Moving edge}{lem:chart-boundaries-mixed}
\TopicPair{Moving simple}{def:chart-thin-thin}{lem:chart-thin-signed-maps}
\SubjectLetter{N}
\Topic{Name of an affine action}{def:flags-names-name}
\TopicPair{Named vector table}{def:matrix-cosets-tuples}{lem:matrix-cosets-vector-reading}
\TopicPair{Names after activation}{lem:horizontal-zero-intersection}{lem:horizontal-zero-activation}
\TopicPair{Natural action, recovery}{lem:basics-classical-replacement}{lem:basics-classical-alternating}
\Topic{Natural space}{def:basics-classical-models}
\TopicPair{Neighbor structure}{def:alternating-neighborhoods-data}{lem:alternating-neighborhoods-propagation}
\TopicPair{Nested field and prime lifts}{def:return-system-later}{lem:return-system-compatible}
\TopicPair{Nesting of comparisons}{lem:literal-kernel-termination}{lem:literal-kernel-complexity}
\TopicPair{Nilpotent ambiguity}{eq:prefix-residual}{cor:literal-prefix-difference}
\TopicPair{Nilpotent kernel comparison}{def:matrix-reductions-recursive}{thm:matrix-reductions-kernel}
\Topic{Nilpotent supplement kernel}{lem:basics-groups-supplement}
\TopicPair{Node}{def:chart-nodes-node}{def:chart-nodes-rank}
\Topic{Nonabelian children}{lem:coefficients-rows-nonabelian}
\TopicPair{Nonalternating comparison}{def:core-stars-terminals}{thm:core-stars-driver}
\Topic{Nonstationary step}{lem:interfaces-paths-primitive}
\TopicPair{Normal subgroups indexed by flats}{def:chart-gauge-sectors}{lem:chart-gauge-all-spans}
\Topic{Normalization of simple charts}{lem:interfaces-paths-transport}
\SubjectLetter{O}
\Topic{Occupied element}{def:alternating-sites-output}
\TopicTriple{Occupied labels}{lem:basics-groups-occupied}{def:core-auxiliary-marks}{lem:core-auxiliary-occupied}
\Topic{Occupied path}{def:interfaces-model-roles}
\Topic{Occupied values at a tag}{lem:coefficients-marginal-list}
\TopicPair{Occurrence in a perfect cover}{def:flags-names-occurrence}{lem:flags-names-cut}
\TopicPair{Offsets on fixed dual spaces}{lem:literal-affine-evaluate}{lem:literal-affine-span}
\TopicPair{Old matrix alphabet}{def:return-labels-letters}{lem:return-labels-kernel}
\TopicPair{One-sign presentation}{lem:flags-arrays-norm}{thm:flags-arrays-presentation}
\Topic{One-step avoidance}{thm:flags-avoidance-avoidance}
\TopicPair{Open prefix}{def:literal-physical-placement}{lem:literal-physical-suffixes}
\Topic{Operating group at smaller rank}{lem:return-measured-raw}
\Topic{Operating transport}{def:chart-tuples-transports}
\TopicPair{Orbit cost in a block}{lem:paths-conditional-origin}{lem:paths-conditional-scheduled}
\Topic{Orbit reading}{lem:interfaces-hall-decode}
\TopicPair{Orbit weight}{def:core-progress-weight}{lem:core-progress-orbit}
\Topic{Orbits of candidate images}{lem:basics-model-pins}
\TopicPair{Order cutoffs}{def:basics-model-cuts}{tab:cuts}
\TopicPair{Order homotopy}{def:flags-interval-chains}{lem:flags-interval-prism}
\TopicPair{Order of calls at a fixed height}{tab:state-order}{lem:literal-state-order}
\Topic{Order of reductions}{fig:uses}
\TopicPair{Order of stages on a path}{def:paths-scope-stages}{lem:paths-scope-order}
\Topic{Ordered-pair closure}{lem:interfaces-hall-pairs}
\Topic{Ordered word}{def:literal-field-marked}
\Topic{Ordinary and decorated chains}{cor:flags-moments-ordinary}
\TopicPair{Ordinary comparison of flags}{lem:horizontal-ordinary-defect}{thm:horizontal-ordinary-ordinary-transfer}
\Topic{Ordinary kernel}{lem:flags-names-kernel-join}
\TopicPair{Ordinary labels}{def:horizontal-ordinary-projection}{lem:horizontal-ordinary-threshold}
\TopicPair{Ordinary moment cutoff}{def:flags-moments-cutoff}{thm:flags-moments-fixed-block}
\TopicPair{Ordinary moments}{def:flags-injections-moment}{lem:flags-injections-operators}
\Topic{Ordinary release}{lem:chart-parents-immediate}
\TopicPair{Ordinary restriction}{lem:flags-names-ordinary-restriction}{lem:flags-names-ordinary}
\Topic{Ordinary span}{thm:matrix-growth-ordinary}
\TopicPair{Oriented axis}{lem:alternating-axes-oriented}{lem:alternating-axes-join}
\TopicPair{Oriented occurrence}{def:core-above-oriented}{lem:core-above-outer}
\Topic{Orthogonal correction}{lem:core-charts-short-support}
\TopicPair{Outer automorphism group}{lem:basics-classical-outer}{sec:external-simple}
\TopicPair{Outer equation}{def:core-second-tags}{lem:core-second-lift}
\TopicPair{Outer recursion}{tab:outer}{thm:alternating-recursion-outer}
\Topic{Output occurrences}{lem:alternating-encodings-occurrences}
\Topic{Outside color}{lem:matrix-cells-unique}
\SubjectLetter{P}
\TopicPair{Packet point}{tab:packets-anchor}{lem:literal-packets-unique}
\TopicPair{Packet recognition}{def:interfaces-records-packet}{lem:interfaces-records-recognition}
\Topic{Packing of quotient actions}{lem:alternating-packing-index}
\Topic{Pair algebra, rank bound}{lem:alternating-scalar-rank}
\TopicPair{Pair bounds}{def:alternating-smoothing-law}{lem:alternating-smoothing-smooth}
\TopicPair{Pair diagram}{def:core-exhaustion-diagram}{lem:core-exhaustion-square}
\TopicPair{Paired frame}{def:chart-frames-frame}{lem:chart-frames-completion}
\TopicPair{Paired shears}{def:basics-classical-packets}{lem:basics-classical-linked}
\TopicPair{Paired shifts}{lem:flags-shifts-shears}{lem:flags-shifts-design}
\TopicPair{Paired tensor tags}{def:coefficients-opposite-tag}{lem:coefficients-opposite-span}
\Topic{Parity in an orthogonal group}{lem:basics-classical-parity}
\TopicPair{Partial anchor}{def:literal-links-weak}{lem:literal-links-arrival}
\TopicPair{Partial injection array}{def:flags-injections-array}{lem:flags-injections-weights}
\TopicPair{Partial mark, completion}{def:flags-lifts-reserve}{lem:flags-lifts-partial}
\TopicPair{Partial matchings}{def:flags-matching-law}{lem:flags-matching-signed}
\TopicPair{Partial multiplication}{def:alternating-decoration-product}{def:alternating-decoration-errors}
\Topic{Partial zero conditions}{lem:horizontal-activation-partial}
\TopicPair{Passing tuple}{def:chart-tuples-tree}{lem:chart-tuples-tuple-group}
\TopicPair{Pasting affine restrictions}{fig:restrictions}{lem:flags-names-affine}
\TopicPair{Pattern on blocks}{def:alternating-patterns-graft}{lem:alternating-patterns-graft}
\TopicPair{Perfect central cover}{def:basics-cycles-lifts}{lem:basics-cycles-covers}
\Topic{Perfect group}{def:basics-model-sections}
\Topic{Perfect matchings, parity around a cycle}{sec:pairs}
\TopicPair{Perfect terminal}{def:chart-frames-cover}{lem:chart-frames-restriction}
\Topic{Permanent conditions}{thm:basics-model-answer}
\TopicPair{Permitted quotient}{def:basics-residual-cut}{lem:basics-residual-least}
\Topic{Permitted target output}{def:matrix-spans-target}
\TopicPair{Permutation column}{def:flags-type-field-type}{lem:flags-type-type-rules}
\Topic{Permutation cover}{def:basics-model-cover}
\Topic{Permutation module}{lem:basics-linear-witness}
\TopicPair{Permutation witness}{def:interfaces-contracts-witness}{lem:interfaces-cover-inherit}
\Topic{Persistence of names}{lem:flags-normalizer-persistence}
\TopicPair{Physical blocks}{def:paths-model-entrance}{def:paths-model-blocks}
\TopicPair{Physical degree}{def:chart-lie-algebra}{lem:chart-lie-generation}
\TopicPair{Physical presentation}{lem:literal-physical-recognize}{thm:literal-physical-placement}
\TopicPair{Pin and pair coverage}{def:flags-pairs-coverage}{rem:flags-pairs-singletons}
\Topic{Placement of paired frames}{def:flags-injections-moment}
\Topic{Placement of tests}{def:alternating-tests-pack}
\TopicPair{Plane probe}{lem:flags-type-coprime}{def:flags-promotion-probe}
\Topic{Plane test}{thm:flags-shifts-plane-test}
\Topic{Point terminal}{lem:flags-rows-point-terminal}
\TopicPair{Pointer between components}{def:chart-tuples-pointer}{lem:chart-tuples-predecessor}
\TopicPair{Pointing}{def:horizontal-germs-germ}{lem:horizontal-germs-order}
\TopicPair{Polynomial floors}{lem:assembly-scale-absorption}{cor:assembly-scale-lengths}
\TopicPair{Positioned objects}{lem:core-mixed-addresses}{lem:core-mixed-fiber}
\Topic{Positioned table}{lem:basics-implicit-diagonal}
\Topic{Positive degrees, zero transitions}{thm:horizontal-affine-positive-transfer}
\TopicPair{Power of two at entry}{def:basics-model-scale}{def:assembly-scale-parameters}
\TopicPair{Pre-zero comparison}{def:interfaces-products-prezero}{lem:interfaces-products-eliminate}
\TopicPair{Predicates on tuples}{def:basics-kernel-scope}{lem:basics-kernel-recognition}
\TopicPair{Prediction of a subtotal}{def:alternating-patterns-pattern}{lem:alternating-patterns-predict}
\TopicPair{Prefix comparison}{def:literal-prefix-prefix}{lem:literal-prefix-prefix}
\TopicPair{Prefix request}{cor:alternating-packing-slices}{def:alternating-rounds-prefix}
\TopicPair{Prerequisites}{def:paths-schedule-birth}{lem:paths-schedule-separation}
\Topic{Prescribed positions}{thm:coefficients-positions-positions}
\Topic{Prescribed translates}{lem:flags-rows-residual}
\Topic{Prime block}{def:return-sizes-field}
\TopicPair{Prime coordinate}{def:core-residual-residual}{prop:core-residual-prime}
\Topic{Prime support}{rem:paths-entry-prime}
\TopicPair{Primitive action}{lem:basics-primitive-structure}{lem:basics-primitive-dichotomy}
\Topic{Primitive actions at a slot}{lem:coefficients-slots-companion}
\TopicPair{Primitive pair coloring}{def:alternating-palette-primitive}{lem:alternating-palette-components}
\TopicPair{Principal length}{def:paths-recovery-length}{lem:paths-recovery-decode}
\TopicTriple{Private kernel of an earlier type}{lem:literal-physical-words}{lem:literal-physical-public}{thm:literal-physical-placement}
\TopicPair{Private translations}{def:interfaces-products-prezero}{lem:interfaces-products-eliminate}
\Topic{Private width}{thm:flags-private-private-width}
\TopicPair{Producer of a word}{def:literal-physical-birth}{lem:literal-physical-depth}
\TopicPair{Producing comparison}{def:return-dispatch-charge}{thm:paths-entry-rows}
\TopicPair{Product action on subsets}{lem:basics-primitive-structure}{lem:basics-primitive-dichotomy}
\Topic{Product frame}{lem:basics-classical-frames}
\TopicPair{Product of child fibers}{lem:interfaces-products-independence}{lem:interfaces-products-returned}
\TopicPair{Products of differences of shears}{lem:flags-private-matrix-packet}{lem:flags-private-columns}
\TopicPair{Projection and supported rows}{def:horizontal-germs-literal}{fig:denominators}
\Topic{Projection chains}{lem:two-projections}
\Topic{Projection of signed spaces}{lem:paths-conditional-spans}
\Topic{Projections on faces}{lem:flags-witness-deletions}
\Topic{Projective extension}{def:basics-linear-extension}
\TopicPair{Proper projections on a vertex}{def:literal-proper-proper}{prop:literal-proper-proper}
\Topic{Protected occurrences}{thm:chart-correction-correction}
\TopicPair{Pruned law}{def:alternating-anchor-raw}{lem:alternating-anchor-prune}
\Topic{Public image}{prop:literal-field-representation}
\TopicPair{Pure degree}{lem:flags-promotion-rotation-degree}{cor:flags-promotion-width-degree}
\TopicPair{Pure factor}{def:basics-triples-factor}{thm:basics-triples-visibility}
\TopicPair{Pure system}{thm:horizontal-pure-pure-transfer}{cor:horizontal-pure-partial-transfer}
\SubjectLetter{Q}
\TopicPair{Quadratic refinement}{lem:basics-classical-orientation}{lem:matrix-density-refinement}
\Topic{Qualified whole reading}{lem:return-measured-tower}
\TopicPair{Quasisimple group}{def:basics-linear-component}{lem:basics-linear-components}
\SubjectLetter{R}
\TopicPair{Radius of a sequence}{def:paths-locality-radii}{fig:radius}
\TopicPair{Rank formula}{def:chart-nodes-rank}{prop:ranks-terminal}
\Topic{Rank gap}{lem:matrix-graphs-gap}
\TopicPair{Rank increment at a fresh reading}{eq:schedule-increment}{eq:schedule-factors}
\TopicPair{Rank of a perfect subgroup}{def:chart-nodes-node}{def:chart-nodes-rank}
\TopicPair{Rank of a weight}{def:coefficients-unipotents-parameters}{lem:coefficients-unipotents-rank}
\Topic{Rank selection}{lem:flags-interval-paired-interval}
\TopicPair{Ratio edge}{def:paths-components-index}{lem:paths-components-affine}
\TopicPair{Raw closure}{def:alternating-growth-units}{lem:alternating-growth-witness}
\Topic{Raw readings}{lem:literal-state-coefficients}
\Topic{Raw relation}{def:alternating-growth-input}
\TopicPair{Raw rows}{def:flags-rows-exposure}{eq:exposure-rows}
\TopicPair{Recognition at the root}{def:paths-schedule-recovery}{lem:paths-schedule-root}
\TopicPair{Record terminal}{lem:paths-model-records}{eq:schedule-terminal}
\TopicPair{Rectangle comparison}{thm:basics-mixed-ordered}{thm:basics-mixed-rectangle}
\TopicPair{Rectangle norm}{def:flags-arrays-measures}{lem:flags-arrays-rectangle}
\Topic{Refined pin}{def:return-decorated-pin}
\TopicPair{Refinement of a coset}{def:basics-implicit-refinement}{lem:basics-implicit-nonabelian}
\TopicPair{Refinement of orbit grades}{lem:chart-orbits-refinement}{lem:chart-orbits-inheritance}
\TopicTriple{Relations between linear forms}{lem:flags-multiview-generators}{lem:flags-multiview-slots}{loc:external-forms}
\TopicPair{Relative grades}{def:chart-orbits-grades}{lem:chart-orbits-grade-action}
\Topic{Relative lift}{def:flags-avoidance-relative}
\TopicPair{Relative rank inequality}{eq:intro-meet}{lem:chart-intervals-meet}
\TopicPair{Relative source}{def:flags-lifts-source}{thm:flags-lifts-retention}
\TopicPair{Relative support of an old letter}{lem:return-labels-broad}{lem:return-labels-letter}
\TopicPair{Relative weight}{def:chart-lie-relative}{lem:chart-lie-relative}
\TopicPair{Releasing temporary roots}{lem:alternating-closure-fixed}{lem:alternating-closure-release}
\Topic{Removal of a Hall subgroup}{lem:return-decorated-coefficients}
\Topic{Removal of fourth powers}{lem:coefficients-tensors-readout}
\Topic{Removal of outer actions}{lem:return-marked-outer}
\Topic{Repair of the pairing}{cor:flags-gram-placements}
\TopicPair{Repeated differences}{def:matrix-corrections-differences}{lem:matrix-corrections-compression}
\TopicPair{Residual orbit}{thm:core-residual-anchor}{lem:core-retained-block}
\TopicPair{Residual, separation by characteristic}{lem:basics-residual-primes}{thm:basics-residual-residual}
\Topic{Restart}{rem:core-above-use}
\Topic{Restart in a proper subgroup}{lem:basics-model-restart}
\TopicPair{Restricted highest weights}{prop:chart-literature-Steinberg-weights}{loc:external-weights}
\TopicPair{Retained degree}{def:interfaces-model-cut}{def:interfaces-contracts-sizes}
\Topic{Returning a marked child}{lem:paths-recovery-one-selector}
\Topic{Role}{def:interfaces-model-roles}
\TopicPair{Rooted comparison}{def:alternating-neighborhoods-data}{lem:alternating-neighborhoods-propagation}
\TopicPair{Row deficit}{def:alternating-smoothing-law}{lem:alternating-smoothing-smooth}
\Topic{Row estimate under the physical hypotheses}{thm:paths-rates-allowance}
\TopicPair{Row kernel}{def:basics-mixed-rectangle}{lem:basics-mixed-rows}
\Topic{Row problem}{def:return-measured-query}
\TopicPair{Row with an implicit label}{def:coefficients-rows-assignment}{thm:coefficients-rows-rows}
\Topic{Rows of cocycles}{lem:horizontal-activation-cocycle}
\SubjectLetter{S}
\Topic{Saturation of marked partitions}{def:alternating-partitions-hierarchy}
\Topic{Scalar at a fixed path}{lem:return-measured-restriction}
\TopicPair{Scalar comparison, two cases}{def:alternating-palette-regimes}{prop:alternating-palette-stable}
\Topic{Scalar kernel}{lem:coefficients-centralizer-scalar}
\Topic{Scalar multiplication}{lem:matrix-graphs-fields}
\TopicPair{Second action}{def:core-exhaustion-second}{lem:core-second-intrinsic}
\TopicPair{Second cohomology}{def:chart-extensions-splitting}{thm:chart-extensions-ordinary-extensions}
\TopicPair{Second projection}{def:interfaces-model-entry}{lem:interfaces-model-low-cover}
\Topic{Section of a group}{def:basics-model-sections}
\Topic{Section with a linear quotient}{def:coefficients-centralizer-section}
\Topic{Selected table}{def:alternating-palette-local}
\TopicPair{Selector}{def:interfaces-products-prezero}{lem:interfaces-products-eliminate}
\TopicPair{Self-comparison}{def:basics-model-transport}{eq:two-sides}
\Topic{Separating function of two arrays}{lem:flags-shifts-separator}
\Topic{Sequential comparisons}{def:matrix-phases-sequencing}
\TopicPair{Seven-tuples}{def:core-second-partition}{lem:core-second-intrinsic}
\Topic{Several selected records}{lem:chart-orbits-joint}
\TopicPair{Shared affine comparison}{def:literal-affine-return}{prop:literal-affine-affine-return}
\Topic{Shared linear maps}{def:interfaces-model-task}
\Topic{Shared map}{def:interfaces-model-system}
\Topic{Shared site}{prop:alternating-decoration-orient}
\TopicPair{Sharing a moving factor}{def:chart-intervals-chain}{lem:chart-intervals-balance}
\TopicPair{Shear characters}{def:chart-thin-blocks}{lem:chart-thin-weights}
\Topic{Shears in linear type}{lem:coefficients-unipotents-linear}
\TopicPair{Shift of a chain}{def:flags-chains-transition}{lem:flags-chains-shift-error}
\TopicPair{Short orbit of a dual vector}{lem:matrix-readings-small-orbit}{lem:matrix-readings-reading}
\Topic{Short permutation action}{lem:chart-frames-small-permutation}
\TopicPair{Short roots}{def:matrix-geometry-roots}{lem:matrix-geometry-coordinate-roots}
\TopicPair{Short test}{def:paths-schedule-lists}{lem:paths-schedule-cost}
\TopicPair{Signed law}{def:flags-matching-law}{lem:flags-matching-signed}
\TopicPair{Signed mark}{def:chart-frames-frame}{lem:chart-frames-completion}
\Topic{Signed roots of a stabilizer}{def:chart-radical-radical}
\TopicPair{Simple direction}{thm:coefficients-tensors-linear}{lem:coefficients-ascent-simple}
\TopicPair{Simplicial filling}{def:chart-simplicial-simplex}{lem:chart-simplicial-horn}
\Topic{Simultaneous choices}{lem:paths-differences-free}
\TopicPair{Simultaneous congruences}{lem:chart-free-arrays}{lem:chart-free-free-filling}
\Topic{Simultaneous coprime lifts}{lem:flags-cycles-complements}
\TopicPair{Simultaneous cover of array powers}{lem:flags-covering-sparse}{lem:flags-covering-cover}
\TopicPair{Simultaneous coverage}{lem:paths-visibility-mark}{lem:paths-visibility-action}
\TopicPair{Simultaneous inner image}{lem:literal-frames-subdirect}{lem:literal-frames-inner}
\TopicTriple{Simultaneous lift of cycles}{def:return-lift-width}{lem:return-lift-flags}{rem:return-lift-joint}
\Topic{Simultaneous lift of placements}{lem:alternating-tests-transport}
\Topic{Single representative of a germ}{lem:horizontal-germs-anchor}
\TopicPair{Single scale for small caps}{thm:alternating-graph-graph}{cor:assembly-calls-exit}
\TopicPair{Site objects}{def:alternating-host-copies}{prop:alternating-host-host}
\TopicPair{Site transition}{def:alternating-partitions-transition}{lem:alternating-partitions-transition}
\TopicPair{Six-closure}{lem:basics-primitive-closure}{lem:basics-residual-transfer}
\TopicPair{Six-point probe}{lem:core-charts-probe}{lem:core-second-intrinsic}
\TopicPair{Slice of addresses}{def:alternating-tests-visible}{lem:alternating-tests-positions}
\TopicPair{Small-cap request}{def:alternating-ports-exits}{cor:assembly-calls-exit}
\Topic{Small degree and few components}{lem:alternating-neighborhoods-component}
\TopicPair{Small index and frames}{thm:matrix-windows-support}{lem:matrix-windows-frame}
\Topic{Small index in an alternating group}{lem:alternating-axes-small-index}
\TopicPair{Small simple modules}{lem:chart-thin-small-simple}{lem:chart-thin-promotion}
\TopicPair{Smoothing}{def:alternating-smoothing-move}{lem:alternating-smoothing-energy}
\TopicPair{Solvable linear image}{lem:basics-groups-affine}{loc:external-solvable}
\Topic{Solvable radical}{lem:basics-residual-radical}
\TopicPair{Source correctors}{lem:core-exhaustion-pure}{lem:core-controllers-normalize}
\TopicPair{Source restrictions}{def:paths-scope-source}{lem:paths-scope-closure}
\Topic{Sources and verification}{note:verification}
\TopicPair{Spanning a dual and a tensor power}{lem:coefficients-heavy-generation}{cor:coefficients-heavy-coefficients}
\TopicPair{Spanning forms}{lem:flags-avoidance-lower}{lem:flags-avoidance-promote}
\TopicPair{Sparse table}{def:alternating-decoding-profile}{prop:alternating-decoding-decode}
\TopicPair{Spectral marks}{def:matrix-density-spectra}{lem:matrix-density-spectra}
\TopicPair{Spin involution}{lem:basics-cycles-covers}{lem:basics-cycles-spin}
\TopicPair{Splitting of thin factors}{lem:chart-thin-hom-quotient}{lem:chart-thin-thin-split}
\TopicPair{Splitting order}{def:flags-interval-splittings}{lem:flags-interval-building}
\TopicPair{Splitting over the scalar group}{lem:chart-extensions-triangular}{lem:chart-extensions-scalar-extensions}
\TopicPair{Stable palette}{def:alternating-palette-stable}{lem:alternating-palette-pointed}
\TopicPair{Stage thresholds}{def:chart-gauge-stage}{lem:chart-gauge-stage}
\TopicPair{Star of an ordinary query}{def:core-progress-star}{lem:core-progress-promotion}
\TopicPair{Star stabilizer}{def:core-exhaustion-task}{thm:core-exhaustion-alternatives}
\Topic{Starting question}{def:alternating-recursion-start}
\Topic{Stationary case}{def:literal-field-augmented}
\Topic{Stationary level}{lem:interfaces-paths-stationary}
\Topic{Stationary positions}{def:flags-private-stationary}
\TopicPair{Stationary subsets}{lem:return-stars-ranks}{lem:return-stars-progress}
\TopicPair{Stationary width}{thm:return-stars-augmented}{lem:return-stars-width}
\TopicPair{Steinberg tensor formula}{prop:chart-literature-Steinberg-weights}{loc:external-weights}
\Topic{Straight-line program}{def:basics-model-cover}
\Topic{String transport, block action}{cor:basics-mixed-boundary}
\Topic{String transport, mixed width}{thm:basics-mixed-strings}
\TopicPair{Strong stability}{def:flags-normalizer-stability}{lem:flags-normalizer-fixed-vertex}
\TopicPair{Structural projection}{def:basics-mixed-rectangle}{lem:basics-mixed-rows}
\TopicPair{Subgroup attached to a point}{lem:chart-nodes-record-terminal}{lem:chart-nodes-common-terminal}
\Topic{Subnormal defect}{lem:chart-parents-defect}
\Topic{Subnormality of decorated kernels}{lem:interfaces-model-kernel-order}
\TopicPair{Subtree for a correction}{def:chart-tuples-subtree}{lem:chart-tuples-root-lift}
\TopicPair{Successive affine quotients}{lem:interfaces-cover-translations}{lem:interfaces-cover-successive}
\TopicPair{Successive draws}{lem:alternating-exchange-chain}{lem:alternating-exchange-exchange}
\Topic{Supplement to an inner group}{lem:core-charts-supplement}
\Topic{Support in a restriction}{def:interfaces-contracts-support}
\TopicPair{Support through a companion}{lem:coefficients-residual-weights}{fig:slot-lift}
\TopicPair{Supported block after restriction}{def:paths-conditional-support}{lem:paths-conditional-fresh}
\Topic{Supported special linear subgroup}{lem:basics-classical-support}
\TopicPair{Surjective evaluation}{lem:matrix-growth-evaluate}{fig:cube}
\TopicPair{Sylow conjugacy}{thm:basics-groups-operations}{loc:external-sylow}
\TopicPair{Sylow correction}{lem:return-decorated-prefix}{lem:return-decorated-singleton}
\SubjectLetter{T}
\Topic{Table choice}{def:alternating-sites-output}
\Topic{Table transport}{lem:alternating-host-top}
\Topic{Tagged start}{def:flags-lifts-start}
\Topic{Temporary marks}{lem:alternating-encodings-union}
\TopicPair{Temporary star}{def:core-controllers-temporary}{lem:core-controllers-direct}
\TopicPair{Tensor slot}{def:flags-type-field-type}{lem:flags-type-type-rules}
\Topic{Test histories and ordered packs}{def:alternating-tests-pack}
\Topic{Test length}{def:alternating-ports-scale}
\TopicPair{Test on ordinary endpoints}{def:horizontal-letters-simple-test}{lem:horizontal-letters-tested}
\TopicPair{Thin elementary module}{def:chart-thin-thin}{lem:chart-thin-signed-maps}
\Topic{Three centralizers}{lem:flags-normalizer-centralizers}
\Topic{Three comparison problems}{def:interfaces-contracts-comparison}
\Topic{Three-subgroup argument}{lem:chart-brackets-normals}
\Topic{Top kernel}{def:interfaces-model-system}
\TopicPair{Total variation}{def:alternating-exchange-distance}{lem:alternating-exchange-calculus}
\Topic{Transfer of simple sections}{lem:basics-residual-transfer}
\TopicPair{Translated slot}{def:coefficients-slots-slot}{lem:coefficients-slots-prepare}
\Topic{Transport of multisets}{lem:basics-groups-occupied}
\TopicPair{Transport of specified objects}{def:matrix-objects-setup}{thm:matrix-objects-transporter}
\TopicPair{Transported residue subgroups}{def:flags-rows-exposure}{thm:horizontal-exposure-one-step}
\TopicPair{Transporter}{def:basics-model-transport}{eq:two-sides}
\Topic{Triangles and a six-cycle}{sec:pairs}
\TopicPair{Triple test}{def:basics-triples-factor}{thm:basics-triples-visibility}
\TopicPair{Two-action equation}{eq:links-two-actions}{lem:core-second-setup}
\Topic{Two augmentations}{lem:flags-interval-comparison}
\TopicPair{Two chains}{lem:chart-correction-centers}{fig:two-flags}
\TopicPair{Two denominators}{thm:horizontal-germs-first-lists}{eq:two-comparisons}
\TopicPair{Two ordinary parents}{lem:chart-boundaries-obstruction}{lem:chart-boundaries-ordinary-pair}
\Topic{Two reads}{lem:alternating-anchor-cover}
\TopicPair{Two residuals}{def:coefficients-residual-parts}{lem:coefficients-residual-projection}
\SubjectLetter{U}
\Topic{Uniform axis}{def:alternating-tests-pack}
\TopicPair{Unipotent coordinates}{def:coefficients-unipotents-parabolic}{lem:coefficients-unipotents-shape}
\TopicPair{Unit at a closed set}{def:alternating-growth-units}{lem:alternating-growth-witness}
\Topic{Universal chain}{def:flags-lifts-start}
\TopicPair{Unreplicated positions}{def:literal-field-entrance}{lem:literal-field-detector}
\Topic{Upper carrier}{lem:flags-interval-shift}
\TopicPair{Upper node at an address}{def:paths-schedule-bounds}{lem:paths-schedule-nested}
\Topic{Upward closure}{lem:chart-nodes-rank-drop}
\SubjectLetter{V}
\TopicPair{Valency of a cell}{def:alternating-neighborhoods-degrees}{prop:alternating-neighborhoods-anchor}
\TopicPair{Vector pairing}{def:matrix-geometry-factors}{lem:matrix-geometry-extension}
\Topic{Vertical group}{lem:literal-state-vertical}
\TopicPair{Visible orbit}{def:alternating-tests-visible}{lem:alternating-tests-positions}
\TopicPair{Visible points of the active set}{lem:alternating-packing-support}{lem:alternating-packing-visibility}
\TopicPair{Visible quotient}{def:basics-primitive-budget}{lem:basics-primitive-budget}
\Topic{Visible site}{def:alternating-sites-output}
\SubjectLetter{W}
\TopicPair{Weight of a cochain}{eq:support-weight}{fig:weights}
\TopicPair{Weight of a cycle group}{def:basics-cycles-cycles}{lem:basics-cycles-count}
\TopicPair{Weight space, matrix algebra}{def:coefficients-symbols-space}{lem:coefficients-symbols-algebra}
\Topic{Weighted choice of a direction}{lem:flags-covering-weighted}
\TopicPair{Weighted coset}{def:core-auxiliary-marks}{lem:core-auxiliary-occupied}
\TopicPair{Weighted coset comparison}{def:basics-implicit-data}{thm:basics-implicit-implicit}
\Topic{Weighted sites}{thm:alternating-sites-sites}
\TopicPair{Whole and arriving types}{lem:horizontal-systems-whole-type}{lem:horizontal-systems-whole-span}
\TopicPair{Whole map at a node}{def:chart-maps-whole-map}{lem:chart-maps-composition}
\Topic{Whole map of a terminal}{lem:paths-addresses-qualify}
\TopicPair{Whole reading}{def:interfaces-model-reading}{def:interfaces-model-joint}
\Topic{Width of a field calculation}{lem:literal-field-rank}
\Topic{Width of the star quotient}{thm:flags-pairs-star-width}
\TopicPair{Witness for isomorphism}{sec:result}{sec:assembly-theorem}
\TopicPair{Worst-case running time}{eq:main}{sec:assembly-theorem}
\end{multicols}
\endgroup

  \fi
\fi

\begin{thebibliography}{23}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Babai(2016)]{Babai16}
L{\'a}szl{\'o} Babai.
\newblock Graph isomorphism in quasipolynomial time (extended abstract).
\newblock In \emph{Proceedings of the 48th Annual ACM Symposium on Theory of
  Computing (STOC)}, pages 684--697, 2016.
\newblock \doi{10.1145/2897518.2897542}.

\bibitem[Babai(2018)]{BabaiMS}
L{\'a}szl{\'o} Babai.
\newblock Graph isomorphism in quasipolynomial time, 2018.
\newblock URL \url{https://people.cs.uchicago.edu/~laci/quasi25.pdf}.
\newblock Extended manuscript, revision 2.5, 2 November.

\bibitem[Chen and Li(2026)]{CL26}
Minyu Chen and Guoqiang Li.
\newblock Graph isomorphism in {$2^{o(\log^2 n)}$} time via common extensions
  of local bijections, 2026.
\newblock URL \url{https://arxiv.org/abs/2612.35979v2}.
\newblock Preprint, version~2, 23 December.

\bibitem[Collins(2007)]{Collins07}
Michael~J. Collins.
\newblock Modular analogues of {Jordan}'s theorem for finite linear groups,
  2007.
\newblock URL \url{https://arxiv.org/abs/0709.3245}.

\bibitem[Conca et~al.(2021)Conca, De~Negri, and Gorla]{CDG}
Aldo Conca, Emanuela De~Negri, and Elisa Gorla.
\newblock {Cartwright}--{Sturmfels} ideals associated to graphs and linear
  spaces, 2021.
\newblock URL \url{https://arxiv.org/abs/1705.00575v2}.
\newblock Preprint, version 2.

\bibitem[Curtis(1971)]{Curtis71}
Edward~B. Curtis.
\newblock Simplicial homotopy theory.
\newblock \emph{Advances in Mathematics}, 6:\penalty0 107--209, 1971.
\newblock \doi{10.1016/0001-8708(71)90015-6}.

\bibitem[Grohe et~al.(2023)Grohe, Neuen, and Schweitzer]{GNS23}
Martin Grohe, Daniel Neuen, and Pascal Schweitzer.
\newblock A faster isomorphism test for graphs of small degree.
\newblock \emph{SIAM Journal on Computing}, 52\penalty0 (6):\penalty0
  FOCS18{\char45}1--FOCS18{\char45}36, 2023.
\newblock \doi{10.1137/19M1245293}.
\newblock Numbering as in
  \href{https://arxiv.org/abs/1802.04659v3}{arXiv:1802.04659v3}.

\bibitem[Guralnick and Kantor(2000)]{GK00}
Robert~M. Guralnick and William~M. Kantor.
\newblock Probabilistic generation of finite simple groups.
\newblock \emph{Journal of Algebra}, 234\penalty0 (2):\penalty0 743--792, 2000.
\newblock \doi{10.1006/jabr.2000.8357}.

\bibitem[Guralnick et~al.(2007)Guralnick, Kantor, Kassabov, and
  Lubotzky]{GKKL07}
Robert~M. Guralnick, William~M. Kantor, Martin Kassabov, and Alexander
  Lubotzky.
\newblock Presentations of finite simple groups: a quantitative approach, 2007.
\newblock URL \url{https://arxiv.org/abs/math/0602508v2}.
\newblock Version 2.

\bibitem[Hajiaghayi and JafariRaviz(2026{\natexlab{a}})]{HJ26}
MohammadTaghi Hajiaghayi and Mahdi JafariRaviz.
\newblock Deterministic {$n^{O(\log n)}$} graph isomorphism algorithm via
  inherited decompositions, 2026{\natexlab{a}}.
\newblock URL \url{https://arxiv.org/abs/2611.01399v2}.
\newblock Preprint, version~2, 10 November.

\bibitem[Hajiaghayi and JafariRaviz(2026{\natexlab{b}})]{HJSub26}
MohammadTaghi Hajiaghayi and Mahdi JafariRaviz.
\newblock Deterministic graph isomorphism in {$n^{o(\log n)}$} time,
  2026{\natexlab{b}}.
\newblock URL \url{https://arxiv.org/abs/2612.39483v1}.
\newblock
  \href{https://github.com/mahdi-jfri/GraphIsomorphismSubLog2/blob/92320d89e929aa13325a055c362724855e1d1521/paper/paper.pdf}{Preprint,
  23 December}.

\bibitem[Kantor(1985)]{Kantor85}
William~M. Kantor.
\newblock {Sylow}'s theorem in polynomial time.
\newblock \emph{Journal of Computer and System Sciences}, 30\penalty0
  (3):\penalty0 359--394, 1985.
\newblock \doi{10.1016/0022-0000(85)90052-2}.

\bibitem[Kantor and Luks(1990)]{KL90}
William~M. Kantor and Eugene~M. Luks.
\newblock Computing in quotient groups.
\newblock In \emph{Proceedings of the 22nd Annual ACM Symposium on Theory of
  Computing (STOC)}, pages 524--534, 1990.
\newblock \doi{10.1145/100216.100290}.

\bibitem[Kleidman and Liebeck(1990)]{KL90classical}
Peter~B. Kleidman and Martin~W. Liebeck.
\newblock \emph{The Subgroup Structure of the Finite Classical Groups}.
\newblock Number 129 in London Mathematical Society Lecture Note Series.
  Cambridge University Press, 1990.

\bibitem[Li(2013)]{Li13}
Binglin Li.
\newblock Images of rational maps of projective spaces, 2013.
\newblock URL \url{https://arxiv.org/abs/1310.8453}.
\newblock Preprint.

\bibitem[Luks(1982)]{Luks82}
Eugene~M. Luks.
\newblock Isomorphism of graphs of bounded valence can be tested in polynomial
  time.
\newblock \emph{Journal of Computer and System Sciences}, 25\penalty0
  (1):\penalty0 42--65, 1982.
\newblock \doi{10.1016/0022-0000(82)90009-5}.

\bibitem[Luks(1992)]{Luks92}
Eugene~M. Luks.
\newblock Computing in solvable matrix groups.
\newblock In \emph{Proceedings of the 33rd Annual Symposium on Foundations of
  Computer Science (FOCS)}, pages 111--120, 1992.
\newblock URL \url{https://ix.cs.uoregon.edu/~luks/solmatgrp.pdf}.

\bibitem[Luks and Miyazaki(2011)]{LM11}
Eugene~M. Luks and Takunari Miyazaki.
\newblock Polynomial-time normalizers.
\newblock \emph{Discrete Mathematics and Theoretical Computer Science},
  13\penalty0 (4):\penalty0 61--96, 2011.
\newblock \doi{10.46298/dmtcs.531}.

\bibitem[Praeger and Saxl(1992)]{PS92}
Cheryl~E. Praeger and Jan Saxl.
\newblock Closures of finite primitive permutation groups.
\newblock \emph{Bulletin of the London Mathematical Society}, 24:\penalty0
  251--258, 1992.
\newblock \doi{10.1112/blms/24.3.251}.

\bibitem[Steinberg(1963)]{Steinberg63}
Robert Steinberg.
\newblock Representations of algebraic groups.
\newblock \emph{Nagoya Mathematical Journal}, 22:\penalty0 33--56, 1963.
\newblock \doi{10.1017/S0027763000011016}.

\bibitem[Steinberg(1968)]{Steinberg68}
Robert Steinberg.
\newblock Lectures on {Chevalley} groups, 1968.
\newblock URL
  \url{https://www.math.utah.edu/~ptrapa/math-library/steinberg/steinberg-yale-notes.pdf}.
\newblock Yale University lecture notes, 1967--1968.

\bibitem[Ye et~al.(2026{\natexlab{a}})Ye, Chu, and Lin]{YeChuLin}
Xuda Ye, Deming Chu, and Guang Lin.
\newblock Graph isomorphism at bounded maximum degree is {FPT},
  2026{\natexlab{a}}.
\newblock
  \href{https://github.com/xuda-ye-math/Graph-Isomorphism/tree/fe51ade3376d0bbd28c91dae0b2f2b1751f22b28/Paper}{Manuscript,
  24 December}.

\bibitem[Ye et~al.(2026{\natexlab{b}})Ye, Chu, and Zhang]{YeChuZhang}
Xuda Ye, Deming Chu, and Zhihan Zhang.
\newblock Graph isomorphism with an excluded topological minor,
  2026{\natexlab{b}}.
\newblock
  \href{https://github.com/xuda-ye-math/Graph-Isomorphism-Exclude/tree/658f655bf50b59c0182c1b73d475dd431c2e0389/Paper}{Manuscript,
  23 December}.

\end{thebibliography}
\end{document}